\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.89in,headheight=16pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,amsmath,amsthm,amssymb,newtxmath,mathtools,mathrsfs}
\usepackage{graphicx,microtype,booktabs,xcolor,fancyhdr,titlesec,needspace,enumitem,array,adjustbox}
\definecolor{navy}{HTML}{193648}
\definecolor{green}{HTML}{00655B}
\definecolor{muted}{HTML}{4B5F69}
\usepackage[unicode,hypertexnames=false,colorlinks,linkcolor=green,urlcolor=green,citecolor=green,bookmarksnumbered=true]{hyperref}
\usepackage{cite}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1,depth=3}
\titleformat{\section}{\LARGE\bfseries\color{navy}}{\thesection}{.62em}{}
\titleformat{\subsection}{\large\bfseries\color{green}}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{navy}}{\thesubsubsection}{.7em}{}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{10pt plus 3pt minus 2pt}{4pt}
\setlist{leftmargin=1.5em,itemsep=2pt,topsep=2pt,parsep=3pt}
\hypersetup{bookmarksdepth=3}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareFontFamily{U}{rsfs}{}\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5 <6-8>rsfs7 <8->rsfs10}{}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\colorlet{pine}{green}\colorlet{ink}{navy}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\fit}[1]{\adjustbox{max width=\dimexpr\linewidth-4.6em\relax}{$\displaystyle #1$}}
\newcommand{\nfit}[1]{\adjustbox{max width=\linewidth}{$\displaystyle #1$}}
\providecommand{\llbracket}{[\![}
\providecommand{\rrbracket}{]\!]}
\newcommand{\edgepart}[1]{%
  \refstepcounter{part}\markboth{\thepart\quad #1}{}%
  \addcontentsline{toc}{part}{\thepart. #1}%
  {\small\sffamily\bfseries\color{green}\MakeUppercase{\thepart. #1}\par}}
\hypersetup{pdftitle={The localization scale of the planar Gaussian Anderson model across the band edges},pdfauthor={Fan Yang and Jun Yin}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\secref}[1]{\S\ref{#1}}

\colorlet{link}{green}
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\thispagestyle{empty}
\phantomsection\pdfbookmark[0]{Localization across the band edges}{mainpage}
\begin{center}
{\small\sffamily\bfseries\color{green} RESEARCH DRAFT \quad \textbullet \quad 16 DECEMBER 2026}\par
\medskip
{\LARGE\bfseries\color{navy} The localization scale of the planar Gaussian\\[4pt]
Anderson model across the band edges\par}
\medskip
{\large
\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
\textcolor{navy}{Fan Yang}\footnote{Yau Mathematical Sciences Center, Tsinghua University, and Beijing Institute of Mathematical Sciences and Applications, Beijing, China, \href{mailto:fyangmath@mail.tsinghua.edu.cn}{fyangmath@mail.tsinghua.edu.cn}}%
\qquad
\textcolor{navy}{Jun Yin}\footnote{Department of Mathematics, University of California, Los Angeles, \href{mailto:jyin@math.ucla.edu}{jyin@math.ucla.edu}}\par}
\setcounter{footnote}{0}
\medskip
\end{center}

\begin{abstract}
We study the least radius \(r\) of a square containing half the mass
of an eigenstate of the two-dimensional Anderson model with independent
centered Gaussian site potentials of variance \(\lambda^2\). Our
companion paper (\texttt{hexagon:2612.01988}) treats the bulk of
the free band. Here we follow the radius through both free edges and
into the region of rare states. Put
\[
 B_\lambda=4+\frac{\lambda^2}{2\pi}\log\frac1\lambda,
 \qquad u=\frac{B_\lambda-|E|}{\lambda^2}.
\]
On the inner side, \(\log(\lambda r)\) has order \(u\) for
\(u\to+\infty\), uniformly up to a fixed distance inside the free band.
In particular this holds at \(|E|=4\). For bounded \(u\) the typical
radius has order \(1/\lambda\). We identify its rescaled limiting
law at each shifted energy and show that it has full support on
\((0,\infty)\). On the outer side, for \(u\to-\infty\) with
\(\lambda^2|u|\to0\), the radius of a state sampled by intensity
is asymptotic in probability to
\(r_\square/(\lambda\sqrt{|u|})\), where \(r_\square\) is determined by
the ground state of the planar cubic equation. We obtain the density
profile across the transition and the exponential rate of its outer
tail. The estimates count states in arbitrarily short windows on
the plane and on large periodic squares. Together the two papers
give a uniform localization scale on the closed free band.
\end{abstract}

\begin{center}
\end{center}

\section{Introduction}\label{sec:introduction}\label{intro}
How far must one go to find half the mass of a typical eigenfunction
when its energy crosses the edge of the free band? On the square lattice the level curve of
\(2\cos p_1+2\cos p_2\) shrinks to a point at \(4\). Yet for
weak Gaussian disorder the radius there still lies between two
positive powers of \(1/\lambda\) with high probability. To reach the scale \(1/\lambda\) one must move
\emph{past} \(4\), by a distance of order
\(\lambda^2\log(1/\lambda)\). The change in radius then takes place
in windows of width \(\lambda^2\). The same phenomenon occurs at
the lower edge.

\paragraph{The bulk and the two edges.}
Our companion paper~\cite[Theorem~1]{bulk},
\texttt{hexagon:2612.01988}, estimates this radius on every fixed
compact subinterval of \((-4,4)\). At a fixed nonzero energy in
that interval its logarithm has order \(\lambda^{-2}\).
At zero the logarithmic singularity of the free density reduces this
order by a factor of \(\log(1/\lambda)\). At an edge the mechanism is
different. The free density has a finite one-sided limit, while the
velocity vanishes. The constants in the bulk estimate depend on the
distance to the edges.

For example, put \(t=\sqrt{\log(1/\lambda)}\).
Both \(B_\lambda-\lambda^2t\) and \(B_\lambda\) lie above \(4\).
Near the first energy, \(e^{ct}\le\lambda r\le e^{Ct}\) with
probability tending to one. Near the second, \(\lambda r\) has
a nondegenerate limit. Here we sample by intensity in windows of
width \(o(\lambda^2)\) centered at the indicated energies.
The order of \(\log r\) alone does not distinguish these cases.

\paragraph{The spectrum and the density of states.}
For independent site potentials with common law \(\mu\), the almost
sure spectrum on the plane is \([-4,4]+\lambda\,\operatorname{supp}\mu\)
by \cite[Theorem~3.9]{Kirsch2007}, applied to \(4I-A-\lambda V\).
Here \(A\) is nearest-neighbor adjacency and \(V\) is the diagonal
field with law \(\mu\) at each site. For a standard Gaussian field
the spectrum is all of \(\R\) at every positive disorder strength.
We call \(\pm B_\lambda\) the \emph{shifted edges} because they locate
the transition in the density and the radius.

Let \(\nu_\lambda\) be the limiting normalized eigenvalue measure
on growing squares. Periodization changes the finite-volume
distribution function by \(O(1/l)\) by boundary rank. The limiting
measure has the same support as the almost sure
spectrum~\cite[Proposition~5.12 and Theorem~5.22]{Kirsch2007}.
Thus for fixed Gaussian disorder every open interval above \(4\)
has positive limiting mass. In the weak disorder limit
\(\nu_\lambda\) converges weakly to the free measure \(\nu_0\).
Indeed, for any bounded \(1\)-Lipschitz function \(f\),
\[
 \left|\int f\,d\nu_\lambda-\int f\,d\nu_0\right|
 \le \lambda\,\E|V_0|.
\]
To see this, add the site potentials one at a time in a finite square.
Each addition moves all ordered eigenvalues in the same direction,
so the sum of their absolute displacements equals the absolute
change in trace, \(\lambda|V_x|\). Divide by the volume, take
expectations and pass to the limit. The free measure is the law of
\(2\cos p_1+2\cos p_2\) for uniform \(p\) on the momentum torus.
Its density tends to \(1/(4\pi)\) as the energy increases to \(4\)
and vanishes above \(4\), as seen in Section~\ref{sub:warm-2}.
Weak convergence alone gives no such description on the shrinking
windows of this paper.

\paragraph{Localization and the size of an eigenstate.}
Anderson's model~\cite{Anderson} and the scaling theory of Abrahams,
Anderson, Licciardello and Ramakrishnan~\cite{AALR} motivate the
question of localization at arbitrarily weak disorder in dimension
two. The weak-scattering theory predicts an exponentially large
localization length in this dimension~\cite[(1.50)]{WV}. Our observable is the radius of a square
containing a prescribed fraction of a single state's mass.
An exponential decay rate alone gives little information about this
radius if the prefactor is uncontrolled.

The multiscale analysis of Fr\"ohlich and Spencer~\cite{FS} and
Fr\"ohlich, Martinelli, Scoppola and Spencer~\cite{FMSS}, and the
fractional-moment method of Aizenman and Molchanov~\cite{AM}, gave
localization results at large disorder or in extreme energy regimes.
For weak-disorder bounds see Aizenman~\cite{A94}. In two dimensions
Ding and Smart~\cite[Theorem~1.1]{DS} proved localization near the
bottom of the spectrum for the Bernoulli model. The distinction
between the free band and the random spectrum matters in comparing
these regimes with the one considered here.

For the square lattice with uniform site disorder, the scattering
argument of OpenAI~\cite{OpenAI} gives pure point spectrum at each
positive disorder strength. Barez~\cite[Theorem~1]{Barez} treats
Gaussian-smoothed disorder. Taking the bounded summand in that
theorem to be zero gives the Gaussian law considered here. The
expected total variation of the mixed spectral measure then decays
exponentially in the distance, with constants depending on the site
law. To estimate the half-mass radius as \(\lambda\) tends to zero,
we need the dependence on both the disorder strength and the energy,
and a lower bound on the radius as well.

On the lower-bound side, Black, Drogin and Hern\'andez
\cite[Theorems~1.1 and~1.3]{BDH} study quantum diffusion and
delocalization for Gaussian disorder. Their eigenfunction estimate
on a torus of side \(\lceil\lambda^{-100}\rceil\) excludes
concentration of almost all the mass in a ball of a specified
polynomial radius for most states in a regular energy window.
They also allow the energy margin to shrink as a sufficiently small
power of \(\lambda\). A state with half its mass in a small core and
the rest spread over the torus illustrates why a separate estimate
is needed for the half-mass test.

\paragraph{The continuum comparison.}
The scale \(1/\lambda\) brings the planar Anderson Hamiltonian with
white noise into the problem. Allez and Chouk~\cite[Theorems~1.1
and~1.4]{AC} constructed the renormalized operator on a torus.
For the whole space see Hsu and Labb\'e~\cite[Theorem~1]{HLspace}.
Chouk, Gairing and Perkowski~\cite[Proposition~6.1 and
Theorem~6.2]{CGP} proved convergence in distribution of rescaled
lattice resolvents and of finitely many eigenvalues on a fixed
torus. Here the observation volume grows and the energy interval
can be shorter than the local mean spacing. We compare the two
discrete resolvents on the same probability space, with an error
that can be estimated before dividing by the expected count.

Matsuda~\cite[Theorems~4.1 and~4.5]{Matsuda} identified the continuum
density of states measure using the self-intersection local time
of a Brownian bridge and obtained its integrated lower tail.
For kinetic operator \(-\Delta\), the two-dimensional rate in
Matsuda and van Zuijlen~\cite[Corollary~1.11]{MvZ} is
\(2/\kappa_{\rm GN}\), since their \(\kappa_2^4\) equals our
\(\kappa_{\rm GN}\). We obtain this rate for counts per unit
energy on the lattice as the energy and the disorder vary together.
Subtraction of two integrated tail asymptotics would lose the
precision needed in an arbitrarily short window.

For extreme eigenvalues on growing continuum squares see Chouk
and van Zuijlen~\cite[Theorem~2.8]{CvZ}. The normalized cubic ground
state also appears in the profile predicted by Hsu and
Labb\'e~\cite[Conjecture~1.2]{HLprofile} for eigenfunctions of
fixed rank in growing continuum boxes. Our profile result concerns
a state sampled by intensity in a prescribed energy window on the
lattice. It gives \(L^2\) convergence up to translations and phase.
In particular it measures how the radius falls below \(1/\lambda\)
as one moves out of the transition region.
\par
\section{Main results}\label{sec:results}
We use the same hopping and Gaussian normalization as
\cite[\S2]{bulk}. The length unit in the definition of the radius is
one lattice step. For either sign of the energy put
\begin{equation}\label{eq:shift}
 B_\lambda=4+\lambda^2 c_\lambda,\qquad
 c_\lambda=a\log M,\qquad a=\frac{1}{4\pi},\qquad
 M=\lambda^{-2},\qquad u=u_E=M(B_\lambda-|E|).
\end{equation}
Thus \(u>0\) points inward and the free edge is at \(u=c_\lambda\).
We fix the additive constant by \eqref{eq:shift}. Changing
\(B_\lambda\) by a constant times \(\lambda^2\) translates both
limiting profiles.

Let \(A\) be nearest-neighbor adjacency on \(\Lambda=\Z^2\) or on
\(\mathbb T_l=(\Z/l\Z)^2\). We take
\begin{equation}\label{eq:model}
 (H\psi)(x)=\sum_{|e|_1=1}\psi(x+e)+t_x\psi(x),\qquad
 t_x=\lambda V_x,\quad V_x\ \text{independent }N(0,1),\quad M=\lambda^{-2}.
\end{equation}
We study the weak disorder limit \(M\to\infty\).

Write \(d_\infty\) for max distance, using the least periodic distance
on the torus. For a unit vector put
\begin{equation}\label{eq:radius}
 r(\psi)=\min\left\{m\in\Z_{\ge0}:\ 
       \max_{z\in\Lambda}\sum_{x:\,d_\infty(x,z)\le m}|\psi(x)|^2
          \ge\tfrac12\right\}.
\end{equation}
The definition imposes no condition on the position of a maximum of \(|\psi|\).
In particular, an estimate on exponential decay with an uncontrolled
multiplicative constant would leave the size of this ball undetermined.

\subsection{Counting states}\label{sec:intro}
For a Borel set \(J\) and a translation-invariant condition \(F\) on the state, define
\begin{equation}\label{eq:intensity}
 \nu_F(J)=\E\sum_{v\in J}|\psi_v(0)|^2\ind_F(\psi_v),
 \qquad \nu(J)=\E\langle e_0,\ind_J(H)e_0\rangle .
\end{equation}
On the plane \(\nu\) is precisely the density of states measure
\(\nu_\lambda\) discussed in Section~\ref{intro}, by
\cite[(5.9) and Theorem~5.22]{Kirsch2007}.
The sum runs over normalized eigenstates. We prove simplicity and
pure point spectrum on the part of the band in question. The definition
of the denominator includes the entire spectral projection from the
outset. On a torus translation invariance gives \(\nu_F(J)=l^{-2}\E n_J(F)\),
where \(n_J(F)\) counts the indicated states. Denote the unrestricted
count by \(n_J\). The symbol \(\mathcal R_J(F)\) will stand for
\begin{equation}\label{eq:counts}
 \frac{\nu_F(J)}{\nu(J)}
 \qquad\text{or, on a torus, also}\qquad
 \E\left[\frac{n_J(F)}{n_J}\ \middle|\ n_J>0\right].
\end{equation}
The two quantities weight the realizations differently. The distinction
is important when \(J\) is much shorter than a typical eigenvalue spacing.

For a bounded mark we use the same notation with the mark in place
of its indicator. The first convention is sampling in intensity.
It allows any Borel set of positive Lebesgue measure. The second
is the conditional sample mean and is used for intervals of positive
length. Throughout, a statement for both conventions has these
respective window hypotheses. On the plane one may equivalently send the mass of each state to
the first maximizer of its modulus in lexicographic order and count
the resulting centers at the origin, by stationarity and Tonelli.

Fix one sign. Write \(J_\pm(I)=\{\pm(B_\lambda-\lambda^2v):v\in I\}\)
on that energy branch. In formulas with a scaled set \(I\) we write
\(\nu_F(I)\) and \(\mathcal R_I(F)\) for their values on \(J_\pm(I)\).
In particular the physical width is \(\lambda^2|I|\).
We use \(v\) as the running value of \(u\) in such integrals.

\subsection{The three scales}
Let \(Q\) be the positive radial ground state of
\(-\Delta Q+Q=Q^3\) on \(\R^2\), \(q=Q/\|Q\|_2\), and \(r_\square\)
the half-mass radius of \(q\) in the continuous max metric.

\begin{theorem}[Localization across the band edges]\label{th:scales}
There are absolute \(d_0\in(0,1)\), \(u_0>1\), \(0<c<C\) and \(B>0\).
The following statements hold at both edges in the plane and on
the indicated tori, for sufficiently small \(\lambda>0\).

\smallskip\noindent\textup{(i) Inner region.}
Let \(u_0\le u\le c_\lambda+Md_0\) and
\(I\subset[u-1,u+1]\cap(-\infty,c_\lambda+Md_0]\).
For \(l\lambda\ge e^{B(1+u)}\) on tori, in both conventions of
\eqref{eq:counts},
\begin{equation}\label{eq:B}
 \boxed{\begin{aligned}
 \mathcal R_I\{\lambda r<e^{cu}\}&\le e^{-cu},\\
 \mathcal R_I\{\lambda r>e^{Cu}\}&\le \exp\{-\exp(cu)\}.
 \end{aligned}}
\end{equation}
The second estimate alone holds on all tori.

\smallskip\noindent\textup{(ii) Transition.}
For each \(U<\infty\), \(\epsilon>0\), there are
\(0<b_\epsilon<B_\epsilon<\infty\), depending also on \(U\), such that
for \(I\subset[-U,U]\), in both conventions, for sufficiently small
\(\lambda\) and sufficiently large \(l\lambda\) on tori,
\begin{equation}\label{eq:A}
 \mathcal R_I\{\lambda r\notin[b_\epsilon,B_\epsilon]\}\le\epsilon .
\end{equation}

\smallskip\noindent\textup{(iii) Outer region.}
Let \(s\to\infty\), \(h=\lambda\sqrt{s}\to0\), and \(lh\to\infty\)
on tori. For \(v=-s(1+o(1))\) uniformly on \(I\),
in the intensity convention,
\begin{equation}\label{eq:outside}
 \frac{\nu_{\{|hr-r_\square|>\epsilon\}}(I)}{\nu(I)}
       \le e^{-c_\epsilon s}\qquad(\epsilon>0).
\end{equation}
In the plane the spectral restriction to \(|E|\ge 4-d_0\) is almost
surely pure point with simple eigenvalues and exponentially decaying
eigenfunctions.
\end{theorem}

For clarity, along sequences in (i) with \(u\to\infty\), the two
bounds state that \(cu\le\log(\lambda r)\le Cu\) with probability
tending to one. In (ii), \(\lambda r\) and its reciprocal are tight,
with \(1/0=\infty\). In (iii), \(\lambda\sqrt{|u|}\,r\) converges in
probability to \(r_\square\) under intensity sampling.
We state the tails in terms of radii to allow \(r=0\). In particular
there is no change of formula at the free edge, even on a window
straddling it. At \(u=0\) the relevant assertion is a limiting law.
The full support below precludes confinement to any single compact
subinterval of \((0,\infty)\) with probability tending to one.

\subsection{The limiting laws}
Write \(\kappa_{\rm GN}\) for the sharp constant in
\(\|f\|_4^4\le\kappa_{\rm GN}\|f\|_2^2\|\nabla f\|_2^2\) on \(\R^2\).
\begin{theorem}[The radius distribution]\label{th:law}
There is a weakly continuous family of probability laws \(\mathcal P_v\) on \((0,\infty)\). Each gives positive mass to every nonempty open subinterval of \((0,\infty)\). Put \(L=\lambda^{-1}\) on the plane and \(L=\min(\lambda^{-1},l\lambda)\) on a torus. For some \(b_0,\eta>0\), for \(L\) sufficiently large, \(I\subset[-b_0\log L,b_0\log L]\), and \(\phi:[0,\infty)\to\R\) with \(\|\phi\|_\infty,{\rm Lip}(\phi)\le1\),
\begin{equation}
 \left|\frac{\nu_{\phi(\lambda r)}(I)}{\nu(I)}
     -\frac{\int_I\rho(v)\,\mathcal P_v(\phi)\,dv}{\int_I\rho(v)\,dv}\right|
                 \le L^{-\eta}. \label{eq:C}
\end{equation}
For intervals of length at most two the same estimate holds for the conditional sample mean, with possibly smaller constants \(b_0,\eta\). Here \(\rho\) is the function below. The probability law at \(v=0\) describes the half-mass radius at the shifted energy. As \(s\to\infty\), the law of \(\sqrt s\,r_*\) for \(r_*\sim\mathcal P_{-s}\) converges to the unit mass at \(r_\square\) of Theorem~\ref{th:scales}. On the inner side \(\mathcal P_v([e^{cv},e^{Cv}])\ge1-e^{-cv}\) for large \(v\).
\end{theorem}

\begin{theorem}[Density profile]\label{th:density}
On the plane, \(\lambda^{-2}\nu(dv)\) converges vaguely to \(\rho(v)\,dv\), where
\begin{equation}
 \rho(v)=a\,\Pr\{Z-Y\le v\},\qquad
 \rho(v)=a-a^2/v+o(v^{-1})\quad(v\to+\infty). \label{eq:D}
\end{equation}
Here \(Z,Y\) are independent. The transform of \(Z\) is \(\mathbb E e^{-tZ}=e^{at\log t}\) for \(t>0\), and \(Y\) is the weak limit of the centered walk-bridge integral in \secref{density}. The function \(\rho\) is strictly increasing and real analytic. The density on the original physical energy axis satisfies, for a continuous version,
\begin{equation}
 \rho_\lambda\big(\pm(B_\lambda-\lambda^2 v)\big)
   =\rho(v)(1+O(L^{-\eta}))\qquad (|v|\le b_0\log L).
       \label{eq:E}
\end{equation}
This includes the stated tori. In particular the correction in \eqref{eq:D} applies to the physical density for \(1\ll v=o(\log L)\). At the outer end \(s^{-1}\log\rho(-s)\to-2/\kappa_{\rm GN}\), with the Gagliardo--Nirenberg constant defined above.
\end{theorem}

\subsection{Consequences on the free band}
We first give the inward bounds in physical units.
For \(v\in[-4,4]\) let
\[
 d_v=4-|v|,\qquad K_v=Md_v+\log M,\qquad
 u_v=Md_v+\frac{\log M}{4\pi}.
\]
For a fixed energy \(E\) use \(K=K_E,\ u=u_E,\ d=d_E\).

\begin{corollary}[Inward band edges]\label{th:edge}
There exist \(0<d_0<1\), \(B>0\), \(0<c_-<C_+\) and \(c_1>0\)
such that for all sufficiently large \(M\) the following holds.
Let \(0\le d_E\le d_0\) and take \emph{any} interval of positive length
\begin{equation}\label{eq:inward}
 J\subset [E-M^{-1},E+M^{-1}]\cap\{v:0\le d_v\le d_0\}.
\end{equation}
On the plane and on every periodic square of side \(l\ge e^{BK}\),
the ratios in \eqref{eq:counts} are well defined and satisfy, in
each applicable convention,
\begin{equation}\label{eq:edge}
 \boxed{\displaystyle
 \mathcal R_J\{r<e^{c_-K}\}\le e^{-c_1K},\qquad
 \mathcal R_J\{r>e^{C_+K}\}\le \exp\{-\exp(c_1K)\}.}
\end{equation}
The upper tail alone holds on every torus of side \(l\ge5\sqrt M\).
On the plane the spectral projection onto the inward edge region is
almost surely pure point, with simple eigenvalues.
\end{corollary}

For \(E=\pm4\) the window is one-sided. In this case the two radius
thresholds are powers of \(M\) and the theorem does not identify a
particular power. If \(Md/\log M\to\infty\), the logarithm of the
radius has order \(Md\). The same constants cover the transition
between these regimes.

\begin{proof}
On the free band \(u_E\le K_E\le4\pi u_E\) and
\(\log(1/\lambda)\le2\pi u_E\). Thus the two inclusions of exceptional
sets follow from \eqref{eq:B} by taking \(c_-\) small and \(C_+\)
large. Increasing \(B\) covers the factor \(1/\lambda\) in the side.
\end{proof}
\subsection{The whole closed band}

For the comparison with \cite[Theorem~1]{bulk} recall the density scale
\[
 h_b(E)=1+\log_+\frac{1}{|E|+M^{-1}},\qquad
 \log_+ x=\max\{\log x,0\}.
\]
Define
\begin{equation}\label{eq:fullscale}
 \mathcal L(E)=\frac{M(4-|E|)+\log M}{h_b(E)},\qquad
 I(E)=\left[E-\frac{h_b(E)}M,E+\frac{h_b(E)}M\right]\cap[-4,4].
\end{equation}

\begin{corollary}[Uniform scale on the closed free band]\label{cor:band}
There are positive constants \(b,B,c,C\), \(c<C\), such that uniformly
for every \(E\in[-4,4]\) and all sufficiently large \(M\), on the plane
and on all tori of side \(l\ge e^{B\mathcal L(E)}\),
\begin{equation}\label{eq:band}
 \boxed{\begin{aligned}
  \mathcal R_{I(E)}\{r<e^{c\mathcal L(E)}\}
     &\le C e^{-b\mathcal L(E)},\\
  \mathcal R_{I(E)}\{r>e^{C\mathcal L(E)}\}
     &\le C\exp\{-\exp(b\mathcal L(E))\}.
 \end{aligned}}
\end{equation}
The estimates hold for both conventions in \eqref{eq:counts} whenever
applicable. On the plane the spectral projection onto \([-4,4]\) is
almost surely pure point.
\end{corollary}

\begin{proof}
If \(d_E\le d_0/2\), then \(h_b(E)=1\) and \(I(E)\) satisfies
\eqref{eq:inward} for large \(M\). Apply Corollary~\ref{th:edge}.
For \(d_E\ge d_0/2\) apply \cite[Theorem~1, pp.~4--5]{bulk} with
the \emph{fixed} margin \(\kappa=d_0/2\) and \(a=1\). There is no
clipping of the window. On this range \(\mathcal L(E)\asymp M/h_b(E)\).
For \(v\in I(E)\), the ratio of \(|v|+M^{-1}\) to \(|E|+M^{-1}\)
and its reciprocal are both at most \(1+h_b(E)\). Consequently
\[
 |h_b(v)-h_b(E)|\le\log(1+h_b(E)),\qquad h_b(v)\asymp h_b(E).
\]
Thus by decreasing \(c\) and increasing \(C\), the two events in
\eqref{eq:band} are contained in the corresponding events with
state-dependent thresholds in the bulk theorem. The same comparison
allows a single fixed \(B\), since the bulk result accepts any fixed
positive volume exponent. On the plane the mass identity in that
theorem identifies its counts with \eqref{eq:intensity}. The pure
point assertions cover the union of the two ranges.

On the torus the bulk theorem also controls the expectation of the
fraction extended by zero to \(n_{I(E)}=0\). Writing \(n=n_{I(E)}\),
its density estimate gives
\[
 \Prob(n>0)\ge l^{-2}\E n\gtrsim h_b(E)^2/M.
\]
Dividing by this probability gives the conditional convention. The
loss is absorbed in both tails since \(M/h_b(E)\ge M/(1+\log M)\).
This proves \eqref{eq:band}.
\end{proof}

At zero the logarithmic scale is \(M/\log M\), at fixed interior
energies away from zero it is \(M\), and at the endpoints it is
\(\log M\). Corollary~\ref{cor:band} uses the particular window
\(I(E)\). The stronger subinterval statement in Corollary~\ref{th:edge}
holds on the entire inward edge strip.

\subsection{Exterior profiles and spatial decay}\label{sec:main}
In the exterior statements \(I\) is in \emph{physical} energy.
Use \(v=|E|\) and \(d=v-B_\lambda=-\lambda^2u_E\) locally.
All statements about typical exterior states use intensity sampling.
\begin{theorem}[Rare states in arbitrary windows]\label{main:rare}
Let $\lambda\downarrow0$, $s\to\infty$, $h=\lambda\sqrt s\to0$ and
$lh\to\infty$ on tori, or work on the plane. For any positive-measure
Borel sets $I$ with $v=B_\lambda+h^2(1+o(1))$ uniformly on $I$,
\begin{align}
 \frac{1}{s}\log\frac{\nu(I)}{|I|}&\longrightarrow-\frac{2}{\kappa_{\rm GN}},
 \label{main:rate}\\
 \nu_{\{|hr-r_\square|>\epsilon\}}(I)&\le e^{-c_\epsilon s}\nu(I)
 \qquad (\epsilon>0). \label{main:rad}
\end{align}
More precisely the step interpolation of the state on mesh $h$,
of height $\psi(x)/h$ on the mesh cell at $hx$, approaches $q$
in $L^2$ up to translations and a constant phase, with a relative
exceptional intensity at most $e^{-c_\epsilon s}$ at each fixed
positive tolerance $\epsilon$. At the lower edge remove the alternating
sign in local coordinates. The estimates at any fixed accuracy hold
throughout a sufficiently small fixed neighborhood of $d/h^2=1$,
including on all of its Borel subsets.
\end{theorem}

For example, taking $v=4+\alpha\lambda^2\log(1/\lambda)$ with fixed
$\alpha>1/(2\pi)$ gives a typical radius asymptotic to
$r_\square/(\lambda\sqrt{(\alpha-1/(2\pi))\log(1/\lambda)})$ in the
sense of \eqref{main:rad}. The shift affects the leading answer.

\begin{theorem}[Fixed and increasing exterior energies]\label{main:lattice}
If $v\to 4+\delta$ uniformly on a window $I$ of positive measure, $\delta>0$ fixed,
$\lambda\to0$ and $l\to\infty$ or on the plane, then
\[
 \lambda^2\log\frac{\nu(I)}{|I|}\longrightarrow-I_1(\delta),\qquad
 I_1(\delta)=\inf_{\|f\|_{\ell^2}=1}
 \frac{(\delta+\langle f,(4-A)f\rangle)^2}{2\sum_x|f(x)|^4}.
\]
The states concentrate in $\ell^2$ near the lattice minimizers modulo
translations (removing the alternating sign in a translated lift at the lower edge) with relative exceptions $e^{-c_\epsilon/\lambda^2}$.
In particular the radius stays bounded with this accuracy.
For $v$ sufficiently large the typical radius is exactly zero, uniformly for $l\ge500$ and on the plane.
As $v\to\infty$ the density $\rho_\lambda=d\nu/dE$ satisfies
$\log\rho_\lambda(E)=-(1+o(1))v^2/(2\lambda^2)$ almost everywhere, uniformly
for sufficiently small $\lambda$. See Section~\ref{sec:veryhigh}.
\end{theorem}

\begin{theorem}[Exponential decay]\label{main:decay}
For every fixed $\tau_0>0$ there are $c,C>0$ and $s_0<\infty$ such that,
whenever $s\ge s_0$, $h=\lambda\sqrt s\le1$ and $d\ge\tau_0 h^2$,
on every torus at every deterministic real energy,
\[
 \E |(H-E)^{-1}_{xy}|^{1/2}\le C\lambda^{-1/2}e^{-ch\,\dist_\infty(x,y)} .
\]
The block spectral measure estimate \eqref{fmm:corr} holds on the plane
and on tori with $l\ge500\lceil1/h\rceil$. On the plane the spectral
type here is almost surely pure point with simple eigenvalues and
exponentially decaying eigenfunctions.
With $\lambda^2s_0(1)\le1$, on either space, for all Borel $I$
in $d\ge s_0(1)\lambda^2$,
\begin{equation}\label{main:variation}
 \E\sup_{t\in\R}|\langle\delta_y,e^{-itH}\one_I(H)\delta_x\rangle|
 \le \E|\mu_{yx}|(I)
 \le \frac C\lambda\int_I e^{-c\min(1,\sqrt d)\,\dist_\infty(x,y)}\,dE ,
\end{equation}
where $\mu_{yx}(I)=\langle\delta_y,\one_I(H)\delta_x\rangle$
and bars on a measure denote its total variation.
\end{theorem}

The estimates give a consequence for the entire unbounded spectrum.
We include it to distinguish control of spectral measures from the
two tails of a typical radius.

\begin{corollary}[Whole-axis localization]\label{cor:global}
For all sufficiently small \(\lambda>0\), on the plane and on every torus,
\[
 \E|\mu_{yx}|(\R)\le C\exp\{-c e^{-CM}d_\infty(x,y)\}.
\]
Almost surely on the plane the spectrum is \(\R\), the spectral
measures are pure point, the eigenvalues are simple and every
eigenfunction decays exponentially.
\end{corollary}
The proof in \secref{assembly} uses only the spatial estimates and
the companion bulk theorem. No lower bound on the radius is needed.

\paragraph{More precise counts.}
At \(4\le |E|< B_\lambda\) with \(u\to\infty\),
Theorem~\ref{tube:thm} gives estimates in arbitrarily short windows
already for \(l\lambda\ge4\sqrt u\). For \(l\ge\lambda^{-3}\)
and on the plane, Theorem~\ref{pow:main} also controls the average
density in intervals at bounded scaled distance from \(u\).
Write \(w\) for their scaled width and
\(w_0=((1+\log u)/u)^{1/4}\). The average density is bounded above
and below by positive constants when \(w\ge C_B w_0\), and tends to
\(1/(4\pi)\) when \(w/w_0\to\infty\). This includes windows crossing
the free edge.
\par
\subsection{Proof strategy}\label{scope}
\paragraph{The shift of the energy argument.}
Near its maximum the free symbol is \(4-|p|^2+O(|p|^4)\).
The Gaussian evolution begins at a complex energy. For the constant
solution at the positive edge, let
\(F(z)=\int_{[-\pi,\pi]^2}(2\cos p_1+2\cos p_2-z)^{-1}\,dp/(2\pi)^2\).
With \(d=4-E\ge0\), \(u=Md+c_\lambda\) and \(m=F(E+\gamma m)\), at the starting variance
\(\gamma=M^{-1}(1+O(e^{-T}))\) with \(T=c_*u\) or \(T=32u^{.9}\),
the free calculation in
Section~\ref{sub:warm-2} gives
\[
 \Im m\asymp1,\qquad
 \Re m=\frac{1}{4\pi}\log\frac{u}{M}+O(1),\qquad
 4-\Re(E+\gamma m)=\frac{u+O(1+\log u)}{M}.
\]
The coefficient comes from the density of \(|p|^2\) at zero
in two dimensions. Ito and Jensen~\cite[Theorem~2.4]{ItoJensen}
use the operator \(4I-A\). In their notation \(F(z)=-G(4-z,0)\). The leading term of the
expansion at the origin gives
\(\Re F(z)=(4\pi)^{-1}\log|4-z|+O(1)\) as \(z\to4\) in the
upper half-plane. The evaluation
at the self-consistent argument and the uniform finite-square
estimates are given in Section~\ref{sub:warm-2}. The shell has radius of order \(\sqrt{u/M}\)
even at \(E=4\). In particular the ratio of its squared radius to
the imaginary width is of order \(u\). When the lattice is changed,
the corresponding shift in the energy argument must appear also in
the random equation. In Section~\ref{sec:warm-lift} it is supplied
by the mean of a quadratic term in the Gaussian block sums.

\paragraph{Changing the mesh.}
The energy on the lattice of spacing \(h\) and disorder strength \(h\) is
\[
        E_h=4+h^2\left(\frac{\log(1/h)}{2\pi}-u\right).
\]
Changing the spacing and disorder together and keeping \(u\) fixed moves an energy between different locations relative to \(4\). For instance \(h\simeq e^{-u}\) puts a large positive \(u\) inside the free band. On a finite square the logarithm in this identity cancels a deterministic divergence of the quadratic form. The point Green function still has a logarithmic singularity. We remove it separately in \secref{point-bridge} and estimate its effect on spatial displacement by a relative bound.

For \(u\) bounded one such change cannot start an inward large-parameter argument. Instead use a large auxiliary parameter \(k\), a grid of spacing close to \(e^{-Ak}\), and a mark probability and strength \(e^{-k^{.9}}\). On a square of side close to \(\exp(k^{.91})\) compare to a coarser resolution at \(t=k^{.95}\). One introduces a second family of marks there. Closing only that family recovers the coarsened law exactly in distribution after its final real changes. The initial displacement then satisfies a recursion with summable errors. The iteration stops at a bounded parameter. For large \(u\) one can use a single change to the inward mesh, with different probabilities for the two marks.

\paragraph{A common lower bound.}
To rule out small radii we need the original Gaussian law at a time
linear in \(u\). The number of sites of the physical lattice in a
unit square may be too large for this argument. On a strip about
\(u_*\) we work at spacing
\[
 a_0=\max\{\lambda,\lceil e^{Jc_*u_*}\rceil^{-1}\}.
\]
At the first choice the comparison is the identity. At the second
choice the energy has moved strictly inside the free band while \(u\)
has stayed fixed. The logarithm of the site count can now include a
term of order \(2Jc_*u\). We keep this cost throughout the evolution
and choose \(c_*\) last. A comparison of two real inverses then gives
the same test in scaled squares in both cases. This order allows a
single argument for the excess logarithm even when \(u=o(\log M)\).

\paragraph{The upper bound inside the free band.}
To exclude large radii we prove decay of a fractional moment of the
Green function at real energy. Finite-volume criteria for such decay
go back to Aizenman, Schenker, Friedrich and Hundertmark~\cite{ASFH}.
Our task is to make transmission across a single annulus sufficiently
small at a radius whose logarithm is \(O(K)\). We follow the
scattering approach of~\cite{OpenAI,Barez} and the quantitative
argument of~\cite[\S\S~36--46]{bulk}. We stop the Gaussian evolution
earlier than for the lower tail and introduce a dilute set of
absorbing sites. We estimate the redistribution of current as these
sites are removed. The initial displacement, the law of the marked
sites and the cost of returning to the Gaussian law must all be
controlled on the edge scale.

\paragraph{The two lattices.}
For related work on spatial resolvent profiles and stochastic
evolution in random band matrices see~\cite{EKYY,DY,YY,DYYY}.
Exponential lower bounds for two-dimensional random band matrices
are studied in~\cite{LY}. In the present model the noise is diagonal,
with just one real random variable per site. We use the implicit
diagonal field of~\cite[\S\S~4--5]{bulk}. Near the edge it is
important to distinguish two sources of large volume. First, with
\(h^2=u/M\) a lattice step has length \(h\) in coordinates adapted to
the free wavelength. An argument that counts the sites of a fixed
region in these coordinates can lose as much as \(\exp(O(u))\).
At the end of the initial preparation we couple the two lattices
by retaining one normalized Gaussian sum in each square of a common
partition. From then on all increments are on the physical lattice.
At the finer resolution a return to the same site has a deterministic
real part that must be included in the comparison. Second, even in
the coarse description the number of regions in the final square
is exponential. A test with a polynomial failure probability is
therefore used to accept or reject a local proposal. Only after this
selection do we ask for simultaneous control. We keep the corrections
that implement selection as part of the evolving matrix, and remove
them in groups before the final observation.

The lower bound requires a separate treatment of the last groups.
A bound on each column of the response to a perturbation would
accumulate too large a loss. We instead estimate the change of
volume of a family of columns, centering its logarithmic growth.
For the upper bound the difficulty is different. At a marked site
we need independent scalar averaging on a scale that may exceed the
standard deviation of a single potential. We implement the shift
by a change of variables inside a small square and compare its
exterior response with that of a point perturbation.

\paragraph{Exterior states.}
After eliminating the exterior of a square, we tune a single Gaussian
coordinate to produce a level at the prescribed energy. The cost of
this shift gives a lower bound on the density. The local quadratic
form controls the matching upper bound. Two rare regions in one state
are excluded by independence at moderate distances and a block
correlator at large distances. The proof of the correlator uses
fractional moments~\cite{AM,ASFH,AENSS}. We use the same spectral
averaging and spatial comparison for the transition region, with a
different estimate on a single annulus.

\subsection{Dependence of the arguments}
The following table separates the estimates needed before
normalizing from the passage to a sample mean. In particular the
upper bound on the inner side can be proved without solving the
linear time problem.
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.44\linewidth}p{.195\linewidth}@{}}
\toprule
Conclusion & Principal inputs & Final step\\
\midrule
Inner upper tail & \eqref{eq:upper} inside the free band, \secref{growing} outside, and \eqref{disp:two-cuts:4} & \eqref{eq:commonupper}\\[2pt]
Inner lower tail & \eqref{eq:lower} at \eqref{eq:hybridmesh}, \eqref{disp:proxy:2} when the meshes differ & \eqref{disp:lower:5}, \eqref{disp:lower:7}\\[2pt]
Bounded \(u\) & Local core estimate \eqref{pt:smallcores}, recursion \eqref{disp:recursion:5} & \secref{ss:last-scale:5}, \secref{unified-test}\\[2pt]
Exterior profile & Local form, scalar averaging, block decay & \secref{pt:profile}, \secref{sec:plane}\\[2pt]
Distribution of \(\lambda r\) & Comparison of volume and mesh, inversion of the concentration curve & \secref{ss:limit:6}, \secref{support}\\[2pt]
Conditional fraction & Two periods, local pair bound, comparison of counts & \secref{ss:conditional:3}, \secref{ss:conditional:5}\\
\bottomrule
\end{tabular}
\end{center}
The heat calculation in \secref{density} uses only the local bounds
and the comparison of meshes. The proof of convergence of the
radius laws uses the cutoff calculation in \secref{ss:lower:2}.
The full linear time estimate \eqref{eq:lower} enters the inner
lower tail, its counterpart for the limiting law and the lower
density used for conditional counts. The upper tail and
Corollary~\ref{cor:global} are independent of it.

We invoke the main theorem of the companion paper only at a fixed
margin. Two distinctions matter when we use individual estimates
from it down to \(d=0\).

\paragraph{The physical lattice.}
In the coordinates with lattice spacing \(h=\sqrt{u/M}\), a unit
square contains about \(M/u\) sites. At \(d=0\) this number is
\(e^{4\pi u}/u\). In particular, summing a failure probability of
order \(u^{-D}\) over the sites of even one such square would fail
for every fixed \(D\). The spatial estimates of
\cite[\S\S~6--7]{bulk} are used with the number of cells and the
number of sites per cell kept separate. Section~\ref{sec:continuation}
gives the stopped estimates in this normalization.

\paragraph{Coupling the two lattices.}
The comparison in Lemma~\ref{lem:warm-lift} is made at
\(s_w=60\log u\), before any local proposal is selected. On the
comparison lattice the inverse spacing is at most \(2u^{2B}\)
for a fixed \(B\). A large fixed power in a probability estimate
now suffices for a single proposal. The sequential assignment of
\cite[\S~27.3, (27.9)--(27.10)]{bulk} is applied to the shared
Gaussian coordinates. Section~\ref{sec:common-path} separates the
event common to the perturbations from the continuation estimate
for each fixed perturbation in \eqref{eq:G95}.

Parts~\ref{part:1}--\ref{part:3} construct the Gaussian evolution.
The main bounds for a single time interval are
Propositions~\ref{pr:continuation} and \ref{pr:sources}.
Proposition~\ref{pr:warm} starts the evolution on a periodic square
of polynomial size. In Proposition~\ref{pr:common} we pass to the
physical lattice and allow a perturbation measurable at an
intermediate time. Part~\ref{part:4} proves the change of variables
used in both tails.

The first two rows below give the end times of the two Gaussian
evolutions. The removal process in the last row starts at time zero
with the scattering matrix obtained at the end of the second row.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Estimate & End time & Conclusion\\
\midrule
Lower tail, Gaussian evolution & \(c_*u\) & Part~\ref{part:5}, \eqref{eq:lower}\\
Upper tail, Gaussian evolution & \(32u^{.9}\) & Parts~\ref{part:6}--\ref{part:7}, \eqref{eq:A5}\\
Upper tail, removal of absorbers & \(C_TK\) & Part~\ref{part:8}, \eqref{eq:finish}\\
\bottomrule
\end{tabular}
\end{center}
In the first row we need to remove all auxiliary changes on the
original probability space. Section~\ref{sec:joint} gives the
order of decisions and estimates. In the second row the evolution
takes place on a smaller torus. Section~\ref{sec:route-five} compares
the initial current on the two tori. In the third row the estimate
on displacement leads to a contraction across successive annuli.
Section~\ref{sec:gaussian} returns to the product Gaussian law and
proves \eqref{eq:upper}.

\paragraph{Local notation.}
We restore the physical energy at the start of each argument.
In the exterior proofs \(d=|E|-B_\lambda\), in the inward
Gaussian evolution \(d=4-|E|\), and in the comparison of lattices
we use \(u\) of \eqref{eq:shift}. Scaled lengths are always specified
by the mesh. Individual estimates from the companion paper are cited at the point of use.
\par
\clearpage
\phantomsection\label{toc}\pdfbookmark[1]{Contents}{contents}
\begingroup
\small\setlength{\parskip}{0pt}\setlength{\baselineskip}{10.4pt}
\makeatletter
\renewcommand*\l@part[2]{\par\addvspace{.62em}\noindent
  \begingroup\bfseries\color{navy}#1\nobreak\hfill\nobreak\makebox[2em][r]{#2}\par\endgroup\nobreak}
\renewcommand*\l@section[2]{\par\addvspace{.05em}\noindent
 \begingroup\bfseries\setlength{\@tempdima}{1.85em}%
 \leftskip=\@tempdima\rightskip=2em\parfillskip=-\rightskip
 \hskip-\leftskip #1\nobreak\hfill\nobreak\makebox[2em][r]{#2}\par\endgroup}
\makeatother
\tableofcontents
\endgroup
\par\medskip
\clearpage
\edgepart{The local form and exterior states}\label{part:outer}

In this part take \(v=|E|\), \(d=v-B_\lambda\), and
\(c_\lambda=(2\pi)^{-1}\log(1/\lambda)\).
Windows use physical units. We prove Theorems~\ref{main:rare},
\ref{main:lattice} and \ref{main:decay}, and the local lower quantile
needed in \eqref{eq:A}. The local estimates will also be used with
a spectral parameter of the opposite sign.
\section{The local quadratic form at the shifted edge}\label{ext:2}\label{gauge:section}

We derive two estimates on a Dirichlet square. The first compares the
random quadratic form to a free kinetic energy after multiplying each
test function by a positive weight. The second controls the form even on the exceptional event. We work at
\[
 0<\lambda\le 1,\qquad s\ge1,\qquad h=\lambda\sqrt{s}\le1,\qquad
 L=\lceil h^{-1}\rceil,\qquad c_\lambda=\frac{\log(1/\lambda)}{2\pi}.
\]
Put
\begin{equation}\label{gauge:units}
 K_h=h^{-2}(4+\lambda^2c_\lambda-H),\qquad
 d_h(v)=h^{-2}\sum_{\{x,y\}}|v_x-v_y|^2 .
\end{equation}
The sum counts each unoriented nearest-neighbor edge once. Tests on a
Dirichlet set are extended by zero. Norms on the lattice use counting
measure unless specified otherwise. The estimates hold on embedded
squares of a torus by equality in law with the corresponding plane
restrictions. They include $h=1$, where $s=\lambda^{-2}$ and
$\lambda^2c_\lambda\to0$ as $\lambda\to0$.

\begin{proposition}[Local form comparison]\label{gauge:form}
Fix $a_0\ge1$ and let $D$ be a square of side at most $a_0 L$.
For every $0<\epsilon<1$, with probability at least
$1-C_{\epsilon,a_0}\exp(-c_{\epsilon,a_0}s)$ there is a real $Y$ on
$D$ with $\|Y\|_\infty\le\epsilon$ such that
\begin{equation}\label{gauge:close}
 \left|\langle e^Yv,K_h e^Yv\rangle-d_h(v)\right|
 \le\epsilon\left(d_h(v)+\|v\|_2^2\right)
\end{equation}
simultaneously for all complex $v$ supported in $D$.
On unrestricted samples one can choose a real $Y$ and a variable
$W\ge e^{2\|Y\|_\infty}$ with
\begin{equation}\label{gauge:moment-form}
 \langle e^Yv,K_h e^Yv\rangle\ge W^{-1}d_h(v)-W\|v\|_2^2,\qquad
 \E W^m\le C_{m,a_0}\quad (1\le m<\infty).
\end{equation}
For the same choice of $Y,W$ one also has
\[
 |\langle e^Yv,K_h e^Yv\rangle|\le W(d_h(v)+\|v\|_2^2).
\]
The moment bound is uniform down to $s=1$.
\end{proposition}

\subsection{Cancellation of the logarithmic shift}\label{ext:2.1}

Surround $D$ by an auxiliary periodic square of side $N\ge8$ with at
least one empty layer of test sites on each side and
$1\le hN\le C_{a_0}$. Add independent standard Gaussians on its unused
sites. The forms of tests on $D$ are unchanged. For calculations on this
square use the probability measure $m_N=N^{-2}\sum_x\delta_x$. Define
\[
 L_N=N^2(4-A),\qquad \xi=NV,\qquad X=(1+L_N)^{-1}\xi,\qquad
 \sigma=\lambda N,\qquad Y=\sigma X .
\]
In the characters $\exp(2\pi i k\cdot x/N)$ the symbol of $L_N$ and
the variance of the noise are
\[
 \rho(k)=4N^2\sum_{j=1}^2\sin^2(\pi k_j/N)\asymp |k|^2,\qquad
 \E|\widehat\xi(k)|^2=1 .
\]
Frequencies use representatives of least absolute coordinate values,
and differences of frequencies are taken modulo $N$.

The positive weight $e^Y$ cancels the linear potential. Its quadratic
correction has mean
\begin{equation}\label{gauge:counter}
 Q_x=\tfrac12\sum_{y\sim x}N^2(X_y-X_x)^2,\qquad
 c_N=\E Q_x=\sum_k\frac{\rho(k)}{(1+\rho(k))^2}
      =\frac{\log N}{2\pi}+O(1).
\end{equation}
Indeed the sum follows by Parseval and translation invariance. For
$k\ne0$, expanding the sine with a bounded fourth-order error in its
square gives
\[
 \frac{\rho(k)}{(1+\rho(k))^2}
 =\frac1{4\pi^2|k|^2}+O(|k|^{-4}+N^{-2}).
\]
Integration over unit cells away from the origin costs a summable
$O(|k|^{-3})$ error. Replacing the frequency square by an inscribed
disk changes the integral by $O(1)$. In particular,
\begin{equation}\label{gauge:offset}
 \frac{|c_N-c_\lambda|}{s}
 \le\frac{C_{a_0}+(4\pi)^{-1}\log s}{s}.
\end{equation}

Set $Z=Q-c_N$ and $u=e^Yv$. On each edge subtract
$e^{Y_x+Y_y}|v_x-v_y|^2$ from $|u_x-u_y|^2$. The resulting coefficient
of $|u_x|^2$ is $1-e^{Y_y-Y_x}$. In the sum over neighbors, after
multiplication by $N^2$, the linear part is $L_NY=\sigma\xi-Y$, and
the quadratic part is $-\sigma^2Q_x$. This proves the exact identity
\begin{equation}\label{gauge:identity}
 \begin{aligned}
 \langle u,N^2(4+\lambda^2 c_N-H)u\rangle_{m_N}
 &=\sum_{\{x,y\}} e^{Y_x+Y_y}|v_x-v_y|^2\\
 &\quad-\int e^{2Y}|v|^2(Y+\sigma^2 Z+\mathcal R)\,dm_N,\\
 \mathcal R_x&=N^2\sum_{y\sim x}
 \left(e^{Y_y-Y_x}-1-(Y_y-Y_x)-\tfrac12(Y_y-Y_x)^2\right).
 \end{aligned}
\end{equation}
In particular the constant cancels against the squared norm of $u$
before we compare that norm with the squared norm of $v$.

\subsection{Bounds uniform in the mesh}\label{ext:2.2}

Use periodic distance divided by $N$ in the H\"older norm. The squared
$H^\alpha$ norm has Fourier weight $\langle k\rangle^{2\alpha}$ with
$\langle k\rangle=(1+|k|^2)^{1/2}$. Define
\[
 T=\|Y\|_{C^{3/4}},\qquad U=\sigma^2\|Z\|_{H^{-1/4}}.
\]
An edge increment of $Y$ has size at most $TN^{-3/4}$, so
\begin{equation}\label{gauge:taylor}
 \|\mathcal R\|_\infty\le C e^{CT} T^3 N^{-1/4}.
\end{equation}

\begin{lemma}\label{gauge:fields}
For $p\ge2$,
\begin{equation}\label{gauge:tails}
 (\E T^p)^{1/p}\le C\sigma\sqrt p,\qquad
 (\E U^p)^{1/p}\le C\sigma^2 p .
\end{equation}
\end{lemma}
\begin{proof}
The point variance of $X$ is bounded. At rescaled distance $r$ the
increment variance is at most
\[
 C\sum_k\langle k\rangle^{-4}\min(1,|k|^2r^2)
 \le Cr^2(1+|\log r|)\le C r^{7/4}.
\]
Take maximal $2^{-j}$-separated sets in the grid, starting at scale
one and ending with the full grid at mesh scale. At each scale consider
pairs of points within $10\cdot 2^{-j}$ in the same set or in successive
sets. There are $O(2^{2j})$ pairs by packing. The Gaussian tail and a
union bound give an $L^p$ bound
$C2^{-7j/8}\sqrt{p+j+1}$ on the largest increment over these pairs.
For two grid points at distance $r$, join their nearest representatives
at scale comparable to $r$ and sum the successive increments down to
the mesh at both ends. Thus the H\"older seminorm is bounded by a
constant times the sum of the scale maxima weighted by $2^{3j/4}$.
Adding one base value controls the supremum. Summation proves the
first bound.

Each directed gradient $N(X_{x\pm e_j}-X_x)$ has multiplier on $\xi$
bounded in modulus by $C\langle k\rangle^{-1}$. In the fourth Gaussian
moment, centering removes the pairing internal to each quadratic
factor. The two cross pairings give
\begin{equation}\label{gauge:wick}
 \E|\widehat Z(k)|^2
 \le C\sum_q\langle q\rangle^{-2}\langle k-q\rangle^{-2}
 \le C\frac{\log(2+|k|)}{\langle k\rangle^2}.
\end{equation}
For $k\ne0$, first sum where either distance is at most $|k|/2$.
Where both exceed this value and $|q|\le2|k|$, bound the summand by
$C|k|^{-4}$. In the remaining region both distances are comparable
to $|q|$ by the triangle inequality on the frequency torus. The bound
at zero follows by summability.

A centered real quadratic form in independent standard Gaussians is
distributed as $\sum_j b_j(g_j^2-1)$ by orthogonal diagonalization.
Its log moment generating function is at most $Ct^2\|b\|_2^2$ for
$|t|\le(4\|b\|_2)^{-1}$, by expanding
$-tb_j-\frac12\log(1-2tb_j)$. Integrating the resulting exponential
tail gives an $L^p$ norm at most $Cp$ times its $L^2$ norm. Apply this
to the real and imaginary parts in \eqref{gauge:wick}, then use
Minkowski's inequality in $L^{p/2}$ for the squared Sobolev norm.
The sum of the last bound in \eqref{gauge:wick} weighted by
$\langle k\rangle^{-1/2}$ is uniformly bounded.
\end{proof}

\begin{lemma}\label{gauge:product}
Uniformly on these periodic grids,
\begin{equation}\label{gauge:dual}
 \|e^{2Y}|v|^2\|_{H^{1/4}}\le C e^{CT}\|v\|_{H^{3/4}}^2 .
\end{equation}
\end{lemma}
\begin{proof}
The splitting in \eqref{gauge:wick} with exponents $3/2$ gives
\[
 \sum_q\langle q\rangle^{-3/2}\langle k-q\rangle^{-3/2}
 \le C\langle k\rangle^{-1}.
\]
Apply Cauchy--Schwarz to the convolution of the Fourier coefficients
of $v$ and $\overline v$ using these weights. Multiply by
$\langle k\rangle^{1/2}$ and sum in $k$ to obtain the bound with
$Y=0$.

For $0<\alpha<1$ an equivalent squared $H^\alpha$ norm is the squared
$L^2(m_N)$ norm plus
\[
 N^{-2}\sum_{z\ne0}\frac{\|f(\cdot+z)-f\|_{L^2(m_N)}^2}
 {(|z|/N)^{2+2\alpha}} .
\]
For the upper comparison on a nonconstant character split at
$|z|=N/|k|$. For the lower comparison when $|k|\le N/100$, restrict
to $|z|\le N/(10|k|)$. The squared character increment dominates
$c(k\cdot z/N)^2$ there. By symmetry of the disk the resulting sum
is bounded below by $c_\alpha |k|^{2\alpha}$. When $|k|>N/100$ a
unit displacement along a largest coordinate suffices. Parseval
proves the comparison. The difference product rule now shows that a
$C^{3/4}$ multiplier acts boundedly on $H^{1/4}$, with norm at most
a constant times its H\"older norm. Apply this to $e^{2Y}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gauge:form}]
By duality and \eqref{gauge:dual}, the absolute value of the term
involving $Z$ in \eqref{gauge:identity} is at most
$C e^{CT}U\|v\|_{H^{3/4}}^2$. To return to counting measure and the
units of $K_h$, multiply \eqref{gauge:identity} by $h^{-2}$ and add
$(c_\lambda-c_N)\|u\|_2^2/s$. In these units
\[
 h^{-2}\|v\|_{H^1}^2
 \asymp (hN)^{-2}\|v\|_2^2+d_h(v)
 \asymp_{a_0}\|v\|_2^2+d_h(v).
\]
Thus \eqref{gauge:offset}, \eqref{gauge:identity} and
\eqref{gauge:taylor} bound the left side of \eqref{gauge:close} by
\[
 C_{a_0}e^{CT}\left(T+U+T^3+\frac{1+\log s}{s}\right)
 \big(d_h(v)+\|v\|_2^2\big).
\]
Since $\sigma\le C_{a_0}/\sqrt{s}$, \eqref{gauge:tails} and Markov's
inequality at $p=c_{\epsilon,a_0}s$ with small positive
$c_{\epsilon,a_0}$ prove \eqref{gauge:close} for large $s$.
Increasing the prefactor covers smaller $s$.

For the lower bound on all samples use interpolation in the term
containing $Z$. We have
\[
 h^{-2}\|v\|_{H^{3/4}}^2
 \le h^{-2}\|v\|_{H^1}^{3/2}\|v\|_{L^2(m_N)}^{1/2}
 \le C_{a_0}\big(d_h(v)+\|v\|_2^2\big)^{3/4}\|v\|_2^{1/2}.
\]
Young's inequality absorbs at most half the lower kinetic term
$e^{-2T}d_h(v)$ in \eqref{gauge:identity}. Including the remaining
terms, one may take
\[
 W=C_{a_0}e^{CT}(1+U^4+T^{12}).
\]
By \eqref{gauge:tails} the variable $T$ has bounded exponential
moments of every fixed order and $U$ has all fixed polynomial moments.
This proves \eqref{gauge:moment-form}. The preceding absolute error
estimate gives the additional upper bound with the same $W$ after
increasing its numerical constants.

For clarity, the event of existence of a gauge in \eqref{gauge:close}
is intrinsic to $D$. It is closed in the coordinates of $V$ on $D$
by compactness of the ball $\|Y\|_\infty\le\epsilon$. The auxiliary
variables can also be removed from the moment assertion. Take the
least $W\ge1$ satisfying both form bounds with
$e^{2\|Y\|_\infty}\le W$. Its sublevel sets are closed by the same
compactness argument, and its moments are bounded by those of the
explicit choice above.
\end{proof}

\subsection{Gaussian enlargement}\label{ext:2.3}
We record the estimate with its sharp exponential coefficient. For a
$1$-Lipschitz function $F$ of standard Gaussian coordinates,
\[
 \E e^{t(F-\E F)}\le e^{t^2/2}\qquad(t\in\R).
\]
Indeed, for independent standard Gaussian vectors $X_0,X_1$ and
$Z_u=uX_0+\sqrt{1-u^2}\,X_1$, differentiation and Gaussian integration
by parts give
\[
 \frac{d}{du}\E[F(X_0)G_1(Z_u)]
   =\E[\nabla F(X_0)\cdot\nabla G_1(Z_u)].
\]
For smooth bounded $F$ with bounded derivatives take $G_1=e^{tF}$,
$t>0$, and integrate from zero to one. The covariance on the left
is at most $t\E e^{tF}$, proving the bound by integration in $t$.
Use $-F$ for negative $t$, then truncation and mollification for
general Lipschitz functions. For any closed set $G$ of Gaussian measure at least $1/2$, apply both tails to
$F=\dist(V,G)$. Since $\mathbb P(F=0)\ge1/2$,
$\E F\le\sqrt{2\log2}$ and
\begin{equation}\label{gauge:distance}
 \mathbb P\{\dist(V,G)>r\sqrt s\}
 \le \exp\big[-\tfrac12(r\sqrt s-\sqrt{2\log2})_+^2\big].
\end{equation}

\section{Fractional moments on the exterior scale}\label{ext:3}\label{fmm:section}

The argument uses two local Dirichlet estimates. The second is a moment bound that includes the exceptional event. A high-probability gap alone does not supply it. We impose no assumption on the spectrum of the random exterior. The proof works at real energies in finite volume and passes spectral measures to the plane.

Write \(H=A+\lambda V\) with adjacency of strength one and independent standard real Gaussians. Use max distance, counting-measure Hilbert spaces and unnormalized Hilbert--Schmidt norm \(\|\cdot\|_2\). Write \(\|\cdot\|\) for operator norm or vector norm and \(P_D\) for restriction/projection onto \(D\). Dirichlet restriction means compression.

Take $\tau_0>0$, $s\ge s_0$, $h=\lambda\sqrt{s}\le1$,
$L=\lceil h^{-1}\rceil$ and $E\ge B_\lambda+\tau_0 h^2$. Throughout
this section we use
\[
 K=K_E=L^2(E-H),\qquad R=K^{-1}.
\]
For the negative edge apply the argument to $-H$, retaining its
translation-invariant hopping on the full torus. On each embedded
square the alternating phase restores the original hopping. Estimates
on the full torus below use absolute edge errors, so no parity
restriction on the side is needed. The two-cut argument is related to
\cite{ASFH}, and the spatial cutoffs and integral bounds to \cite{AENSS}.

\subsection{Inputs and conclusions}\label{ext:3.1}

For Dirichlet squares \(D\) of radius \(bL\), \(b\ge 1\), let
\[
 W(D)=1+(-\min\operatorname{spec} K_D)_+
 +\sup_{T\ge0}\frac{\operatorname{Tr}\mathbf{1}_{(-\infty,T]}(K_D)}{1+T}.
\]
The following estimates suffice.

\begin{itemize}
\item[(D1)] For some fixed \(g,c>0\),
  \(\mathbb{P}(K_D\not\ge gI)\le C(1+b)^C e^{-cs}\).
\item[(D2)] For each fixed \(m\ge1\), \(\mathbb{E} W(D)^m\le C_m(1+b)^{C_m}\).
\end{itemize}

Only fixed multiples of \(L\) and \(b=6r\), \(r=\lceil A_0\log(2+s)\rceil\), occur. The size exponents in these assumptions must be independent of \(A_0\). No estimate on the ordinary gradient of a random eigenvector is assumed.

\paragraph{Deduction from the local form estimates.} Write \(K^{(0)}=h^{-2}(4+\lambda^2c_\lambda-H)\), so that \(K\ge (Lh)^2(K^{(0)}+\tau_0 I)\). By Proposition~\ref{gauge:form}, on each square of fixed radius \(b_0 L\) we have the following two local inputs for \(d_h(v)=h^{-2}\sum_{u\sim v'}|v(u)-v(v')|^2\), summing each unoriented edge once after zero extension. First, with failure probability \(C e^{-cs}\) one can find a real \(Y\), \(\|Y\|_\infty\le\epsilon\), for which
\[
 \langle e^Yv,K^{(0)}e^Yv\rangle\ge
 (1-\epsilon)d_h(v)-\epsilon\|v\|^2
\]
for every test vector there. Second, on all samples the same left side with a possibly different \(Y\) is at least \(W_*^{-1}d_h(v)-W_*\|v\|^2\), where \(W_*\ge e^{2\|Y\|_\infty}\) has all fixed moments uniformly bounded. The constants can depend on \(b_0\) and \(\epsilon\). The first input at small fixed \(\epsilon\) implies a local gap \(\tau_0/2\) for \(K\), since \(\epsilon e^{2\epsilon}\le\tau_0/2\). The second gives a local lower bound \(-4W_*^2\). Pulling the spectral subspace below \(T\ge0\) back by \(e^{-Y}\), its kinetic Rayleigh quotient is at most \(W_*^2(1+T)\). The Dirichlet kinetic eigenvalues on a side of \(m\le 2b_0 L+1\) sites are
\[
 4h^{-2}\sum_{i=1}^2\sin^2\left(\frac{\pi k_i}{2(m+1)}\right)
 \ge c_{b_0}|k|^2,\qquad 1\le k_i\le m .
\]
Min--max therefore gives \(W(D)\le C_{b_0} W_*^2\) on such squares, including by compression on smaller sets.

For a larger square extend tests by zero and use a quadratic partition of unity on a grid of spacing \(b_0 L\), obtained by dividing product hats by the square root of their sum of squares. The partition has bounded overlap and Lipschitz constants \(C/(b_0L)\). Summing the discrete localization identity \eqref{fmm:ims} below costs at most \(C/b_0^2\) per unit squared mass. In this use of the identity both forms are those on the zero-extended lattice, with no Schur correction. Use full covering squares for the tests. If a patch crosses the original boundary, the potential there may be filled by additional independent samples since the tests vanish there. Take \(b_0\) so large that \(C/b_0^2\le\tau_0/4\). A union bound proves (D1) with \(g=\tau_0/4\). The isometry taking a vector to the family of localized vectors sends the spectral subspace below \(T\) into a space of direct-sum Rayleigh quotient at most \(T+C/b_0^2\). Its dimension is bounded by the sum of the corresponding local counts. The global lower bound follows from the worst local lower bound minus the same localization error. There are \(O((1+b)^2)\) patches, so (D2) follows without independence.

\begin{proposition}[Exterior fractional moments and spectral measures]\label{fmm:prop}
Under (D1) and (D2) established above, the following estimates hold. On a torus of side \(l\ge 500L\), write \(Q_z=B_\infty(z,10L)\). For \(p=1/16\), there are uniform \(c,C>0\) such that at every deterministic admissible real energy
\begin{equation}\label{fmm:block}
 \mathbb{E}\|P_{Q_x}R P_{Q_y}\|_2^p
 \le C(1+s)^C\exp[-c d(x,y)/L].
\end{equation}
For Borel \(J\) in the interval of uniform inputs, with normalized eigenpairs \((e,\psi_e)\),
\begin{equation}\label{fmm:corr}
 \mathbb{E}\sum_{e\in J}\|P_{Q_x}\psi_e\|\,\|P_{Q_y}\psi_e\|
 \le C(1+s)^C L^2|J|\exp[-c d(x,y)/L].
\end{equation}
Both estimates allow smaller sets in place of either endpoint. Estimate \eqref{fmm:corr} also holds on the plane, where the spectral type on this interval is almost surely pure point, with simple eigenvalues and exponentially decaying eigenfunctions. In particular, on an \(O(\lambda^2)\) window, the block estimate has no microscopic prefactor. This does not on its own prove an \(O(L)\) upper bound on the half-mass radius relative to an exponentially small density of states.

On \emph{every} torus,
\begin{equation}\label{fmm:site}
 \mathbb{E} |(H-E)^{-1}_{xy}|^{1/2}
 \le C\lambda^{-1/2}\exp[-c d(x,y)/L].
\end{equation}
\end{proposition}

The prefactor in \eqref{fmm:site} comes from ordinary two-site averaging. The exponential rate is independent of \(s,\lambda\). Constants here and below may depend on the fixed input constants and \(\tau_0\).

\subsection{Local traces for a Schur complement}\label{ext:3.2}

All real inverses used at fixed deterministic energy exist almost surely by the determinant polynomial and continuous site laws. When conditioning on residual fields, the finitely many poles of a one-variable Schur inverse are excluded from integrals against a Gaussian density. All estimates below are uniform in the locations of these poles. If \(D\) is a square or union of two separated squares, compress \(R\) to \(D\) by Schur complementation on the complement. The resulting inverse has the form \((S+tI)^{-1}\) when a Gaussian common shift \(t\) is added to \(K\) on \(D\). The matrix \(S\) is self-adjoint. It equals the local operator away from the inner vertex boundary of \(D\), even for arbitrary self-adjoint boundary corrections supported on that boundary. The exact standard deviation of \(t\) is \(\lambda L^2/\sqrt{|D|}\), because it is minus \(\lambda L^2\) times the average of the original site Gaussians. Its centered residual field is independent of it. For a single square use \(\overline W(D)\) for \(W\) computed with that mean removed. Shifting a matrix by \(uI\) multiplies its \(W\) by at most \(C(1+|u|)\), by translation of the eigenvalue count and lower bound. Thus (D2) applies to \(\overline W\) by Cauchy--Schwarz.

Consider one component \(D_0\) of \(D\) with interior set \(C_0\) at distance at least \(4L\) from its boundary. Write \(W_0\) for \(W\) of its local Dirichlet operator without the variable shift \(t\), including any fixed difference of means. For \(P=\mathbf{1}_{[-T,T]}(S)\) we claim
\begin{equation}\label{fmm:trace}
 \|P_{C_0} P\|_2^2\le C W_0(1+T).
\end{equation}
This is uniform in all boundary corrections. Two interior layers will make the squared singular values summable in dimension two.

For a real cutoff \(w\) vanishing at the boundary, the discrete localization identity is
\begin{equation}\label{fmm:ims}
 \langle wf,K_{D_0}wf\rangle
 =\Re\langle w^2 f,S f\rangle
 +L^2\sum_{\{u,v\}}(w(u)-w(v))^2\Re(\overline f(u)f(v)),
\end{equation}
where the local operator on the left has the fixed shifts just specified. The sum runs over unoriented edges in the component. Boundary terms from \(S\) vanish. For cutoffs bounded by a constant with Lipschitz constant \(C/L\), the error is bounded by \(C\) times the squared mass on the changing edges and their endpoints.

Choose \(w_1=1\) on \(C_0\), then \(w_2=1\) on the support of \(w_1\) and its nearest neighbors, both supported in the interior. One may take linear ramps in the distance to \(C_0\) of length \(L\), beginning at distances \(0,2L\). For \(n\ge1\), restrict \(f\in\operatorname{ran}P\) so that
\[
 w_1 f,\quad w_2 f,\quad w_2 Sf
\]
are all orthogonal to the local Dirichlet modes of energy \(\le n\). This costs codimension at most \(3W_0(1+n)\). Applying \eqref{fmm:ims} to \(f\) and \(Sf\) with \(w_2\) gives
\[
 \|w_2 f\|\le C\sqrt{(1+T)/n}\|f\|,\qquad
 \|w_2 Sf\|\le CT\sqrt{(1+T)/n}\|f\|.
\]
Indeed \(Sf\in\operatorname{ran}P\) as well. Applying \eqref{fmm:ims} to \(f\) with \(w_1\), its right side is bounded above by
\(C(\|w_2 f\|\,\|w_2 Sf\|+\|w_2 f\|^2)\).
Hence \(\|P_{C_0} f\|\le C(1+T)\|f\|/n\). By the singular-value min--max principle the first \(O(W_0(1+T))\) squared singular values are at most one, and the remaining sum is bounded by the same quantity by doubling \(n\) from \(1+T\). This proves \eqref{fmm:trace}. For multiple components the trace bounds add.

\subsection{Two conditional estimates}\label{ext:3.3}

Here the variable \(t\) is centered Gaussian of standard deviation \(0<\sigma\le1\). All other randomness is fixed. Let \(P_C\) restrict to the interior sets just used and write \(U\ge1\) for the sum of their \(W_0\)'s. For any \(0<q<1\), \(k\ge0\),
\begin{equation}\label{fmm:two}
 \mathbb{E}_t(1+|t|)^k\|P_C(S+t)^{-1}P_C\|_2^q
 \le C_{q,k}\sigma^{-1} U^q.
\end{equation}
For a fixed matrix \(B\) with range in the space of \(S\), put \(A_B=\|(1+|S|)^{-1}B\|_2\). Then
\begin{equation}\label{fmm:one}
 \begin{split}
 \mathbb{E}_t(1+|t|)^k\|P_C(S+t)^{-1}B\|_2^q
   &\le C_{q,k}\sigma^{-1} U^{q/2} A_B^q,\\
 \mathbb{E}_t\|(S+t)^{-1}B\|_2^p&\ge c_p A_B^p .
 \end{split}
\end{equation}
In particular the square root of the first estimate at \(q=2p\) is controlled by the expectation on the left of the second line, times \(C\sigma^{-1/2}U^{p/2}\). The larger output set on the lower-bound side is crucial. No uniform one-sided operator-norm estimate on the entire shifted boundary layer is invoked.

For completeness, the elementary Hilbert-valued weak \((1,1)\) bound used here is
\[
 \left|\left\{t:\left\|\sum_j\frac{a_j}{t-u_j}\right\|>h\right\}\right|
 \le C h^{-1}\sum_j\|a_j\|.
\]
One proof decomposes the atomic vector measure into maximal dyadic intervals on which its scalar variation exceeds \(h\) times length. The maximal intervals cover the nonzero atoms, have total length at most variation divided by \(h\), and each has variation at most \(2h\) times length by maximality. Replace each by its constant average on that interval. The average function has squared \(L^2\) norm at most \(2h\) times total variation, so Plancherel for the principal-value kernel \(1/t\) controls its transform, coordinate by coordinate in an orthonormal basis. Outside the tripled intervals the transform of each zero-mass remainder has \(L^1\) norm at most a constant times its variation, by subtracting the kernel at the interval center and integrating the resulting length-over-distance-squared bound. Chebyshev proves the assertion. Integrating the weak bound on a set of length at most two gives a \(q\)-moment integral at most \(C_q(\sum\|a_j\|)^q\).

Apply this in the Hilbert space of Hilbert--Schmidt matrices on each shell \(n\le |t|<n+1\). Write \(S=\sum_j u_j P_j\). For \(|u_j|\le T=2(n+1)\) the residues in \eqref{fmm:two} have total norm bounded by
\(\sum_j\operatorname{Tr}(P_C P_j P_C)\le CU(1+T)\).
Those in \eqref{fmm:one} have total norm at most
\[
 \Big(\sum\|P_C P_j\|_2^2\Big)^{1/2}
 \Big(\sum\|P_j B\|_2^2\Big)^{1/2}
 \le C\sqrt{U(1+T)}(1+T)A_B.
\]
For \(|u_j|>T\), \eqref{fmm:two} has tail norm bounded by \(C\sqrt U\) by dropping the right projection after restricting the spectral sum and summing squared norms on dyadic shells using \eqref{fmm:trace}. In \eqref{fmm:one} the tail norm is at most \(C A_B\) by the spectral theorem. Multiply by the Gaussian density upper bound \(C\sigma^{-1}e^{-n^2/2}\) and sum in \(n\). The lower bound in \eqref{fmm:one} follows on \(|t|\le1\).

Two uses of \eqref{fmm:two} will be helpful. First, for any \(x,y\), the unweighted left side of \eqref{fmm:block} at any exponent below one is bounded by \(C_q(1+s)^C\) before decay. For \(d(x,y)\le 32L\) shift the entire square of radius \(50L\) about \(x\). Otherwise shift the union of the two squares of radius \(14L\) by their overall mean. The fixed residual Dirichlet counts on each square have all required moments by (D2) and the shift comparison. Second, for two disjoint patches \(Q_i,Q_j\) of identical size with a gap between them, let their independent shifts be \(t_i,t_j\), and \(U_i=\overline W(Q_i), U_j=\overline W(Q_j)\). Conditional on everything else, put \(C_i=B(i,5L), C_j=B(j,5L)\) and
\[
 M_{ij}=\|P_{C_i}R P_{C_j}\|.
\]
The midpoint \(t=(t_i+t_j)/2\) and difference \(v=(t_i-t_j)/2\) are independent Gaussians with standard deviation \(\lambda L^2/\sqrt{2|Q_i|}\asymp s^{-1/2}\). Condition first on \(v\). The fixed counts in \eqref{fmm:two} satisfy \(U\le C(1+|v|)(U_i+U_j)\). Integration in \(v\) gives
\begin{equation}\label{fmm:middle}
 (\mathbb{E}_{i,j}M_{ij}^{2p})^{1/2}
 \le C s^{1/4}(U_i U_j)^p.
\end{equation}

\subsection{Two cuts and independence}\label{ext:3.4}

Let \(r=\lceil A_0\log(2+s)\rceil\ge64\). For \(d(x,y)\ge20rL\) the torus has room for the following construction. Take \(D=B(x,6rL)\), use \(R_D=K_D^{-1}\), and make \(K''\) by replacing \emph{only} the variables in \(D\) by a fresh independent sample. Thus \(R''=(K'')^{-1}\) has the original torus law and is independent of \(K_D\). Let \(\phi\) be one up to radius \(2rL\) about \(x\), zero beyond \(3rL\), linear in max distance between. Let \(\psi\) be zero up to \(8rL\) and one beyond \(9rL\), with the same interpolation. Extend the Dirichlet operators by zero when needed. With \([K,\phi]=K\phi-\phi K\), the cutoff identities give
\begin{equation}\label{fmm:cuts}
 P_{Q_x}R P_{Q_y}
 =-P_{Q_x}R_D[K,\phi]R[K,\psi] R''P_{Q_y}.
\end{equation}
Indeed \(K_D\phi R=\phi+[K,\phi]R\) on \(D\), while \(R=\psi R''-R[K,\psi]R''\) on columns supported where \(\psi=1\). The first commutator kills \(\psi\).

Split each commutator as a sum of \(T_i=\theta_i[K,\phi]\) or \(T_j=\theta_j[K,\psi]\), using nonnegative product hats on the grid of spacing \(L\) in the common lattice lift. They sum to one, have support of radius \(L\) around their grid centers, and are \(C/L\)-Lipschitz. There are at most \(Cr^2\) active centers per cut. The enlarged \(Q_i\) lie inside \(D\), the \(Q_j\) outside. They miss the endpoint patches, and each pair \((Q_i,Q_j)\) has a gap.

\paragraph{Local bilinear estimate.} If \(f,h\) are \(K\)-harmonic in \(C_i=B(i,5L)\), then
\begin{equation}\label{fmm:bilinear}
 |\langle f,T_i h\rangle|
 \le C W(Q_i)\|P_{C_i} f\|\,\|P_{C_i}h\|.
\end{equation}
Indeed, put \(\alpha=1\) at distance \(\le2L\) from \(i\), vanishing by \(3L\), with Lipschitz constant \(1/L\). The left pairing equals
\[
 \langle\theta_i f,K_{Q_i}\phi\alpha h\rangle
 -\langle\phi\theta_i f,K_{Q_i}\alpha h\rangle .
\]
The same expression with \(K_{Q_i}+W(Q_i)I\) is unchanged. Apply form Cauchy--Schwarz for that positive operator and \eqref{fmm:ims} to each cutoff vector. This proves \eqref{fmm:bilinear} without losing derivatives to the microscopic potential. If \(Kh=b\) there, \eqref{fmm:bilinear} holds with the last factor replaced by \(\|P_{C_i}h\|+\|P_{C_i} b\|\), since the extra term in \eqref{fmm:ims} is bounded by the product of those two norms. The identical statements apply at the second cut.

For an input vector on \(Q_y\), set \(h=R''P_{Q_y}v\). Then \(RT_j h\) is harmonic in \(C_i\), and
\[
 \|P_{C_i}R T_j h\|\le C W(Q_j)M_{ij}\|P_{C_j}h\|.
\]
This follows by duality against \(RP_{C_i}u\), harmonic in \(C_j\), using \eqref{fmm:bilinear}. At the first cut take \(f=R_D P_{Q_x}w\). Another use of \eqref{fmm:bilinear} and duality, followed by summing squared norms over the input basis, bounds the Hilbert--Schmidt norm of the corresponding summand in \eqref{fmm:cuts} by
\begin{equation}\label{fmm:pieces}
 C W(Q_i) W(Q_j) F_i M_{ij} G_j,\qquad
 F_i=\|P_{C_i}R_D P_{Q_x}\|,\qquad
 G_j=\|P_{C_j}R''P_{Q_y}\|_2.
\end{equation}

\paragraph{Conditional comparison.} Define the weighted quantity
\[
 B(x,y)=\mathbb{E}\left[U_x\|P_{Q_x}R P_{Q_y}\|_2^p\right],
 \qquad U_z=\overline W(Q_z).
\]
In each summand of \eqref{fmm:pieces} condition on all variables, including fresh ones, except the two original Gaussian means \(t_i,t_j\). The weights \(U_x,U_i,U_j\) are then fixed. The factor \(F_i\) varies only in \(t_i\), and \(G_j\) only in \(t_j\). The bounds \(W(Q_k)\le C(1+|t_k|)U_k\), conditional Cauchy--Schwarz on the middle factor and \eqref{fmm:middle} bound the conditional expectation of \(U_x\) times the \(p\)-th power of \eqref{fmm:pieces} by
\[
 C s^{1/4} U_x (U_i U_j)^{2p}
 \big(\mathbb{E}_i(1+|t_i|)^{2p}F_i^{2p}\big)^{1/2}
 \big(\mathbb{E}_j(1+|t_j|)^{2p}G_j^{2p}\big)^{1/2}.
\]
For the last factor divide the space into \(Q_j\) and its complement \(F\), which contains \(Q_y\). Solving first on \(F\) gives
\[
 P_{Q_j} R''P_{Q_y}=(S+t_j)^{-1}B_0,\qquad
 B_0=-K''_{Q_j,F}(K''_{F,F})^{-1}P_{Q_y}.
\]
Both \(S\) and \(B_0\) are fixed in \(t_j\). Apply \eqref{fmm:one}. The last square root is bounded by
\[
 C s^{1/4} U_j^{p/2}\mathbb{E}_j\|P_{Q_j} R''P_{Q_y}\|_2^p .
\]
Since \(5p/2\le1\), the final weight at \(j\) is bounded by \(U_j\). Now the remaining first factor, including \(U_x,U_i\) and the conditional \(i\)-average, is measurable in the \emph{original} variables in \(D\). The remaining second factor, including \(U_j\) and the conditional \(j\)-average, is measurable in the \emph{fresh} variables in \(D\) and the originals outside it. The middle resolvent has disappeared. Independence and another Cauchy--Schwarz using (D2) give
\begin{equation}\label{fmm:recursion}
 B(x,y)\le C s^{1/2}\sum_{i,j}
 \big(\mathbb{E} (1+|t_i|)^{2p} F_i^{2p}\big)^{1/2}\,B(j,y).
\end{equation}
In particular there is no iteration of a higher moment exponent at the distant endpoint.

\paragraph{Contraction.} If \(K_D\ge gI\), real exponential conjugation gives
\[
 F_i\le (2/g)e^{-a_g r}.
\]
For detail, conjugate by \(e^w\), \(w=a_g d(\cdot,Q_x)/L\). The Hermitian part of the change has norm at most \(4L^2(\cosh(a_g/L)-1)\le 4a_g^2\) for \(a_g\le1\). Take \(a_g=\min(1,\sqrt g/4)\). The distance to \(C_i\) is at least \(rL\). This argument applies between any two sets with exponent \(-a_g\operatorname{dist}/L\).

On the exceptional event use \(F_i\le\|R_D\|\). We have \(\mathbb{E}\|R_D\|^{8p}\le C(1+r+s)^C\). To see this shift by the common mean on \(D\), with standard deviation comparable to \((r\sqrt s)^{-1}\), and use the shell proof of \eqref{fmm:two} with \(P_C=I\). In that proof \eqref{fmm:trace} now follows directly from the Dirichlet count with its mean removed. Since \(8p=1/2<1\), Hölder with exponents \(2,4,4\) on the bad-event indicator, mean factor and resolvent factor, followed by (D1), gives
\[
 \big(\mathbb{E} (1+|t_i|)^{2p} F_i^{2p}\big)^{1/2}
 \le C e^{-p a_g r}+C(1+r+s)^C e^{-cs}.
\]
Choose \(A_0\) sufficiently large, then \(s_0\) large. All powers of \(r,s\), including the \(O(r^4)\) pair count in \eqref{fmm:recursion}, are absorbed, giving
\[
 B(x,y)\le e^{-c_0 r}
 \sup_{d(j,y)\ge d(x,y)-10rL} B(j,y)\qquad (d(x,y)\ge20rL).
\]
By \eqref{fmm:two}, (D2) and Cauchy--Schwarz, \(B(x,y)\le C(1+s)^C\) without decay. Iterating the last display to distance \(20rL\) gives \eqref{fmm:block}, since \(e^{C r}\) is polynomial in \(1+s\). For \(d(x,y)\ge40rL\) the number of steps is at least \(d(x,y)/(20rL)\), so the initial polynomial can instead be absorbed into half the exponential by enlarging \(A_0\). Here the exponent of the initial polynomial from \eqref{fmm:two} is independent of \(A_0\).

\subsection{From block resolvents to block spectral measures}\label{ext:3.5}

For \(X=Q_x\) average the common shift \(t\) on \(D_x=B(x,14L)\), with density \(\rho_\sigma\) and \(\sigma\asymp s^{-1/2}\). Restrict attention first to the torus. The family is \(H(t)=H(0)-tL^{-2}P_{D_x}\). Almost surely in the other variables its spectrum is simple except at finitely many values of \(t\). Indeed, the discriminant in all the site variables is a nonzero polynomial by diagonal separation, and the Gaussian change of coordinates is invertible. Off these exceptions each branch has derivative \(-L^{-2}\|P_{D_x}\psi_e\|^2\). By a change of variables on each simple branch, a summand containing \(\|P_{D_x}\psi_e\|^2\) can be integrated as \(L^2\,dE\) times a sum over the roots \(t_j\) at energy \(E\), weighted by \(\rho_\sigma(t_j)\). Branches with zero derivative on a subinterval have zero contribution. Isolated critical values, crossing energies and the spectrum of the fixed exterior may be discarded in the \(dE\) integral. Equivalently this follows by the one-dimensional area formula. In resolvent averages at a fixed deterministic energy all poles are discarded only on Gaussian null sets.

For the remaining energies the roots \(t_j\) are minus the eigenvalues of the Schur complement \(S\) at \(t=0\). Normalizing the restrictions to \(D_x\) gives an orthonormal basis \(\theta_j\) of its eigenvectors. Set \(\alpha_j=\|P_X\theta_j\|\). By \eqref{fmm:trace},
\[
 \sum_{|t_j|\le T}\alpha_j^2\le C\overline W(D_x)(1+T).
\]
In particular summing shells against the Gaussian density proves the local estimate
\begin{equation}\label{fmm:local}
 \mathbb{E}\sum_{e\in J}\|P_X\psi_e\|^2
 \le C\sqrt{s}\, L^2 |J|.
\end{equation}
For \(d(x,y)\le32L\), \eqref{fmm:corr} follows by Cauchy--Schwarz at the two endpoints.

Otherwise \(Y=Q_y\) misses \(D_x\). At root \(t_j\), define \(\beta_j=\|P_Y\psi_e\|/\|P_{D_x}\psi_e\|\). For an independent copy \(t'\), let \(R(t')=K_E(t')^{-1}\). Since \(K_E(t')\psi_e=(t'-t_j)P_{D_x}\psi_e\), away from its finitely many poles
\[
 \beta_j=|t'-t_j|\,\|P_Y R(t')\theta_j\|,\qquad
 \sum_{|t_j|\le T}\beta_j^2\le
 (T+|t'|)^2\|P_Y R(t')P_{D_x}\|_2^2.
\]
For eigenstates with \(\|P_Y\psi_e\|\le\|P_X\psi_e\|\), the root integrand after the change of variables contains
\(\alpha_j\beta_j\le\alpha_j^{2-p}\beta_j^p\).
Apply Hölder in \(j\) with exponents \(2/(2-p),2/p\), and then sum the shells \(n\le|t_j|<n+1\) against \(\rho_\sigma\). The resulting conditional bound before integration in \(E\) is
\begin{equation}\label{fmm:root}
 C L^2\sqrt{s}\,\overline W(D_x)^{1-p/2}
 (1+|t'|)^p\|P_Y R(t')P_{D_x}\|_2^p.
\end{equation}
The squared sum in \(\beta_j\) is needed even if individual residues are tiny. The ambient dimension of the shifted space never occurs.

Average in \(t'\) and the other variables. This restores exactly the physical law, since the residual field and Gaussian mean are independent. The factor multiplying the resolvent, apart from \(CL^2\sqrt s\), has bounded moments of every fixed order. Cover \(D_x\) by finitely many translates of \(Q_x\) at distance \(O(L)\) from \(x\). For each resulting block norm \(Z\), Cauchy--Schwarz gives
\[
 \mathbb{E}[W Z^p]\le
 (\mathbb{E} Z^p)^{1/2}
 (\mathbb{E} W^4)^{1/4}(\mathbb{E} Z^{2p})^{1/4}
\]
for the indicated nonnegative weight \(W\). Use \eqref{fmm:block} and the a priori bound following \eqref{fmm:one}. Integration and reversing the endpoints for the complementary orientation prove \eqref{fmm:corr}.

\paragraph{Passage to the plane.} For fixed finite endpoints the Hilbert--Schmidt-valued measure \(P_X\mathbf{1}_{dE}(H)P_Y\) has total variation equal to the sum in \eqref{fmm:corr} in finite volume. Couple expanding tori to the plane on centered squares, extending the operators by zero. The diagonal potential has the finitely supported vectors as a core and the hopping is bounded, so resolvents converge strongly by testing on the images of that core under \(H\pm i\). Continuous compactly supported functions of the operators then converge strongly. On an open energy set, variation is the supremum of integrals against continuous compactly supported matrix-valued tests of Hilbert--Schmidt norm at most one. A countable dense family suffices. Lower semicontinuity and Fatou give \eqref{fmm:corr} for this variation on the plane. Outer regularity extends to Borel sets inside the energy range. Fixed boundary energies have zero expected spectral mass by averaging the potential at a site, as explained below. Alternatively apply the same estimates on a slightly enlarged interval.

Write \(\mu_{yx}(J)=\langle\delta_y,\mathbf{1}_J(H)\delta_x\rangle\). For singleton endpoints summing this bound with a smaller positive exponential weight gives almost surely
\[
 \sum_y e^{c d(x,y)/(2L)}|\mu_{yx}|(J)<\infty
\]
for every \(x\) and any fixed bounded interval \(J\) of application. The time average of the squared norm of \(e^{-itH}\mathbf{1}_J(H)\delta_x\) can be computed termwise by domination using the squared variations. Averaging \(e^{-it(E-E')}\) under the product measures retains exactly the diagonal atoms. This gives
\(\mu_{xx}(J)=\sum_{e\in J}\|\mathbf{1}_{\{e\}}(H)\delta_x\|^2\), hence pure point spectrum. Simplicity follows from deleting one site. Conditional on the deletion the diagonal resolvent at that site is \((\lambda V_x-k(z))^{-1}\) with \(\Im k(z)>0\) in the upper half-plane. Its expected imaginary part is at most \(\pi\|g_\lambda\|_\infty\) by scalar integration, where \(g_\lambda\) is the \(N(0,\lambda^2)\) density. Multiplying by \(\Im z\) and letting it go to zero excludes an atom visible at that site at any fixed energy or any member of the countable point spectrum of the fixed deletion. A multiple eigenvalue visible at that site would admit a nonzero eigenvector vanishing there and would belong to that deletion spectrum. This proves simplicity by countability of the sites. The weighted variation gives exponential decay of each normalized nonzero projection column. The Hilbert--Schmidt variation therefore equals the left side of \eqref{fmm:corr} also on the plane. Exhaust unbounded intervals by bounded ones.

\subsection{The site prefactor}\label{ext:3.6}

We record details because the factor \(L^2\) in the inverse of the original operator cannot simply be dropped. Let \(l\ge C_g L\) for a sufficiently large fixed \(C_g\ge500\). For \(d(x,y)\ge40rL\), the proof of \eqref{fmm:block} already removes its polynomial factor. For \(d(x,y)\le40rL\) we will show
\begin{equation}\label{fmm:short}
 \mathbb{E}\|P_{Q_x}R P_{Q_y}\|_2^p
 \le C(1+r)^C e^{-c d(x,y)/L}.
\end{equation}
Here we use (D2) with its stated, uniform fixed-size moments.

First suppose \(l\ge 20rL\), so \(D=B(x,6rL)\) fits. Use just the first cut from \eqref{fmm:cuts}, retaining the direct term \(P_{Q_x}R_D\phi P_{Q_y}\). On \(K_D\ge gI\), its Hilbert--Schmidt norm is at most
\[
 C_g W(D)^{1/2}e^{-c_g d(x,y)/L}.
\]
Indeed the singular values of \(R_D\) have \(3/2\)-power sum bounded by \(C_g W(D)\) by dyadic summation, which also bounds the corresponding sum for the compressed inverse. Its operator norm decays by the conjugation argument above. Use \(\sum s_k^2\le\|\cdot\|^{1/2}\sum s_k^{3/2}\), allowing for endpoint radii. The same reasoning bounds \(\|P_{C_i}R_D P_{Q_x}\|_2\) by \(C_g W(D)^{1/2}e^{-c_g r}\).

Apply \eqref{fmm:bilinear} with the inhomogeneous vector \(h=RP_{Q_y}v\), for which \(Kh=P_{Q_y}v\). Use duality over \(v\) of norm one and sum squares over the basis on the \emph{left}. Each error term has Hilbert--Schmidt norm at most
\[
 C W(Q_i)\|P_{C_i}R_D P_{Q_x}\|_2
 \big(1+\|P_{C_i}R P_{Q_y}\|\big).
\]
Taking \(p\)-moments on the good event, (D2), Hölder and the a priori two-sided estimate after \eqref{fmm:one} bound the error sum by \(C(1+r+s)^C e^{-c_g p r}\). On the bad event use the same a priori estimate at \(2p\) on the original block and Cauchy--Schwarz with (D1). Enlarging \(A_0\), these errors are bounded by \(Ce^{-c r}\), which implies \eqref{fmm:short} since \(d(x,y)\le40rL\).

If \(C_g L\le l<20rL\), use a quadratic partition of unity into patches of radius \(b_0L\) for fixed \(b_0\) large depending on \(g\). Such partitions can be made by taking product hats on nodes of spacing between \(b_0L/3\) and \(b_0L\) and dividing by the square root of their sum of squares. The node gaps on a circle can be taken within this range by rounding an equally spaced grid. The overlap is bounded, the Lipschitz constants are \(C/(b_0L)\), and \eqref{fmm:ims} summed over the partition costs at most \(C/b_0^2\) in quadratic form per unit mass. Increase \(C_g\) so all patches embed. Taking \(C/b_0^2\le g/2\), (D1) gives \(K\ge gI/2\) except with probability \(C(1+r)^2 e^{-cs}\). Also, by the isometric map \(f\mapsto(h_i f)_i\) into the direct sum of the patches, min--max bounds the global count up to \(T\) by the sum of the local counts up to \(T+C/b_0^2\). Its linear-growth coefficient has all moments polynomial in \(1+r\) by (D2). On the good event apply conjugation and the singular-value estimate to the entire torus. On the bad event use \eqref{fmm:two} as above, proving \eqref{fmm:short} in this case.

For fixed displacement and any common translate \(u\in B(0,L)\), stationarity preserves the law of \(R_{x+u,y+u}\). Averaging over these translates, using concavity of the \(p/2\)-power and bounding the squared sum by the full block norm squared gives
\[
 \mathbb{E} |(H-E)^{-1}_{xy}|^p
 \le C L^{p}\,\mathbb{E}\|P_{Q_x}R P_{Q_y}\|_2^p
 \le C\lambda^{-p}e^{-c d(x,y)/L}.
\]
The last step uses \(L\le C/(\lambda\sqrt{s})\) and the fact that any fixed power of \(1+r\) is bounded by \(C s^{p/2}\). For every torus and every \(0<q<1\), ordinary two-site averaging gives \(\mathbb{E}|(H-E)^{-1}_{xy}|^q\le C_q\lambda^{-q}\). Indeed condition on the exterior and the difference of the two site potentials. The midpoint shifts both eigenvalues of a real symmetric two-site Schur complement with standard deviation \(\lambda/\sqrt2\). Integrating at each pole gives the bound. A repeated site requires one Gaussian only. This also handles \(l<C_g L\) directly by the diameter. Interpolation with \(q=3/4\) gives \eqref{fmm:site}.

\paragraph{The energy-dependent variation estimate.}
We will also use the scalar estimate on the inward side. On a torus
and for every Borel set \(I\), \cite[\S3.1, (3.1)]{bulk} gives
\[
 \E|\mu_{yx}|(I)\le C\lambda^{-1/2}
 \int_I\E |(H-E)^{-1}_{yx}|^{1/2}\,dE .
\]
Indeed the argument up to that display uses only the scalar Schur
complement and the site density. In the notation there \(M^{1/4}
=\lambda^{-1/2}\). The crossing weight cancels the derivative
on each monotone branch, and the density at any real root \(k\)
is bounded by \(C\lambda^{-1/2}\E_{t_x}|t_x-k|^{-1/2}\).
The restriction to a compact bulk interval enters only in the next
step of that proof. Here use \eqref{fmm:site} with
\(h=\min(1,\sqrt d)\), for which \(s=h^2/\lambda^2\ge s_0(1)\)
and \(d\ge h^2\). Since \(L\le2/h\), this yields
\eqref{main:variation} on tori. Pass to the plane by
\secref{ext:3.5} and bound the time evolution by variation.
This proves Theorem~\ref{main:decay}.

\section{Resolving arbitrarily narrow energy windows}\label{ext:4}\label{sec:point}

We retain $s=h^2/\lambda^2$, $0<h\le1$, $L=\lceil h^{-1}\rceil$ and set
\[
 B_\lambda=4+\lambda^2c_\lambda,\quad c_\lambda=(2\pi)^{-1}\log(1/\lambda),
 \qquad K_h=(B_\lambda-H)/h^2 .
\]
Here and below the upper sign is used for the exposition. On the other side use
$-H$, change the sign of the noise and stagger locally. A global seam on an odd
torus changes boundary conditions only. We work first on tori of side $l$.
Write $D(f)=\sum_{\{x,y\}}|f(x)-f(y)|^2$ and $d_h=h^{-2}D$ on
zero extensions. Norms on lattice vectors use counting measure.
For a bounded Borel set $J$ in the $\tau$ variable define
\[
 N(J)=l^{-2}\E\#\{j:\tau_j=(E_j-B_\lambda)/h^2\in J\}.
\]
A subscript on $N$ restricts the count by a mark on the eigenvector.
All bounds below are for actual eigenvectors. For pointwise conclusions we
compare measures on all Borel subsets, giving density bounds almost everywhere.

\subsection{A local averaging rule with an exceptional event}\label{ext:4.1}

Let $D_0$ be an embedded square of fixed side comparable to $L$, and let
$C_0$ lie at distance at least $4L$ from its boundary. Constants may depend
on this fixed geometry. Split the Gaussian vector on $D_0$ as
$V^0+z e$, with $e=|D_0|^{-1/2}\one_{D_0}$ and $z$ a fresh standard normal.
At fixed $\tau$ take the Schur complement $S$ of $K_h+\tau$ onto $D_0$
at $z=0$. Its boundary term is arbitrary and self-adjoint. The pencil at
general $z$ is $S-\alpha z$, where
\[
 \alpha=(h\sqrt{s}\sqrt{|D_0|})^{-1}\asymp s^{-1/2}.
\]
For each eigenvalue $u_i$ of $S$, let $f_i$ be a corresponding orthonormal
eigenvector. With $\phi$ the standard normal density and $F$ a nonnegative
Borel weight on the configuration and $\tau$, the conditional expected measure
of the mass on $C_0$ has density
\begin{equation}\label{pt:schur}
 \E_z\sum_j F(V,\tau_j)\|\one_{C_0}\psi_j\|^2\delta_{\tau_j}(d\tau)
 =
 \frac1\alpha\sum_i \phi(u_i/\alpha)
 F(V^0+(u_i/\alpha)e,\tau)\|\one_{C_0} f_i\|^2\,d\tau .
\end{equation}
The unshown exterior coordinates in $F$ are held fixed. This formula also
holds with $C_0=D_0$. Indeed away from the finite exceptional energies of the
deleted matrix, each crossing has derivative
$d\tau_j/dz=\alpha\|\one_{D_0}\psi_j\|^2$ and normalized restriction $f_i$.
Use the one-dimensional change of variables on the analytic simple branches.
Simplicity holds for almost every residual configuration and almost all $z$
by the discriminant polynomial. Identically constant eigenbranches have
zero $D_0$-mass and can be ignored. Degeneracies are negligible in the
integration over $\tau$ since the discriminant has only finitely many roots in
$z$ on the remaining sections. This also proves the rule with nonnegative
measurable marks depending just on the potential and energy by approximation.

Fix a bounded $\tau$ range. For a set of configurations $\mathcal A$ let
$\mathcal A^+$ contain every configuration obtained by translating a member
of $\mathcal A$ by $u e$, $|u|\le1$. The following estimate uses a measurable
such enlargement. With $s\ge1$ and $0<\epsilon<1$,
\begin{equation}\label{pt:marked}
 \E\sum_{\tau_j\in J}\one_{\mathcal A} \|\one_{C_0}\psi_j\|^2
 \le C_\epsilon\sqrt{s}\, |J|\,\Pr(\mathcal A^+)^{1-\epsilon}.
\end{equation}
Indeed, \eqref{fmm:trace} gives $\sum_{|u_i|\le T}\|\one_{C_0}f_i\|^2\le C W(1+T)$, $W$ having all
fixed moments uniformly. The change from $L^2$ to $h^{-2}$ costs at most
four. A bounded shift of $\tau$ is harmless. The proof of the trace bound
uses only the moment estimate, also valid at $s=1$.
For $p=\Pr_z(\mathcal A^+)$, whenever $ze+V^0\in\mathcal A$, we have
$p\ge c\exp(-(|z|+1)^2/2)$.
Consequently $\phi(z)\le C_\epsilon p^{1-\epsilon/2} e^{-c_\epsilon z^2}$ at
every contributing root. Sum in shells $n\le |z|<n+1$ using the trace bound,
then apply H\"older to $W p^{1-\epsilon/2}$, proving \eqref{pt:marked}.
There is no lower bound on the width of $J$.

\subsection{The action at the observation scale}\label{ext:4.2}

For $0<h\le1$, $\tau>0$ put
\begin{equation}\label{pt:action}
 I_h(\tau)=\inf_{\|f\|_2=1,\ f\in\ell^2(\Z^2)}
 \frac{(\tau+d_h(f))^2}{2h^{-2}\sum_x|f(x)|^4},\qquad
 I_0(\tau)=\inf_{\|f\|_{L^2(\R^2)}=1}
 \frac{(\tau+\|\nabla f\|_2^2)^2}{2\int_{\R^2}|f|^4}
 =\frac{2\tau}{\kappa_{\rm GN}} .
\end{equation}
The last infimum uses $H^1$ functions and $\kappa_{\rm GN}$ is the sharp
constant of $\|f\|_4^4\le\kappa_{\rm GN}\|f\|_2^2\|\nabla f\|_2^2$ in two
dimensions. The equality follows by dilation. We give the compactness
details since both the moving lattice and the conditioned mark matter.

\begin{lemma}\label{pt:compact}
$I_h(\tau)$ is continuous for $0\le h\le1$, $\tau>0$.
If $h_n\to h_*$ and $\tau_n\to\tau_*>0$, a normalized minimizing sequence
with action $I_{h_n}(\tau_n)+o(1)$ converges along a subsequence up to
translations in $L^2$ to a normalized minimizer at the limit. At $h_*=0$
use the step function $h_n^{-1} f(x)$ on $h_n(x+[0,1)^2)$. For $h_*>0$
use $\ell^2$ without mesh interpolation.
\end{lemma}

\begin{proof}
On the plane lattice, the inequality
$h^{-2}\sum |f|^4\le C\|f\|^2d_h(f)$ follows by affine interpolation on
the two right triangles of every mesh square. The integral of the squared
gradient is exactly $d_h$ and the $L^2,L^4$ norms are uniformly equivalent
to the respective step norms by finite dimensionality on each triangle.
This also gives coercivity of the quotient in $d_h$ at both ends.
Upper semicontinuity follows by testing compactly supported functions,
smooth and sampled on the mesh at zero. For $h_*=0$ the affine and step
functions of a bounded-action sequence differ by $O(h_n)$ in $L^2$.
They differ by $o(1)$ in $L^4$ by interpolation against their uniform
$L^6$ bounds, using triangle norm equivalence and the plane Sobolev embedding.
Thus the affine interpolants are a continuum minimizing sequence. For
$h_*>0$ boundedness of the lattice difference operator and the uniform
bounds on the denominator allow substitution of $h_*,\tau_*$.

In either limiting problem take a translated weak limit $f\ne0$. On the
lattice this follows from the lower bound on the fourth norm, and on the
plane by local compactness and
$\|u\|_4^4\le C\sup_Q\|u\|_{L^2(3Q)}^2\|u\|_{H^1}^2$, obtained by applying
the plane inequality with unit-square cutoffs. If $b$ is the limiting
total quadratic energy (kinetic plus $\tau_*$ times mass), the two
parts $f$ and the difference have energies $b_1>0$, $b-b_1+o(1)$.
The fourth powers split up to $o(1)$ by local strong $L^4$ convergence
and the small $L^4$ tail of $f$. Applying the defining inequality to
each part gives $b^2\le b_1^2+(b-b_1)^2$. Hence $b=b_1$ and convergence
is strong. This proof also supplies existence in the two limiting problems.
\end{proof}

For either a limiting lattice or continuum minimizer $q$, the Euler equation
has a useful normalization. Write $\mathcal L_*$ for the positive limiting
Laplacian ($h_*^{-2}(4-A)$ on the lattice), and let $b_*=\tau_*+
\langle q,\mathcal L_* q\rangle$. Then
\[
 (\mathcal L_*+\tau_*-U)q=0,\qquad
 U=b_* |q|^2/\textstyle\int |q|^4,\qquad
 \tfrac12\int U^2= I_0(\tau_*)\quad(h_*=0).
\]
On the lattice the integral defining $U$ is a sum and
$h_*^2\sum U^2/2=I_{h_*}(\tau_*)$. The derivative is unrestricted since
one uses the homogeneous quotient with $\tau_*\|f\|^2$ in place of
$\tau_*$ before differentiating. One can take $q\ge0$ by the modulus
inequality. On the continuum $q$ is smooth and bounded by the equation,
$H^1\subset L^6$ and elliptic regularity. In both cases $U$ is bounded.
The arguments below need no uniqueness theorem.

\subsection{The lower density despite arbitrary exterior data}\label{ext:4.3}

Fix $h_n\to h_*\in[0,1]$, $s_n\to\infty$, $\lambda_n=h_n/\sqrt{s_n}$,
$l_n h_n\to\infty$ and $\tau_*>0$. In the next statements each chosen
accuracy allows a fixed neighborhood of $\tau_*$, then sufficiently large $n$.
Suppress the subscript $n$ and write $I_*=I_{h_*}(\tau_*)$.
For every $\epsilon>0$ and every Borel set $J$ in that neighborhood,
\begin{equation}\label{pt:lower}
 N(J)\ \ge\ h^2|J|\exp[-(I_*+\epsilon)s].
\end{equation}

Here is a box construction which does not require a gap for the exterior.
Choose $q,U$ as above. Take a cutoff $\chi$ equal to one on the centered
square of radius $A$, supported at radius $2A$, with slope $C/A$ in
rescaled coordinates. For $h_*>0$ choose these coordinates with spacing
$h_*$. The residual of $\chi q$ for $\mathcal L_*+\tau_*-U$ is $o(A^{-1})$
in $L^2$ as $A\to\infty$. In the continuum expand the Laplacian and use
the $L^2$ tails of $q,\nabla q$ with a smooth cutoff of second derivatives
$O(A^{-2})$. On the fixed lattice use the nearest-neighbor commutator
and the tail of $q$. Transfer to the current mesh by sampling $h\chi q$
in the continuum case and by keeping the finite vector in the other case.
Denote the normalized vector by $f$ and the potential on the enclosing
square $D_0$ of radius about $4A/h$ by $U_h$, sampled or copied as appropriate.
For fixed $A$ and $h_*>0$ the enclosing square may instead be fixed using
$h_*$. Finite differences converge on smooth compact sets. Thus
\[
 \|(h^{-2}(4-A_{\rm hop})+\tau-U_h) f\|_2
 \le o_A(A^{-1})+o_n(1)+|\tau-\tau_*|,
 \qquad h^2\sum_{D_0}U_h^2/2\le I_*+o_n(1).
\]
Here $A_{\rm hop}$ is adjacency. The first error times $A$ tends to zero.
Also $d_h(f)+\|U_h\|_\infty$ stays bounded.

Put $b=hU_h$ on the box. Require the mean-zero noise to have the form
$V^0=V^0_{\rm base}+\sqrt{s}(b-\langle b,e\rangle e)$, where the base field
admits the small gauge estimate at any fixed precision $\zeta>0$.
Its unshifted centered probability tends to one by removing a scalar
$O_{\Pr}(s^{-1/2})$ from the full field. Impose also
$|\langle b,V^0_{\rm base}\rangle|\le s^{1/4}$. By change of Gaussian
density the new event has probability at least
\[
 \tfrac12\exp[-s\|b-\langle b,e\rangle e\|^2/2-s^{3/4}].
\]
At $z_0=\sqrt{s}\langle b,e\rangle$, the diagonal contributed by the
shift to $K_h$ is exactly $-U_h$. Write $S_0=S-\alpha z_0$.
Uniformly over the exterior, $\dist(0,\operatorname{spec} S_0)$ is at most
\begin{equation}\label{pt:res}
 C\big(o_A(A^{-1})+o_n(1)+|\tau-\tau_*|+\zeta\big)=:\Delta .
\end{equation}
To see this, let $w=e^Y$ be the base gauge. If $S_0$ is invertible
put $g=S_0^{-1}wf$. Use a second cutoff $\theta$ equal to one on the
support and its neighbors, vanishing on the inner boundary and with slope
bounded independently of $A\ge10$. The local identity for $\theta g$, the
lower form bound and $\|U_h\|_\infty\le C$ give
\[
 \|w^{-1}\theta g\|_{1,h}^2\le C(\|g\|^2+\|g\|),\qquad
 \|v\|_{1,h}^2=\|v\|^2+d_h(v).
\]
Indeed the right side of the localized identity contains
$\Re\langle\theta^2g,w f\rangle$ and the cutoff error is $O(\|g\|^2)$.
The boundary correction has disappeared. Polarizing the small form error
in the $1,h$ norm and testing against $f$ gives
\[
 c\le \|wf\|^2=|\langle wf,S_0\theta g\rangle|
 \le C\big(o_A(A^{-1})+o_n(1)+|\tau-\tau_*|+\zeta\big)
          (\|g\|+\sqrt{\|g\|}).
\]
This proves \eqref{pt:res}, immediate also when $S_0$ is singular.
The finite spectrum of the deleted matrix is excluded as in \eqref{pt:schur}. The constants in the
two inequalities are independent of large $A$.

Consequently one crossing in \eqref{pt:schur} has
$|z-z_0|\le C A\sqrt s\,\Delta$. Use $C_0=D_0$ for that formula,
so the crossing contributes full weight. Choose $A$ large, then
$\zeta$ and the neighborhood small, then $n$ large. The Gaussian density
therefore pays at most $s\langle b,e\rangle^2/2+\epsilon s/2$ in its
negative logarithm. Combined with the preceding centered cost this gives
\eqref{pt:lower} by translation invariance and division by $|D_0|$.
The fixed area cost and the powers of $s$ are absorbed in the remaining
slack. No endpoint or interval subtraction appears in this proof.

\subsection{Rare cells and a single packet}\label{ext:4.4}\label{pt:packet}

For a square $D_0$ let $\Omega$ be the set on which the gauge comparison
holds at precision $\zeta>0$ for every test supported in $D_0$ with one
common multiplier $w$, $|\log w|\le\zeta$. This set is closed by
compactness and depends only on $V|_{D_0}$. Its Gaussian probability tends
to one for each fixed diameter in $L$ units. For $r>0$ let
\[
 \mathcal A(D_0,r)=\{ \dist_2(V|_{D_0},\Omega)> r\sqrt{s}\}.
\]
The Gaussian bound \eqref{gauge:distance} for the Euclidean distance gives
$\Pr(\mathcal A(D_0,r)^+)\le\exp[-(r^2/2-o(1))s]$,
since enlarging subtracts at most one from the threshold. Here it suffices
to use the Gaussian Lipschitz tail about the mean, with constant $1/2$
in the exponent. The mean of the distance is bounded by the same tail and
the atom of mass at least $1/2$ at zero.
On the complement write $V=V_{\rm base}+\Delta V$. For $f$ supported in
$D_0$ and normalized, the shift changes the form at $w f$ by at most
\begin{equation}\label{pt:charge}
 r e^{2\zeta}(h^{-2}\textstyle\sum |f|^4)^{1/2}.
\end{equation}
Choose $r_-<\sqrt{2I_*}$ as close as needed, then $\zeta$ small. By
\eqref{pt:action} and Lemma~\ref{pt:compact} the complement of
$\mathcal A(D_0,r_-)$ implies a positive Dirichlet gap
$K_h+\tau\ge g_\ast>0$ uniformly near $\tau_*$. This uses
$\tau_*>0$ to absorb the gauge error and holds for all sufficiently
large $n$. No bound on the size of $D_0$ enters the algebra.

Tile the torus by rectangles $C_i$ of sides between $BL$ and $2BL$,
where $B\ge10$ is a large fixed integer. Take $D_i$ to be the enlargement
by $2BL$ in all directions, inside a square of side $8BL$ which we use
as $D_i$. The overlap is bounded by a numerical constant. Write
$a_i=\|\one_{C_i}\psi\|^2$, and call $i$ active on $\mathcal A(D_i,r_-)$.
By the cutoff identity \eqref{fmm:ims} with $h^{-2}$ in place of $L^2$,
every eigenvector in $J$ satisfies
\[
 \sum_{i\ {\rm inactive}}a_i \le C/(g_\ast B^2).
\]
Indeed apply the gap to the eigenfunction multiplied by a cutoff equal
to one on $C_i$, supported in $D_i$ with an interior margin, and with
edge differences at most $C/(BL)$. Choose $B$ to make this sum smaller
than any fixed $\beta>0$. Applying \eqref{pt:marked} to the active squares
and summing now yields
\begin{equation}\label{pt:upper}
 N(J)\le h^2|J|\exp[-(I_*-\epsilon)s].
\end{equation}
Choose $r_-$ near the critical value and the H\"older loss small enough
for the given $\epsilon$. Arbitrarily large fixed $B$ is allowed.

There is a stronger conclusion. For each $\beta\in(0,1/10)$, outside a
subcount of intensity at most $h^2|J|e^{-(I_*+c)s}$, an eigenstate has
mass at least $1-3\beta$ on a single square of side $O(BL)$.
To see this consider the ordered pair sum of $a_i a_j$ for active cells
whose centers have distance greater than $20BL$. For distances at most
$D s L$, with $D$ fixed large, discard $a_j$ and use
\eqref{pt:marked} with the intersection of the two events. The boxes are
disjoint. The enlarged event has probability at most
$\exp[-(r_-^2-o(1))s]$ by independence. There are at most $C_D(1+s)^2$
partners per anchor. Choose $r_-^2>3I_*/2$ and take a small H\"older loss.
For larger distances split each tile into a bounded number (depending on $B$)
of the blocks of \eqref{fmm:corr}, use the product of the two norms to
dominate the product of squared norms and sum the exponential bound. The
physical window has measure $h^2 |J|$. Per unit area the contribution is
at most $C_B h^2 |J|(1+s)^C e^{-cD s}$. Taking $D$ large proves the same
exceptional bound for states with pair sum at least $\beta$. For the others,
averaging over the active first cell with its own mass gives an active
center for which active mass outside distance $20BL$ is at most
$\beta/(1-\beta)$. This proves the assertion.

\subsection{The profile in an arbitrarily thin window}\label{ext:4.5}\label{pt:profile}
For $h_*=0$ compare the step interpolation of the state after translation
and extension by zero from a centered fundamental square to the set of
continuum minimizers of \eqref{pt:action}. For $h_*>0$ compare the translated
vector in $\ell^2$ to the lattice minimizers there. At the lower edge use
the alternating phase in the translated lift. Let $\mathcal D$ be the
infimum of the distance over translations and minimizers, allowing any
constant phase. For every fixed $\gamma>0$ there are a neighborhood of
$\tau_*$ and $c_\gamma>0$ such that
\begin{equation}\label{pt:shape}
 N_{\mathcal D>\gamma}(J)\le e^{-c_\gamma s}N(J)
\end{equation}
for all Borel subsets $J$ of that neighborhood and sufficiently large $n$.

In fact, center a larger square $D_i'$ of radius $50BL$ at each tile
center. Take $r_+>\sqrt{2I_*}$, to be chosen close to it. The intensity
of states having mass $\ge 1-3\beta$ within $24BL$ of any such center
with $\mathcal A(D_i',r_+)$ is at most
$h^2 |J|\exp[-(I_*+c)s]$ by \eqref{pt:marked}. For all remaining
single packets put a cutoff equal to one on this inner square and vanishing
by $40BL$. Apply the gauge on $D_i'$ to the cut state $\chi\psi$.
Normalizing $w^{-1}\chi\psi$ gives $f$ with
\[
 \tau+d_h(f)
 \le C B^{-2}+C\zeta(1+d_h(f))+
       r_+e^{2\zeta}(h^{-2}\textstyle\sum|f|^4)^{1/2}.
\]
This follows from \eqref{pt:charge} and the same cutoff identity, with
$\|w^{-1}\chi\psi\|$ bounded below. Coercivity bounds $d_h(f)$ and bounds
the last square root away from zero. The action can therefore be made
arbitrarily close to $I_*$ from above. Indeed first make $r_+-\sqrt{2I_*}$
and $\beta$ small, then decrease $\zeta$ and increase $B$, then shrink
the neighborhood and take large $n$. The compactness lemma gives the
desired profile accuracy for $f$ (otherwise take a contradicting sequence).
The removed mass and the gauge cost at most $C(\sqrt\beta+\zeta)$ in norm.
Translations selected by compactness keep the packet inside a fundamental
square up to a vanishing error, since $lh\to\infty$ and the cut state
is supported on a fixed rescaled square. Finally use \eqref{pt:lower}
with accuracy smaller than the positive exceptional gaps. This order
avoids any assumption that the eigenfunction center is measurable before
the disorder is sampled.

In particular at $h_*=0$, for some $0<c<C<\infty$,
\[
 N_{\{r_{1/2}\notin[c/h,C/h]\}}(J)\le e^{-c' s}N(J).
\]
Compactness modulo translations gives uniform tightness for the minimizers,
and their bounded fourth norm makes the mass of small squares uniformly
small. The same argument gives a lower bound of $c/h^2$ on the number
of sites needed for half mass. At $h_*>0$ the bounded-radius upper bound
still holds. Use $1+r_{1/2}$ when discussing order-one lengths.

\subsection{A local density bound and very small cores}\label{ext:4.6}\label{pt:compactwindow}
In this subsection \(h=\lambda\), \(s=1\), and \(\tau=-u\) on the
positive energy branch. The same convention follows reflection.
Take \(J\subset[-T,T]\), \(T\ge1\), and \(lh\) above a fixed
constant. For \(0<h\le1/4\) and any fixed \(m\ge1\),
\begin{align}
 c e^{-CT^2}h^2|J|\le N(J)&\le C T h^2|J|,\label{pt:localdos}\\
 N_{\{r\le R\}}(J)&\le C_m T h^2|J|
              \big(h(R+1)\sqrt T\big)^m,\qquad R\ge0.\label{pt:smallcores}
\end{align}
In particular for fixed \(T,q>0\) one can choose \(b=b(T,q)>0\)
so that for small \(h\),
\begin{equation}\label{pt:compactdos}
 c_T h^2 |J|\le N(J)\le C_T h^2 |J|,\qquad
 N_{\{r\le b/h\}}(J)\le q N(J).
\end{equation}

\paragraph{Density.}
In the proof of \eqref{pt:marked}, a spectral shift of magnitude
at most \(T\) costs only \(CT\). Indeed translating the
Dirichlet count and the spectral bottom after removing the common
normal yields, in the proof of \eqref{fmm:trace},
\[
 \sum_{|u_i|\le b}\|\one_{C_0}f_i\|^2\le C T(1+b)W ,
\]
where \(W\) has all fixed moments uniformly, by the local bound at
zero shift. Here the change from \(L^2\) to \(h^{-2}\) is by a factor
between \(1/4\) and one. The estimate is uniform in the Schur boundary
term. Thus \eqref{pt:marked} holds with the extra factor \(CT\),
which proves the upper estimate after division by the tile area.

\paragraph{A marked density bound.}
We record the same argument for two uses below. On a finite torus
assume the indicators of \(\mathcal A_\tau,\mathcal A^+_\tau\)
are jointly Borel in the configuration and \(\tau\), allowing
dependence on the exterior. On each line \(V^0+ze\)
suppose that whenever \(\mathcal A_\tau\) holds at \(z\), the set
of \(z'\in[z-1,z+1]\) where \(\mathcal A^+_\tau\) holds has length
at least \(a_*\in(0,1]\). In the fixed geometry of \secref{ext:4.1},
for almost every \(\tau\),
\begin{equation}\label{pt:marked-density}
 \frac{d}{d\tau}\E\!\sum_{\tau_j\le\tau}
 \one_{\mathcal A_{\tau_j}}\|\one_{C_0}\psi_j\|^2
 \le C_\epsilon(1+|\tau|)a_*^{-1}
             \Pr(\mathcal A^+_\tau)^{1-\epsilon}.
\end{equation}
Indeed, condition on all coordinates except \(z\).
At a contributing root in \eqref{pt:schur} the conditional
probability \(p\) of the enlarged event is at least
\(ca_*\exp(-(|z|+1)^2/2)\). Hence
\(\phi(z)\le C_\epsilon a_*^{-1}p^{1-\epsilon/2}e^{-c_\epsilon z^2}\).
Use the preceding trace bound with \(T=1+|\tau|\) in each shell
and average by H\"older as in \eqref{pt:marked}. The asserted
inequality concerns densities at the integration energy, so it
requires no simultaneous event over energies.

\paragraph{Lower density.}
With probability at least \(1/2\) in the residual field on \(D_0\),
the unshifted Dirichlet matrix \(K^0\) at \(\tau=z=0\)
has a multiplier \(w\) with \(w,w^{-1}\) bounded by a fixed constant and
\[
 c d_h(f)-C\|f\|^2\le\langle wf,K^0 wf\rangle,\qquad
 |\langle wf,K^0 wf\rangle|\le C(d_h(f)+\|f\|^2).
\]
Indeed the unrestricted two-sided bound of Proposition~\ref{gauge:form}
and a bound on the common normal hold jointly with at least this
probability. Subtracting its shift preserves the bounds with adjusted
constants. On a sufficiently large fixed scaled square take normalized samples \(f\) of a smooth interior bump
with \(d_h(f)\le C\), put \(v=wf\) and choose \(\theta=1\) on its
support and neighbors, vanishing near the boundary with bounded
scaled slope. If the Schur matrix \(S\) is singular there is already
a root at zero. Otherwise put \(g=S^{-1}v\). The localization
identity and lower bound imply
\[
 d_h(w^{-1}\theta g)+\|w^{-1}\theta g\|^2
       \le C(\|g\|+T\|g\|^2).
\]
Since \(\theta S v=S v\), polarization of the upper form bound gives
\[
 c\le\|v\|^2=|\langle v,S\theta g\rangle|
       \le C(\sqrt{\|g\|}+T\|g\|).
\]
Hence \(\|S^{-1}\|\ge c/T\). Some root \(z=u_i/\alpha\)
has \(|z|\le CT\) for every admissible exterior, since
\(\alpha\asymp1\). In \eqref{pt:schur} with \(C_0=D_0\) this
root contributes at least \(c e^{-CT^2}\). Take expectation and
divide by \(|D_0|\asymp h^{-2}\).

\paragraph{Radius.}
Set \(y=h(R+1)\sqrt T\). We may assume \(y\) is below a small
absolute constant, using \eqref{pt:localdos} otherwise. Cover by
disjoint tiles with sides between \(L\) and \(2L\), each padded
by at least \(6L\) sites in a square of side \(O(L)\). On the
padded square let \(W_{\min}\) be the least constant admitting
the multiplier and lower form bounds of \eqref{gauge:moment-form}.
Its sublevel events are closed by compactness of the allowed
log multipliers. It has all fixed moments. Call the tile bad if
\(W_{\min}>K=y^{-1/8}\). The scalar translation in
\eqref{pt:marked} changes the pencil by a bounded multiple of the
identity for a unit translation, so keeping the same multiplier
changes the admissible constant by at most a fixed factor in either
direction. The unit enlargement of the bad event is contained in
\(\{W_{\min}>K/C\}\) of probability \(O_p(K^{-p})\) for every fixed \(p\).

On a good tile use a realizing multiplier \(w\) and cut off the
normalized state by \(\chi\) equal to one on the tile, vanishing
near the padded boundary, with slope
\(O(h)\) inside its enlargement. For \(f=w^{-1}\chi\psi\) the
localization identity gives
\[
 \|f\|^2\le K,\qquad K^{-1}d_h(f)\le T+C+K\|f\|^2,\qquad
 d_h(f)\le C T K^3 .
\]
By \(h^{-2}\sum|f|^4\le C\|f\|^2d_h(f)\) and Cauchy--Schwarz,
the mass in any radius \(R\) ball on this tile is at most
\(C y K^3=C y^{5/8}\). Such a ball meets boundedly many tiles.
A state with \(r\le R\) must therefore put at least \(1/4\)
of its mass on bad tiles. Apply the extended \eqref{pt:marked}
with \(\epsilon=1/2\) to the bad tiles. Their expected spectral
mass per tile is at most \(C_p T |J| K^{-p/2}\). Sum over tiles
and take \(p=16m\) to obtain \eqref{pt:smallcores}.

\section{Infinite volume and the limiting radius}\label{ext:5}\label{sec:plane}

\subsection{Transporting local estimates}\label{ext:5.1}
All inequalities for the unmarked count, and all upper bounds on the
spectral mass of a fixed finite set multiplied by the indicator of a
fixed local disorder event, pass to the plane. Indeed couple a growing
torus to the plane at fixed parameters as in Section~\ref{fmm:section}.
The indicators on the two spaces agree eventually. Testing with continuous
compactly supported energy functions gives convergence by the spectral
theorem and dominated convergence. Inequalities between locally finite
measures thus pass on open intervals of validity, then to all their Borel
subsets by regularity. Endpoints carry zero expected spectral mass by
single-site averaging. In particular this gives the lower bound
\eqref{pt:lower} and the marked local estimate \eqref{pt:marked}.
For two disjoint boxes at a prescribed finite separation the same argument
applies to their intersection event.

Here are the details that turn these local facts into plane estimates on
whole eigenfunctions. Use the full family in the exterior region by
Proposition~\ref{fmm:prop}. At bounded displacement one may use just the
point spectrum. For a deterministic tiling by translates of a fixed
square $C$ and a nonnegative covariant assignment $w_j(i)$ to tile $i$
and eigenstate $j$ in the window, one has
\begin{equation}\label{plane:transport}
 \frac1{|C|}\E\sum_j\|\one_C\psi_j\|^2
              \sum_i w_j(i)
   =\frac1{|C|}\E\sum_j w_j(0).
\end{equation}
Indeed translate the term indexed by $i$ so its tile is at the origin,
sum the resulting masses over all tiles, and use Tonelli's theorem. For a
translation-invariant restriction the intensity with $\|\one_C\psi_j\|^2/|C|$
is the intensity rooted at the origin. The identity only requires covariance
under tile translations of $w$. It therefore suffices to majorize a
translation-invariant indicator by a sum over tile witnesses. In the
lower-edge case all assignments use absolute values or local staggering
up to a constant phase.

For clarity, the witnesses in Sections~\ref{pt:packet}--\ref{pt:compactwindow}
are, successively, the active mass $a_i\one_{\{i\text{ active}\}}$,
the ordered pair sum anchored at $i$, the mass within $24BL$ of a center
whose large box is exceptional, and the mass on a bad tile. The
deterministic estimates bounding indicators by fixed multiples of their
sums apply to square-summable eigenfunctions by summing nonnegative
quantities. The near-pair contribution in \eqref{plane:transport} uses
the preceding local transfer. The far-pair contribution uses the
plane version of \eqref{fmm:corr}, summed over partners. Thus all
the ratio estimates stated there hold on the plane. This argument does
not require following one eigenvalue through changes of volume.

\subsection{A sharp constant in the continuum regime}\label{ext:5.2}
For $\tau_*=1$, equality in the continuum action requires both equality
in the sharp interpolation inequality and $\|\nabla f\|_2^2=1$.
The characterization of the optimizers
\cite[Theorem 22]{Lewin}, see also \cite{Weinstein,Kwong}, gives
exactly the translates and constant phases of $q$.
Indeed testing the equation for $Q$ against $Q$ gives
$\|\nabla Q\|_2^2+\|Q\|_2^2=\|Q\|_4^4$. Varying the spatial dilation
in its stationary functional
$\frac12(\|\nabla Q\|_2^2+\|Q\|_2^2)-\frac14\|Q\|_4^4$ gives
$\|Q\|_2^2=\frac12\|Q\|_4^4$, hence the required scale. The variation
can equivalently be tested with cutoffs tending to one, using the
integrable energy densities. For $\tau_*>0$ the normalized profile
is $\sqrt{\tau_*}\,q(\sqrt{\tau_*}\,\cdot)$.

For a normalized continuum function $f$ put
\[
 m_f(t)=\sup_{z\in\R^2}\int_{z+[-t,t]^2}|f|^2 .
\]
Then $\sup_t|m_f(t)-m_g(t)|\le2\|f-g\|_2$ for normalized functions.
For $q$, the supremum at fixed positive $t$ is attained since masses
of translated squares are continuous and tend to zero at infinity.
Positivity implies strict increase, and absolute continuity of the
integral implies continuity on finite intervals. Thus $r_\square$ is
the unique solution of $m_q(t)=1/2$. A lattice box of radius $R$ maps
to a square of radius $h(R+1/2)$ for the step interpolation.
Conversely a continuous square of radius $t$ meets only cells lying
in a lattice box of radius at most $t/h+2$. On a torus, work in the
centered lift used in the profile proof. The approximating translated
profile can be taken in a fixed bounded region for each tolerance,
because the cut vector is supported there. The mass outside a larger
fixed square is then arbitrarily small. A wrapping square of any fixed
rescaled size misses this central region for large $lh$. These observations
sandwich $hr$ between $r_\square-\epsilon$ and $r_\square+\epsilon$ for
sufficiently small mesh and profile error. This proves
Theorem~\ref{main:rare}. The order-one claim of
Theorem~\ref{main:lattice} follows by taking $h=1$, $s=\lambda^{-2}$
and $\tau_*=\delta$ in Section~\ref{sec:point}.

\subsection{A fixed positive displacement above the threshold}\label{ext:5.3}
For $s_0\le d/\lambda^2\le T$ apply \eqref{fmm:corr} with
$s=s_0$ and $\tau_0=1$. Tile by squares of side comparable to $L$.
If the radius exceeds $KL$ with $K\ge20$, for each tile at least half
the mass is on tiles at center distance at least $KL/2$. The ordered
sum of products of the two tile masses over these pairs is at least
$1/2$. Bound the product by the product of the two norms. By summing
\eqref{fmm:corr}, the intensity of such states is at most
$C_{s_0}|I| e^{-cK}$, with the same estimate on the plane by
\eqref{plane:transport}. Division by \eqref{pt:compactdos} and a choice
of $K$ prove the last assertion of \eqref{eq:A} in this subrange for intensity sampling.

\subsection{What the normalization gives}\label{ext:5.4}
On each finite torus, splitting $V$ along the unit constant vector makes
each eigenvalue a translate by $\lambda Z/l$ with the same eigenvectors,
where $Z$ is standard Gaussian independent of the centered field.
Any fixed eigenvector restriction therefore has a continuous density
and the unrestricted density is everywhere positive. The inequalities
between such measures on an open energy interval hold for their
densities at \emph{every} energy there. The exterior estimates on the plane at this stage concern almost-everywhere densities.

There is also an elementary conversion to a random fraction for
intervals of positive intensity. Write $n$ for the total count, $n_F$ for the exceptional
count. Resampling one coordinate changes $n$ by at most two by
interlacing. The bounded differences estimate gives
\begin{equation}\label{plane:fraction}
 \E\frac{n_F}{n\vee1}
 \le 2\frac{\nu_F(I)}{\nu(I)}+\exp[-c l^2\nu(I)^2].
\end{equation}
Indeed on $n\ge\E n/2$ use $2n_F/\E n$. On its complement use one
and apply the exponential bound for the martingale revealing the
$l^2$ coordinates, whose differences have conditional range at most two.
The extra term can matter for rare windows. An unrestricted assertion
on the number of levels in a sample would require additional hypotheses.

\section{Concentration on one site far from the band}\label{ext:6}\label{sec:veryhigh}

We give a direct proof uniform up to arbitrarily large energies. Work
at positive energy $v\ge v_0$ with $v_0$ a sufficiently large numerical
constant, $0<\lambda\le\lambda_0\le1$, on the plane and on tori of
side at least $500$. Choose $\lambda_0^{-2}\ge s_0(1)$ in Theorem~\ref{main:decay}. The proof for the negative side uses $-H$.
Write $g_\lambda(t)=e^{-t^2/(2\lambda^2)}/(\sqrt{2\pi}\lambda)$.
There is an absolute $C$ such that
\begin{equation}\label{high:den}
 \frac{1}{C\lambda}\exp\left[-\frac{v^2/2+C(v+1)}{\lambda^2}\right]
 \le \rho_\lambda(v)\le 2g_\lambda(v-\sqrt v).
\end{equation}
Moreover as measures on this range
\begin{equation}\label{high:rad}
 d\nu_{\{r>0\}}(v)\le e^{-c v^2/\lambda^2}\,d\nu(v).
\end{equation}

For the lower bound use \eqref{pt:schur} in physical units on
a three-by-three square. Decompose the noise along the unit constant
vector $e$ and its orthogonal complement. Put $b=(v/\lambda)\delta_0$
at the center. Require the centered noise to be within Euclidean
distance one of $b-\langle b,e\rangle e$. This costs at most
$\|b-\langle b,e\rangle e\|^2/2+C(v/\lambda+1)$ in negative log
probability by integrating the eight-dimensional Gaussian density on
that ball. At $z_0=\langle b,e\rangle$ the Schur complement of $v-H$
applied to $\delta_0$ has norm at most $2+\lambda$ independently of
the exterior, since the correction acts only on boundary sites.
The slope in $z$ has absolute value $\lambda/3$, so a crossing lies
within $3(2+\lambda)/\lambda$ of $z_0$. Pay its Gaussian density and
use the full square in the averaging rule. Dividing by nine proves
the first bound. This is a pointwise integration in $v$, so the center
of the imposed ball may depend on the energy.

For the upper estimate let $D_v=\{x:\lambda V_x\ge v-\sqrt v\}$.
Every eigenfunction at $v$ has mass at least $1-16/v$ in $D_v$,
by $\|(v-\lambda V)\psi\|\le4$. A one-site version of the same rule
bounds the expected spectral mass of site $x$ restricted to $x\in D_v$
by $g_\lambda(v-\sqrt v)\,dv$. With another specified site
$y\ne x$ required to belong to $D_v$ there is an additional factor
at most $e^{-(v-\sqrt v)^2/(2\lambda^2)}$ by independence of $V_y$
from $V_x$, since the first bound is uniform after conditioning.
These local statements pass to the plane by testing on fixed intervals
with the threshold frozen at their lower endpoints and refining the
partition. Equality at the threshold causes no loss by taking a
slightly smaller threshold first. Equivalently, apply the local
estimate for each rational constant threshold and take monotone limits
through a countable family.

If $r>0$, each individual mass $a_x=|\psi(x)|^2$ is below $1/2$.
Thus $\sum_{x\ne y,\ x,y\in D_v}a_x a_y$ is at least
$(1-16/v)(1-16/v-1/2)$. For pairs at distance at most $K v^2/\lambda^2$,
discard $a_y$ and apply the preceding two-site bound. For farther
pairs use \eqref{fmm:corr} with $h=1$, $s=\lambda^{-2}$, absorbing
a polynomial in $\lambda^{-1}$ and the distance. Summing by distance
and using \eqref{plane:transport} with singleton tiles on the plane,
we obtain an upper density bound for the exceptional states of
\[
 C(1+v/\lambda)^C
 \left(e^{-(v-\sqrt v)^2/\lambda^2}+e^{-c K v^2/\lambda^2}\right).
\]
The distance cutoff is measurable in energy, so it may be applied
to the individual pair measures before summation. Take $K$ large and
then $v_0$ large. Division by the first bound in \eqref{high:den}
proves \eqref{high:rad} and finishes Theorem~\ref{main:lattice}.
\par
\clearpage
\edgepart{Comparison of lattices and spectral tests}\label{part:test}
\section{Comparing two Gaussian meshes}\label{proxy}
\subsection{Result}\label{ss:proxy:1}

We compare real inverses in operator and Hilbert--Schmidt norm. The centering must use the Gaussian reference law on both meshes, even in the presence of tile densities.

Write \(r=Nh,\ r'=N'h'\), \(0<h\le h'\le1\), \(n=\min(N,N')\). Assume \(n\) sufficiently large, \(r,r'\asymp R\), \(R\ge2\), and
\begin{equation}
\fit{
|r-r'|\le C R h'\le C'R^2/n.
}\label{disp:proxy:1}
\end{equation}
This includes rounding each lattice side by \(O(1)\) sites. It also allows rounding by \(O(1)\) sites \textbf{per tile} in a square array of \(O(R)\) tiles per side. Fix a deterministic real \(u\) with \(|u|\le C(1+\log R)^2\). On the unit torus let \(W\) be real white noise under the reference law \(\mathbb P\). For \(x\in(\mathbb Z/N)^2\), put \(C_x=x/N+[0,1/N)^2\) and
\[
\nfit{
V_x=N W(C_x),\qquad
 K_N=h^{-2}(4-A-hV)+c_h-u,\qquad c_h=(2\pi)^{-1}\log(1/h).
}
\]
Use the same \(W\) for the other mesh. Equip the grid with probability measure \(m_N\) and use the isometry \(J_N\) to step functions constant on \(C_x\). The singular values are the same in counting measure, where the isometry instead takes a unit basis vector to \(N\mathbf1_{C_x}\).

Allow a law \(\nu\) under which the restrictions of \(W\) to a partition into tiles are independent, each of density at most 3 relative to its Gaussian reference. Tiles have bounded diameter in scaled units and any unit ball meets a bounded number of tiles, as for a partition into scaled 100-squares. This includes tilting just the fine variables in tiles made of fine cells and filling in the orthogonal white-noise residual by the reference law. With common tile boundaries, coarse tile marginals are independent and their densities are conditional expectations of the fine densities, hence at most 3. One may take \(N=M_0\ell,\ N'=M_0\ell'\) with \(M_0\) tiles per side and \(\ell,\ell'\) rounded versions of \(100/h,100/h'\). The estimates below do not require nested cells.

Set \(\mathcal R_N=J_N K_N^{-1}J_N^*\). For every \(b>0\), except on a set of \(\nu\)-probability at most \(R^{-b}\),
\begin{equation}
\fit{
\|\mathcal R_N-\mathcal R_{N'}\|_{\rm op}
   \le C_bR^{C_b} n^{-1/128},\qquad
 \|\mathcal R_N-\mathcal R_{N'}\|_{\rm HS}
   \le C_bR^{C_b} n^{-1/256}.
}\label{disp:proxy:2}
\end{equation}
Thus \(h'\le R^{-A_b}\) makes both errors at most \(R^{-b}\). Constants are independent of the mesh ratio and the tile densities. The probability statement is for each fixed \(u\), with uniform constants. In particular it applies when \(\log R=O(k^{.91})\) and \(\log(1/h')\asymp k^{.95}\). The conclusion controls all \(L^2\) blocks simultaneously. Fine sets can be covered by the coarse cells they meet, enlarging physical squares by \(O(h'+|r-r'|)\) after matching coordinates. The claim concerns the real base operator. Point sources require a separate argument in \secref{point-bridge}.

\subsection{Exact form and finite part}\label{ss:proxy:2}

Use unit-torus coordinates throughout, including in H\"older and Fourier Sobolev norms. Use least absolute representatives, choosing one endpoint for even \(N\). Put \(D_{j,\pm}=N(\tau_{\pm e_j/N}-1)\), \(D_j=D_{j,+}\),
\[
\nfit{
L_N=\sum_j D_j^*D_j,\quad
 \rho_N(k)=4N^2\sum_j\sin^2(\pi k_j/N),\quad
 \xi=NV,\quad
 Y=r(r^2+L_N)^{-1}\xi .
}
\]
Thus \(r^{-2}L_NY=\xi/r-Y\). Define
\[
\nfit{
Q=\tfrac12\sum_{j,\pm}|D_{j,\pm}Y/r|^2,\quad
 d_N(r)=\mathbb E_{\mathbb P} Q_x=\sum_k\frac{\rho_N(k)}{(r^2+\rho_N(k))^2},
 \quad Z=Q-d_N(r),\quad d=c_h-d_N(r).
}
\]
Apply the bond expansion in the proof of \eqref{gauge:identity} with the present mass \(r^2\) in the denominator defining \(Y\). In particular the linear term from the conjugated kinetic form is \((r^{-2}L_N Y)e^{2Y}\), cancelling the \(\xi/r\) part of the potential. This gives
\begin{equation}
\fit{
a_N(v,w):=\langle e^Yv,K_Ne^Yw\rangle
  =\sum_j\langle D_jv,A_jD_jw\rangle+
   \langle v,e^{2Y}(d-u-Y-Z-\mathcal E)w\rangle,
 \quad A_j=r^{-2}e^{Y+\tau_{e_j/N}Y}.
}\label{disp:proxy:3}
\end{equation}
Here \(\mathcal E_x=h^{-2}\sum_{y\sim x}(e^{Y_y-Y_x}-1-(Y_y-Y_x)-(Y_y-Y_x)^2/2)\). In particular
\[
\nfit{
\|\mathcal E\|_\infty\le Cr^{-2}e^{2\|Y\|_\infty}[Y]_{3/4}^3 N^{-1/4}.
}
\]
The deterministic cancellation occurs before multiplication by a test.

For a numerical constant \(c_0\) shared by both meshes, set \(s_k=4\pi^2|k|^2\), \(g_r(s)=s/(r^2+s)^2-1/s\). Then
\begin{equation}
\fit{
d=-\frac{\log r}{2\pi}-c_0-\sum_{k\in\mathbb Z^2\setminus\{0\}}g_r(s_k)+O((1+R^2)/N).
}\label{disp:proxy:4}
\end{equation}
On the frequency square the difference \(\sum_{k\ne0}1/\rho_N(k)-\sum_{k\ne0}1/s_k\) is the Riemann sum for
\((4\sum_j\sin^2\pi t_j)^{-1}-(4\pi^2|t|^2)^{-1}\). This function is bounded and its gradient is \(O(1/|t|)\). Summing the cell errors by rings, excluding the origin and allowing a boundary strip, gives \(O(N^{-1})\) error. For \(\sum1/s_k\) the differences from the integrals on unit cells away from zero have a summable \(O(|k|^{-3})\) bound, with tail \(O(N^{-1})\). The integral between concentric squares of sides 1 and \(N\) is \((2\pi)^{-1}\log N\), and a half-cell displacement of the outer square costs \(O(N^{-1})\). Finally \(|g_r(s)|\le Cr^2s^{-2}\), \(|g_r'(s)|\le Cr^2s^{-3}\), \(|\rho_N-s_k|\le C|k|^4/N^2\). The mass correction therefore costs \(O(R^2(1+\log N)/N^2)\) including the tail. This proves \eqref{disp:proxy:4}. Since \(|\partial_r g_r(s)|\le4r/s^2\), the two offsets differ by at most \(CR^3/n\) by \eqref{disp:proxy:1}. An \(O(1)\) determination of the finite part alone would not suffice.

\subsection{Random estimates under tile laws}\label{ss:proxy:3}

Below \(P\ge1\) is allowed to increase a finite number of times, with \(\|P\|_{L^p(\nu)}\le C_pR^{C_p}\) for every fixed finite \(p\). No microscopic factor is permitted in \(P\).

For any linear or reference-centered quadratic Gaussian polynomial \(X\), the \(L^p(\nu)\) norm for \(p\ge2\) is at most \(C p R^2\|X\|_{L^2(\mathbb P)}\). In fact split the reference Wick expansion by the set of tiles used, of cardinality at most two. Different sets give orthogonal pieces under \(\mathbb P\). Each piece incurs density at most 9 and the Gaussian \(L^p/L^2\) bound \(Cp\) from diagonalization (the proof in \S\ref{ext:2}). Triangle and Cauchy--Schwarz over \(O(R^4)\) pieces prove the assertion. For linear terms the factor is \(C\sqrt p R\).

We will use
\begin{equation}
\fit{
e^{\|Y\|_\infty}+[Y]_{3/4}+\|Z\|_{H^{-1/8}}\le P.
}\label{disp:proxy:5}
\end{equation}
Under \(\mathbb P\) the \(L^2\) increment of \(Y\) over unit-torus distance \(s\) is at most \(C R s^{7/8}\) by summing the squared multiplier against \(\min(1,|k|^2s^2)\). Thus under \(\nu\) the \(L^p\) bound is \(CR^2\sqrt p\,s^{7/8}\). The net argument of Lemma~\ref{gauge:fields} gives \(\|[Y]_{3/4}\|_p\le CR^2\sqrt p\). At scale \(2^{-j}\) use exponent \(p+j+1\) over \(O(2^{2j})\) pairs and sum \(C R^2 2^{-j/8}\sqrt{p+j+1}\).

For the exponential, a point bound independent of \(R\) is important. Write \(Y_x=h^{-1}\sum_y M(x-y)V_y\) with \(M=(1+h^{-2}(4-A))^{-1}\) in kernel notation. Then
\begin{equation}
\fit{
\sum_z e^{c h |z|_{\rm per}}|M(z)|^2\le C h^2.
}\label{disp:proxy:6}
\end{equation}
On the infinite lattice shift the Fourier multiplier \(h^2/(h^2+4-2\sum_j\cos t_j)\) by \(i\epsilon h(\pm1,\pm1)\) for small fixed \(\epsilon\). The real part of the denominator along this shift dominates \(c(h^2+|t|^2)\) on \([-\pi,\pi]^2\). Contour shift and Parseval in all four signs give the exponential weighted bound, since the integral of \(C h^4/(h^2+|t|^2)^2\) is \(O(h^2)\). Periodize by summing over \(z+N\ell\) and apply Cauchy--Schwarz with a smaller exponential weight, using \(\sum_\ell e^{-c h |z+N\ell|}\le C\) as \(Nh\gtrsim1\).

If \(s_T^2\) is the reference variance of the part of \(Y_x\) using tile \(T\), \eqref{disp:proxy:6} gives \(\sum_T e^{c\,{\rm dist}(x,T)}s_T^2\le C\) in scaled distance, also for cells cut by tiles by splitting their areas. Hence \(\sum_T s_T\le C\). The one-tile density bound and triangle give \(\|Y_x\|_{L^p(\nu)}\le C\sqrt p\). Cover with an \(R^{-4}\)-net of \(O(R^8)\) grid points. The worst additional fluctuation is bounded by \(CR^{-3}[Y]_{3/4}\), with \(L^p\) norm \(O(\sqrt p)\). Taking exponential moments and summing over the net proves the first term of \eqref{disp:proxy:5}.

For \(Z\), each directed gradient on \(\xi\) has multiplier
\[
\nfit{
G_{j,\pm}(k)=\frac{N(e^{\pm2\pi i k_j/N}-1)}{r^2+\rho_N(k)},\qquad
 |G_{j,\pm}(k)|\le C\langle k\rangle^{-1}.
}
\]
As in \eqref{gauge:wick}, Wick pairing gives
\begin{equation}
\fit{
\mathbb E_{\mathbb P}|\widehat Z(k)|^2
  \le C\sum_{p+q=k\bmod N}\langle p\rangle^{-2}\langle q\rangle^{-2}
  \le C\langle k\rangle^{-2}\log(2+|k|).
}\label{disp:proxy:7}
\end{equation}
Use the quadratic tile bound and Minkowski on the weighted square sum. The extra weight \(\langle k\rangle^{-1/4}\) makes the sum finite and proves \eqref{disp:proxy:5}.

\subsection{Comparison including folded frequencies}\label{ss:proxy:4}

Take \(m=\lfloor n^{1/16}\rfloor,\ j_*=\lfloor n^{1/4}\rfloor\), with \(n\) large. Let \(P_m\) denote the sharp cutoff \(|k|_\infty\le m\). The reference \(L^2\) distance of \(\widehat\xi_N(k)\) and \(\widehat\xi_{N'}(k)\) is at most \(C|k|/n\), by integrating the difference of the two cellwise sampled characters against \(W\). For \(|k|_\infty\le j_*\), the multipliers \(r/(r^2+\rho_N(k))\) and \(G_{j,\pm}(k)\) differ from their primed analogues by at most \(CR^3/n\). This follows from \eqref{disp:proxy:1}, the sine error in \eqref{disp:proxy:4}, and \(|N(e^{\pm 2\pi i k_j/N}-1)\mp 2\pi i k_j|\le C|k|^2/N\). With the sampled noise included the reference \(L^2\) errors for these linear coefficients are still \(O(R^3/n)\) by the decay of the multipliers.

In \(\widehat Z(k)\) for \(|k|_\infty\le m\), retain only pairs with both frequencies of max norm at most \(j_*\). Then \(p+q=k\) literally. There are \(O(j_*^2)\) pairs. The reference \(L^2\) cost per pair of comparing the Wick products is \(O(R^3/n)\), by the linear bounds and Gaussian fourth moments. For the discarded pairs the two torus distances are comparable by the triangle inequality, including sums wrapped through the edge of the frequency square. By \eqref{disp:proxy:7} restricted to those pairs their total variance on either grid is \(O(j_*^{-2})\). This argument includes \(k=0\), where subtracting the reference mean is essential. Thus
\[
\nfit{
\|\widehat Z_N(k)-\widehat Z_{N'}(k)\|_{L^2(\mathbb P)}
 \le C(R^3 j_*^2/n+j_*^{-1})\le C R^3 n^{-1/4}.
}
\]
These coupled differences are still Gaussian polynomials of degree at most two under the reference, so the tile bounds apply to the differences themselves.

In step-function coordinates this gives
\begin{equation}
\fit{
\begin{aligned}
 \|J_NY_N-J_{N'}Y_{N'}\|_\infty&\le P m^{-3/4},\\
 \|J_NP_mZ_N-J_{N'}P_mZ_{N'}\|_\infty
    &\le P(m^2 n^{-1/4}+m^3/n),\\
 \|P_mZ_N\|_2&\le P m^{1/8},\qquad
 \|(1-P_m)Z_N\|_{H^{-1/4}}\le P m^{-1/8}.
 \end{aligned}
}\label{disp:proxy:8}
\end{equation}
For the first line smooth \(Y\) by the product Fej\'er means of order \(m\). The one-dimensional kernel on the grid has mass one and is bounded by \(Cm(1+m|t|_{\rm per})^{-2}\), so the uniform smoothing cost is \(C[Y]_{3/4}m^{-3/4}\). For the smoothed difference sum the coefficient errors and the cell phase errors \(O(m/n)\) over \(O(m^2)\) frequencies, using Minkowski for all fixed moments. The second line follows by the same summation with the sharp cutoff and \eqref{disp:proxy:7}. The last line follows from \eqref{disp:proxy:5}.

Identify low tests across meshes by their Fourier coefficients. For \(\|v\|_{H^1},\|w\|_{H^1}\le1\) with frequencies in \(P_m\), one has
\begin{equation}
\fit{
|a_N(v,w)-a_{N'}(v,w)|\le P m^{-1/8},\qquad
 \|J_N(e^{Y_N}v)-J_{N'}(e^{Y_{N'}}v)\|_2\le P m^{-3/4}.
}\label{disp:proxy:9}
\end{equation}
Here are details of the form estimate. On either grid the multiplier argument in the proof of Lemma~\ref{gauge:product}, applied directly to \(e^{2Y}\) and then polarized and scaled, gives
\begin{equation}
\fit{
\|e^{2Y}\bar v w\|_{H^{1/4}}\le
 C\|e^{2Y}\|_{C^{3/4}}\|v\|_{H^{3/4}}\|w\|_{H^{3/4}} .
}\label{disp:proxy:10}
\end{equation}
Keep the H\"older norm on the right, bounded by \(P\) using \eqref{disp:proxy:5}. This avoids exponentiating the unit-coordinate H\"older seminorm. In particular \(\|v\|_4\le C\|v\|_{H^{3/4}}\) by taking \(Y=0\). Thus the high part of \(Z\) costs \(P m^{-1/8}\) by duality. For a low test \(v\) the step extensions differ in supremum norm by \(O(m^3/n)\) and their forward gradients by \(O(m^4/n)\), by summing character and multiplier errors. The gradients have bounded \(L^2\) norms. The step extensions of \(A_j\) differ by \(P m^{-3/4}\) by \eqref{disp:proxy:1}, \eqref{disp:proxy:5}, \eqref{disp:proxy:8}, including the one-step translations. This handles the kinetic term. The two extensions of \(e^{2Y}\bar v w\) differ in \(L^2\) by \(P m^{-3/4}\) by the \(L^4\) bound. For the low \(Z\) term multiply this error by \(P m^{1/8}\), then use the second line of \eqref{disp:proxy:8} on the remaining difference. Formula \eqref{disp:proxy:4} and the Taylor bound after \eqref{disp:proxy:3} handle the other terms. This proves \eqref{disp:proxy:9}.

\subsection{Real spectral cutoffs under the tilted law}\label{ss:proxy:5}

For \(0<q<1\) we have
\begin{equation}
\fit{
\mathbb E_\nu\|K_N^{-1}\|_{\rm HS}^q\le C_q R^4(1+|u|)^{C_q}.
}\label{disp:proxy:11}
\end{equation}
For large \(R\), cover with \(O(R^2)\) squares of radius \(10L_0,\ L_0=\lceil h^{-1}\rceil\). For a pair of centers at distance at most \(32L_0\), use the square \(D\) of radius \(50L_0\) at the first. Otherwise use the union of the two separated squares of radius \(14L_0\). Replace the laws on all tiles meeting cells of \(D\) by the Gaussian reference for this nonnegative block moment, at cost \(3^{O(1)}\). Now the mesh variables in \(D\) are independent standard normals independent of all mesh variables outside \(D\), even if some exterior cells meet the replaced tiles.

Condition on the exterior and on the residual after removing the average over \(D\). The random additive shift \(t\) in the pencil on \(D\) is independent Gaussian of standard deviation \(h^{-1}/\sqrt{|D|}\asymp1\). Its Schur complement is \(S+tI\) with arbitrary self-adjoint boundary correction. Use \S\ref{ext:3}, the proof of \eqref{fmm:trace}--\eqref{fmm:two}, specifically the interior trace estimate \eqref{fmm:trace} and the two-sided conditional moment \eqref{fmm:two}. The pair is inside the allowed interiors. The residual Dirichlet counts on each component have all fixed moments polynomial in \(1+|u|\) by the local gauge proposition at \(s=1,\lambda=h\) and the proof of (D2) in \S\ref{ext:3}, since removing the average and shifting by \(-u\) cost at most \(C(1+|u|+|t|)\) in the count coefficient. Replacing \(L_0^2\) by \(h^{-2}\) changes the localization error and scaling only by bounded factors. Neither a positive gap nor (D1) is used. The result is a bound \(C_q(1+|u|)^{C_q}\) for the block moment. Sum over the pairs using subadditivity. On a bounded range of smaller \(R\), replace all tiles at bounded cost and use the same conditional estimate with \(D\) the torus, interior the entire torus and the linear count from \eqref{disp:proxy:12} below with the mean removed. The shift standard deviation is then \(1/r\asymp1\) on that range. If the upper bound is \(C>1\), use the shell weight \(C'e^{-j^2/(2C^2)}\) at \(j\le |t|<j+1\) in the proof of \eqref{fmm:two}. The count part of \eqref{disp:proxy:12} follows solely from \eqref{disp:proxy:3}, \eqref{disp:proxy:5}, \eqref{disp:proxy:10} and the min--max principle before using \eqref{disp:proxy:11}, and is unchanged up to a factor polynomial in the removed scalar. This proves \eqref{disp:proxy:11}. All real inverses at fixed energy exist almost surely by absolute continuity.

\subsection{High-frequency control and conclusion}\label{ss:proxy:6}

From \eqref{disp:proxy:3}, \eqref{disp:proxy:5}, \eqref{disp:proxy:10}, ellipticity and interpolation one gets
\begin{equation}
\fit{
|a_N(v,w)|\le P\|v\|_{H^1}\|w\|_{H^1},\qquad
 a_N(v,v)\ge P^{-1}\|v\|_{H^1}^2-P\|v\|_2^2,\qquad
 \#\{\lambda(K_N)\le T\}\le P(1+T)\quad(T\ge0).
}\label{disp:proxy:12}
\end{equation}
Indeed the potential costs \(P\|v\|_{H^{3/4}}^2\), absorbed by Young's inequality. Pull the spectral subspace back by \(e^{-Y}\) and count Fourier modes by min--max for the last estimate. By \eqref{disp:proxy:11} and the moments of \(P\), discard probability \(R^{-b}\) in total so that both inverse norms and all \(P\)'s are bounded by \(C_bR^{C_b}\). Denote such bounds by \(B\), allowing fixed powers to be absorbed.

For \(\|f\|_2\le1\) let \(v=e^{-Y}K_N^{-1}J_N^*f\). Then \(\|v\|_{H^1}\le B\) by \eqref{disp:proxy:12} and its weak equation. The extra regularity needed for comparing the kinetic terms follows from translation differences. Set
\[
\nfit{
\mathcal L=1+\sum_j D_j^* A_j D_j,\qquad \mathcal L v=F .
}
\]
The right side consists of \(e^YJ_N^* f+v\) minus the potential in \eqref{disp:proxy:3} applied to \(v\), so \(\|F\|_{H^{-3/4}}\le B\) by \eqref{disp:proxy:10}. Ellipticity gives \(\|\mathcal L^{-1}\|_{H^{-1}\to H^1}\le B\). For a grid displacement \(z\) in unit coordinates,
\[
\nfit{
\mathcal L(\tau_z-1)v=(\tau_z-1)F
   -\sum_j D_j^*((\tau_z A_j-A_j)D_j\tau_z v).
}
\]
The first term in \(H^{-1}\) costs \(C|z|^{1/4}\|F\|_{H^{-3/4}}\) by Fourier multipliers. The second costs \(B|z|^{3/4}\) by \eqref{disp:proxy:5}. Thus \(\|(\tau_z-1)v\|_{H^1}\le B|z|^{1/4}\). The discrete fractional norm formula in the proof of Lemma~\ref{gauge:product}, applied to \((1+L_N)^{1/2}v\) at exponent \(1/8\) gives
\begin{equation}
\fit{
\|v\|_{H^{1+1/8}}\le B,\qquad \|(1-P_m)v\|_{H^1}\le Bm^{-1/8}.
}\label{disp:proxy:13}
\end{equation}
The sum near zero converges uniformly since \(1/8<1/4\).

Take the analogous \(w\) on the other mesh for \(\|g\|_2\le1\). With \(v_0=P_m v,\ w_0=P_m w\), \eqref{disp:proxy:9} and \eqref{disp:proxy:13} give
\[
\nfit{
\begin{aligned}
 \langle\mathcal R_N f,g\rangle-\langle f,\mathcal R_{N'}g\rangle
 &=\langle J_{N'}e^{Y_{N'}}v_0,g\rangle
   -\langle f,J_N e^{Y_N}w_0\rangle+O(Bm^{-1/8})\\
 &=a_{N'}(v_0,w)-a_N(v,w_0)+O(Bm^{-1/8})\\
 &=a_{N'}(v_0,w_0)-a_N(v_0,w_0)+O(Bm^{-1/8}).
 \end{aligned}
}
\]
Apply \eqref{disp:proxy:9} once more. This proves the operator bound in \eqref{disp:proxy:2} without any gap for a projected operator. By \eqref{disp:proxy:12} and the inverse norm bound the singular values of each extended inverse are at most \(B/j\) at index \(j\). The same holds for their difference by the singular-value sum inequality. Summing \(\min(B^2/j^2,\|\mathcal R_N-\mathcal R_{N'}\|_{\rm op}^2)\) proves the Hilbert--Schmidt bound. All losses depend only on scaled volume and the chosen failure power.

For \(0<p<q<1\), \eqref{disp:proxy:11} and H\"older give an exceptional contribution at most \(C_q R^{C_q}R^{-b(1-p/q)}\) to the expected \(p\)-th power of the Hilbert--Schmidt difference. Taking the initial \(b\) and then \(A_b\) large therefore also gives arbitrarily small inverse powers of \(R\) for that fractional moment.

\paragraph{Uniformity in the spectral parameter.}
In \eqref{disp:proxy:3} the \(u\)-term is \(-u e^{2Y}\), and \eqref{disp:proxy:4}--\eqref{disp:proxy:8} are independent of \(u\). In \eqref{disp:proxy:9} its comparison costs \(C|u| P_{\rm bd} m^{-3/4}\) by the product estimate there, with \(P_{\rm bd}\) the random moment bound above. The spectral moment \eqref{disp:proxy:11} has explicit polynomial dependence on \(1+|u|\). In \eqref{disp:proxy:12}--\eqref{disp:proxy:13} the same potential contributes a polynomial coefficient to the form bound, the lower form error and the norm of the right hand side. It can be included in \(P_{\rm bd}\) throughout since \(|u|\le C(1+\log R)^2\). No tail bound involves the exponential of \(u\) through this deterministic parameter.
\par
\section{The density from a discrete return bridge}\label{density}
We identify the weak limit of the density of states using only
the local quadratic form and the comparison of periodic meshes.
The return probability of a lattice walk determines both the sign
of the shift and the first correction on the inner side.

Set
\[
\nfit{
a=\frac1{4\pi},\qquad c_h=a\log(h^{-2}),\qquad
       K_h=h^{-2}(4+h^2 c_h-H_h),\quad H_h=A+hV .
}
\]
We work at the upper edge on the plane. The reflected answer is identical. For the heat calculation we use the whole spectral measure in the linear coordinate \(h^{-2}(B_h-E)\). On each fixed compact set this is the positive energy branch of the introduction for all small \(h\). Write \(\nu_h^K\) for the expected spectral measure of \(K_h\) at one site and put \(\mu_h=h^{-2}\nu_h^K\). On finite tori take the expected count per unit scaled area. Thus where the densities exist, the density of \(\mu_h\) at \(v\) equals the original DOS at \(4+h^2(c_h-v)\), with \textbf{no} additional multiplier.

Consider the continuous-time square-lattice walk of generator \(A-4\), with rate one to each neighbor. Under its bridge from 0 to 0 of length \(T\), define
\[
\nfit{
Y_T=T^{-1}\int_{0<s<r<T}{\bf1}_{X_s=X_r}\,ds\,dr-a\log T.
}
\]
We will show that \(Y_T\) has a limiting law \(Y\), with \(\mathbb E|Y|<\infty\). Independently let \(Z\) have Laplace transform
\(\mathbb E e^{-t Z}=\exp(a t\log t),\ t>0\). Then
\begin{equation}
\fit{
\boxed{\displaystyle
      \mu_h(dv)\longrightarrow \rho(v)\,dv \ \text{vaguely},\qquad
      \rho(v)=a\,\Pr\{Z-Y\le v\}.}
}\label{disp:density:1}
\end{equation}
The limiting density is real analytic, strictly increasing from zero to \(a\), and
\begin{equation}
\fit{
\rho(v)=a-\frac{a^2}{v}+o(v^{-1})
                                          \qquad(v\to+\infty).
}\label{disp:density:2}
\end{equation}
The weak statement and \eqref{disp:density:2} use the local gauge estimates in \S\ref{ext:2} and only the Gaussian, unmarked finite-torus comparison in \secref{proxy}. They use no long spatial propagation estimate. Applied to the density conclusion of \secref{limit}, \eqref{disp:density:1} gives the \textbf{same} function. In particular the continuous version of the physical DOS has the expansion in \eqref{disp:density:2}, with error \(o(1/v)\), on sequences \(v\to+\infty,\ v=o(\log L)\), where \(L=h^{-1}\) on the plane and \(L=\min(h^{-1},lh)\) on a torus. That last transfer needs the uniform-in-energy result, beyond vague convergence.

For comparison, Matsuda~\cite[Theorem~4.1, (4.1)]{Matsuda} obtains the continuum Laplace formula in terms of renormalized bridge intersection for the kinetic operator \(-\Delta/2\). We give the discrete argument because the finite part of the centering, the kinetic coefficient and the energy coordinate matter on this scale. No continuum convention for an additive constant is assumed.

\subsection{Integrable spectral tails}\label{ss:density:1}

For all small \(h\), uniformly on tori of scaled side larger than a fixed constant, and on the plane,
\begin{equation}
\fit{
\mu_h((-\infty,-s])\le C e^{-c s}\quad(s\ge1),\qquad
     \mu_h((-\infty,w])\le C(1+w)\quad(w\ge0).
}\label{disp:density:3}
\end{equation}
For the second estimate apply a quadratic partition on unit patches in scaled coordinates. The localization error is bounded in the pencil \(K_h\). The local Dirichlet counts are bounded by random weights of uniformly bounded moments times \(1+w\), by the local moment form in \S\ref{ext:2} with \(s=1\) and the min--max argument in \S\ref{ext:3}. Summing the counts and dividing by area proves the assertion, also with fixed \(L^p\) bounds on the finite-volume normalized counts.

For \(1\ll s\le h^{-2}\), use \(K_h/s\) and patches of side \(b\lceil1/(h\sqrt s)\rceil\) sites at fixed sufficiently large \(b\). The localization error is at most \(1/4\). The free kinetic form plus the relative error in Proposition~\ref{gauge:form} gives a bottom above \(-1/2\) except on probability \(\le C_b e^{-c_b s}\). The local count through zero has bounded second moment by the all-sample form, using the patch's own kinetic scale. Thus the expected number of eigenvalues through \(-3/4\) per patch is at most \(C_b e^{-c_b s/2}\). The patch count per scaled area is \(O_b(s)\). As before, the isometry given by the quadratic partition and min--max bound the global count through \(-1\) by this sum. For \(s\ge h^{-2}\), use \(A\le4I\), giving a per-area bound \(h^{-2}\Pr\{V_0\ge h(s+c_h)\}\le C e^{-c s}\). These estimates pass to the plane by exhaustion.

In particular for some \(t_*>0\), the annealed heat traces per unit scaled area
\[
\nfit{
Z_h(t)=\int e^{-tv}\,\mu_h(dv)
}
\]
are bounded at every \(0<t<t_*\), with uniformly negligible tails on removing a growing compact interval for each such fixed \(t\). On a torus whose scaled side tends to fixed sufficiently large \(R\) by rounding the nearest integral period, they have a limit as \(h\downarrow0\). Indeed \eqref{disp:proxy:2} at zero gives a coupling of the extended real inverses with norm difference tending to zero in probability. To see this for fixed \(R\), choose its arbitrary failure power first and then take the meshes to zero. Compactly supported continuous spectral tests of the pencils become continuous functions of the inverse vanishing near zero, by assigning value zero there. Match ordered positive and negative inverse eigenvalues with zero padding. The count bound on compact sets and its second moment justify convergence of expectations of the sums by truncation and uniform continuity. The negligible heat tails finish the proof.

\subsection{Discrete heat trace and the removal of the torus}\label{ss:density:2}

Let \(T=t/h^2\), and \(p_T(0)\) be the free walk return probability. With the walk started at the origin the exact identity is
\begin{equation}
\fit{
Z_h(t)=h^{-2} e^{-t c_h}
      \mathbb E_0\!\left[{\bf1}_{X_T=0}
                  \exp\left(h^2\int_{0<s<r<T}{\bf1}_{X_s=X_r}\,ds\,dr\right)
                   \right].
}\label{disp:density:4}
\end{equation}
On a torus all positions in \eqref{disp:density:4} are taken modulo its period, with ordinary periodic hopping at the upper edge. Reflection is exact on even tori. At the lower edge on an odd torus a lifted return of winding \(m\in\mathbb Z^2\) carries the sign \((-1)^{m_1+m_2}\) from the seam after staggering. Nonexiting returns have sign \(+1\), and the upper-edge exiting-path bound below controls the absolute contribution of the others. In finite volume, condition on the number, times and steps of the jumps in the matrix exponential. Integrating the Gaussian potential gives \(\exp(\frac12 h^2\sum_x L_T(x)^2)\) for the occupation times \(L_T(x)\), which gives the ordered integral in \eqref{disp:density:4}. The infinite formula follows at fixed \(h,t\) by periodic exhaustion, since the path integrand is bounded by \(e^{h^2 T^2/2}\) and, on the spectral side, \eqref{disp:density:3} gives uniform integrability at small \(t\).

For a torus of period \(m\) sites with \(mh\sim R\), the nonexiting part of \eqref{disp:density:4} agrees exactly with the plane when the lifted path stays within max radius \(m/4\). On either space,
\[
\nfit{
h^{-2}\Pr_0(X_T=0,\ \text{exit})\le C_t R^{-2}.
}
\]
For the first half of the time use the free heat-kernel supremum at time \(T/2\), bounded by \(C(T^{-1}+m^{-2})\) by the Fourier Gaussian sum, and the walk maximal second moment \(O(T)\) on the lift. The second half follows by reversal on return trajectories. More explicitly on the torus one can use exit in the periodic distance from the origin, identical to first exit for the lift at this threshold. Nonexiting paths return exactly in the lift.

Apply Cauchy--Schwarz to \eqref{disp:density:4} on the exiting paths with the return indicator in both factors. The squared weight including \(e^{-2t c_h}\), integrated on returns with the factor \(h^{-2}\), gives precisely
\[
\nfit{
2e^{2t(c_{\sqrt2h}-c_h)} Z_{\sqrt2h}(2t)
}
\]
on the corresponding graph. Its walk time is still \(T\) and its scaled side is multiplied by \(\sqrt2\). Hence the weight integral on exiting paths is \(O_t(R^{-1})\) for \(0<t<t_*/2\) by \eqref{disp:density:3}. Taking the fixed scaled period limit of \secref{ss:density:1} and then \(R\to\infty\) proves that on the plane \(Z_h(t)\) converges to some \(Z_*(t)\). The same argument works along \(mh\to\infty\). By \eqref{disp:density:3}, subsequential vague limits exist and have this common Laplace transform on an open interval. Uniqueness follows by exponentially tilting at an interior point and uniqueness of the transform of finite measures. This proves convergence without using any localization input.

\subsection{The bridge variable and the stable law}\label{ss:density:3}

The Fourier representation gives
\[
\nfit{
p_T(0)=a/T+O(T^{-2}),\qquad a=1/(4\pi).
}
\]
Indeed the symbol is \(|\theta|^2+O(|\theta|^4)\) at zero and bounded below by \(c|\theta|^2\) on the frequency square. In \eqref{disp:density:4}, condition on return. Since \(c_h=a\log(T/t)\),
\begin{equation}
\fit{
Z_h(t)=h^{-2}p_T(0)\ e^{a t\log t}
                     \mathbb E_{\rm br} e^{tY_T}.
}\label{disp:density:5}
\end{equation}
Thus \(\mathbb E_{\rm br} e^{tY_T}\to (t/a)e^{-a t\log t}Z_*(t)\) for each small fixed \(t>0\), along \textbf{all} \(T\to\infty\), by choosing \(h=\sqrt{t/T}\). To rule out a loss of mass at \(-\infty\), compute
\[
\nfit{
\mathbb E_{\rm br}Y_T +a\log T
    =\frac1{2p_T(0)}\int_0^T p_r(0)p_{T-r}(0)\,dr
    =a\log T+O(1).
}
\]
The first equality uses the bridge probability of equality at two times, depending only on the time difference, followed by symmetry of the convolution. For the second integrate to \(T/2\), using \(p_{T-r}/p_T=1+O((1+r)/T)\) there. The uniform positive exponential moment now bounds \(\mathbb E|Y_T|\). Tightness, uniform integrability for smaller positive exponential parameters and Laplace uniqueness prove the asserted convergence to \(Y\), including the finite first moment by Fatou.

For the law \(Z\), take Poisson jumps on \((0,\infty)\) of intensity \(a x^{-2}dx\). Compensate jumps through one in \(L^2\), sum larger jumps ordinarily and add the drift
\[
\nfit{
a\int_0^\infty(e^{-x}-1+x{\bf1}_{x\le1})x^{-2}\,dx .
}
\]
The Laplace exponent after this drift is \(a t\log t\), by substituting \(y=tx\) and comparing the truncations at \(t\) and 1. Passage from finitely truncated jumps follows by the second moment bound on the compensated part and its exponential moment at twice any fixed parameter. Its characteristic function has modulus \(\exp(-\pi a |\theta|/2)\), by the integral of \((1-\cos x)/x^2\). Hence \(Z-Y\) has a real analytic density by Fourier inversion, using independence. It is nonnegative, has integral one, and cannot vanish on any open interval. The function \(a\Pr(Z-Y\le v)\) therefore increases strictly. Its bilateral Laplace integral is
\[
\nfit{
\frac a t e^{a t\log t}\,\mathbb E e^{tY}=Z_*(t)
}
\]
by Tonelli and \eqref{disp:density:5}. This is \eqref{disp:density:1}.

The jumps greater than one have a Poisson count of mean \(a\), with conditional individual tail \(1/x\) for \(x\ge1\). For each fixed \(n\) their sum has tail asymptotic \(n/x\). For an upper bound split according to whether one exceeds \((1-\epsilon)x\), since otherwise two must exceed \(\epsilon x/n\) if the sum exceeds \(x\). The maximum gives the lower bound. The bound \(n^2/x\) from a union at \(x/n\) allows Poisson averaging. The remaining independent variable, consisting of the drift, compensated small jumps and \(-Y\), has finite first absolute moment and hence tail \(o(1/x)\) in absolute value. Squeezing at \((1\pm\epsilon)x\) proves \(\Pr(Z-Y>x)\sim a/x\), and \eqref{disp:density:2} follows.

\subsection{Interpretation for the lattice DOS}\label{ss:density:4}

The density of the curve kernel in \eqref{disp:limit:4} for the constant test one, followed by the infinite-volume identification and \eqref{disp:limit:6} there, gives a continuous local version of the scaled DOS. It converges to the function \eqref{disp:density:1}, since vague limits agree. For \(L=\min(h^{-1},lh)\) or \(L=h^{-1}\) on the plane, there are \(b,\gamma>0\) such that this comparison is uniform with relative error \(O(L^{-\gamma})\) for \(|v|\le b\log L\). In particular for \(1\ll v=o(\log L)\) the first correction of \eqref{disp:density:2} also holds for the true density. The sharp outer rate, independently of this quantitative comparison, follows from \eqref{disp:density:1} and Theorem~\ref{main:rare}. Along an arbitrary sequence \(s\to\infty\), monotonicity gives
\[
 \int_{-s-1}^{-s}\rho(v)\,dv
 \le \rho(-s) \le
 \int_{-s}^{-s+1}\rho(v)\,dv .
\]
At each \(s\), use vague convergence on the plane to approximate both positive integrals within a factor of two by the respective scaled counts, taking \(h\) small enough also for \(h\sqrt s\to0\). The physical widths are \(h^2\) and the outward displacements are \(h^2(s+O(1))\). Thus Theorem~\ref{main:rare} gives the same limit \(-2/\kappa_{\rm GN}\) for both logarithms divided by \(s\). This argument uses no spatial estimate from \secref{limit}. The physical crossover is on width \(h^2\) around \(4+h^2\log(1/h)/(2\pi)\). Its location is a convention up to a fixed multiple of \(h^2\), with the exact convention in \eqref{disp:density:5}. No spectral endpoint at that location is asserted.
\par
\section{A periodic transmission estimate and the physical lattice}\label{two-cuts}
We prove a finite-size criterion for the original lattice. The input will be needed at all displacements across an annulus. Translation symmetry alone does not supply these displacements.

\subsection{Statement}\label{ss:two-cuts:1}

Take \(h=\lambda\le 1/4\), \(H=A_{\rm hop}+hV\) with independent standard real Gaussians, \(B_h=4+h^2(2\pi)^{-1}\log(1/h)\), and
\[
\nfit{
{\cal L}=h^{-2}(B_h-H),\qquad K={\cal L}-u,\qquad R=K^{-1}.
}
\]
Use counting measure, unnormalized Hilbert--Schmidt norm \(\|\cdot\|_2\), operator norm \(\|\cdot\|\), scaled max distance \(d=h\,{\rm dist}_\infty\), and \(L=\lceil h^{-1}\rceil\) in sites. Put \(Q_x=B_\infty(x,10L)\), \(C_x=B_\infty(x,5L)\) in sites, and \(I_x=\{z:d(z,x)\le1/2\}\). Write \(P_X\) for a coordinate projection.

Fix \(0<p\le1/16\), \(T\ge1+|u|\), and \(N=mh\ge2048\) with \(m\) integral. On the periodic square of side \(m\) sites assume
\begin{equation}
\fit{
\mathbb E\|P_{I_a}R^{\rm per}_m P_{I_b}\|_2^p\le N^{-B}
 \quad\text{when}\quad |d(a,b)-N/4|\le45 .
}\label{disp:two-cuts:1}
\end{equation}
Here and below distances on a torus use its own periods. A bound for all separations in \([N/5,N/3]\) suffices. In fact the operator norm in \eqref{disp:two-cuts:1} suffices. This is an annealed assumption at a deterministic real \(u\). No simultaneous sample event is needed.

There is a constant \(C_p\) independent of \(h,T,N,B\) such that, if
\[
\nfit{
\kappa=C_p T^2N^{2-B/4}\le 1/2 ,
}
\]
then on every torus of side \(l\) sites with \(lh\ge10N\),
\begin{equation}
\fit{
\mathbb E\|P_{Q_x}R P_{Q_y}\|_2^p
 \le C_p T^{1+p}\begin{cases}
 1 & d(x,y)<4N,\\
 \kappa^{d(x,y)/(2N)} & d(x,y)\ge4N .
 \end{cases}
}\label{disp:two-cuts:2}
\end{equation}
Thus one can also use \(C_p T^{1+p}\exp(-c d(x,y)/N)\) at every distance. The sole random local form input is the all-sample part of Proposition~\ref{gauge:form} at \(s=1\). No local gap or small form error is assumed.

If \eqref{disp:two-cuts:1} holds at almost every \(u\) of a bounded Borel set \(J\) with common parameters and \(T\ge1+\sup_J|u|\), the normalized eigenpairs \((u_e,\psi_e)\) of \({\cal L}\) satisfy
\begin{equation}
\fit{
\mathbb E\sum_{u_e\in J}\|P_{Q_x}\psi_e\|\|P_{Q_y}\psi_e\|
 \le C_p T^2 |J|
 \begin{cases}
 1 & d(x,y)<6N,\\
 \kappa^{d(x,y)/(8N)} & d(x,y)\ge6N .
 \end{cases}
}\label{disp:two-cuts:3}
\end{equation}
This includes the plane, where the spectral restriction to \(J\) is almost surely pure point with simple exponentially localized eigenfunctions. Let \(\nu\) be expected count per site, or expected spectral mass at the origin on the plane, with subscript denoting a restriction on the state. Let \(r\) be its smallest half-mass radius in sites, in the max metric. For \(D_*\ge12N\),
\begin{equation}
\fit{
\begin{aligned}
 c h^2 e^{-CT^2}|J|&\le \nu(J)\le C T h^2|J|,\\
 \nu_{\{hr>D_*\}}(J)&\le C_p h^2 T^2 |J| N^2\kappa^{D_*/(32N)} .
 \end{aligned}
}\label{disp:two-cuts:4}
\end{equation}
The factor \(h^2|J|\) equals the physical energy width. In particular, for bounded \(T\) and one sufficiently large bounded test size \(N\) uniform as \(h\downarrow0\), the upper tail of \(hr\) is tight in expected intensity, uniformly over positive-measure subwindows. A test at only one spectral parameter gives \eqref{disp:two-cuts:2} there and does not by itself give window estimates.

For example, when \(\kappa\le N^{-4}\), a radius
\[
\nfit{
D_*=C_p N\left(1+\frac{T^2+\log(1/q)}{\log N}\right),
 \qquad 0<q<1 ,
}
\]
suffices for relative exceptional intensity at most \(q\). This choice absorbs the crude lower-density cost in \eqref{disp:two-cuts:4} with only polynomial growth in \(T\) in the radius. For \(N=\exp(O(T))\) it stays within \(\exp(O_q(T))\) in scaled units. For \(T\le N\), \(B=40\) suffices for \(\kappa\le N^{-4}\) at large \(N\). Sections~\ref{last-scale} and \ref{growing} supply \eqref{disp:two-cuts:1} at the required sizes.

\subsection{Local estimates and their weights}\label{ss:two-cuts:2}

We use \eqref{fmm:trace}--\eqref{fmm:one} with kinetic coefficient \(h^{-2}\) instead of \(L^2\). For a Dirichlet square \(Q\) of fixed scaled size set
\[
\nfit{
W(Q)=1+(-\min{\rm spec}\,K_Q)_+
       +\sup_{a\ge0}(1+a)^{-1}{\rm Tr}\,\mathbf1_{(-\infty,a]}(K_Q).
}
\]
On such squares \(\|W(Q)\|_{L^k}\le C_k T\) for every fixed \(k\ge1\). Indeed, at \(u=0\) the lower gauge form bound with multiplier \(w=e^Y\) and weight \(W_*\ge\max(\|w\|_\infty^2,\|w^{-1}\|_\infty^2)\) gives bottom at least \(-W_*^2\). Pulling a spectral subspace below \(a\ge0\) through \(w^{-1}\) bounds its kinetic Rayleigh quotient by \(W_*^2(1+a)\). The Dirichlet kinetic eigenvalues on a side \(O(L)\) are bounded below by \(c(k_1^2+k_2^2)\) for positive mode numbers. Min--max gives \(W\le C W_*^2\) at zero. A scalar shift \(b\) multiplies \(W\) by at most \(1+|b|\).

The common shift on \(Q\) is \(t_Q=-h^{-1}|Q|^{-1}\sum_{z\in Q}V_z\), independent of the centered field, with standard deviation \(1/(h\sqrt{|Q|})\). For the averaging squares used below this is between two positive absolute constants and at most one. Write \(U(Q)\) for \(W\) of \(K_Q-t_Q\), retaining the shift \(-u\). Thus \(W(Q)\le(1+|t_Q|)U(Q)\) and \(\|U(Q)\|_{L^k}\le C_kT\). These are intrinsic functions of the patch variables, irrespective of any auxiliary random extension used to prove the form bound. Abbreviate \(U_z=U(Q_z)\).

For one square or two separated squares, eliminate the complement.
An interior projection \(P\) at distance at least \(4L\) from the
boundary obeys \eqref{fmm:trace} with the sum \(U\) of the
mean-removed Dirichlet weights, including fixed differences of means.
Indeed the edge error in \eqref{fmm:ims} is multiplied by
\((hL)^{-2}\le1\), and the proof uses no gap. Thus
\eqref{fmm:two} and \eqref{fmm:one} apply as written to the Schur
matrix \(S+t\). Here \(\sigma\asymp1\), so for a fixed input matrix
\(B_0\) they give in particular
\begin{equation}\label{disp:two-cuts:5}
 \left(\E_t(1+|t|)^{2p}\|P(S+t)^{-1}B_0\|_2^{2p}\right)^{1/2}
 \le C_p U^{p/2}\E_t\|(S+t)^{-1}B_0\|_2^p .
\end{equation}
The lower bound in \eqref{fmm:one} uses only \(|t|\le1\) and holds for every \(0<p\le1/16\). The full output on the right allows the iteration below. By
\eqref{fmm:two} and the weight moments, for \(0<q<1\),
\begin{equation}
\fit{
\mathbb E\|P_{Q_a}R P_{Q_b}\|_2^q\le C_q T^q
}\label{disp:two-cuts:6}
\end{equation}
also on the inner periodic square. Shift a square of radius \(50L\) about \(a\) for separations at most \(32L\) sites, and otherwise the union of squares of radius \(14L\). In the second case the difference of means has bounded moments. All these patches embed. Real inverses at deterministic energies exist almost surely by the determinant polynomial. The integrations omit only null sets of poles.

\subsection{Periodic inner cut and independent resampling}\label{ss:two-cuts:3}

Suppose \(d(x,y)\ge2N\). In a single lift around \(x\) use the centered square \(D\) of \(m\) sites per side, rounding the center by at most one site. Take \(R_D\) periodic on it using the original values on \(D\). For \(K''\) replace precisely the values in \(D\) by fresh independent Gaussians on the full outer torus and put \(R''=(K'')^{-1}\). Choose a product cutoff \(\phi\) equal to one up to scaled radius \(N/4\), zero past \(N/4+1\), and \(\psi\) equal to zero up to \(3N/4\), one past \(3N/4+1\). Use smooth one-dimensional ramps of bounded derivative in scaled coordinates, taking a complement for \(\psi\).

The columns of \(\phi\) adjacent to any wrapping edge of \(D\) vanish. As a map into \(D\), \(K_D^{\rm per}\phi=\phi K+[K,\phi]\), with the commutator restricted to \(D\). Also \(K\psi=\psi K''+[K,\psi]\) since \(\psi\) vanishes on the resampled set. Hence, identifying the inner rows in the lift,
\begin{equation}
\fit{
P_{Q_x}R P_{Q_y}
 =-P_{Q_x}R_D[K,\phi]R[K,\psi]R''P_{Q_y}.
}\label{disp:two-cuts:7}
\end{equation}
Indeed the first identity kills \(\phi P_{Q_y}\) and the second gives \(R P_{Q_y}=(\psi R''-R[K,\psi]R'')P_{Q_y}\), with \([K,\phi]\psi=0\).

Split each commutator on the left by product hats \(\theta_i,\theta_j\) of spacing \(L\) sites in this lift. Each transition occupies a strip of bounded scaled width, with \(O(N)\) active centers by packing. Their radii differ from \(N/4,3N/4\), respectively, by at most 4. Thus \(Q_i\subset D\), \(Q_j\cap D=\varnothing\), and \(Q_x,Q_i,Q_j,Q_y\) are pairwise disjoint with gaps. Different summands need no independence.

Apply the proof of \eqref{fmm:pieces}--\eqref{fmm:recursion} with
\(F_i=\|P_{C_i}R_D P_{Q_x}\|\) and
\({\cal B}(x,y)=\E[U_x\|P_{Q_x}R P_{Q_y}\|_2^p]\).
Three details establish its applicability. First, harmonicity is
used only inside \(C_i,C_j\), away from every seam and source.
The slopes are \(O(h)\), so the two applications of
\eqref{fmm:bilinear} cost just \(CW(Q_i)W(Q_j)\).
Second, the original means on \(Q_i,Q_j\) are independent with
equal variance comparable to one. Their midpoint, conditional on
the half-difference, gives \eqref{fmm:middle} without the power of
\(s\). Conditional Cauchy--Schwarz therefore costs
\(C_p U_x(U_iU_j)^{2p}\) before the two separate mean averages.
By \eqref{disp:two-cuts:5} the power at \(j\) becomes
\(5p/2\le1\). Third, the periodic inverse uses only the originals
in \(D\), while the far factor uses only their replacements and
the originals outside \(D\). After this factorization
\(\|U_x U_i^{2p}\|_{L^2}\le C_p T^{1+2p}\).
Subadditivity and Cauchy--Schwarz now give
\begin{equation}
\fit{
{\cal B}(x,y)\le C_p T^{1+2p}\sum_{i,j}
 \big(\mathbb E(1+|t_i|)^{2p} F_i^{2p}\big)^{1/2}
 {\cal B}(j,y).
}\label{disp:two-cuts:8}
\end{equation}
In particular one never raises the moment exponent at the distant endpoint.

Cover \(Q_x,C_i\) by boundedly many unit squares with centers in the patches. Their mutual scaled distances differ from \(N/4\) by at most \(4+20+10<45\). Thus \eqref{disp:two-cuts:1} gives \(\mathbb E F_i^p\le C N^{-B}\). By two Cauchy--Schwarz inequalities and \eqref{disp:two-cuts:6} at \(6p<1\),
\[
\nfit{
\big(\mathbb E(1+|t_i|)^{2p} F_i^{2p}\big)^{1/2}
 \le (\mathbb E F_i^p)^{1/4}
     (\mathbb E(1+|t_i|)^{4p}F_i^{3p})^{1/4}
 \le C_p N^{-B/4}T^{3p/4}.
}
\]
The \(O(N^2)\) pairs and \(1+2p+3p/4\le2\) give the stated \(\kappa\) times \(\sup_{d(j,y)\ge d(x,y)-N}{\cal B}(j,y)\). The initial bound \({\cal B}\le C_pT^{1+p}\) follows from \eqref{disp:two-cuts:6}. For distance at least \(4N\) one may iterate at least \(d(x,y)/(2N)\) times before the distance falls below \(2N\). This proves \eqref{disp:two-cuts:2}.

\subsection{Spectral averaging and the normalization}\label{ss:two-cuts:4}

Apply \secref{ext:3.5} directly to \({\cal L}\), with the shift
\(t\) on \(D_x=B_\infty(x,14L)\). Its standard deviation is
comparable to one. The simple-branch derivative is
\(\|P_{D_x}\psi_e\|^2\) in the \(u\) coordinate, so the Jacobian
factor \(L^2\) in \eqref{fmm:local} and \eqref{fmm:root} becomes one.
The former estimate with \(\E U(D_x)\le CT\) gives local mass
at most \(CT|J|\), proving the near bound and, by stationarity,
the upper density in \eqref{disp:two-cuts:4}. For
\(X=Q_x, Y=Q_y\) and \(d(x,y)\ge6N\), the sets \(D_x,Y\) are
disjoint. For the orientation \(\|P_Y\psi_e\|\le\|P_X\psi_e\|\),
\eqref{fmm:root} bounds the density by
\[
 C_p\E\big[U(D_x)^{1-p/2}(1+|t'|)^p\|P_Y R(t')P_{D_x}\|_2^p\big].
\]
The root inequality there uses only \(0<p<1\), and \(t'\) is a
fresh copy of the shift.
The independent replacement restores exactly the physical law. Cover \(D_x\) by a bounded number of \(Q_z\) with \(d(x,z)\le 30\). For each block norm \(Z=\|P_Y R(t') P_{Q_z}\|_2\) and weight \(W'=U(D_x)^{1-p/2}(1+|t'|)^p\), use
\[
\nfit{
\mathbb E W' Z^p\le(\mathbb E Z^p)^{1/2}
               (\mathbb E (W')^4)^{1/4}(\mathbb E Z^{2p})^{1/4}.
}
\]
By \eqref{disp:two-cuts:2}, \eqref{disp:two-cuts:6} and the weight moments this is at most \(C_p T^{3/2+p/2}\kappa^{d(x,y)/(8N)}\) for \(d(x,y)\ge6N\), since \(d(z,y)\ge4N\) and \(d(z,y)\ge d(x,y)/2\). Reverse the orientation to obtain \eqref{disp:two-cuts:3}. The squared sum over roots avoids the dimension of the shifted space.

The lower estimate in \eqref{disp:two-cuts:4} is \eqref{pt:localdos}
with the reflected coordinate \(\tau=-u\). It is independent of the transmission estimate.

\subsection{Plane and radius}\label{ss:two-cuts:5}

Use the plane argument of \secref{ext:3.5} at fixed \(h\).
For a Borel set \(J\), dominate expected finite-volume variation on a surrounding
bounded interval by the density in \eqref{disp:two-cuts:3} on \(J\)
and the local bound \(CT\) off \(J\), increasing \(T\) by at most
a fixed factor for this last bound. Lower semicontinuity on open sets
and regularity give the same domination in the limit, requiring no
transmission estimate off \(J\). The resulting singleton variations
on \(J\) are summable with a positive exponential weight at this
fixed mesh. Time averaging and deletion as in \secref{ext:3.5}
therefore give simplicity, pure point spectrum, exponential decay
and the eigenfunction interpretation of the variation.

Tile the torus by products of intervals with lengths between \(L\) and \(2L\), and the plane by \(L\)-squares. Choose each center at a lattice site nearest the geometric center. Write \(a_i\) for the squared mass on tile \(i\). For \(hr>D_*\), the tiles at scaled center distance less than \(D_*/2\) from tile \(i\) lie in a ball of scaled radius \(D_*\) about its center and hence carry less than half the mass. Consequently
\[
\nfit{
\mathbf1_{\{hr>D_*\}}\le 2\sum_i a_i\sum_{j:\,d(i,j)\ge D_*/2} a_j.
}
\]
Use \(a_i a_j\le\sqrt{a_i a_j}\) and \eqref{disp:two-cuts:3}. On the torus sum over all first tiles and divide by \(l^2\). On the plane sum with a first tile fixed and divide by its site count, by tile mass transport in \S\ref{ext:5.1}, \eqref{plane:transport}. For this last identity, weight the full ordered sum by the origin tile mass, translate each first tile to the origin, and sum the translated masses back to one. The first-tile factor in either case is \(O(h^2)\). In the second sum use
\[
\nfit{
\kappa^{d(i,j)/(8N)}
 \le \kappa^{D_*/(32N)}\kappa^{d(i,j)/(16N)} .
}
\]
The last factor sums to \(O(N^2)\) by packing and \(\kappa\le1/2\). This proves \eqref{disp:two-cuts:4}.

For the reflected edge replace \(H\) by \(-H\), reverse the Gaussian sign, and stagger on each embedded lift. The inner periodic closure can be chosen with ordinary hopping in the staggered coordinates even if the side is odd. Only its interior agreement enters \eqref{disp:two-cuts:7}. The outer localization identities use absolute edge errors, so no global parity assumption is needed.
\par
\clearpage
\edgepart{Two periodic estimates and local bounds}\label{part:reduction}
Throughout the inward evolution \(d=4-|E|\), \(K=Md+\log M\)
and \(u=Md+c_\lambda\). We work on the positive branch unless
specified otherwise. The length unit in this part and through
Part~\ref{part:8} differs by \(\sqrt{u}\) from the previous one.
\section{Two estimates on periodic squares}\label{inw:3}\label{sec:reduction}
Write \(H_l\) for the periodic operator of \eqref{eq:model} on
\(\mathbb T_l\), with \(l\) measured in lattice steps. Unless
specified otherwise \(\dist_l\) is periodic max distance.
For \(E=4-d\) we put
\[
             h=\sqrt{u/M},\qquad r(x,z)=h\,d_{\rm g}(x,z),
\]
where \(d_{\rm g}\) is graph distance. A side of \(L\) sites has
scaled length \(hL\). The letter \(r\) with two sites as arguments
will always denote a distance, while \(r(\psi)\) denotes
\eqref{eq:radius}. Brackets around a vector denote diagonal
multiplication.
Use \(u\to\infty\) and \(0\le d\le d_0\) with \(d_0\)
sufficiently small. The additional restriction for the long time
will be imposed only in Proposition~\ref{pr:lower}.
Define
\begin{equation}\label{eq:clock}
 \gamma=\frac1{M(1-e^{-T})},\qquad \beta_s=\gamma e^{-s},
 \qquad H_s^0=A+[W(\gamma-\beta_s)],\qquad
 \ell_s=\sqrt{u/\beta_s},
\end{equation}
where the coordinates of \(W\) are independent real standard Brownian
motions. The final matrix \(H_T^0\) has exactly the law in
\eqref{eq:model}. For a real symmetric matrix \(H_s\), a positive
solution at time \(s\) means
\begin{equation}\label{eq:optical}
 G=(H_s-E-\beta_s[\nu])^{-1},\qquad \nu=\diag G,\qquad
 y=\Im\nu>0,\qquad Q_{xz}=\beta_sG_{xz}^2.
\end{equation}
Here the power in \(Q\) is an entrywise square, without conjugation.

\begin{proposition}[Linear time]\label{pr:lower}
Fix \(A_0\ge10\) and \(J_{\rm ref}\ge1\). Take a sufficiently small
\emph{fixed} \(c_*>0\) after these constants and \(T=c_*u\).
Assume \(M\to\infty\), \(d\to0\), \(d\ge0\), and
\begin{equation}\label{eq:meshbudget}
                       \log M\le 2J_{\rm ref} T .
\end{equation}
On the even periodic square of side \(hL_{\rm host}\sim e^{5T}\)
in the scaled coordinates above,
the unmodified \(H_T^0\) admits a positive solution with
\[
 \max_z(|\nu_z|+1/y_z)\le e^{o(T)},\qquad
 \|Q\|\le1/8,\qquad
 \sup_x\frac{\beta_T u}{y_x^2}
     \sum_z\left(\frac{\dist_{\rm graph}(x,z)}{\ell_T}\right)^{120}
                    |G_{xz}|^4\le C \tag{L}\label{eq:lower}
\]
except with probability at most \(e^{-A_0T}\). The \(o(T)\) is
deterministic.
\end{proposition}

\begin{proposition}[Decay at real energy]\label{pr:upper}
There are constants \(c_0,C_0>0\) such that for \(0\le d_v\le d_0\)
on every periodic square,
\[
 \E |(H_l-v)^{-1}_{xy}|^{1/2}
       \le C_0 M^{1/4}\exp(-c_0\,\dist_l(x,y)e^{-C_0u_v}).\tag{P}\label{eq:upper}
\]
Here and in exponential bounds one can use max or graph distance,
changing the constants.
\end{proposition}

The proof of Proposition~\ref{pr:lower} ends in
Section~\ref{sec:joint}. Proposition~\ref{pr:upper} is proved
in Section~\ref{sec:gaussian}. Their applications are in
Sections~\ref{unified-test} and~\ref{lower}. For the inward windows
\eqref{eq:inward} we first give a separate local estimate,
for any fixed \(D>0\)
with \(a_D>0\) small enough,
\begin{equation}
 \mathcal R_J\{1+r<a_D\sqrt{M/u}\}\le e^{-Du}.\label{eq:S1}
\end{equation}
This last estimate uses only local information and holds also on
tori of side at least \(5\sqrt M\).

\section{Local estimates at the wavelength scale}\label{inw:4}

We derive \eqref{eq:S1} from the same form comparison as the bounded
strip estimate. The scale parameter \(s\) in \eqref{gauge:units} is
free. Taking it equal to \(u\) gives a density lower bound with cost
\(e^{O(u)}\). Taking it equal to a large multiple of \(u\) makes
the probability of a small core as small as needed. In these two sections
\(s\) denotes this parameter, independently of the clock in \eqref{eq:clock}.

\subsection{A lower density with arbitrary exterior}\label{inw:4.1}
Set \(s=u\), so \(h=\lambda\sqrt u\). On the positive branch,
\((v-H)/h^2=K_h-u_v/u\) for \(v\in J\), with \(|u_v-u|\le1\).
On the other branch use the reflected field \(-t\), which has the
same law, and stagger locally. Any discrepancy in the hopping is
confined to the boundary after elimination, even on an odd torus.
On a square \(Q\) of side \(32\lceil h^{-1}\rceil\) we claim
\begin{equation}\label{eq:S5}
 \E[\Tr(\ind_Q\ind_J(H))\mid t_{Q^c}]\ge |Q|\,|J|e^{-C_1u}.
\end{equation}
The square embeds for \(l\ge5\sqrt M\) since \(u\ge c_\lambda\to\infty\).
Take \(d_0\) small so that \(h\le1/4\).

Use \eqref{pt:schur} with \(D_0=C_0=Q\) and \(\tau=-u_v/u\).
In the proof of the lower bound in \eqref{pt:localdos}, only the
last scalar integration depends on the size of the Gaussian shift.
Indeed \eqref{gauge:moment-form} holds uniformly in \(s\).
Removing the common normal changes the matrix by
\(\alpha zI\) with \(\alpha\asymp u^{-1/2}\).
The residual form bounds used there thus hold with fixed constants
on an event of residual probability at least \(1/2\). With
\(|\tau|\le2\), the cutoff test in \secref{pt:compactwindow}
gives a Schur eigenvalue of absolute value at most \(C\), independently
of the boundary. Its root costs at most \(C\sqrt u\) in standard
deviations. Hence the conditional trace is at least
\(c\sqrt u\,e^{-Cu}|J|/h^2\), proving \eqref{eq:S5}.
For a fixed exterior one may equivalently order the eigenvalues as
monotone Lipschitz functions of the shift. The sum of derivatives in
a repeated cluster gives its trace weight and the area formula counts
roots with multiplicity, so no genericity of the exterior is required.

\subsection{Excluding a small core}\label{inw:4.2}
Fix \(B\ge 1\). Use \eqref{gauge:units} now at \(s=A u\) with a
large fixed \(A\), and write \(b=\lambda\sqrt{Au}\).
If \(b\ge1/4\) the event in \eqref{eq:S1} is empty for
\(a_D\le1/(4\sqrt A)\). Otherwise use squares of side
\(32\lceil b^{-1}\rceil\) centered, up to rounding, at each site \(x\).
Call a center good if \eqref{gauge:close} holds there with mesh
\(b\) and tolerance \(1/4\). Existence of the multiplier is measurable
by compactness. Even at tolerance \(1/8\) the failure probability is
at most \(e^{-Bu}\) by Proposition~\ref{gauge:form}, choosing \(A\)
after \(B\).

At a good center the cutoff argument for \eqref{pt:smallcores}
has bounded multiplier and bounded spectral parameter \(u_v/(Au)\).
Explicitly, for a cutoff of slope \(O(b)\) equal to one out to
distance \(2/b\), the localization identity \eqref{fmm:ims} gives
\(d_b(e^{-Y}\chi\psi_v)\le C\). The discrete fourth-norm inequality
used there gives mass at most \(Cb(R+1)\) on a ball of radius
\(R\le1/b\). Thus for an absolute small \(c>0\),
\begin{equation}\label{eq:S7}
 \sum_{d_\infty(x,y)\le R}|\psi_v(y)|^2<1/2
   \quad\text{if } b(R+1)\le c .
\end{equation}
Take \(2a_D\sqrt A<c\). A ball witnessing the event in
\eqref{eq:S1} then has only bad centers among its sites, since a
ball of twice its radius about any one of them contains it.

\section{Spectral averaging and the normalization of counts}\label{inw:5}\label{sec:normalization}

We use rank-one spectral averaging in the form underlying the
Wegner estimate~\cite{Wegner,SW86}. For any site \(x\), condition
on all potentials except \(t_x\). The diagonal spectral measure satisfies
\begin{equation}
                 \int_{\R}\mu_{xx}(J)\,dt_x\le |J| .\label{eq:S8}
\end{equation}
Indeed the diagonal resolvent is \(1/(t_x-\theta(z))\) with \(\Im\theta(z)>0\) for \(\Im z>0\). Integrate its imaginary part first over \(t_x\), then use the spectral formula against nonnegative continuous test functions and Fatou. This applies on the plane as well, since the real multiplication operator is self-adjoint on its natural domain with bounded adjacency added. In particular the averaged spectral measures have no atoms. For simplicity one can apply
\cite[Theorem~B.1]{AW16} directly, since the hopping is bounded
and self-adjoint and each conditional site law is continuous.
We recall the argument from~\cite[\S~3.1, p.~10]{bulk}, which also
gives the measurability needed here. It uses only countability of
the point spectrum with one site deleted and the absence of mass
at any of its points by \eqref{eq:S8}. In particular no energy
margin enters this argument.

If \(x\) is bad, changing \(t_x\) by at most \(M^{-2}\) leaves
the smaller tolerance \(1/8\) impossible. Indeed the change in the
conjugated form is bounded by \(e^{1/4}M^{-2}b^{-2}\|f\|^2=o(1)\|f\|^2\)
for any multiplier admissible at that tolerance. The Gaussian mass
of this interval is at least \(cM^{-2}\) times the density at its
center. Indeed the density ratio along \(t_x-\operatorname{sgn}(t_x)q\)
for \(0\le q\le M^{-2}\) is at least \(e^{-M^{-3}/2}\), taking either sign at zero. Bound the density on the bad
set by \(CM^2\) times the conditional failure probability at the
smaller tolerance. Then \eqref{eq:S8} gives
\[
 \E\,\ind_{\{x\text{ bad}\}}\mu_{xx}(J)\le CM^2e^{-Bu}|J|.
\]
Writing \(m_v(x)=|\psi_v(x)|^2\), multiply the conclusion following \eqref{eq:S7} by \(2m_v(0)\), sum over eigenvalues in \(J\) and take expectations. In the sum of \(m_v(0)m_v(x)\ind_{\{x\text{ bad}\}}\) translate \(x\) to zero, then sum using \(\sum_x m_v(-x)=1\). This proves on either space
\begin{equation}
                  \nu_{\{1+r<a_D\sqrt{M/u}\}}(J)
                         \le C M^2 e^{-Bu}|J|.\label{eq:S9}
\end{equation}
This argument avoids any measurable choice of center.

By \eqref{eq:S5}, \(\nu(J)\ge |J|e^{-C_1u}\) on every torus of side at least \(5\sqrt M\). This bound passes to the plane. Indeed, under the coupling on centered periodic squares of
\cite[\S~3.1, first paragraph]{bulk} the resolvents converge
strongly, since finitely supported vectors are a core and the
operators agree eventually on each such vector. Both endpoints of
the interval are continuity points almost surely by \eqref{eq:S8}.

On a torus let \(n_J\) count the states, \(W=1/(1\vee n_J)\), \(p=\Prob(n_J>0)\), and let \(m\) be any marked count with \(\E m\le l^2|J|\delta\). Replace the potentials in \(Q\) of \eqref{eq:S5} by an independent copy, giving \(W'\). Interlacing at the two endpoints gives \(W\ge W'/(1+2|Q|)\). Conditional on the exterior, \(W'\) is independent of the original local trace in \eqref{eq:S5}. Multiply \eqref{eq:S5} by the conditional mean of \(W'\), sum over translates of \(Q\) and divide by \(|Q|\). This gives
\begin{equation}
 l^2|J|\E W\le H_*p,\quad H_*=(1+2|Q|)e^{C_1u}\le e^{C_2 u},
 \qquad
 \E[m/n_J\mid n_J>0]\le 2\sqrt{H_*\delta}+2H_*\delta .\label{eq:S10}
\end{equation}
For the second bound use \(\E mW\le(\E m\,\E W)^{1/2}\) when \(p\ge1/2\), since \(mW\le1\). When \(p<1/2\) use \(\E W>1/2\) and \(\E mW\le\E m\). In particular \(p>0\). Taking \(B>C_2+8\pi+2D+5\) in the second local test proves \eqref{eq:S1}. This order of choices avoids a dependence of \(C_2\) on \(B\).

\paragraph{A Gaussian estimate used below.}
For an \(L\)-Lipschitz function \(f\) of a standard Gaussian vector \(X\),
\begin{equation}\label{eq:S4}
 \E e^{t(f(X)-\E f(X))}\le e^{\pi^2t^2L^2/8}.
\end{equation}
For Gaussian concentration see \cite{ST,Borell}. For this constant,
rotate \(X\) to an independent copy \(Y\) along
\(X_\theta=X\cos\theta+Y\sin\theta\) for \(0\le\theta\le\pi/2\).
Apply Jensen first in the copy and then in the normalized angle integral
of the derivative. The tangent is standard normal independently of
\(X_\theta\), giving the bound by smooth approximation.

\clearpage
\edgepart{Gaussian evolution on one interval}\label{part:1}
We first analyze \eqref{eq:optical} between changes of the real
matrix. We refer to such an interval as a leg of the evolution. Its
initial matrix may depend on the entire preceding history. It need
only be real symmetric and fixed when we condition at the initial
time. Only the increments after this time are required to be
independent Gaussians with the specified clock.

A deterministic feature of the evolution explains our choice of
clock. For a vector of diagonal values \(\nu\), the derivative of
the map on the right of \eqref{eq:optical} is \(Q\), without
conjugation. Taking imaginary parts instead gives
\[
 y_x=\beta_s\sum_z|G_{xz}|^2y_z .
\]
Thus the positive square has an eigenvalue one even when the
derivative is a strict contraction. The two squares require
different estimates. The analytic square controls the existence
of the solution and its response to a perturbation. The positive
one defines a Markov kernel. As the reserve \(\beta_s\) decreases,
this kernel couples sites at increasing distances.

The main estimate of this part is
Proposition~\ref{pr:continuation}. It propagates the form of the
transition probabilities \(\beta |G_{xz}|^2 y_z/y_x\) on the
increasing length \(\ell_s\). A direct estimate on the largest error
of a matrix entry would lose the comparison on the lowest spatial
frequencies. We estimate an integral along paths of test functions
instead. We use the dyadic argument of
\cite[\S6]{bulk} with a change in the probability estimates.
The number of lattice sites can be exponential in \(u\) at a free
endpoint. There are many fewer diffusion cells. We show how to use
the number of cells for the spatial estimates, while testing the
whole matrix on the original lattice. The single-site estimates
will be extended from a deterministic set of representatives.

We use \(C_*\) for finite constants depending on fixed test orders
and margins. The symbol \(\lesssim_*\) allows such a constant.
A stopped bound is imposed up to the first time any of the listed
tests reaches its threshold. We use a strict margin at the incoming
time and at each deterministic change of matrix. In exponents
\(o(1)\) is a deterministic bound tending to zero, uniform on the
indicated events. The constant in a probability estimate can depend
on the desired fixed failure exponent. Unless otherwise indicated
a norm on a matrix is the operator norm for counting measure.
For a vector \(v\) in counting coordinates, \(\|v\|_{p,c}\) denotes
the \(L^p(c)\) norm of \(v/\sqrt c\). When \(f\) is a field, the
corresponding norm is taken directly in \(L^p(c)\).
The mixed norm is the operator norm from \(4/3,c\) to \(4,c\).
\section{The equation for the spatial form}\label{inw:8}\label{sec:local}
\subsection{Input and notation}\label{inw:8.1}\label{sub:local-1}

Let \(\dot\beta_s=-\beta_s\) and \(dH_s=[\sqrt{\beta_s}\,dW(s)]\), with independent standard real Brownian coordinates. The real symmetric matrix at the entrance is arbitrary and fixed given the past. Absorb a real spectral shift into it. On any continuous positive branch define
\[
\nfit{
G=(H_s-\beta_s[\nu])^{-1},\quad \nu=\operatorname{diag}G,\quad
 y=\Im\nu,\quad R_0=[\sqrt{\beta_s y}],\quad C=R_0GR_0,\quad
 c_a=\beta_s y_a^2/u,\quad \ell_s=\sqrt{u/\beta_s}.
}
\]
Brackets around a field denote diagonal multiplication. Put \(\Gamma=[c]\). Counting vectors represent fields by division by \(\sqrt c\). Write \(\int_a h_a=\sum_a c_a h_a\), and use the same operator letter on fields via this isometry. Define
\[
\nfit{
\Phi_{ab}=\frac{C_{ab}}{\sqrt{u c_a c_b}},\quad D_{ab}=|\Phi_{ab}|^2,\quad
 P_{ab}=c_bD_{ab},\quad Q_{ab}=\beta_s G_{ab}^2,\quad
 \mathcal L=\Gamma(I-P).
}
\]
The field operator \(\mathcal Q\) of \(Q\) has density \(\Phi^2\) in measure \(c\). The identity \(\Im C^{-1}=-I\) implies
\[
C=C^\top,\quad \Im C=CC^*=C^*C,\quad \|C\|\le1,\quad
 \sum_b |C_{ab}|^2=u c_a .
\]
Indeed the first two follow by symmetry and multiplication, the third by \(\|C\|^2=\|\Im C\|\le\|C\|\), and the last by the diagonal and the fixed point equation. Thus \(P\) is reversible Markov. Its form is positive semidefinite.

For the spatial comparison use product partitions into cells \(I\)
of sides comparable to \(\ell_s\), with bounded rounding to sites.
Write \(c(I)=\sum_{a\in I}c_a\), \(f_I=c(I)^{-1}\sum_{a\in I}c_af_a\) and
\[
 \mathcal D_{c,s}(f)=\sum_I\sum_{a\in I}c_a|f_a-f_I|^2+
                 \sum_{I\sim J}|f_I-f_J|^2
\]
with nearest neighbors in the product grid. Under two-sided mass
bounds \(c(I)\asymp1\) the forms for comparable grids are equivalent
by bounded overlap and telescoping along bounded chains of neighbors
\cite[\S6.1.3]{bulk}. Upper masses give \(c(B(a,R\ell_s))\lesssim R^2\)
for \(R\ge1\). Through a common stop assume these upper bounds and
\begin{equation}
\fit{
\|Q\|\le q<1,\qquad
 J_0+J_{60}\le C_*,\qquad
 \|C\|_{2\to4,c}\le C_*,\qquad
 J_j=\sup_a\int_b \rho_{ab}^{2j}D_{ab}^2,\quad
 \rho_{ab}=\operatorname{dist}(a,b)/\ell_s .
}\label{eq:F20}
\end{equation}
Use weight one at \(j=0\). The same operator bound holds for \(C^*=\bar C\). The global mixed bound \(\|C\|_{4/3\to4,c}\le A^2\) implies this with \(A\) by \(\|C^*f\|_2^2=\langle f,\Im C f\rangle\) and duality. Cauchy--Schwarz on dyadic annuli with the upper mass bound gives \(\sup_a\sum_bP_{ab}R_{ab}^{40}\le C_*\), where \(R=1+\rho\). Also \(\|\Phi_{a\cdot}\|_{L^2(c)}=1,\ \|\Phi_{a\cdot}\|_{L^4(c)}\le J_0^{1/4}\). All constants below may depend on \eqref{eq:F20} and fixed geometry.

\subsection{Differentiation, with the direct square removed}\label{inw:8.2}\label{sub:local-2}

Let \(S=(I-\mathcal Q)^{-1}\), \(Z_a=dW_a/\sqrt{u c_a}\), and use \(\mathbf E_s\) for Brownian contraction per unit time. The branch is locally smooth in the coordinates by the inverse function theorem since the Jacobian is \(I-Q\). Write \(d\nu/y=w+v\,ds\) for its martingale and drift parts, and set \(\xi=Z-w\). The exact equations are
\begin{equation}
\fit{
\begin{aligned}
 R_0\,dG\,R_0&=-C[\xi]C+C([v]+B)C\,ds,\qquad
 w=-\mathcal Q S Z,\quad \xi=S Z,\\
 B&=\mathbf E_s([\xi]C[\xi]-[Z]C[Z]),\qquad
 g_a=(CBC)_{aa}/(u c_a),\quad v=Sg .                                    
 \end{aligned}
}\label{eq:F21}
\end{equation}
In fact \(R_0^{-1}d(G^{-1})R_0^{-1}=[\xi]+[\nu/y-v]ds\). The pure contraction \(\mathbf E_s[Z]C[Z]=[\nu/y]\) cancels the first deterministic insertion, including its real part. The diagonal after the inverse rule gives \(w=-\mathcal Q(Z-w)\), \(v=\mathcal Qv+g\). This computation has no factor depending on the absolute real center.

The white covariance of \(Z\) in \(L^2(c)\) is \(I/u\). Thus for arbitrary complex \(h\),
\begin{equation}
\fit{
\mathbf E_s|\textstyle\int h\,\xi|^2+
 \mathbf E_s|\textstyle\int h\,w|^2\lesssim u^{-1}\|h\|_{L^2(c)}^2,
 \qquad \sup_a\mathbf E_s|w_a|^2\lesssim 1/u .
}\label{eq:F22}
\end{equation}
For the last bound the row of \(\mathcal Q\) has second norm at most \(\sqrt{J_0}\). The densities of \(S^2-I=\mathcal Q(2I-\mathcal Q)S^2\) and \(\mathcal Q S\) have the same uniform second-norm control up to constants. By symmetry in the bilinear pairing, if \(\mathcal H\) is the density of \(S^2-I\), then
\[
B_{ab}=u^{-1} C_{ab}\mathcal H_{ab},\qquad
 u\mathbf E_s w_a Z_b=-(\mathcal Q S)^{\rm density}_{ab}.
\]
Schur with weights \(\sqrt c\) and row Cauchy--Schwarz show
\(\|B\|\lesssim 1/\sqrt u\), and the row norm of \(C\) gives \(|g_a|\le\|B\|\).

A local gain on the drift is needed. For \(f\) of unit \(L^2(c)\) norm supported in a current cell with center \(o\),
\begin{equation}
\fit{
\int_a f_a g_a
 =\frac{1}{u}\operatorname{Tr}(C[f]CB)
 =\frac{1}{u}\int_a\int_b \mathcal H_{ab}\Phi_{ab}
                      \big(C(f\Phi_{\cdot a})\big)_b .
}\label{eq:F23}
\end{equation}
The last \(C\) acts on fields. Apply row Hölder with exponents \(2,4,4\) and \eqref{eq:F20}. The remaining integral \(\int_a(\int_x |f_x|^2 D_{xa})^{1/2}\) is bounded by Cauchy--Schwarz with \(R_{oa}^{-2}\), volume growth and the fourth displacement moment. Hence \(\|\mathbf1_I g\|_{L^2(c)}\lesssim 1/u\) for every current cell. Conjugate \(\mathcal Q\) by \(d(a)=(1+\epsilon\rho_{oa})^{-2}\). The operator change is bounded by \(C\epsilon\) by Schur on \(P\) since both ratios of weights are at most \((1+\epsilon\rho_{ab})^2\). For small fixed \(\epsilon\), \(\|d v\|_{L^2(c)}\lesssim\|d g\|_{L^2(c)}\lesssim 1/u\), summing cells. In \(v_o=g_o+(\mathcal Qv)_o\) use the row second norm on a fixed large ball and the tail of \(P\) outside, where the cost is at most \(\|v\|_\infty/2\). Taking the supremum gives
\begin{equation}
\sup_I\|\mathbf1_I v\|_{L^2(c)}\lesssim 1/u,\qquad
 \|v\|_\infty+\|[v]+B\|\lesssim u^{-1/2}.\label{eq:F24}
\end{equation}
\section{Continuation of the positive solution}\label{inw:9}\label{sec:continuation}
\subsection{Statement and proof plan}\label{inw:9.1}\label{sub:continuation-1}

\begin{proposition}[Continuation on one interval]\label{pr:continuation}
On a square of side \(L\) consider the evolution of
Section~\ref{sub:local-1} from \(i\) to \(T\), with independent fresh
increments given the past at \(i\). Assume \(1\ll\ell_i\le\ell_T\le L\).
Set \(p=1+\log L^2\), or choose \(p\) by the rule below. Require
\[
 T-i\le p,\qquad \log u=o(p),\qquad p/u\ \text{ sufficiently small}.
\]
The last smallness threshold may depend on the requested failure
power and the fixed tolerances.
Require the following low data at \(i\).

\par\smallskip\noindent\(\bullet\)\enspace There is a positive root, \(\|Q_i\|\le q_i<1\), and \(b_i=\log(2+\max_{xz}(|G_i(x,z)|+1/y_x(i)))=o(p)\).
\par\smallskip\noindent\(\bullet\)\enspace On each square of side \(r\ge\rho_0\ell_i\), the counting second norm of \(\nu(i)-m_0\) is \(\le e_i r\), with \(e_i=o(1)\), \(\Im m_0\asymp1\) and sufficiently small fixed \(\rho_0>0\). A sufficiently small constant \(e_i\) also suffices for fixed output tolerances. We use \(\rho_0\le1/32\) for the indicated partitions. Shrinking a fixed \(\rho_0\) costs only a fixed factor by enlargement of a square.
\par\smallskip\noindent\(\bullet\)\enspace The incoming two-sided form comparison to \(\mathcal D_{c_i,i}\) holds. The moments \(J_0,J_{60}\) and a prescribed finite additional list of \(J_j,\ j\ge60\) are bounded by fixed constants.

Given a fixed output order, choose an integer \(k\) large enough in terms of these data and that order. In addition require the high input
\begin{equation}
\fit{
J_{2k}(i)\le C_k,\qquad
 \|(1+\rho_{\cdot I})^k C_i x\|_{4,c_i}
       \le C_k\|x\|_{4/3,c_i}\quad(x\text{ supported on a current cell }I).
}\label{eq:F35}
\end{equation}
An incoming partition with comparable sides suffices. Distance to a set is the minimum scaled distance to its points. Complex conjugation covers \(C_i^*=\bar C_i\). Constants \(C_k\) are arbitrary fixed numbers after \(k\) is chosen.

For the alternative choice of \(p\), assume
\(\log(2+L/\ell_i)=O(p)\). Fix at entrance a set \(O\) of at most
\(e^{C_{\rm lab}p}\) sites and a map \(x\mapsto o(x)\in O\).
Use the following comparisons on an event \(\mathcal H\), up to
and including the first contact defined below. Write \(J_{j,x}\)
for the individual row in \eqref{eq:F20} and \(M_U=\max_{x,z\in U}|G_{xz}|\).
For the finite list of orders including \(2k\), require
\begin{equation}\label{eq:labels}
 \begin{aligned}
 |\log y_x-\log y_{o(x)}|&\le p^{-1}\sqrt{p/u},&
 |J_{j,x}-J_{j,o(x)}|&\le p^{-1},\\
 M_{\rm all}&\le e^{b_*}(1+M_O),& 0\le b_*&=o(p).
 \end{aligned}
\end{equation}
For the original \(p\) take all sites, \(b_*=0\), and the certain
event. The deterministic caps in the stop will be \(e^p\).

For each fixed \(D>0\), conditionally on the incoming history,
the probability of \(\mathcal H\) and failure of the following
conclusions is at most \(e^{-Dp}\). The branch continues through
\(T\) with the same form and moment bounds up to fixed factors,
\eqref{eq:F35} on current cells in both orientations, a bounded global
\(4/3,c\to4,c\) norm and a fixed analytic gap. On every currently
eligible square the empirical error is at most
\(e_i+C_{*,D}\sqrt{p/u}\). On each prefix of elapsed length \(l\),
\begin{equation}
\log\big(2+\sup_{s\le i+l,\ x,z}(|G_s(x,z)|+1/y_x(s))\big)
 \le C(1+b_i+b_*)+C_{*,D}\big(\sqrt{(1+l)p/u}+(1+l)/\sqrt u\big).\label{eq:F36}
\end{equation}
The supremum starts at \(i\). The low form, mass, analytic and listed low moment constants are independent of the high input and order. Thresholds on size, and the constants of errors tending to zero, may depend on all fixed data. A fixed lower output order follows from \eqref{eq:F35}, \(J_0\) and \(J_{2k}\).

\end{proposition}

\subsection{The common stop}\label{inw:9.2}\label{sub:continuation-2}

The proof will use the evolution estimates of \cite[\S\S5--7]{bulk}.
We specify the change of variables, then prove the estimates that
depend on the number of tests. For \(\beta_s=\gamma e^{-s}\), the
large parameter, time, inverse squared length, resolvent and exterior
normalization in \cite[\S5.2]{bulk} are respectively
\begin{equation}\label{eq:dictionary}
\fit{
 \mathsf m=u,\quad s_{\rm b}=s+\log(1/(u\gamma)),\quad
 h_{\rm b}^{\rm flow}=u^{-2}e^{-s_{\rm b}}=\beta_s/u,\quad
 G'=uG,\qquad R_{\rm b}=R_0/\sqrt u .
}
\end{equation}
Thus \(C,c,D,P,Q,\ell_s\) are unchanged, and the input to \(R_0G\)
is divided by \(\sqrt u\) for \(R_{\rm b}G'\). All lags are unchanged.
Neither the absolute translated entrance time nor the real part
of \(m_0\) is assumed small here. Both preclude a direct application
of the full continuation theorem of \cite[\S9.1]{bulk} at an endpoint.

Impose low row ceilings as in \cite[\S9.1.4, constant ceilings]{bulk},
with at least fourfold initial slack. For the high tests take
\(\sigma=1/20\), \(\Lambda(x)=\|x\|_{4/(3+\sigma),c}
 + A^{-\sigma}\|x\|_{4/3,c}\). For \(S=C,C^*\) impose
\begin{equation}\label{eq:F37}
\fit{
\begin{aligned}
 \delta^{4k}J_{2k}&\le4,\qquad \|S\|_{4/3,c\to4,c}\le A^2,\\
 \|Sx\|_{4,c}\vee\|(\delta\rho_{\cdot I})^k Sx\|_{4,c}
 &\le \lambda_{\rm op}A^{2+\sigma}\Lambda(x)
           \quad(\operatorname{supp}x\subset I)
\end{aligned}}
\end{equation}
on each admitted rectangle \(I\), with constant \(A,\delta,\lambda_{\rm op}\).
Take product partitions at scales \(\ell_i(6/5)^j\le\ell_T\),
dividing a circle into the nearest integer to \(L\) divided by
the scale, with interval lengths differing by at most one.
At every \(s\) one available partition has sides in
\([\ell_s/2,2\ell_s]\), since the rounding factor before rounding
sites is between \(2/3\) and \(3/2\).
Allow all rectangles with endpoints among these boundaries in
a fixed periodic cut. There are \(e^{O(p)}\), and nonempty intersections
remain in the family. Admit a rectangle at diameter \(10\ell_s\)
or already at entrance if smaller. The cells just specified are
strictly within admission. Their bounds hold even at an overshoot
by a newly admitted rectangle. At \(i\), each admitted rectangle
meets boundedly many incoming cells. Thus \eqref{eq:F35} applies
by splitting the input, and summability of the resulting block decay
gives the global bound with strict slack for \(A\) large.

Also stop at the entry and reciprocal caps \(e^p\), the analytic
guard \(q_i<q<1\) on \(\|Q\|\), a small empirical tolerance above the
incoming one, upper and lower cell masses with slack, and the temporal guard
\begin{equation}\label{eq:F1}
 |\log(c_s(x)/c_v(x))+s-v|\le\eta_0(1+s-v),\qquad i\le v\le s,\quad 0<\eta_0\le1/4 .
\end{equation}
Here and throughout we test all sites in the stop, including those
outside \(O\). Test both sides of grid changes. Continuity between
admissions and compactness of the test spheres give an adapted first
contact. Set all stochastic integrands to zero afterwards or on
missed starts. Only after estimating the original stopped integrands
will we intersect with \(\mathcal H\).

The derivative of the diagonal fixed point map is \(Q\). At a root
with a strict gap conjugate the upper half-planes to disks taking
the root to zero. The map preserves this product by the imaginary
part identity. Some iterate has derivative of sup norm less than
one at zero, since its derivative there is similar to a power of \(Q\).
At a second fixed point choose a coordinate of maximum modulus and
apply Schwarz's lemma along its radial line in the polydisk. Equality
contradicts the strict derivative. Thus the local implicit solution
is unique and adapted. At fixed size the caps keep the field in a
compact subset of the positive domain. Positive absorption and the
gap at a limiting root extend the branch through any putative
last reached time.

\subsection{Scalar estimates without a volume factor}\label{inw:9.3}\label{sub:continuation-3}

By \eqref{eq:F21}--\eqref{eq:F24}, \(d\log y_a\) has noise
\(\Im w_a\), bracket rate \(O_*(1/u)\) and drift \(O_*(u^{-1/2})\).
For entries of \(G\) the absolute drift is \(O_*(\sqrt{y_a y_b/u})\)
and the squared noise is \(O_*(y_a y_b/u)\). Indeed divide each
outside column of \(C\) by \(\sqrt{u c_a}\) at its endpoint \(a\).
Its second norm is one and its fourth norm in the indicated coordinates
is at most \(J_0^{1/4}\). Use \eqref{eq:F22} on the product.

On each unit interval, scalar exponential inequalities at the labels
in \(O\), followed by \eqref{eq:labels}, give \eqref{eq:F1} with
the smaller coefficient \(\eta=C_{*,D}\sqrt{p/u}<\eta_0\) by concatenation. Here the provisional \(\eta_0\) is fixed first, sufficiently small for the spatial accuracies and for the later window length \(D_1\). All comparisons of \(U\) with \(e^{-(s-s_m)}\) use only the reached prefix of an epoch starting at \(s_m\), freezing both at contact. The same estimates
on integer-length prefixes \(n\), clipped at \(T\), give changes of
\(\log y\) at most \(C_{*,D}(\sqrt{np/u}+n/\sqrt u)\).
For each prefix, stop the entry tests also at twice the resulting
deterministic upper envelope for \(y\). The entry increments on
\(O\times O\) are bounded by this envelope times
\(C_{*,D}(\sqrt{np/u}+n/\sqrt u)\) by the same inequalities.
There are \(e^{O(p)}\) tests, with the constant in this count allowed
to depend on \(C_{\rm lab}\). Increasing constants pays failure
\(e^{-(D+2)p}\). Applying \eqref{eq:labels} and taking logarithms
gives \eqref{eq:F36}, which improves the caps even when \(p/u\)
is fixed and small.

For a currently eligible square of side \(R\) let
\(Z=\sum_{a\in U}|\nu_a(s)-\nu_a(i)|^2\).
Its absolute drift and bracket rate are at most
\[
 C_*(R^2+R\sqrt Z)/u,\qquad C_*\ell_s^2 Z/u.
\]
Use \(y^2=\ell_s^2c\), the local second norm in \eqref{eq:F24},
and \eqref{eq:F22} on the linear test \(y(\nu_s-\nu_i)/c\).
Until crossing \(K^2(p/u)R^2\) or expiry of eligibility their
integrals are bounded by \(C_*(1+K\sqrt{p/u})(p/u)R^2\) and
\(C_*K^2pR^4/u^2\), since \(\int_{\rm eligible}\ell_s^2ds
\le R^2/\rho_0^2\). Use the scalar martingale bound at half the
threshold with large fixed \(K\). It suffices to test dyadic product
partitions from side comparable to \(\rho_0\ell_i/4\) to \(L\),
a total of \(e^{O(p)}\) squares up to rounding. For example enlarge
each rounded cell to a square using its longer side. Cover any
eligible square by boundedly many such squares of sides between
\(R\) and \(4R\), passing to the next level at a rounding ambiguity.
These squares have been eligible throughout. Add the incoming error
on the actual square after bounding the increment. This gives
\(e_i+C_{*,D}\sqrt{p/u}\), with no assumption on \(\Re m_0\).
Since \(\Im m_0\asymp1\), inscribed and circumscribed squares give
the mass bounds with slack.

\subsection{The spatial comparison}\label{inw:9.4}\label{sub:continuation-4}

Write \(E_s(f)=f^t\mathcal L_sf\) on real fields. The goal is
\[
 E_s(f)\asymp\mathcal D_{c_s,s}(f),\qquad
 \langle f,P_s f\rangle_{c_s}
 \le \epsilon\|f\|_{L^2(c_s)}^2+C_\epsilon\sum_I
             \left(\sum_{x\in I} c_x|f_x|\right)^2
\]
and \(\|(\ind_{\rho_{xy}\ge R}P_{xy})\|_{L^2(c_s)\to L^2(c_s)}
\le\omega\) for \(R\ge R_*(\omega)\). We request only finitely
many positive accuracies. The constants here can use the incoming
low data and the accuracies. The smallness required of \(p/u\)
may use all the stops.

\paragraph{Two matrices.}
Apply \cite[(5.22)--(5.26)]{bulk} under \eqref{eq:dictionary}.
The hypotheses are precisely the gap, volume, moment and smoothing
bounds verified in Section~\ref{sub:local-1} at the stop.
Write \(W_{ab}=|C_{ab}|^2/u\), so \(\mathcal L=\Gamma-W\).
The cited equations give
\(d\mathcal L=-\mathcal L\Gamma^{-1}\mathcal L\,ds+
d\mathcal N+\mathcal R\,ds\), with the variance, row error
and smooth error parameters of \cite[\S6.2.4]{bulk} bounded respectively
by \(C_*/u,C_*/\sqrt u,C_*/u\). Both error matrices have zero
marginals. On an epoch of length at most \(2\log2\), freeze
\(\Gamma_m\) at the start \(s_m\). The matrix bracket rate of
\(\Gamma_m^{-1/2}d\mathcal N\Gamma_m^{-1/2}\) is at most \(C_*I/u\)
by the first primitive calculation in that section, using
\eqref{eq:F1}. To control its norm without counting all sites,
separate its diagonal mass contribution. For each site
\(U_s=c_s/c_{s_m}\) satisfies
\[
 dU_s=2U_s\Im w_s+U_s(-1+O_*(u^{-1/2}))\,ds .
\]
On temporal success \(U_s=e^{-(s-s_m)}+O_{*,D}(\sqrt{p/u})\).
Integrating the difference from the deterministic equation thus
bounds the martingale part of \(U\) uniformly by \(O_{*,D}(\sqrt{p/u})\).
This part also has bracket rate \(O_*(1/u)\) before using success.

The two matrix noises left are the martingale parts of
\(\Gamma_m^{-1/2}W\Gamma_m^{-1/2}\) and of the self-adjoint
dilation of \(Q\). Both have matrix bracket rate bounded by
\(C_* I/u\), for the first by the inequality for a difference of
two self-adjoint increments. For \(Q\), the noise is
\(2C_{ab}N_{ab}/(u\sqrt{c_a c_b})\), \(N=-C[\xi]C\).
The two bracket bounds follow by summing the row variance
\cite[(5.21), \S5.3.4, proof of (5.35)]{bulk} in \(c\) and using symmetry.

The trace bracket rate of each is at most \(C_*\sum_a c_a\).
In fact \eqref{eq:F22} gives
\[
 \mathbf E_s|N_{ab}|^2\le C_*u c_ac_b
    \sum_z c_zD_{az}D_{zb}\le C_*u c_ac_bJ_0 .
\]
The internal terms in the two noises therefore contribute at most
\(C_*\sum_{ab}|C_{ab}|^2/u=C_*\sum_a c_a\), using
\(2\Re(\overline C_{ab}N_{ab})\) in the first and comparability of
frozen masses. The terms from the two exterior square roots in
\(C\) cost at most \(C_*\sum_{ab}c_ac_bD_{ab}^2/u\).
This includes the diagonal of \(W\). Upper masses give
\(\sum_a c_a\lesssim (L/\ell_i)^2\le e^{O(p)}\).

We use a trace-exponential argument for continuous matrix
martingales~\cite{BGM}, as in \cite[\S~6.1.2]{bulk}. Here the
trace of the bracket replaces a factor depending on the number
of sites. For a continuous self-adjoint martingale \(Y\) starting at zero,
suppose its matrix bracket rate \(B_s\) satisfies
\(B_s\preceq bI,\ \Tr B_s\le H\) through length \(l\). Then
\[
 \Prob\{\sup\|Y\|\ge v\}\le
 \frac{(\lambda^2/2)Hl\exp(\lambda^2 b l/2)}
      {\cosh(\lambda v)-1},\qquad \lambda>0 .
\]
Indeed stop at the crossing. The Hessian of \(\Tr e^X\) on
\((F,F)\) is at most \(\Tr(e^X F^2)\), by diagonalizing \(X\)
and using convexity along the segment between each two eigenvalues.
It\^o's formula for \(\Tr(\cosh(\lambda Y)-I)\) gives the
differential inequality for its expectation with source
\(\lambda^2 H/2\) and linear coefficient \(\lambda^2 b/2\).
Take \(b=C_*/u,\ v=K\sqrt{p/u}\), \(\lambda=v/(2b)\) for \(l\le2\).
Since \(\log u=o(p)\), large \(K\) pays all epochs with failure
\(e^{-(D+2)p}\). Consequently the first primitive of
\cite[\S6.2.4]{bulk} and the unit primitives for \(Q\) are
\(O_{*,D}(\sqrt{p/u})\). For \(Q\) the drift is
\(-Q+Q^2+O_*(u^{-1/2})\) in operator norm by the same row
calculation as in \cite[proof of (5.35)]{bulk}. Variation of
constants and summation with the exponential damping give
\begin{equation}\label{eq:analytic-short}
 \|Q_s\|\le e^{-(s-i)}q_i+(1-e^{-(s-i)})q^2+C_{*,D}\sqrt{p/u}.
\end{equation}

\paragraph{From the incoming grid to the current grid.}
Use the zero-return proof of \cite[(6.3)--(6.7)]{bulk}.
For clarity, the incoming dyadic grid \(X\) of \cite[\S6.2.2]{bulk}
has cardinality \(O((L/\ell_i)^2)=e^{O(p)}\), and there are \(O(p)\)
epochs starting at \(s_m=i+2m\log2\). For each fixed \(x\in X\)
in epoch \(m\), the normalized scalar and vector maxima \(Z_\iota\)
of \cite[\S~6.2.4]{bulk} satisfy, by the stopped estimates in
\cite[\S\S~6.1.2, 6.2.5]{bulk},
\(\mathbf E(\exp(Z_\iota^2/8)\mid\mathcal F_{s_m})\le2\).
For vectors the bound uses the trace bracket on a restricted
output cell. At level \(j\ge m\) one cell contains \(x\), and
the weights \(2^{m-j}(1+|b|)^{-9}\) for offset \(b\) have bounded
total. Jensen within an epoch and conditioning backwards over
epochs give a bound \(O_{*,D}(p)\) on the weighted sum of squares
over all epochs, simultaneously in \(x\), by
\cite[\S6.2.5]{bulk}. This union only counts \(X\).
Together with the matrix primitive this gives, for
\(A_s(f)=E_i(f_i)+\int_i^s\|\dot f_v\|_{L^2(c_v)}^2\,dv\),
\begin{equation}\label{eq:F4}
 \left|\int_i^s f^t(d\mathcal N+\mathcal R\,dv)g\right|
 \le C_{*,D}(\sqrt{p/u}+p/u)\sqrt{A_s(f)A_s(g)} .
\end{equation}
Indeed substitute the three coefficient bounds above in the
deterministic estimate of \cite[\S6.2.4]{bulk}. It uses integration
by parts against the primitives, so \eqref{eq:F4} holds for all
finite-action paths and all reached endpoints simultaneously.
The endpoint comparison and shell estimates of
\cite[\S\S6.2.6--6.2.10]{bulk} now give the three goals of this
subsection. They use the incoming form and \(J_0,J_{60}\), bounded
cell masses, \eqref{eq:F1}, and smallness of the error in
\eqref{eq:F4}, all on this same interval.

\subsection{Rows and local operators}\label{inw:9.5}\label{sub:continuation-5}

For low rows use the singleton estimate \cite[(9.8)--(9.9)]{bulk}.
Its compactness input at order zero is the preceding comparison
with \(\epsilon=1/24\). At \(j\ge60\) the shell argument of
\cite[\S9.1.4]{bulk} uses the preceding tail bound and \(J_j\le K\)
to give \(\|\rho^{j/2}P\|_{2\to2,c}\le\epsilon K^{1/4}\)
for large \(K\), with the weight taken entrywise. Thus the normalized
rows improve to below half their ceilings except at cost
\(C_*(1+p)|O|e^{-b u}\) on the representative labels, with fixed
\(b>0\). This is the unit-interval oscillation test at the end of
\cite[\S9.1.4]{bulk}, with the growing excesses there set to zero.
Apply \eqref{eq:labels} for the other rows.

For the high rows and operator tests take \(\mathcal M=\{k\}\)
and \(d_k=\delta\) in \cite[\S7]{bulk}. Choose the low probe
constants there from the low ceilings and a common admissible mass bound \(C_I\) from the geometry. In \cite[(7.25)]{bulk} the letter \(\sigma\) stands for \(512H^{1/4}\), while our \(\sigma\) is their \(d\). Next choose \(k\ge600\)
above the required orders and satisfying \cite[(7.25)]{bulk}.
After requesting the high input, decrease \(\delta\) for the
initial margin \(\delta^{4k}J_{2k}(i)\le10^{-12}\) and the weighted
Markov bound in \cite[(7.1)]{bulk}. For the latter apply the
preceding shell estimate at \(j=2k,\ K=4\delta^{-4k}\) with
sufficiently small accuracy. This bound enters only the drift
on spatial success. Choose \(\lambda_{\rm op}\) by
\cite[\S7.2.5]{bulk}, then the window length \(D_1\) and finally
\(A\) by \cite[\S7.2.4]{bulk}. The incoming slack follows since
\(\lambda_{\rm op} A^{2+\sigma}\Lambda(x)\ge
\lambda_{\rm op}A^2\|x\|_{4/3,c}\). Choose the temporal tolerance
so that \(1/2\le y_x(s)/y_x(a)\le2\) on windows of length \(D_1\).
This verifies \cite[(7.1)--(7.2), (7.17)--(7.18)]{bulk} through
the stop for previously admitted cells.

Use right mesh points \(f\) with spacing at most \((\log2)/(2k)\).
The singleton probes of \cite[\S7.2.1]{bulk} start at \(i\).
A high row contact at level four yields a representative value
above two by \eqref{eq:labels}. The weight discount to the next
mesh point is at least \(2^{-1/2}\) in fourth power, forcing a
hit. Bound these hits by \cite[(7.4)]{bulk} over \(O\) and the mesh.

The random test uses Maurey's empirical method, as presented
in~\cite[Lemma~2]{Pisier}, and relative entropy~\cite{KL}. We
follow \cite[\S\S~7.2.2--7.2.4]{bulk} but retain all physical
sites of the rectangle.
For each \(I,f\) admitted by \(f\), restart at
\(a=\max(i,f-D_1)\). The input in our normalization is
\[
 N^{-1/2}\sum_{l=1}^N y_{j_l}(a)^{-1/2}g_l e_{j_l},\qquad
 \Prob_a\{j_l=j\}=c_j(a)/c_a(I),\qquad c_a(I)=\sum_{j\in I}c_j(a),
\]
with independent labels sampled with replacement and independent
standard complex Gaussians as in \cite[(7.19)]{bulk}.
Here \(N=\lceil16C_I^2u\theta^2\rceil\), with \(C_I\ge1\) a common
mass ceiling at admission and later, and
\(\theta=512H^{1/4}/(\lambda_{\rm op}A^{2+\sigma})\) for the low
threshold \(H\) of \cite[(7.16)]{bulk}.
The mass at \(a\) may exceed \(C_I\). At a violating time \(s\)
put \(r_j^2=y_j(s)/y_j(a)\). Then
\[
 c_j(a)=e^{s-a}r_j^{-4}c_j(s),\qquad c_a(I)\le4e^{s-a}C_I.
\]
For a witness with \(\Lambda(x)=1\) the tilted label probability
of \cite[\S7.2.2]{bulk} divided by the original is thus at most
\(1+8|x_j|/\sqrt{c_j(s)}\). This verifies the entropy cost in \cite[(7.20)]{bulk} without any factor for the number of sites. The mean and
centered bounds of \cite[\S~7.2.3, (7.21)--(7.23)]{bulk} use precisely this temporal
comparison, the row bounds and \eqref{eq:F37}. In testing the
earlier mean, all intersections with the partition at \(a\)
are in our family and strictly inside admission. At \(a=i\)
use \eqref{eq:F35}. Hence \cite[(7.24)]{bulk} gives a pointwise
lower bound on the probability of detection by the original sample.

Integrate this bound over violating paths on spatial success.
Only the original sample is used for the stopped probability
\cite[(7.4)]{bulk}. By \cite[(7.25)]{bulk}, the net cost is
\(e^{-b'u+O_*(p)}\) with fixed \(b'>0\) after summing over
the rectangles and mesh points. There is no union over label
sequences. These local improvements also improve the global
test by the cell summation of \cite[\S7.2.5]{bulk}, including
a tie at a new admission. On a cell of bounded mass,
\(\Lambda(x)\lesssim\|x\|_{4/3,c}\), so the two local estimates
give \eqref{eq:F35}. Any comparable cell is handled by splitting
its input over boundedly many cells, enlarging distances by their
bounded scaled diameters.

Finally take \(p/u\) sufficiently small for all requested accuracies
and exponential costs. The spatial and low constants were chosen
before the high thresholds. Only error constants and the required
smallness of \(p/u\) use the latter. This excludes all contacts
on \(\mathcal H\) outside the stated exceptional event and proves
Proposition~\ref{pr:continuation}.
\section{Evolution of a prescribed source space}\label{inw:10}\label{sec:sources}
\subsection{Claim}\label{inw:10.1}\label{sub:sources-1}

\begin{proposition}[Restricted sources]\label{pr:sources}
At the start \(r\) of a physical leg specify \(e^{o(u)}\) complex coefficient spaces of dimensions \(o(u)\) uniformly, with linear maps \(D\) to physical sources and norms \(n\) satisfying \(\|D\xi\|_1\le n(\xi)\). All choices are measurable at \(r\). This includes the real subspaces with complex coefficients, plus one site or pairs of sites, used below. Use both orientations of the resolvent. Put
\[
B_s(\xi)=(D\xi)^*\Im G_s D\xi+\kappa_s n(\xi)^2,\qquad
 \kappa_s=e^{C_\kappa(1+r)}e^{-(s-r)/100}.
\]
The square root of \(B_s\) is a norm even for dependent source columns by the triangle inequality for the Euclidean sum of two seminorms. It need not come from an inner product. For a real coordinate \(w_s=\varphi/\ell_s\), with graph 1-Lipschitz \(\varphi\), set \(\partial A=[[w_s],A]\). Take the real and imaginary parts of \((L/(2\pi\ell_s))e^{2\pi i x_j/L}\), \(j=1,2\), or any fixed finite set of such coordinates. Assume the ordinary bounds through the stop with \eqref{eq:F35} at \(k>2m+200\), and the initial estimate \eqref{eq:G61} on the physical lattice with \(r\ge 60\log u\), \(h^2=u/M\), \(\ell_r=\sqrt{u/\beta_r}\) and \(\beta_r\asymp M^{-1}e^{-r}\). The horizon has \(e^{o(u)}\) unit pieces. Then, except on conditional probability \(e^{-c_*u+o(u)}\) given the reached initial history, simultaneously up to the stop,
\begin{equation}
\fit{
\begin{aligned}
 \|R_0\partial^jG_s D\xi\|_2+\|R_0\partial^jG_s D\xi\|_{4,c_s}
    &\le C_j\sqrt{B_s(\xi)}\quad(0\le j\le m),\\
 |(D\eta)^*\partial^jG_s D\xi|&\le C_j\sqrt{B_s(\eta)B_s(\xi)}
                                                    \quad(1\le j\le m).
 \end{aligned}
}\label{eq:F58}
\end{equation}
Use the same statement with \(G_s^*\), taking \(\partial\) after the adjoint. The leading constants through \(j\) use only incoming margins and the corresponding scalar \(J_0,J_{2l},I_{2l}\), \(l\le j\), where \(I_b=\sup_x\sum_y P_{xy}\rho_{xy}^b\). By dyadic Cauchy--Schwarz \(I_{2l}\) follows from a fixed \(J_\nu\) with \(\nu>2l+1\) and mass bounds. In particular the order \(2j+2\) suffices together with \(J_0,J_{60}\). Higher operator and moment constants may enter \(c_*\) and errors tending to zero.

\end{proposition}
Compare the restricted source estimates in
\cite[\S\S~9.1.7--9.1.10, (9.12), (9.14)--(9.15)]{bulk}.
The use of the \emph{undivided} second and fourth powers will let us control the entire martingale as a polynomial on the coefficient space. In particular we avoid an Itô differentiation of the metric quotient, and we never take a net in a norm determined by a future field.

\subsection{Fixed directions}\label{inw:10.2}\label{sub:sources-2}

Write \(Z_j=R_0\partial^j G D\xi,\ N_j=\|Z_j\|_2^2,\ F_j=\|Z_j\|_{4,c}^4,\ A_j=(D\eta)^*\partial^j G D\xi\). Superscripts for orientation are suppressed. Ward gives \(N_0=(D\xi)^*\Im G D\xi\) in either orientation. Use fixed provisional ceilings on \(N_j/B,\ F_j/B^2\) and \(|A_j|/\sqrt{B(\eta)B(\xi)}\) for \(j\ge1\), together with \(F_0/B^2\). The first contact is on the whole coefficient sphere in both orientations, including every coordinate. Denote the two denominators \(B=B_s(\xi)\) and \(B_*= \sqrt{B_s(\eta)B_s(\xi)}\).

Apply the first paragraph of \cite[\S~9.1.8]{bulk} under
\eqref{eq:dictionary}. The cell bound \eqref{eq:F35} absorbs
\((1+\rho_{IJ})^l\) in the commutator by summation, since
\(k>2m+200\). Thus \(C_l=\partial^l C\) is bounded on the
second norm and from \(2\) or \(4/3,c\) to \(4,c\).
For \(V_1=[v]+B_1\), with \(B_1\) the matrix \(B\) in
\eqref{eq:F21}, the same paragraph gives
\(\|\partial^bV_1\|\lesssim_*u^{-1/2}\), using
\eqref{eq:F24} and \(I_{2b}\) in \cite[(7.6)]{bulk}.

Use \(\Xi\) for the differential called \(\xi\) in \eqref{eq:F21}. Commuting that equation, and freezing the exterior factor, the noise and drift of \(R_0\,d(\partial^jG D\xi)\) are
\begin{equation}
-\sum_{l=0}^j \binom{j}{l} C_l[\Xi]Z_{j-l},\qquad
 -jZ_j/2+\sum_{l+b+d=j}\frac{j!}{l!\,b!\,d!} C_l(\partial^b V_1) Z_d .\label{eq:F59}
\end{equation}
This uses \(\dot w_s=-w_s/2\) and diagonality of the noise. The drift sum has second and \(4,c\) norms \(O_*(\sqrt{B/u})\). The reverse formula follows by conjugating the symmetric matrices before commuting.

Apply the differential estimates of
\cite[\S~9.1.9, (9.14)--(9.16)]{bulk} on this stop.
The bulk inputs are \(D\xi/\sqrt u,D\eta/\sqrt u\).
The outputs, pairings and \(N_j,F_j\) then agree exactly by
\eqref{eq:dictionary}. The regularizer enters only through the
provisional ceilings, before any division. Indeed
\(R_{\rm b}G'D\xi/\sqrt u=R_0GD\xi\), and the cell measure
\(c\) is unchanged. In particular
\(F_j=u\beta_s\sum_x|(\partial^j G D\xi)_x|^4\).
The leading bare square keeps coefficient \(1+j/2\) for \(j>0\)
and the remaining column estimates use \(I_{2l},J_{2l}\),
\(l\le j\). The response terms use \eqref{eq:F22} and the
commutator bounds above. Thus
\begin{equation}
\fit{
\begin{aligned}
 |\operatorname{drift} N_0|&\lesssim_* N_0/\sqrt u,\\
 \operatorname{drift}N_j&\le -jN_j/2+C_j^0\sum_{d<j}N_d+O_*(B/\sqrt u)
                                                        &&(j\ge1),\\
 \operatorname{drift}F_j&\le -(1+2j)F_j+C_j^1\sqrt{F_j}\sum_{d\le j}N_d
                                      +O_*(B^2/\sqrt u) &&(j\ge0).
 \end{aligned}
}\label{eq:F60}
\end{equation}
The same calculation gives
\(\left|\operatorname{drift}A_j+jA_j/2\right|
\lesssim_* B_*/\sqrt u\) and bracket rates for \(N_j,F_j,A_j\)
bounded respectively by \(C_*(B^2,B^4,B_*^2)/u\).
For \(N_0\) use Ward and the imaginary part of the pairing. For
\(F_j\) the dual test is \(|Z_j|^2Z_j/c\), of \(4/3,c\) norm
\(F_j^{3/4}\). The pairing uses opposite orientations, taking the
commutator after adjunction. No initial-time or volume assumption of
the bulk proposition enters these calculations.

\subsection{Raw polynomial primitives and the physical metric}\label{inw:10.3}\label{sub:sources-3}

The initial bounds have arbitrary fixed slack by \eqref{eq:G61} and the choice of \(C_\kappa\). In fact summing the exponential kernel there with \(\beta_r y,\ u\beta_r\) uses \(\sup y\le e^{C r}\), \(u\beta_r/h^2=O(1)\) and \(|w_x-w_y|\le h\,d_{\rm g}(x,y)/(h\ell_r)\), \(h\ell_r\gtrsim1\). This bounds the two output norms on a site by \(e^{C_j'(1+r)}\), and the same bound holds on entries of each positive commutator. Then use \(\|D\xi\|_1\le n(\xi)\). The regularizer uses the original physical time \(r\).

At each reached integer reset \(a=r+n\) freeze
\(b(\xi)=\sqrt{B_a(\xi)}\) for one unit of time or until the end.
Stop also on first exit from \(.95b^2\le B_s\le1.05b^2\) on the
full space. Up to this common stop, integrate the finitely many
scalar coefficients of the original integrands. The raw martingale
primitives of \(N_j,F_j,A_j\) are then quadratic, quartic and
bilinear, respectively, in real coordinates. Take real and imaginary
parts for pairings.

For a homogeneous polynomial of degree \(d\le4\) with maximum
modulus \(P\) on the unit ball, signed polarization bounds its
symmetric form by \(d^d P/d!\). Replacing a unit input by a net
point costs at most \(\epsilon d^{d+1}P/d!\), or \(2\epsilon P\)
for a bilinear test on two nets. A fixed small \(\epsilon\) thus
gives \(P\) at most twice the net maximum, simultaneously at all
times. A greedy separated selection from a countable dense normalized
list gives measurable nets in the frozen norm, of cardinality
at most \((1+C/\epsilon)^{2\dim_{\mathbb C}}\) by disjoint balls.

The bracket estimates on these frozen unit balls are \(C_*/u\) over the stopped piece. Thus at cost \(e^{-c_*u+o(u)}\) the raw primitive maxima on \emph{all} these balls are smaller than any prescribed fixed tolerance, by scalar maximal estimates, the net bound and the assumed counts of spaces and resets. The first line in \eqref{eq:F60} then gives \(|N_0(s)-N_0(a)|\le .01 b^2\) with an appropriately small tolerance. The change in the regularizer is at most \(.01 b^2\). On this event the metric guard improves to \([.98,1.02]\) times \(b^2\).

Choose the ceilings successively for \(N_j\) by increasing order, then \(F_j\) using the \(N_d\) ceilings for \(d\le j\), and fixed positive ceilings for \(A_j\), all relative to the current metric. Equations \eqref{eq:F60} imply that on the frozen unit ball the drift inequalities for the raw powers are at most \(-a_0 X+a_0 H_0/16\), with \(a_0\ge1/2\) the displayed damping and \(H_0\) the corresponding ceiling. Indeed the lower-order values are bounded by fixed multiples of their ceilings, the square-root term by a fixed multiple of \(\sqrt{H_0}\), and the \(O_*\) errors vanish. For complex pairings use the explicit linear damping and bound the modulus of the drift remainder by \(a_0 H_0/16\) on the two frozen unit balls. These choices have the claimed low-data dependence. Only the choice of initial regularizer and the size threshold need use the largest order.

With reset values \(\le H_0/2\), integration against the deterministic damping kernel bounds the frozen normalized maximum throughout a unit by \(H_0/2+2\varepsilon H_0\) and at the end by
\[
\big(e^{-1/2}/2+(1-e^{-1/2})/16+2\varepsilon\big)H_0 .
\]
Here the raw primitive tolerance is \(\varepsilon H_0\) in modulus. The factor two follows by integration by parts. Converting back to the current metric costs at most \(.98^{-2}\) even at degree four. Thus for small fixed \(\varepsilon\) there is strict improvement at every contact and the half bound is restored at full resets. This proves Proposition~\ref{pr:sources} on the original stopped physical interval.\hfill\(\square\)

In the sublinear evolution the representative spaces and pairs have
log count \(O_B(T)\) and dimension \(o(u)\). The near-strip and
far-column comparisons in Section~\ref{sub:native-legs-2} extend the
bounds to all labels without a union over physical sites at the free
edge. We estimate hits conditionally only \emph{before the ordinary
stops}. Intersect the unconditional local form event afterwards on
the joint experiment, so \eqref{eq:G99} on the guard intersection
incurs no extra error.

\clearpage
\edgepart{Preparation on a polynomial lattice}\label{part:2}
We turn to the beginning of the Gaussian evolution. At time zero the
solution is constant, but the bounds for a long interval are not yet
available. We prepare them in time \(60\log u\), first on a square
whose size and reciprocal mesh are polynomial in \(u\). Call such
a periodic comparison square a primary square. A proposal is a
fresh Brownian path on one of its short time intervals. Its endpoint
may have to be displaced to agree with the endpoints on overlapping
squares. We realize most of the displacement immediately and keep
the remaining signed matrix for later removal.

Proposition~\ref{pr:warm} gives a test made on the proposal
\emph{before} knowing this displacement. Its probability of rejection
can be a negative power of \(u\). Applying such a test simultaneously
on the final volume would be too expensive. The assignment in
Section~\ref{sec:common-path} uses this probability only to control
the cost of the corrections. We will also need lists of nonnegative
sources, each of total mass one. Their Gram matrices must retain
many directions of macroscopic size. We include the tests of these
lists on the same proposals.

We use the algebraic normalizations of the short-time
arguments in \cite[\S\S~8, 13--16]{bulk}.
The momentum shell, the high imaginary widths and the conversion
between weighted norms are treated below at the edge parameters.
In particular the inverse mesh bound applies only in this part of
the construction. Section~\ref{sec:propagate} gives an estimate on
the physical lattice for all meshes.
\section{The free solution and the first time interval}\label{inw:11}\label{sec:warm}
\subsection{Tests made before selecting displacements}\label{inw:11.1}\label{sub:warm-1}

Take unit nearest-neighbor hopping, periodic boundary conditions, \(E=4-d\), \(u=Md+\log M/(4\pi)\), \(h^2=u/M\), and either \(T=32u^{.9}\) or \(T=c_*u\) with fixed \(0<c_*\le1\).
For both clocks the only correction to \(\gamma M=1\) is \(O(e^{-T})\).
The stochastic estimates use \(u\). We shall also use
\(D_{\rm w}=u^{10^{-4}}\) to choose the sizes of the installations,
so that the same estimates allow the longer lists in the lower bound. Take \(0\le d\le d_0\) with \(d_0\) small. In this proof \(h^{-1}\le 2u^{2B}\), including the \emph{primed} parameters of \eqref{eq:G41} at the same \(u,T\). The even primary side \(n\) satisfies \(hn\asymp u^{B_0}\) with \(B_0>40\). Both powers are fixed. Take
\[
\gamma=(M(1-e^{-T}))^{-1},\quad \beta=\gamma e^{-s},
 \quad s_a=10^{-10}\log D_{\rm w},\quad s_w=60\Lambda,\quad \Lambda=\log u.
\]
Initialize each primary at the free matrix with the positive root \(m_0\). Use the initial interval to \(s_a\), then intervals of lengths in \([L_0,2L_0]\) up to \(s_w\), where \(L_0\) is a sufficiently large fixed number. Fresh independent real diagonal Brownian increments have covariance \(\beta\,ds\). Keep all previous installations fixed within the interval. Use
\[
\nfit{
G=(H-E-\beta[\nu])^{-1},\quad \nu=\operatorname{diag}G,\quad y=\Im\nu>0,\quad
 R=[\sqrt{\beta y}],\quad C=RGR,\quad c=\beta y^2/u,\quad \Gamma=[c].
}
\]
Square brackets on a vector mean diagonal multiplication. At each right endpoint allow the following operation on every cell \(I\) of the rectangular partition of sides comparable to \(\ell_s=\sqrt{u/\beta}\). Compute the common metric and signed residual in physical units, with a bounded number of incident states. Include the current state, and use only states passing the pre-join tests. Thus
\[
\nfit{
\mathfrak D=|C|^{.98},\quad Z_I=(\pi_I\mathfrak D\pi_I^t)^{3/4},\quad
 V_I=\sum_{\rm incident} R_I^{-1} Z_I R_I^{-1},\quad S_I=V_I^{1/2}[a_I]V_I^{1/2},
}
\]
\[
t_c=D_{\rm w}^{-b_c},\qquad T_I=V_I^{-1/2}S_I\mathbf1_{|S_I|>t_c}V_I^{-1/2},
 \qquad H^+=H+[a_I]-T_I
\]
on that cell. Put \(a_I=T_I=0\) if the proposed \(\mathcal A_I=\|a_I\|_2^2/\beta\) exceeds \(u^2\). Use \(b_c=.0002/32,\ b_j=.0001/32,\ b_s=.00009/32,\ a=10^{-8}/32,\ \kappa=10^{-7}/32\). More generally for the propagation tests allow any real
symmetric installation \(J_I\) on each cell with
\(\|V_I^{1/2}J_I V_I^{1/2}\|\le t_c\).
The rule above installs \(J_I=[a_I]-T_I\) and satisfies this
condition by spectral calculus. Different copies may choose different \(J_I\) for this common metric. The rank assertion below concerns the displayed spectral rule. There is no assumption on how the proposals for \(a_I\) are selected.

Write \(P_{xz}=|C_{xz}|^2/(u c_x),\ Q_{xz}=\beta G_{xz}^2,\ \mathcal L=\Gamma(I-P)\), \(D_{xz}=P_{xz}/c_z\), \(\rho_{xz}=d_{\rm g}(x,z)/\ell_s\), \(J_j=\sup_x\int \rho_{xz}^{2j}D_{xz}^2\,dc_z,\ J=J_0\). Here \(d_{\rm g}\) is lattice graph distance. For an input set \(I\), \(\rho_{\cdot I}\) is the corresponding minimum over sites in the set. Counting vector \(b\) has \(p,c\) norm \(\|b/\sqrt c\|_{L^p(c)}\). The mixed norm maps \(4/3,c\) to \(4,c\). Plain matrix norms are Hilbert norms in counting coordinates.

\begin{proposition}[Tests on a primary square]\label{pr:warm}
For arbitrary fixed \(D_*\) there are measurable tests on each fresh motion, before seeing any current displacement, with rejection probability at most \(u^{-D_*}\) at every accepted incoming history. For every sequence passing the tests and every sequence of the indicated installations the positive branch exists, with
\begin{equation}
\fit{
\begin{aligned}
 \sup|\nu-m_0|&=o(1),\quad
 \mathcal L=(1+o(1))\overline{\mathcal L}_s,\quad
 \|Q\|\lesssim_* u^{-10^{-14}}\quad(s\ge s_a),\\
 J&\le B_*+D_{\rm w}^{-b_j} A(s)^4,\quad A(s)=u^{.23}e^{-(s-s_a)/100}+D_{\rm w}^a,\\
 \|C\|_{\rm mix}&\lesssim A(s)^2,\quad
 \sup_{\omega\ge1}\|\Im\big((C^{-1}-i(\omega-1))^{-1}\big)\|_{\rm mix}
                 \lesssim_*D_{\rm w}^a A(s)^2 .                                      
\end{aligned}
}\label{eq:W1}
\end{equation}
These assertions from \(s_a\) include both sides of every join. The free root \(m_0\) and comparison form are given below. All normalized passive diagonals \(N_{\omega,xx}/(uc_x)\), with \(N_\omega=\Im(C^{-1}-i(\omega-1))^{-1}\), are bounded. The field smoothing \eqref{eq:W8} below holds. At \(s_w\) the conclusions include \(J_0+J_{60}+J_{2k}\le C_k\) and
\[
\|[(1+\rho_{\cdot I})^k]C\mathbf1_I\|_{\rm mix}
 +\|[(1+\rho_{\cdot I})^k]C^*\mathbf1_I\|_{\rm mix}\le C_k
\]
for any fixed finite list of orders, with low constants chosen before higher orders. For the spectral rule above we also have
\begin{equation}
\fit{
\begin{aligned}
 &\|T_I\|\le \beta u^{24},\quad \|T_I\|_{\infty\to1}\lesssim u^2/t_c,\\
 &\operatorname{rank}T_I\le u^{-.00018}\|a_I\|_2^2/(\beta_{\rm prev}-\beta)
                 \qquad(\mathcal A_I\le u^{.9905}).                         
 \end{aligned}
}\label{eq:W2}
\end{equation}
For each \(1\le k_1\lesssim_* uD_{\rm w}^{-.04}\) allow up to \(\exp(C_* k_1\Lambda)\) deterministic lists \(S_0\) of \(k_1\) real probability columns each. Require support disks of scaled radii \(\le1/8\) in a common chart of diameter \(O(u)\), with center separation at least \(c|j-l|-C\) in the list order. Then simultaneously
\begin{equation}
\#\{\lambda(S_0^t\Im G_{s_w}S_0)\ge c'\}\ge c' k_1/\log(2+k_1).\label{eq:W3}
\end{equation}
Constants with a star can depend on fixed polynomial powers. The powers in \eqref{eq:W2} are absolute. In fact we obtain the
stronger normalized source estimate \eqref{eq:L6} below on the
same lists.

\end{proposition}

We prove this proposition by a common stopping argument. The tests up to the first contact include all the bounds used by the other tests. The estimates on a new interval hold given any accepted history at its left endpoint. At its right endpoint a deterministic comparison, uniform in the proposed signed displacement, restores the inequalities for the next interval. Section~\ref{sec:closure} ends the proof.

The algebra of the real evolution is that of \cite[\S\S~8.1.1--8.1.2, (8.1)--(8.2)]{bulk}. In applying short interval calculations from that paper we use \(u\) for its size and polynomial bookkeeping parameters and keep the actual \(\beta\) after normalization. For example the terminal comparison length is of order \(u^{31}/h\) and the inverse variance of order \(u^{61}/h^2\). Both are polynomial on this lattice. The free symbol and the first entrance into the bounds must be estimated separately.

\subsection{Free data}\label{inw:11.2}\label{sub:warm-2}

Use \(p\in[-\pi,\pi]^2,\ e=2\cos p_1+2\cos p_2=4-\Omega\), normalized Haar integral. The scalar at time zero solves \(m_0=F_n(E+\gamma m_0)\) for \(F_n(z)=n^{-2}\sum_p(e(p)-z)^{-1}\) on the Fourier grid. Near zero, changing variables to \(2\sin(p_j/2)\) shows that \(\Omega\) has analytic density \(b(t)\) with \(b(0)=1/(4\pi)\). Indeed the angular average of the analytic Jacobian has only even powers of the radius. On subtracting \(b(w)\) inside a small fixed radial interval \([0,r]\), one obtains
\[
F_\infty(4-w)=b(w)(\log w-\log(w-r))+b_1(w),\quad \Im w<0,
\]
with \(b_1\) analytic and real on the real interval near zero. On a fixed small disk about \(F_\infty(4-h^2+i/M)\) the imaginary part is between positive constants. For \(m\) there, \(4-E-\gamma m=h^2(1+O_*((1+\Lambda)/u))\), with negative imaginary part of magnitude comparable to \(h^2/u\). Thus the integral map has derivative \(O(1/u)\) and maps the disk strictly inside itself. For grid errors move each contour by \(c h/u\) with the sign of the Fourier coefficient. The change of dispersion is \(O(c h\sqrt\Omega/u+c^2 h^2/u^2)\), smaller than half the denominator by separating \(\Omega\le4h^2\) from its complement. Summing nonprincipal period copies for the kernel and its derivative costs \(O(M^2 e^{-c hn/u})\). The contraction gives the desired branch, with
\[
Y=\Im m_0\asymp1,\qquad \Re m_0=(4\pi)^{-1}\log h^2+O(1),\qquad
 |\gamma F_n'(E+\gamma m_0)|=O(u^{-1}).
\]
The same derivative estimate holds along a vertical extension of height \(h^2 u^{-1+10^{-12}}\). All free imaginary diagonals with added nonnegative width are bounded, by integrating the Poisson kernel against the bounded density near zero and using the gap to the other frequencies. The contour bound remains valid.

Write \(E+\gamma m_0=\alpha+i\eta,\ f=(e-\alpha-i\eta)^{-1},\ c_0^\circ=\gamma Y^2/u\). Ward gives \(\gamma n^{-2}\sum |f|^2=1\). Consequently \(1-\Re\widehat Q_0\) and \(1-\widehat P_0\) are the means times \(\gamma/2\) of \(|f(p)-\overline{f(p+\xi)}|^2\) and \(|f(p)-f(p+\xi)|^2\) respectively. The shell \(|e-\alpha|\le\eta\) has measure comparable to \(\eta\) on the grid, also in each fixed angular sector of positive aperture, by the boundary error \(O(h/n+n^{-2})\). On this shell \(\Im f\gtrsim1/\eta\). For the second difference take \(|p_j|\asymp h\) with \(\sin p_j\sin\xi_j\ge0\). The shifted dispersion differs by at least \(c h|\xi|\) since
\(\cos p_j-\cos(p_j+\xi_j)=\cos p_j(1-\cos\xi_j)+\sin p_j\sin\xi_j\).
The ratio to the shifted denominator is at least \(c\min(1,h|\xi|/\eta)\). The reverse bound in mean square uses translation and \(\operatorname{avg}|\nabla f|^2\lesssim h^2\eta^{-3}\) on each translated grid. Compare on each mesh square with the integral of \(C(\Omega+\eta)/((\Omega-4+\alpha)^2+\eta^2)^2\) by the dispersion bound. This proves
\begin{equation}
\fit{
1-\Re\widehat Q_0\gtrsim 1,\qquad 1-\widehat P_0\asymp\min(1,|\xi|^2/c_0^\circ),
 \qquad \sum_z P_{0z}(0)d_{\rm g}(0,z)^2\lesssim1/c_0^\circ.
}\label{eq:W4}
\end{equation}
The last test uses the first nonzero frequency on each axis and \(1-\cos v\gtrsim v^2\) for \(|v|\le\pi\).

For the fourth norm split the infinite-volume multiplier near its shell by a smooth cutoff at \(\Omega/(4-\alpha)\in[1/2,2]\) equal to one near 1. In scaled momentum \(p/h\), the level curves have bounded length, speed and curvature bounded away from zero, and bounded first three derivatives by the same sine coordinates. The Fourier integral on a level curve costs \(C(1+h|x|)^{-1/2}\). To see this partition into a bounded number of arcs where either projected first or second derivative is bounded below. In the latter case remove \(|\phi'|\le(h|x|)^{-1/2}\) and integrate by parts on each remaining monotone arc. The radial integral costs \(C(1+\Lambda)\). Beyond \(h|x|=u^4\), four integrations by parts instead give \(C u^5(h|x|)^{-4}\). The fourth sum is \(O(h^{-2}(1+\Lambda)^5)\). The complementary pieces on dyadic scales \(R\gtrsim h\), including the inner ball, have coefficients \(O((1+R|x|)^{-4})\) by rescaling, so their fourth norms sum to \(O(h^{-1/2})\). The contour estimate handles the other images. Multiplication of the fourth sum by \(\gamma u/Y^2\) gives \(J(0)\lesssim(1+\Lambda)^5\).

For \eqref{eq:W3} initially restrict the positive Fourier integral of the imaginary part to the same shell of width \(2\eta\). It has mass comparable to one. Each diagonal is bounded below since after removal of a center phase all source phases lie in an arc of radius \(<.3\) at the scaled frequencies. The preceding angular bound gives absolute entries \(\lesssim(1+|j-l|)^{-1/2}\). The grid approximation costs \(O(u^2/(hn))\) per entry by the boundary error and the \(O(u^2)\) gradient on the scaled disk including the displacement phase. Thus the restricted matrix has trace \(\gtrsim k_1\) and squared Hilbert--Schmidt norm \(O(k_1\log(2+k_1))\). Cauchy--Schwarz on eigenvalues above half the lower average, then positive order, proves \eqref{eq:W3} at time zero.

\subsection{Differential and form estimates on a stopped interval}\label{inw:11.3}\label{sub:warm-3}

Replace the physical \(H-E,\beta,\nu,G\) by \(Y(H-E),Y^2\beta,\nu/Y,G/Y\), preserving \(C,c,Q,P\), the form, and the signed metric test. Lengths change by fixed factors. Now \(y(0)=1,\ c_s^\circ=\beta/u\). On the joint stop allow a sufficiently small fixed error in \(y,\ Q-\bar Q\) and relative inverse form, and \(J\le B_s,\ \epsilon=B_s/u\le u^{-.069}\). Use the orthogonal projection \(\Pi\) off constants and the deterministic comparisons
\[
\nfit{
\bar Q=e^{-s}Q_0(I-(1-e^{-s})Q_0)^{-1},\quad
 U_s=\mathcal L_0^\dagger+((c_s^\circ)^{-1}-(c_0^\circ)^{-1})\Pi,\quad
 \overline{\mathcal L}_s=U_s^\dagger .
}
\]
The first acts on the whole space. We use the inverse form calculation
of \cite[\S~13.2, (13.8)--(13.14)]{bulk}. In those estimates the
site count, the cell lengths and all inverse masses are polynomial
in \(u\), \(Y\) stays between positive constants, and the inverse
of the analytic Jacobian is bounded by the comparison just below.
The low frequency split in \cite[(13.13)]{bulk} has to be made
at \(\sqrt{c_0^\circ}\) for our symbol. We give the resulting
error bounds explicitly. By \eqref{eq:W4}, \(\|\bar Q\|\lesssim e^{-s}\) and \(I-\bar Q\) is uniformly invertible. The form symbol is comparable to \(\min(c_s^\circ,|\xi|^2)\), with zero at zero. The inverse hypothesis can be imposed first as two-sided form comparison.

Set \(\mathcal Q=[1/y]Q[y]\), \(S=(I-\mathcal Q)^{-1}\). Then \(|\mathcal Q|_{\rm entry}=P\) by the definitions. The norm of \(S\) on \(L^2(c)\) is bounded and on sup is \(O_*(1+\Lambda)\). In fact \((I+\mathcal Q)/2\) contracts sup and has Hilbert norm at most \(1-c_*\) by the parallelogram law and the inverse bound. In its geometric sum pay \(O_*(1+\Lambda)\) terms in sup and then change norms at polynomial cost.

Use \(\mathbb E_s\) for contraction of differentials per unit time. Write the physical change in the current units as \(dH=[\sqrt\beta\,dW]\) for independent standard motions. With \(Z_x=dW_x/\sqrt{uc_x}\), the inverse rule and the diagonal equation give
\begin{equation}
\fit{
\begin{aligned}
 d\nu/y&=w+v_0 ds,\qquad \xi=Z-w=SZ,\\
 R\,dG\,R&=-C[\xi]C+C\mathcal V C\,ds,\qquad
 F=\mathbb E_s([\xi]C[\xi]-[Z]C[Z]),\\
 \mathcal V&=[v_0]+F,\qquad v_0=S\big((CFC)_{xx}/(u c_x)\big)_x .           
\end{aligned}
}\label{eq:W5}
\end{equation}
Indeed the bare diagonal contraction \(\mathbb E_s[Z]C[Z]=[\nu/y]\) cancels the derivative from \(\dot\beta=-\beta\) with its real part intact. The diagonal noise equation is \(w=-\mathcal Q(Z-w)\). Hence
\[
\nfit{
\mathbb E_s\xi\xi^*\preceq C_*[uc]^{-1},\quad
 \sup_x\mathbb E_s|w_x|^2\lesssim\epsilon,\quad
 \|v_0\|_\infty+\|\mathcal V\|\lesssim_*(1+\Lambda)\sqrt\epsilon .
}
\]
Use \(w=-\mathcal Q SZ\) and the row second norm \(\sqrt J\). In the mixed contraction defining \(F\) pair \(C[Z]b\) with \([w]a\), using \(\mathbb E_s\|C[Z]b\|^2=\|b\|^2\). The double \(w\) costs \(O(\epsilon)\). Finally \(\|Ce_x\|^2=uc_x\).

Here are two elementary counting bounds. For unit \(b\), put \(f=|Cb|^2/c,\ L=\|f\|_{2,c}\) in field norms. The set where \(f>L^2/2\) has \(c\)-mass at most \(2/L^2\) and carries half or more of the squared norm. Test with nonnegative unit \(g\) there. By Ward
\[
\int gf\,dc\le\|[\sqrt g]\Im C[\sqrt g]\|_{\rm HS}
      \le (u\langle g,Pg\rangle_c)^{1/2}
      \le (u\sqrt{2J}/L)^{1/2}.
\]
The last inequality uses Hilbert--Schmidt restriction of the density \(D\) to the set. Thus \(\|C\|_{2\to4,c}\lesssim u^{1/4}\epsilon^{1/12}\). For unit \(4/3,c\) inputs split at density \(|x|/\sqrt c=(u\epsilon^{1/3})^{3/4}\). The low part has second norm at most \((u\epsilon^{1/3})^{1/4}\). For two high parts factor out \([\sqrt g]\) with \(g=|x/\sqrt c|^{2/3}\) on each side. The residual vectors and fields have second norm at most one, and the squared Hilbert--Schmidt norm between these weights is at most \(u\sqrt{2J/(u\epsilon^{1/3})}\) as above. Consequently
\begin{equation}
\|C\|_{2\to4,c}\lesssim u^{1/4}\epsilon^{1/12},\qquad
 \|C\|_{\rm mix}\lesssim\sqrt u\,\epsilon^{1/6}.\label{eq:W6}
\end{equation}

The two matrix equations are
\begin{equation}
\fit{
\begin{aligned}
 dQ&=(-Q+Q^2+R_Q)\,ds+dM,\\
 d\mathcal L&=(-\mathcal L\Gamma^{-1}\mathcal L+R_E)\,ds+dN,\\
 \|R_Q\|&\lesssim_*(1+\Lambda)\sqrt\epsilon,\qquad
 \pm R_E\preceq C_*(1+\Lambda)\sqrt\epsilon\,\mathcal L,\\
 \|\mathbb E_s(dM^*dM)\|+\|\mathbb E_s(dM dM^*)\|&\lesssim\epsilon^{2/3},\\
 \mathbb E_s dN\,U_s\,dN&\preceq C_*(\epsilon^{2/3}+(1+\Lambda)/u)\mathcal L.  
\end{aligned}
}\label{eq:W7}
\end{equation}
We give the verification because the inverse becomes large at low frequency.

\par\smallskip\noindent\(\bullet\)\enspace In \(Q\) the factor \(\beta\) gives \(-Q\), and the square of \(-C[Z]C\) gives \(Q^2\) by independence. The row lengths of \(C[Z]C,C[w]C,C\mathcal VC\), divided by \(\sqrt{uc_x}\), cost \(1,O(\sqrt\epsilon),O_*((1+\Lambda)\sqrt\epsilon)\) in quadratic mean or norm. Thus all remaining terms have the asserted bound by row Cauchy and Schur with weights \(\sqrt c\). The same absolute row estimates on fields apply to the error drifts of \(\mathcal Q\) and \(P\), including differentiation of \(y\). For \(P\) the leading drift is \(-P+P^2\). Absolute row sums of entry standard deviations are \(O(1)\) by the same calculation.
\par\smallskip\noindent\(\bullet\)\enspace For a real field \(f\), \(2u\mathcal L(f)=\|D_f\|_{\rm HS}^2\) with \(D_f=[f]C-C[f]\). At a bare insertion \(x\), put \(p_z=|C_{xz}|^2\). The two exterior factors \(R\) give \(-1/2\) each and the bare square gives the product term, so the drift times \(u\), collected at \(x\), is
\[
-\sum_z p_z(f_z-f_x)^2+\frac{\sum_{zl}p_zp_l(f_z-f_l)^2}{2uc_x}
       =-\frac1{uc_x}\Big(\sum_z p_z(f_z-f_x)\Big)^2 .
\]
This gives exactly the negative form in \eqref{eq:W7}. Every other derivative of the exterior factors has relative noise \(O(\sqrt\epsilon)\) or drift \(O_*((1+\Lambda)\sqrt\epsilon)\). In each inner product insert the commutator in each matrix position. A commutator at an end of a drift product uses the norm bounds for \(F,[v_0]\). The quadratic mean norms of \(D_f[Z]C,D_f[w]C\) are \(\le\|D_f\|_{\rm HS}\) and \(O(\sqrt\epsilon)\|D_f\|_{\rm HS}\). These estimates and transposition pay all noise squares involving a response, including the exterior crosses. A middle commutator in a contracted drift satisfies
\[
\|\mathbb E_s[w]D_f[Z]C\|_{\rm HS}^2
   \lesssim \epsilon\,\mathbb E_s\|D_f[Z]C\|_{\rm HS}^2 .
\]
This follows row by row. The other order follows by transposition and a double response improves the bound. This proves the relative error on all fields.
\par\smallskip\noindent\(\bullet\)\enspace Write \(V_x(f)=\sum_z P_{xz}|f_z-f_x|^2\). Then
\[
\nfit{
\mathbb E_s|(\Gamma^{-1}dNf)_x|^2\lesssim \epsilon^{2/3} V_x(f),\qquad
 \mathbb E_s|f^*dNg|^2\lesssim u^{-1}\int V_x(f)V_x(g)\,dc_x .
}
\]
In the first estimate use the pair difference at \(x\). The inner insertion contributes at most \(C/u\) times
\(\|[\sqrt{D_{x\cdot}}] C [f-f_x]\overline C e_x/\sqrt{u c_x}\|_2^2\)
and its conjugate version, by \eqref{eq:W5}. Use \eqref{eq:W6} and Hölder to get \(C u^{-1}\sqrt J\, u^{1/2}\epsilon^{1/6}V_x(f)\). The exterior variance costs \(O(\epsilon)V_x(f)\). Omitting centering gives the corresponding bound with \(P|f|^2\) for \(\mathcal Q\) and \(P\), also for the \(Q\) martingale in field coordinates. Summing in \(c\) and using symmetry gives both matrix brackets of \(M\).
\par\smallskip\noindent\(\bullet\)\enspace For the second estimate, vary \(C\) to \([ \sqrt{1+\Im z}](C^{-1}-[z])^{-1}[\sqrt{1+\Im z}]\) at one site \(x\). Ward still holds, so the derivative of the matrix \(([\operatorname{diag}\Im C]-|C|_{\rm entry}^2)/u\) kills constants on both sides. For real \(f,g\) center both at \(x\). All exterior variations now disappear. With \(a=[f-f_x]Ce_x,\ b=[g-g_x]Ce_x\), the diagonal variation is \(u^{-1}\Im(z_x a^t b)\) and the internal pair variation is \(-2u^{-1}\Re(z_x a^t\overline C b)\). Thus the coefficient costs at most \(3 c_x\sqrt{V_x(f)V_x(g)}\). The actual direction is \(z=-\xi\), with \(-\Im\xi=\Im w\). Equation \eqref{eq:W5} and real decomposition give the claim. For \(U_s\), frequencies above \(\sqrt{c_0^\circ}\) are bounded by \(C/c_s^\circ\) using \eqref{eq:W4}. Below this use the row estimate for the same constant part and the bilinear estimate on each normalized character for the \(C/|\xi|^2\) part. Since \(V_x\) on a character is at most \(4/n^2\), the extra cost is at most \(C(un^2)^{-1}\sum_{0<|\xi|\lesssim\sqrt{c_0^\circ}}|\xi|^{-2}\lesssim_*(1+\Lambda)/u\). This proves \eqref{eq:W7}.

For the trace-exponential method for continuous matrix martingales
compare~\cite{BGM} and \cite[proof of (5.35)]{bulk}. For every Hermitian primitive starting at zero with predictable squared matrix integral bounded by \(b I\), the probability of norm reaching \(d\) is at most \(2N_{\rm dim}\exp(-d^2/(2b))\). Indeed \(\operatorname{Tr} e^{\lambda X-\lambda^2\int dX\,dX/2}\) is a nonnegative supermartingale. The Hessian of trace exponential at \(A\) on \(B\) is \(\int_0^1\operatorname{Tr}(e^{tA}B e^{(1-t)A}B)\,dt\le\operatorname{Tr}(e^A B^2)\) by diagonalization and convexity. Stop at a positive crossing, use \(\lambda=d/b\), then change sign. Hermitian dilation treats rectangular martingales. All dimensions here are polynomial.

On \(\Pi\) invert the form and write \(K=\mathcal L^\dagger\). The leading drift is \(\Pi\Gamma^{-1}\Pi\), differing from \(\dot U_s\) by relative \(O(\|y-1\|_\infty)\). The error and inverse Itô correction \(K\mathbb E_s(dN K dN)K\) are bounded in both signs by \(C_*((1+\Lambda)\sqrt\epsilon+(1+\Lambda)/u)U_s\). Partition a stage into deterministic intervals of length \(\le1\) and freeze \(U_r\) at their respective right endpoints. The martingale \(-K dN K\) between two \(U_r^{-1/2}\)'s has bracket rate \(O_*(\epsilon^{2/3}+(1+\Lambda)/u)\) since \(K U_r^{-1}K\preceq 2K\) on the stop. Also \(U_s\preceq U_r\preceq C U_s\) there. Test these primitives, the \(Q\) primitives, and both raw diagonal components at tolerance \(u^{-.01}\) each, paying less than any fixed inverse polynomial since the worst rate is \(O_*(u^{-.046}+(1+\Lambda)/u)\).

Use now the join bounds proved in Section~\ref{sub:closure-3}, \(O_*(D_{\rm w}^{-b_j})\) for the raw changes and \(Q\), and relative \(O_*(D_{\rm w}^{-b_j})\) for the form. Summation of \eqref{eq:W5}, then the inverse errors using monotonicity of \(U_s\), gives \(o(u^{-10^{-10}})\) errors, relative for the inverse. For \(Q-\bar Q\) integrate with the scalar damping \(e^{-(t-s)}\). The square difference costs \((2\|\bar Q_s\|+c_1)\|Q-\bar Q\|\) under a small fixed stop \(c_1\). Each primitive costs at most twice its maximum by parts. Absorb \(c_1\) by the integrated damping and use Gronwall with \(\int\|\bar Q_s\|ds=O(1)\). This gives the same small error since \(10^{-4} b_j>10^{-10}\).
In particular \(\|\bar Q_s\|\lesssim e^{-s}\) after \(s_a\)
gives the asserted analytic norm bound. These estimates hold cumulatively on every reached prefix, with at most \(O_*(1+\Lambda)\) charges of each type.

For the analytic row we use the first equation of the hierarchy in
\cite[(14.6)]{bulk} at \(j=1\), with \(u_1=\mathcal Q\mathbf1\),
\(u_2=\mathcal Q u_1\). Here a contraction gives the estimate directly. Put \(b=\mathcal Q\mathbf1\). Its principal drift is \emph{exactly} \((\mathcal Q-I)b\). This time-dependent generator is contractive in the sup norm, by absolute row sums. The other drift and per-row standard deviation are \(O_*((1+\Lambda)\sqrt\epsilon)\) and \(O(\epsilon^{1/3})\) by the preceding uncentered bounds. Test the primitives at tolerance \(u^{-.003}\) on each stage. Subtract the primitive and treat its image under the generator as a forcing bounded by twice the maximum. Together with the free derivative estimate of Section~\ref{sub:warm-2} and changes in absolute row sums of size \(O_*(D_{\rm w}^{-b_j})\), this gives \(\|b\|_\infty\le u^{-10^{-14}}\) throughout. In particular no truncation of an analytic hierarchy is needed.

\subsection{Smoothing and the fourth moment}\label{inw:11.4}\label{sub:warm-4}
We use the field smoothing and row argument of
\cite[(13.16)--(13.17), (20.1), (20.3)]{bulk} with initial fourth
moment \(O((1+\Lambda)^5)\) and the comparison symbol given by
\eqref{eq:W4}. The point of the initial interval is to produce the
bounds at the first join, including the mixed norm. We give the
estimates for this choice of starting time and mesh.

The relative form comparison just proved implies \(P=\bar P_s+o(u^{-10^{-10}})\) in field Hilbert norm by conjugating with \(\Gamma\), where \(\bar P_s=I-\overline{\mathcal L}_s/c_s^\circ\). At \(\theta=e^{-s}\) the multiplier of this convolution is \(\theta\widehat P_0/(\theta+(1-\theta)(1-\widehat P_0))\). Inside \(|\xi|\le\sqrt{c_0^\circ}\) it is bounded by \(C/(1+|\xi|^2/c_s^\circ)\). Outside, it is at most \(C\theta|\widehat P_0|\). Parseval and \(n\sqrt{c_s^\circ}\gg1\) give the squared sum \(O(n^2 c_s^\circ(1+\theta J(0)))\). The convolution is Markov with a lifted step of second moment \(O(\ell_s^2)\) by geometric expansion and \eqref{eq:W4}. For \(s\ge s_a\), \(e^{-s}J(0)\lesssim u^{-10^{-14}}(1+\Lambda)^5=o(1)\). The Hilbert error is \(o(u^{-10^{-10}})\), so
\begin{equation}
\|P f\|_{L^2(c)}\le C\|f\|_{L^1(c)}+u^{-10^{-14}}\|f\|_{L^2(c)} .\label{eq:W8}
\end{equation}
In these stopping arguments comparison up to a given time follows from the primitive tests through that time. Even from a sufficiently large fixed \(s_*\), a version with any small fixed \(\delta\) in place of \(u^{-10^{-14}}\) holds, by cutting at \(C_\delta\sqrt{c_s^\circ}\), using the first norm only on the low disk.

Use \(B_s=(1+\Lambda)^6e^{7\min(s,s_*)}\) through \(s_a-\), then \(B_s=B_*+D_{\rm w}^{-b_j}A(s)^4\). These allowances give the asserted \(\epsilon\) range. For \(F_x=D_{x\cdot}\), let
\[
X_x=\|F_x\|_{2,c}^2/B_s
     =u\beta\sum_z|G_{zx}|^4/(B_s y_x^2)
\]
in field notation. Frozen at this time the normalized column is \(b=Ce_x/\sqrt{u c_x}\), with \(|b|^2/c=F_x\). Its inner noise and drift are \(-C[\xi]b,\ C\mathcal V b\). The bare variance density is \(P F_x\). In Itô's formula for \(|b_z|^4\) the Hessian term costs at most \(6|b_z|^2\mathbb E_s|db_z|^2\), so the bare contribution to the ratio costs \(6\langle F_x,P F_x\rangle_c/B_s\). The response in the fourth norm divided by \(B_s^{1/4}\) has quadratic mean \(O(\epsilon^{1/3})\) by \eqref{eq:W6} and \(\mathbb E_s\|[w]b\|^2\lesssim\epsilon\). The drift costs \(O_*((1+\Lambda)\epsilon^{1/3})\). In a unit noise direction the bare fourth cost after division is \(O(\epsilon^{1/6})\) by the mixed bound \eqref{eq:W6} and \(\|[Z_{\rm dir}]b\|_{4/3,c}\le\|b\|_{4,c}/\sqrt u\). For the cross with the bare Hessian use Cauchy in the quadratic mean with weights \(|b_z|^2/c_z\). The only exterior scalar in the raw formula is \(\beta/y_x^2\), with relative drift \(-1+O_*((1+\Lambda)\sqrt\epsilon)\) and relative standard deviation \(O(\sqrt\epsilon)\). Thus up to contact
\begin{equation}
\fit{
\mathfrak D X_x\le -(1+\dot B_s/B_s) X_x
         +6\langle F_x,P F_x\rangle_c/B_s+o(1),\qquad
 \mathfrak q X_x\lesssim_*\epsilon^{1/3}.
}\label{eq:W9}
\end{equation}
Here \(\mathfrak D,\mathfrak q\) denote drift and squared noise rate. Until \(s_*\) the drift is \(\le-2X_x+o(1)\). Later use \(\|F_x\|_1=1\), weak smoothing with \(\delta\le.01\), \(-\dot B/B\le.04\) and large \(B_*\). This gives \(\le-.89 X_x+.05\). Primitive tolerance \(u^{-.003}\) suffices since \(.069/3>.006\). The initial ratio is \(o(1)\). The barrier increases at \(s_a\), and at each later join the change of the fourth root of the ratio is \(O_*(D_{\rm w}^{-b_j}A/B_s^{1/4})=o(1)\). Each full stage ends below \(1/5\) and the next starts below \(1/3\). In particular \(J\lesssim1\) from \(30\Lambda\) onwards.

At \(s_a-\), \eqref{eq:W6} gives the active mixed bound \(O_*(u^{1/3+o(1)})\). For \(N_\omega=\Im(C^{-1}-i(\omega-1))^{-1}\) use \(N_\omega\preceq\omega N_1\) and \(\|N_\omega\|_{\rm mix}\lesssim\sqrt{u/\omega}\) by the normalized diagonal proved in Section~\ref{sub:closure-1}, positivity and interpolation with Hilbert contraction. The minimum is \(O_*(u^{4/9+o(1)})\), giving strict starting slack for Section~\ref{sec:mixture}. All initial and terminal spatial and jump conditions used above are closed simultaneously in Section~\ref{sec:closure}.
\section{Propagation on the comparison square}\label{inw:12}\label{sec:warm-widths}
We continue the proof of Proposition~\ref{pr:warm}. We use the
stopped calculations in \cite[\S\S~14--15, 20--21, 24, 28]{bulk}
after entering their bounds. Here are the substitutions, including
the modifications at the first join. In the notation of
\cite[\S~28.2]{bulk} set
\[
 M_{\rm bulk}=K=u,\quad D=D_{\rm w},\quad d_{\rm bulk}=10^{-10},
 \quad \lambda=10^{-4}d_{\rm bulk},\quad s_0=s_a=\lambda\Lambda .
\]
Write \(D=D_{\rm w}\) when it is used as an exponent base.
The size \(K\) occurs in the covariance and column normalizations.
The reserve in Section~\ref{sub:warm-3} is still
\(\beta_s=Y^2\gamma e^{-s}\). In particular \(u\beta_0\) need not
be bounded below. We have
\[
 \beta_{s_w}^{-1}\lesssim u^{61+4B},\qquad
 \ell_{s_w}\lesssim u^{31+2B},\qquad
 \ell_{s_w}/n=O(u^{31-B_0}),\qquad \log n=O_*(\Lambda).
\]
All counts below are on this square, including when the comparison
mesh in \eqref{eq:G41} is needed. On the physical lattice at \(d=0\)
one would have \(\log M=4\pi u\), so these counts would be invalid.
We return to the physical lattice only after the tests on the square.

\subsection{The additional widths}\label{inw:12.1}\label{sub:closure-1}
Use fixed \(v=0\) and dyadic \(v>0\) from below \(\beta_{s_w}/4\)
to a sufficiently high power of \(u\). Put
\[
 \omega=1+v/\beta_s,\quad G_v=(G^{-1}-iv[y])^{-1},\quad
 C_\omega=RG_vR,\quad N_\omega=\Im C_\omega .
\]
The upper cutoff can be fixed in advance. Indeed the physical real matrix is bounded initially, and each fresh Gaussian maximum can be tested at \(u^{-.4}\) with arbitrary polynomial margin. If the past physical norm is bounded then \(\|C^{-1}\|\lesssim\beta^{-1}\) by the raw field bound, so \(V_I\succeq c\beta^{-.265} I\) in physical units. The installed norm on the whole layer is \(\lesssim t_c\beta^{.265}\) by disjointness, preserving the crude bound over \(O(\Lambda)\) layers. Thus the grid may include a fixed-factor subgrid from 1 to above twice the spectrum of \(C^{-1}+iI\), with \(O(1)\) terms per octave. In particular this guard is independent of \eqref{eq:W2}.
Here \(\|\nu\|_\infty=O_*(1+\Lambda)\) by the free estimate and
the active tests, hence \(\beta\|\nu\|_\infty=o(1)\).

For \(p_{\omega x}=N_{\omega,xx}/(u c_x)\) apply the logarithmic
argument of \cite[\S~14.2]{bulk} from time zero. We spell out the
initialization, since no comparison at a different variance is
available. At \(s=0\) the free Poisson estimate of
Section~\ref{sub:warm-2} bounds every \(p_{\omega x}\). Up to
\(\omega=2\) use \(N_\omega\preceq\omega N_1\). At the first time
with \(\omega\ge2\), possibly zero, we have
\[
 \frac{\max_x(p_{\omega x}+.01)}{\omega}\le .86
\]
by monotonicity of \(N_\omega/\omega\),
\(N_2/2\preceq N_1-\tfrac34 N_1^2\) and
\((N_1^2)_{xx}/(uc_x)=(1-\Re(\mathcal Q\mathbf1)_x)/2\).
The last row was estimated directly in Section~\ref{sub:warm-3}.
The differential of the moving shift adds
\(i(\omega-1)\Im w\) to the response \(w\) in \eqref{eq:W5}.
Thus \eqref{eq:W6} gives exactly the fourth column estimate and
log bracket \(O_*(\epsilon^{1/15})\) of \cite[\S~14.2]{bulk}.
With tolerance \(u^{-.001}\) per interval the total primitive
and jump error is \(o(1)\), by Section~\ref{sub:closure-3}.
The integrated inequality of \cite[\S~14.2]{bulk} for the maximum of \(p_{\omega x}+.01\)
has denominator bounded below by \((1-e^{o(1)}\sqrt{.86})^2\).
This proves the uniform bound, with interpolation by positive order
and the tail by \(N_\omega\preceq I/\omega\).

\subsection{Initial decay and propagation of spatial weights}\label{inw:12.2}
Use periodic maximum distance and put
\[
 R_{\rm len}=\max(1,u^\lambda e^{-(s-s_a)/4}),\qquad
 r_{xz}=\frac{d_\infty(x,z)}{\ell_s R_{\rm len}} .
\]
To initialize \eqref{eq:W19}, up to \(s_a\) use the scaled Laplacian \(L_h=(4-A)/h^2\). In the original units \(W\) is the cumulative physical Brownian
diagonal before multiplying the pencil by \(Y\). Thus the scaled
potential is \(h^{-2}W\), and the remaining real shifts are bounded
since \(d/h^2\le1\) and \(\beta\|\nu\|_\infty/h^2=O_*((1+\Lambda)/u)\). At any site the variances of \(X=(1+L_h)^{-1}h^{-2}W\) and its first scaled differences are bounded by \(C(1+\log(1/h))/u\). Indeed the Fourier sum is bounded by \(C/u\) times the scaled integral of \((1+|\xi|^2)^{-1}\) up to \(O(1/h)\), including the mesh square at zero. The Brownian maximal bound and polynomial dimension give polylogarithmic sup bounds with any prescribed polynomial margin. Discrete summation by parts against \(|f|^2\) now bounds the potential form by \(\|\nabla_h f\|^2/4+C_*(1+\Lambda)^C\|f\|^2\). Use the real and imaginary forms after conjugating by \(e^\phi\), with slopes \(|\phi(x)-\phi(z)|\le qh\) across bonds. The two directions on each bond change the real part by \(O(q^2)\|f\|^2\) through \(\cosh-1\), and the imaginary part by \(O(q)\|f\|\|\nabla_h f\|\) through \(\sinh\), subtracting the diagonal term in the imaginary product. The real equation applied to a solution with right side \(g\) bounds \(\|\nabla_h f\|\lesssim(\|f\|\|g\|)^{1/2}+C_*(1+\Lambda)^C\|f\|\). Thus the imaginary absorption \(\gtrsim\omega u^{-1-10^{-14}}\) absorbs the perturbation for \(q=u^{-1-10^{-14}}(1+\Lambda)^{-C'}\) with \(C'\) large. This yields a bounded conjugated \(\omega C_\omega\). Across \(h\ell_{s_a}u^{10^{-14}}\) the exponent is \(u^{10^{-14}/2-o(1)}\). Outside \(r\le u^{-10^{-14}/4}\) it absorbs every polynomial cost and every fixed stretched exponential used here. Inside that radius use the passive row bound.
For either sign and any nonnegative distance function \(F\)
of Lipschitz constant one, the exponent
\(\pm a_*((1+F/(\ell_{s_a}u^\lambda))^b-1)\), \(0<b<1\),
has bond slope \(O((\ell_{s_a}u^\lambda)^{-1})=o(qh)\).
Removing the regularization costs at most \(e^{2a_*}\).
This supplies both the first row tests and the initial conjugations
at sites and cell representatives. In particular each fixed power
of \(P\) has \(o(1)\) displacement moment of order 400 in \(r\)
units by the triangle inequality.

For clarity we detail the inputs to the subsequent spatial argument.
Use \cite[\S\S~14.4--14.8, 24.4]{bulk}, starting just after
this initialization. For the endpoint of the finite system of
displacement inequalities \cite[(14.10)]{bulk}, a fixed power of \(P\) has
bounded row second norm as a density in \(c\). Indeed start at
\(\sqrt J\le u^{.465}\) and iterate \eqref{eq:W8} with the
preserved unit mass more than \(1/\lambda\) times. This avoids
any dependence of this power on the minimum mass. The two other
inputs are the comparison with \(\bar P_s\) of second displacement
\(O(\ell_s^2)\) and the bounded energy of a cutoff on a fixed
multiple of \(\ell_sR_{\rm len}\). Both follow from
Section~\ref{sub:warm-4} and the symbol bound by \(C|\xi|^2\).
The bounds on ordinary and directional row errors in the product
drift use \eqref{eq:W5}--\eqref{eq:W6}, with
\(\sqrt\epsilon,\epsilon^{1/3}\) in place of the losses in
\cite[\S~24.4]{bulk}.

Start \(\zeta\) at \(\zeta_->0\) after each join and increase it
at logarithmic rate \(1/16\) up to one. With
\(H(r)=e^{(\delta\zeta r)^b}\), \(w(r)=(\delta\zeta r)^{400}H(r)^\tau\),
the active row tests of \cite[(14.11)--(14.13)]{bulk} give
\begin{equation}\label{eq:W19}
 \frac{\sum H(r_{xz})^2|C_{xz}|^2}{n^2\beta}\le u^{D_{\rm top}},
 \qquad \sup_x\sum_z w(r_{xz})^2P_{xz}\le1 .
\end{equation}
Take \(D_{\rm top}>D_*+10\) to cover the expectation test over
all stages. In the shell argument the logarithmic decline is at
least \(3/16\). For fixed side, mass and failure exponents choose
\(C_{\rm pol}>1\) exceeding the crude polynomial exponents for the
weighted rows, the fourth columns and the side. With
\(\sigma=3^b-1\), take
\(2\tau(C_{\rm pol}+1)<\lambda/50000\),
\(\sigma<\min(.01,\tau/10)\),
\(3C_{\rm pol} b+2C_{\rm pol}\sigma<\lambda/10000\), then choose \(\delta\)
small. These are the choices of \cite[\S~24.4]{bulk} with the
actual polynomial losses. They cover also the fourth test \cite[(14.12)]{bulk}
starting at the first stage boundary after \(30\Lambda\), since
then \(J=O(1)\). In particular \cite[(14.12)]{bulk} and \cite[\S~14.8]{bulk}
give bounded polynomial fourth moments of every prescribed order
by the first boundary after \(31\Lambda\). Indeed at the start
the allowance is \(1+u^{.01}\), and outside \(r\le u^{.001/l}\)
for order \(l\) the exponential pays every polynomial.
Inside, the initial fourth power of the polynomial weight costs
\(O_l(u^{.004})\). The low moment constants precede these choices.

For all widths use the separate Hilbert norm argument
\cite[(14.14)--(14.17), \S~24.4]{bulk}. We verify \cite[(14.14)]{bulk} below, using the diagonal and trace estimates of
\cite[\S~8.4.2]{bulk}.
On subintervals of length between one and two starting at \(i\),
freeze the weight \(W\) at \(i\) and the added absorption
at \(iv[y_i]\) and put \(D_0=R_sR_i^{-1}\).
For the Hermitian dilation of
\(\omega_i W R_i(G^{-1}-iv[y_i])^{-1}R_i W^{-1}\), with \(W\)
the diagonal exponential weight, use masses \(\omega_i^2u c_x(i)\).
Indeed the covariance bound in \eqref{eq:W5} transforms by
\[
 \frac{D_0^4}{\omega_i^2u c_s}
 =\frac{\beta_s}{\beta_i}\frac{1}{\omega_i^2u c_i}
\]
entrywise. The joint real and imaginary covariance satisfies this
bound up to a factor two by testing the real part of a complex
linear form. Freezing costs \(o(\omega)\) in the normalized inverse
and hence a Neumann series under the provisional conjugation bound.
The bare drift difference divided by \(\omega_i\) costs
\(O(\omega_i^{-1/2})\) by the column lengths, the remaining
contractions \(O_*((1+\Lambda)\sqrt\epsilon)\) by the active
weighted columns. Use the bounded-width argument from the active
conjugation first. For the two remaining rates in \cite[(14.16)]{bulk} take
\(\theta=d_{\rm bulk}/10^6,\ \chi=d_{\rm bulk}/10^8\)
on base \(D\). The gain \(D^{-d_{\rm bulk}/50000}\) in \cite[(14.15)]{bulk}
follows by interpolation with \eqref{eq:W19} at a sufficiently
small fixed fraction, since \eqref{eq:W6} gives
\(\epsilon^{1/12}\) after division by \(u^{1/4}\).
Thus \(d_{\rm bulk}/50000>\theta/2+\chi\) and
\(.225\theta>\chi\) verify \cite[(14.14)]{bulk} in the two ranges.
The trace order \(\lceil D^{\chi/10}\rceil\) dominates
\((1+\log n)^3\). The tail of the width grid is covered even
after conjugation since all previous installations have range
\(O(\ell_s)\) and bounded norm. For the shifts between grid points use the interpolation for width
ratios at most two at the end of \cite[\S~14.6]{bulk}, reducing
the rate. This proves, at all incoming
endpoints, for some fixed \(a_{\rm end}>0\),
\begin{equation}\label{eq:W22}
 \|W\omega C_\omega W^{-1}\|\lesssim_*1,\qquad
 W=\big[\exp\{\pm a_{\rm end}(F/(\ell_s R_{\rm len}))^b\}\big].
\end{equation}
Include \(F=d_{\rm g}(\cdot,I)/2\) and the corresponding
site distances, which are 1-Lipschitz for maximum distance. The reset is verified in Section~\ref{sub:closure-3}.
\subsection{Mixed norms on the same intervals}\label{inw:12.3}\label{sec:mixture}
Use the proof of \cite[\S~14.3, (14.8)--(14.9), \S~24.3]{bulk}
with the transition allowances of \cite[\S~28.2]{bulk}.
In that proof the additional absorption is \(ivI\).
The identity
\[
 R(G^{-1}-ivI)^{-1}R
  =(I-i(\omega-1)C_\omega([1/y]-I))^{-1}C_\omega
\]
shows that the positive tests agree up to a factor \(1+o(1)\)
by Ward and \(y=1+o(1)\). The covariance and drift inputs are
\eqref{eq:W5}--\eqref{eq:W6}, with
\(B_\flat=B_*+D^{-b_j}A^4\) for the columns and
\(B=B_\flat+u^{.93}e^{-(s-s_a)/4}\) as a crude allowance.
Thus \(B/u\le u^{-.069}\) and the mixed caps are at most \(u^{.461}\).
Both starting ratios at \(s_a-\) tend to zero by
Section~\ref{sub:warm-4}. At a stage start \(i\) take \(U=A(i)^2\)
for \(C\) and \(U=D^a A(i)^2\) for \(N_\omega\).
When \(\omega_i<D^{a/2}\) the latter bound follows on the stage
from \(N_\omega\preceq\omega N_1\). Otherwise the additional drift
divided by \(\omega\) is \(O_*(\omega^{-1/2})\) by the column
lengths. For the active and remaining positive tests
\(u/U^2\ge u^{.079}\). In the sampling argument of \cite[after (14.9) and \S~24.3]{bulk} use
\(\lfloor(u/U^2)D^{-\xi_0}\rfloor\) samples,
\(\xi_0=\min(a,d_{\rm bulk}/10000)/100\).
The relative errors are \(o(1)\) since
\(D^{\xi_0}(U^{-1}+u^{-\lambda}+D^{-a/2})=o(1)\),
and the entropy is \(o((u/U^2)(1+\Lambda)^{-4})\).
The unit-time discount \(e^{-(1/2-.02)}\) therefore restores
the half cap with strict slack. This proves the two mixed bounds
in \eqref{eq:W1} up to the common stop.

Let \(j\) be the first stage start at or after \(31\Lambda\).
For \(s\) in a stage starting at \(i\ge j\) put
\[
 A_e(s)=\max(1,16e^{-.0005(s-i)})(B'_0+u^{.17}e^{-.009(s-j)}).
\]
The polynomial version of \cite[\S~14.9, (14.18)--(14.21)]{bulk}
gives, on rectangles of sides at most \(\ell_s\) in either orientation,
\begin{equation}\label{eq:W12}
 \|C\|_{\rm mix}\le A_e^2,\qquad
 (\delta_1\rho_{IJ})^k\|\mathbf1_J C\mathbf1_I\|_{\rm mix}
       \le A_e^{2.2}.
\end{equation}
Indeed \(R_{\rm len}=1\), \(J\) is bounded, and we have the
fourth moments through order \(40k\) for any fixed \(k\ge200\).
At \(j\) interpolate the global \(O_*(D^{2a})\) bound with
the column bound \(O_*(\sqrt u)\) at ten times the order, using
fraction \(1/10\) on the latter. Both ratios vanish.
The proof uses \(m=\lfloor u/A_e^{4.1}\rfloor\gtrsim_* u^{.303}\)
draws and costs \(o(1)\) in the recovery estimates since
\(A_e^{2.2}/\sqrt u+(1+\Lambda)^2 A_e^{4.2}/u=o(1)\).
All rectangle and time choices in the prior are polynomial on
this lattice. Only the comparison measure in the entropy argument
may depend on the observed path. As in that proof, choose \(k\)
after the low moment constants, then \(\delta_1\), then \(B'_0\).
The transient is bounded already at \(51\Lambda\) by
\(.17-.009(51-31)<0\). For weight order \(l\), taking \(k>l+3\)
and summing fourth powers over the output cells proves the
terminal assertion of Proposition~\ref{pr:warm}.
\subsection{Compression to small sets and the rank cost}\label{inw:12.4}\label{sec:compressions}
For \(\Xi=u,D\) and \(m=c(S)\) put
\[
 \rho_\Xi(m)=\min(1,\max(\Xi^{.0035}m,\Xi^{-.003})),\qquad
 \Gamma_c(W)_{xz}=\frac{|W_{xz}|^2}{u\sqrt{c_x c_z}},\qquad
 \mathcal N_S(W)^2=\|\mathbf1_S\Gamma_c(W)\mathbf1_S\|.
\]
We need both floors on the same proposals. Write \(\rho=\rho_\Xi(m)\).
Use the three tests of \cite[(21.3)--(21.11), \S~28.2]{bulk},
\[
 \|\Gamma_c(C)\mathbf1_S\|\le H_0\rho^{.07},\qquad
 \mathcal N_S(C)^2\le H_1\rho^{.14},\qquad
 \mathcal N_S(C_\omega)^2\le H_2\omega^{-.08}\rho^{.14}
 \quad(v>0)
\]
at stage starts, with twice these allowances inside a stage.
Here the widths are on the moving diagonal grid. Take \(H_0,H_1\)
in order, then \(H_2\) after fixing the stage length ceiling.
At \(s_a-\), \(J\le D^{.0033}\) gives
\(\min(1,\sqrt{Jm})\le\rho^{1/2}\) for the first two left sides.
For the third use \cite[(21.6)]{bulk}, since \((1-.08)/6>.14\).

For the propagation, \eqref{eq:W1}, \eqref{eq:W5} and
\eqref{eq:W8} imply \cite[(21.4)]{bulk} on the stop. In \cite[(21.7)]{bulk} the possibly
large real diagonal cancels against the bare contraction, leaving
\((C_\omega-C)_{xx}/(uc_x)\). Ward bounds this by
\(O_*((\omega-1)/\sqrt\omega)\).
As in \cite[\S~28.2]{bulk}, stop one matrix primitive per width
through \(u^{.002}\). The larger widths for either base follow
by the row sum since \(.002(1-.08)>.003\cdot.14\).
With squared fourth column bound
\(O_*(B^{1/2}+\omega u^{.461})=O_*(u^{.467})\) and mixed
cap \(u^{.461}\), the bracket of \cite[(21.8)]{bulk} costs \(O_*(u^{-.067})\).
The tolerance \(u^{-.01}\) costs a polynomial times
\(e^{-c_*u^{.047}}\), and the smallest tested allowance is
at least \(u^{-.00058}\). The recovery in \cite[(21.9)--(21.10)]{bulk}
therefore applies to every set, including the union of the input
set with a set selected from the output. This gives endpoint ratios
at most \(.55\). No union bound over sets is taken.

At a correction the factorization \eqref{eq:W23} below gives
exactly the multiplicative restart in \cite[\S~21.5, \S~28.2]{bulk}.
Indeed the positive majorant there has seminorm
\(O_*(\omega^{-.04}\rho^{.07})\) by the dyadic sum and the norm
of the middle factor tends to zero. The exterior changes cancel
in \(\Gamma_c\), and each floor changes by a relative \(o(1)\).
Thus \cite[(21.3)]{bulk} preserves the margins even on the smaller floor.
The same dyadic sum for \(\mathfrak D\) converges since \(.02<.04\).
By \cite[(21.11), (28.4)]{bulk}, for \(S\subset I\),
\begin{equation}\label{eq:W17}
 \mathcal N_S(Z_I)^2\lesssim_*\rho_\Xi(c(S))^{63/950},
 \qquad \Xi=u,D .
\end{equation}
Here \(63/950=.14\cdot.45/.95\). The diagonal estimate used
in the spectral split gives
\((\mathfrak D_I^l)_{xx}\lesssim_* uc_x\) for
\(l=1.05,1.2\), since \(.98l>1\) and
\(\mathfrak D_I^l\preceq\pi_I\mathfrak D^l\pi_I^t\), where
\(\mathfrak D_I=\pi_I\mathfrak D\pi_I^t\). The compression inequality
is operator Jensen~\cite{Davis,HP} for \(t\mapsto t^l\) on
\([0,\infty)\), with \(1\le l\le2\).

The min--max calculation \cite[(28.5)]{bulk} now gives, at any
threshold \(t\asymp t_c\) in physical units,
\[
 \#\{|\lambda(S_I)|>t\}\lesssim_*
 D^{2b_c}\mathcal A_I\,
 \rho_\Xi(C_*D^{2b_c}\mathcal A_I/u)^{63/950}.
\]
For \(n_0\) copies use \(t/(2n_0)\) in the truncation of
\(|a_x|/(\beta y_x)\) on each. Its squared integral is
\(\mathcal A_I/u\) on that copy. Domination of both signs by
the absolute discrepancy and intersection of the low spectral
spaces cost only fixed factors, also for \(n_0=9\cdot 2^9\).
For \(\mathcal A_I\le u^{.9905}\) the \(u\) floor applies.
The first reserve ratio is \(D^{d_{\rm bulk}}\) and later ratios
are bounded. Thus \(-.003(63/950)+10^{-4}(2b_c+b_j)<-.00018\)
gives the rank in \eqref{eq:W2} for the spectral installation.

For all \(\mathcal A_I\le u^2\), let \(W=V_I^{1/2}U_0\), with \(U_0\) the retained eigenvectors and \(\Lambda_0\) their eigenvalues. Then \(W\Lambda_0=V_I[a_I]W\). Splitting at \(d_1\) in each compression as above, now using \(l=1.2\), the high part of \(V_I\) has maximum entry \(O(d_1^{-.45})\) and the low part has row second norm \(O(d_1^{.15}/\sqrt\beta)\). Thus \(B=\|W\|_{2\to\infty}\) satisfies \(t_c B\lesssim u(d_1^{-.45}+d_1^{.15}B)\). Taking \(d_1=u^{-20}\) gives \(B\lesssim u^{10}/t_c\). In \(T_I=[a_I]W\Lambda_0^{-1}W^t[a_I]\) this yields \(\|T_I\|\le\beta u^{24}\). The other bound in \eqref{eq:W2} follows from \(\|V_I\|\|a_I\|_2^2/t_c\). These last two estimates are independent of the mesh powers.
\section{Preserving lists of probability columns}\label{inw:13}\label{sec:primary}
The sources need not be distinct sites. We use probability columns and control the dimension that can be lost in two successive restrictions. In the terminology of \cite[(16.3), (16.7), proof of Lemma~10, (15.18)]{bulk}, the corresponding quantities are \(I_{\rm bulk}=F/u,\ \mu_{\rm bulk}=k/u,\ F_{\rm bulk}=F/k\) at \(K=u\). We give the bracket estimate because it determines how many lists can be imposed on a single proposal.

For \(1\le k\lesssim_*uD_{\rm w}^{-.04}\), allow \(\exp(C k\log u)\) deterministic lists of length \(k\) per primary, with supports and separation as in \eqref{eq:W3}. Then the following additional test is possible, with failure probability before the common ordinary stop at most \(\exp(-k u^{a'})\) per list on a fresh stage, for some absolute \(a'>0\). This statement is conditional only on a successful incoming history. At \(s_w=60\log u\) the Gram \(S_0^t\Im G S_0\) of each original list of probability columns has at least \(c k/\log(2+k)\) eigenvalues above \(c\). All indices are real. In particular the added rejection probability over all lists on one primary is smaller than any inverse polynomial. Common ordinary rejection is charged once.

\subsection{The hypotheses at the stopping time}\label{inw:13.1}

Take \(R=[\sqrt{\beta y}], C=RGR,\ c_x=\beta y_x^2/u,\ P_{xz}=|C_{xz}|^2/(uc_x)\). Write \([p]\) for multiplication by a field. We use symmetry of \(G\), \(G^*R^2G=\Im G\), and stochastic increments
\[
\nfit{
R\,dG\,R=-C[\xi]C+C\mathcal V C\,ds,\qquad
 \mathbb E_s\,\xi\xi^*\preceq C_0[uc]^{-1},\qquad
 \max_x\mathbb E_s|\xi_x-Z_x|^2\le C_0\epsilon
}
\]
where \(\mathbb E_s\) denotes contraction per unit time and independent real \(Z_x\) have variances \(1/(u c_x)\). Use \(\epsilon=J/u\le u^{-.069}\), \(\|\mathcal V\|\le C(1+\log u)\sqrt\epsilon\), and \(J=\max_x\sum_z P_{xz}^2/c_z\). The first piece up to the left limit at \(s_a=10^{-10}\log D_{\rm w}\) has \(J\le C(1+\log u)^6\), or any fixed power of the logarithm. Later we need only
\begin{equation}
\|Pp\|_{2,c}\le C_0\|p\|_{1,c}+u^{-\lambda}\|p\|_{2,c},
 \qquad \lambda=10^{-14},\label{eq:G10}
\end{equation}
for field norms. These hypotheses concern the proposed path up to its stop. No condition on future survival is imposed. The bracket calculation given these hypotheses is independent of the total number of sites. For the simultaneous primary tests we use only the polynomial mesh of Proposition~\ref{pr:warm}.

\subsection{The two charges}\label{inw:13.2}

Write \(S=S_0 B\) with real \(B\), piecewise constant on each continuous piece except for orthogonal restrictions. Initially choose the free lower eigenspace and normalize on the right so that \(\|B\|\le C,\ S^t\Im G S=I\). Throughout let
\[
\nfit{
U=RGS,\quad A=U^*U=S^t\Im G S,\quad
 p_x=\frac{\|U_{x\cdot}\|^2}{uc_x},\quad
 F=u\sum_x c_x p_x^2=\beta\sum_x\|(GS)_{x\cdot}\|^4,\quad
 H=\operatorname{Tr}(A-I)^2 .
}
\]
The \(F\) here is a scalar fourth moment. There are no permanent absorbers in this warm interval. Put \(\delta=(\log u)^{-4}\). At a contact with \(1\pm\delta\) delete the contacting eigenspace of \(A\). This costs \(\delta^2\) per dimension from \(H\). Also delete a real eigenspace of
\[
\Re(U^*[p]U)
\]
upon reaching 1, including all values at least 1 on initialization or a restart. At coincident contacts first restrict the Gram and retest. If \(V_0\) contains the orthonormal deleted real columns of the second kind, set \(r_x=\|(UV_0)_{x\cdot}\|^2/(u c_x)\). Since \(0\le r_x\le p_x\),
\begin{equation}
F^- -F^+=u\sum c_x(2p_xr_x-r_x^2)
 \ \ge\ \operatorname{Tr} V_0^t\Re(U^*[p]U)V_0
 \ \ge\ \operatorname{rank}V_0 .\label{eq:G11}
\end{equation}
Every restriction decreases both charges weakly by row contraction and Hilbert--Schmidt compression. Only finitely many cuts are possible on each list. Real spectral projections with a deterministic Gram--Schmidt basis give Borel rules. Between cuts
\[
\|U\|^2\le2,\quad \sum c_xp_x\le 2k/u,\quad
                       \|[p]^{1/2}U\|^2\le2.
\]
The last estimate follows by splitting a complex input into real and imaginary parts.

\subsection{Brackets and drifts}\label{inw:13.3}

The martingale term of \(F\) is \(-4\Re\operatorname{Tr}U^*[p]C[\xi]U\). This uses the formula with the single deterministic factor \(\beta\) in \(F\), so differentiating the random normalization adds nothing. Consequently the bracket rate satisfies
\begin{equation}
\fit{
\begin{aligned}
 {\mathfrak q}F
 &\le C_1\sum_z\frac{|U_{z\cdot}U^*[p]C e_z|^2}{u c_z}\\
 &\le C_1\|[p]^{1/2}U\|^2\sum_{xz}p_z |C_{xz}|^2p_x
 \le 2C_1u\langle p,Pp\rangle_c.                              
\end{aligned}
}\label{eq:G12}
\end{equation}
The coefficient in the noise of \(H\) pairs \(A-I\) with the imaginary part of a complex rank-one matrix at each site in \(-U^t[\xi]U\). Thus \(\mathfrak q H\le C_2\delta^2 F\). This uses the operator norm bound on \(A-I\).
The drift and the effects of the installations are estimated in Section~\ref{sub:closure-4}.
\section{Signed corrections and simultaneous source estimates}\label{inw:14}\label{sec:closure}
\subsection{The change on one square}\label{inw:14.1}\label{sub:closure-3}
At a join use the deterministic argument of
\cite[\S~15.2, (15.6)--(15.17)]{bulk}. We verify the hypotheses
which concern the mesh, the incoming regularity and the choice of
installation. In normalized units \(R\) has acquired a factor
\(\sqrt Y\), so \(V_I\) is divided by \(Y\) and the installation
is multiplied by \(Y\). The metric condition \cite[(15.1)]{bulk} is unchanged.
On each copy separately \(RVR\succeq\bigoplus_I Z_I\).
The dyadic representation \cite[(15.6)]{bulk} uses only
\(C^{-1}+iI\) real symmetric. Its truncation is valid by the
polynomial grid of Section~\ref{sub:closure-1}.
We have \(\|Q\|\le1/2\), \(J^{1/4}\lesssim A\),
the mixed bounds of \eqref{eq:W1} with \(a<\kappa\),
and \eqref{eq:W22} in place of the incoming conjugation estimate.
Block summation costs \(O_*(R_{\rm len}^2)\) since a ball of
radius \(l\ell_s\) meets \(O_*((1+l)^2)\) cells of the partition.
Thus \cite[(15.8)]{bulk} gives \(\mathfrak D\preceq D^{5\kappa}\bigoplus_I Z_I\).
From \cite[(15.9)]{bulk} onward the proof uses only \cite[(15.1)]{bulk} on the given copy.
It therefore applies to different symmetric installations satisfying
this bound in the same metric. No selection or rank assumption
enters the continuation.

Specifically let \(v_1=(\nu^+-\nu)/y\), \(r_1=[\sqrt{y^+/y}]\)
and \(L_\omega=r_1^{-1}C_\omega^+r_1^{-1}\).
On \(\|v_1\|_\infty\le t_*=t_c D^{50\kappa}\) use \cite[(15.10)]{bulk}
with the proposed field on the new side. By \cite[(15.11)--(15.12)]{bulk}
the map \(v_1\mapsto ((L_1-C)_{xx}/(uc_x))_x\) has value
\(O(D^{5\kappa}t_c)\) at zero and derivative differing from
\(\mathcal Q\) by \(O(D^{5\kappa}t_*)\) in absolute row sum.
The sup inverse in Section~\ref{sub:warm-3} therefore gives
the continuous branch, also along the segment from zero installation.
For raw complex diagonals we use the full identity in the proof of
\cite[\S~21.5, starting the next proposal]{bulk},
\begin{equation}\label{eq:W23}
\begin{aligned}
 L_\omega-C_\omega&=\mathfrak B_\omega^{1/2}F_\omega\mathfrak B_\omega^{1/2},
 &\|F_\omega\|&\lesssim D^{5\kappa}t_*,\\
 \mathfrak B_\omega&=N_\omega+C_\omega\mathfrak D^{-1}C_\omega^*,
 &\mathfrak H&=|C|^{1.02}.
\end{aligned}
\end{equation}
Indeed \cite[(15.9)]{bulk} bounds the squared outer factor of \cite[(15.10)]{bulk} by
\(D^{5\kappa}\mathfrak B_\omega\), and the Neumann series costs
\(O(t_*)\). At width one take \(\mathfrak H\) in place of
\(\mathfrak B_1\) since \(N_1\preceq\mathfrak H\).
By \cite[(15.14)]{bulk} and the passive bounds,
\(\mathfrak B_\omega\) has bounded norm, diagonal \(O_*(uc_x)\)
and mixed norm \(O_*(D^a A^2)\). Hence raw diagonal changes and
changes of columns divided by \(\sqrt{uc_x}\) in second norm are
\(O_*(D^{5\kappa}t_*)\). The exterior factors and \(c^+=r_1^4 c\)
preserve this estimate. The fourth column and mixed changes
in units \(A,A^2\) respectively cost \(O_*(t_c D^{65\kappa})\)
by \cite[(15.13)]{bulk} and the positive bounds. Cauchy--Schwarz on rows and
Schur give the required absolute row changes of \(P,\mathcal Q\)
and the norm change of \(Q\).

For the weighted estimates \cite[(15.15)--(15.16)]{bulk} give a change
\(O_*(t_cD^{80\kappa})\) in the conjugated \(\omega C_\omega\).
At a smaller fixed rate the cost of converting to columns and
mixed norms is at most \(u^{D_4}\), with \(D_4\) fixed using the
actual inverse minimum mass. Interpolate with the unweighted
changes at a fraction below \(10^{-4}\kappa/(D_4+1)\).
This proves the bounds of \cite[(15.5)]{bulk} with some fixed reduced rate \(a_1>0\)
and error \(O_*(t_cD^{90\kappa})\) in the stated units.
To check the form change, the incoming form is comparable to the cell variance plus nearest-neighbor squared mean differences, with means taken in \(c\). Indeed the multiplier \(\min(|\xi|^2,c_s^\circ)\) is comparable to the minimum over \(g\) of \(c_s^\circ\|f-g\|_2^2+\|\nabla g\|_2^2\) in lattice units. Poincaré on cells and neighboring unions gives one bound. Bilinear interpolation of the cell means at cell centers gives the reverse, as the area times \(c_s^\circ\) is comparable to 1 and gradients cost mean differences over the cell side. Weighted means are equivalent by the minimum characterization of variances on cells and their unions. The row sum of \(u^{-1}\big||C_\omega^+|_{\rm entry}^2-|C_\omega|_{\rm entry}^2\big|\) at \(\omega=1\), with a smaller exponential rate, is \(\lesssim_* t_c D_{\rm w}^{90\kappa}c_x\) by Cauchy--Schwarz. Insert both means in the pair difference. For grid offset \(b\) the sum of squared mean differences costs \(|b|_1^2\) times the nearest-neighbor energy by telescoping and translation. Summing with the exponential gives \(O_*(R_{\rm len}^4)\). Hence the relative form error is \(O_*(t_c D_{\rm w}^{90\kappa+4\cdot10^{-10}})=o(D_{\rm w}^{-b_j})\). This completes the comparison used in Section~\ref{sub:warm-3}.

To restart use \cite[\S\S~14.7, 15.3, 24.4]{bulk} with \(a_1\)
as the available jump rate. Choose \(\zeta_-\) so small that
\(\zeta_-^b<\tau/2\) and all restarted rates are below a quarter
of \(a_1\) and of the corresponding incoming rates. These rates
were fixed independently of \(\zeta_-\). The losses for the sixth
power of distance and for the late mixed changes are respectively
\(D^{6d_{\rm bulk}}\) and \(D^{2a}\).
Both fit since \(b_c-90\kappa-4d_{\rm bulk}>b_j\) and
\(b_j-\max(6d_{\rm bulk},2a)>.00005/32\).
Thus the weighted ratios restart strictly inside their caps.
Take \(L_0\ge16\log(1/\zeta_-)\) large enough also for the terminal
discount in \eqref{eq:W12}. These choices apply on each reached
prefix.

\subsection{Simultaneous lists and the end of the proof}\label{inw:14.2}\label{sub:closure-4}

Use Section~\ref{sec:primary} with \eqref{eq:W5}, \eqref{eq:W8} and the free estimate of Section~\ref{sub:warm-2}. To close the simultaneous tests, write \(S=S_0 B\) for the retained real columns, \(U=RGS,\ A=U^*U,\ p_x=\|U_{x\cdot}\|^2/(uc_x)\) in this paragraph and
\[
F=u\int p^2 dc=\beta\sum_x\|(GS)_{x\cdot}\|^4,\qquad
 H=\operatorname{Tr}(A-I)^2 .
\]
Initially use the retained free Gram space and normalize to \(I\). Then \(\|B\|\lesssim1,\ F\lesssim k_1^2 J(0)/u\) by column Jensen. At eigenvalue contacts of \(A\) with \(1\pm\Lambda^{-4}\) restrict away the contacting real directions. Also delete the eigenspace \(\ge1\) of \(\Re(U^*[p]U)\) as in \eqref{eq:G11}. The first deletion pays \(\Lambda^{-8}\) per direction in \(H\), the second at least one in \(F\), and neither increases the other charge. Thus \(\|U\|^2,\|[p]^{1/2}U\|^2\le2\). In a continuous piece without a cut, direct differentiation gives
\begin{equation}
\fit{
\begin{array}{ll}
 \mathfrak q F\lesssim u\langle p,Pp\rangle_c,&
 \mathfrak D F\le-F+2u\langle p,Pp\rangle_c+
 C(\sqrt\epsilon+\|\mathcal V\|)\sqrt{k_1F}+C k_1\epsilon,\\
 \mathfrak q H\lesssim\Lambda^{-8}F,&
 \mathfrak D H\lesssim F+k_1\|\mathcal V\|.
 \end{array}
}\label{eq:W24}
\end{equation}
For the first bound the noise is \(-4\Re\operatorname{Tr}U^*[p]C[\xi]U\) and the clipped norm gives \eqref{eq:G12}. For the drift the inner column noise is \(-C[\xi]U\). Its bare row variance divided by \(uc_x\) is \(Pp\), the response squared rate is \(O(\epsilon)\) by the operator bound of \(U\), and the normalized drift row costs \(O(\|\mathcal V\|)\). Use Cauchy and \(\int p\,dc\le2k_1/u\) for the crosses. The radial part of the fourth Hessian costs at most \(C u^{-1}\sum D_{xz}|(UU^*)_{xz}|^2\) by \eqref{eq:W5}, using \(D_{xz}\) for the transition density. Since \(|(UU^*)_{xz}|\le u\sqrt{c_xc_zp_xp_z}\), Cauchy and \(2p_xp_z\le p_x^2+p_z^2\) bound this by \(C\sqrt{k_1 J F/u}\). This proves the first drift. For \(H\), use the exact Gram \(S^t\Im G S\) with complex noise of rank one per site \(-U^t[\xi]U\) before imaginary part, whose squared Hilbert--Schmidt rate is \(O(F)\). The drift insertion costs \(O(\|\mathcal V\|)\) in norm, and pairing the noise with \(A-I\) gives the claimed bracket. This proves \eqref{eq:W24} directly.

With \(\lambda=10^{-14}\) we have
\(u\langle p,Pp\rangle_c\le C_*(1+\Lambda)^3k_1\sqrt{F/u}+u^{-\lambda}F\)
from \eqref{eq:W8} or the first-piece column norm. Therefore the drift of \(F\) is at most \(-F/2+C_*k_1 u^{-3\cdot10^{-6}}\), since
\(k_1/u=O_*(u^{-.000004})\). Stop at \(F_{\rm cap}=k_1u^{-\lambda/4}\) starting below a quarter. Indeed \(F(0)\lesssim k_1^2(1+\Lambda)^5/u=o(F_{\rm cap})\) and
\(k_1(1+\Lambda)^3\sqrt{F_{\rm cap}/u}=o(u^{-\lambda}F_{\rm cap})\)
by \((k_1/u)^{1/2}\lesssim_*D_{\rm w}^{-.02}\).
The brackets on each new piece of length \(O_*(1+\Lambda)\), accumulating across downward cuts, cost \(O_*((1+\Lambda)u^{-\lambda}F_{\rm cap})\) and \(O_*((1+\Lambda)\Lambda^{-8}F_{\rm cap})\). Test the two primitives at \(F_{\rm cap}/64,\ k_1\Lambda^{-12}/2\). The failure is at most \(\exp(-k_1 u^{\lambda/8})\) for large \(u\). The damped inequality keeps \(F\) below the cap and ends below \(F_{\rm cap}/8\). Integrating both drift bounds now loses at most \(F_{\rm cap}\) directions from the second cut and \(k_1\Lambda^{-4}\) from the first, starting each stage at \(A=I\).

At a join \eqref{eq:W23} at width 1 gives the \(\mathfrak H\)-sandwich with \(\|F_1\|\le D_{\rm w}^{-b_s},\, b_s=.00009/32\). By convexity on probability columns and \(\mathfrak H_{xx}\lesssim uc_x\),
\(\operatorname{Tr} B^t S_0^t R^{-1}\mathfrak H R^{-1}S_0 B\lesssim k_1\)
while \(\|B\|\) is bounded. Retain the real space where this matrix is \(\le D_{\rm w}^{b_s/2}\), losing \(O(k_1D_{\rm w}^{-b_s/2})\) dimensions. In old exterior factors the output error has norm \(\le v=D_{\rm w}^{-3b_s/4}\) and row lengths \(\lesssim v\sqrt{uc_x}\). Its fourth charge is bounded by \(C v^2\) times its squared Hilbert--Schmidt norm, thus \(O(k_1v^4)\). The exterior factor cancels in the fourth charge. The Gram changes by \(O(v)\) so real right normalization costs \(1+O(\Lambda^{-4}+v)\), keeping \(\|B\|\) bounded over \(O_*(1+\Lambda)\) stages. As \(D_{\rm w}^{-3b_s}=o(u^{-\lambda/4})\), the triangle inequality on fourth roots restores \(F\le F_{\rm cap}/4\). Retest the second cut immediately. All cuts together lose \(o(k_1/\log(2+k_1))\) directions. We use these tests through the first stage start \(i_*\ge51\Lambda\).
At this time the remaining interval has length \(9\Lambda+O_*(1)\).

Write \(k=k_1\). The active estimate \eqref{eq:W12} has
bounded right hand side by \(51\Lambda\), since the decay exponent
over the terminal part exceeds the initial power. Also
\(A(s)\lesssim D_{\rm w}^a\) there. By \eqref{eq:W1} and
the fourth moment bound after \(30\Lambda\),
\begin{equation}\label{eq:L2}
 J+\|C\|_{\rm mix}\lesssim_*1,\qquad
 \sup_{\omega\ge1}\|N_\omega\|_{\rm mix}\lesssim_*D_{\rm w}^{3a}.
\end{equation}
At \(i_*\) pass to the uniform sphere by the following test, \emph{on the same primary}. To detail the dependence, let \(\delta_0=10^{-13},\ \alpha=10^{-6},\ B_{\rm src}=D_{\rm w}^\alpha\). Use the analogous trace cut for \(|C|^{1+\delta_0}\) at \(\Lambda^4\), losing \(O_*(k/\Lambda^4)\). The complementary positive power \(|C|^{1-\delta_0}\) has mixed norm \(O_*(u^{2\delta_0}D_{\rm w}^{3a})\) by \eqref{eq:L2} up to width \(u^2\), with the tail bounded by summing \(\omega^{\delta_0}\sqrt{u/\omega}\). Thus the maximal fourth power on the remaining real unit sphere is
\[
F^*\lesssim_*\Lambda^8 u^{4\delta_0}D_{\rm w}^{6a}=o(B_{\rm src}).
\]
Hold \(S\) fixed during each continuous stage. For a fixed real unit \(v\) set \(A_v=\|Uv\|^2,\ F_v=\|Uv\|_{4,c}^4\). Use the common stop over the real unit sphere, with \(F^*=\sup_v F_v\). Apply the scalar calculation of \cite[\S~26.3, (26.6)--(26.8)]{bulk} with \(K=u,\ \Lambda=\log u\). Indeed, by \eqref{eq:W5} and the estimates immediately after it, the noise covariance is bounded by \(C_*[u c]^{-1}\) and the insertion drift has norm \(O_*(\Lambda/\sqrt u)\) since \(J\) is bounded. The two further bounds needed for the Hessian and the bracket are the bounded \(J\) and active mixed norm in \eqref{eq:L2}. The powers of \(D_{\rm w}\) at passive widths do not enter. Freeze the exterior \(R\) and differentiate \(F_v=u\beta\sum|(GSv)_x|^4\), so that no derivative of \(y\) occurs. The resulting bounds give drift at most \(-F_v/2+C_* A_v^2\) for \(F_v\), absolute drift at most \(C_*\Lambda A_v/\sqrt u\) for \(A_v\), and brackets \(O_*(F_v^2/u),O_*(F_v/u)\), respectively. Test both primitives at \(D_{\rm w}^{-\alpha}\) on a \(D_{\rm w}^{-4\alpha}\)-net up to \(F^*=B_{\rm src}\) or \(|A_v-1|=1/2\). Even \emph{including all lists and nets} the cost at a fixed level is
\begin{equation}
4\exp(C_* k\Lambda-c_0 uD_{\rm w}^{-4\alpha})\le
                    \exp(-c_0 uD_{\rm w}^{-4\alpha}/2),\label{eq:L5}
\end{equation}
since \(.04>4\alpha\). This is a fresh primary probability only. Extend by the norm bounds at contact and integrate the damped equation. At each remaining join repeat the real trace cut for
\(\mathfrak H\) at \(D_{\rm w}^{b_s/2}\). The change of the
output has the factorization given after \eqref{eq:W23}.
Its inner factor costs \(D_{\rm w}^{b_s/4}\) on this subspace.
The exterior \(\mathfrak H^{1/2}\) has \(2\to4,c\) norm
\(O_*(u^{\delta_0} D_{\rm w}^{3a/2})\), by the same dyadic
sum used for the complementary power. Hence the fourth norm error is \(O_*(u^{\delta_0}D_{\rm w}^{3a/2-b_j+b_s/4})=o(D_{\rm w}^{-\alpha})\). Real whitening costs \(1+O_*(D_{\rm w}^{-\alpha})\). Thus over any terminal stage of length \(g\), the next \(F^*\) is at most \(e^{-g/3}F^*+C_*\) in terms of its starting value. The trace cuts cost \(o(k/\log(2+k))\) further directions.
The product of all whitening costs stays bounded.
The transient vanishes over \(9\Lambda+O_*(1)\). These cuts yield
\begin{equation}
\dim B\gtrsim_* k/\log(2+k),\quad \|B\|\lesssim_*1,\qquad
 (RGS_0B)^*RGS_0B=I,\qquad \|RGS_0B\|_{2\to4,c}\lesssim_*1.\label{eq:L6}
\end{equation}
Here \(\dim B\) means its number of columns. Complexification of the fourth bound costs a fixed factor. Before \(i_*\), \(e^{-ku^{\lambda/8}}\) pays the prescribed list count. After \(i_*\), \eqref{eq:L5} pays it. By min--max \eqref{eq:L6} implies \eqref{eq:W3}, since the
coefficient norm is bounded and the image Gram is the identity.

Only the list probabilities are unioned over \(\exp(C_* k_1\Lambda)\) choices. The other primitive tests are on the single ordinary stop, with polynomial counts and any prescribed polynomial margin, including \eqref{eq:W19} by the choice of \(D_{\rm top}\). The nonlinear solution continues by the implicit function theorem as \(I-Q\) stays invertible and \(y>0\) with the stated margins. All tests can be made Borel by continuous stopped primitives, deterministic time grids, rational-time suprema, the finite rectangle admissions and real spectral projections with deterministic basis conventions at cuts. Matrix integrals may equivalently be obtained as the differences of observed increments and integrated drifts between cuts. This proves Proposition~\ref{pr:warm}.\hfill\(\square\)
\section{Propagation from a small square}\label{inw:15}\label{sec:propagate}
\subsection{A bound uniform in the position of the source}\label{inw:15.1}\label{sub:propagate-1}

\begin{lemma}[A local estimate and a bound from an annulus]\label{lem:annular}
Let \(M=\lambda^{-2},\ u=Md+\log M/(4\pi),\ h^2=u/M,\ E=4-d\), \(0\le d\le d_0\) with \(d_0\) sufficiently small. Use scaled lengths \(h\) per bond and \(L=h^{-2}(4-A)\) with unit hopping. Let \(Z\) have independent real centered Gaussian values of variance \(\gamma_0/(uh^2)\), \(1/2\le\gamma_0\le2\), on a square of side \(R=nh\). Norms in this section use \(h^2\#\), and \(\delta_z^h=h^{-2}\mathbf1_{\{z\}}\). Write
\[
\mathcal P=L-d/h^2-[Z].
\]
For fixed \(C_*>0\) assume \(R_0\le R\le C_*u^{.9}\) with \(R_0\) sufficiently large. There is an event of marginal probability at least \(1-e^{-cu}\) on which the following two statements hold for all simultaneous choices of the data, also after adding to \(Z\) any real field of sufficiently small fixed second norm.

\par\smallskip\noindent\(\bullet\)\enspace If \(\mathcal P v=f\) in \(B(x,2s)\) inside the square, \(100h\le s\le1\), then in coordinates \(x+s y\),
\begin{equation}
\fit{
\|v_s\|_{C^{1/2}(B(0,1))}+\|\nabla_{h/s}(e^{-Y_s}v_s)\|_{2,B(0,1)}
        \le C(s^{-1}\|v\|_{2,B(x,2s)}+s\|f\|_{2,B(x,2s)}) .
}\label{eq:W25}
\end{equation}
Here \(Y\) is a single real gauge for the event, with bounded \(C^{1/2}\) norm and bounded fourth norm of its first differences on unit disks. Thus one also has the estimate with the derivative on \(v_s\).
\par\smallskip\noindent\(\bullet\)\enspace Let \(a\) be a point in the middle half, \(10\le r\le R/8\), with \(\mathcal P v=b\delta_z^h+f\) in \(B(a,r+4)\) and \(||z-a|-r|\ge4\), or omit the source. Then
\begin{equation}
\fit{
|v(a)|+|b|\mathbf1_{\{|z-a|\le r-4\}}
 \le C u^C e^{Cr}\big(\|v\|_{2,\{r-3\le |x-a|\le r+3\}}
                       +\|f\|_{2,B(a,r+4)}\big).
}\label{eq:W26}
\end{equation}
\end{lemma}

The range \(R\le C_*u^{.9}\) covers every physical return in Section~\ref{sec:common-path} including the last one. The longer radii for the lower bound are treated in Section~\ref{sub:joint-4}. There we will still have \(R\log u=o(u)\). The proof uses the mass \(u\) in the corrector, a full frequency matrix estimate, a local second derivative bound using one-sided conjugation, and an exact finite-cylinder identity at a single absolute slope. The comparator pole and the lattice logarithm are retained at the original physical mesh.

\subsection{The antiperiodic symbol}\label{inw:15.2}\label{sub:propagate-2}

Identify opposite sides for coefficients. Impose antiperiodicity in the first direction on the tilted functions, periodicity in the second. Write \(T_j\) for the unit shifts with those boundary signs. Put
\[
\nfit{
D_{\tau,j}=h^{-1}(e^{-\tau h\mathbf1_{j=1}}T_j-I),\quad
 L_\tau=\sum_j D_{-\tau,j}^*D_{\tau,j},\quad
 \rho(k)=4h^{-2}\sum_j\sin^2(hk_j/2).
}
\]
For \(\tau=\pm1\) the symbol of \(L_\tau-m\) is \(p_\tau(k)=\rho(k+i\tau e_1)-m\). Take \(m\in[1/3,3]\) for now. On the basis \(R^{-1}e^{ik\cdot x}\), where \(k\) is centered in the frequency square and \(k\in (2\pi/R)(\mathbb Z^2+(1/2,0))\), write
\(\|g\|_X^2=\sum w(k)|\widehat g(k)|^2\), \(w=|p_1|=|p_{-1}|\). The dual has weight \(w^{-1}\). Periodic coefficients use the unshifted grid. Ordinary \(H^b\) has weight \((1+|k|^2)^b\).

The imaginary part of the symbol is \(2h^{-2}\sinh(\tau h)\sin(hk_1)\). The two zeros in the real frequency square have \(k_1=0\) and \(4h^{-2}\sin^2(hk_2/2)=m+2h^{-2}(\cosh h-1)\). Both derivatives there are transverse and uniformly nondegenerate. The other line of vanishing imaginary part is at the edge of the frequency square and has real part of order \(h^{-2}\). Thus \(w\) is comparable to distance near the two zeros, bounded below elsewhere and comparable to \(1+|k|^2\) above some fixed \(K_0\). The half shift gives minimum \(c/R\). A shell of radius \(s\ge c/R\) about a zero contains \(O(R^2s^2)\) modes. Consequently
\begin{equation}
\fit{
\begin{gathered}
\sum_{|k|\le K_0} w^{-1}\lesssim R^2,\quad
 \sum_k w^{-3}\lesssim R^3,\\
 \|\delta_x^h\|_{X^*}^2=R^{-2}\sum_k w^{-1}\lesssim1+\log(1/h)\lesssim u,
 \quad \|g\|_{H^1}\lesssim\sqrt R\,\|g\|_X .
\end{gathered}
}\label{eq:W27}
\end{equation}
We also use
\begin{equation}
\|g\|_4\lesssim\|g\|_X,\qquad
 \|\mathbf1_{|k|>K}(D)g\|_4\lesssim K^{-1/2}\|g\|_X\quad(K\ge K_0).\label{eq:W28}
\end{equation}
Here \(\mathbf1(D)\) denotes Fourier restriction. In a low dyadic shell \(\|g_s\|_\infty\le Cs\|g_s\|_2\) by counting modes. The second norm of the square of the low sum is bounded by
\(C\sum_{s\le t}\sqrt{s/t}(\sqrt s\|g_s\|_2)(\sqrt t\|g_t\|_2)\), a bounded geometric convolution. The rest of the low disk counts as one shell. The identical calculation on ordinary shells from radius one upwards proves \(H^{1/2}\subset L^4\), giving both high estimates. This proof holds on any square of side at least one with either boundary convention.

\subsection{The massive corrector on the native lattice}\label{inw:15.3}\label{sub:propagate-3}

First construct a closed event of probability at least \(1/2\). On it set
\[
\nfit{
Y=(u+L)^{-1}Z,\qquad V=uY,\qquad
 Q_x=(2h^2)^{-1}\sum_{y\sim x}(Y_y-Y_x)^2,\quad
 W=Q-\mathbb E Q,\qquad m=d/h^2+\mathbb E Q_x .
}
\]
The deterministic value satisfies
\begin{equation}
\fit{
\mathbb E Q_x=\frac{\gamma_0}{uR^2}\sum_{k\ {\rm periodic}}
               \frac{\rho(k)}{(u+\rho(k))^2}
       =\frac{\gamma_0}{2\pi u}\log_+(1/(h\sqrt u))+O(1/u).
}\label{eq:W29}
\end{equation}
Below \(\sqrt u\) the normalized sum is bounded by counting. Above it the term differs from \(|k|^{-2}\) by \(O(u |k|^{-4}+h^2)\). The integral error by centered cells is bounded by the integral of \(C|k|^{-3}/R\) and the boundary strips. Replacing the outer square by a disk costs \(O(1)\). With \(l=\log(1/h)/(2\pi u)\), \(d/h^2=1-l-\log u/(4\pi u)\) and \(0\le l\le1\). Thus \(m=1-l+\gamma_0 l+O((1+\log u)/u)\in[1/3,3]\), including \(d=0\).

We can impose simultaneously
\begin{equation}
\fit{
\begin{gathered}
\|Y\|_\infty\le C\sqrt{1+\log u}/u,\quad
 \sup_{\text{unit squares}}\big(\|\nabla_hY\|_4+\|V\|_2+\|Q\|_2\big)\le C.
\end{gathered}
}\label{eq:W30}
\end{equation}
Here and in local norms a fixed enlargement of each unit square changes only constants.

Indeed at one site \(\operatorname{Var}Y_x\lesssim u^{-2}\) by the sum of \((u+\rho)^{-2}\), and \(\operatorname{Var}(\nabla_h Y)_x\lesssim1\) by \eqref{eq:W29}. Thus each local norm of \(V,\nabla_hY\) has bounded expectation by the second and fourth Gaussian moments. As functions of \(Z\) in scaled second norm they are Lipschitz with bounded constant. For \(V\) use the Fourier multiplier bound, and for the gradient use \(H^{1/2}\subset L^4\) and \(\sup_k (1+|k|^2)^{1/4}\sqrt{\rho(k)}/(u+\rho(k))\lesssim1\). The concentration argument of \eqref{eq:S4} gives fixed upper bounds outside \(e^{-cu}\) per square. Use a bounded-overlap cover of \(O(R^2)\) squares and enlarge for bond endpoints. This gives also the local \(Q\) bound. Bilinear interpolation of the grid values has gradient fourth norm bounded by the discrete fourth norm of the gradients on an enlarged square, by convexity on each cell. The two-dimensional Morrey inequality therefore gives a uniform \(1/2\)-Hölder bound at distances \(\le1\). For instance compare averages on successive disks of halving radii by Poincaré and sum \(C\ell^{1/2}\|\nabla Y\|_4\) over scales \(\ell\). Apply the pointwise Gaussian bound on a net of spacing \(u^{-3}\), using all sites if coarser. This polynomial net and the Hölder estimate prove the first assertion with probability tending to one by choosing the constant in the Gaussian net bound sufficiently large.

For \(W\), Wick contraction removes the same-site mean and leaves the two cross pairings. The first difference multiplier of \((u+L)^{-1}\) is at most \(C/\langle k\rangle\), \(\langle k\rangle=(1+|k|^2)^{1/2}\). Hence
\[
\nfit{
\mathbb E|\widehat W(k)|^2
 \lesssim\frac1{u^2R^2}\sum_j\langle j\rangle^{-2}\langle k-j\rangle^{-2}
 \lesssim\frac{\log(2+|k|)}{u^2\langle k\rangle^2}.
}
\]
All differences are taken with centered periodic representatives. The last sum follows by splitting where either distance is below \(|k|/2\), then within \(2|k|\) of zero on the remainder, and using comparable distances beyond it. Use Cauchy at bounded \(k\). 
We give one argument for the present weight \(w\) and for the
periodic weight \(w=1+\rho\) needed in Section~\ref{sub:packet-2}.
Write \(a=1/w,\ b(k)=u^2\mathbb E|\widehat W(k)|^2\) and give each
frequency mass \(R^{-2}\). Then \(\|a\|_{3/2}+\|b\|_{3/2}\lesssim1\).
At either zero of the tilted symbol a shell of radius \(s\)
contributes \(O(s^{1/2})\) to the integral of \(a^{3/2}\).
At infinity both bounds follow by summing the displayed decay.
For a multiplication operator \([B]\) put
\[
 (\mathcal M_w(B))_{kj}=R^{-1}\sqrt{a(k)a(j)}\,\widehat B(k-j).
\]
The two indices are on the same translate of the frequency group.
Translating both back and using Young's convolution inequality gives
\begin{equation}\label{eq:wickglobal}
 \mathbb E\|\mathcal M_w(W)\|_{\rm HS}^2
 =\frac{1}{u^2R^2}\sum_{k,j}a(k)a(j)b(k-j)
 \le\frac{R^2}{u^2}\|a\|_{3/2}^2\|b\|_{3/2}.
\end{equation}
In particular the tilted form tends to zero in probability.

For \(V\), in either normalization we have the Hermitian Gaussian matrix
\[
B_{kj}=\frac{u}{u+\rho(k-j)}\frac{\widehat Z(k-j)}{R\sqrt{w(k) w(j)}}.
\]
Its variance matrix \(D=\mathbb E B^2\) is diagonal. Indeed the conjugate covariance of periodic Fourier coefficients is \((\gamma_0/u)\delta_{k,k'}\). For each \(k\),
\begin{equation}
\fit{
D_k=\frac{\gamma_0}{u w(k) R^2}
      \sum_j\frac1{w(j)}\left(\frac u{u+\rho(k-j)}\right)^2
        \lesssim\frac{1+\log u}{u w(k)}.
}\label{eq:W31}
\end{equation}
The normalized sum through \(K_0\) costs \(O(1)\) by \eqref{eq:W27}, then \(O(\log u)\) through \(\sqrt u\). On the rest \(1/w(j)\lesssim1/u\) while the normalized squared filter mass is \(O(u)\) by dyadic summation. This last estimate is invariant under translation of the periodic grid, as the two half shifts cancel in \(k-j\).

For each fixed integer \(q\ge2\), writing \(B=\sum g_j A_j\)
with independent real standard normals, Gaussian integration by parts gives
\begin{equation}\label{eq:lintrace}
\begin{aligned}
\mathbb E\operatorname{Tr} B^{2q}
 &=\sum_j\sum_{p=0}^{2q-2}
     \mathbb E\operatorname{Tr}(A_j B^p A_j B^{2q-2-p})\\
 &\le (2q-1)\mathbb E\operatorname{Tr}(D B^{2q-2})
 \le (2q-1)(\operatorname{Tr}D^q)^{1/q}
           (\mathbb E\operatorname{Tr}B^{2q})^{1-1/q}.
\end{aligned}
\end{equation}
For the first inequality diagonalize \(B\) and use the weighted
arithmetic-geometric mean inequality on each pair of absolute
eigenvalues, then sum symmetrically using \(D=\sum_j A_j^2\).
At \(q=3\), \eqref{eq:W27} and \eqref{eq:W31} give
\(\operatorname{Tr}D^3\lesssim (R(1+\log u)/u)^3=o(1)\).
Both form errors are therefore arbitrarily small with probability
tending to one, uniformly in the physical mesh.

Write \(\mathcal B_\tau=e^Y(L_\tau-d/h^2-[Z])e^Y\) for pointwise exponentials on both sides. The exact bond expansion is
\[
\nfit{
\begin{gathered}
\mathcal B_\tau=\sum_j D_{-\tau,j}^*[e^{Y+T_jY}]D_{\tau,j}
           -[e^{2Y}(m+V+W+\mathcal R)],\\
 \mathcal R_x=h^{-2}\sum_{y\sim x}\big(e^{Y_y-Y_x}-1-(Y_y-Y_x)-(Y_y-Y_x)^2/2\big).
\end{gathered}
}
\]
In the coefficient use the periodic shift of \(Y\). The off-diagonals agree. The difference of diagonals after extracting \(e^{2Y_x}\) is \(LY-Q-\mathcal R=Z-V-Q-\mathcal R\), proving the sign. Since \(|\mathcal R|\lesssim\|Y\|_\infty Q\), \eqref{eq:W30} gives \(\|\mathcal R\|_2=o(1)\). Replacing \(e^{2Y}\) by 1 in the potential costs \(O(R\|Y\|_\infty)=o(1)\) by the local second norms and \eqref{eq:W28}. Replacing the divergence coefficients by 1 costs the same by \eqref{eq:W27}. Thus for arbitrary fixed small \(\varepsilon\), for all sufficiently large \(u\) the event just constructed has probability at least half and
\[
\|\mathcal B_\tau-(L_\tau-m)\|_{X\to X^*}\le\varepsilon/2
               \quad(\tau=1,-1).
\]
The second estimate is the adjoint of the first. The local coefficient bounds in \eqref{eq:W30} are uniform as \(\varepsilon\downarrow0\), by fixing their constants before increasing \(u\).

Enlarge this closed event in the scaled second norm of the input by a sufficiently small fixed radius. Keep the gauge of a closest field and put the extra potential \(z_0\) in the zeroth-order term. By \eqref{eq:W28} its conjugated form costs \(C\|z_0\|_2\). Reserve the same radius for any further perturbation in the statement. The Gaussian covariance in scaled second norm is \(\gamma_0 I/u\), so Gaussian isoperimetry~\cite{ST,Borell} gives exceptional probability \(e^{-c_\varepsilon u}\), with no factor involving the number of sites. In everything that follows \(Z\) denotes the actual field, \(Y,V,W\) are from the nearby field and \(z_0\) is their input discrepancy. In particular
\begin{equation}
q=m+V+W+\mathcal R+z_0,\quad \sup_{\rm unit}\|q\|_2\le C,\qquad
 \|\mathcal B_\tau^{-1}\|_{X^*\to X}\le2 .\label{eq:W32}
\end{equation}
The inverse bound follows because the free map is an isometry. Existence of a single gauge on each chart is enough for the simultaneous statements. The event itself can be chosen as the closed neighborhood of the fixed initial set.

\subsection{Interior regularity with no rough product estimate}\label{inw:15.4}\label{sub:propagate-4}

Set \(w=e^{-Y}v\). With \(\partial_e\) the forward difference at mesh \(h\) in any of the four directed nearest-neighbor directions, an exact expansion gives the second equation below. The first follows from the bond identity.
\begin{equation}
\fit{
\begin{aligned}
 \sum_j D_{0,j}^*[e^{Y+T_jY}]D_{0,j}w-e^{2Y}q w&=e^Y f,\\
 Lw-\sum_e b_e\partial_e w-q w&=e^{-Y}f,\qquad
 b_e(x)=\frac{e^{Y(x+he)-Y(x)}-1}{h}.                                      
 \end{aligned}
}\label{eq:W33}
\end{equation}
The \(b_e\) have bounded local fourth norms by \eqref{eq:W30}. Rescale by \(s\) as in \eqref{eq:W25}, using the new mesh \(h/s\). The new drift \(s b_e\) and potential \(s^2 q\) have fourth and second norms at most \(C s^{1/2},Cs\) on the fixed disk. The rescaled right side costs at most \(Cs\|f\|_{2,B(x,2s)}\). Denote the sum of that quantity and the rescaled second norm of \(v\) by \(D\).

In the first equation test by \(\chi^2 w\) for a smooth cutoff supported in radius \(15/8\) and equal to one through \(7/4\). Taking real parts on each bond gives the energy of \(\chi w\) up to the error \(C|D_j\chi|^2(|w|^2+|T_j w|^2)\) with uniformly elliptic bond coefficient. The potential term is bounded by \(C\|\chi w\|_4^2\lesssim \|\chi w\|_2\|\chi w\|_{H^1}\) by the ordinary embedding in Section~\ref{sub:propagate-2} and interpolation. This proves \(\|\chi w\|_{H^1}\lesssim D\). All cutoff functions times the local solution can be extended periodically by zero inside the rescaled chart.

Apply the second equation to \(\psi w\), with \(\psi=1\) on \(5/4\), supported through \(3/2\). Commuting \(L\) through the smooth cutoff costs \(O(D)\) in second norm by expanding each difference, pairing the forward and backward zeroth terms into \(L\psi\). The drift commutator uses \(\|b_e\|_4\|T_e(\chi w)\|_4\lesssim D\) on its support in rescaled units. Thus
\[
\|\psi w\|_{H^2}\lesssim D+\|\psi w\|_\infty+\|\nabla(\psi w)\|_4
                    \lesssim D+\|\psi w\|_{H^{3/2}} .
\]
Use Fourier inversion and the ordinary \(H^{1/2}\) embedding for the last inequality. Interpolate with the \(H^1\) bound and absorb. Fourier inversion of increments with \(|e^{ikz}-1|\lesssim |k|^{1/2}|z|^{1/2}\) gives the \(C^{1/2}\) bound from \(H^2\). The gauge has bounded \(C^{1/2}\) norm by Section~\ref{sub:propagate-3} and the derivative of \(e^Y\) has bounded fourth norm locally, proving \eqref{eq:W25}. This use of two different conjugations avoids differentiating the rough bond coefficient.

\subsection{The finite-square point test}\label{inw:15.5}\label{sub:propagate-5}

Use \(G_\tau=(L_\tau-d/h^2-[Z])^{-1}=e^Y\mathcal B_\tau^{-1} e^Y\), with \(G_{-1}=G_1^*\), and \(G_\tau^0=(L_\tau-m)^{-1}\). Choose a smooth, nonnegative unit-integral bump \(\phi\) strictly inside
\[
3/32<x_1<5/32,\qquad |x_2|<1/32 .
\]
In particular it is \emph{off center}. For \(z\) at least three units from each edge put \(g_{\tau,z}(x)=e^{-\tau(x_1-z_1)}\phi(x-z)\). We claim
\begin{equation}
\left|\langle g_{1,z},G_1\delta_z^h\rangle
          -\langle g_{-1,z},G_{-1}\delta_z^h\rangle\right|\ge c>0 .\label{eq:W34}
\end{equation}
An even bump at the source would annihilate the free difference for these opposite slopes.

Here is a finite-square calculation of the free difference, keeping the seam. For each periodic transverse frequency \(q_2\) use the real nonnegative or purely imaginary small root \(\lambda\) of
\[
2h^{-2}(\cosh(\lambda h)-1)=4h^{-2}\sin^2(hq_2/2)-m .
\]
Let \(J(a)=(1+e^{aR})^{-1}\). At displacement \(x-z=(s,t)\), \(0\le s<R\), undoing the exponential on the axial column gives
\[
F_\tau(s)=\frac h{2\sinh(\lambda h)}
     \big(e^{-\lambda s}J(\tau-\lambda)-e^{\lambda s}J(\tau+\lambda)\big).
\]
Indeed the two exponentials solve the homogeneous recurrence on \(0<s<R\), \(F_\tau(R)=-e^{-\tau R}F_\tau(0)\), and the twisted left neighbor \(-e^{\tau R}F_\tau(R-h)\) equals the same expression continued to \(-h\) minus \(h\). Thus the inhomogeneity at zero is \(h^{-1}\). The other \(h^{-1}\) is supplied by the transverse Fourier sum. Use the removable limit for \(\lambda=0\). Subtraction using \(J(-a)=1-J(a)\) gives the exact local difference of the two unweighted columns
\begin{equation}
\fit{
\frac1R\sum_{q_2} e^{iq_2 t}
       \frac{h\sinh(\lambda s)}{\sinh(\lambda h)}
       \frac{\sinh R}{\cosh R+\cosh(\lambda R)} .
}\label{eq:W35}
\end{equation}
The last factor equals \(\tfrac12\tanh R\) at \(\lambda=1\). No exclusion of resonant transverse frequencies is necessary.

On the bump support, imaginary roots have \(|\lambda|\le2\) for small \(h\). These and real roots \(\lambda\le2\) have \(|q_2|\le3\) and positive real contributions. For \(|q_2|\le1/2\) the root is imaginary, the first ratio is at least \(s/2\) and the last at least \(\tanh(R/2)\). These modes give a uniform positive lower bound. For integers \(j\ge2\) there are at most \(CR(j+1)\) modes with \(j\le\lambda<j+1\) since \(\lambda h=O(1)\) and \(|q_2|\lesssim1+\lambda\). Their individual absolute costs before division by \(R\) are \(O(j^{-1}e^{(j+1)s-(j-1)R})\). The tail is \(O(e^{-R})\). Take \(R_0\) large and the maximal mesh small so the discrete bump has positive fixed mass. This proves \eqref{eq:W34} in the free case.

For the comparison, by \eqref{eq:W28}, \(\|g_{\tau,z}\|_{X^*}\lesssim1\), and \(\|(e^Y-1)g_{\tau,z}\|_{X^*}=o(1)\). The inverse identity with the norm error \(\varepsilon\) of Section~\ref{sub:propagate-3} shows that
\[
\|G_\tau^*g_{\tau,z}-(G_\tau^0)^*g_{\tau,z}\|_4\le C\varepsilon
\]
for sufficiently large \(u\). Both functions are uniformly \(C^{1/2}\) near \(z\), by \eqref{eq:W25} after locally undoing the adjoint tilt, whose factors relative to \(z\) are bounded there. Their local second norms are bounded by their fourth norms times a fixed constant. The same interior proof applies to the constant-coefficient free pencil. Average the difference over the disk of radius \(\varepsilon\) and use the Hölder bounds. The pointwise error is \(O(\varepsilon^{1/2})\), since the scaled disk mass is at least \(c\varepsilon^2\), also for a singleton. Taking \(\varepsilon\) sufficiently small proves \eqref{eq:W34}. Directly applying the perturbation estimate on \(\delta_z^h\) would instead cost the large norm in \eqref{eq:W27}.

\subsection{Propagation and the lists on the physical return}\label{inw:15.6}\label{sub:propagate-6}

Take \(\chi=1\) through radius \(r-1\) about \(a\), zero beyond \(r+1\), with uniformly bounded first and second derivatives. Set \(U=\chi e^{-Y}v\) and \(D=\|v\|_{2,\mathrm{ann}}+\|f\|_{2,B(a,r+4)}\) for the annulus in \eqref{eq:W26}. Then
\[
\mathcal B_0 U=e^{Y_z} b\mathbf1_{\{|z-a|\le r-4\}}\delta_z^h+F,\quad
 F=\chi e^Y f+[\mathcal B_0,\chi] e^{-Y}v .
\]
The commutator is a sum of divergences of \(a_j(D_j\chi)T_j(e^{-Y}v)\) and translated first differences of \(e^{-Y}v\) with bounded coefficients, \(a_j=e^{Y+T_jY}\), by the discrete product rule. The divergence inputs and zeroth-order remainder have total second norm \(O(D)\) by \eqref{eq:W25} on a bounded-overlap cover of the cutoff collar with fixed small radii, summing the squared bounds. There is no source on that collar. For \(o\) within distance \(r\) of \(a\), \(E_{\tau,o}=e^{\tau(x_1-o_1)}\),
\[
\|E_{\tau,o}F\|_{X^*}\lesssim\sqrt R\,e^{Cr}D
\]
by moving one difference to the test and applying \eqref{eq:W27}. The cutoffs are away from the seam, so \(\mathcal B_\tau E_{\tau,o}U=E_{\tau,o}\mathcal B_0 U\).

If the source is inside, use \(o=z\), apply \(e^Y\mathcal B_\tau^{-1}\), and pair against \(g_{\tau,z}\). The two left sides agree because the exponential cancels. The two source responses differ by at least \(c|b|\) by \eqref{eq:W34}. Each remainder costs \(O(\sqrt R e^{Cr}D)\) by \eqref{eq:W28}, \eqref{eq:W32}. Thus \(|b|\lesssim\sqrt R e^{Cr}D\). If the source is outside it has disappeared from the cutoff equation. Now use \(o=a\) and one tilt, with the point dual bounds in \eqref{eq:W27} for evaluation and for any retained source. This proves \eqref{eq:W26} and completes the proof of Lemma~\ref{lem:annular}.

\subsubsection{Sampling from disjoint annuli}\label{inw:15.6.1}
Let \(t\) be any return time, \(t\gg\log u,\ t\le32u^{.9}\) and \(R\in[t,2t]\) up to rounding. Take the assumptions used after \eqref{eq:G101}, namely \(|v(a)|\ge1,\ \|v\|_\infty\le e^{B t}\) and forcing norm \(\le e^{-b_0 t}\) in the relevant disks, with at most one arbitrary point source. Choose \(0<\eta<b_0/4\). Use radii spaced by 20 starting at 20, through \(c_\eta t\) for sufficiently small fixed \(c_\eta\), excluding those within six of the source radius. By \eqref{eq:W26} every such annulus has second norm at least \(e^{-\eta t/3}\) for sufficiently large \(u\). Its area is \(O(t)\), so there is a point with modulus at least \(e^{-\eta t/2}\).

Set \(s=c_1/t\) with \(c_1\) small after \(B,\eta\). For \(100h>s\) take the selected sites, each of scaled mass \(\gtrsim t^{-2}\). The chart has \(O_*(t^4)\) sites in this case. Otherwise move within distance \(2s\) whenever the modulus can more than double. At most \((B+\eta)t/\log 2+1\) moves are possible, of total distance less than \(1/2\). At the endpoint \(x\), \eqref{eq:W25} gives modulus at least half its value on \(B(x,c_2s)\) for a fixed small \(c_2\), since the supremum in radius \(2s\) is at most twice that value and the forcing is negligible. This ball stays separated from the point source by a fixed margin. A maximal \(c_2s/8\)-separated deterministic net of sites has \(O_*(t^4)\) centers. Use disks of radius \(c_2s/2\) there and enlarge to whole cells of the primary partition of scaled side \(e^{-\theta t/32}\) up to fixed factors, or singletons for a coarser mesh. The enlargement is \(o(1/t)\) whenever needed. The sets chosen this way have scaled mass \(\gtrsim t^{-2}\) including in the singleton limit, are in disks of radius \(1/10\) and have separations at least \(5|l-l'|\) by the radial spacing. On each of the \(k_1\asymp_*t\) sets, \(|v|\ge e^{-\eta t}\). Their pushed columns fit Section~\ref{sec:warm}, as specified in Section~\ref{sec:closure}.

At the actual physical times \(\gamma_0=(1-e^{-t})/(1-e^{-T})\). The native marginal on every prescribed chart is exactly the field of Section~\ref{sub:propagate-1}, on the original coordinates. In the component test the trial matrix has the entire component added back on its rows, regardless of whether it passes. All other residuals are off these rows by separation. The small optical term in the normalized equation is part of \(f\) as in \eqref{eq:G101}. The number of return and interior charts is at most \(e^{O(T)}\) by packing in scaled coordinates, including fixed-size charts for local estimates. Their total error is at most \(e^{-c'u}\) for large \(u\). The argument also gives the Hölder estimate on the adjoint quotient and the cell oscillation estimate needed in \eqref{eq:G102}, since \(1/2>1/8\). The gauge gradient is uniformly bounded in fourth norm on unit sets by \eqref{eq:W30}.

The event is paid for \emph{unconditionally}. On each Gaussian section of Section~\ref{sub:common-path-5} it is part of the intersection. A realized tuple satisfying that intersection therefore supplies its necessary list and Hölder bounds. No lower bound on the conditional probability of the gauge event after freezing other coordinates is invoked, and no additive error goes into the tuple exponent of \eqref{eq:G99}.

\clearpage
\edgepart{Comparison with the physical lattice and successive returns}\label{part:3}
In this part \(T=T_{\rm G}=32u^{.9}\). We work on an even square
with \(hL\sim e^{5T}\), and use the physical law in \eqref{eq:clock}.
We call this square the host and refer to the Brownian path
with no corrections as the native path. The result of the part is
Proposition~\ref{pr:common}. It gives an event measurable through
\(i=T/\log u\) on which we may introduce the marks of the upper
bound. We will also use its proof, up to the time at which the
corrections have been removed, in the lower bound.

Recall the definitions in Section~\ref{sec:local}. Write
\(R=[\sqrt{\beta_s y}]\), \(r=h\,d_{\rm g}\) for scaled graph distance,
\(\mu=h^2\#\) for scaled area and \(m_0\) for the free root on the
comparison square, in physical units. For convenience the following
two estimates will be called the real entrance estimates. The first
is a condition on the analytic square and on the local empirical field,
\[
 \|Q\|\le q<1,\qquad
 \sup_{U:\,d_U\ge\rho_0\ell_s}
     d_U^{-1}\|\ind_U(\nu-m_0)\|_{2,\#}=o(1),\qquad c(I)\asymp1 .
 \tag{A}\label{eq:gap}
\]
Here \(U\) ranges over periodic squares of side \(d_U\),
\(0<\rho_0\le1/32\), and \(I\) ranges over the current cells.
The second estimate is spatial,
\[
 \begin{aligned}
 \langle f,\mathcal L f\rangle
 &=\frac1{2u}\sum_{xz}|C_{xz}|^2 |f_x-f_z|^2\asymp\mathcal D_{c,s}(f),\\
 J_0+J_{60}+J_{2k}&\le C_k,\qquad
 \|[(1+\rho_{\cdot I})^k]S\ind_I z\|_{4,c}
       \le C_k\|\ind_I z\|_{4/3,c}\quad(S=C,C^*).
 \end{aligned}
 \tag{B}\label{eq:regular}
\]
We take \(k\) sufficiently large, with any given fixed lower bound.
For the linear time argument the empirical \(o(1)\) in \eqref{eq:gap}
will be replaced by a small fixed tolerance. The weighted block
bound implies the global mixed bound by summing the cell matrix
with coefficients \(C_k(1+\rho_{II'})^{-k}\), since \(\ell^{4/3}
\subset\ell^4\) on cells. For \(p\le k-1\), Cauchy--Schwarz and the
mass bound on annuli give
\[
 L^{-2}\sum_{xz}d_{\rm g}(x,z)^{2p}|C_{xz}|^2
        \le C_p\beta_s\ell_s^{2p}.
\]

Only the endpoint of the short preparation will require a change
of lattice. After that time the operator and every Gaussian
increment stay on the physical lattice. A second, much finer
partition will only select the labels used to estimate probabilities
in Proposition~\ref{pr:continuation}.
\section{Local estimates on the physical lattice}\label{inw:16}\label{sec:restart}
\subsection{The free singularity and local forms}\label{inw:16.1}\label{sub:restart-1}

We need two estimates valid even for exponentially small \(h\).
One compares rows of a single physical matrix. The other compares
the Gaussian potentials used at the end of the short preparation.
Here \(h^2=u/M,\ hL\sim e^{5T}\), with either \(T=32u^{.9}\)
or \(T=c_*u\). In both cases \(\log L=O(u)\). In fact at \(d=0\)
\[
 \log L^2=10T+4\pi u-\log u+o(1).
\]
Thus a probability estimate involving a union over the physical
sites needs particular care on the shorter clock.

Unless indicated otherwise, positions in this part are in scaled units, measure \(\mu=h^2\#\) and periodic distance denoted by \(r\). For a physical matrix \(G\) we keep its counting entries. The corresponding integral operator with the same kernel is \(h^2G\). Write \(L_h=h^{-2}(4-A)\) and \(\|f\|_1^2=\langle f,(1+L_h)f\rangle_\mu\) for the squared Sobolev norm in this section. Its dual uses the \(\mu\) pairing. Fourier summation gives
\begin{equation}
\|f\|_\infty\le C\sqrt{1+\log(1/h)}\|f\|_1\le C\sqrt u\|f\|_1.\label{eq:G25}
\end{equation}
The same holds on squares after a cutoff, and with \(1+\log n\) in the squared bound about the mean of a square of \(n\) lattice steps. For the latter reflect onto a doubled square and use Cauchy--Schwarz on nonzero Fourier modes with the gradient multiplier. This applies to rectangles of bounded aspect.

Write \(i_{\mathbb C}=\sqrt{-1}\) and \(G^0=(A+[X]-E-i_{\mathbb C}h^2)^{-1}\).
Take a square partition of scaled side \(\delta\) with
\(h\le\delta^2,\ \delta\le u^{-10}\), and choose a representative
\(o_Q\) in each square. Write \(N_Q\) for its site count,
\(n=\delta/h\), so \(N_Q=n^2(1+O(h/\delta))\).
Write \(o(x)=o_Q\) on \(Q\). For the field of independent centered Gaussians \(X\) with
variance \(v\le C h^2/u\) we also use the potential
\[
 \widetilde X_{o_Q}=\frac n{\sqrt{N_Q}}\sum_{j\in Q} X_j,
 \qquad \widetilde X_j=0\quad (j\ne o_Q\text{ in }Q).
\]
Its nonzero entries are independent of one another and have variance
\(n^2v\). We use this field only in the endpoint comparison.
For the original field alone one can take \(\delta=0\) in the
following local bounds, with no partition required.
\subsubsection{Local control for the two fields and their Gaussian interpolations}\label{inw:16.1.1}

Let \(X\) be the real potential, either original, grouped or from a fixed covariance interpolation between them. In a square of scaled radius \(r_0\ge h\) and diameter bounded by a constant, the random multiplication form on the full torus is \(\sum_x X_x\bar f_x g_x\) restricted to that square. For each field the coordinates are independent within its marginal law. The sum of their variances on this square is at most \(C(r_0+\delta)^2/u\), by the variances above and packing. In the Hilbert--Schmidt norm of forms on \(H^1\) its expected square is therefore at most \(C u(r_0+\delta)^2\) by \eqref{eq:G25}. Gaussian moments of order \(q\ge2\) of that norm cost at most \(C\sqrt q\) times the root mean square, by Minkowski in a Hilbert basis. Hence for any fixed \(D_1\), outside a set of probability \(e^{-D_1 u}\), the local form has norm at most
\begin{equation}
C_{D_1} u(r_0+\delta).\label{eq:G28}
\end{equation}
One may use every square centered at a lattice site and every dyadic radius or every lattice radius. There are only \(e^{O(u)}\) tests because \(\log(1/h)\le 2\pi u\). Increase the moment by a fixed factor. The bound also holds for the full time supremum of each actual field by the Hilbert martingale maximal inequality. For increments on an interval of duration \(b\le1\) it holds with an additional \(\sqrt b\), also simultaneously on \(e^{O(T)}\) designated intervals for large \(u\). We only require the interpolation estimate at each fixed interpolation parameter. Uniform events over that parameter are not taken.

Choose a polynomially small square side \(r_0\asymp u^{-4}\), cover by disjoint lattice rectangles of comparable sides, and put a cutoff equal to one on each with support on its double. Estimate \eqref{eq:G28} on the rectangles is proved identically. Summing gives
\begin{equation}
\left|\sum X_x |f_x|^2\right|\le \tfrac14\|\nabla_h f\|_{2,\mu}^2+
                          u^{C}\|f\|_{2,\mu}^2.\label{eq:G29}
\end{equation}
If a mesh is larger than this polynomial side, the same conclusion for the ungrouped field follows from the maximum of the scaled Gaussian potential. We use \eqref{eq:G28}--\eqref{eq:G29} on the fine mesh. The full form increments in \(H^1\to H^{-1}\) cost at most \(u^C\sqrt b\). Testing the imaginary and real parts of \(-h^{-2}(H-E-i_{\mathbb C} h^2)\) now gives an inverse bound \(u^C\) from \(H^{-1}\) to \(H^1\). In particular its counting Green entries and the \(H^1\) norms of counting columns are at most \(u^C\), and Green entries change by at most \(u^C\sqrt b\) on the designated intervals.

\subsubsection{Removing the diagonal singularity}\label{inw:16.1.2}

Write \(K_h(x,y)=h^{-2}(1+L_h)^{-1}_{xy}\), which is translation invariant. If \(G\) is either unit-height kernel, or the interpolated kernel, then
\begin{equation}
|(G+K_h)(x,z)-(G+K_h)(x',z)|
                 \le u^C\big(r(x,x')+\delta\big)^{1/2}\label{eq:G30}
\end{equation}
for \(r(x,x')\le1/16\) on \eqref{eq:G28}--\eqref{eq:G29}, and likewise in the second coordinate. Here is a proof with a weaker modulus than pointwise elliptic regularity. Put \(d=r(x,x')\ge h\). On the square of radius comparable to \(\sqrt d\) about \(x\) use the resolvent identity \(G+K_h\) with the lower order form \((1+d_{\rm in}/h^2-i_{\mathbb C})I+h^{-2}[X]\), up to an overall sign, where \(d_{\rm in}=4-E\). Both columns paired by this form have \(H^1\) norms \(u^C\). The restricted form is \(O(u^C(\sqrt d+\delta))\) by \eqref{eq:G28}, \eqref{eq:G25} and \(d_{\rm in}/h^2\le1\). Use a smooth cutoff supported in a square of twice that radius and equal to one inside. Multiplying a free column by this cutoff preserves a polynomial \(H^1\) bound since the cutoff gradient has bounded second norm and the column has polynomial supremum. For the complementary form, the difference of the two free columns with complementary cutoff has \(H^1\) norm at most \(C d/\sqrt d\). Indeed at separation \(r\ge2d\), the first and second scaled differences of the free kernel are bounded by \(C/r,\ C/r^2\) through radius one and by \(C(1+r)^{-4}\) beyond one. These follow by decomposing \((1+\omega/h^2)^{-1}\) in scaled Fourier annuli of radii \(A'\) through \(C/h\), with the order-\(j\) difference kernel bounded by \(C_j(A')^j(1+A'r)^{-6}\) by six summations by parts, then periodizing. Integrate the squared derivative difference outside \(\sqrt d\), including the derivative of the cutoff. The undifferentiated second norm costs \(O(d\sqrt{1+|\log d|})\). This proves \eqref{eq:G30}. Equivalently the cutoff argument can use the two complementary smooth factors on the free test alone inside the full bilinear pairing.

In particular \(G(x,x)\) varies by at most \(u^C\sqrt\delta\) in a cell. For \(G(x,z)\) the same bound holds within a cell when \(r(o(x),z)\ge C\sqrt\delta\), using the first free difference bound. At all pairs the bound \(u^C\) suffices.

\subsection{Sampling at the warm endpoint}\label{inw:16.2}\label{sub:restart-2}

For \(f\) on the fine grid write \(Lf(x)=f(o(x))\) in this section only, using \(L\) as a sampling operator when applied to a function. The cell Poincaré estimate and \eqref{eq:G25} on the reflected cells give
\begin{equation}
\fit{
\|f-Lf\|_{2,\mu}\le C\delta\sqrt u\,\|\nabla_h f\|_{2,\mu},\qquad
 \|f\|_{2,\mu}^2\le C n^2 h^2\sum_Q |f(o_Q)|^2+
                 C u\delta^2\|\nabla_h f\|_{2,\mu}^2.
}\label{eq:G32}
\end{equation}
Indeed the square of the difference between a representative value and a cell mean is bounded by \(C(1+\log n)\) times the cell gradient energy, and \(1+\log n\le C u\). 

For the pair of endpoint fields interpolate linearly in covariance
from \((\widetilde X,\widetilde X)\) to \((X,\widetilde X)\).
Denote the two unit-height kernels by \(G_1,G_2\), with energy
\(E\) and imaginary part \(h^2\) in the spectral parameter.
For a smooth test of the pair the generator in potential coordinates is
\begin{equation}
\fit{
\tfrac v2\sum_Q\left(\sum_{j\in Q}\partial_{1j}^2-
                n^2\partial_{1o_Q}^2\right)
 +v\sum_Q\left(\frac n{\sqrt{N_Q}}\sum_{j\in Q}\partial_{1j}
               -n^2\partial_{1o_Q}\right)\partial_{2o_Q}.
}\label{eq:G31}
\end{equation}
This follows by the Gaussian heat equation, or by adding a common regularizer to the covariance and passing to the limit. The fixed positive height ensures bounded derivatives in every fixed dimension. A first derivative of an entry is \(-G(x,j)G(j,y)\), and a repeated derivative is \(2G(x,j)G(j,j)G(j,y)\). The diagonal term in the latter is precisely why one must preserve the sum of variances in each cell. \textbf{The singular diagonal of the free kernel is constant.} Consequently each difference of differentiated Green entries in a cell sum in \eqref{eq:G31} costs \(u^C\sqrt\delta\) per site on \eqref{eq:G28}, except in cells within \(C\sqrt\delta\) of either endpoint. The relative mismatch in cell weights is \(O(\delta)\). The exceptional cells cost at most \(u^C\) per site and have scaled area \(O(\delta)\). The second marginal has the same representative in each cross derivative, so no spatial comparison of that derivative is needed.

\subsection{Admission of the real marks}\label{inw:16.3}\label{sub:restart-5}

We record the deterministic perturbation at the later time
\(i=T/\log u\), where \(T=32P,\ P=u^{.9}\).
Let \(H_s^0=A+[W(\gamma-\beta_s)]\), with the clock of \eqref{eq:clock}.
Assume the native real solution satisfies \eqref{eq:gap}--\eqref{eq:regular}
at \(i\), with \(\max_{x,y}(|G_i(x,y)|+1/y_x(i))\le e^{o(i)}\).

At \(i\) allow any adapted real diagonal \(\Delta\) of counting second norm at most \(M^{-1/2}e^{-2P+o(P)}\) on each tile of pitch \(100\sqrt M+O(1)\), and a point matrix \(D\) of strength \(e^{-P}\) at any subset of the tile centers. For every fixed real \(z,\ |z|\le e^{P/8}\), use
\[
H_s^z=H_s^0+[\Delta]+zD,\qquad
 H_s^0=A+[W(\gamma-\beta_s)],\quad \gamma=(M(1-e^{-T}))^{-1}.
\]

Here \(U=[\Delta]+zD\) is small on each scaled unit square, with
absolute mass at most \(C(e^{-7P/8}+e^{-2P+o(P)})\) by
Cauchy--Schwarz and the spacing of the points.
We first install it at time \(i\).
For the native real root at \(i\), positive damping and \eqref{eq:G29} give \(\|(-h^{-2}G_i^{-1})^{-1}\|_{-1\to1}\le e^{C i}\) by the following test. Put \(A_i=-h^{-2}G_i^{-1}\).
The imaginary part bounds \(\|f\|_{2,\mu}^2\) by
\((h^2/\beta_i)\max y^{-1}\|A_i f\|_{-1}\|f\|_1\).
The real part with \eqref{eq:G29} then bounds \(\|f\|_1^2\)
by \(e^{O(i)}\|A_i f\|_{-1}\|f\|_1\), since \(h^2/\beta_i
=u(1-e^{-T})e^i\) and \(\log u=o(i)\). A real exponential conjugation with scaled log slope \(q\le1\) changes the scaled hopping form by at most \(C(q+q^2)\). On paired bonds the linear coefficients are opposite, so a first difference falls on one of the tests, and the quadratic terms have bounded degree. With \(q=e^{-C'i}\) use Neumann inversion and \eqref{eq:G25} at both endpoints to give
\begin{equation}
|G_i(x,y)|\le e^{Ci}\exp(-e^{-Ci}r(x,y)).\label{eq:G40}
\end{equation}
The rough form event here costs \(e^{-D u}\) for any fixed \(D\) and is measurable through \(i\). The same estimate on a coarser mesh follows from \eqref{eq:G29} on polynomially fine meshes and the elementary maximum estimate stated there on larger meshes.

Write \(\mathcal F(b)=\operatorname{diag}(G_i^{-1}+U-\beta_i[b])^{-1}-\nu_i\). On \(\|b\|_\infty\le e^{-3P/4}\), the absolute row sums of \(G_i(U-\beta_i[b])\), weighted by half the exponential in \eqref{eq:G40}, are at most \(e^{-3P/4+O(i)+o(P)}\). Each unit square costs its absolute diagonal mass and summing the exponential costs \(e^{O(i)}\). Every fixed polynomial in scaled distance costs another \(e^{O(i)}\). The Neumann series therefore gives a kernel change bounded by \(e^{-3P/4+o(P)}\exp(-e^{-C i}r)\), with \(7P/8\) in place of \(3P/4\) at zero. The derivative differs from \(Q_i=\beta_i G_i^{\circ 2}\) by at most \(e^{-3P/4+o(P)}\) in absolute row sums and in Hilbert norm. Since \(|Q_i|y=y\), the sup norm inverse of \(I-Q_i\) costs \(e^{o(P)}\) by summing the powers by \(\max y/\min y\) through \(C\log(L^2)\), then by \(L q^j\) using the gap. The prefactor \(\log L=O(u)\) is harmless here. Thus \((I-Q_i)^{-1}(\mathcal F(b)-Q_i b)\) contracts the ball into itself. This constructs the marked physical input with relative changes \(o(1)\) in \(y\), uniform for the given range of real \(z\).

The fourth rows, mixed and empirical estimates transfer by \eqref{eq:G40} and the change bound, with \(\beta_i/h^2\le C\) and \(1/y\le e^{o(i)}\). For the mixed norm sum the bounded kernels in scaled unit squares before using interpolation or apply Hölder on each pair of diffusion cells and sum the exponentially decaying block estimates. For the form the absolute pair weight error is at most \(u c_x c_y e^{-3P/4+o(P)}\exp(-e^{-Ci}r)\). Expand about the cell means. For a grid offset \(d'\), summing squared differences of means over translations costs at most \(|d'|_1^2\) times the neighboring energy by telescoping. Summation with the exponential including this factor costs \(e^{O(i)}\) since \(h\ell_i\gtrsim1\). The within-cell errors use the mass upper bound. All costs are \(e^{-cP}\) since \(i=o(P)\). It gives the marked data on the actual grid with constants independent of the high order for the low tests.
\section{Returning to the fine lattice}\label{inw:17}\label{sec:warm-lift}
The logarithmic singularity can be removed \emph{before} the warm proposal argument. We prove an endpoint comparison for the actual Gaussian law at \(s_w=60\log u\). It reduces the fine-mesh warm problem to the same problem with \(M\) bounded by a fixed power of \(u\). It applies at \(d=0\). No choice of Gaussian proposal or signed correction enters the comparison event. In particular these choices can be adaptive on the other lattice.

Use the notation of Section~\ref{sec:restart}. Work at \(E=4-d\). Let \(S=hL\sim e^{5T}\), either \(T=32u^{.9}\) or \(T=c_*u\) with \(0<c_*\le1\), \(u=Md+(\log M)/(4\pi)\), \(h^2=u/M\). Put
\[
\lambda_0=\frac1{u(1-e^{-T})},\qquad
 b_w=\lambda_0 e^{-s_w},\qquad v_w=\lambda_0-b_w .
\]
The warm endpoint potential \(X\) has independent real Gaussian coordinates of variance \(h^2 v_w\), and \(\beta_w=h^2 b_w\). We use counting Green entries and scaled distances. All references to probability are on the original Gaussian space with additional independent random variables allowed.

\subsection{The reduction}\label{inw:17.1}\label{sub:warm-lift-1}

\begin{lemma}[Endpoint comparison]\label{lem:warm-lift}
Fix the desired finite orders, polynomial scaled bounds on the residuals described below, and a fixed failure rate \(a_0\). There exists a fixed \(B\) such that it suffices to build the following warm output on meshes \(h^{-1}\le 2u^{2B}\).

\par\smallskip\noindent\(\bullet\)\enspace On a host with the displayed scaled side, start with the unconditioned Gaussian endpoint. By this time construct a real symmetric residual \(T'=\sum_I T'_I+[q']\) with signed blocks assembled on disjoint cells per layer in \(O(\log u)\) layers. The optional real diagonal satisfies
\begin{equation}\label{eq:localdiag}
       \sup_{K}\sum_{a\in K}|q'_a|^2\le C_*(h')^2
       \qquad(K\text{ a scaled unit square}).
\end{equation}
For the signed blocks use the join cells of Section~\ref{sub:common-path-2} with scaled diameter \(O(h'\ell'_w)\) and at most polynomially many cells meeting any scaled unit square per layer. Each cell has rank and scaled operator norm \((h')^{-2}\|T'_I\|\) bounded by fixed powers of \(u\). Here primes designate the lattice used for the construction. The block bounds can be imposed on the respective budget events of \eqref{eq:G96} and \eqref{eq:L9}. The comparison does not use the probability law of the charges. In the first application \(q'=0\).

\par\smallskip\noindent\(\bullet\)\enspace For \(H_w^{0\prime}-T'\) have a positive root at the warm endpoint, \(\sup|\nu'-m'_0|=o(1)\), \(\|Q'\|=o(1)\), and the full incoming form, fourth and mixed data \eqref{eq:gap}--\eqref{eq:regular}. The free scalar \(m'_0\) is evaluated on the comparison square of Section~\ref{sub:warm-2}. As there, its imaginary part is bounded above and below by positive constants. Require \eqref{eq:W3} for the prescribed probability columns below. The thresholds may depend on the fixed mesh power. The exponents for the scaled operator norm, rank and diameter must be independent of this power. This holds for the residual rule in Proposition~\ref{pr:warm} on the budget event.

Then the same output can be built on the physical lattice, with an additional failure probability at most \(e^{-a_0 T}\). At the end the physical operator is \emph{exactly} \(H_w^0\) minus the lifted residuals. All subsequent increments are the native ones. This suffices for the native evolution starting at the warm endpoint. No fine model at an earlier warm time is claimed to realize the assigned proposal path.
\end{lemma}

On the polynomial meshes take the given construction itself. Otherwise \(h<u^{-2B}\). First fix a large exponent \(b\), then take \(B\) sufficiently large depending on \(b\). Use \(l\) nearest to \(S u^b\), \(\delta=S/l\), \(p\) nearest to \(\delta u^B\), \(L'=lp\), \(h'=S/L'\). Thus \(\delta\asymp u^{-b},\ h'\asymp u^{-B}\). If needed take even \(p\) by rounding. Set
\[
M'=u/(h')^2,\quad d'=\frac{u-(\log M')/(4\pi)}{M'},\quad
 c=-\frac{1}{2\pi}\log(h'/h).
\]
In particular \(0<d'\le d_0\) for large \(u\). The deterministic relation is
\begin{equation}
\frac{d'}{(h')^2}-\frac{d}{h^2}=-\frac{c}{u},\qquad
       c\le0,\quad |c|\le C u.\label{eq:G41}
\end{equation}
The letter \(c\) without an index here denotes a real constant. It is unrelated to a site mass. Both grids are viewed inside the same scaled torus. Partition into \(l^2\) equal squares of side \(\delta\). Use half-open squares and one representative in each grid nearest the square center. Coordinates can be translated by less than a mesh step to avoid ties. Match a fine site \(x\) to the closest site \(a(x)\) on the primed grid by a product partition. Write
\[
P_{xa}=\mathbf1_{a(x)=a},\quad N_a=\#\{x:a(x)=a\},\qquad
 U=P[N_a^{-1}].
\]
Thus \(P^t U=I\) and \(N_a=(h'/h)^2(1+O(h/h'))\). These cells are much smaller than the \(\delta\) squares. Use the residual
\begin{equation}
T_I=U T'_I U^t,\qquad q_x=q'_{a(x)}/N_{a(x)},\qquad T_*=\sum_I T_I+[q].\label{eq:G42}
\end{equation}
Each tile is now the union of the fine cells assigned to it. We have \(P^t[q]P=[q']\). Summing over the fibers above a slightly enlarged square gives \(\sum_{x\in K}|q_x|^2\le C_* h^2\) by \eqref{eq:localdiag}. For the signed blocks the rank is unchanged, the scaled operator norm costs \(1+O(h/h')\), and the \(\infty\to1\) norm cannot increase. Disjointness is exact. The scaled support diameters change by \(O(h')\).

The coupling matches only \emph{one} coordinate per intermediate square \(Q\). Write \(N_Q^{h}\) for its count in a given grid. Set
\[
w_Q=\frac{\delta}{h\sqrt{N_Q^h}}\sum_{x\in Q}X_x .
\]
These are independent Gaussians of variance \(\delta^2 v_w\). Give \(X'\) this same family of normalized sums, replacing \(h\) by \(h'\), and supply the independent Gaussian orthogonal complements on the primed grid. In particular \(X'\) has precisely its product law. Sample the past primed path by its Gaussian bridges given \(X'\), and use fresh coins for any proposals. This realizes its original law through \(s_w\). All this is measurable in the physical history through \(s_w\) enlarged independently of subsequent increments. The comparison below is intersected with success of the primed construction. It is never a condition imposed on a fresh proposal.

\subsection{A Gaussian comparison with arbitrarily high polynomial precision}\label{inw:17.2}\label{sub:warm-lift-2}

Use \(i_{\rm c}=\sqrt{-1}\) and put
\[
a_*=\frac d{h^2}-b_w c,\qquad
 F=(A-4+h^2(a_*-i_{\rm c})+[X])^{-1},\qquad
 F'=(A'-4+(h')^2(d'/(h')^2-i_{\rm c})+[X'])^{-1}.
\]
Here the letter \(A'\) denotes adjacency on the second lattice. These pencils have a fixed scaled imaginary height. For every prescribed \(D\), by taking \(b\) and then \(B\) sufficiently large, outside probability at most \(e^{-a_0T}\) we have
\begin{equation}
\fit{
\begin{aligned}
 |F_{xx}-F'_{a(x)a(x)}-c|&\le u^{-D},\\
 |\Im F_{xy}-\Im F'_{a(x)a(y)}|&\le u^{-D} \qquad(\text{all }x,y),\\
 |F_{xy}-F'_{a(x)a(y)}|&\le u^{-D}\qquad(r(x,y)>10\delta^{1/8}).
 \end{aligned}
}\label{eq:G43}
\end{equation}
All estimates in this section use polynomial bounds \(u^{C_0}\) independent of \(b,B\) unless dependence is explicitly stated. Successive requested accuracies may be increased first. We give the details because a second-moment comparison on one polynomial box would not pay the host entropy.

\subsubsection{Grouping each endpoint}\label{inw:17.2.1}

On either lattice replace \(X\) by \(\sum_Q w_Q e_{o_Q}\), where \(o_Q\) is its representative. Use the constant scalar of the corresponding pencil. On its own grid this changes every entry by at most \(u^{-D_1}\) with failure at most \(e^{-a_1T}\), for arbitrary fixed \(D_1,a_1\) if \(b\) is large. The scalar may be any fixed bounded real number.

To prove this, use \eqref{eq:G28}--\eqref{eq:G31} of Section~\ref{sec:restart} with no past and variance \(h^2 v_w\). Replace \(n\) by the real \(\delta/h\). Relative weight errors are \(O(h/\delta)\le O(\delta)\). Take the Gaussian moment of order \(\lceil C u^4\rceil\) in \eqref{eq:G28}. Now the right side is \(u^3(r_0+\delta)\) up to an absolute constant and failure is at most \(e^{-C_1 u^4}\) for arbitrary fixed \(C_1\). Use localization side \(u^{-6}\) for \eqref{eq:G29}. This gives, on each fixed interpolation marginal, \eqref{eq:G29}--\eqref{eq:G30} with fixed polynomial costs and the same failure order. Real exponential conjugation as in \eqref{eq:G40} gives in addition
\begin{equation}
|G(x,y)|\le u^{C_0}\exp(-u^{-C_0}r(x,y)) .\label{eq:G44}
\end{equation}
The linear change of the scaled hopping form is \(O(q)\) at slope \(q\), while the potential commutes with the weight. Thus the bound holds equally for the two ungrouped and two grouped pencils at their unit heights.

Fix an entry and write \(Z=G_1(x,y)-G_2(x,y)\) in the covariance interpolation of \eqref{eq:G31}, with interpolation coordinate \(\tau\in[0,1]\). Let \(m=\lceil u\rceil\), \(f(\tau)=\mathbb E|Z|^{2m}\). In the generating derivative the first and second outer differentials cost \(2m|Z|^{2m-1}\) and \(4m^2 |Z|^{2m-2}\). They are the same tensor throughout each difference of sites. As in \eqref{eq:G31} the remaining differences are of products of entries, with the only repeated derivative containing the diagonal of \(G_1\). The diagonal is smooth to \(O(u^{C_0}\sqrt\delta)\) in each cell after cancellation of the constant free diagonal. For nonexceptional cells the other factors have the same modulus of continuity. The mixed derivatives contain a second marginal evaluated at the fixed \(o_Q\). Each term has a Green factor linking to \(x\) or \(y\) from that cell. Interpolating the difference bound with \eqref{eq:G44} costs at most
\[
u^{C_0}\delta^{1/4}\left(e^{-u^{-C_0}r(x,Q)}+e^{-u^{-C_0}r(y,Q)}\right)
\]
after enlarging the constant. The exceptional cells occupy scaled area \(O(\delta)\) as before. Summing with weights \(h^2 v_w\), including the grouped counts, now costs only a polynomial by exponential decay. Bound the extra \(|Z|\) in the first derivative by a polynomial. Off the regularity event use the deterministic \(h^{-2}\) bound, with \(\log(1/h)\le 2\pi u\). Even its \(2m+O(1)\) powers and the host volume cost \(e^{O(u^2)}\), covered by the rough probability. Consequently
\begin{equation}
f'(\tau)\le u^{C_0}\delta^{1/4} f(\tau)^{1-1/m}+e^{-u^3},
 \qquad f(0)=0.\label{eq:G45}
\end{equation}
Taking the maximum after integration gives \(\sup f^{1/m}\le 2u^{C_0}\delta^{1/4}+(2e^{-u^3})^{1/m}\). Markov's inequality at \(u^{-D_1}\) now pays even \(e^{O(u)}\) entries for \(b\) sufficiently large. This proves the grouping claim with the requested probability. In this use of interpolation the large moment, diagonal cancellation and spatial decay are all needed.

\subsubsection{Free comparison on the sparse common grid}\label{inw:17.2.2}

Let \(K,K'\) be the restricted \emph{free} unit-height inverses on the representatives, both with scalar \(a_*\). For any fixed \(D_2\) one has
\begin{equation}
K=K'+cI+E_0,\qquad
                \|E_0\|_{\infty\to\infty}\le u^{-D_2} .\label{eq:G46}
\end{equation}
Here \(B\) is taken sufficiently large after \(b,D_2\). We recall the proof. In scaled frequency the kernel is the Fourier sum, divided by \(S^2\), of
\((a_*-i_{\rm c}-\omega(h\xi)/h^2)^{-1}\) with the exponential at displacement \(r\), where \(\omega(\theta)=4-2\cos\theta_1-2\cos\theta_2\). On annuli of radius \(R\gg1\) up to \(O(1/h)\) the multiplier derivatives of order \(j\) cost \(O_j(R^{-2-j})\). Hence the kernel on an annulus is at most \(C_N(1+Rr)^{-N}\), by integration by parts and periodization, with a smooth periodic last annulus. For distinct representatives, summing the high-frequency tails from \(R_*=u^D\), \(D\gg b+D_2\), costs \(O_N((R_*\delta)^{-N})\) in a row. Below that cutoff the two kernels differ by \(O((h')^2(1+R_*)^4+h'(1+R_*)^3)\) per entry by symbol expansion and the rounding of positions. It suffices to sum this over \(r\le u^{D_3}\) for \(D_3\) fixed sufficiently large depending on \(b,D_2\), since both full kernels decay at least as a high inverse power beyond that distance. Increase \(B\) last.

For the diagonal use the infinite-volume integral. Period images are \(O_N(S^{-N})\). For \(\zeta=i_{\rm c}-a_*\), subtract the integral of \(-(|\theta|^2+h^2\zeta)^{-1}\) on a fixed small disk from that of \(-(\omega(\theta)+h^2\zeta)^{-1}\) on the Brillouin zone. The difference equals its limit at zero up to \(O(h^2(1+|\log h|))\). Indeed on \(|\theta|\le C h\) the difference integrand is \(O(1)\), and outside its change is \(O(h^2/|\theta|^2)\) up to a constant on the fixed outer region. The disk integral with normalized measure is \((2\pi)^{-1}\log h\) plus a function of \(\zeta\) and an \(O(h^2)\) error. This proves \eqref{eq:G46} with the sign in \eqref{eq:G41}. The same calculation at imaginary part comparable to \(1/u\), with bounded real part, costs a fixed additional polynomial in the error. On a polynomial torus of side \(S_0\gg u^2\) the images in this last calculation are negligible to every fixed inverse power when \(S_0\ge u^6\). On bounded frequencies an order-\(N\) derivative of the multiplier costs \(C_N u^{N+1}\), which suffices by periodization. This last assertion is used for the free center below.

\subsubsection{The repeated-site term}\label{inw:17.2.3}

Let \(W=[w_Q]\). For a kernel \(K\) set \(R(K,W)=(I+KW)^{-1}K\). The restricted grouped inverse on the first grid is exactly \(R(K,W)\). The identity uses the free inverse formula with perturbation supported on the representatives. With probability at least \(1-e^{-C_1 u^2}\) one has \(\max_Q|w_Q|\le u^2\delta\) by the Gaussian tail. In particular \(1+cw_Q\) stays away from zero. Put
\[
D_0=(I+cW)^{-1},\qquad W_1=W D_0 .
\]
Direct multiplication gives
\begin{equation}
R(K'+cI,W)= cD_0+D_0 R(K',W_1)D_0.\label{eq:G47}
\end{equation}
The absolute row and column sums of \(R(K,W)\) are at most \(u^{C_0}\delta^{-2}\) by \eqref{eq:G44} and packing. Thus replacing \(K\) by \(K'+cI\) changes the result by at most \(u^{-D_1}\) in that norm by taking \(D_2\) sufficiently large after \(b,D_1\). Indeed \((I+KW)^{-1}=I-R(K,W)W\) and the analogous right multiplier are polynomially bounded with cost \(\delta^{-2}u^{C_0}\). A Neumann expansion in \(E_0\) suffices. Entries of \(R(K',W_1)\) are then polynomial with exponents independent of \(b,B\) by \eqref{eq:G47}. The factors \(D_0-I\) cost \(u^{C_0}\delta\) pointwise.

There is a deterministic shift of order one in the scaled real energy in \eqref{eq:G47}. More precisely \(W_1\) as an inserted physical potential on the primed lattice may be replaced, in the \(H^1\)-to-\(H^{-1}\) norm of the scaled pencil, by
\begin{equation}
[w_Q]_{O'}-(h')^2 c v_w I\label{eq:G48}
\end{equation}
in counting potential notation, with error \(u^{C_0}\delta\) except with probability \(e^{-C_1u^2}\). To see this, expand \(w/(1+cw)=w-cw^2+c^2w^3/(1+cw)\). On each scaled unit square the absolute sum of cubic errors is at most \(u^{C_0}\delta\) by packing and the maximum bound. The centered quadratic term is small as a signed form. In Hilbert--Schmidt norm on \(H^1\), the root mean square of its restriction to a unit square is at most
\[
C u|c|\,(\#\{o_Q\text{ in the square}\})^{1/2}\delta^2 v_w
 \le u^{C_0}\delta .
\]
Here each point form has norm \(O(u)\) by \eqref{eq:G25}. The \(L^q\) cost above this bound is at most \(Cq\) for \(q\ge2\). For a scalar real linear combination of \(g_j^2-1\) for independent standard Gaussians, expansion of its Laplace transform on \(|z|\le (4\|\alpha\|_\infty)^{-1}\) bounds it by \(\exp(C z^2\sum\alpha_j^2)\) for coefficients \(\alpha\). Integration of the resulting tail gives the assertion. Apply this per real and imaginary matrix entry and use Minkowski on the sum of squares. Take \(q\) of order \(u^2\), union over the unit partition and sum the local estimates against cutoff tests with bounded overlap, exactly as in the proof of \eqref{eq:G29}. This gives the stated full form bound. For the mean, sampling at the representatives with weight \(\delta^2\) costs \(O(\delta\sqrt u)\) as a bilinear form by \eqref{eq:G32} on the primed lattice, since its cells have exactly \(p^2\) sites. This proves \eqref{eq:G48}.

The scalar in the resulting primed pencil is
\begin{equation}
a_*-c v_w=\frac d{h^2}-\lambda_0 c
                 =\frac{d'}{(h')^2}+O(e^{-T}) .\label{eq:G49}
\end{equation}
The comparison pencil in \eqref{eq:G48} has the \(H^{-1}\)-to-\(H^1\) inverse bound of \eqref{eq:G29}. Equation \eqref{eq:G48} and the inverse identity give \(u^{C_0}\delta+u^{C_0} e^{-T}\) errors on all entries by \eqref{eq:G25}. Thus \eqref{eq:G47}, \eqref{eq:G45} and \eqref{eq:G49} prove \eqref{eq:G43} on corresponding representatives, with an additive real \(c\) on their diagonal. The sign and the contribution \(b_wc\) in \(a_*\) are essential. At \(d=0\) one has \(c=-u+O_B(\log u)\), so \(-b_wc=(1+o(1))u^{-60}\). Dropping the reserved variance would already preclude arbitrary precision at the endpoint.

To extend to all sites, \eqref{eq:G30} gives the required estimate for diagonal differences and imaginary parts with cost \(u^{C_0}\sqrt\delta\), since the free kernel subtracted there is real with constant diagonal. For separated pairs use the free first difference bound as well. Nearest primed sites at a boundary can be compared to the same representative at distance \(O(\delta)\). This proves \eqref{eq:G43}. Only an \(O(u^{C_0})\) bound on real entries is used in the near strip.

\subsection{The lifted real root and measurements}\label{inw:17.3}\label{sub:warm-lift-3}

\subsubsection{Free center and source convention}\label{inw:17.3.1}

The free constant satisfies \(m_0=m'_0+c+o(1)\) on the two comparison squares. In fact one may have \(O(u^{-D})\) here for any prescribed \(D\) by increasing \(B\). For \(m'_0\) the scaled free parameter is \(d'/(h')^2-\lambda_0 m'_0\) with real part \(1+o(1)\) and imaginary part of order \(-1/u\). Substitution of \(m'_0+c\) on the other side changes it by \(O(e^{-T})\) by \eqref{eq:G41}, \eqref{eq:G49}. The diagonal calculation for \eqref{eq:G46} thus gives this small residual in the free fixed point. For clarity, on a fixed small complex disk about \(m'_0+c\) the variation of the diagonal after subtracting its real mesh logarithm has derivative \(O(1/u)+O(u^{-D})\) in the root variable. In the disk calculation for \eqref{eq:G46} the only nonconstant leading term is \((4\pi)^{-1}\log(-z)\) where \(z=d/h^2-\lambda_0 m\) stays away from zero and below the real axis. Differentiate the analytic error by Cauchy's formula on a slightly larger disk still having \(\Im m\gtrsim1\). The different comparison-square sides cause negligible errors by periodization. Contraction gives the positive root with the claimed difference.

Take the physical annular probability columns of Section~\ref{sub:propagate-6} and use their pushforwards \(P^t S_0\) for the primed primary tests. Their number, lengths and nonnegativity are unchanged. They remain in balls of radius \(1/10+O(h')\) and their separations are at least \(5|j-j'|-O(h')\). The free lower estimate in Section~\ref{sub:warm-2} applies directly. It uses only positivity and unit total weight, a positive lower bound on the cosine of the shell radius times the sample radius, and \(c|j-j'|\) separation. For example radii \(1/8\) and separation \(4|j-j'|\) suffice. In that calculation the restricted shell Gram has trace \(\gtrsim k\), squared Hilbert--Schmidt norm \(\operatorname{Tr}B_{\rm shell}^2\lesssim k\log(2+k)\) by the curved-level Fourier bound, and torus error \(O(ku^2/(h^\prime n))\) on a primary of side \(n\). The primed samples can therefore use Section~\ref{sec:primary} on the assigned polynomial squares. The labels in all subsequent native tests are the original physical ones.

\subsubsection{Trial inverse}\label{inw:17.3.2}

Let
\[
\nu^0=P\nu'+c\mathbf1,\qquad
 G^0=(H_w^0-T_*-E-\beta_w[\nu^0])^{-1}.
\]
This notation for \(G^0\) is local to this section. Write \(G'\) for the exact real positive-branch inverse on the primed host. The inverses \(G^0,G'\) are the modifications of \(F,F'\) by
\[
V=-T_*+h^2[i_{\rm c}-b_w P\nu'],\qquad
 V'=-T'+(h')^2[i_{\rm c}-b_w\nu'] .
\]
Thus \(V'-P^t V P\) is diagonal of absolute size \(O((h')^2 u^{C_0} h/h')\). Equations \eqref{eq:G41}, \eqref{eq:G49} have removed the order-one shift \emph{before} this comparison.

Both modified inverses obey \eqref{eq:G44} with a possibly larger polynomial exponent. The lower scaled absorption is \(\gtrsim u^{-61}\), and the signed blocks have polynomial scaled norm by \eqref{eq:G42}. The additional multiplication operator need not have such a norm. Its scaled potential \(h^{-2}q\) has bounded local \(L^2(h^2\#)\) norm. Pair it against \(|f|^2\) on unit squares. With a cutoff in the doubled square, interpolate \(L^4\) between \(L^2\) and \(L^8\), using the mesh-uniform \(H^1\) to \(L^8\) estimate by Hausdorff--Young and H\"older (the inverse square root multiplier on a periodic unit square is bounded by \(C/(1+|k|)\), uniformly summable to power \(8/3\)). Young's inequality and bounded overlap give an arbitrarily small multiple of the kinetic energy plus \(C_*\|f\|_2^2\). The same holds on the primed side. These multiplication operators commute with the weight. To check the conjugation bound in \eqref{eq:G44}, subtract the central value of the log weight on each residual cell. A scaled slope \(q\) costs at most \(O(q u^{C_0})\) times the scaled norm by the polynomial diameter, if \(q u^{C_0}\ll1\). Sum by disjointness on each layer. The form argument of \eqref{eq:G29}, \eqref{eq:G40} now proves \eqref{eq:G44}. It holds also for every field within a small fixed sup-norm neighborhood of \(\nu^0\).

For either \(V\) or \(V'\) the absolute entries on rows with position in a ball of scaled radius \(R\le1\), summed over all columns, have total at most
\begin{equation}
u^{C_0}(R+h_{\rm grid}).\label{eq:G50}
\end{equation}
For a residual block \(D_I\), Cauchy--Schwarz on rows in the ball and columns in the block bounds this sum by
\[
\sqrt{\#(\mathrm{ball}\cap I)\,\# I}\ \sqrt{\operatorname{rank}D_I}\,\|D_I\| .
\]
Use \(\# I\le h_{\rm grid}^{-2}u^{C_0}\), the rank and scaled norm bounds. A unit ball meets polynomially many blocks in the construction, since these are the rectangular join cells of Section~\ref{sub:common-path-2} with scaled side \(\gtrsim 1\) on each layer. More generally \eqref{eq:G50} also follows by taking the Hilbert--Schmidt norm on all blocks meeting a ball when that count is polynomial. We use this local count throughout. It is part of the geometry in this reduction. The bound also holds on columns by symmetry. For the diagonal use Cauchy--Schwarz and \eqref{eq:localdiag} to get \(C_*h_{\rm grid}\sqrt{\#\mathrm{ball}}\le C_*(R+h_{\rm grid})\), besides the bounded scalar term. The same argument covers the lifted blocks even when \(h/h'\) is exponentially small.

The exact rectangular resolvent identity is
\begin{equation}
\fit{
\begin{aligned}
 G^0-PG'P^t={}&(I-G^0 V)(F-PF'P^t)(I-VPG'P^t)\\
             &+(I-G^0V)P F'(V'-P^tVP)G'P^t .
\end{aligned}
}\label{eq:G51}
\end{equation}
It follows from the two resolvent equations by subtraction. The absolute row sums of \(G^0 V\) and the absolute column sums of \(VPG'P^t\) are polynomial by \eqref{eq:G44}, \eqref{eq:G50} and the polynomial support radius. For their summation indices in any ball of radius \(R\le1\) they cost at most \(u^{C_0}(R+h)\) by \eqref{eq:G50}. In the second line the sum against the diagonal difference costs \(O(u^{C_0} h/h')\) by \eqref{eq:G44}. Expand the first line. In every term with a summation, the part of \(F-PF'P^t\) supported in the short strip costs \(O(u^{C_0}\delta^{1/8})\) by using \eqref{eq:G50} on one index for each fixed other index. The other part costs \(O(u^{C_0-D})\). This leaves only the unsummed \(F-PF'P^t\). Therefore \eqref{eq:G43} holds also for \(G^0,G'\), at arbitrarily prescribed polynomial accuracy after increasing previous accuracies. In particular
\begin{equation}
\|\operatorname{diag}G^0-\nu^0\|_\infty\le u^{-D_4}.\label{eq:G52}
\end{equation}
A sum of the \emph{absolute real errors} on the near strip without one of the two small local masses would not suffice.

\subsubsection{Exact physical root}\label{inw:17.3.3}

Let \(J_{xa}=P_{xa}/\sqrt{N_a}\) and \(Q^0_{xy}=\beta_w(G^0_{xy})^2\). Then
\begin{equation}
\big\|Q^0-J Q' J^t\big\|\le u^{-D_5},\qquad
             \|Q^0\|=o(1).\label{eq:G53}
\end{equation}
Indeed \eqref{eq:G43} after \eqref{eq:G51} and \(N_a=(h'/h)^2(1+O(h/h'))\) give the bound by the two absolute Schur sums. On the strip use \(\beta_w/h^2\le1\) and scaled area \(O(\delta^{1/4})\). Elsewhere multiply a small maximum error by the sum of the two decaying kernels from \eqref{eq:G44}. Earlier accuracies are chosen sufficiently large for any fixed \(D_5\).

In the full physical dimension \(\|(I-Q^0)^{-1}\|_{\infty\to\infty}=O(u)\). In fact with \(y^0=\Im\nu^0\asymp1\), Ward gives \(|Q^0|y^0=\Im\operatorname{diag}G^0\), hence a factor at most \(1+C u^{-D_4}\) in the \(y^0\)-weighted sup norm. Sum the powers through \(C\log L=O(u)\) for \(D_4>2\). Use the strict Hilbert norm gap afterwards. The diagonal map is analytic with derivatives through order two polynomially bounded in the sup norm near this trial point. For example each insertion \(\beta_w[b]\) in the resolvent identity gains \(h^2\) against a row sum of size \(h^{-2}u^{C_0}\) by \eqref{eq:G44}. Applying the inverse Jacobian at the trial point to the residual equation gives a contraction on a sufficiently small inverse-polynomial ball about \(\nu^0\), by \eqref{eq:G52}. We obtain an exact positive physical root \(\nu\), measurable by iteration. All entries change by at most \(u^{-D_6}\), for a prescribed fixed \(D_6\) if \(D_4\) was sufficiently large. The full \eqref{eq:G44} still holds, by the same argument. This establishes \eqref{eq:G43} for \(G,G'\) and \eqref{eq:G53} for \(Q\), with requested polynomial accuracy. In particular \(\sup|\nu-m_0|=o(1)\), and for every physical list the Gram loss in \eqref{eq:W3} is at most \(k u^{-D_6}\) by the imaginary estimate in \eqref{eq:G43}.

\subsubsection{All current tests including the form}\label{inw:17.3.4}

Let \(\ell=\sqrt{u/\beta_w}\), \(\ell'=\sqrt{u/((h')^2 b_w)}\). Then \(h\ell=h'\ell'\asymp u^{31}\). Take a product grid of primed diffusion cells and their union lifts as physical diffusion cells. Define \(\widehat c_x=c'_{a(x)}/N_{a(x)}\). Then \(c_x/\widehat c_x=1+O(u^{-D_7})\) pointwise, for arbitrarily large fixed \(D_7\), by the diagonal estimate. Rounded distances with 1 added in diffusion units are comparable. The transfer of weighted tests must be local to avoid a loss from the host volume. For explicit detail let \(E_{xy}=G_{xy}-G'_{a(x)a(y)}\). For every fixed \(m\) we have
\begin{equation}
\sup_x h^2\sum_y(1+\rho_{xy})^m |E_{xy}|^j
                \le u^{-D_7},\qquad j=1,2,4,\label{eq:G54}
\end{equation}
upon increasing the earlier powers. In the strip use area \(O(\delta^{1/4})\) and the polynomial bound. Outside interpolate the small error with \eqref{eq:G44} and sum on scaled unit squares. Only polynomial factors are lost. For fourth rows use the identity \(J_j(x)=(u\beta_w/y_x^2)\sum_z\rho_{xz}^{2j}|G_{xz}|^4\), also using \(J_0\) for small distances. For the mixed tests the main term in \(C\) is \(J C'J^t\) times bounded diagonal factors on both ends. Here \(J=P[N_a^{-1/2}]\). The factors here are \((h/h')\sqrt{N_{a(x)}}\sqrt{y_x/y'_{a(x)}}\). The embedding is bounded at both exponents by the mass comparison. The error density is \(u E_{xy}/\sqrt{y_xy_y}\). For inputs supported on one diffusion cell \(I\), apply Hölder to the weighted density in \(L^4(c\times c)\) \emph{with the input restricted to \(I\)}. This norm is small by \eqref{eq:G54} and \(c(I)\asymp1\). This avoids a factor from the full side. Both orientations follow.

For the form put \(w_{xy}=|C_{xy}|^2/u\), \(\widehat w_{xy}=|C'_{a(x)a(y)}|^2/(uN_{a(x)}N_{a(y)})\). The associated measures satisfy
\begin{equation}
\fit{
\sup_{x\in I}\sum_{y\in J_1}|w_{xy}-\widehat w_{xy}|
 \le u^{-D_8} \widehat c_x(1+\operatorname{dist}_{\rm grid}(I,J_1))^{-8}
}\label{eq:G55}
\end{equation}
for any fixed \(D_8\), by \eqref{eq:G54}, the mass comparison and polynomial bounds. At fixed \(x\) the common counting factor in the row divided by \(\widehat c_x\) is comparable to \(\beta_w\). Write \(f_x=\bar f_I+v_x\) using \(\widehat c\)-means. The two fluctuation parts of the form error cost \(O(u^{-D_8})\sum_x\widehat c_x|v_x|^2\) by summability. For means at a fixed offset \(n\), summation over translations of their squared differences costs at most \(|n|_1^2\) times the neighboring grid energy by telescoping. Sum \eqref{eq:G55} with this cost. Thus the error is \(o(1)\mathcal D_{\widehat c,s_w}(f)\) even for the lowest frequencies.

For completeness the ideal lifted probability weights have an exact form decomposition. Write \(g_a=N_a^{-1}\sum_{x:a(x)=a} f_x\). With \(\mathcal E_{w}\) denoting one half the pair sum, it is
\begin{equation}
\mathcal E_{\widehat w}(f)=\sum_x\widehat c_x|f_x-g_{a(x)}|^2
                          +\mathcal E_{w'}(g).\label{eq:G56}
\end{equation}
The identity uses \(\sum_b w'_{ab}=c'_a\) and the product of uniform conditional weights. The grid reference form has exactly the same decomposition with the primed reference form on the right. Hence the primed two-sided comparison transfers on \emph{all} physical modes. A relative small mass change preserves the reference form by minimizing the within-cell squared deviations and bounding each mean change by the old local deviation divided by the square root of the lower cell mass. Comparable grids obey the comparison in Section~\ref{sub:local-1}. A global Poincaré loss on the host of side \(e^{5T}\) would invalidate this use of polynomial precision.

\subsubsection{Order of choices and conclusion}\label{inw:17.3.5}

Fix the scaled diameter, rank, scaled norm powers and the requested final moment orders first. The powers for \eqref{eq:G44}, \eqref{eq:G50} depend only on the scaled data, the lower scaled absorption and the uniform logarithmic point estimate. They do not require the comparison square or \(h'\) to have any particular polynomial exponent. Select the needed polynomial accuracies backwards through \eqref{eq:G51}--\eqref{eq:G55} and \eqref{eq:G43}. Choose \(b\) large for \eqref{eq:G45}, \eqref{eq:G48} and the short strip, then \(D_2\) large against the polynomial packing loss at \(\delta\), then \(B\) for \eqref{eq:G46}, the count mismatches and the free center. Fixed primed thresholds in \eqref{eq:gap}--\eqref{eq:regular} may be taken after these powers. The issue of choosing sufficiently high orders before fixing the mesh is addressed below.

There is also a way to avoid any order dependence of this restriction. If the high orders in the primed construction are selected only after \(B\), retain a single additional fixed order \(m_*=120\) and the prescribed finite list of \emph{low} moments first. For arbitrary higher orders, the comparison \eqref{eq:G54} alone would cost a power depending on the order. Instead in \eqref{eq:G44} use the primed cell decay to improve the error as follows. Section~\ref{sub:warm-lift-4} supplies this variant.

The analytic lift through \eqref{eq:G56} is complete for any fixed order chosen before \(b,B\). With the original cell geometry the tile charges are the same random variables on the two grids. Nearest-neighbor tile distances and polynomial covers in the count of Section~\ref{sub:common-path-7} are unchanged up to fixed factors. For the component rule one may use the actual lifted supports inside the enlarged physical tiles. This gives the separation on the native lattice required for the later returns. The geometry changes by \(O(h')\) at a tile boundary, which does not change any of the upper bounds in the spanning-tree count. All probability bounds on primed costs are unconditional on the comparison. Intersect comparison success with the budget and the primed tests only after each has been estimated.

\subsection{Choosing the high orders after the mesh exponent}\label{inw:17.4}\label{sub:warm-lift-4}

Here is the version avoiding a circular choice even if the low terminal constants of the polynomial warm argument depend on \(B\). The powers \(b,B\) can be fixed \emph{before} any new high-order requests. For each fixed required order use higher primed rows as needed. The required lower bound on \(u\) can depend on these orders and on the fixed primed thresholds.

Use Section~\ref{sub:warm-lift-2} also with the fixed scaled unit height replaced by \(H=u^{D_0}\) with a sufficiently large absolute \(D_0\). For this calculation redefine \(F,F'\) using \(-i_{\rm c}H\) and \(V,V'\) using \(+i_{\rm c}H\). All statements in Section~\ref{sub:warm-lift-2} hold with changed fixed polynomial powers. Here are the checks.

\par\smallskip\noindent\(\bullet\)\enspace Choose \(D_0\) greater than the power on the lower-order coefficient in \eqref{eq:G29} from the rough Gaussian bound used in the first step of Section~\ref{sub:warm-lift-2}. That coefficient is independent of height. If \(X_1=\|f\|_{H^1}\) and \(Y_1\) is the \(H^{-1}\) norm of its image by the scaled pencil, then \(H\|f\|_2^2\le X_1Y_1\). Hence \(X_1^2\le C X_1Y_1\) with absolute \(C\) by \eqref{eq:G29}. The exponential conjugation now works with a fixed small positive slope \(q_0\). Thus both unmodified kernels decay as \(u^{C_0} e^{-q_0 r}\). In \eqref{eq:G30} the extra scalar in the resolvent identity costs only a fixed polynomial. Nothing else in the moment or form estimates \eqref{eq:G45}, \eqref{eq:G48} uses an upper bound of one on this scalar.
\par\smallskip\noindent\(\bullet\)\enspace In \eqref{eq:G46} split at a frequency \(R_*\gg\sqrt H\). The high annuli obey the same derivative bounds. On the low band the denominators are bounded below by one and choosing \(B\) large still gives the required difference. For the diagonal divide at radius \(C h\sqrt H\) in the unscaled momentum. The inner error is \(O(h^2H)\) and the outer change is \(O(h^2H(1+|\log h|))\) since \(|\omega+h^2(i_{\rm c}H-a_*)|\gtrsim|\theta|^2+h^2 H\). The same leading logarithmic difference holds. The free comparison for \(m_0\) uses its original small height without this change.

Put \(w_j(x,y)=(1+\rho_{xy})^j\). The weights are submultiplicative. Write \(|A|_{j,\max}=\sup w_j|A_{xy}|\) and \(|A|_{j,1}=\sup_y\sum_x w_j(x,y)|A_{xy}|\). On the primed grid use the analogous scaled distance. A change from \(a(x)\) to \(x\) costs at most a fixed order-dependent factor. In the following estimates the notation \(C_j u^{C_2}\) means that the exponent \(C_2\) is independent of \(j\), whereas \(C_j\) may depend on all fixed incoming estimates at the orders used. We assume the incoming \(J_0,J_{2k'}\) for sufficiently large fixed \(k'\) relative to \(j\).

First,
\begin{equation}
|P G' P^t|_{j,\max}\le C_j u^{C_2}.\label{eq:G57}
\end{equation}
For each primed column the \(L^2((h')^2\#)\) norm weighted by \(w_j\) is at most \(C_j u^{C_2}\), by the fourth row and Cauchy--Schwarz on annuli, since \(h'\ell'\asymp u^{31}\) and \(y'\asymp1\). For example \(k'\ge j+3\) suffices, with another two orders if summing in \(L^1\). In \(G'=F'-F'V'G'\) take absolute values. On rows \(z\) in any scaled unit square \(I\) the column sums \(m_b=\sum_{z\in I}|V'_{zb}|\) satisfy \(\sum_b m_b^2\le (h')^2 u^{C_2}\). For a block use \(\#I\) in sites times its squared Hilbert--Schmidt norm, then sum over the polynomially many incident blocks and layers. The marked diagonal contributes at most \(C_*(h')^2\) by \eqref{eq:localdiag}, and the scalar term at most \((h')^2u^{C_2}\). The weights across \(V'\) cost \(C_j\) since its range is \(O(\ell')\). Cauchy--Schwarz against the preceding column norm pays the sum against \(m_b\). Sum the \(I\)'s by the fixed exponential rate for \(F'\). This proves \eqref{eq:G57}. No site-count bound with exponent \(B\) was used.

Write \(\bar G=P G'P^t\) and
\[
D=(F-PF'P^t)(I-V\bar G)+PF'(V'-P^t V P)G'P^t .
\]
For each fixed \(j\) and any prescribed fixed accuracy exponent \(D_9\), the following hold with \(b,B\) chosen independently of \(j\).
\begin{equation}
\fit{
\begin{aligned}
 |D|_{j+4,\max}&\le C_j u^{C_2},\\
 \sup_{r>10\delta^{1/8}} w_{j+4}(x,y)|D_{xy}|&\le C_j u^{-D_9},\\
 |VD|_{j,1}&\le C_j u^{-D_9} .
 \end{aligned}
}\label{eq:G58}
\end{equation}
For the first two estimates, use \eqref{eq:G57} through order \(j+8\), submultiplicativity and the proof of \eqref{eq:G51}. The free comparison error outside the strip is bounded by \(u^{-D_{10}} C_j e^{-q_0 r/2}\) after multiplying by the weight, by interpolation with the two fixed exponential bounds and higher starting accuracy. Hence the sum on scaled unit squares retains a polynomial with exponent independent of order. On the strip the factors of \(V\) paid by \eqref{eq:G50} give the same power of \(\delta\) as before. For the last estimate sum \eqref{eq:G50} against \(|D_{zy}|\) on \(z\) in the strip about \(y\). Outside it sum on scaled unit squares, retaining \((1+\rho)^{-4}\). This costs \(O((h\ell)^2)=O(u^{62})\) times a fixed polynomial. We use the first two inequalities with greater accuracy before deducing the third.

Now \eqref{eq:G51} is equivalent to
\[
G^0-\bar G=(D-\bar G V D)(I+VD)^{-1}.
\]
The last estimate in \eqref{eq:G58} allows weighted absolute column summation of the inverse series. Since \(|MN|_{j,\max}\le |M|_{j,\max}|N|_{j,1}\), the full weighted maximum of \(G^0-\bar G-D\) is at most \(C_j u^{-D_{11}}\) for any fixed requested \(D_{11}\) by increasing \(D_9\). In particular the error off the strip is small in this maximum norm, while the unweighted diagonal and imaginary comparison still follow from Section~\ref{sub:warm-lift-3}. The final field adjustment changes the weighted maximum negligibly. Indeed for \(Z=\beta_w[\nu-\nu^0]\), the bound \(|ZG^0|_{j,1}\le C_j u^{C_2}\|\nu-\nu^0\|_\infty\) follows from the preceding estimate through order \(j+4\) and scaled summation of \((1+\rho)^{-4}\). Use \(G=G^0(I-ZG^0)^{-1}\). Thus \eqref{eq:G54} follows by summing four extra powers, with polynomial losses independent of the desired order. Once a sufficiently large fixed accuracy is chosen for the low comparisons, the high ones use only the same powers and larger fixed thresholds. This proves the asserted order of choices.
\section{Continuation on the physical lattice}\label{inw:18}\label{sec:native-legs}
\subsection{A deterministic set of labels}\label{inw:18.1}\label{sub:native-legs-1}

Use the upper clock \(T=32P,\ P=u^{.9}\). We apply
Proposition~\ref{pr:continuation} with \(p=T\). The number of
incoming diffusion cells is at most \(C e^{10T}\), since
\(h\ell_s=u\sqrt{1-e^{-T}}e^{s/2}\). In the present section
\(r\) denotes an entrance time, \(R(x,y)=h\,d_{\rm g}(x,y)\),
and \(R_s=[\sqrt{\beta_s y(s)}]\).

Suppose \(s_w\le r<t\le T,\ r=o(T)\) with deterministic endpoints. Suppose on a reached history through \(r\) the input at \(r\) has \eqref{eq:gap}, \eqref{eq:regular} and \(\log(2+\max_x(|\nu_x|+1/y_x))\le C r\). Use \(H_s=H_s^0-T_*\) through this leg, where \(T_*\) is any retained sum of the warm real symmetric blocks, fixed at \(r\), as in \eqref{eq:G42} with \(q'=0\). This also covers the original signed blocks of \eqref{eq:W2} when no mesh transfer is needed. In particular the following hold at every such leg.
\begin{equation}
\fit{
\begin{aligned}
 h^{-2}\|T_*\|&\le u^{C_0},\\
 \sum_{x\in B,y}|(T_*)_{xy}|&\le u^{C_0}(\operatorname{radius}B+h)
                          \qquad (\operatorname{radius}B\le1),\\
 \sum_{x,y}|(T_*)_{xy}|&\le e^{C_0T}.
 \end{aligned}
}\label{eq:G59}
\end{equation}
Use \eqref{eq:G50} of Section~\ref{sec:warm-lift} and sum over unit patches for the last line. Each layer consists of disjoint blocks of polynomial scaled range and scaled norm, so the conjugation test in Section~\ref{sub:warm-lift-3} applies to every subsum. It is enough to have these bounds on the reached history. The real future increments have their original independent Gaussian law.

We also allow the final leg \(r=i,\ t=T\), using
the real perturbation of Section~\ref{sub:restart-5} in place
of \(-T_*\), with one fixed \(z\) and no outstanding signed blocks.
For any fixed \(a>0\) and either choice, except for a joint failure of size \(e^{-aT}\), this leg has \eqref{eq:gap}--\eqref{eq:regular} with fixed outgoing constants and for all \(r\le S_1\le t\)
\begin{equation}
\fit{
\begin{gathered}
\log\big(2+\max_{r\le s\le S_1,x,y}(|G_s(x,y)|+1/y_x(s))\big)
 \\ \le C_*\left(1+r+\log u+\sqrt{(1+S_1-r)T/u}+(1+S_1-r)/\sqrt u\right).
\end{gathered}
}\label{eq:G60}
\end{equation}

To verify the entrance cap on the signed intervals we use
\begin{equation}
 |G_r(x,y)|\le e^{Cr}\exp(-e^{-Cr}R(x,y)).\label{eq:G61}
\end{equation}
Indeed the proof of \eqref{eq:G40} applies with lower scaled
absorption at least \(e^{-Cr}\). The first line of \eqref{eq:G59}
bounds the scaled operator cost of the blocks. For a weight of
scaled logarithmic slope \(q\), subtract its logarithm at a point
of each block before conjugating that block. The change costs
\(q u^{O(1)}\) for \(q\) smaller than the reciprocal of the maximal
scaled diameter, by disjointness within each layer. Choose \(q=e^{-C'r}\)
with \(C'\) large. This uses only the rough event through \(r\).
For the marked input use Section~\ref{sub:restart-5} directly.

\paragraph{Row comparison.}
Take \(\delta=e^{-BT}\), independently of the polynomial scales of
Section~\ref{sec:warm-lift}, with \(B\) large after all fixed orders.
If \(h>\delta^2\), use all sites. Otherwise partition each circle
into the nearest integer to \(hL/\delta\) intervals of almost equal
length. Use one deterministic representative \(o(x)\) per cell.
Both choices give at most \(e^{O_B(T)}\) labels. Only the second
case requires a comparison. We work through the full physical stop
of Proposition~\ref{pr:continuation}, with entry and reciprocal
caps \(e^T\). In estimates \(e^{CT}\) below, \(C\) is independent
of \(B\).

At a reached time let \(G^0=(H_s^0-E-\ii h^2)^{-1}\).
The physical equation reads \(G=G^0-G^0 W G\), where
\[
 W=\ii h^2 I-\beta_s[\nu]+
 \begin{cases}
 -T_* &\text{before the marks},\\
 [\Delta]+zD &\text{after installation}.
 \end{cases}
\]
The sum of absolute entries of \(W\) is at most \(e^{CT}\).
On rows in a scaled ball of radius \(R'\le1\) this sum, excluding
\(zD\), is at most \(e^{CT}(R'+h)\). Use \eqref{eq:G59},
Cauchy--Schwarz with the tile second norm and the bound
\(\beta_s/h^2\lesssim1/u\). The event \(\mathcal H\) we use is the
native, time-uniform event of \eqref{eq:G28}--\eqref{eq:G30}
through the end of the interval, without the grouped field.

For any fixed precision \(A\), increasing \(B\) gives numbers \(a_x\)
independent of the column, equal to one before the marks, such that
\begin{equation}\label{eq:G34}
\fit{
 |a_x-1|\le u^C e^{-7P/8},\qquad
 G(x,y)=a_x G(o(x),y)+O(e^{-AT})\quad (R(x,y)>10\delta^{1/8}).
}
\end{equation}
To see this, subtract rows \(x,x'\) with \(R(x,x')\le3\sqrt\delta\).
Outside a ball of radius \(4\delta^{1/4}\) about \(x\), the free
first difference and \eqref{eq:G30} bound the change in \(G^0\)
by \(u^C\delta^{1/4}\). Inside, use the row mass estimate and
the polynomial bound on \(G^0\), except at the one possible point \(b\).
For a distant column this gives
\begin{equation}\label{eq:G36}
\fit{
 G(x,y)-G(x',y)
 =-zD_{bb}(G^0(x,b)-G^0(x',b))G(b,y)+O(e^{CT}\delta^{1/4})
}
\end{equation}
with zero point term when absent. A point at distance greater
than \(2\sqrt\delta\) from \(x\) costs \(e^{CT}\sqrt\delta\)
for \(x'=o(x)\) by the actual row separation \(O(\delta)\).
For a closer point compare both rows to the row of \(b\).
The ratio of the two coefficients of \(G(b,y)\), each
\(1+O(u^C e^{-7P/8})\), gives \(a_x\).
For an arbitrary column retain the unsummed difference
\(G^0(x,y)-G^0(x',y)\) at cost \(u^C\).
Applying the comparison at both ends by symmetry gives
\(M_{\rm all}\le M_O+O(u^C)+O(u^C e^{-7P/8})M_{\rm all}\).

The two identities
\[
 y_x=\beta_s\sum_y y_y|G_{xy}|^2,\qquad
 J_{j,x}=\frac{u\beta_s}{y_x^2}\sum_y\rho_{xy}^{2j}|G_{xy}|^4
\]
now give \eqref{eq:labels}. Indeed the omitted strip has scaled
area \(O(\delta^{1/4})\), so its contribution is at most
\(e^{CT}\delta^{1/4}\) even at order zero. Outside, the two
distances agree to relative error \(O(\delta^{7/8})\). Since
\(u\beta_s/h^2\lesssim1\), summing the additive error over the
scaled area loses at most \(e^{CT}\) at each fixed order.
Thus \(y_x=|a_x|^2y_{o(x)}+O(e^{-A'T})\) with arbitrary fixed
\(A'\) after increasing \(A,B\). The factor \(|a_x|^4\) then
cancels in \(J_{j,x}\). For the logarithm of \(y\) the remaining
error \(O(u^C e^{-7P/8})\) is exponentially small.
This proves \eqref{eq:labels} with \(b_*=O(\log u)\).

Apply Proposition~\ref{pr:continuation} and integrate
\(\Prob(\mathcal H\cap\{\text{failure}\}\mid\mathcal F_r)\)
over the reached histories. The later part of the rough event does
not enter the conditioning. Add the unconditional cost \(e^{-D_0u}\) of \(\mathcal H^c\).
Since \(\log u=o(T)\), \(T/u\to0\), and \(r=o(T)\), this gives
\eqref{eq:G60} and both entrance estimates with any prescribed
joint failure \(e^{-aT}\). The scalar prefix calculation also
gives \(\sup|\log(y_s/y_{s_w})|=O_*(\sqrt{T\log u/u}+\log u/\sqrt u)=o(1)\)
for the first \(20\log u\) after \(s_w\), so \(y_s/\Im m_0=1+o(1)\)
there. When \(r/t\to0\) and \(t/\log u\to\infty\), \eqref{eq:G60}
gives the \(e^{o(t)}\) cap at a return.

\subsection{Restricted sources on the original path}\label{inw:18.2}\label{sub:native-legs-2}

We use restricted sources only before marking. The regularizer
depends on the physical starting time of the interval.

Fix a family of at most \(e^{O(T)}\) real subspaces \(\mathcal U\) of dimension \(o(u)\) measurable at \(r\). Use complex coefficients. The allowed maps and norms are
\[
\nfit{
D_x(w,a)=w+a e_x,\quad n(w,a)=\|w\|_{\ell^1}+|a|,\quad w\in\mathcal U_\mathbb C,
 \qquad D_{xz}(a,b)=a e_x+b e_z,\quad n=|a|+|b|.
}
\]
Set \(B_s(\xi)=\langle D\xi,(\Im G_s)D\xi\rangle+\kappa_s n(\xi)^2\) and
\(\kappa_s=e^{C_\kappa(1+r)}e^{-(s-r)/100}\). With \(\partial=[[w_s],\cdot],\ w_s=\varphi/\ell_s\) for each real chord of Section~\ref{sub:sources-1}, and either orientation of \(G\), the conclusions are
\begin{equation}
\fit{
\begin{aligned}
 \|R_s\partial^jG_sD\xi\|_2+\|R_s\partial^jG_sD\xi\|_{4,c}
                &\le C_j\sqrt{B_s(\xi)} && (0\le j\le m),\\
 |(D\eta)^*\partial^jG_sD\xi|&\le C_j\sqrt{B_s(\eta)B_s(\xi)}
                                                    &&(1\le j\le m).
 \end{aligned}
}\label{eq:G62}
\end{equation}
\subsubsection{Application of the restricted source estimate}\label{inw:18.2.1}

Apply Proposition~\ref{pr:sources} with \(k>2m+200\) to the four
real chords, using only the \(e^{O_B(T)}\) representatives and
pairs. The coefficient dimensions are \(o(u)\), the maps satisfy
the first-norm bound and \eqref{eq:G61} supplies the initial
slack as in Section~\ref{sub:sources-3}. The conditional failure
before the ordinary stops is at most \(e^{-c_*u+o(u)}\).
The regularizer is unchanged and the leading constants through
order \(j\) use \(J_{2j+2}\) in addition to the fixed low data. The next argument extends these bounds to all physical labels with fixed slack.

\subsubsection{Extending the labels}\label{inw:18.2.2}

On the event in Section~\ref{sub:native-legs-1}, for \(x\) and its representative \(o\), \eqref{eq:G34} with \(a_x=1\) gives
\[
|G_s(y,x)-G_s(y,o)|\le e^{-A T}
       \quad(R(x,y)>10\delta^{1/8}).
\]
Here \(\delta=e^{-BT}\) is the label spacing just chosen. On the strip all entries are \(\le e^{C T}\) by \eqref{eq:G60}. The strip has scaled area \(O(\delta^{1/4})\). Summing with the weights \(\beta_s y\) and \(u\beta_s\) gives errors \(e^{-A'T}\) in both output norms for \(R_s G_s(e_x-e_o)\), for any prescribed fixed \(A'\). Apply Ward to obtain the same small cost for \(e_x-e_o\) in the \(\Im G_s\) seminorm. For the commuted outputs use bounded powers of the coordinate differences, costing \(e^{C_m T}\) globally. The change of a coordinate between \(x,o\) is \(O(\delta)\) in scaled units. For the positive-order maximum norm the near strip has at least one small coordinate difference \(O(\delta^{1/8})\), so the error is again \(e^{-A'T}\). This also handles both arguments of a bilinear test. There is no claim of a small change in the uncommuted real maximum at the pole.

Thus changing either singleton in \(D\) costs at most \(e^{-A'T} n(\xi)\) in the metric seminorm and outputs, and \(e^{-A'T}n(\xi)n(\eta)\) in positive-order pairings. Since \(\sqrt{B_s}\ge e^{-T/200}n\), the bounds transfer on all coefficient directions simultaneously. On the mesh with all sites selected all sites were already included. This proves \eqref{eq:G62}. At a return with \(r/t\to0\), \(\kappa_t\le e^{-t/200}\), and \eqref{eq:G60}, \eqref{eq:G62} give bounds \(e^{o(t)}\) on all site responses through order \(m\), including order zero by \eqref{eq:G60}.
\section{An entrance on a common probability space}\label{inw:19}\label{sec:common-path}
\subsection{Claim, inputs and order of choices}\label{inw:19.1}\label{sub:common-path-1}

\begin{proposition}[A common entrance followed by a marked real interval]\label{pr:common}
Let
\[
\nfit{
\begin{gathered}
E=4-d,\quad 0\le d\le d_0,\quad M=\lambda^{-2},\quad
 u=Md+\log M/(4\pi),\quad h^2=u/M,\\ P=u^{.9},\quad T=32P,
 \quad hL\sim e^{5T},\quad i=T/\log u.
\end{gathered}
}
\]
Use the native real operator \(H_s^0=A+[W(\gamma-\beta_s)]\), \(\gamma=1/(M(1-e^{-T}))\), \(\beta_s=\gamma e^{-s}\). At \(s=i\) allow adapted real \(\Delta\) and point strengths \(D\) as in Section~\ref{sec:restart}, using extra coins independent of future native increments. For each deterministic real \(z\) with \(|z|\le e^{P/8}\) set \(H_s^z=H_s^0+[\Delta]+zD\) on \([i,T]\).

There is an event \(F_i\) in the enlarged history through \(i\) on which the \emph{unmodified native} root has \eqref{eq:gap}, \eqref{eq:regular} at \(i\) with as high a prescribed fixed order as needed and
\(\max_{xy}(|G_i(x,y)|+1/y_x(i))\le e^{o(i)}\). For each such \(z\) the real branch at the perturbed matrix exists from \(i\) through \(T\) with \eqref{eq:gap}--\eqref{eq:regular} and logarithmic entry bound \(o(T)\) except on a joint error satisfying
\begin{equation}
\Pr(F_i^c)+
  \Pr(F_i\ \text{and a failure of this real continuation for }z)
     \le e^{-64T}.\label{eq:G95}
\end{equation}
Cell sides are comparable to \(\sqrt{u/\beta_s}\) in original lattice steps, also in the two-sided form comparison. The first event is common to the real parameters. The second probability is for each fixed parameter. We do not use a conditional success probability on every possible native past for the Gaussian coupling.

\end{proposition}
We choose the following schedule. Use \(t_1=u^{.00016}\) and \(j=T u^{-.00004}\), interpolate \(\log_u t\) between them in \(\lceil(\log_u j-.00016)/.00002\rceil\) steps and round upwards to full units from \(s_1=80\log u\). There are at most 50000 returns. The successive ratios lie in \([u^{.00001},2u^{.00002}]\) for large \(u\), and \(s_1=o(t_1),\ j=o(i)\). Each leg begins at a deterministic \(r\) with \(r/t\to0\) for its endpoint \(t\). This applies also to \(j\to i\).

The scaled norm, rank and range of the signed corrections are bounded by fixed powers of \(u\) by \eqref{eq:W2}. Thus choose the warm comparison mesh exponent \(B\) of \eqref{eq:G41} first using \eqref{eq:G57}--\eqref{eq:G58}. For the polynomial work the mesh inverse is at most \(2u^{2B}\). Choose the side power \(B_0\) next as in Section~\ref{sub:common-path-3} below. The low output constants can be propagated forwards before requesting high orders. With \(R\) returns remaining carry the auxiliary even moments \(60\le l\le120+4R\) as low data in Proposition~\ref{pr:continuation}. In Section~\ref{sub:common-path-6} below an outgoing \(J_{2l}\) uses source constants through \(l\), hence incoming scalar moments through \(2l+2\) by Proposition~\ref{pr:sources}. Additional high estimates affect only errors going to zero in those lower tests. The factor in the outgoing mass and form bounds can be taken fixed, since the perturbation is vanishing. This permits the finite low-data recursion for the outgoing constants. Next go backwards from a sufficiently large final order, asking for \(n\ge4k+500\) and the minimum order in Proposition~\ref{pr:continuation} on a leg before a return to order \(k\), with source order \(m=k+10\). This is more than \(2m+200\). Take a common
\[
b=1/200,\qquad 0<\theta<\min(b/200,1/(1000(m+5))),\qquad
       0<\eta<\theta/10^5
\]
over these finitely many requests. The warm high moments can be imposed after the mesh exponent by Section~\ref{sub:warm-lift-4}. Set the fixed thresholds forwards. Choose any needed small empirical tolerances afterwards. The label spacings in Section~\ref{sub:native-legs-1} can be chosen last. Enlarging the finite failure powers and taking the maximum over the bounded list of schedule lengths costs no asymptotic power.

\subsection{Shared endpoint assignment}\label{inw:19.2}\label{sub:common-path-2}

Work on the polynomial lattice of \eqref{eq:G41} with its exact marginal, either the original lattice or the primed one. In Section~\ref{sub:common-path-2}--\ref{sub:common-path-3} suppress primes and use physical units on that lattice. Cover the host at each scheduled time \(t\) by a fixed grid of charts of scaled radius comparable to \(t\), with each center within \(t/50\) of the points it covers. On the physical lattice fix a common partition with sides comparable to \(e^{-\theta t/32}\), or singletons on a coarser mesh. Use only the candidate sets of Section~\ref{sub:propagate-6}, formed by rounding the disks of the deterministic net outwards to unions of cells, or taking single sites in the case \(100h>c_1/t\). Thus a chart has \(O_*(t^4)\) candidates even when it has exponentially many cells. Put the uniform probability on each candidate and include all lists of these columns satisfying the radial separation condition. Their length \(k_1\asymp_*t\) is at most \(u^{.98}\) for large \(u\).

On the primed lattice replace each physical column \(b\) by the column with entries \(\sum_{x:\,a(x)=a} b_x\), using the assignment preceding \eqref{eq:G42}. This moves each point by \(O(h')\) and preserves the free Gram lower bound as explained in Section~\ref{sub:warm-lift-3}. The list of tests is therefore fixed before any fields are sampled.

Partition the polynomial host into tiles of sides \(N,N+1\), with \(hN\sim u^{B_0}\) as in Section~\ref{sub:warm-1}. For each tile use one periodic primary of side \(6N\) containing the \(3\) by \(3\) shared window and private padding. At each stage take identical subdivisions of each shared tile into cells of sides comparable to the current diffusion length. Subdivide the private remainder with comparable lengths, splitting the primary at the window edges as needed. For a given primary include all lists with centers in or within \(O(t)\) of its core tile. Their number at each length is at most \(\exp(C_* k_1\log u)\). Assignments of chart centers to tiles may be fixed before any fields are observed.

By Proposition~\ref{pr:warm} the \emph{combined} event on a primary has fresh failure probability \(\le u^{-D_*}\) for any requested power. For its list part take the orthogonal deletions of \eqref{eq:G11} as well as the Gram deletions. The bracket estimate \eqref{eq:G12} before \(i_*\) and the sphere estimate \eqref{eq:L5} thereafter give exponent \(k_1u^{a'}\) for some fixed \(a'>0\), paying the full list count. Neither the order of the other tests nor any future choice of displacement enters this conjunction. All primary tests are performed before computing the common spectral correction. The primary estimates after the correction hold for every admissible displacement. Clipping at \(\mathcal A_I>u^2\) is part of the rule even on histories later discarded.

At a fresh stage the target is the unmodified Gaussian increment. On the primed mesh realize its full native past first by the common sums and independent complements and bridges of \eqref{eq:G41}--\eqref{eq:G42}. In computing probabilities of assignment use its unconditioned product law, revealing the fresh standardized increments chronologically. Equivalently generate this path in chronological order for the marginal calculation, then take the joint law with the physical path from the specified coupling. Conditioning on the physical warm endpoint in that calculation would be incorrect.

We use the sequential assignment at the end of \cite[\S~27.3]{bulk}.
The conditional moment and the rescaling of the residual below
correspond respectively to \cite[(27.9) and (27.10)]{bulk}. For each stage use the shared standardized endpoint vectors in deterministic tile order, then the shared independent Brownian bridges in tile order, then one private group per primary. A test sees at most 19 independent fresh groups, and each group belongs to at most nine tests. At the \(l\)-th group seen by an incident test require its failure probability integrated over its remaining independent groups to be at most \(e^{-H/2^l}\), where \(H=C_H\log u\) and \(D_*\log u\ge H\). Given the preceding accepted values the unacceptable set has Gaussian measure \(\le9 e^{-H/2^{19}}\), by Markov and the induction threshold. The set is determined before revealing the target group. Keep an acceptable target. On rejection use independent retries in the acceptable set. For a shared endpoint restrict to the smallest positive integer radius from the target with positive acceptable probability. Existence almost surely and Borel choices follow by integrating the bounded indicator of each section against the independent remaining distributions and then using a countable retry sequence. At the last inspected group a failure indicator less than one vanishes. The finitely many primaries for fixed \(u\) therefore all have successful tests almost surely.

For a shared endpoint let \(b'\) be the squared distance from the target to the accepted standardized endpoint. If \(\mathcal A\) is the support of the Gaussian measure restricted to the acceptable set then \(b'\le(1+\operatorname{dist}(X,\mathcal A))^2\). Its conditional exponential moment at some absolute \(2a_1>0\) is bounded since \(\mathcal A\) has measure at least \(1/2\). For instance the distance is 1-Lipschitz and has median zero, so Gaussian isoperimetry~\cite{ST,Borell} gives a dimension-free tail. For the corresponding exponential moment see~\cite[(17.1)]{bulk}. Thus
\[
\nfit{
\mathbb E(e^{a_1 b'}\mathbf1_{\{b'>0\}}\mid\text{past})
       \lesssim e^{-H/2^{20}},\qquad
 \mathbb E(e^{a_1 b'}\mid\text{past})\le1+C e^{-H/2^{20}} .
}
\]
Write \(B_A\) for the sum on a given tile over stages. Choose one witness stage with positive distance on each specified tile, condition backwards over the ordered endpoints, and sum the \((C_*\log u)^{|S|}\) witness choices. For any prescribed fixed \(D_1\), increasing \(C_H\) yields
\begin{equation}
\fit{
\mathbb E\!\left[e^{a_1 B(S)}\mathbf1_{\{B_A>0\ \forall A\in S\}}\right]
         \le u^{-D_1|S|},\qquad B(S)=\sum_{A\in S}B_A
}\label{eq:G96}
\end{equation}
for every deterministic set \(S\). We need no independence of accepted proposals. Importantly there is one charge per physical tile and stage. The maximum \(B_A\) is at most \(C_aT\) outside \(e^{-aT}\) by a union over at most \(e^{12T}\) tiles, for any prescribed \(a\). On this event each cell displacement satisfies \(\mathcal A_I\le C_a u^{10^{-10}}T\) or \(C_{*,a}T\) on the later stages, so \eqref{eq:W2} applies and clipping never occurs.

On a shared cell sum the incoming metrics over all its incident primaries. With \(a_I\) the target minus the accepted endpoint increment use the \emph{same} \(E_I=[a_I]-T_I\) on each of them. Private changes are zero. Thus at \(s_w\) each shared window contains exactly the unmodified target with its one signed sum subtracted on every shared tile, including the signs of the nondiagonal pieces. The primary roots can differ at first, because private exterior data differ. This is the sole overlap question.

\subsection{From primary windows to the physical warm host}\label{inw:19.3}\label{sub:common-path-3}
After fixing \(B\) we can use ordinary lattice estimates for this patching. Set \(Z=u^{4B+200}\), increasing the exponent if necessary. Uniformly on the tile budget, \(\beta_w^{-1},\ell_w^2\), all off-diagonal ranges and sums of absolute off-diagonal rows are at most \(Z\). Indeed a block on one stage has at most \(C\ell_w^2\) sites and norm \(\le C\beta_s u^{24}\). Sum the resulting row bounds over the \(O(\log u)\) stages. The exponent is independent of \(B_0\). Real diagonals commute with all conjugations. Use \(B_0\) so large that \(N\gg Z^{50}u^5\).
Apply the interior and spatial comparisons in
\cite[\S~17.2, proof of Lemma~13, (17.4)--(17.7)]{bulk}
on this lattice with the indicated \(Z,N\) and actual \(\beta_w\).
On every overlap of whole tiles the only mismatch in the partial
identification is a crossing hopping bond. Primary roots are
\(o(1)\) from the same center, have imaginary parts comparable
to one and satisfy \(\|Q\|=o(1)\). Thus \cite[(17.4)--(17.6)]{bulk} apply
with slopes \(Z^{-8},Z^{-34}\) for the inverse and the mixed
linearization. At depth \(5 Z^{40}\) the roots agree within
\(e^{-u^3}\), since the smaller exponent over distance \(Z^{40}\)
is \(Z^6\). Patch the central tiles. The compression average on
squares of side \(\lfloor N/10\rfloor\) costs \(O(Z^{28}/N)\)
in Schur error, so the patched analytic norm is \(o(1)\).
The residual and contraction errors absorb the \(e^{O(T)}\)
volume factor. This gives the measurable positive root and
row comparisons through distance \(N/4\), with error below
\(e^{-u^2/2}\). Beyond \(N/8\) the same truncation works for
columns, mixed blocks in both orientations and additional widths,
since for additional widths the difference
of the potentials is \(O(\omega\beta_w\|\delta\nu\|_\infty)\)
between two inverses of norm \(O(1/(\omega\beta_w))\). In counting
coordinates the mixed matrix is \(\sqrt{u\beta_w}\,G\).

For \cite[(17.7)]{bulk} we have \(c(I)\asymp1\), quadratic ball volume,
\(J_0+J_{60}=O(1)\) and hence bounded eighth displacement.
The primary form comparison follows from \eqref{eq:W4} and
Section~\ref{sub:closure-3}. In the quantile proof of \cite[(17.7)]{bulk}
the comparison is applied to the bounded clipped function
before restoring the quantile separation. Thus the local error
is independent of that separation and the lower estimate is
relative even on the longest wavelengths. The upper estimate
uses only the eighth displacement. Finally
every requested list is inside an overlap with negligible row error. The Gram on its probability columns changes in norm by at most \(k_1 e^{-u^2/2}\). We obtain \eqref{eq:W3} on all the lists at once without a local budget condition or a comparison of two different sets of residuals.

Now apply \eqref{eq:G41}--\eqref{eq:G58} to obtain the true physical warm endpoint on the original Gaussian space. The signed sum is lifted by \(T_I=U T'_I U^t\) on each cell, so rank, tile charges and support disjointness are preserved and scaled operator norms change by at most \(1+o(1)\). The Gram comparison is on the original lists by the imaginary kernel estimate. The full physical form including fluctuations within each primed site is \eqref{eq:G56}. The comparison on the unmodified pair of fields costs \(\le e^{-aT}\) for arbitrary fixed \(a\) and is intersected unconditionally. In particular \eqref{eq:G96} and every Gaussian calculation leading to \eqref{eq:G96} use their original marginal. We have reached \(s_w\) with \(H^0_{s_w}-T_*\) and all further native Brownian increments independent of the enlarged history.

\subsection{The actual return legs and list survival}\label{inw:19.4}\label{sub:common-path-4}

Use \(B(S)\) itself from \eqref{eq:G96} for eligibility. At warm completion a tile is active if some signed residual has nonzero rank. Ignore cancellations in declaring activity. Therefore each active tile costs at least \(u^{.00018}\). At the beginning \(r\) of a leg ending at the scheduled \(t\), join the remaining tiles at scaled set distance at most \(e^{10t}\). Eligibility of a component \(S\) means \(B(S)\le U_t=t u^{.00008}\). With \(F_S\) the union of its lifted tiles and \(\Delta_S\) their signed sum,
\begin{equation}
\operatorname{rank}\Delta_S\le r_t=t u^{-.0001},\qquad
 h^{-2}\|\Delta_S\|+\|\Delta_S\|_{\infty\to1}\le u^{C_*}.\label{eq:G97}
\end{equation}
An eligible component has only polynomially many tiles, each with polynomially many pieces. Their scaled ranges are polynomial even if the component diameter is much larger. During the leg keep the sum over \emph{all} surviving tiles subtracted. At its end add back exactly the successful eligible components. These decisions are measurable at the indicated times.

On each leg use \eqref{eq:G59}--\eqref{eq:G62} with the signed real matrix. The dimensions in \eqref{eq:G62} are at most \(r_t+2=o(u)\). Include the ranges of all eligible components known at \(r\), and all indicated site sources. Use the native equations for these source tests. The ordinary real tests and the source tests use the same physical Brownian motion. Equations \eqref{eq:G60}, \eqref{eq:G61} give \(\log(2+\sup_{x,y}(|G_t(x,y)|+1/y_x(t)))=o(t)\) immediately before the return. At that time \(\kappa_t\le e^{-bt}\). The failure probability for the ordinary guards on reaching any one leg is a \emph{joint} \(e^{-aT}\) by \eqref{eq:G28}--\eqref{eq:G30}, \eqref{eq:G60} and Proposition~\ref{pr:continuation}, with the fixed \(a\) as large as needed. The sources before the ordinary stops have the further \(e^{-c_*u+o(u)}\) failure in \eqref{eq:G62}. The unit-height estimates for the native field through the deterministic end of each leg may be intersected after estimating the tests on that leg. No conditional bound for all histories on the unit-height event is needed.

Here are details of the Gram input to the failure section. We use only the physical estimates up to the ordinary stops. Write \(k_1\) for a list length and \(n_1\asymp k_1/\log(2+k_1)\). Select \(n_1\) orthonormal original coefficient directions \(D_1\) at \(s_w\) with Gram \(\ge c I\). Put \(Z=R G S_0D_1,\ Y=Z^*Z\). Through \(s_1=s_w+20\log u\) there are no returns and \(y\asymp1\) by the short-prefix estimate after \eqref{eq:G61}. Then
\[
\sum_x\frac{\|Z_{x\cdot}\|^4}{u c_x}
                 \lesssim_* k_1^2/u
\]
by column Jensen and \(J_0\). The Gram noise is \(-\Im Z^t[\xi]Z\), and its drift is bounded in both signs by \(C_*u^{-1/2}Y\) by \eqref{eq:F21} and the bound on the drift insertion. Apply the inverse rule to \(n_1^{-1}\operatorname{Tr}(I+Y)^{-1}\). The drift costs \(C_*(u^{-1/2}+k_1^2/(n_1 u))\) by the squared Hilbert--Schmidt bracket. The scalar bracket costs \(C_*k_1^2/(n_1^2 u)\) since each insertion has rank at most two over the reals before contracting its coefficient. Even integrated over \(20\log u\), the drift is \(o(1)\) since \(k_1=O(u^{.9})\). A fixed gap from one in the normalized trace persists except at probability \(\exp(-u/(1+\log u)^{C_*})\), so at least a fixed fraction of the directions have a positive constant lower bound at \(s_1\).

For a real fixed \(a=S_0 v\), put \(D_a=a^t\Im G\,a,\ B_a=\|RGa\|_{4,c}^2\). Directly,
\[
\nfit{
|\mathfrak D D_a|\lesssim_*D_a/\sqrt u,\quad
 \mathfrak D B_a\le-B_a/3+C_*D_a,\qquad
 \mathfrak qD_a+\mathfrak q B_a\lesssim_*B_a^2/u .
}
\]
Indeed \(B_a^2=\|RGa\|_{4,c}^4=u\beta\sum_x|(Ga)_x|^4\). The frozen noise has diagonal variance bounded by \(C_* c_x\sum_j D_{xj}|(RGa)_j|^2\). In the square root derivative use \(\sqrt{J_0}\) for the second norm of each \(D\) column. The drift insertion costs \(C_*\sqrt{B_a D_a/u}\). The directional bracket uses the global mixed bound and \(\|\xi(e)\|_{L^2(c)}\lesssim_*1/\sqrt u\) on a unit direction, by the covariance estimate \eqref{eq:F22}. For a nonzero source \(B_a>0\) on the stopped interval, or one may use the regularized square root there.

Through \(s_1\), \(D_a+B_a\lesssim_*k_1\) for unit \(v\). Apply variation of constants to \(B_a\) with its noise divided by \(B_a\). That primitive has maximum at most one except with error \(\exp(-c_*u/\log u)\). Thus
\[
B_a(s_1)\le C_*u^{-20/3} B_a(s_w)+
      C_*\int_{s_w}^{s_1} e^{-(s_1-v')/3}D_a(v')\,dv'.
\]
This holds up to \(o(1)\) simultaneously by use of a \(u^{-4}\)-net and the triangle inequality for the two square roots. The integrated quadratic form on original coefficients has trace \(O_*(k_1)\), by the individual probability columns. Restrict to its spectral space below \(C_* k_1/n_1\) for a sufficiently large constant. Intersection with the good Gram subspace preserves at least \(c n_1\) directions and gives \(B_a\le H D_a/2\) for \(H\) a fixed power of \(1+\log u\).

Use the retained span on every subsequent unit interval, normalizing the starting Gram to identity. Stop on this sphere at \(B_a=H\) or \(|D_a-1|=\alpha\), with \(\alpha<\min(.01,\eta/10)\). Unit-time noise primitives bounded by \(H/500,\alpha/3\) respectively on a sufficiently fine fixed net cost \(\exp(-u/(1+\log u)^{C_*})\) per test by the preceding rates. The extension by polarization for \(D_a\) and the triangle inequality for \(\sqrt{B_a}\) exclude contact. The convolution for \(B_a\) at a full unit gives \(B_a<.38H\) by \(e^{-1/3}/2+.004<.37\) and small errors. Every list still needed is within \(O(T)\) of a surviving tile. At a previous return of time \(v\) that tile was separated from every successful component by more than \(e^{10v}\). The remote estimate of Section~\ref{sub:common-path-6} below gives a change in those columns of at most \(\exp(-e^{c v})\). The normalization by the retained Gram costs at most \(e^{O(T)}\) by induction. All microscopic sums cost at most \(e^{O(u)}\). The jump therefore restores \(B_a\le H D_a/2\) and \(D_a\ge1-2\alpha\) relative to the unit start. Stop tracking a list once no surviving tile needs it. The product over units exceeds \(e^{-2\eta t}\) for large \(u\). There are at most \(\exp(O_*(T\log u))\) lists, net points and times, since \(k_1\lesssim T\) and each relevant chart family has polynomial candidate count. The stated probability costs pay this union as \(T=u^{.9}32\). We have proved on the physical path
\begin{equation}
\#\{\lambda_l(S_0^t\Im G_t S_0)\ge e^{-2\eta t}\}
                 \ge c_* t/\log(2+t)\label{eq:G98}
\end{equation}
for all required lists. Only the remote estimates of \emph{previous} returns were used.

\subsection{The physical Gaussian section and the conditional exponent}\label{inw:19.5}\label{sub:common-path-5}

For an eligible component put \(F'_S=\{x:r(x,F_S)\le10e^{3t}\}\) and \(G_S=(G_t^{-1}+\Delta_S)^{-1}\), with the old optical field. Failure means either \(\max_{x,y\in F'_S}|(G_S)_{xy}|>e^{5\theta t}\) or \(\min_{x\in F'_S}\Im(G_S)_{xx}<e^{-2\theta t}\). We claim the following simultaneous estimate. For \(q\) distinct eligible components specified at the start \(r\) of this leg,
\begin{equation}
\fit{
\Pr(\text{reached guards through }t,\ \text{all }q\text{ fail}
                 \mid\mathcal F_r)
             \le \exp(-c_* q t^2/\log(2+t)).
}\label{eq:G99}
\end{equation}
The guards include \eqref{eq:G98} and the elementary caps below. No additional error term occurs on the right side.

The gauge and Hölder estimates in Lemma~\ref{lem:annular} on the deterministic charts, including smaller interior charts throughout the enlarged sets, cost \(e^{-cu}\) per chart, paid unconditionally. The native variance factor at \(t\) is \((1-e^{-t})/(1-e^{-T})\in[1/2,2]\). There are \(e^{O(T)}\) charts by scaled packing, with \(t\le o(u)\), so the local theorem applies. The gradient bound follows from \eqref{eq:W30}. A rough form event for the native field is supplied by \eqref{eq:G28}--\eqref{eq:G29} or the ordinary lattice bound there. On the event at \(t\) the scaled absorption \(\rho=\beta_t y/h^2=e^{-t+o(t)}\) is bounded below uniformly in this notation, and the real scaled field \(-\beta_t\Re\nu/h^2\) costs \(e^{-t+o(t)}\). By the scaled form conjugation used in \eqref{eq:G61}, for \(G,G_S\) and for the inverse with any union added at this field,
\begin{equation}
|G_{\rm test}(x,y)|\le e^{C t}\exp(-e^{-5t/4}r(x,y)).\label{eq:G100}
\end{equation}
Indeed the kinetic-relative bound on the real Gaussian has lower-order coefficient \(u^{O(1)}\). The signed blocks have polynomial scaled norm and range, disjoint in each layer. At this slope the form perturbation is \(e^{-5t/4+o(t)}\), while the inverse in the scaled dual-to-first norm costs \(e^{t+o(t)}\) by the imaginary bound and real coercivity with lower-order term. Point duality costs \(O(u)\). In particular at distances \(\ge e^{3t}\) the decay pays any \(e^{O(u+T)}\) factors, including all site sums. These estimates hold also for large components, by layered disjointness.

For a failure choose a column \(v=G_S e_j,\ j\in F'_S\), witnessing the failure. Write \(M_F=\|\mathbf1_{F_S}v\|_\infty\). Prescribe a chart with center within \(t/50\) of a maximum on \(F_S\), using a union over tuples of chart choices of logarithmic cost \(O_*(q\log u)\) \emph{before} freezing the Gaussian section. The count uses the polynomial number of actual tiles in each eligible component, independently of its diameter. In each prescribed chart let \(D_S\) consist of all small cells meeting its concentric square of side \(6t\), so \(\mu(D_S)=O_*(t^2)\). These regions for different components are disjoint.

Condition through \(\theta t>r\), then freeze increments to time \(t\) off these regions and every orthogonal complement of the physical cell constants inside them, including independent bridges. The remaining increments divided by \(h^2\), called \(\Xi_S\), have independent real coefficients of variance
\[
(\beta_{\theta t}-\beta_t)/h^2\asymp u^{-1}e^{-\theta t}
\]
in the \(L^2(\mu)\)-orthonormal cell basis. In particular their cell \emph{values} have variance at most \(C u^{-1}e^{-15\theta t/16}\). The guard on all such cells \(\|\Xi\|_\infty\le e^{-7\theta t/16}\) has unconditional cost at most \(e^{O(T)}\exp(-cu e^{\theta t/16})\). This uses the physical scaled cell area, including the singleton case. All auxiliary lattice variables belong to the history at \(s_w\). The real changes \(\Delta_S\) and the component sets are fixed at \(r\).

From \(v=G(e_j-\Delta_S v)\), \eqref{eq:G97}, Ward and the pre-return cap,
\[
\|v\|_\infty\le e^{o(t)}(1+M_F),\qquad
 \|Rv\|_2\ge\sqrt{y_j}-e^{o(t)}M_F,\qquad \|Rv\|^2=\Im v_j .
\]
The large-entry failure implies \(M_F\ge e^{5\theta t-o(t)}\), and small imaginary part implies \(M_F\ge e^{-o(t)}\). Thus for \(W=v/M_F,\ \xi=M_F^{-1}e_j-\Delta_SW\) we have
\begin{equation}
G^{-1}W=\xi,\quad
 \|W\|_\infty+\|\xi\|_1+M_F^{-1}\le e^{o(t)},\qquad
 \|RW\|\le e^{-\theta t+o(t)} .\label{eq:G101}
\end{equation}
The real equation on the chosen chart after adding \(\Delta_S\) has \emph{exactly native rows}, since the other residuals are separated. Applying \(-h^{-2}\) to the real pencil produces an optional point source \(-M_F^{-1}\delta_j^h\) and a forcing of norm \(\le e^{-t+o(t)}\) on the chart. Its maximum at the selected point is one. Section~\ref{sub:propagate-6} supplies a permitted list with \(|W|\ge e^{-\eta t}\) on each set. The enlarged candidates in Section~\ref{sub:common-path-2} retain this estimate and have distance from the point source bounded below by a fixed constant, by the excluded annuli and the at-most-half-unit motion in that construction. On them the cell oscillations cost \(e^{-\theta t/256+o(t)}\) by the \(1/8\)-Hölder bound or zero on singletons.

Now work on any nonempty section of the \emph{joint event}. Fix a base realization in it, indicated by superscript \(0\), simultaneously for the tuple. For one component write \(D_1=D_S,\ B^0=R^0G^0,\ d\Xi=\Xi_S^0-\Xi_S\). Define
\[
\mathcal T a=(B^0a,(G^0a)|_{D_1}),\qquad (v_0,w)=\mathcal T\xi,\qquad
 L_f g=\sum_{x\in D_1}h^2 B^0 e_x f_x g_x .
\]
Subtract the equations at the two realizations. The result is
\[
(G^0)^{-1}W=\xi+h^2\mathbf1_{D_1}[d\Xi]W+e,\qquad
 \|(R^0)^{-1}e\|\le e^{-\theta t+o(t)} .
\]
The optical field changes divided by the product of the two local damping square roots cost \(e^{o(t)}\), applied to \(RW\). Changes on the union of the other regions cost at most \(e^{t+o(t)}M_F^{-1}e^{-3t}\) by \eqref{eq:G100}, with no factor exponential in \(q\). Applying \(G^0\), using its entry cap for the local term and Ward for \(e\), gives \(\|W-w\|_{\infty,D_1}\le e^{-7\theta t/16+o(t)}\). Applying \(B^0\) gives \(\|v_0+L_W d\Xi\|\le e^{-\theta t+o(t)}\). Replacing \(W\) by \(w\) costs \(e^{-7\theta t/8+o(t)}\), since two cap factors occur.

The next net retains the \emph{whole} range of \(\Delta_S\). With the direct sum of counting second norm and \(L^2(D_1,\mu)\) write \(\mathcal L_\Delta=\mathcal T(\operatorname{ran}_{\mathbb C}\Delta_S)\). A unit dual vector \((o,p_1)\) orthogonal to this subspace pulls back to
\[
z_1=(G^0)^*(R^0 o+h^2\mathbf1_{D_1}p_1),\qquad \Delta_S^*z_1=0 .
\]
Its sup norm is \(\le e^{o(t)}\) by Ward and the entry cap on \(D_1\). The adjoint equation after adding \(\Delta_S^*\) has native real rows on unit neighborhoods of \(F'_S\) and forcing norm \(\le e^{o(t)}\) there. Indeed \(h^{-1}\|R^0\|\le e^{o(t)}\) and \(\|\mathbf1_{D_1}p_1\|_{2,\mu}\le1\). Hence the projected map \(x\mapsto\Pi_{\mathcal L_\Delta^\perp}\mathcal T e_x\) is locally \(1/8\)-Hölder with constant \(e^{o(t)}\) by the local bound \eqref{eq:W25}, taking the supremum over the dual vectors. Mesh \(e^{-32t}\) on \(F'_S\) has logarithmic size \(O_*(t)\) and image error \(\le e^{-3t}\), by packing the polynomially many enlarged tiles. This also covers larger lattice spacings by using all sites in the set. Net \(M_F^{-1}\) to the same precision. The other projection of \(\mathcal T\xi\) lies in a ball of radius \(e^{o(t)}\) in real dimension at most \(2r_t\), so its net has log size \(O_*(t r_t)\). The base therefore specifies at most \(\exp(O_*(t+t r_t))\) candidate pairs, with accuracy \(e^{-2t}\). For the corresponding approximants the preceding inequalities give
\begin{equation}
\|W-w\|_{2,D_1}\le e^{-\theta t/3},\qquad
       \|v_0+L_w d\Xi\|\le e^{-3\theta t/4}.\label{eq:G102}
\end{equation}

For the orthogonal projection \(\Pi\) onto cell constants, the oscillation and the first estimate of \eqref{eq:G102} imply on some permitted list
\[
\nfit{
\|(1-\Pi)w\|_{2,\cup Q_l}\le e^{-\theta t/300},\qquad
 \mu(Q_l\setminus E_l)\le e^{-\theta t/3},\quad
       E_l=Q_l\cap\{|\Pi w|\ge e^{-2\eta t}\}.
}
\]
For the second estimate the projection of \(W\) differs from \(W\) by at most the cell oscillation and one applies Chebyshev to \(\Pi(w-W)\). Select any list meeting these two deterministic conditions for each fixed candidate \(w\), discarding candidates with none. Importantly the base already has \eqref{eq:G98} for \emph{all} these lists. The map \(J_1e_l=\mathbf1_{E_l}/(\mu(Q_l)\Pi w)\), zero off \(E_l\), has values in complexified cell constants and norm \(\le C_* t e^{2\eta t}\le e^{3\eta t}\). The missing mass in \(L_{\Pi w}J_1-B^0 S_0\) costs \(\sqrt{k_1}e^{o(t)}\max_l\mu(Q_l\setminus E_l)/\mu(Q_l)=o(e^{-\eta t})\). Replacing \(\Pi w\) by \(w\) costs \(\le e^{(-\theta/300+3\eta)t+o(t)}\) by Ward, Cauchy--Schwarz and the first displayed norm. Thus \(L_w\) restricted to complex cell constants has at least \(n_1\gtrsim_* t/\log(2+t)\) singular values above \(e^{-5\eta t}\) by \eqref{eq:G98}. On real inputs stack the real and imaginary outputs. The real Gram is \((L_w^*L_w+\overline{L_w^*L_w})/2\succeq L_w^*L_w/2\) in the real cell basis, as a Hermitian order statement. Thus the real image has the same number of singular values above \(e^{-5\eta t}/\sqrt2\).

Under the original unrestricted section Gaussian, the second inequality in \eqref{eq:G102}, for a fixed candidate, costs at most
\[
(C_*\sqrt u\,e^{(-\theta/4+5\eta)t})^{n_1}
               \le e^{-c_* t n_1}
\]
by the densities of the leading real singular coordinates, uniformly in the center. Although the base and the candidate list may use information about the entire tuple, they are now fixed for this containment of sets. One discards the other restrictions, takes a union over these deterministic candidate tuples and multiplies probabilities on the disjoint physical Gaussian regions. The selection of a base does not need to be measurable across sections since the resulting upper bound is uniform on each one. The logarithmic cost per component \(O_*(t+t r_t+\log u)=o(t^2/\log(2+t))\) includes the chart choices. Integration over the frozen variables proves \eqref{eq:G99}. This proves the conditional exponent even when the probability of failure of a separate comparison guard is much larger than the right side of \eqref{eq:G99}.

\subsection{Simultaneous restoration at the physical diffusion length}\label{inw:19.6}\label{sub:common-path-6}

We prove the restart estimates with the lifted blocks. For one successful component let \(\Delta=\Delta_S,\ G^b=G_S,\ y_x^b=\Im G^b_{xx}\), using \(b\) as superscript to indicate the frozen field. Everywhere \(|G^b_{xy}|\le2e^{5\theta t},\ y_x^b\ge e^{-2\theta t}/2\), by success inside \(F'_S\) and the inverse identity and \eqref{eq:G100} on its complement. Put \(S_b=\Delta-\Delta G^b\Delta\). Then \(G^b=G-G S_bG\), \(\|S_b\|_{\infty\to1}\le e^{5\theta t+o(t)}\), and \(\Im S_b=-S_b^*\Im G\, S_b\) by the optical relation at the frozen field. Let \(d_1=\operatorname{rank}\Delta\le r_t\). Take a real basis \(W\) of its range with column first norms one and dual matrix \(L_1\) with row sup norms one. Such a basis follows by maximizing the absolute determinant on the first-norm unit ball in the range and extending the norm-one coordinate functionals. If \(d_1=0\) the change vanishes. With \(J=L_1S_b L_1^t\), put
\[
S_b=W J W^t,\quad B^2=W^t\Im G\,W,\quad B_e^2=B^2+d_1e^{-bt} I .
\]
Then \(\|J\|\le d_1\|S_b\|_{\infty\to1}\), \(\|B\|^2\le d_1\max y\). The identity \(\Im J=-J^*B^2J\) gives \(\|B J B\|\le1\), hence \(\|B_e J B_e\|\le2\) by \(\|B_e-B\|\le\sqrt{d_1}e^{-bt/2}\). The squared source norm of \eqref{eq:G62} on \(W z\) is bounded by \(\|B_e z\|^2\). For \(\eta_x=e_x-\Delta G^b e_x\) as a sum of two sources in \eqref{eq:G62}, the same squared norm is at most
\[
y_x^b+e^{-bt}(1+\|\Delta G^b e_x\|_1)^2=(1+o(1))y_x^b ,
\]
using \(G\eta_x=G^b e_x\) and \(12\theta<b\). This is where the elapsed-time regularizer of \eqref{eq:G62} matters.

Take the four chords of Section~\ref{sub:sources-1} and \(\partial=[[w_t],\cdot]\) for each, where \(w_t=\varphi/\ell_t\). Every individual block of \(\Delta\) has oscillation of \(w_t\) on its support at most \(u^{O(1)}/(h\ell_t)\). Subtract that block's center value in the commutator. The polynomial number of blocks and \eqref{eq:G97} give \(\|\partial^l\Delta\|_{\infty\to1}\le e^{-lt/2+o(t)}\) for \(l\ge1\). Differentiating \((I+\Delta G)S_b=\Delta\) gives
\[
\partial S_b=-S_b(\partial G)S_b+
                         (I-S_bG)(\partial\Delta)(I-GS_b).
\]
Every differentiated product at order \(\le m\) containing a differentiated \(\Delta\) costs at most \(e^{-t/4}\) in mixed norm with two \(R\) factors or in second and fourth column norms with the left \(R\). Indeed there are at most \(m+1\) scattering factors. Alternate \(\infty\to1\) norms on the changes with the \(1\to\infty\) estimates of \eqref{eq:G62} and \eqref{eq:G60} on resolvent factors. For a positive derivative take the bilinear estimate on the corresponding two sites. Use \(1\to2,4,c\) and the reverse dual estimates for exterior maps. The cost exponent is at most \(-1/2+5(m+1)\theta+o(1)\).

For products without differentiated \(\Delta\), the outer maps of \(R\partial^l(G^b-G)R\) factor through \(R(\partial^aG)WB_e^{-1}\) or the reverse dual. These are bounded by \eqref{eq:G62}. Between them occur \(B_e J B_e\) and \(B_e^{-1}W^t(\partial^a G)WB_e^{-1}\) with \(a>0\), also bounded. For the actual column of \(G^b\), the term of order zero starts with \(G\eta_x\). At positive order the retained products have the form
\[
(I-GS_b)(\partial^{j_1}G)S_b\cdots S_b(\partial^{j_l}G)(I-S_bG),
               \qquad j_a>0,\quad \sum j_a=j.
\]
This follows by differentiating the displayed rule, beginning at \(j=1\). Start at the right with \(\eta_x\) and use the positive-order bilinear estimate of \eqref{eq:G62} against \(WB_e^{-1}\), then the previous bounded products and output estimate. Since the four chords control graph distance divided by \(\ell_t\) up to constants, this proves
\begin{equation}
\fit{
\|(1+\rho_{\cdot x})^j R G^b e_x\|_{4,c}
 +\|(1+\rho_{\cdot x})^j R G^b e_x\|_2
       \le C_j\sqrt{y_x^b},\qquad 0\le j\le m.
}\label{eq:G103}
\end{equation}
The constants use the source bounds only through \(j\) and a fixed margin for exponentially small terms. On separated cells, expand the \(m\)-th power of the largest chord center difference as the sum of the two center-to-point differences and the point-to-point difference raised by the multinomial formula. This proves mixed block bounds \(C_*p_{IJ}\) on \(C^b-C\) and \(C^b=RG^bR\), with \(p_{IJ}=(1+d_{IJ})^{-m}\) for current grid distance. The undifferentiated difference has rank at most \(r_t\) for this one patch.

For all selected returns at once use the single patch within \(4e^{3t}\) of the anchor cell, or zero if absent. Any other selected patch is at least \(e^{3t}\) away from that cell. By \eqref{eq:G100} the anchored rows differ by at most \(\exp(-e^{1.1t})\), even with \(e^{O(u+T)}\) factors. For columns use symmetry. This gives \eqref{eq:G103} and the mixed bounds for the sum, with the \emph{single-patch rank} on each block up to negligible error. There is no use of a global small rank.

For the root correction write \(a_x=\sqrt{c_x}\), \(F_d=[d/a]\) and \(Q_X,K_X\) for the ordinary and absolute entrywise squares divided by \(u a_x a_y\). Use \(\|d\|_{\rm loc}=\sup_I\|\mathbf1_I d\|_2\), \(\|X\|_{[v]}=\sup_{I,J}(1+d_{IJ})^v\|\mathbf1_I X\mathbf1_J\|\). For a unit counting vector on a cell \(F_d\) maps \(4,c\) to \(4/3,c\) at norm one. The rank and mixed bounds give
\begin{equation}
\fit{
\|\sqrt{\beta/u}\operatorname{diag}(G^b-G)\|_{\rm loc}
        +\|Q_{C^b}-Q\|_{[m]}+\|K_{C^b}-K_C\|_{[m]}
                  \le C_* r_t/u .
}\label{eq:G104}
\end{equation}
Indeed pair via \(u^{-1}\operatorname{Tr}F_f(C^b-C)\) or take differences of \(u^{-1}\operatorname{Tr} F_f X F_g X\) and its adjoint variant. Pair the difference block with a single-patch representative at one endpoint. Its rank times the endomorphism norm on \(4/3,c\) bounds the trace, by the eigenvalue bound. The incoming \(K_C\) has bounded \([m]\) norm by the higher row decay and Schur in masses.

For complex \(d\) set
\[
\nfit{
G(d)=((G^b)^{-1}-\sqrt{u\beta}[d])^{-1},\quad A(d)=R G(d)R,\quad
 \mathcal F(d)=\sqrt{\beta/u}\,(\operatorname{diag}G(d)-\nu).
}
\]
We now use \cite[\S~10.2.3, root correction following (10.17)
through (10.21) and the form comparison]{bulk}
with \(\mathsf m=u,\ h_{\rm bulk}=\beta/u,\ \ell=\sqrt{u/\beta}\)
and error \(O_*(r_t/u)\). Indeed \eqref{eq:G103} and the mixed
block bound supply \cite[(10.15)--(10.16)]{bulk}, and \eqref{eq:G104} supplies
\cite[(10.17)]{bulk}. In the nonlinear estimate the two squared
Hilbert--Schmidt costs are bounded by \(C_*u(1+d_{IJ})^{-m}\)
for unit cell multipliers. Their square roots pay the single
denominator \(u\). The derivative is \(Q_{A(d)}\) since
\(\sqrt{\beta/u}\sqrt{u\beta}=\beta\).
Thus the weighted contraction for \(\|Q\|\le q<1\)
gives a measurable fixed point with
\begin{equation}
\|d_*\|_{\rm loc}+
 \sup_{0\le v\le1}\{\|Q_{A(vd_*)}-Q\|_{[m/2]}
          +\|K_{A(vd_*)}-K_C\|_{[m/2]}\}\le C_* r_t/u.\label{eq:G105}
\end{equation}
In particular \(y^\#=(1+O_*(r_t/u))y^b>0\), so the diagonal
and reciprocal bound \(e^{7\theta t}\) holds.
Since \(a^\#-a=\Im d_*\), covering gives empirical error
\(O_*(r_t/u)\) after division by the side. In the form proof the
identities \(K_C a=a,\ K^\#a^\#=a^\#\) retain the mean differences.
The weighted block error in \eqref{eq:G105} is summable even
after the two offset powers, giving relative error \(O_*(r_t/u)\)
on the same diffusion grid.

Apply \cite[\S~10.2.4, through the mixed estimate]{bulk}.
The column estimate \cite[(10.21)]{bulk} at order \(l\le k\) uses only
the incoming column through order \(l\) in its leading term.
The mixed representation in both measures is
\(\sqrt{u\beta}\,G(d_*)\) and \(m-k\ge10\).
This gives both orientations with the stated order of constants,
without any comparison of \(y^b/y\).

For the pending remote estimate the segment \(G(vd_*)\) has scaled absorption at least \(e^{-(1+8\theta)t}\) by convexity and the preceding bounds. Repeating \eqref{eq:G100} gives slope \(e^{-3t/2}\). Put \(\bar Q=\int_0^1 Q_{A(vd_*)}\,dv\), so \(\|\bar Q\|\le(1+q)/2\). Conjugate by \(\exp(-e^{-7t}r(x,\cdot))\). For distances \(\le e^{3t}\) the weight change is at most \(2e^{-4t}\), paid by the bounded norm of the positive averaged \(K\) from \eqref{eq:G105}. The larger distances have negligible Schur sums by the segment decay. Apply the bounded conjugated inverse of \(I-\bar Q\) to
\[
(I-\bar Q)d_*=\sqrt{\beta/u}\operatorname{diag}(G^b-G).
\]
Within \(e^{8t}/4\) of a remaining tile the right side within another \(e^{8t}/4\) is \(\le\exp(-e^{2t})\) by separation. Outside, the weight costs at most \(e^{-e^t/4}\). This yields \(|\nu^\#-\nu|\le e^{-e^t/6}\) near the remaining tiles. Applying the resolvent identity with this split and the two decay bounds gives a column difference in operator norm \(\le e^{-e^t/10}\) on inputs within \(e^{8t}/8\) of them. Every later chart of a surviving tile is inside this neighborhood. This proves the remote assertion used in Section~\ref{sub:common-path-4} and completes induction across the returns.

\subsection{Forest, final entrance and real restart}\label{inw:19.7}\label{sub:common-path-7}

Fix a deterministic nonempty tile set \(S\) and suppose it is an incoming component at \(t_l\). At each earlier time \(t_d\) take the connected components of the graph restricted to \(S\), with count \(m_d\). They must have been full components then. Every vertex survived and the whole earlier component of each survivor must have survived, since removals act on entire components and the edge sets only grow on surviving vertices. Conditional on the warm history let \(q_d\) count those restricted components that are eligible by their warm charges. We have
\[
m_d\le q_d+B(S)/U_{t_d},\qquad F(S)=\sum_{d<l}q_d t_d^2/\log(2+t_d).
\]
At the entrance to each leg the requirement that the prescribed components are present and full is measurable. On this event all \(q_d\) must fail for the occurrence. Apply \eqref{eq:G99} by successively conditioning at these leg starts to bound the conditional probability of the occurrence intersected with all reached guards by \(e^{-c_*F(S)}\). Every restriction used in this multiplication is either known at the start or a restriction on the intersection estimated on that leg. The extra unconditional costs of the coupling and ordinary guards are summed separately once over the schedule.

Let \(D(S)=6\min_{\mathcal T}\sum_{(A,A')\in\mathcal T}\log(1+d_{\rm tile}(A,A'))\) over spanning trees. By connecting the components as they merge, each edge inserted at level \(d\) costs \(O(t_d)\). The physical tile grid differs from the primed one by at most the rounding in \eqref{eq:G42}, so the same bound holds in that grid. Therefore
\[
D(S)\lesssim t_1|S|+\sum_{d<l}m_d t_{d+1}=o(B(S)+F(S)).
\]
Indeed \(B(S)\ge u^{.00018}|S|\), \(t_{d+1}/U_{t_d}\le2u^{-.00006}\) and \(t_{d+1}\log(2+t_d)/t_d^2\le u^{-.00013}\). All estimates are uniform over the bounded schedule. For an occurrence with \(B(S)>K T\), take a fixed small \(c_1>0\). On that event \(a_1 B(S)+c_*F(S)\ge D(S)+c_1 K T+c_1u^{.00018}|S|\) for large \(u\). Apply \eqref{eq:G96} since all tiles of \(S\) are active and hence positively charged. The resulting probability is at most
\[
\exp(-D(S)-c_1 K T-c_1u^{.00018}|S|).
\]
At fixed size \(n'\), the sum of \(e^{-D(S)}\) is at most \(e^{12T}C^{n'}\) by a rooted plane minimizing tree, at most \(4^{n'}\) shapes, and the summable weight \((1+d_{\rm tile})^{-6}\) per edge. Choosing \(K\) large gives failure \(\le e^{-aT}\) for any prescribed \(a\). At \(j\), \(U_j\ge T u^{.00004}\), so all remaining components are eligible. By \eqref{eq:G99} with \(q=1\), even their union costs at most \(e^{12T}\exp(-c_*j^2/\log(2+j))=o(e^{-aT})\). Thus on the stated event \emph{all} auxiliary signed corrections have been removed by \(j\).

Apply \eqref{eq:G60} on \(j\to i\) with \(T_*=0\). The logarithmic entry and reciprocal cap is \(O_*(1+j+\log u+\sqrt{(1+i)T/u}+(1+i)/\sqrt u)=o(i)\). Define \(F_i\) by the reached tests and comparisons restricted through \(i\), including the rough field guard for \eqref{eq:G40}. They require only the native past, the warm bridge and assignment coins and the prescribed comparisons through this time. The next increments are independent. In particular the operators at \(i\) use only the original native path in the physical diagonal. The auxiliary variables serve to certify the event. Take every adjustable joint error exponent at least \(72\), allowing slack in the constants and the bounded number of legs. All costs \(e^{-c_*u+o(u)}\) and \(\exp(-u/(1+\log u)^{C_*})\) are smaller than this allowance for large \(u\). This yields \(\Pr(F_i^c)\le e^{-66T}\).

Now select the mark and correction from the native variables at
\(i\), with independent extra coins if needed. For each fixed real
\(z\) in \eqref{eq:G95}, Section~\ref{sub:restart-5} installs the
perturbation using only \(F_i\), \eqref{eq:G40} and the shift caps.
The increments after \(i\) are still independent of that enlarged
history. Apply Section~\ref{sub:native-legs-1} with \(r=i\),
\(t=T\). Its physical cell side is \(\ell_s=\sqrt{u/\beta_s}\).
The logarithm in \eqref{eq:G60} is \(O_*(1+i+\log u+(1+T)/\sqrt u)=o(T)\).
Use joint failure \(e^{-66T}\) on this last interval. This proves
\eqref{eq:G95}.

The proof does not require conditional Gaussianity after conditioning on a successful physical history \emph{later} than a leg start. In particular the conclusion for every fixed \(z\) is a bound on a joint event. It is suitable for a harmonic measure integral by Fubini with a subsequent adapted stop. It gives no simultaneous assertion for all real \(z\), and the passage to the absorbing point is proved separately in Section~\ref{sub:route-five-2}.

\clearpage
\edgepart{Point perturbations in physical coordinates}\label{part:4}
We need a local change of variables for two purposes. In the lower
bound the value of a Green function is tested at a site selected
before the last Gaussian increment. In the upper bound a real
perturbation is introduced independently of the surrounding
potential. In both cases a literal translation at one site would
have Gaussian cost proportional to its size in units of \(M^{-1/2}\).
Instead we move many coordinates, with the requirement that the
response \emph{on the exterior} be that of the point perturbation.

Here is the conclusion we will use. The notation \(u\) in this part
denotes a local precision parameter and need not equal the physical
scale in the introduction. The conditions are
\(\log M\le13u\) and \(|d|M\le2u\). We use \(E-H\) on a Dirichlet
square. Thus adding \(y e_o e_o^\top\) corresponds to subtracting
\(y\) from the physical potential. The letters \(K,L,N,h\) will be
local to the construction.

\begin{proposition}[A point change as seen from the exterior]\label{pr:chart}
Fix \(a_0>1\) and a polynomial discard exponent. On the fine lattice
of Section~\ref{sec:lattice} take a square of side \(32N+O(1)\).
Adjoin an independent Gaussian matrix as in \eqref{eq:P28}. Outside
the prescribed inverse-polynomial exceptional probability, there
is a real vector field \(b\) in the standardized coordinates, supported
in the central quarter. Its norm and Gaussian divergence are bounded
by a polynomial on the domains of \eqref{eq:P31}, including the
conditional rotations there. The maps \(\Theta_y\) of \eqref{eq:P32}
for all sufficiently small inverse-polynomial real \(|y|\) are
one-to-one on the inner domain, with displacement and absolute
Gaussian log Jacobian at most \(u^C|y|\). At starting fields satisfying
the additional test \eqref{eq:P28}, the exterior Schur error is at most
\(e^{-a_0u}\), as in \eqref{eq:P34}. The additional test has exceptional
probability \(O(e^{-au})\) on the joint Gaussian law with the form
test, where \(a=100(a_0+100)\).
\end{proposition}

To see which directions must be controlled, write
\(G=(E-H_{\rm Dir})^{-1}\), \(S=B_\partial^\top G B_\partial\),
\(v=B_\partial^\top G e_o\) and \(g=G_{oo}\). Along a perturbation
of the pencil by the point projection,
\[
                     \dot S=-vv^\top,\qquad \dot v=-gv.
\]
We reproduce these two derivatives. There is no requirement that
the derivative of \(g\) be reproduced. We observe \(g\) along the
trajectory and adjust the time at the end. This removes the square
of the singular column from the linear system. The next three
sections prove the necessary estimate for the remaining products.
Section~\ref{sec:map} constructs the field and proves the proposition.
\section{A trace estimate for two solutions}\label{inw:20}\label{sec:lattice}
\subsection{Result}\label{inw:20.1}\label{sub:lattice-1}

\begin{lemma}[Diagonal restriction]\label{lem:trace}
Let \(\lambda=M^{-1/2}\) and let \(u\to\infty\) be a parameter satisfying \(\log M\le13u,\ |d|M\le2u\). Use the parameters
\[
\nfit{
L=u^B,\qquad K=L^{12},\qquad N=\lfloor\sqrt M K^{-2}\rfloor\ge K^{100000},
 \quad h=N^{-1},\quad \epsilon=\lambda N\asymp K^{-2},\quad m=dN^2 .
}
\]
All spatial notation here is local to this chart. On a square of \(N\) sites per side about \(o=0\), put \(\xi_x=X_x/h\) with \(X_x\) independent standard real normals, \(\delta_x^h=h^{-2}\mathbf1_{\{x\}}\), and
\[
A=-\Delta_h-m-\epsilon[\xi]
\]
with the nearest-neighbor Laplacian. Norms on grids include their cell area unless counting norm is specified. Fix \(A_*>20\) first and then \(B\) sufficiently large. Except for probability \(e^{-u^2}\), simultaneously for every complex symmetric \(W\), complex \(v\) of sup norms at most \(e^{A_*u}\) with
\begin{equation}
A_x W=\delta_0^h(x)v(y),\qquad A_y W=\delta_0^h(y)v(x),\qquad A v=0\label{eq:P1}
\end{equation}
on the interior, one has
\begin{equation}
|W(0,0)|\le u^{C_B}\|W(x,x)\|_{2,x}+e^{-A_*u}.\label{eq:P2}
\end{equation}
\end{lemma}

In particular this controls every regular and mixed column in the regularized projection \eqref{eq:P25}. The square of the Green column from the source is excluded by \(Av=0\). The proof of Lemma~\ref{lem:trace} ends in Section~\ref{sec:signal}.

We look for a random response on a thin frequency annulus at the inverse difference scale. The two Fourier blocks of the sum and difference equations have an elementary lattice representation with a half-grid phase. For the deterministic low and middle modes a two-dimensional finite element representation keeps the actual value on the diagonal. For the upper test the signal is the derivative of the reciprocal lattice symbol in a complex characteristic direction. Both the field and the point-source terms are tested on their original sites. This removes the need to insert a continuum random field, reconstruct its translated traces, or estimate a mollified delta function on the product lattice. The argument does not assume a lower bound on the smallest singular value of a product matrix.

In Sections~\ref{sec:lattice}--\ref{sec:signal} \(O_*(a)\) denotes at most \(C_{A_*} u^C a\) with powers independent of \(B\). Constants may increase from line to line. The proof uses finitely many such losses. Grid errors involving \(\delta=Kh/2\) or \(e^{-10u}\) below are smaller than any fixed required power through \(K^{-50}\). Write \(U=10^5(A_*+100)u\).

\subsection{Localization and normalization}\label{inw:20.2}\label{sub:lattice-2}

Set \(z=(x+y)/2,\ b=K(x-y)/2\), and \(\omega(b)=\exp(-\sqrt{1+|b|^2})\). Periodize by \emph{simultaneous} unit translations of \(x,y\), allowing every difference \(x-y=hn,\ n\in\mathbb Z^2\). Thus \(b=\delta n\) and for a fixed \(b\) the center is on the translated torus \(h\mathbb Z^2-b/K\) modulo integers. Pair measure is \(h^2\delta^2\) per site. Use the norm \(\mathcal H^1\) consisting of the second norm and the second norms of \(K^{-1}\nabla_{h,x},K^{-1}\nabla_{h,y}\), with forward differences. Use its dual \(\mathcal H^{-1}\). A subscript \(\omega\) on either means the norm after multiplication by \(\omega\). Equivalently the weighted minus norm is tested against functions in the first norm with the reciprocal weight. On the profile \(b\) use \(H^{\pm1}\) with mesh \(\delta\).

Let \(\theta(z)\) be a smooth cutoff, one on the disk of radius \(1/5\), supported inside radius \(1/3\). Let \(\phi=e^{-U\psi(z)}\), where \(\psi\) is smooth and periodic, nonnegative, zero on the disk of radius \(1/10\) and at least one near the transition of \(\theta\). Take both even. Let \(\chi(b)\) be smooth, radial, one through \(U\), zero beyond \(2U\), with bounded derivatives. Define
\begin{equation}
\fit{
w=\theta(z)\phi(z)\chi(b)W(x,y),\qquad
  a(b)=\theta(b/K)\phi(b/K)\chi(b)v(2b/K),\qquad
  D=\|w\|_{2,\omega}+\epsilon^{-1}\|a\|_{2,\omega}.
}\label{eq:P3}
\end{equation}
Define on this local representative and then extend by zero and periodicity as specified. The support and its neighboring layers stay in the interior. If \(D<e^{-(A_*+30)u}\), the contribution at the single origin gives the second term in \eqref{eq:P2} by \(1/(h\delta)\le 2e^{13u}\). Otherwise divide \(W,v,w,a\) by \(D\) for the proof. Thus \(D=1\) and the raw bounds increase at most to \(e^{(2A_*+30)u}\). Errors at the cutoffs of \(\theta,\chi\) in weighted norms are \(O(e^{-100u})\), including any fixed small number (up through eight) of lattice derivatives. This follows from \(h^{-1}\le e^{6.5u}\), the weighted decay \(e^{-U+O(1)}\) there and the polynomial support volume.

Use the periodic field \(\xi\) on the unit torus. Except for probability \(e^{-3u^2}\),
\begin{equation}
\|\xi\|_\infty\le O_*(h^{-1}),\qquad
 \xi=\bar\xi+\nabla_h^* Z,\qquad |\bar\xi|+\|Z\|_\infty\le O_*(1).\label{eq:P4}
\end{equation}
In fact take \(Z=\nabla_h(-\Delta_h)^\dagger\xi\). Each orthonormal Fourier coefficient of \(\xi\) has variance one. The sum of reciprocal nonzero eigenvalues is \(O(1+\log N)\) by annular summation of \(1/|k|^2\). Use Gaussian tails and the site count. Summation by parts with the product rule gives multiplication norm \(O_*(K)\) from \(\mathcal H^1_\omega\) to \(\mathcal H^{-1}_\omega\) for \(\xi(x)\) or \(\xi(y)\). Indeed \(\omega\) commutes with the multiplier and an unscaled derivative of either test costs \(K\). The same bound holds for \(\xi(2b/K)\) in the profile norms by rescaling.

The point inequality on a two-dimensional infinite grid of mesh \(\delta\) is
\begin{equation}
|f(x)|\le C\sqrt{1+\log(1/\delta)}\,\|f\|_{H^1}.\label{eq:P5}
\end{equation}
Use Fourier Cauchy--Schwarz with the lattice symbol \(1+4\delta^{-2}\sum\sin^2(p_j\delta/2)\). Apply it for fixed \(y\) to the \(x\) variable with lengths rescaled by \(K/2\). In the product measure \(h^2\delta^2\) one may take \(y\) in a single fundamental square and all \(x\), or the other way around. Thus the term \(K^{-2}\delta_0^h(x)a(Ky/2)\) has \(\mathcal H^{-1}_\omega\) norm \(O_*(K^{-1}\|a\|_{2,\omega})\). Explicitly its pairing on the supporting copy is \(h^2\sum_y a(Ky/2)f(0,y)/4\). The profile norm uses \(\delta^2\) per site and the trace of \(f\) in \(y\) uses \(h^2\).

This estimate holds also after replacing the localized profile by an unrestricted one, as needed in \eqref{eq:P20}. In difference coordinates the two scaled source terms mean
\[
S_x[r]=K^{-2}h^{-2}\mathbf1_{\{x\in\mathbb Z^2\}} r(-b),\qquad
  S_y[r]=K^{-2}h^{-2}\mathbf1_{\{y\in\mathbb Z^2\}} r(b).
\]
For the first, hold \(y\) in a fundamental square. Each integer translate \(m\) in the unrestricted \(x\) variable can be tested by \eqref{eq:P5} on its own disk of scaled radius one in coordinates \(Kx/2\). The enlarged disks are disjoint, so that
\[
h^2\sum_{y\bmod1,m\in\mathbb Z^2}|f(m,y)|^2
           \le C(1+\log(1/\delta))\|f\|_{\mathcal H^1}^2 .
\]
Use a cutoff equal to one at each center with bounded first difference on this scaled mesh. Since \((m,y)\mapsto (m-y)/h\) is bijective onto the difference indices, Cauchy--Schwarz gives
\(\|\omega S_x[r]\|_{\mathcal H^{-1}}\le O_*(K^{-1}\|r\|_{2,\omega})\).
Indeed the scalar factor after both norm conversions is \(\delta^2/(K^2 h\delta)=1/(2K)\). Interchanging the variables gives the same result.

Write
\[
B=-2K^{-2}(\Delta_{h,x}+\Delta_{h,y}),\qquad
 C=-K^{-2}(\Delta_{h,x}-\Delta_{h,y}) .
\]
The block equation in physical variables is
\begin{equation}
B w=\frac2{K^2}\left((2m+\epsilon(\xi(x)+\xi(y)))w+
       \delta_0^h(x)a(Ky/2)+\delta_0^h(y)a(Kx/2)\right)+\mathcal Cw+e.\label{eq:P6}
\end{equation}
The difference equation for \(Cw\) has corresponding signed terms with half the prefactors. Here \(\mathcal C\) and its difference counterpart are sums of smooth coefficients of \(z\) times the identity and scaled forward and backward differences. For every fixed derivative order through 20 the coefficients are \(O_*(K^{-1})\). To see this, on each neighbor replace \(\phi\) by its exact ratio in the equation for \(w\). Split each shifted \(w\) into \(w\) and its first difference times \(h\). The ratio minus one is \(O_*(h)\) with all the indicated derivatives, and the sum of opposite deviations is \(O_*(h^2)\) by Taylor expansion of \(\log\phi\). This verifies the bound with \emph{no Fourier alias assumption}. The error \(e\) consists of the two cutoff errors. The profile equation for \(-\Delta_\delta a\) has potential \(4K^{-2}(m+\epsilon\xi(2b/K))\), smooth commutators of the same order and the corresponding cutoff errors.

Testing the sum and profile equations against the reciprocal dual test \(\omega^2\overline w\) and \(\omega^2\overline a\) in bilinear notation gives
\begin{equation}
\fit{
\|w\|_{\mathcal H^1_\omega}\le O_*(1),\qquad
 \|a\|_{H^1_\omega}+\! K\|\Delta_\delta a\|_{H^{-1}_\omega}\le O_*(\epsilon),
 \qquad
 \|Bw\|_{\mathcal H^{-1}_\omega}+\|Cw\|_{\mathcal H^{-1}_\omega}
       \le O_*(1/K).
}\label{eq:P7}
\end{equation}
On a bond the real part of the kinetic pairing is the squared difference of the weighted function minus a product of the two values times the squared weight difference. The latter costs a bounded multiple of the squared weighted second norm since \(|\nabla\log\omega|\le1\). All first-norm errors can be absorbed by \(K\) large, using \eqref{eq:P3}--\eqref{eq:P5} and \(|m|\le2u\epsilon^2\). Substitute the resulting first norms back into the equations.

\subsection{Exact blocks}\label{inw:20.3}\label{sub:lattice-3}

For \(k\in 2\pi\mathbb Z^2\) represented in the frequency square \([-\pi/h,\pi/h)^2\), put
\[
W_k(\delta n)=h^2\sum_{x\bmod1}
      e^{-ik\cdot(x-hn/2)}w(x,x-hn),\qquad \alpha_k=|k|/K .
\]
Symmetry makes \(W_k\) even by changing the summation variable. Inversion is on the translated grid for each \(n\). Let \(L_{\delta,j}\) be the positive second difference and \(D^0_{\delta,j}\) the centered first difference. If \(c_j=\cos(hk_j/2)\), the exact blocks of \(B,C\) are
\begin{equation}
\fit{
\begin{aligned}
 B_k&=\sum_j c_j L_{\delta,j}+\mu_k,\qquad
       \mu_k=2\delta^{-2}\sum_j(1-c_j),\\
 C_k&=-i\sum_j\frac{\sin(hk_j/2)}{\delta}D^0_{\delta,j}.
 \end{aligned}
}\label{eq:P8}
\end{equation}
For example, advancing \(x_j\) shifts \(b\) by \(+\delta e_j\) and multiplies the plane wave by \(e^{ihk_j/2}\), advancing \(y_j\) shifts it by \(-\delta e_j\) with the same phase. These four contributions give \eqref{eq:P8}. There is one copy of every difference site, including the odd ones.

Use \(H^1_\alpha\) with squared mass \(1+\alpha^2\) and mesh \(\delta\). Since \(0\le c_j\le1,\ \mu_k\asymp\alpha_k^2\), the form \(1+B_k\) is uniformly equivalent to the squared norm. If one coefficient is below \(1/2\), the mass there controls the full lattice gradient by the maximum symbol bound. Applying Parseval to \(\omega w\) and duality gives
\begin{equation}
\fit{
\sum_k \|W_k\|_{H^1_{\omega,\alpha_k}}^2\le O_*(1),\qquad
 \sum_k\left(\|B_k W_k\|_{H^{-1}_{\omega,\alpha_k}}^2+
              \|C_k W_k\|_{H^{-1}_{\omega,\alpha_k}}^2\right)\le O_*(K^{-2}).
}\label{eq:P9}
\end{equation}
A multiplier of \(z\) from the smooth commutator in \eqref{eq:P6} gives a convolution in these blocks. Specifically sum its ordinary Fourier series over \(p\in2\pi\mathbb Z^2\). A shift \(k\mapsto k+p\) outside the frequency square folds back with multiplier \((-1)^{l\cdot n}\) for a reciprocal translation \(2\pi l/h\). This multiplier preserves the weighted second norm. Each scaled difference before that multiplication acts on its own block with second norm bounded by \(C\|W_k\|_{H^1_{\omega,\alpha_k}}\), by \eqref{eq:P8} or by expanding its phase. Thus the norm of the commutator into weighted second norm is \(O_*(1/K)\). For transfer across a radial frequency gap \(cK/u\) the norm is \(O_*(K^{-12})\), since the origin distance is the centered torus distance, and the Fourier coefficient tail uses 20 derivatives. These statements hold also for a restricted input or output set.

The deterministic mode estimates are proved in Section~\ref{sec:modes}. The proof returns to the original grid in Section~\ref{sec:signal}.
\section{Continuation in two difference coordinates}\label{inw:21}\label{sec:modes}
Continue \eqref{eq:P3}--\eqref{eq:P9}, assuming for contradiction
\begin{equation}
\|W(x,x)\|_{2,x}<K^{-6}.\label{eq:P10}
\end{equation}
In particular \(\sum_k |W_k(0)|^2<K^{-12}\) by exact inversion at difference zero.

\subsection{A two-dimensional interpolation preserving evaluation}\label{inw:21.1}\label{sub:modes-1}

We need the following elementary comparison. For a lattice \(f\) in the variable \(b\), triangulate each mesh square by its southwest to northeast diagonal, and write \(I f\) for the continuous affine interpolant on each triangle. This choice is invariant under central inversion. Its value at zero is the actual nodal value. In this section \(H^1_\omega\) and its dual refer to the indicated domain, either the lattice or the plane, with no extra mass. For \(0\le\alpha\le2\), define
\[
E=\|f\|_{H^1_\omega},\qquad
 l=\|(-\Delta_\delta+\alpha^2)f\|_{H^{-1}_\omega}+\delta E .
\]
Then the discrete and interpolated first norms are equivalent, as are the second norms separately, and
\begin{equation}
\fit{
\begin{aligned}
 \|(-\Delta+\alpha^2)I f\|_{H^{-1}_\omega}&\lesssim l,\\
 \|\partial_e I f\|_{H^{-1}_\omega}
       &\lesssim\|D_e^0 f\|_{H^{-1}_\omega}+l,\qquad |e|=1 .
 \end{aligned}
}\label{eq:P11}
\end{equation}
Here \(D_e^0=\sum e_jD^0_{\delta,j}\). We give the details because an order-one consistency error in the first line would spoil the argument.

On each triangle the squared second norm is comparable to its area times the sum of the three squared nodal values by the positive definite linear element mass matrix. The gradient uses just the two leg differences, and the weights are comparable locally. This proves the norm comparisons with weight, by the bounded logarithmic derivative. Write \(E_0 f\) for the piecewise constant extension on the centered mesh squares. The same local calculation gives \(\|E_0 f-I f\|_{2,\omega}\le C\delta E\). The adjoint averaging \(E_0^*\) is bounded from the first norm on the plane to the first norm on the lattice, with either weight, by Jensen and the integral of a derivative along a mesh interval. Thus \(E_0\) is bounded on the weighted dual spaces.

The mesh inverse inequality \(\delta\|g\|_{2,\omega}\le C\|g\|_{H^{-1}_\omega}\) follows by Fourier transformation of \(\omega g\). Consequently
\begin{equation}
\delta\|\nabla_\delta^2 f\|_{2,\omega}
 \lesssim\delta\big(\|\Delta_\delta f\|_{2,\omega}+E\big)\lesssim l .\label{eq:P12}
\end{equation}
For the first inequality apply the unweighted Fourier estimate to \(\omega f\). The commutators have first or second differences of \(\omega\) bounded by \(C\omega\) at the neighboring sites.

For a compact smooth test \(v\), the pairing with \(-\Delta I f\) is the sum over edges of the normal gradient jump times the edge integral of \(v\), with the outward normal convention. Replace the edge average by the mean of the two centered-square averages of \(v\) at its endpoints. The resulting expression is exactly \(\langle E_0(-\Delta_\delta f),v\rangle\). Indeed it is the stiffness form of \(I f,I E_0^*v\). On the two right triangles adjacent to any horizontal or vertical leg, its difference product occurs twice with coefficient \(1/2\), and the diagonal has zero coefficient. Each replaced edge average has error bounded by \(C\|\nabla v\|_{2,\mathrm{patch}}\) on a fixed enlargement of the two incident elements. This follows by scaling to a unit patch, subtracting the patch mean by Poincaré and bounding the line trace by integrating the normal derivative over a fixed strip. Each jump has modulus at most \(C\delta\) times the sum of the absolute second differences on that patch. Indeed the affine gradient components are leg first differences at sites at most two steps apart. Multiply by edge length and sum by Cauchy--Schwarz, with weights \(\omega,\omega^{-1}\) and bounded overlaps. The cost is \(C\delta\|\nabla_\delta^2 f\|_{2,\omega}\|v\|_{H^1_{1/\omega}}\). The mass term has error \(O(\delta E)\) by the centered extension estimate. For the directional derivative, each element gradient differs from the centered differences at any neighboring node by the same \(C\delta\) times local second differences. This bounds \(\|\partial_e I f-E_0D_e^0 f\|_{2,\omega}\) by \eqref{eq:P12}, proving \eqref{eq:P11}.

For \(f=W_k,\ \alpha=\alpha_k\le2\), \eqref{eq:P8} allows \(-\Delta_\delta+\alpha^2\) in \(l\) to be replaced by \(B_k\) at cost \(C\delta^2 E\), by summation by parts. For \(\alpha>0\), the centered derivative at \(e=k/|k|\) can be replaced by \(i C_k/\alpha\) at the same cost. The constants all follow by expanding the sine and cosine for \(hk_j/2=\delta k_j/K\). For the profile use \(\alpha=0\) in \eqref{eq:P11}.

\subsection{Middle frequencies}\label{inw:21.2}\label{sub:modes-2}

For \(L\le |k|\le K(1+1/u)\), put \(F=I W_k\) and
\[
\nfit{
d_k=\|B_k W_k\|_{H^{-1}_{\omega,\alpha}}+
       \alpha^{-1}\|C_k W_k\|_{H^{-1}_{\omega,\alpha}}
           +\delta\|W_k\|_{H^1_{\omega,\alpha}} .
}
\]
Then \(\sum d_k^2\le O_*(L^{-2})\). With \(s\) parallel to \(k\) and \(r\) perpendicular, \(F\) is even under simultaneous reversal, supported in \(|b|\le 2U+1\), and both \((-\Delta+\alpha^2)F\) and \(\partial_sF\) are bounded by \(C d_k\) in weighted dual norm by \eqref{eq:P11}. I show
\begin{equation}
\|W_k\|_{H^1_{\omega,\alpha}}\le O_*(d_k+|W_k(0)|).\label{eq:P13}
\end{equation}

Choose a smooth radial nonnegative probability density \(\zeta\) supported in the unit disk and write \(Y=\zeta*F\). Put \(c_\alpha=\int\zeta(b)e^{\alpha b_1}\,db\in[1,e^2]\). Then
\[
\|Y-c_\alpha F\|_{H^1_\omega}\lesssim d_k .
\]
Indeed the multiplier \((\widehat\zeta(p)-c_\alpha)/(|p|^2+\alpha^2)\) is bounded by \(C/(1+|p|^2)\) by evenness. Its convolution kernel is supported in the unit disk. For the decaying fundamental solution of \(-\Delta+\alpha^2\), averaging about a point outside that disk gives exactly \(c_\alpha\) times its value there. The circular mean solves \(m''+m'/r=\alpha^2 m\) with \(m'(0)=0\), hence is the same multiple of \(m(0)\) as for the plane exponential above. One can take the fundamental solution as the heat integral with killing \(\alpha^2>0\). The compact support permits the ordinary dual-to-first Fourier bound on unit patches with enlarged cutoff, then summation in the comparable local weights.

In particular
\[
|Y(0)|\lesssim |W_k(0)|+\sqrt{1+\log(1/\delta)}\,d_k
                         +\delta\|F\|_{H^1_\omega}.
\]
For a triangle containing zero apply the affine point bound by \(C\delta^{-1}\) times its second norm to \(c_\alpha F-Y(0)\). The local variation of \(Y\) costs \(C\delta\|F\|_{H^1_\omega}\) by convolution. For the difference \(Y-c_\alpha F\) the local root mean square on a disk of radius \(2\delta\) costs \(C\sqrt{1+\log(1/\delta)}\) times its first norm on a fixed disk. To see this, cut off smoothly, split the Fourier integral at \(1/\delta\), use Cauchy--Schwarz on the low integral and the factor \(\delta\) in second norm above the split. This comparison uses the value at zero in the original lattice problem and no continuum point evaluation on a general \(H^1\) function.

The quantities \(\partial_s Y,\nabla\partial_s Y,(-\Delta+\alpha^2)Y\) are bounded pointwise by \(C d_k/\omega\) using the dual bounds and the fixed convolution. Thus \(Y(0,r)\) solves the forced equation \(y''-\alpha^2 y=f\) with \(y'(0)=0\) and \(|f(r)|\lesssim d_k/\omega(0,r)\). The kernel \(\sinh(\alpha v)/\alpha\) and its derivative are bounded by \((1+v)e^{\alpha v}\) for \(v\ge0\). Multiplying by the final weight over \(0\le |r|\le 4U\) costs at most \(C(1+U)e^{4U/u}\) for every subinterval, since \(\sqrt{1+r^2}\) is within one of \(|r|\). Extend along \(s\) by integrating the first two derivative estimates, for which the weight only decreases away from the axis. This controls the first norm of \(Y\) on the support by \(O_*(|Y(0)|+d_k)\). The factor \(e^{4U/u}\) is fixed. Using the norm comparison and absorbing \(O_*(\delta)\|F\|_{H^1_\omega}\) proves \eqref{eq:P13}.

\subsection{Low frequencies and the profile}\label{inw:21.3}\label{sub:modes-3}

Here is the elementary weighted approximation used for both. Suppose \(F\in H^1\) is supported in the disk \(2U+1\). Then it is within
\begin{equation}
O_*(\|\Delta F\|_{H^{-1}_\omega})+O(e^{-10U})\|F\|_{H^1_\omega}\label{eq:P14}
\end{equation}
in \(H^1_\omega(\mathbb R^2)\) of a harmonic polynomial of degree at most \(J=\lfloor100U\rfloor\). It can be taken even when \(F\) is even.

To check this, decompose \(\Delta F\) into an \(L^2_\omega\) function and two first derivatives of such functions, with total norm bounded by \(C\|\Delta F\|_{H^{-1}_\omega}\). This follows by the Fourier decomposition of \(\omega\Delta F\) with divisor \(1+|p|^2\), then the product rule for \(1/\omega\). Write the derivatives as combinations of \(\partial=(\partial_1-i\partial_2)/2,\ \bar\partial=(\partial_1+i\partial_2)/2\). Either complex derivative has a right inverse in the open disk \(400U\) on \(L^2_\omega\) with norm \(O(\sqrt{1+U})\). Indeed for \(\varphi=-2\log\omega\), the adjoint of \(\bar\partial\) is \(-\partial+\partial\varphi\) in that weight, and integration by parts on compact tests gives
\[
\|\bar\partial^*v\|_{2,\omega}^2=\|\bar\partial v\|_{2,\omega}^2+
             \int (\Delta\varphi/4)|v|^2\omega^2 .
\]
The last coefficient is at least \(c/(1+U)\). Extend the bounded functional \(\bar\partial^*v\mapsto\langle g,v\rangle_\omega\) and use Riesz. Conjugation gives the other inverse. Each solution has first norm on radius \(350U\) bounded by \(C\) times its second norm and that of the data, using a cutoff and the Fourier equality for the unweighted complex derivative on \(\omega\) times the cutoff solution. This also holds for distributional solutions by that same Fourier argument. Since \(\Delta=4\partial\bar\partial\), solve twice for the zeroth term and once for each differentiated term to produce \(t\) with \(\Delta t=\Delta F\) on the disk and \(\|t\|_{H^1_\omega(350U)}\le O_*(\|\Delta F\|_{H^{-1}_\omega})\).

The harmonic function \(F-t\) there is a sum of the ordinary analytic and antianalytic powers, by the Fourier series on circles. The modes are orthogonal in radial weighted value and gradient integrals on every concentric annulus. On radius \(4U\) its tail beyond \(J\) has first norm at most \(C e^{10U}(4/10)^J\) times its norm on radius \(10U\), by homogeneity. On \(4U\) to \(300U\) the retained projection costs only the norm of \(t\), since \(F=0\) there. For the retained terms the radial densities \(r^{2j+1}\omega^2\) and \(r^{2j-1}\omega^2\) for their first derivatives decrease with logarithmic slope at most \(-1\) for \(r\ge299U,\ j\le J\). This bounds the rest by the last annulus. The zero derivative of a constant is omitted. This proves \eqref{eq:P14}, including evenness by symmetrization.

Use the basis
\begin{equation}
H_{j,\pm}(b)=\frac{(b_1\pm i b_2)^j}{d_j},\qquad
 d_j^2=\frac{2\pi(2j+1)!}{2^{2j+2}},\qquad 0\le j\le J,\label{eq:P15}
\end{equation}
taking one constant. Its squared norm in weight \(e^{-2|b|}\) is one and this weight is within constant factors of \(\omega^2\). For a polynomial with coefficient norm \(V\), its derivatives through order three have second norm and supremum with weight \(\omega\) bounded by \(O_*(V)\). This follows by the integral of each radial power and the maximum of \(r^j e^{-r}\), using Stirling or the factorial integral. Its nodal interpolant differs from it in \(H^1_\omega\) by \(O_*(\delta V)\). For example Taylor expansion on each triangle gives the gradient error \(C\delta\sup|\nabla^2 P|\). To sum the weighted squares use the bounds on \(r\le300U\), and beyond this use the geometric decay of the weighted powers on unit annuli. The same proof treats values. This gives equivalence with absolute constants of the sampled weighted second norm and coefficient norm as \(\delta\to0\).

Now use \eqref{eq:P11}, \eqref{eq:P14} for \(|k|<L\) with \(F=IW_k\), moving \(\alpha^2\) to the right at cost \((L/K)^2\|W_k\|_{H^1_\omega}\). For \(I a\) use its own equation in \eqref{eq:P7}. Combining by \eqref{eq:P9}, one obtains sampled polynomials \(P_k\), even harmonic for each such \(k\), and \(Q\), harmonic without a parity requirement, satisfying
\begin{equation}
\left(\sum_{|k|<L}\|W_k-P_k\|_{H^1_\omega}^2\right)^{1/2}\le O_*(K^{-1}),
 \qquad \|a-Q\|_{H^1_\omega}\le O_*(\epsilon/K).\label{eq:P16}
\end{equation}
The coefficient norms before converting back to the mesh are bounded by the interpolated second norms and \eqref{eq:P14}. Consequently the additional sampling errors are negligible, also in the profile relative units.

\subsection{Upper modes and joint approximation}\label{inw:21.4}\label{sub:modes-4}

For \(\alpha\ge1+1/u\) the block satisfies
\begin{equation}
\|f\|_{H^1_{\omega,\alpha}}\le C u\|B_k f\|_{H^{-1}_{\omega,\alpha}}\label{eq:P17}
\end{equation}
for compact input. In the test against \(\omega^2\bar f\), in addition to the mass and positive weighted gradient there is an error bounded by \((1+C\delta)\|\omega f\|_2^2\). In fact the relative bond difference squared is \(2(\cosh(\Delta\log\omega)-1)/\delta^2\). Bound each product by the average of its endpoints and sum the forward and backward contributions with coefficient \(c_j\). The sum at a vertex is at most \(1+C\delta\) by the Euclidean gradient bound on \(\log\omega\). For \(\alpha\le4\), \(\mu_k=\alpha^2+O(\delta^2)\). For larger \(\alpha\), \(\mu_k\ge(4/\pi^2)\alpha^2\) by the elementary sine bound. The margin is therefore at least \(c(1+\alpha^2)/u\), and missing gradients are paid as after \eqref{eq:P8}. The same calculation works with the reciprocal weight. In \eqref{eq:P17} one may also bound \(|f(0)|\) with a further \(O_*(1)\) factor by \eqref{eq:P5}.

In particular, by \eqref{eq:P9} the full upper-mode first norm is \(O_*(1/K)\). More is needed for the commutator in \eqref{eq:P6}. Let \(T_v\) denote the joint first norm over \(\alpha_k\ge1+v/u\). By \eqref{eq:P4}--\eqref{eq:P7} the terms other than the smooth commutator have total dual norm \(O_*(\epsilon/K)\). The frequency gap calculation after \eqref{eq:P9} gives
\[
T_{v'}\le O_*(\epsilon/K+K^{-1}T_v+K^{-12})
\]
across successive fixed thresholds \(v,v'\) in \(1,7/6,4/3,3/2\). Thus \(T_{3/2}\le O_*(\epsilon/K)\). For the annulus \(\Lambda\) of \eqref{eq:P19} below the smooth commutator alone costs \(O_*(\epsilon/K^2)\) in weighted dual norm.

Finally let \(P(z,b)=\sum_{|k|<L} e^{ikz}P_k(b)\) evaluated on the translated lattices. Equations \eqref{eq:P9}, \eqref{eq:P10}, \eqref{eq:P13}, \eqref{eq:P16}, \eqref{eq:P17} imply
\begin{equation}
\fit{
\|w-P\|_{\mathcal H^1_\omega}\le O_*(L^{-1}),\qquad
 c\le \left(\sum_k\|\operatorname{coeff}P_k\|^2+
                   \|\operatorname{coeff}(Q/\epsilon)\|^2\right)^{1/2}\le C .
}\label{eq:P18}
\end{equation}
The lower bound uses the normalization \eqref{eq:P3} and the second norm equivalence of \eqref{eq:P15}. All coefficients here may depend on the field and the solutions. See Section~\ref{sec:signal} for the simultaneous measurement.
\section{Recovery of the point coefficient}\label{inw:22}\label{sec:signal}
Use Section~\ref{sec:lattice} and Section~\ref{sec:modes}. We keep the original Gaussian law and the deterministic polynomials of \eqref{eq:P18}. All the following estimates up through the Gram argument are statements on the event \eqref{eq:P4}. The simultaneous lower bound is a further event under the unchanged prior.

\subsection{Reading the upper lattice blocks}\label{inw:22.1}\label{sub:signal-1}

Put
\begin{equation}
\fit{
\Lambda=\{q\in2\pi\mathbb Z^2:2\le u(|q|/K-1)\le3\},\quad
 \Gamma_q=B_q^{-1}(\delta^{-2}\mathbf1_{\{0\}}),\quad
 \mathcal T_q(p,H)=\delta^2\sum_{b\in\delta\mathbb Z^2}
                \Gamma_q(b)e^{ip\cdot b}H(b).
}\label{eq:P19}
\end{equation}
All these \(q\)'s are deep inside the original frequency square. By \eqref{eq:P5}, \eqref{eq:P17} with the reciprocal weight, \(\|\Gamma_q\|_{H^1_{1/\omega,\alpha_q}}\le O_*(1)\). To justify the estimate at infinity solve on increasing Dirichlet boxes with zero extensions. The weighted test is supported on the box and \eqref{eq:P17} applies by the same energy proof. Pass to a weak limit, identified by the positive mass of \(B_q\) and uniqueness in ordinary second norm. In particular the Green function has finite absolute moments of every order, and pairing any dual error against these Green functions costs at most \(O_*(1)\) times the joint weighted dual norm in counting \(\ell^2(\Lambda)\).

The actual Fourier readings are
\begin{equation}
\fit{
\begin{aligned}
 W_q(0)=\frac{4\epsilon}{K^2}
 \left(\sum_{|k|<L} Z_{q-k}\mathcal T_q\big((q-k)/K,P_k\big)
                +\mathcal T_q\big(-q/K,Q/\epsilon\big)\right)+E_q,\qquad
 Z_l=h\sum_{x\bmod 1} X_x e^{-il\cdot x},\\
                  \|E\|_{\ell^2(\Lambda)}\le O_*(\epsilon/(K L)).
 \end{aligned}
}\label{eq:P20}
\end{equation}
Indeed test \eqref{eq:P6} on each block by \(\Gamma_q\). The total commutator cost is \(O_*(\epsilon/K^2)\) by Section~\ref{sub:modes-4}. The deterministic potential costs \(O_*(|m|/K^2)\). Replacing \(w\) in the noise by \(P\) costs \(O_*(\epsilon/(K L))\) by \eqref{eq:P4}, \eqref{eq:P18}. Replacing \(a\) by \(Q\) costs \(O_*(\epsilon/K^2)\) by the slice estimate and \eqref{eq:P16}. These are \emph{joint} errors by Parseval. The two replaced sources are extended over the difference lattice with \(a(-b),a(b)\) at \(x=0,y=0\) respectively, with \(Q\) in place of \(a\). They are tested in exactly the same dual norm, using a single source copy in each fixed difference layer. For the first source the center is \(-b/K\), and for the second it is \(b/K\). The factors \(h^2\) and \(h^{-2}\) cancel exactly. Reflection and evenness of \(\Gamma_q\) give the same answer. In the noise term at \(x=z+b/K\), summing on the translated center lattice gives \(Z_{q-k}e^{i(q-k)\cdot b/K}\). At \(y\) the opposite phase gives the same answer by evenness of \(P_k\). There is no approximation of a random product in these identities.

\subsection{High derivatives of the lattice symbol}\label{inw:22.2}\label{sub:signal-2}

The ordinary Fourier transform of \(\Gamma_q\) at real \(p\) is \(1/D_q(p)\), where
\[
D_q(p)=\mu_q+2\delta^{-2}\sum_j c_j(1-\cos(\delta p_j))
           =2\delta^{-2}\sum_j(1-c_j\cos(\delta p_j)).
\]
Here \(c_j=\cos(hq_j/2)\). Set \(e_\pm=(1,\pm i)\), \(\alpha=|q|/K\), and use the complex \emph{bilinear} dot product. For each normalized power \eqref{eq:P15}, differentiation at a real \(p\) gives
\begin{equation}
\mathcal T_q(p,H_{j,\pm})=
        \frac{i^{-j}j!}{d_j}[t^j]D_q(p+t e_\pm)^{-1}.\label{eq:P21}
\end{equation}
This identity uses the derivatives at zero only. To estimate them, continue the finite trigonometric symbol, without needing absolute convergence of the Green sum at remote complex arguments.

For \(|p|\le2,\ |t|\le1-1/u\) the denominator differs by \(O(\delta^2)\) from
\[
\alpha^2+|p|^2+2t(p_1\pm i p_2).
\]
The quadratic term in \(t\) vanishes. The modulus of this affine expression is at least \(\alpha^2-(1-1/u)^2\ge c/u\). Hence the reciprocal error is \(O(u^2\delta^2)\) on this entire disk. The Cauchy coefficient loss \((1-1/u)^{-j}\) is bounded by a constant depending only on \(A_*\) up to \(j=J\), and \(j!/d_j\asymp(1+j)^{-1/4}\) by Stirling. This proves at once
\begin{equation}
\fit{
\mathcal T_q(p,H_{j,\pm})=
     \frac{i^j j!\,[2(p_1\pm i p_2)]^j}{d_j(\alpha^2+|p|^2)^{j+1}}
                     +O_*(\delta^2).
}\label{eq:P22}
\end{equation}
In particular at \(p=q/K\) the principal part is
\[
t_{j,\pm}(q)=\frac{i^j j!}{2d_j}
                                \alpha^{-j-2} e^{\pm i j\arg q}.
\]
At \(p=-q/K\) multiply by \((-1)^j\). At \(p=(q-k)/K,\ |k|<L\) the change in the principal part is \(O_*(L/K)\) by differentiation, using \(2|p|/(\alpha^2+|p|^2)\le1/\alpha\). The modulus of \(t_{j,\pm}\) lies between \(c_{A_*}(1+u)^{-1/4}\) and \(C_{A_*}\). The width \(1/u\) in \eqref{eq:P19} is needed even at exponential ridge, since the last angular order is proportional to \(u\).

\subsection{Simultaneous Gaussian test}\label{inw:22.3}\label{sub:signal-3}

View the parenthesis in \eqref{eq:P20} as a matrix on the coefficient vector in \eqref{eq:P18}, with rows indexed by \(q\). Normalize the row space by the average over \(\Lambda\). Within a given \(k\) there is at most one column per integer angular frequency, and similarly in the profile. Since \(Z_l\) is the discrete unitary Fourier transform of standard real Gaussians, \(\mathbb E\overline Z_l Z_{l'}=\mathbf1_{\{l=l'\}}\) on the frequencies in use. Thus the mean Gram is block diagonal in \(k\) with a separate profile block. Complex conjugate frequencies need no independence.

The continuous uniform area Gram of the principal unshifted terms on each block is diagonal by angular integration with entries \(\ge c_{A_*}(1+u)^{-1/2}\). In \(q/K\) the derivatives of these products are \(O_*(1)\) on a \(C/K\) neighborhood of the annulus. Boundary cells have total area \(O(1/K)\) compared to \(\asymp1/u\). Thus \(|\Lambda|\asymp K^2/u\) and the error of the discrete mean Gram in each entry is \(O_*(L/K+\delta^2)\), including \eqref{eq:P22}.

For every pair of random columns the averaged inner product is quadratic in the underlying real Gaussians. Its coefficient matrix has Hilbert--Schmidt norm at most \(C_{A_*}/\sqrt{|\Lambda|}\) since the two maps \(X\mapsto(Z_{q-k})_q\) are Fourier restrictions and the middle diagonal has entries of modulus at most \(C_{A_*}/|\Lambda|\). With one deterministic column use the same bound in second norm. Real and imaginary parts can be treated separately by symmetrization. For a real centered quadratic form \(X^\top H X-\operatorname{Tr}H\) with symmetric \(H\), its log moment generating function at either sign of \(c/\|H\|_{\rm HS}\) is bounded by a constant, by diagonalization and summing the squares after removal of the linear terms in \(-\log(1-2t\lambda_j)\). Thus the tail at \(u^3\|H\|_{\rm HS}\) is \(O(e^{-cu^3})\), sufficient also for a linear form. There are \(O_{A_*}((1+u)L^2)\) columns. A union bound gives simultaneous fluctuation \(O_*(1/K)\) per entry except with probability \(e^{-3u^2}\). Even multiplied by the whole column count the errors are \(o((1+u)^{-1/2})\) by \(K=L^{12}\) and large \(B\). This proves the Gram lower bound simultaneously, including after the choice of any field-dependent coefficients.

Equations \eqref{eq:P18} and \eqref{eq:P20} now give
\begin{equation}
\left(\sum_{q\in\Lambda}|W_q(0)|^2\right)^{1/2}
      \ge c_{A_*}\frac{\epsilon}{K(1+u)^{3/4}}-O_*(\epsilon/(K L))>K^{-6}.\label{eq:P23}
\end{equation}
This contradicts \eqref{eq:P10}. The only exceptional events were \eqref{eq:P4} and the Gaussian Gram fluctuation.

\subsection{Returning to the prescribed site}\label{inw:22.4}\label{sub:signal-4}

For a solution \(A f=c\delta_0^h\) on radius \(2/K\), the cutoff energy test gives
\begin{equation}
|f(0)|\le O_*\big(K\|f\|_{2,|x|\le2/K}+|c|\big).\label{eq:P24}
\end{equation}
Here and below \(O_*(\cdot)\) may include the logarithmic factors from \eqref{eq:P5}. Indeed take \(\chi_0=1\) near zero, supported through \(3/(2K)\), with gradient \(O(K)\), and test against \(\chi_0^2\bar f\). The bond expansion controls \(\|\nabla_h(\chi_0 f)\|_2^2\) up to \(C K^2\|f\|_2^2\) on the disk. The potential is absorbed by \eqref{eq:P4} and Young's inequality, since its form against \(\chi_0 f\) costs \(O_*(\epsilon)(\|\chi_0 f\|_2^2+\|\chi_0 f\|_2\|\nabla_h(\chi_0 f)\|_2)\) plus the mass term. The source costs \(|c||f(0)|\). Apply \eqref{eq:P5} after rescaling to the mesh \(Kh\), then absorb this last product by Young's inequality.

Apply \eqref{eq:P24} to \(W(0,\cdot)\), then to \(W(\cdot,y)\) for each \(y\), and to \(v\) at zero. Writing \(I=\{|x|\le2/K\}\), one gets
\[
|W(0,0)|\le O_*\big(K^2\|W\|_{2,I^2}+K\|v\|_{2,I}\big)\le O_*(K) .
\]
In the last inequality the norms use area \(h^2\) per variable. In \eqref{eq:P3} the pair measure costs the additional \(K^2/4\), as does the profile measure. Both weights are bounded below on these disks. Since \eqref{eq:P10} was impossible, the normalized right side is paid by \(O_*(K^7)\|W(x,x)\|_{2,x}\). Undoing \eqref{eq:P3}, including its small-\(D\) case, proves \eqref{eq:P2} and completes the proof of Lemma~\ref{lem:trace}.

\subsection{The exponential ridge required for a genuine mark}\label{inw:22.5}\label{sub:signal-5}

Take the chart with \(n=32N+O(1)\), counting inverse \(G=(4-A_{\rm hop}-d-\lambda[X])^{-1}\) with Dirichlet boundary, and central square \(D_0\) of side \(\lfloor n/4\rfloor\). On \(D_0\) consider all pair products of the columns \(F=G B_\partial Y\) and products \(G e_o\, F_j\), where \(B_\partial\) is the boundary hopping and the sketch \(Y\) has \(O_a(u^3)\) columns, \(\|Y\|\le 2e^{2au}\). Here \(a=100(a_0+100)\) for fixed requested Schur accuracy \(a_0>1\). Use a symmetric lift of each product, symmetrizing \(G e_o\otimes F_j\) with coefficient \(1/2\) in each orientation. The local operator \(A\) of \eqref{eq:P1} is \(N^2\) times the counting pencil, so the mixed slot contributes exactly \(v=F_j/2\). On the event of relative potential norm at most \(1/2\) against the Dirichlet kinetic form, \(\|G\|\lesssim n^2\). Consequently for any unit Euclidean coefficient vector all lifts and source profiles are bounded by \(e^{(5a+100)u}\). There is no lower bound on the smallest singular value of \(F\).

Use \eqref{eq:P2} with \(A_*=20a+100\). If \(\widehat G\) differs in operator norm by at most \(e^{-30au}\) and \(J_0\) denotes the same full product list formed with \(\widehat G\), the two product maps differ by at most \(e^{-24au}\) in counting operator norm. Use Cauchy over the polynomially many columns and the counting second norms for each factor, with \(\log n\le 6.5u+O(1)\). Thus, simultaneously for all coefficients \(c\),
\[
|(J_0 c)_o|\le \frac{u^{C_B}}N\|J_0 c\|_{\ell^2(D_0)}
                                      +e^{-15au}\|c\|_2 .
\]
With \(\eta=e^{-10au}\), \(P_{J_0}=J_0(J_0^\top J_0+\eta^2 I)^{-1}J_0^\top\) for real columns, divide by the ridge norm and take the supremum. Since \(0\le P_{J_0}\le I\),
\begin{equation}
\sqrt M\|P_{J_0}e_o\|\le\sqrt{M e_o^\top P_{J_0}e_o}
          \le u^{C_B}\sqrt M/N+\sqrt M e^{-5au}\le u^{C'_B}.\label{eq:P25}
\end{equation}
In particular this estimate is at the prescribed center and includes all products with one source factor. We next construct the required small family of columns.
\section{Moving the exterior Schur complement}\label{inw:23}\label{sec:map}
\subsection{Chart and boundary approximation}\label{inw:23.1}\label{sub:map-1}

Write \(N\) as in Section~\ref{sec:lattice}, \(n=32N+O(1)\), \(D_0\) as in Section~\ref{sub:signal-5}, \(Q\) for this Dirichlet square, and \(B_\partial\) for its boundary coupling to the exterior. Its norm is bounded by the degree and its number of columns is \(O(n)\). In this section put
\[
\nfit{
L_0=4-A_{\rm hop,Q},\quad A_X=L_0-d-\lambda[X],\quad G_X=A_X^{-1},\qquad
 S=B_\partial^\top G_X B_\partial,\quad v=B_\partial^\top G_X e_o,\quad g=G_X(o,o).
}
\]
The sign is \(E-H\). Use polynomial to mean a fixed power in \(u\), independent of the number of sites beyond \(\log M\le13u\) and the displayed bounds of Section~\ref{sec:lattice}. All exponents can be chosen after \(a_0\) and the fixed polynomial discard power. Statements for a single chart allow polynomially many applications by taking that power larger.

With failure \(\le e^{-4u^2}\) for large \(u\), one has
\begin{equation}
\|L_0^{-1/2}(d+\lambda[X])L_0^{-1/2}\|\le 1/8.\label{eq:P26}
\end{equation}
The sine modes have eigenvalues bounded below by \(c(j_1^2+j_2^2)/n^2\) and suprema at most \(C/n\). Hence \((L_0^{-1})_{jj}\lesssim\log(2n)\). The centered part in Hilbert--Schmidt norm has mean square \(\le C\lambda^2 n^2\log^2(2n)\), by independence. For a Gaussian Hilbert vector its \(L^p\) norm is at most \(C\sqrt p\) times its second norm for \(p\ge2\), by summing coordinate squares using Minkowski. Use \(p=10u^2\), the bound \(\lambda n\lesssim K^{-2}\), and \(|d|n^2\lesssim u K^{-4}\). A complex Euclidean displacement has form cost at most \(C\lambda n\log(2n)\) times its norm by Cauchy--Schwarz on the same coefficient matrices. The relaxed bound \(1/2\) implies \(\|G_X\|\lesssim n^2,\ |(G_X)_{ij}|\lesssim\log(2n)\) also for complex coordinates by a geometric series in the kinetic metric.

Let \(F=G_X B_\partial\). On the real relaxed domain,
\begin{equation}
s_{1+C m_1^3}(F|_{D_0})\le C n^2 2^{-m_1}.\label{eq:P27}
\end{equation}
Indeed for \(f=Fz\) the form on a cutoff of \(f\) in the interior equals the cutoff commutator error, bounded by \(C R^{-2}\|f\|_{2,\mathrm{outer}}^2\) across a gap of \(R\) lattice steps. This follows by taking real parts on each bond in the difference with the equation tested against the squared cutoff. Thus the inner gradient costs \(C/R\) times the outer second norm. Across \(m_1\) successive gaps of order \(n/m_1\) impose mean zero on inner boxes of side \(cR\) at each step. The box Poincaré inequality by telescoping along the two axes gives reduction at least two in second norm for small fixed \(c\), with total codimension \(O(m_1^3)\). The singular value bound follows by the minimax formula. Bounded gaps require at most the original boundary rank.

Take \(a=100(a_0+100)\), \(m_1=C_a u\) rounded up so the remainder is \(\le e^{-10au}\), \(r_1=O_a(u^3)\) for the rank, capped by the boundary dimension. For a real standard Gaussian sketch \(Y\) with \(r_1\) columns, except with probability \(O(e^{-au})\) jointly with \eqref{eq:P26}, there exists \(T\) with
\begin{equation}
\|Y\|+\|T\|\le 2e^{2au},\qquad
            \|F|_{D_0}-(F|_{D_0})YT\|\le e^{-5au}.\label{eq:P28}
\end{equation}
Use the right singular frame \(V\) through \(r_1\) and take \(T=(V^\top Y)^{-1}V^\top\). Conditional on \(X\), the least singular value of \(V^\top Y\) is below \(b\) with probability \(\le C r_1^{3/2} b\), by projecting one column onto the complement of the others and using a coordinate of a minimizing vector of modulus at least \(r_1^{-1/2}\). The squared Hilbert--Schmidt mean bounds \(\|Y\|\). Apply \eqref{eq:P27} on the remaining directions. If the inverse is changed by \([q]\) on \(D_0\) in the pencil, the error on the left for the \emph{same} sketch and \(T\) is multiplied on the left by \(I-G'_{D_0 D_0}[q]\) by the resolvent identity.

Approximate \(G_X\) by the Neumann sum in \eqref{eq:P26} through degree \(Cau\) between the two inverse kinetic square roots. The norm error is \(\le e^{-30au}\) with \(C\) large on the relaxed domain. Use \(\widehat G,J_0,P_{J_0},\eta\) of Section~\ref{sub:signal-5} with that sum, and
\begin{equation}
H=P_{J_0}e_o,\qquad b=-\sqrt M\,H,\qquad
            L_b=\operatorname{div} b-X^\top b .\label{eq:P29}
\end{equation}
Extend by zero outside \(D_0\). By \eqref{eq:P25}, \(\|b\|\) is polynomial on the prior good event. This uses \eqref{eq:P26}, the simultaneous chart inequality and the prior sketch size bound. The singular frame and right inverse of \eqref{eq:P28} are used only to test the boundary response later. The entries of \(b=N_1/D_1\) have a common real positive denominator by the ridge and a degree bounded by a polynomial, independently of \(n\). The polynomial \(D_1^2 L_b\) has the same kind of degree bound.

\subsection{Dimension-independent regular domains}\label{inw:23.2}\label{sub:map-2}

We prove a bound on actual Gaussian rotations because a small Euclidean ball at the center does not control an actual future Gaussian increment.

First, for a vector polynomial \(R\) of degree at most \(j\ge1\) on standard Gaussian \(W\), let \(p(t)=\Pr(\|R(W)\|>t)\). Then
\begin{equation}
p(C^j t)\le 2p(t)^2.\label{eq:P30}
\end{equation}
Indeed for independent \(U\) rotate \(W\) into \(W\cos\theta+U\sin\theta\). For fixed \(W,U\), if the norm is at most \(t\) on a quarter of the circle, its value at zero is \(\le C^j t\). Project onto the unit direction there and multiply by \(e^{ij\theta}\). Choose \(2j+1\) points from the small set within a semicircle, separated by \(c/j\), by successively deleting short arcs. In their order the Lagrange denominators are at least \((c'/j)^{2j}l!(2j-l)!\ge c_1^j\). This proves the assertion by interpolation. Otherwise on at least half of the angles both the value and its quarter-turn value exceed \(t\). The two arguments are independent normals for any fixed angle, proving \eqref{eq:P30}. In particular \(p(t)\le1/8\) implies \(\|R\|_{L^2}\le(Cj)^{Cj}t\) by summing the dyadic iterations \(p(C^{lj}t)\le 4^{-2^l}/2\), first to \(2^l\asymp j\) and then the tail. Also \(u^{Cj}t\) suffices for failure \(e^{-6u^2}\) by \(O(\log u)\) iterations.

Fix any polynomial-size family of Hilbert-valued polynomials \(P\) of polynomial degrees \(d_1\), including \(D_1,N_1,D_1^2 L_b\) for fixed \(Y\). There is a retained set of \(X\) of any prescribed inverse-polynomial discard cost such that, with probability \(1-e^{-3u^2}\) over independent standard normals \(W,U\), simultaneously for this family,
\begin{equation}
\fit{
\begin{gathered}
\|P((X\cos\alpha+W\sin\alpha)\cos z+U\sin z+v')-P(X)\|
        \le \tfrac1{10}\|P(X)\|,\\
 |\alpha|\le R^2,\ |z|\le R,\ \|v'\|\le10R .
\end{gathered}
}\label{eq:P31}
\end{equation}
Here \(R=u^{-C_1}\), \(\alpha\) real, \(z,v'\) complex, and fixed multiples of the bounds can be allowed by decreasing \(R\).

For the proof first rotate just the pair \(X,W\). On any orbit the squared norm of \(P\) on the real circle is a trigonometric polynomial of degree at most \(2d_1\). Apart from the identically zero case, exclude angular distance \(s_0=u^{-C}\) about arguments of its at most \(4d_1\) roots after clearing negative powers, omitting roots at zero. By rotation invariance this costs \(O(d_1s_0)\) in joint probability. On a real interval of radius \(c s_0/(1+d_1)\) about a retained angle the norm stays within a factor two, by multiplying the ratios of the individual factors. The coefficients in \(t\) of
\[
(1+t^2)^{d_1} P\left(X(1-t^2)/(1+t^2)+W\,2t/(1+t^2)\right)
                   =\sum_{j=0}^{2d_1} A_j(W)t^j
\]
therefore cost \(u^{Cj}\|P(X)\|\) at the recentered origin. One way to see this is to bound each scalar projection of the polynomial on the rescaled real interval by its Chebyshev expansion. Each coefficient there is at most twice the supremum by cosine integration. On a complex disk of radius \(c/(1+d_1)\) at zero in rescaled units, each Chebyshev polynomial through degree \(2d_1\) has bounded modulus by the cosine formula. Cauchy on this disk gives the claim for \(j\ge1\), and \(A_0=P(X)\).

Take \(s_0\) small enough and use Markov to obtain the coefficient bounds with conditional \(W\)-probability at least \(7/8\) for all retained \(X\). Since \(A_j\) has degree \(\le j\) in \(W\), \eqref{eq:P30} gives \(\|A_j\|_{L^2(W)}\le u^{Cj}\|P(X)\|\) with an increased fixed exponent. For \(l\le j\) the \(L^2\) norm of its \(l\)-th derivative tensor in Hilbert--Schmidt norm is bounded by \(j^{l/2}\|A_j\|_2\). Indeed in the orthonormal Gaussian Hermite basis, differentiating a coordinate of degree \(n\) multiplies by \(\sqrt n\) and lowers its degree by one. Sum over all ordered lists of \(l\) coordinates. Apply this to the tensor at \(W\cos\theta+U\sin\theta\). Every Fourier coefficient has this same \(L^2\) bound by Jensen. Apply \eqref{eq:P30} to those coefficient polynomials starting at four times this bound and take a union over the polynomially many indices. Even for complex \(a_1^2+a_2^2=1,\ |a_i|\le4\), the trigonometric expansion at \(a_1W+a_2U\) costs at most \(8^j\) per term by the powers of \(a_1\pm i a_2\). A further displacement of bounded norm in this argument of \(A_j\) is allowed by Taylor expansion through degree \(j\). Thus all these evaluations for \(j\ge1\) cost \(u^{C'j}\|P(X)\|\), with conditional failure at most \(e^{-4u^2}\).

For \(|z|=R\) use \(\cos\theta=\cos\alpha\cos z\) near one, so \(|\sin\theta|\asymp R\) since \(\sin^2\theta=\sin^2 z+\sin^2\alpha\cos^2 z\). Take \(a_1=\sin\alpha\cos z/\sin\theta,\ a_2=\sin z/\sin\theta\) and displacement \(v'/\sin\theta\). Now \(t=\sin\theta/(1+\cos\theta)=O(R)\). Sum the bounds on \(A_j\) and divide by \((1+t^2)^{d_1}\). A sufficiently large \(C_1\) gives \eqref{eq:P31} on the circle and hence on the disk by the maximum principle. For the form \eqref{eq:P26} also require the fresh directions to have a polynomial bound on their relative forms. The same Gaussian moment estimate as for \eqref{eq:P26} gives this with room in the stated failure exponent. The form remains below \(1/4\) along \eqref{eq:P31} for retained centers, on increasing \(C_1\).

For the central divergence, use the same real-angle estimate on the polynomial on pairs
\[
(-X\sin\theta+W\cos\theta)^\top N_1(X\cos\theta+W\sin\theta).
\]
The central value costs \(u^C\|N_1(X)\|\) by a one-dimensional Gaussian tail given \(X\). The derivative at zero is of degree at most two in \(W\). Applying \eqref{eq:P30} as above gives that same bound in conditional second norm with an increased power. For the denominator use its first derivative at zero. Differentiate their quotient, then take conditional expectation. The term with \(W^\top (Db)W\) integrates to \(\operatorname{div}b\), giving \(|L_b(X)|\le u^C\|b(X)\|\). Thus \eqref{eq:P31} controls both \(b\) and \(L_b\) holomorphically on a tube of polynomial radius about the retained rotations. An identically zero polynomial requires no test. Other polynomial zero sets have Gaussian measure zero by induction in the coordinates. All exceptions so far are under the joint prior by first fixing the sketch for this argument, with constants independent of its coefficients. There is no bound on the number of microscopic sites in a derivative estimate.

\subsection{The actual flow}\label{inw:23.3}\label{sub:map-3}

On a working domain impose the relative form bound and the holomorphic bounds on \(g,b,L_b\) with polynomial thresholds on a complex ball of small fixed fraction of the radius in \eqref{eq:P31}. Use a tighter inner domain with larger radii. Take thresholds with fixed margins, so \eqref{eq:P31} and \eqref{eq:P26} give the inner conditions with room left for smaller rotations and small displacements. These are Borel tests by compact subballs and countable dense sets, requiring in particular that the denominator stay away from zero on the indicated compact balls. A relative lower bound by a fixed fraction of its central value suffices.

Write \(\Phi_t\) for the flow of \(b\) and put
\begin{equation}
c(t)=\exp(-\int_0^t g(\Phi_s X)\,ds),\qquad
 \int_0^{\tau} c(t)^2\,dt=\frac{y}{1+yg(X)},\qquad \Theta_y X=\Phi_\tau X .\label{eq:P32}
\end{equation}
For \(|y|\) below a sufficiently small inverse polynomial, these have uniform holomorphic extensions on smaller domains with \(\tau=y+O(u^C |y|^2)\), \(\|\nabla_X\tau\|\le u^C|y|^2\). Indeed Cauchy on complex lines bounds operator derivatives by polynomial costs. Picard iteration on a smaller time disk is a contraction and so is inversion of the scalar integral with leading derivative one. The map moves only \(D_0\) coordinates, has displacement and norm of the derivative of the displacement \(\le u^C |y|\), and is injective on the real inner domain. Any two preimages would be within twice the displacement, inside a common ball of invertibility by contraction. The same argument gives inverse coverage with room on a smaller inner output domain. Its real Gaussian log Jacobian is
\begin{equation}
\int_0^\tau L_b(\Phi_s X)\,ds+\log(1+\nabla_X\tau\cdot b(X)).\label{eq:P33}
\end{equation}
Use the ordinary flow Jacobian and \(\partial_t\Phi_t=(D\Phi_t)b(X)\), then the rank-one determinant identity. This logarithm extends holomorphically at cost \(u^C|y|\). These estimates include all displacements on the real interval and avoid any dimension factor in the determinant.

For the Schur comparison now impose \eqref{eq:P28} at the real \emph{starting field of the map}. Since \(\partial_t A_{\Phi_t X}=[H]\), it suffices to replace \(H\) by \(e_o\) in differentiating \(S,v\), but no replacement is made in \(g\). The ridge identity \(\|J_0^\top(I-P_{J_0})\|\le\eta/2\) follows by evaluating \(\eta^2 s/(s^2+\eta^2)\). The true product error is \(\le e^{-24au}\) as in Section~\ref{sub:signal-5}. Thus on boundary sketch pairs and mixed pairs the test error is \(\le\eta\). Restoring the two slots by \(T\) costs at most \(4e^{4au}\) and polynomial factors. The propagated sketch error in \eqref{eq:P28} is at most \(e^{-5au}(1+C n^2\|q\|_\infty)\) for the diagonal change \([q]\) along the flow. The other factor in a product has norm at most \(C n^2\) up to this error. As \(\|H-e_o\|\le2\), all these errors in operator norm are \(O(e^{-au})\). We get
\[
\dot S=-vv^\top+O(e^{-au}),\qquad \dot v=-gv+O(e^{-au}).
\]
Inserting \(v(t)=c(t)v(0)+O(e^{-au})\) and using \eqref{eq:P32} gives
\begin{equation}
\left\|S(\Theta_y X)-B_\partial^\top
               (A_X+y e_oe_o^\top)^{-1} B_\partial\right\|\le e^{-a_0 u}.\label{eq:P34}
\end{equation}
This is the rank-one formula with the original \(g(X)\). For \(H-E\) use the opposite sign. The accuracy is uniform over these real \(y\). For the joint density calculation the sketch approximation is retested after smoothing by domination. Neither inverse coverage nor the Jacobian estimate uses \eqref{eq:P28} along the rotated set.

When \(N<K^{100000}\), \(\sqrt M\le 2K^{100002}\) for large \(u\). One uses the translation \(-\sqrt M y e_o\) on standardized coordinates. The Jacobian estimate needs only the central coordinate bound, including polynomially many pins with polynomially small shifts. The pencil change is literal. No local inverse is required to establish this identity as a change of operators.
This proves Proposition~\ref{pr:chart}.\hfill\(\square\)

\clearpage
\edgepart{Linear time and the lower bound}\label{part:5}
\section{Schedule for the lower bound}\label{inw:24}\label{sec:schedule}
We now prove Proposition~\ref{pr:lower}. Throughout this part
\(T=c_*u\), \(d\to0\) and \eqref{eq:meshbudget} hold. As in Part~\ref{part:1},
the constant in \(O_*(b)\) may depend on the fixed orders and
margins and is independent of \(u\). The row
moment \(J_0\) in \eqref{eq:F20} is bounded. To distinguish it from
the cost \(J_0\) introduced in \eqref{eq:D3}, we specify the row
moment whenever both quantities occur. A separate fixed number
\(J_{\rm ref}\) controls the mesh. The actual logarithmic volume is
\begin{equation}\label{eq:realvolume}
\begin{aligned}
 p&=1+\log L_{\rm host}^2=10T+\log M-\log u+1+o(1),\\
 T&\le p\le C_J T,\qquad C_J=11+2J_{\rm ref},\qquad
 \ell_T/L_{\rm host}\sim u e^{-9T/2}.
\end{aligned}
\end{equation}
The quantity \(\log M/(2T)\) may vary. We retain its value in
all shifts and use only the upper bound in costs. Thus the
estimates of Part~\ref{part:1} apply in physical coordinates once the fixed
error is small enough. The difficulty is to reach these estimates
on the whole volume. There can be a few tiles where the cost of
matching the local proposals is of order \(u\). Keeping just the
rank bound of \eqref{eq:W2} on such a tile would use too many
directions at a return.

We decide in advance which tiles can be difficult, using the
displacement costs alone. Each primary square maintains the two
possible choices for each of its nearby tiles. The unmarked choice
leaves a signed low-rank matrix as before. The marked choice leaves
a real diagonal with controlled mass. Both choices must work for
the \emph{same} Gaussian field. We combine the local registers only
after assigning all the proposals. The word marked in this part
refers to these delayed diagonal corrections. There are no absorbers
in the proof of the lower bound.

At a deterministic time \(i\) we move each outstanding diagonal
to a separated set of sites. Later we vary the physical Gaussian
field around these sites using Proposition~\ref{pr:chart}. A bound
on exterior products controls the resulting determinant uniformly
in the unknown base point of a section of Gaussian space. The loss
of volume is paid using a list of large, well-separated responses
to a failure. The full successful component is then restored with
a trace norm bound on the change of the analytic square. The
ordering of stops and the final induction are given in
Section~\ref{sec:joint}.
Use the even host of Proposition~\ref{pr:lower} and
\eqref{eq:clock}--\eqref{eq:optical}. With corrections outstanding,
\(H_s\) denotes the reference matrix and \(R_\beta=[\sqrt{\beta_s y}]\).

Use \(\mathfrak d=u^{.0001}\), also written \(D\) below. The warm construction ends at \(s_w=60\log u\). Before any test of the corrections insert the deterministic time \(i\), and two size cutoffs, by
\begin{equation}
\fit{
\epsilon=10^{-10},\quad L=u^{2\epsilon},\quad i=u^{3\epsilon},
 \quad H_0=u^{4\epsilon},\quad J_0=u^{6\epsilon},\quad \sigma=e^{-J_0}.
}\label{eq:D3}
\end{equation}
The symbol \(L\) in this part has no volume meaning, and \(J_0\) here is a logarithmic cost. In particular \(\sqrt i+\log u=o(L)\) and \(L=o(i)\). All choices are asymptotic. The large number of levels below is a fixed integer, with no suggestion of practicable numerical sizes.

The ordinary times \(v_l\) run from \(\mathfrak d^{1.3}\) through \(v_H=u\mathfrak d^{-.04}\) in \(10^8\) equal steps on the logarithmic scale. Use the following 500 further times,
\begin{equation}
\fit{
\begin{gathered}
 t_0=v_H,\qquad t_s=t_0\mathfrak d^{.00006s},\qquad
 a_s=\mathfrak d^{-.00004s},\qquad R_s=\theta a_s t_s/1000,
 \qquad k_*=\lfloor u\mathfrak d^{-.05}\rfloor .
 \end{gathered}
}\label{eq:D4}
\end{equation}
Here \(\theta>0\) is fixed sufficiently small. Times may be rounded as in Section~\ref{sec:returns}. At a late test write \(t=t_s,\ R=R_s,\ k\asymp k_*/\log u\). Two margins used below are
\begin{equation}
kR\gtrsim_* u^2\mathfrak d^{-.08998}/\log u,\qquad
 J_0(1+\mathcal H)=o(kR),\qquad \mathcal H=u^2\mathfrak d^{-.3}.\label{eq:D5}
\end{equation}
For \(b_s=\theta a_s t_s\), \(b_0=t_0\), we also have
\begin{equation}
J_0\big(1+b_{s-1}+\log u+\sqrt t+t/\sqrt u+t\sqrt{k_*/u}\big)=o(R).\label{eq:D6}
\end{equation}
For instance \(b_{s-1}/R=O_\theta(\mathfrak d^{-.00002})\) and \(6\epsilon<2\cdot10^{-9}\). Keeping \eqref{eq:D6} is important when small polynomial factors of the old site count become subexponential factors.
\section{Costs of a sequence of delayed returns}\label{inw:25}\label{sec:returns}
We first give the deterministic rule for delaying a component and estimate its cost. A vertex is a square made up of a fixed power of \(\log u\) primary tiles, called a supertile. It has a nonnegative charge \(B_A\), measurable at \(s_w\), with each positive charge at least \(D^{1.4}\). Use \(\mathcal X_0=\{A:B_A>0\}\), \(B(S)=\sum_{A\in S}B_A\). As proved in \eqref{eq:L9}, for every deterministic set \(S\),
\begin{equation}
\mathbb E[\mathbf1_{\{S\subset\mathcal X_0\}}\exp(a B(S))]
        \le e^{o(|S|)}\qquad (a=1/64).\label{eq:R1}
\end{equation}
The unmarked rank sum over \(S\) is at most \(D^{.000016} B(S)\), improved to \(D^{-.00018}B(S)\) when \(B(S)\le uD^{-.0105}\). The marked corrections are diagonal. At each ordinary test we use the following lower bound for the Gram eigenvalues in the surviving list space, proved in \eqref{eq:L43}. For a list of length \(k\) at time \(v\) it suffices that the eigenvalues be at least
\begin{equation}
\exp[-C_*(1+\log u+\sqrt v+v\sqrt{k/u})].\label{eq:R2}
\end{equation}
Use \(k_0\asymp k_*/\log u\) for the retained late dimension. The probability estimate for the forest below uses only \eqref{eq:R1} and the ordinary joint failure bound \eqref{eq:R6}, which will be checked on the same stopped evolution in Section~\ref{sub:joint-4}. The proof is a backward count of the type in \cite[\S~29.3, (29.7)--(29.10)]{bulk}. We give the count because the thresholds and number of steps are different.

\subsection{A bounded schedule}\label{inw:25.1}\label{sub:returns-2}

Take
\begin{equation}
\fit{
\begin{gathered}
 H=10^8+1,\qquad \rho=(10000-.04-1.3)/(H-1),\\
 T_\ell=D^{1.3+\rho(\ell-1)},\quad U_\ell=T_\ell D^{.00012},
 \quad \delta=(\log u)^{-2},\quad 1\le\ell\le H,\\
 t_0=T_H=uD^{-.04},\qquad k_*=\lfloor uD^{-.05}\rfloor,\\
 N_{\rm d}=500,\qquad
 t_s=t_0D^{.00006s},\qquad W_s=t_sD^{.00008},\qquad
 a_s=D^{-.00004s}\quad(1\le s\le N_{\rm d}).
 \end{gathered}
}\label{eq:R3}
\end{equation}
Round up all times to the same grid of unit steps starting after the warm preparation, using the prescribed real scales before rounding in the powers and thresholds. All ratios below thus have relative \(1+o(1)\) errors. In particular \(0<\rho<.00010\), and every ratio of consecutive times tends to infinity. The large but fixed number \(H\) avoids any need to keep the restart constants uniform in the number of jumps. The last time is \(j=t_{500}=u D^{-.01}=o(T)\).

Use the tests in Section~\ref{sub:common-path-5} with \(\theta\) a sufficiently small fixed number for the ordinary levels and \(\theta_s=\theta a_s\) on the late rounds. Write
\[
L_0=T_H,\quad L_s=\theta_s t_s,\quad R_s=L_s/1000.
\]
For any fixed logarithmic power \(p\), uniformly in the finite schedule,
\begin{equation}
\fit{
\begin{aligned}
 L_{s-1}/R_s&=O_*(D^{-.00002}),&
 a_s^2t_s&\gtrsim uD^{-.05},\\
 R_s/k_*&\gtrsim_* D^{.01002},&
 \sqrt{k_*/u}/a_s&\lesssim D^{-.005},\\
 k_0R_s&\gtrsim_* u^2 D^{-.08998}/\log u\gg T,&
 (\log u)^p\big(L_{s-1}+\sqrt{t_s}+t_s/\sqrt u+\log u\big)&=o(R_s).
 \end{aligned}
}\label{eq:R4}
\end{equation}
The first line also implies \((\log u)^p\) times the logarithmic loss in \eqref{eq:R2} is \(o(R_s)\) at \(k=k_*\), by the second line.

Use ordinary charts of side comparable to \(T_\ell\), taking lists \(k_\ell\asymp_* T_\ell\) as in Section~\ref{sub:propagate-6}. For a late round take charts of side comparable to \(t_s\) but \emph{truncate} the selected list to \(k_*\). This distinction makes the bound on the supremum of a witness automatic from \(e^{o(R_s)}\). To see the uniformity, use \(\eta_s=\theta_s/10^5\) in Section~\ref{sub:propagate-6} with the range extension in Section~\ref{sub:joint-4}. The allowed radii in the proof can be taken in steps of 20 up to \(c_*\eta_s t_s\). The exponential annular inequality there pays the \(O(\log u)\) losses since \(\eta_s t_s\gg\log u\). There are \(\gg k_*\) radii by \eqref{eq:R4}, after the fixed source omissions. The doubling search moves at most \(O(t_s)\) times at step \(O(1/t_s)\) with small fixed constant. Hence the same deterministic family of \(O(t_s^4)\) disks or singletons works, with masses \(\gtrsim t_s^{-2}\). One can enlarge to unions of predetermined cells of side \(o(1/t_s)\) by using the internal margin in the disk choice, and singletons when the mesh is larger. This verifies the available lists for a normalized witness as in Section~\ref{sub:common-path-5}. A global list union has logarithmic cost \(O_*(T+k\log u)\), with \(k\log u=o(u)\) even at \(T_H\). The \(O(T)\) term is absent on a single polynomial comparison square.

\subsection{Static selection, actual tests and ordinary failure}\label{inw:25.2}\label{sub:returns-3}

Apply the same selection to all vertices of \(\mathcal X_0\), including zero actual displacements. At level \(\ell\) in the static construction join the vertices of \(\mathcal X_{\ell-1}\) at distance \(\le e^{11T_\ell}\). Retain whole components of weight \(>\delta U_\ell\) to make \(\mathcal X_\ell\). Mark \(\mathcal C=\mathcal X_H\) for the warm installation. The actual process starts again at \(\mathcal X_0\). At an ordinary level use edges of distance \(\le e^{10T_\ell}\) and add that level's static edges between marked vertices. Keep without testing every part meeting \(\mathcal C\) or having weight \(>U_\ell\). All other parts are eligible. Restore them on success, keeping every failed part. At a late round join all remaining vertices at distance \(\le e^{10t_s}\). Test precisely parts of weight \(\le W_s\), with the last round testing all. A late failure stops the process. A zero change can always pass when tested. Every decision concerns the whole component. Graph edges have no effect on the matrix.

This uses exponential radii even at the first level since \(T_1\gg\log u\). Consecutive times increase by diverging factors, so all earlier links between surviving vertices persist, including the static links at a transition to a late round. Adjacent active vertices within any fixed number of tile layers joined at the first graph. Consequently all active vertices in a comparison window around a required chart belong to its component, including those at roots in inactive tiles. This observation uses that the largest chart and its \(O(u)\) enlargement fit within a fixed number of tile layers. This requires counting all vertices of positive charge. Future charts near a survivor are at distance at least \(e^{9.9v}\) from every restoration at time \(v\). This is enough for the remote error in Section~\ref{sub:common-path-6}, since \(e^{T_1}\gg u\).

At an eligible ordinary test the local unmarked cost is bounded by \(U_\ell\le uD^{-.03988}=o(uD^{-.0105})\). In particular the real rank and sum of individual ranks fit
\begin{equation}
r_\ell\lesssim_* T_\ell D^{-.00006}=o(T_\ell/\log u),\qquad
 \sum_{\ell\le H}r_\ell/u\lesssim_*D^{-.04006}=o(1).\label{eq:R5}
\end{equation}
The ordinary lists and thresholds are fixed by the time of the initial assignment. We stop monitoring a list when its nearby charged tiles cease to survive.

For any \(q\) eligible parts specified at the incoming time \(i\), the probability of reaching their ordinary tests with the current common guards and all \(q\) failures is, conditional on that history, bounded by
\begin{equation}
\exp\{-b q T_\ell^2/\log(2+T_\ell)\}\label{eq:R6}
\end{equation}
for a fixed \(b>0\). To apply Section~\ref{sub:common-path-5}, \(i=o(T_\ell)\) allows the Gaussian interval starting at \(\theta T_\ell\). Logarithmic entry bounds are \(o(T_\ell)\), and \eqref{eq:R2} costs \(o(T_\ell)\) uniformly. Each component has polynomially many tiles by \eqref{eq:R1}'s positive floor and eligibility alone. Separation is \(>e^{10T_\ell}\), so the native rows, label packing, frozen changes and simultaneous Gaussian coordinates meet the requirements of that argument. The quotient net per part has log cardinality
\(O_*(T_\ell(1+r_\ell)+\log u)=o(T_\ell^2/\log(2+T_\ell))\)
by \eqref{eq:R5}. The Gaussian exponent uses \(\gtrsim T_\ell/\log(2+T_\ell)\) directions, sufficient with this net. The bounds are for the intersection with common estimates through the test. No future guard is imposed in \eqref{eq:R6}. The unconditional costs of the Gaussian cutoffs and local native gauge tests are charged outside \eqref{eq:R6}, as in Section~\ref{sub:common-path-5}. This is why we need the Gram estimate \eqref{eq:R2} on the common path.

\subsection{A uniform forest bound}\label{inw:25.3}\label{sub:returns-4}

Call a component incoming just after constructing the current graph and before testing it. For a deterministic nonempty \(S\) of tiles to be incoming at level \(r\) in the combined schedule, all earlier partitions restricted to \(S\) must be the true earlier components there. Every outside vertex once joined to one of its vertices would have survived and remained connected. In particular those restricted partitions, their eligibilities and the weight restrictions at earlier late rounds can be prescribed using the warm data. Write \(m(v,S)\) for the number of earlier parts at time \(v\), \(q_\ell(S)\) for the number of eligible parts at an earlier ordinary time, and put
\[
F_r(S)=\sum_{\ell\le H,\ \ell<r}
 q_\ell(S) T_\ell^2/\log(2+T_\ell),\qquad A_r(S)=aB(S)+bF_r(S).
\]
An earlier ordinary part meeting \(\mathcal C\) contains an entire static part of that level of weight \(>\delta U_\ell\). Indeed all vertices of that static part are marked since later static decisions concern whole components, and its edges were added in the actual graph. An ineligible part disjoint from \(\mathcal C\) has weight \(>U_\ell\). Earlier late survivors must exceed their test threshold on a continuing event. Therefore
\begin{equation}
m(T_\ell,S)\le B(S)/(\delta U_\ell)+q_\ell(S),\qquad
 m(t_s,S)\le B(S)/W_s.\label{eq:R7}
\end{equation}
The latter bound is only for earlier late rounds. Check agreement of actual and prescribed incoming parts at the start of each ordinary leg before exposing its fresh increments. All eligible prescribed parts must fail. Integrating \eqref{eq:R6} backwards, retaining the warm-measurable restrictions and dropping later success indicators, bounds the probability for this set on the reached estimates by \(e^{-bF_r(S)}\) conditional on the warm history. Neither a decoupling of \(S\) from the chosen mask nor a bound on an adaptively selected tuple after its test is required.

Let \(d_{\rm tile}\) denote maximum index distance. On the necessary warm restrictions define
\[
\mathcal D(S)=6\min_{\mathcal T}\sum_{\{x,z\}\in\mathcal T}
                  \log(1+d_{\rm tile}(x,z)).
\]
Take spanning trees of first parts and then join earlier parts into the next ones with at most one edge per earlier part in total. The log cost of an edge at \(v\) is \(O(v)\), also for the static edges. With \(T_{H+1}=t_1\), \eqref{eq:R7} gives
\begin{equation}
\fit{
\begin{aligned}
 \mathcal D(S)
 &\le C T_1 |S|+C\sum_{v< v_r}m(v,S)v_{\rm next}\\
 &\le C T_1 |S|+
 C B(S)\left(\sum_{\ell\le H}\frac{T_{\ell+1}}{\delta U_\ell}
          +\sum_{s<500}\frac{t_{s+1}}{W_s}\right)
 +C F_r(S)\max_{\ell\le H}\frac{T_{\ell+1}\log(2+T_\ell)}{T_\ell^2}.
 \end{aligned}
}\label{eq:R8}
\end{equation}
The first coefficient relative to \(B(S)\) is \(O(D^{-.1})\). The two sums are \(O_*(H(\log u)^2D^{-.00002}+500D^{-.00002})=o(1)\). The maximum is \(O_*(D^{.00010-1.3}\log u)=o(1)\). Thus \(\mathcal D(S)\le A_r(S)/4\) uniformly for large \(u\), including a singleton with cost zero.

For \(\Gamma>0\) the probability that \(S\) is incoming and \(A_r(S)>\Gamma T\), on reached guards, is at most
\begin{equation}
\fit{
\begin{aligned}
 &{\mathbb E}\,[{\bf1}_{\mathcal W}{\bf1}_{S\subset\mathcal X_0}
           e^{aB(S)-A_r(S)}
           {\bf1}_{\{A_r(S)>\Gamma T,\ \mathcal D(S)\le A_r(S)/4\}}]\\
 &\hspace{1cm}\le \exp[-\mathcal D(S)-\Gamma T/2
                         -a H_{\rm act}|S|/4+o(|S|)] .
 \end{aligned}
}\label{eq:R9}
\end{equation}
Split the exponent \(A_r/4+A_r/2+A_r/4\) and use \eqref{eq:R1}. A doubled walk of a deterministic minimizing tree has \(2(|S|-1)\) steps of weights \((1+d_{\rm tile})^{-3}\). These weights have uniformly bounded row sum \(C_0\) on the two-dimensional periodic grid. The visited set determines \(S\), so at size \(n\) the sum of \(e^{-\mathcal D(S)}\) is at most \(C e^{12T}C_0^{2(n-1)}\). Taking e.g. \(\Gamma=4(A+20)\), \eqref{eq:R9} summed over all sizes and levels costs at most \(e^{-(A+3)T}\). This argument may stop \emph{before} testing the first violating incoming component, since only earlier legs are used.

We have proved simultaneously on continuing histories up to this negligible exception
\begin{equation}
\mathcal D(S)\le\Gamma T/4,\quad
 B(S)+F_r(S)\le C_A T,\quad |S|\le C_A T D^{-1.4}.\label{eq:R10}
\end{equation}
Moreover \emph{all deterministic sets} satisfying the first bound form a family of size at most \(e^{C_F T}\). Indeed \(n\le1+\Gamma T/(24\log2)\) and the doubled-walk bound applies after multiplying by \(e^{\Gamma T/4}\) and summing those sizes. Here \(C_F\) depends on \(\Gamma\) and the fixed grid constants alone. In particular one can choose the required late-test failure power before choosing \(c\), without needing it to depend on the test exponent \(b\).

\subsection{How much unmarked cost survives}\label{inw:25.4}\label{sub:returns-5}

Fix \(S\) reaching a late round under \eqref{eq:R10}. Set \(E_\ell=B(S\setminus\mathcal X_\ell)\), \(E_0=0\). At any ordinary level the diameter of a simple path of ordinary edges within \(S\) is at most
\[
C|S|\big(u^{O(1)}+e^{10T_\ell}\big)<e^{11T_\ell}.
\]
This follows from \eqref{eq:R10} and \(T_1\gg\log u\). Hence in an unmarked actual part \(P\) every vertex of \(P\cap\mathcal X_{\ell-1}\) belongs to the same static component before pruning, if this intersection is nonempty. In a part meeting \(\mathcal C\), follow a path to the first marked vertex. The initial segment uses only ordinary edges. A vertex present in the static graph at the start of that segment survives the pruning since it is joined to a marked vertex. No bound on the diameter of an entire chain of additional marked links was used in this argument.

Thus a marked part adds no new cost to \(E_\ell\). In an unmarked ineligible part \(B(P)>U_\ell\), either there is no new loss or all newly lost vertices have weight at most \(\delta U_\ell<\delta B(P)\). Its contribution is at most \((1-\delta)^{-1}B(P\setminus\mathcal X_{\ell-1})\) in either case. An eligible part contributes at most \(U_\ell\) and must have failed. Consequently
\[
E_\ell\le(1-\delta)^{-1}E_{\ell-1}+q_\ell(S)U_\ell .
\]
Since \(H\) is fixed, \((1-\delta)^{-H}=1+o(1)\). Whenever \(q_\ell(S)>0\), \(T_\ell\ge D^{1.4-.00012}\), because one vertex already costs more than \(H_{\rm act}\). Thus
\begin{equation}
\fit{
\begin{aligned}
 B(S\setminus\mathcal C)
 &\le(1+o(1)) F_r(S)
       \max_{\ell:q_\ell>0} \frac{U_\ell\log(2+T_\ell)}{T_\ell^2}\\
 &\le C_A T(\log u) D^{-1.4+.00024}\le uD^{-1.2}.
 \end{aligned}
}\label{eq:R11}
\end{equation}
Use zero for an empty maximum. This is also a bound for every required local unmarked window by first-level adjacency. By \eqref{eq:R11} the charge of each unmarked cell at this test is below \(uD^{-.0105}\). Thus the improved bound from \eqref{eq:L7} gives total signed rank at most
\(D^{-.00018}B(S\setminus\mathcal C)\le uD^{-1.20018}=o(k_*/\log u)\).
The list sources in \eqref{eq:L6} are tested directly on the primary proposal. They incur no additional installation cost.

The geometry of the earlier partitions is available at every current test. Each part at \(v\) has scaled diameter at most \(e^{12v}\), allowing any polynomial enlargement. The entire current component may have much larger diameter than its previous parts. Bounds \eqref{eq:R7} and \eqref{eq:R10} imply
\begin{equation}
m(v,S)\le C_A\min\{T D^{-1.4},\, T(\log u)^2/v\}.\label{eq:R12}
\end{equation}
For the ordinary terms use \(q_\ell\le F_r\log(2+T_\ell)/T_\ell^2\). In particular \(q_H=0\) for an incoming late component, since \(T_H^2/\log(2+T_H)\gg T\). Applying \eqref{eq:R7} to the immediately preceding round for a component \emph{actually tested} gives
\begin{equation}
\fit{
m_{\rm prev}(S)\le C_A
 \begin{cases}
  (\log u)^2 D^{.00002},&s=1,\\
  D^{.00006},&2\le s<500,\\
  D^{.00998},&s=500.
 \end{cases}
}\label{eq:R13}
\end{equation}
The first ratio uses \(W_1/(\delta U_H)\), the middle \(W_s/W_{s-1}\), and the last \(T/W_{499}\), since the last test has no threshold. The corresponding products with \(a_s\) are bounded by a fixed multiple of
\((\log u)^2D^{-.00002}\), \(D^{.00006-.00004s}\), and \(D^{-.01002}\).
In particular
\begin{equation}
\sum_{s=1}^{500}\max_{S\ {\rm tested}}m_{\rm prev}(S)a_s=o(1).\label{eq:R14}
\end{equation}
The maximum of an empty collection in this formula is zero. The decomposition by previous parts and the warm costs of those parts are known at the \emph{start} of the leg.
\section{Selection at the longer time}\label{inw:26}\label{sec:admission}
\subsection{Assertion}\label{inw:26.1}\label{sub:admission-1}

Let \(T=c_*u,\ \Lambda=\log u,\ D=u^{10^{-4}},\ \log M\le2J_{\rm ref}T\), with the schedule above. Fix \(A_0>0\) and \(a_{\rm cap}>0\). For \(c_*\) sufficiently small we will realize the assignment with error at most \(e^{-A_0T}\) on an enlargement through \(s_w\). On the comparison lattice we obtain \eqref{eq:L6} for every prescribed ordinary and singleton list, the joint charge bound \eqref{eq:L9} and the estimates \eqref{eq:L7}, \eqref{eq:L8}, \eqref{eq:L10} for the two choices of residual. We will then transfer them to the physical lattice in Section~\ref{sec:hybrid}. The test families have polynomially many possible labels per chart, including the alternatives for the designated boxes described in Section~\ref{sec:centers}. No local charge restriction is imposed on a list at this time.

All constants in the admission tests are fixed independently of \(c_*\) for \(0<c_*\le 1\), allowing the lower cutoff on \(u\) to depend on \(c_*\). Corrections are fixed at warm time and future increments are the original physical ones. This is an endpoint assertion. It puts no fine-lattice dynamics on the auxiliary path before \(s_w\).

\subsection{Applying the common primary tests}\label{inw:26.2}\label{sub:admission-2}

On the polynomial lattice of \eqref{eq:G41}, suppress primes.
Use a periodic primary of side \(6N\), \(hN\sim u^{B_0}\), and prescribe a fixed rejection power \(P_0\) in Proposition~\ref{pr:warm}. Normalize by \(Y=\Im m_0\) on this square. Multiply the real pencil by \(Y\), divide \(G,\nu\) by \(Y\), and use \(v=Yv_{\rm phys}\), \(\beta_j=Y^2\gamma e^{-s_j}\), \(\beta_{-1}=Y^2\gamma\). Then \(R=\sqrt Y R_{\rm phys}\), \(V_I=V_{I,\rm phys}/Y\), and \(C,c,Q,P,S_I\) and the two costs below are invariant. For the return to physical units divide the signed blocks and the marked vectors by \(Y\), and take \(B_{\rm phys}=B/\sqrt Y\) in \eqref{eq:L6}, so the normalized output is unchanged.

Take \(D=D_{\rm w}\) and the thresholds of Section~\ref{sub:warm-1}.
We use Proposition~\ref{pr:warm} for each incident state on the
same proposed increment, with the metric summed over these states.
The number of states is bounded independently of \(u\), so increasing
the prescribed rejection power absorbs this union. The length range
is important for invoking the proposition.

All ordinary and late lists obey, with fixed constants,
\begin{equation}
D^{1.3}\lesssim_* k\lesssim_*uD^{-.04},\qquad
 \log(\#\text{ lists at length }k)\le C_*(1+k)\Lambda.\label{eq:L4}
\end{equation}
The top ordinary order is \(u^{.999996}\), slightly larger than \(k_*=\lfloor u^{.999995}\rfloor\). For the later singleton tests retain the \(u^{-10}\)-grid family, including each of the \(\lceil u^{120}\rceil\) possible sites of the designated small box, or the grid or all sites of Section~\ref{sec:centers} in the coarse case. This gives polynomial labels per chart. The potentially much larger set used in a determinant is not a list alphabet. For ordinary tests take the deterministic balls enlarged to unions of the small Gaussian cells of the ordinary section, as in Section~\ref{sub:common-path-2}. Push probability columns to the polynomial grid by addition over fibers. Each support lies within a ball of radius \(\le1/8\), with ordered separations \(\ge 5|j-l|-O(h')\) in the lifted case. The number of charts at each primary is polynomial. These tests cover choices observed later without revealing any such choices now.

Thus the lists satisfy the hypotheses of \eqref{eq:W3}, including
the common chart diameter \(O(u)\). The stronger estimate
\eqref{eq:L6} follows on the same tests. Rejection is charged on
each fresh primary before assignment. No estimate of its conditional
probability after selecting a displacement is needed.

\subsection{One history with a fixed local mask register}\label{inw:26.3}\label{sub:admission-4}

Use the product tiling as in Section~\ref{sub:common-path-2} with \(m=\lceil\Lambda^2\rceil\) through \(2m\) fine intervals per supertile and a periodic primary for each fine tile with its \(3\times3\) shared window, remaining padding private. Shared cell partitions of sides comparable to the current diffusion length agree exactly, including at edges. Take the same list families for every local mask. On a primary keep a separate state (matrix, root and retained list bases) for each assignment of bits to the distinct supertiles intersecting its nine shared tiles, at most \(2^9\) states. Initialize all by identical free data. Use one fresh increment per site for the entire register.

Condition on the enlarged past at the stage start. For each
primary combine all its registers into one test of failure at
most \(2^9u^{-P_0}\). Use the assignment of
Section~\ref{sub:common-path-2}, from \cite[\S~27.3]{bulk},
with \(H_{\rm rej}=2^{19}\log36\), since this failure is eventually
below \(e^{-H_{\rm rej}}\). There are still nineteen groups per test and
at most nine tests per group. Each forbidden mass is at most
\(9e^{-H_{\rm rej}/2^{19}}=1/4\). All registers therefore pass almost
surely on one assignment before the shared metric is formed. Use the unexposed native group when possible and otherwise resample to acceptance. The order remains endpoints, bridges, private paths.

At each shared cell now sum the incoming metrics over \emph{every state of every incident primary}. There are at most \(9\cdot 2^9\) summands of the form \(R_I^{-1}Z_I R_I^{-1}\), giving one matrix \(V_I\). This keeps the register size fixed at all stages. Data from other windows influence this matrix through the entire registers and never through a choice of their outside bits. For the discrepancy \(v\) of native minus assigned on the whole fine tile use
\[
\nfit{
\sigma_j^2=\beta_{\rm prev}-\beta_j,\quad b(v)=\|v\|_2^2/\sigma_j^2,
 \quad\mathcal A(v)=\|v\|_2^2/\beta_j\le D^{b_j}b(v),\quad H_{\rm act}=D^{1.4}.
}
\]
The subscript on \(b_j\) in the exponent denotes the fixed constant of Section~\ref{sub:warm-1}. On each cell in the tile act as follows, in every state whose own tile bit has the indicated value.

\par\smallskip\noindent\(\bullet\)\enspace For \(b(v)\le H_{\rm act}\) add \([v]\) exactly for either bit, so \(g=v\) on a marked tile.
\par\smallskip\noindent\(\bullet\)\enspace For a larger cost on an unmarked tile add \([v]-T_I\), where \(T_I=V_I^{-1/2}S_I\mathbf1_{|S_I|>t_c}V_I^{-1/2}\) and \(S_I=V_I^{1/2}[v_I]V_I^{1/2}\). Skip the entire addition in a cell with \(\mathcal A(v_I)>u^2\).
\par\smallskip\noindent\(\bullet\)\enspace For a larger cost on a marked tile add \([g]\) with \(g_x=v_x\mathbf1_{|v_x|\le u^{-.02}\beta_j}\). This costs \(O_*(u^{-.02})=o(t_c)\) in the summed metric because \(\|V_I\|\lesssim_*\beta_j^{-1}\). Private padding has zero installation.

For exact installation and ranks, apply \eqref{eq:W17} for both bases. Dominate both signs by the absolute, move the two half factors to sum positive matrices over the states, and use threshold \(t/(9\cdot 2^9)\) in each. In one state the part of \(|v_I|/(\beta_j y)\) above half that threshold has mass \(O_*(\mathcal A(v_I)/(u t^2))\). The squared Hilbert--Schmidt norm after the interchange is bounded up to a constant by \(\mathcal A(v_I)\mathcal N_S(Z_I)^2\). Hence, for \(t=t_c,t_c/4\), each tail count together is bounded up to a fixed multiplier by
\begin{equation}
D^{2b_c+b_j} b(v_I)
 \rho_\Xi(C_* D^{2b_c+b_j}b(v_I)/u)^{63/950}.\label{eq:L7}
\end{equation}
When \(b(v)\le H_{\rm act}\) take \(\Xi=u\). The floor applies and
\(.00014+10^{-4}(2b_c+b_j)-.003(63/950)<0\), so the count below consideration at \(t_c/4\) is zero. Thus the first rule is an allowed installation. When \(b(v_I)\le uD^{-.0105}\), take \(\Xi=D\), for which \(-.0105+2b_c+b_j+.0035<-.003\), and \(2b_c+b_j-.003(63/950)<-.00018\). Otherwise \(2b_c+b_j<.000016\) suffices. This proves both bounds after summing costs on disjoint cells. For the nonlocal pieces allow for the larger fixed incidence. In detail let \(U_0,\Lambda_0\) be orthonormal eigenvectors and diagonal eigenvalues in the two retained tails, \(W_0=V_I^{1/2}U_0,\ W_I=[v]W_0|\Lambda_0|^{-1/2}\). For each non-skipped block use \(\|W_I\|_{2\to1}\le\|v_I\|_2\|V_I\|^{1/2}t_c^{-1/2}\) to get
\begin{equation}
\fit{
T_I=W_I\operatorname{sgn}(\Lambda_0)W_I^t,\quad
 \|W_I\|_{2\to1}^2\lesssim_*D^{b_c}\mathcal A(v_I),\quad
 \|T_I\|\le h^2u^{15}.
}\label{eq:L8}
\end{equation}
The last bound follows by splitting the compressed \(|C|^{.98}\) at \(s=u^{-10}\) in \(W_0\Lambda_0=V_I[v]W_0\). Its compressed \(1.2\) power has diagonal \(O_*(uc_x)\) by the dyadic diagonal estimate and the compression inequality
\((\pi A\pi^*)^{1.2}\preceq \pi A^{1.2}\pi^*\) for
\(A=|C|^{.98}\) and the coordinate restriction \(\pi\)
\cite{Davis,HP}. Thus \(t_c\|W_0\|_{2\to\infty}\lesssim_*u(s^{-.45}+s^{.15}\|W_0\|_{2\to\infty})\), giving \(\|W_0\|_{2\to\infty}\le u^6\), as needed. All bounds persist for any retained spectral subset. This proof never assumes \(b(v)\le uD^{-.0105}\) at the host maximum.

On a shared tile all states with a given bit use the identical addition on identical assigned increments. This property is preserved by induction despite any dependence of the incoming states on other registers. Thus every global mask is realized by simply reading one state per primary. There is one assigned endpoint, one unmarked matrix and one marked diagonal per location and stage, prior to selecting the mask. No color dependence estimate or auxiliary list distance is needed.

\subsection{Joint cost}\label{inw:26.4}\label{sub:admission-5}

Immediately before each endpoint is revealed its acceptable set is fixed. If \(X\) is its fresh native standardized value and \(F\) the closed support of the accepted submeasure, then \(b(v)\le(1+\operatorname{dist}(X,F))^2\). The set has mass at least \(3/4\), so the concentration argument of \eqref{eq:S4} gives conditional exponential moment at \(1/32\) at most 4. Define
\[
b^+=b(v)\mathbf1_{b(v)>H_{\rm act}},\qquad B_A=\sum_{j,\ {\rm tile}\subset A} b^+ .
\]
Each step gives conditional moment at \(1/64\) at most \(1+\eta_u\), at most \(\eta_u=4e^{-H_{\rm act}/64}\) when restricted to positive charge. Every supertile has at most \(N_*=O_*(\Lambda^5)\) positions. For any deterministic set \(S\) of supertiles choose a witness of positive charge in each one, then integrate in reverse order over the actual assignment. Summation over witnesses gives
\begin{equation}
\fit{
\mathbb E\mathbf1_{B_A>0\ \forall A\in S}\exp(B(S)/64)
 \le [N_* \eta_u(1+\eta_u)^{N_*}]^{|S|}
 \le \exp(-H_{\rm act}|S|/128).
}\label{eq:L9}
\end{equation}
Under \(c_*<a_{\rm cap}/(128(A_0+20))\), the maximum of \(B_A\) is at most \(a_{\rm cap}u\) except with probability at most \(e^{-(A_0+2)T}\). Here the count is at most \(e^{12T+o(T)}\). This cap gives \(\mathcal A(v_I)\le D^{b_j}\max(H_{\rm act},a_{\rm cap}u)<u^2\). No clipping occurred. Zero charges give no residual. The unmarked rank on every \(S\) is at most \(D^{.000016}B(S)\), improved to \(D^{-.00018}B(S)\) if all the corresponding endpoint charges are \(\le uD^{-.0105}\). These inequalities concern sums of individual ranks.

For a set \(S\) of supertiles let \(D_S\) be the sum of the signed
blocks \(T_I\) left on unmarked tiles in \(S\). On marked tiles in \(S\)
write \(d_S=\sum_j(v_j-g_j)\), extending by zero, and let
\(d_S^{\rm abs}=\sum_j |v_j-g_j|\) with entrywise absolute values.
In the normalized units the starting variance is \(\beta_{-1}=Y^2\gamma\).
The absolute residual satisfies
\begin{equation}
\|d_S^{\rm abs}\|_1\le u^{.02}D^{b_j}B(S),\qquad
 \|d_S^{\rm abs}\|_2^2\le \beta_{-1} B(S).\label{eq:L10}
\end{equation}
Indeed \(|v_x-g_x|\le u^{.02}|v_x|^2/\beta_j\). For the second bound apply Cauchy--Schwarz over stages weighted by \(\sigma_j^2\), with \(\sum_j\sigma_j^2\le\beta_{-1}\). Undoing the multiplication by \(Y\) divides the first bound by \(Y\) and replaces \(\beta_{-1}\) by \(\gamma\) in the second. The charges themselves are unchanged. Formula \eqref{eq:L9} is unconditional on any later physical comparisons or restorations.
For the numerical moment in \eqref{eq:L9}, one can use the elementary Gaussian interpolation bound in the proof of \eqref{eq:S4}. For \(Z=\dist(X,F)\), the independent-copy second moment gives \(\operatorname{Var}Z\le\pi^2/8\), by Cauchy--Schwarz on the rotation. Since \(Z=0\) with probability at least \(3/4\), \(\mathbb E Z\le\sqrt{\operatorname{Var}Z/3}\). To bound \(\mathbb E e^{(1+Z)^2/32}\), insert an independent \(N(0,1)\) scalar \(g\) in \(e^{g(1+Z)/4}\). The centered Gaussian interpolation estimate bounds the result by
\(\mathbb E_g \exp(g(1+\mathbb E Z)/4+\pi^2g^2/128)<4\), as used above.
\section{Simultaneous comparison on the physical tiles}\label{inw:27}\label{sec:hybrid}
We pass from the registers to the original lattice. Use the single endpoint comparison of Lemma~\ref{lem:warm-lift} with the marked entries as the additional multiplication operator. Its event will be common to every pattern of marks.

\subsection{Coupling and gluing}\label{inw:27.1}\label{sub:hybrid-1}

Take \(T=c_*u\) on the physical torus of side \(L_{\rm host}\), \(S=hL_{\rm host}\sim e^{5T}\). Use the grids, fibers and joint endpoints of Section~\ref{sub:warm-lift-1}, with identity lift on the direct mesh. The tilings are fixed deterministically, the physical tiles are unions of fibers, and the primed list columns are pushforwards. Perform Section~\ref{sec:admission}, including the reverse conditioning in \eqref{eq:L9}, in the primed marginal using its bridges and independent proposal coins. Intersect with the comparison event afterwards. No acceptance argument is conditioned on the physical endpoint. The physical log site count is \(p-1\) of \eqref{eq:realvolume}.
On the whole primed comparison torus it is \(10T+O_*(\log u)\).
The log site count on a single periodic primary is only
\(O_*(\log u)\). Indeed the nontrivial
lift starts at polynomial inverse mesh, and on the identity branch
\(M\le 4u^{1+4B}\). On the primary the free distance divided by
the squared mesh tends to one. On the physical mesh the ratio is
\(1-\log M/(4\pi u)\in[1/2,1]\), by \(J_{\rm ref}c_*<\pi\).
In the notation of Section~\ref{sub:warm-lift-1} the signed
counterterm \(c=-(2\pi)^{-1}\log(h'/h)\) need only be \(O(u)\).
The exact residual
\[
 (d/h^2-b_wc)-cv_w-d'/(h')^2=-ce^{-T}/[u(1-e^{-T})]
\]
is exponentially small. Thus the diagonal changes by \(c+o(1)\),
including when \(c/u\) has a nonzero limit. These estimates apply
before imposing the tests on the designated boxes.

Apply Section~\ref{sub:common-path-3} before lifting, with the
same \(Z\) and \(N\gg Z^{50}u^5\). The signed blocks of
\eqref{eq:L8} have range \(O(\ell'_w)\) and absolute off-diagonal
row sums \(O_*((h')^2u^{15}\ell'_w)\) per stage, with
\(h'\ell'_w\asymp u^{31}\). The marked changes are diagonal.
Thus the bounds by \(Z\) hold. Primaries read identical bits
on every intersection, irrespective of the outside bits.
The comparison is deterministic for all register readouts.
Every list in \eqref{eq:L6} lies inside a comparison neighborhood.
Both output norms transfer since \(\|S_0Bv\|_1\lesssim_*\sqrt k\)
for unit \(v\), and \(e^{-u^2/2}\) absorbs even the full
\(e^{O(u)}\) volume and both norm conversions. Normalize the
new real Gram. This gives the primed conclusions, or the physical
ones on the direct mesh.

\subsection{Hybrid realization}\label{inw:27.2}\label{sub:hybrid-2}

In the notation of \eqref{eq:G42}, write \(n_a=N_a\), \(J=P[n_a^{-1/2}]\). Denote the signed unmarked blocks by \(D'_I\) and the marked residual by \(d'\), here a vector. Thus
\begin{equation}
D_I=U D'_I U^t,\qquad d_x=d'_{a(x)}/n_{a(x)}.\label{eq:L11}
\end{equation}
Subtract \(D_I\) and the \emph{multiplication operator} \([d]\) from the physical native real matrix. Both expressions are linear over stages. In particular \(P^t[d]P=[d']\) exactly. Signed rank is unchanged because \(P^tU=I\). The scaled operator cost for a signed block changes by \(1+O(h/h')\), the signed factorization in \eqref{eq:L8} uses \(U W_I\), with unchanged \(2\to1\) norm, and its range increases by \(O(h')\) in scaled units. All direct sums on one layer and supports of entire supertiles remain disjoint.

For the summed absolute diagonal on any marked set \(S_1\) the identities are
\begin{equation}
\fit{
\|d^{\rm abs}_{S_1}\|_1=\|(d')^{\rm abs}_{S_1}\|_1,\qquad
 \|d^{\rm abs}_{S_1}\|_2^2=\sum_a ((d')^{\rm abs}_{S_1,a})^2/n_a
 \le (1+O(h/h'))\gamma B(S_1).
}\label{eq:L12}
\end{equation}
For the last inequality use \(\gamma'=(h')^2/[u(1-e^{-T})]\). By \eqref{eq:L10} the first norm is at most \(C_*u^{.02}D^{b_j} B(S_1)\). In particular any group of cost \(O_*(u)\) has absolute mass \(\le u^{1.03}\), second norm \(O_*(h)\), including on the direct mesh. Each scaled unit square intersects boundedly many supertiles. Thus \(h^{-2}d\) is bounded in local \(L^2(h^2\#)\) even for the full marked mask and under arbitrary partial restoration, with the same fact on the primed side. None of these estimates counts the sites of the physical patch.

One way to see the change from the signed lift is the exact form identity
\begin{equation}
f^*([d]-U[d']U^t)g=
 \sum_a\frac{d'_a}{n_a}\sum_{x:a(x)=a}
       \overline{(f_x-\bar f_a)}(g_x-\bar g_a),\label{eq:L13}
\end{equation}
where the bars in \(f_x-\bar f_a\) denote fiber means. Poincaré on each rectangle gives an upper bound \(C\|d'\|_\infty\|\nabla_h f\|_{2,\mu}\|\nabla_h g\|_{2,\mu}\), since the squared graph diameter divided by \(n_a\) is bounded. Here \(\mu=h^2\#\), and the counting energy is the scaled gradient energy in dimension two. The coefficient is \(O_*(h')\) by the per-supertile cap. We use the multiplication operator directly, so no small-operator approximation in \eqref{eq:L13} is required.

\subsection{Uniform endpoint comparison}\label{inw:27.3}\label{sub:hybrid-3}

By \eqref{eq:L12} the marked part satisfies \eqref{eq:localdiag}. The signed part has scaled norm \(O_*(u^{15}\log u)\), range \(O_*(u^{31})\) in scaled coordinates and polynomial rank per cell by \eqref{eq:L8}. Consequently \eqref{eq:G43}--\eqref{eq:G58} apply simultaneously to the entire register. The raw Gaussian comparison precedes all additions, and the remaining estimates are deterministic on the budget event. In particular the resulting real root satisfies
\[
 \|Q\|=o(1),\quad \|\nu-m_0\|_\infty=o(1),\quad
 c_x=(1+O(u^{-N_0}))c'_{a(x)}/n_{a(x)}
\]
for any prescribed precision \(N_0\). Section~\ref{sub:warm-lift-4} permits the extra fixed moment orders to be chosen after the mesh powers. The area, form, fourth and mixed tests follow on the physical cells by \eqref{eq:G54}--\eqref{eq:G56}.

\subsection{Measurements and lists}\label{inw:27.4}\label{sub:hybrid-4}

For a fixed \(A>0\) up to any prescribed order use the real scalar representation \(L_c=C^{-1}+i_{\rm c}I\). Directly, \(C_\omega=C(I-i_{\rm c}(\omega-1)C)^{-1}\). For \(\omega\le u^A\) the active error in normalized columns is \(O(u^{-N_0})\) after division by \(\sqrt{uc_x}\), by \eqref{eq:G54} and the mass comparison, and the operator error is as small by Schur. For \(\bar C=JC'J^t\) we have
\[
C_\omega-\bar C_\omega=(I-i_{\rm c}(\omega-1)C)^{-1}
 (C-\bar C)(I-i_{\rm c}(\omega-1)\bar C)^{-1}.
\]
Both inverses are contractions. Apply the right one to a basis vector as \(e_x+i_{\rm c}(\omega-1)\bar C_\omega e_x\), using \(\|\bar C_\omega e_x\|\lesssim\sqrt{uc_x/\omega}\) by the primed passive bound. Thus \(\omega\|C_\omega e_x\|^2\lesssim uc_x\). On the primed grid the passive bound transfers by the gluing proof with absorption increased. For the larger physical widths see Section~\ref{sub:hybrid-5} below. 

For the actual sources a pointwise comparison of real entries on the diagonal would be wrong. Instead, let \(B\) be the transported coefficient matrix in \eqref{eq:L6}, \(S_0\) the physical probability matrix, and \(E_0=G-PG'P^t\). For every unit vector \(v\), \(\|S_0Bv\|_1\lesssim_*\sqrt k\). By symmetry and \eqref{eq:G54},
\[
\|R E_0 S_0 Bv\|_{4,c}\le
 C_*\sqrt k\,\big(u b_w\sup_z h^2\sum_x|E_{0,xz}|^4\big)^{1/4}
 =O_*(\sqrt k\,u^{-N_0/4}).
\]
The second norm has the analogous bound with \(b_w\), exponent \(1/2\) and squared entries. The main term is the isometry \(J\) on the primed output multiplied by the near-one factor
\((h/h')\sqrt{n_{a(x)}}\sqrt{y_x/y'_{a(x)}}\). The same isometry preserves the fourth norm up to \(1+o(1)\) by mass comparison. A final real whitening gives \eqref{eq:L6} with new fixed constants for \emph{all} lists in the actual physical coordinates. The Gram is real by Ward. In particular on the real range of \(B\) in the original coefficient space it is bounded below by a fixed positive multiple of the identity, with fourth power bounded by a constant times the squared Gram.

\subsection{High passive widths and the initial centered observable}\label{inw:27.5}\label{sub:hybrid-5}

Here is a direct way to cover even the widths \(\omega\gg u^A\) needed for \eqref{eq:L14} below. One can fix \(A=120\) before choosing the mesh. Use the physical potential form estimate of \eqref{eq:G28} on disjoint rectangles of side \(r_0\asymp u^{-12}\) with bounded-overlap cutoff doubles, taking moment \(u^4\). It gives \(C u^3 r_0\) for the form norm restricted to each rectangle, with failure \(\le e^{-c u^4}\). Here we are on the nonidentity lift, \(h\ll r_0\). For the marked terms the corresponding absolute mass is \(O_*(r_0)\), giving a form norm \(O_*(u r_0)\) by point evaluation \eqref{eq:G25}. Summing against cutoffs, for \(\tau=\omega b_w\ge c u^{59}\) the scaled real perturbation of the signed Laplacian has form norm \(O_*(u^{-8})\) in
\[
\|f\|_\tau^2=\|\nabla_h f\|_{2,\mu}^2+\tau\|f\|_{2,\mu}^2.
\]
Indeed the cutoff gradients cost \(C r_0^{-2}\|f\|_2^2\), and the signed scaled norm \(O_*(u^{15}\log u)\) and the bounded field and energy shifts are divided by \(\tau\). This small form estimate does not require a small unweighted operator norm for the marked term.

For a column \(f=G_\omega e_x\), \(G_\omega=R^{-1}C_\omega R^{-1}\), the scaled source is \(h^{-2}e_x\) of dual norm \(O(\sqrt u)\). Taking the real and imaginary forms, using \(y\asymp1\), gives \(\|f\|_\tau=O_*(\sqrt u)\). First invert the free kinetic operator with absorption \(\tau[y]\). Its norm between the dual and \(\|\cdot\|_\tau\) is bounded by the same two tests. On the point source the constant-\(Y\) free solution has \(\sqrt\tau\|f_0\|_2=O_*(1)\) by summing \(\tau/(\lambda^2+\tau^2 Y^2)\) on the scaled Fourier grid, where \(\lambda\gtrsim|\xi|^2\) on the principal cell. Replacing \(Y\) by \(y\) in that free solution costs \(O_*(1)\) in \(\|\cdot\|_\tau\), since the forcing difference has dual norm at most \(\sqrt\tau\|y-Y\|_\infty\|f_0\|_2\). The real perturbation of the full solution costs \(O_*(u^{-8}\sqrt u)\) in this same norm. Hence \(\sqrt\tau\|f\|_2\le C_*\). Ward at this width gives \((N_\omega)_{xx}\le C_* u c_x\). Combined with Section~\ref{sub:hybrid-4} this supplies the physical passive diagonal at every width, for every mask.

For a late candidate with total weight \(\sum w\le u^{1.1}\), this yields the initial trace estimate also without high-frequency regularity of a random column. Take \(g=\Re m_0\) in the fine case, zero in the literal case, and use the following direct high-absorption comparison. In the fine case \(\rho=e^{-L}, L=u^{2\epsilon}\), the nominal sites are separated by \(\gtrsim\rho\), \(\max w\le u^C\rho\). For the comparison choose \(\tau=e^{4L}\) and \(\omega=\tau/b_w\). Then
\(\|X^t(G-G_\omega)X\|_{\rm tr}\lesssim_* (L+\Lambda)\sum w\)
by the passive diagonal bound. Indeed, for consecutive widths \(\omega_1\le\omega_2\le2\omega_1\) use the identity \(G_{\omega_2}-G_{\omega_1}=\ii(\omega_2-\omega_1)G_{\omega_2}R^2G_{\omega_1}\) and factor the compression into two Hilbert--Schmidt matrices. Each has squared norm at most \(C\sum w/\omega_j\) by Ward with that width. Sum over the \(O(L+\Lambda)\) dyadic steps. Here \(X\) consists of point columns weighted by \(\sqrt{w}\). For \(G_\omega\) compare to the constant-\(Y\) free inverse. The change of absorption contributes trace norm \(O_*(\sum w)\) by Hilbert--Schmidt factorization, using \(\sqrt\tau\|f\|_2\lesssim_*1\) on both sides. To discard the real perturbation, repeat the rectangle test above at \(r_0\asymp e^{-L}\) (all radii can be included in \eqref{eq:G28}). The form norm is \(O_*(u^C e^{-L})\) since \(r_0^{-2}\ll\tau\), so the change per kernel entry costs \(u^C e^{-L}\), using point duality on both sides. This has weighted Hilbert--Schmidt norm \(o(1)\). The constant free kernel at distinct sites costs \(O_*(u e^{-c\sqrt\tau\,\rho})\) by weighted form conjugation at slope \(c\sqrt\tau\) (here \(h\sqrt\tau\ll1\)). Its diagonal, including subtraction of \(g\), costs \(O_*(u)\), of weighted Hilbert--Schmidt norm at most \(C_*u\sqrt{\max w\sum w}=o(1)\). The absolute diagonal sum of the full centered matrix uses the actual \(\nu-m_0=o(1)\) and \(Y\asymp1\). In the literal case the dyadic sum through \(1/\beta_w\) and then the \(1/\omega\) tail cost \(O_*((1+\Lambda+H_0)\sum w)\) in trace norm. These arguments give
\begin{equation}
\Phi(X^t G X-g[w])+\sum_j|(X^t G X-g[w])_{jj}|
             \lesssim_*(1+\Lambda+H_0)u^{1.1},\label{eq:L14}
\end{equation}
where \(\Phi(Z)=\operatorname{Tr}(\sqrt{I+Z^*Z}-I)\). Use the trace-norm Lipschitz bound and \(\Phi(B)\le\|B\|_{\rm HS}^2/2\). We treat the evolution of this observable in Section~\ref{sec:growth}. The chosen \(g\) is permitted by \eqref{eq:D11} with the same real scalar at each comparison.

\subsection{Output and time ordering}\label{inw:27.6}\label{sub:hybrid-6}

Use \eqref{eq:L9} with the actual lifted tile labels. On this warm event all masks have the same individual charges. Select the static mask of Section~\ref{sub:returns-3} \emph{after} assignment, retaining positive charges even for vanishing displacements. The history contains the actual Brownian field through \(s_w\), primed path and retries, tests, primary bases, and chosen real reference. Start the first leg with this history at \(s_w\). Enlarge it progressively up to \(i=u^{3\epsilon}\) by the native past and independent sketches, revealing no future increments. All estimates of the primed assignment use its original marginal, and the Gaussian comparison and rough guards are also taken on their original marginals. The errors in this section and Section~\ref{sec:admission} have sum at most \(e^{-A_0 T}\) with the indicated slack. No independence after choosing the mask has been assumed except that of future Brownian increments.

The conclusions on this event are as follows.

\par\smallskip\noindent\(\bullet\)\enspace Until \(i\), the reference is the native real operator minus the signed blocks and the distributed physical diagonal \eqref{eq:L11}. For every marked group of cost \(O_*(u)\), \eqref{eq:L12} gives the two bounds required in Section~\ref{sec:compress}. Weights for nominal boxes of side \(\asymp e^{-L}\) have total \(\le u^{1.1}\) and maximum \(\le u^C e^{-L}\), by Cauchy--Schwarz and the negligible floors in Section~\ref{sec:centers}. In the literal case all sites are used. The list Gram and fourth norm output is at \(s_w\), before the intervention. The sparse event of Section~\ref{sub:compress-2} follows by its union from \eqref{eq:L9} since \(i=o(D^{1.4})\).
\par\smallskip\noindent\(\bullet\)\enspace At \(i\) the intended change is exactly \([d-P_{\rm pt}d]\) with \(P_{\rm pt}\) the selected point sums of \eqref{eq:I4}. It changes the reference to native minus the same signed blocks and \([P_{\rm pt}d]\). The law of the native diagonal through \(i\) has not been modified. The correction has the requisite pre-insertion second norm. For partial point restorations use \eqref{eq:I20}, or sum the box masses in a unit square and apply the local point bound \eqref{eq:G25}, with the finer localized version from \eqref{eq:L12}. We justify this step on the reached evolution in Section~\ref{sub:compress-3}--\ref{sub:compress-6}. Moving the chart test to \(s_w\) would lose \(s=o(U^{-C})\) in Section~\ref{sec:determinant}, because \(U=e^{10L}\) and \(e^{-s_w/2}=u^{-30}\).
\par\smallskip\noindent\(\bullet\)\enspace At an eligible ordinary return the whole component is unmarked. The rank sum is at most \(D^{-.00018}U_\ell=T_\ell D^{-.00006}=o(k_\ell/\log u)\), since \(U_\ell\le uD^{-.03988}\). The factorization \eqref{eq:L8}, its range and its \(\infty\to1\) bound pass to physical units. For the first scheduled time \(T_1=D^{1.3}\) no nonempty component can qualify, since \(U_1=D^{1.30012}<D^{1.4}\). More generally, eligibility of a nonempty component requires \(T_\ell\ge D^{1.4-.00012}\). At its first eligible level the rank bound above applies. The candidate list space starts with \eqref{eq:L6} and needs the protection of \eqref{eq:L43} through that test. The late bound \(B(S\setminus\mathcal C)\le uD^{-1.2}\) uses the ordinary failure estimate and forest of Section~\ref{sub:returns-3}--\ref{sub:returns-5}. On this bound our signed rank is \(\le uD^{-1.20018}\), and \eqref{eq:L8}, \eqref{eq:L12} cover the factorization and mass hypotheses. The deterministic family of size \(e^{C_F T}\) of Section~\ref{sub:returns-4} uses the selected warm costs and geometry and includes every relevant set \emph{on the reached forest estimates}. Those estimates are distinct from warm admission.

Thus the history is available for the first ordinary return. All subsequent increments have the original independent law.
\section{Evolution with fixed small error}\label{inw:28}\label{sec:response}
We return to the physical torus. Two points require proof when \(p/u\) stays of constant order. First, every stopped comparison in Proposition~\ref{pr:continuation} must give the required fixed accuracy at this ratio. Second, the evolution of the response must be controlled on subspaces containing all the outstanding charges. We use the real frames of \cite[\S~30.1, (30.2)]{bulk}, but take a single linear combination of the logarithmic volume and a phase observable. This produces the projection below at one specified time.

\subsection{Continuous bounds with fixed tolerances}\label{inw:28.1}\label{sub:response-1}

Use \(d\to0,\ \log M\le2J_{\rm ref}T,\ T=c_*u,\ hL_{\rm host}\sim e^{5T}\), and
\[
p=1+\log L_{\rm host}^2\le C_J T,\qquad
 h\ell_s=u\sqrt{1-e^{-T}}\,e^{s/2}.
\]
On a leg starting at \(r\) the real matrix is the physical native one minus the outstanding real corrections fixed at \(r\). Its subsequent diagonal has independent real Brownian differentials of variance \(\beta_s ds\). We take the incoming assumptions of Section~\ref{sub:continuation-1} with a fixed sufficiently small empirical error around \(m_0\), \(\|Q_r\|\le1/16\), \(b_r=\log(2+\max_{xz}(|G_{xz}|+1/y_x))=o(p)\). For any fixed prescribed failure exponent \(A\) and fixed comparison tolerances, the conclusions there hold with failure \(\le e^{-AT}\), for \(c_*\) sufficiently small. One may keep \(\|Q\|\le1/8\) with slack, and keep the incoming ceiling \(1/16\) at full endpoints with slack when the incoming error is small and the leg has length tending to infinity. Indeed apply Proposition~\ref{pr:continuation} with all labels and
the certain event. The right hand side of \eqref{eq:analytic-short}
at elapsed time \(v\) is bounded by
\(e^{-v}/16+(1-e^{-v})/64+C_{*,D_0}\sqrt{p/u}\).
Both \eqref{eq:F4} and the empirical comparison meet fixed
tolerances by decreasing \(c_*\). For entries \eqref{eq:F36} gives
\begin{equation}
\log(2+\sup_{[r,r+v],x,z}(|G_{xz}|+1/y_x))
 \le C(1+b_r)+C_{*,D_0}
       (\sqrt{(1+v)p/u}+(1+v)/\sqrt u)\label{eq:L15}
\end{equation}
is \(o(p)\) through \(v\le p\). The proof uses the actual union over all pairs, with the maximum restricted to the reached interval. The \(O(\sqrt{p/u})\) error in the empirical norm is kept throughout.
Hence after fixing low data, orders, thresholds and failure powers in the order of Section~\ref{sub:continuation-5}, choose \(c_*\) so that \(p/u\le C_J c_*\) meets those accuracies and \(e^{-b u+O_*(T)+o(u)}\le e^{-(A+2)T}\) for the finite list of fixed \(b>0\). This also allows \(e^{O_*(T)+o(u)}\) further unions by increasing the preliminary \(D_0\). The physical logarithmic time translation \(s+\log(1/(u\gamma))\) can exceed many of the early observation times. Neither \eqref{eq:F4} nor \eqref{eq:L15} requires this translation to be smaller than the next endpoint.

For use at deterministic or reached starts the following details apply to \eqref{eq:F58}. Take a real map \(X\) on a Euclidean coefficient space of dimension \(d_1\). Set \(R_s=[\sqrt{\beta_s y}]\) and
\[
 \kappa_s=e^{C_\kappa(1+r)-\lambda(s-r)},\quad
 B_s(f)=\|R_sG_s X f\|^2+\kappa_s\|f\|^2,\qquad 0<\lambda\le.01 .
\]
For the four scaled chords, in both orientations, we have
\begin{equation}
\begin{aligned}
 \|R_s\partial^jG_s X f\|_2+\|R_s\partial^jG_s X f\|_{4,c_s}
   &\le C_j\sqrt{B_s(f)}\quad (0\le j\le m),\\
 |(Xg)^*\partial^jG_s Xf|&\le C_j\sqrt{B_s(f)B_s(g)}
                  \quad(1\le j\le m).
\end{aligned}\label{eq:restr}
\end{equation}
It suffices that at \(r\) the inequalities of \eqref{eq:restr} hold with factor four slack for the displayed Euclidean regularizer. Indeed the proof following \eqref{eq:F59} needs no bound on \(X\) except at initialization. Inside a unit interval \(\kappa\) changes by at most .01 of its value and every frozen real polynomial primitive of degrees two and four is controlled by its values on a fixed radius net of the frozen ball. Its sphere has real dimension at most \(2d_1\). The proof of Section~\ref{sub:sources-3} gives, per map, failure
\begin{equation}
C_*(1+T)\exp(C_* d_1-b_0u)\label{eq:L16}
\end{equation}
for \(b_0>0\) independent of \(d_1,\lambda\). This permits \(d_1\le a_0 u\) for small fixed \(a_0\), as well as \(d_1=o(u)\). There is no \(d_1\log u\) in this estimate. The fixed net is used for raw primitives with the same stopping time on the whole space. Later tests of a fresh interval are conditional on its initial history alone.

For the maps with \(\|X\|_{2\to1}\le u^C\), the initialization follows on the reached physical guards. In scaled units the real part has the kinetic lower bound with polynomial lower-order cost of Section~\ref{sub:hybrid-3}, its Gaussian part controlled unconditionally through the required time by the maximal version of \eqref{eq:G28}--\eqref{eq:G29}. On larger meshes use the Gaussian maximum if the cutoff side is below \(h\). Partial point supports have the bound of \eqref{eq:I20}. In fact on a square of side \(q=u^{-C'}\) containing many atom boxes, \eqref{eq:L12} gives local absolute mass \(O_*(q+e^{-L})\) from the parent squares of bounded total cost \(O_*(u)\), using only the bounded number of supertiles meeting it. The \(O(u)\) point cost and localized cutoffs give an arbitrarily small kinetic coefficient for large \(C'\), for every partial atom choice. Signed blocks have polynomial scaled norm and range. Thus the coercive form and the absorption at \(r\), \(\ge e^{-C(1+r)}\) on the log guard, give
\begin{equation}
|G_r(x,z)|\le e^{C'(1+r)}
       \exp[-e^{-C'(1+r)} h\,d_{\rm g}(x,z)]\label{eq:L17}
\end{equation}
by real exponential conjugation at slope \(e^{-C'(1+r)}\) and point duality \(O(\sqrt u)\), since \(r\ge60\log u\). To see this, use the imaginary part to bound the squared second norm of the solution by \(e^{C(1+r)}\) times the product of the input dual norm and the solution's first Sobolev norm. Use the real part to bound the first Sobolev norm squared by this product plus a polynomial times the second norm squared. The conjugation form error has norm polynomial times the slope on \(H^1\), using the paired bond terms and the range and layered norm of the nonlocal terms, and is absorbed. Sum with \(\beta y,\ u\beta\) for the two output powers, so the \(h^{-2}\) from counting cancels. This gives the \(e^{C_j(1+r)}\) initial constants on every site, including commutators. For all orders used at this start enlarge \(C_\kappa\) accordingly. The ordinary stops and the physical selection rule are independent of any additional frames used only for proofs.

\subsection{Projection in a single piece}\label{inw:28.2}\label{sub:response-2}

\begin{lemma}[Effective dimension at one observation]\label{lem:rank}
Let \(X\) be a real matrix of columns \(x_j\) fixed at \(r\) with
\(\sum_j\|x_j\|_1^2\le u^C\), supported on one part of scaled diameter \(\le u^C e^{12r}\). There is no restriction on the column count. On a continuous piece to \(v\) suppose
\begin{equation}
r=o(v),\qquad
 b_r+\Lambda+\sqrt v+v/\sqrt u=o(a v),\qquad
 0<a\le a_0,\quad a^2v\to\infty,\quad v\le T.\label{eq:L18}
\end{equation}
For fixed small \(a\) one can also take the first two ratios below a sufficiently small fixed constant. With \(d_1=\lfloor au\rfloor\), outside \(e^{-c_0u+O_*(T)+o(u)}\) on the reached guards, the real right singular projection onto at most \(d_1-1\) directions leaves
\begin{equation}
\sum_{j\ge d_1}s_j(R_vG_v X)^2\le e^{-c_1 av}.\label{eq:L19}
\end{equation}
Here and in this proof \(c_0,c_1\) are positive fixed constants for the given ordinary bounds. If the column count is smaller, take every direction. Reality of the Gram is immediate by Ward.
\end{lemma}

To prove \eqref{eq:L19} choose an independent matrix \(Z\) of \(d_1\) real standard Gaussian columns in the coefficient space. For \(U=XZ\), the inequalities in \eqref{eq:restr} with \(m=1\) start with arbitrary fixed slack with probability \(\ge .999\) over \(Z\), on each fixed starting history. Indeed on every output \(D=R\partial^lG\), \(l=0,1\), the second power has mean \(\sum\|Dx_j\|^2\) on a Gaussian vector. The fourth norm squared has mean \(\le\sqrt3\sum\|Dx_j\|_{4,c}^2\) by the fourth moment and Minkowski. For \(X^t\partial G X\) the Hilbert--Schmidt norm and sum of absolute diagonal entries are bounded by \(e^{C'(1+r)}\) by \eqref{eq:L17}. These pay also for equal Gaussian arguments, by the Gaussian quadratic form second moment. The polynomial union over the frame columns and chord pairings can be paid by increasing \(C_\kappa\). Apply \eqref{eq:restr} with failure bound \eqref{eq:L16} on this initial event. Charging .001 as a physical failure would be incorrect. Its use is in the detection argument below.
Let \(A=U^t(\Im G)U,\ B=A+\kappa I,\ W=RGUB^{-1/2}\). Write \(w_x\) for its rows, \(l_x=\|w_x\|^2,\ z_x=w_x w_x^t,\ D_2=\sum l_x^2/c_x,\ F=\sum|z_x|^2/c_x\), and \(f=F/d_1^2\). The source estimate and Ward give \(W^*W=I-\kappa B^{-1}\) and \(F\le D_2\lesssim_*d_1^2\).
Use the differential calculation of
\cite[\S~30.1, (30.2)--(30.5)]{bulk}. Take \(K_{\rm bulk}=u,\ d=d_1\),
\(t_{\rm bulk}=s+\log(1/(u\gamma))\), so \(e^{-t_{\rm bulk}}=u\beta_s\).
Then \(F=u\beta_s\sum_x|(GU)_{x\cdot}B^{-1}(GU)_{x\cdot}^t|^2\)
has the same explicit damping. The regularizer of \eqref{eq:restr}
enters only via \(\dot\kappa=-\lambda\kappa\) and
\(0\preceq\kappa B^{-1}\preceq I\). The two frame estimates
\cite[(30.2)]{bulk} follow from \eqref{eq:restr} applied to \(XZ\).
The remaining inputs to the drift and bracket are
\eqref{eq:F20}--\eqref{eq:F24} and \(\|Q\|\le1/8\).
Thus, conditionally on the frame chosen at the start, up to the stop,
\begin{equation}
\mathfrak D f\le-f/2+C_*(\lambda^2+a+1/d_1),\qquad
       \mathfrak q f\le C_*/d_1 .\label{eq:L20}
\end{equation}
Here \(\mathfrak q\) is quadratic variation rate. The weaker variance suffices below.

Write \(g=d_1^{-1}\log\det B\). For the normalized noise
\(E=-\Im(W^t[\xi]W)\) use the variance calculation before
\cite[(30.7)]{bulk}. Its bare squared Hilbert--Schmidt rate is
\((D_2-\Re\sum z_x^2/c_x)/(2u)\), and replacing the white noise
by \(\xi\) costs at most \(\sqrt{D_2/u}/7\) in root mean square.
Keep the loss \(F\) in the drift, using \((x-y)_+^2\ge x^2/2-y^2\).
This gives
\begin{equation}
\fit{
\mathfrak D g\le C_*/\sqrt u-\lambda(1-\operatorname{Tr}W^*W/d_1)
       -c_2D_2/(u d_1)+C_2 a f,\qquad \mathfrak q g\le C_*/u,
}\label{eq:L21}
\end{equation}
where \(c_2>0\). Use the single observable \(g+K a f\), with \(K>2C_2+1\). Its bracket rate is \(O_*(1/u)\) by \eqref{eq:L20}, since \(a^2/d_1\lesssim 1/u\). Its drift does not require a pointwise phase estimate. This needs no separate uniform-in-time assertion on the frame.

During \([3v/4,v]\) center each chord at an anchor of the part. The commutator in \eqref{eq:restr} is bounded on the normalized frame. The other term from multiplying by the centered chord \(w\) is bounded by \(\kappa^{-1/2}\|RG[w]XZ\|_{\rm HS}\). For a fixed physical trajectory its expected square in the test frame is at most
\[
\kappa^{-1}d_1 \max_x y_x
        (u^C e^{12r}/(h\ell_s))^2\sum_j\|x_j\|_1^2\le e^{-s/2}.
\]
This uses \eqref{eq:L18} only as \(r/v\) small for the diameter. By Fubini and Markov the four errors are \(\le1\) except for at most \(v/100\) time, with probability \(\ge.99\) over this frame. When they are small and \(\operatorname{Tr}W^*W\ge d_1/2\), the mass of \(W\) inside a fixed scaled diffusion ball is \(\ge d_1/4\) by the four chord bounds. The \(c\)-mass there is bounded by a fixed constant, so \(D_2\ge c_3d_1^2\). Otherwise the regularizer pays \(\lambda/2\) when the trace is smaller. 

Fix \(\lambda>0\) sufficiently small, then \(a_0\ll\lambda\). In \eqref{eq:L20}--\eqref{eq:L21}, \(K C_*a(\lambda^2+a+1/d_1)+C_*/\sqrt u\) can be made less than \(c_4 a/100\), where \(c_4>0\) is a lower bound for the negative coefficient on the good times before this error. Here \(a\sqrt u\to\infty\). On the other times drop the negative terms. The integrated drift of \(g+Ka f\) on the last quarter is \(\le-c_5 av\) with fixed \(c_5>0\). At \(3v/4\) arithmetic-geometric mean, Markov on \(\operatorname{Tr} A\), and \(\mathbb E_Z\operatorname{Tr} A\le d_1\max y\sum_j\|x_j\|_1^2\) give \(g\le c_5 av/4\) with frame probability \(\ge.99\), using \eqref{eq:L15}, \eqref{eq:L18} and the decayed \(\kappa\). Also \(Ka f\lesssim_*a\). In the fixed-ratio case choose \(v/\Lambda\) large and \(r/v\) small after these constants. The martingale of this observable on the whole last quarter costs \(\le e^{-c a^2uv}\) at threshold \(c_5av/4\). We used no stochastic integral restricted by future frame tests.

Finally fix any physical endpoint with tail \(M_*=\sum_{j\ge d_1}s_j(R_vG_v X)^2>0\). The columns of \(R_vG_v XZ\) have real pairings, and after realification the covariance trace orthogonal to any \(d_1-1\) columns is at least \(M_*\) for a fresh column. For a centered Gaussian of trace \(\ge M_*\), the lower-tail probability at \(\epsilon M_*\) in squared norm is at most \(e(1+2/\epsilon)^{-1/2}\) by the exponential moment of the negative squared norm. Take \(\epsilon=c/d_1^2\) and union over leave-one-out distances. With frame probability \(\ge.99\) the least singular square is \(\ge c M_*/d_1^3\) by using a largest coefficient of a unit vector. The upper bound \(g(v)\le-c_5 av/3\) implies \eqref{eq:L19} for some smaller fixed \(c_1\). For every violating physical path, a fixed positive fraction of independent frames must therefore incur a stopped failure of \eqref{eq:L16} or of the scalar martingale, with successful initialization. Integrate this implication at the original joint law. This proves \eqref{eq:L19}, including the claimed probability, without charging a constant physical failure per patch.

\subsection{Use of the time scales}\label{inw:28.3}\label{sub:response-3}

For actual restoration at \(t=t_s,\ a=a_s\), start the projection at \(r=t_{s-1}\), ending it at \(v=\delta t\) with \(\delta>0\) fixed sufficiently small. The new entry estimate after the previous success uses \(b_r=O_*(1+\theta a_{s-1}r)\), or \(O_*(1+r)\) on the first late leg. Equations \eqref{eq:D4}--\eqref{eq:D6} give \(b_r+\Lambda+\sqrt t+t/\sqrt u=o(a t)\) and \(a^2t\to\infty\). Although \(r/(at)\) can diverge, \(r/v\to0\), the only geometric comparison used above. For growth apply \eqref{eq:L19} at the preceding observation with a fixed sufficiently small \(a\), individually on each part. The choices and counts are in Section~\ref{sec:growth}. The deterministic projection is used for the discarded directions in Section~\ref{sec:discard} and in the transfer at a successful return in Section~\ref{sec:restoration}.
\section{Replacing the outstanding diagonal by points}\label{inw:29}\label{sec:compress}
Use \(M=\lambda^{-2}\), \(u=M(4-E)+(\log M)/(4\pi)\), \(h^2=u/M\), \(D=u^{.0001}\), \(T=c_*u\), \(\log M\le 2J_{\rm ref}T\). The host has lattice side \(N_0=L_{\rm host}\), \(e^{4T}\le hN_0\le e^{6T}\), and volume \(V=N_0^2\). Use \(r(x,z)=h d_{\rm g}(x,z)\) and \(\mu=h^2\#\). With \(s_w=60\log u+O(1)\), insert the change at
\begin{equation}
\fit{
i=u^{3\cdot10^{-10}},\quad L=u^{2\cdot10^{-10}},\qquad
 \delta=e^{-L},\quad L_h^{\rm cut}=H_0=u^{4\cdot10^{-10}},\quad
 \sigma=\exp(-u^{6\cdot10^{-10}}).
}\label{eq:I1}
\end{equation}
An \(O(1)\) rounding of \(i\) to a unit endpoint of the source argument is harmless. Thus \(s_w\ll i\ll T_1=D^{1.3}\), \(\sqrt i+\log u=o(L)\), but \(L=o(i)\). The last comparison makes a generic \(e^{C i}\) bound too expensive in the insertion proof. The scale \(\sigma\) is for the later determinant comparison. There is no Gaussian draw of variance \(\sigma^2\) in the present change.

Let \(\beta=\gamma e^{-i}\), \(\gamma=1/(M(1-e^{-T}))\), \(\ell=\sqrt{u/\beta}\), and \(\rho=d_{\rm g}/\ell\). At the insertion time on the reached real trajectory let
\begin{equation}
\fit{
\begin{gathered}
G=(H-E-\beta[\nu])^{-1},\quad \nu=\operatorname{diag}G,\quad y=\Im\nu>0,\\
 R=[\sqrt{\beta y}],\quad C=RGR,\quad c_x=\beta y_x^2/u,\quad Q_{xz}=\beta G_{xz}^2 .
\end{gathered}
}\label{eq:I2}
\end{equation}
Use counting coordinates, \(\|z\|_{a,c}=\|z/\sqrt c\|_{L^a(c)}\). The mixed norm is \(4/3,c\to4,c\). Write \(L_h=h^{-2}(4-A_{\rm hop})\). 

Let \(d\) be the outstanding real diagonal correction on the marked warm tiles, with sign chosen so the old real matrix contains \(-[d]\). Unmarked signed residuals are kept. Tiles have polynomially bounded scaled sides, bounded below by one, and disjoint interiors. Suppose on each such tile
\begin{equation}
\sum_x |d_x|\le u^{1.1},\qquad \|d\|_{2,\#}\le h u^C .\label{eq:I3}
\end{equation}
The proof also works with arbitrary fixed polynomial upper bounds in \eqref{eq:I3} and a bounded number of overlapping layers by summing the estimates. The marked set is contained in the statically charged set of Section~\ref{sub:compress-2}. For \(h\le e^{-L_h^{\rm cut}}\), subdivide every marked tile into comparable rectangles of scaled sides comparable to \(\delta\), using integer roundings. In each cell \(J\) fix one lattice anchor \(p_J\) in the middle half. Put \(\pi(z)=p_J\) for \(z\in J\), and
\begin{equation}
(Pd)_a=\sum_{z:\pi(z)=a}d_z,\qquad U=d-Pd .\label{eq:I4}
\end{equation}
The sum is a signed mass, with no factor \(h^2\). Extend \(\pi\) by the identity off the marked cells. If \(h> e^{-L_h^{\rm cut}}\) keep the literal diagonal, \(\pi=\mathrm{id},\ P=I,\ U=0\). Either rule works at equality. In the compressed case the centers can be taken wholly from a fixed net, or additional to the later list centers. Take the union separated by \(c_0\delta\) if separation is required. The estimates on the jump do not need separation of distinct centers beyond the per-cell condition.

The estimates \eqref{eq:I3} follow from \eqref{eq:L10} and \eqref{eq:L12} on the charge cap. We work with the physical units of the latter estimate.

Use the following conditional inputs at time \(i\).

\par\smallskip\noindent\(\bullet\)\enspace Use \eqref{eq:gap}, \eqref{eq:regular} with slack in the fixed tolerances, including \(\|Q\|\le q<1\), bounded grid masses above and below, the relative form comparison and sufficiently many fixed weighted fourth and mixed bounds. On the linear schedule the empirical tolerance may be a fixed small constant. If the stronger condition \(\|Q\|\le1/8\) is needed, provide it with a fixed margin or allocate a vanishing error to this jump.
\par\smallskip\noindent\(\bullet\)\enspace Use \(\log(2+\max_{xz}(|G_{xz}|+1/y_x))\le C(1+\sqrt i+\log u)\), together with \eqref{eq:restr} for the two-site sources from \(s_w\) to \(i\) at sufficiently many fixed orders. This is the entry input at the new observation, not the later restart allowance \(e^{C i}\). For any desired order \(m\) in the conclusions it suffices to have \eqref{eq:restr} through \(2m\), taking \(m\) large enough as in Section~\ref{sub:compress-5}.
\par\smallskip\noindent\(\bullet\)\enspace Before the jump the real part consists of hopping, a Gaussian diagonal on the rough-field guard \eqref{eq:G29} with polynomial constants, the marked diagonal, and possible other real terms of polynomial scaled norm and polynomial scaled range, including unmarked signed residuals. More explicitly, a scaled nondiagonal piece \(h^{-2}K\) has counting operator norm \(\le u^C\) and zero entries beyond scaled distance \(u^C\). A polynomial number of such layers suffices, with disjoint terms on one layer. Other scaled diagonal errors with polynomial local \(L^2(\mu)\) bounds are harmless. Use \eqref{eq:G28}--\eqref{eq:G30} on the native field without grouping. Its variance is \(\gamma(1-e^{-i})\le Ch^2/u\), so the event costs at most \(e^{-A u}\) for arbitrary fixed \(A\) before selection.
\par\smallskip\noindent\(\bullet\)\enspace For each protected list use its current real coefficient subspace, a lower Gram bound \(e^{-o(L)}\) in original Euclidean coefficients and the fourth norm guard on that span. The verification of this claim is in Section~\ref{sub:compress-6}. No choice of that space after a future success is used.

\textbf{Conclusion.} On these inputs and the static event in Section~\ref{sub:compress-2}, \(H+[U]\) has a positive root \((G^+,\nu^+)\) at the same \(\beta\), with no loss of directions. For every required fixed \(m\),
\begin{equation}
\sup_{x,y}(1+\rho(x,y))^m |G^+_{xy}-G_{xy}|
          \le e^{-L/16+o(L)} .\label{eq:I5}
\end{equation}
The estimates \eqref{eq:gap}--\eqref{eq:regular}, the list bounds and the entry estimate persist up to an additive or relative \(e^{-c_1L}\) error as appropriate, with \(c_1>0\). We will use \eqref{eq:I5} directly at the change of labels in Section~\ref{sec:growth}.
\subsection{Static sparsity on the only volume needed for the insertion}\label{inw:29.1}\label{sub:compress-2}

Use the following consequence of the warm assignment estimate, from \eqref{eq:L9}. For any deterministic set \(S\) of tiles, with \(\mathcal W\) the reached warm event and \(\mathcal X_0\) the set of actually charged tiles,
\begin{equation}
\fit{
\mathbb E\,\mathbf1_{\mathcal W}\mathbf1_{\{S\subset\mathcal X_0\}}
                   e^{a\sum_{A\in S} B_A}\le e^{o(|S|)},\qquad
 B_A\ge H_{\rm act}=D^{1.4}=u^{.00014}\quad(A\in\mathcal X_0).
}\label{eq:I7}
\end{equation}
Here \(a>0\) is fixed. A bound for products of \(e^{a B_A}-1\) on distinct deterministic tiles implies this one with a smaller \(a\) by the positive floor. A marked mask can be chosen using the entire array provided every marked tile is in \(\mathcal X_0\). If a bounded number of neighboring layers are attached to each charged tile, count charged tiles in the correspondingly enlarged ball and multiply the resulting count by that fixed number.

Every scaled ball of radius \(e^{100i}\) fits in a ball of radius \(2e^{100i}\) around a deterministic tile center. These larger balls meet at most \(e^{O(i)}\) tiles each, as the scaled tile diameters are polynomial and the grid has bounded local multiplicity. There are at most \(e^{12T+o(T)}\) possible centers. A union over \(m_0\) distinct charged tiles in a ball costs, on \(\mathcal W\), at most
\[
\exp\{12T+o(T)+O(i)m_0-a H_{\rm act}m_0+o(m_0)\}.
\]
For \(m_0=\lceil 4(A+20)T/(aH_{\rm act})\rceil\) this is \(\le e^{-(A+2)T}\) for any prescribed fixed \(A\). This is a union over scaled tiles only. In particular the total \(\ell^1\) costs of \(d\) and \(Pd\) in each such ball are polynomial, and \(h^{-1}\|d\|_{2,\#}\) there is polynomial. Since \(h\ell\asymp u e^{i/2}\), every ball of fixed radius in \(\rho\) has these bounds with room. The sparse event is measurable before the change and uses no future increments. Disjointness at polynomial distances by itself would not give this bound.

\subsection{Incoming entries and Hölder estimates without the factor \texorpdfstring{\(e^{C i}\)}{exp(C i)}}\label{inw:29.2}\label{sub:compress-3}

Write \(w_m(x,y)=(1+\rho(x,y))^{-m}\) and \(\|K\|_{(m)}=\sup |K_{xy}|/w_m(x,y)\). The incoming entry and commutator bounds imply
\begin{equation}
\|G\|_{(2m)}+\max_x y_x^{-1}\le e^{o(L)} .\label{eq:I8}
\end{equation}
Indeed the source regularizer from \(s_w\) at this time is \(e^{O(1+s_w)-(i-s_w)/100}=e^{-\Omega(i)}\). Take the two sources \(e_x,e_y\) in \eqref{eq:restr}. Every positive-order chord commutator through order \(2m\) is bounded at these entries by \(C_m\sqrt{(y_x+\kappa_i)(y_y+\kappa_i)}\). At least one of the four chord differences divided by \(\ell\) dominates \(c\rho(x,y)\), by the sine inequality on each half-period. Use the separate entry cap for order zero. This gives \eqref{eq:I8} with \(\log\) bound \(O_m(1+\sqrt i+\log u)\).

We claim that for \(r=r(x,x')\le1/8\) and the free kernel \(K_h\) of Section~\ref{sub:restart-1},
\begin{equation}
 \big|(G+K_h)_{xy}-(G+K_h)_{x'y}\big|\le e^{o(L)}r^{1/4}.
 \label{eq:I9}
\end{equation}
Use the unit-height resolvent \(F=(H_i^0-E-\mathrm{i}h^2)^{-1}\).
Put \(W=G^{-1}-F^{-1}\). In counting entries the resolvent identity reads
\[
 G_{xy}=F_{xy}-h^2\sum_z F_{xz} f_y(z),\qquad f_y=h^{-2}WG e_y.
\]
On any scaled unit square \(\|f_y\|_{2,\mu}\le e^{o(L)}\).
For the signed blocks apply their scaled operator bound to the
column on the polynomial enlargement determined by their range.
For the marked diagonal use its local second norm after scaling.
Both estimates follow from \eqref{eq:I8}, as does the one for
the remaining diagonal \(\mathrm{i}I-(\beta/h^2)[\nu]\).

By \eqref{eq:G30} the desired difference for \(F+K_h\) costs
\(u^C\sqrt r\), increasing the constant at fixed distances.
In the sum, take \(r\ge h\) since equal sites need no estimate.
Within \(3\sqrt r\) of \(x\), Cauchy--Schwarz and the polynomial
bound on \(F\) give \(e^{o(L)}\sqrt r\). Outside, the free first
difference bound after \eqref{eq:G30} gives
\(|F_{xz}-F_{x'z}|\le u^C\sqrt r\). Interpolate with
\eqref{eq:G44}, valid for this native field by the same conjugation,
to obtain \(u^C r^{1/4}\exp(-u^{-C}r(x,z))\). Summation over
unit squares costs only a polynomial in \(u\). This proves
\eqref{eq:I9} in either variable without using the inverse
absorption at time \(i\).

\subsection{Pairing consecutive insertions}\label{inw:29.3}\label{sub:compress-4}

Fix \(m>4\), to be enlarged for the requested outputs. For a nonnegative density \(\zeta_z\) of polynomial total mass on every unit \(\rho\)-ball write
\[
J_m(\zeta)=\sup_x\sum_z w_m(x,z)\zeta_z\le u^C.
\]
The bound follows by covering dyadic shells by \(O((1+R')^2)\) unit balls. We use it for \(|d|,|Pd|,|U|\), and the constant density \(\beta\), since \(\beta\ell^2=u\). For two kernels \(X,Y\),
\begin{equation}
\|X[a]Y\|_{(m)}
 \le C_m J_m(|a|)\|X\|_{(m)}\|Y\|_{(m)} .\label{eq:I10}
\end{equation}
Indeed \(w_m(x,z)w_m(z,y)\le 2^m w_m(x,y)(w_m(x,z)+w_m(z,y))\). The estimates still hold when \(z\) in either weight is replaced by \(\pi(z)\), because \(r(z,\pi(z))=O(\delta)\ll h\ell\). This is the summation that avoids both host-volume losses and a count of sites in a ball of scaled radius \(e^i\).

In the compressed case split, for each \(x\), the points \(z\) at \(r(x,z)=\delta^{1/2}\). In the near part,
\begin{equation}
\sum_{r(x,z)\le\delta^{1/2}} |d_z|
 \le C (1+\delta^{1/2}/h)\,h u^C
 \le e^{-L/2+o(L)} .\label{eq:I11}
\end{equation}
In the far part \eqref{eq:I9} and the free gradient bound give
\[
|G_{xz}-G_{x,\pi(z)}|\le e^{-L/4+o(L)} .
\]
Indeed a shortest path of length \(O(\delta)\) stays at distance at least \(\delta^{1/2}/2\) from the source. Interpolating with \eqref{eq:I8} in the far part yields the uniform bound
\begin{equation}
|G_{xz}-G_{x,\pi(z)}|
 \le e^{o(L)}w_m(x,z)
          (e^{-L/16}+\mathbf1_{\{r(x,z)\le\delta^{1/2}\}}).\label{eq:I12}
\end{equation}
This proof also applies to any deterministic site shift of scaled size \(O(\delta)\). Only \eqref{eq:I11} requires the regularity of the weights being summed.

Write the kernel of \(G[U]G\) as
\[
\sum_z d_z\{(G_{xz}-G_{x,\pi(z)})G_{zy}
                +G_{x,\pi(z)}(G_{zy}-G_{\pi(z),y})\}.
\]
The far parts use \eqref{eq:I10}, \eqref{eq:I12}. For the near parts use \eqref{eq:I11} at \(x\) or \(y\), retaining the weight on the other factor by the triangle inequality. Thus
\begin{equation}
\|G[U]G\|_{(m)}\le e^{-L/16+o(L)} .\label{eq:I13}
\end{equation}
In the literal case the bound is automatic.

Set \(A=G[U]\). Although the absolute row bound for \(A\) need not be small, \(A^2=G[U]G[U]\) has sup operator norm \(e^{-L/16+o(L)}\) by \eqref{eq:I13} and the density estimate. Its left action on kernels in \(\|\cdot\|_{(m)}\) has the same bound by \eqref{eq:I10}. Therefore \(I+A\) is invertible, and the frozen inverse at the old field satisfies
\begin{equation}
G_b=(G^{-1}+[U])^{-1}=(I-A^2)^{-1}(G-G[U]G),\qquad
 \|G_b-G\|_{(m)}\le e^{-L/16+o(L)} .\label{eq:I14}
\end{equation}

To correct the field let \(G_v=(G_b^{-1}-\beta[v])^{-1}\) and \(\mathcal F(v)=\operatorname{diag}(G_v-G)\). For \(\|v\|_\infty\le e^{-L/32}\), \eqref{eq:I10} with density \(\beta\) gives an absolutely convergent inverse series and
\[
\|G_v-G\|_{(m)}\le e^{-L/16+o(L)}+e^{o(L)}\|v\|_\infty .
\]
The derivative is \(\mathcal F'(v)=\beta G_v^{\circ2}\), where \(\circ2\) is entrywise squaring. The difference from \(Q\) costs at most \(e^{-L/32+o(L)}\) in absolute row and column sums. By Ward, \(|Q|y=y\). For every integer \(a\ge0\),
\[
\|Q^a\|_{\infty\to\infty}\le
       \min\{\max y/\min y,\sqrt V\,q^a\}.
\]
Sum through a sufficiently large multiple of \(1+\log V\) with the first bound and use the second afterwards. Since \(\log V=O(u)\), \(\|(I-Q)^{-1}\|_{\infty\to\infty}\le e^{o(L)}\). It follows that
\[
v\longmapsto (I-Q)^{-1}(\mathcal F(v)-Qv)
\]
contracts the stated ball strictly into itself. The fixed point has sup norm at most \(e^{-L/16+o(L)}\). In particular its imaginary shift keeps \(y\) positive. Setting \(G^+=G_v\) gives \eqref{eq:I5} and
\begin{equation}
\max_x (|\nu_x^+-\nu_x|+|y_x^+/y_x-1|+|\log y_x^+-\log y_x|)
       \le e^{-L/16+o(L)} .\label{eq:I15}
\end{equation}
Iteration is measurable and also works uniformly along \(\tau U,\ 0\le\tau\le1\), if a continuous insertion is desired.

\subsection{Spatial estimates, relative forms and the next real restart}\label{inw:29.4}\label{sub:compress-5}

Take \(m\ge 2k+20\) for each required outgoing order \(k\), enlarging it for any additional fixed source orders. Only the preceding leg needs the higher incoming order \(2m\) in \eqref{eq:I8}, which fits the fixed backward order choice by enlarging that order in advance. The large constants in \(\|\cdot\|_{(2m)}\) multiply vanishing errors. The resulting low-order bounds can be taken as the old bounds plus a fixed small tolerance, before fixing high-order constants.

For any field \(v\), the identities in counting coordinates are
\begin{equation}
\|Rv\|_{4,c}^4=u\beta\sum_x |v_x|^4,\qquad
 \|Rv\|_2^2=\beta\sum_x y_x|v_x|^2 .\label{eq:I16}
\end{equation}
For a site column and \(0\le b\le k\), apply \eqref{eq:I5} with \((1+\rho)^b\), then sum on dyadic annuli. The \(a\)-th powers of the remaining weight sum to \(O(\ell^2)\) for \(a=2,4\) by \(a(m-b)>2\). Thus
\begin{equation}
\fit{
\sup_y\left(\|[(1+\rho(\cdot,y))^b]R(G^+-G)e_y\|_{4,c}
    +\|[(1+\rho(\cdot,y))^b]R(G^+-G)e_y\|_2\right)
 \le e^{-L/16+o(L)} .
}\label{eq:I17}
\end{equation}
This uses \(\beta\ell^2=u\), rather than the full microscopic volume. For unperturbed columns the same estimate with upper bound \(e^{o(L)}\) follows from \eqref{eq:I8}. Multiplication by \(R^+R^{-1}\) and conversion between \(c,c^+\) preserve the bounds by \eqref{eq:I15}. The normalized fourth column is \(RG e_y/\sqrt{y_y}\), whose fourth norm to power four gives the test \(J_0\). Applying the same argument to the weighted column transfers \(J_{2b}\). Equivalently
\[
J_{2b}=\sup_x u\beta\,y_x^{-2}\sum_z \rho(x,z)^{4b}|G_{xz}|^4 .
\]
All tests of prescribed lower orders follow with the same error, including the column forms of the commutator estimates. The second and fourth norm bounds in \eqref{eq:I17} hold for linear combinations with an extra \(\ell^1\) coefficient norm. The pointwise bound for every fixed positive-order commutator follows directly from \eqref{eq:I5}. On the other hand \eqref{eq:I15} gives uniform relative changes in the masses and \(e^{-L/16+o(L)}\) in the empirical error after dividing by the square side. The analytic gap changes by at most that amount by the Schur test used in Section~\ref{sub:compress-4}.

For the mixed bounds write a counting matrix \(B\) in the field representation with kernel \(B_{xz}/\sqrt{c_x c_z}\) and measure \(c\). This kernel for \(C^+-C\) is bounded in absolute value by \(e^{-L/16+o(L)}w_m(x,z)\), since \(\beta/\ell^{-2}=u\), by \eqref{eq:I5}, \eqref{eq:I8} and \eqref{eq:I15}. For a current cell \(I\) multiply on the left by \((1+\rho(\cdot,I))^k\) and restrict inputs to \(I\). The kernel bound then has \(w_{m-k}\). Its sup bound gives the \(1\to\infty\) estimate, and its absolute row and column integrals in measure \(c\) are bounded by \(e^{-L/16+o(L)}\) by the cell mass bound. Interpolation between these operators and the Schur \(2\to2\) estimate gives the mixed bound for the difference. Use \eqref{eq:I15} to change the external norms of the old matrix. Transposes and adjoints satisfy the same estimates. This proves the weighted mixed estimates with the original leading constants up to vanishing slack. This reasoning also works for polynomial weights on both legs whose combined order is less than \(m-2\) and whose product is bounded by \(C(1+\rho(x,z))^{m-3}\) on the input-output support.

For the form comparison, pointwise
\begin{equation}
u^{-1}\big||C^+_{xz}|^2-|C_{xz}|^2\big|
       \le e^{-L/16+o(L)} c_x c_z w_m(x,z).\label{eq:I18}
\end{equation}
The kernel on the right without the small coefficient has energy at most \(C\mathcal D_{c,i}(f)\), with the cell variances and squared neighboring mean differences of \eqref{eq:regular}. Indeed insert the two cell means into each squared difference. The two variance terms are controlled by the row and column sums after integrating one variable, using the upper masses. For a fixed offset \(v\) on the grid, sum the mean differences over translations. Telescoping a shortest horizontal then vertical path costs \(|v|_1^2\) times the full sum over neighboring pairs, and \(\sum_v(1+|v|_1)^{-m}|v|_1^2<\infty\). This proves the relative estimate even at the lowest nonconstant frequencies. The cell variances change relatively by \(1+O(e^{-L/16+o(L)})\) by minimization over constants. The changes in each mean cost at most \(e^{-L/16+o(L)}\) times the square root of its initial cell variance by Cauchy--Schwarz and the mass lower bound. Thus the comparison with \(\mathcal D_{c^+,i}\) persists.

\subsubsection{The real form after moving the diagonal}\label{inw:29.4.1}

It would be incorrect to use a polynomial scaled sup norm on \([Pd]\). We give a polynomial form bound with no dependence on \(h^{-1}\) beyond \(\log(1/h)\le C u\). Assume first the compressed case. Let \(b_J=\sum_{z\in J}|d_z|\), with \(d\) replaced if desired by the sum of absolute discrepancies over stages, satisfying \eqref{eq:I3}. On each anchor cell \(b_J\le u^C\delta\) by counting sites and Cauchy--Schwarz. Denote the unweighted cell mean by \(\bar v_J\), and use the internal-edge gradient norm. In two dimensions,
\begin{equation}
|v(p_J)-\bar v_J|^2\le C(1+\log(\delta/h))\|\nabla_h v\|_{2,\mu;J}^2.\label{eq:I19}
\end{equation}
For example expand in the Neumann cosine modes on \(J\). A normalized mode in \(\mu\) has squared supremum \(O(\delta^{-2})\), its eigenvalue at index \((a,b)\ne(0,0)\) is at least \(c(a^2+b^2)/\delta^2\), and the reciprocal weighted sum is \(O(1+\log(\delta/h))\). The \(a=b=0\) mode cancels. The oscillation contribution in \(\sum_J b_J |v(p_J)|^2\) is therefore bounded by \(u^C\delta\|\nabla_h v\|_2^2=o(1)\|\nabla_h v\|_2^2\).

For the means define \(b(x)=b_J/\mu(J)\) on \(J\), zero off the marked cells. Jensen and \eqref{eq:I3} give a polynomial \(L^2(\mu)\) bound for \(b\) on every scaled unit square, since \(b\) is the cell averaging of \(h^{-2}|d|\). Also \(\sum_J b_J|\bar v_J|^2\le\int b|v|^2\,d\mu\). On unit squares apply Hölder and the interpolation \(\|v\|_4\le\|v\|_2^{1/3}\|v\|_8^{2/3}\), using fixed collars for the local \(H^1\to L^8\) estimate. Young's inequality and bounded overlap give, for any fixed \(\epsilon>0\),
\begin{equation}
\sum_J b_J |v(p_J)|^2
 \le\epsilon\|\nabla_h v\|_{2,\mu}^2+u^{C_\epsilon}\|v\|_{2,\mu}^2 .\label{eq:I20}
\end{equation}
The left side dominates the absolute quadratic form of \(h^{-2}[Pd]\) in \(L^2(\mu)\). A bounded number of comparable grids can be treated separately. The same estimate in the literal case follows directly from the local second norm of \(h^{-2}d\). It holds for every subcollection, so later partial restoration does not spoil the bound. If a later comparison allows additional point masses with total absolute mass \(e^{-\Omega(u^{6\cdot10^{-10}})}\) per unit square, they also satisfy \eqref{eq:I20} by the local point estimate \(\sup |v|^2\lesssim u\|v\|_{H^1}^2\) with a fixed collar.

The full scaled real form thus keeps its lower bound \(c L_h-u^C\) as on the original rough guard. For the scaled negative inverse pencil at the new root, imaginary testing gives a minimum mass \(\beta\min y^+/h^2\ge e^{-i-o(i)}\). Real testing and \eqref{eq:I20} give an \(H^{-1}\to H^1\) inverse bound \(e^{i+o(i)}\). In detail, for \(X=\|v\|_{H^1}\) and \(F\) the \(H^{-1}\) source norm, one has \(\|v\|_2^2\le e^{i+o(i)}FX\) and \(X^2\lesssim FX+u^C\|v\|_2^2\). Conjugation by a real exponential with scaled slope \(q_0=e^{-3i/2}\) costs \(O(q_0+q_0^2)\) in hopping form norm by the bond expansion used in \eqref{eq:G40}. The diagonal is unchanged, and on each signed piece subtracting a constant exponent on the support costs at most \(u^C q_0\) by its polynomial scaled diameter and scaled norm. For a finite-range operator without specified disjoint pieces the same follows by partitioning into boxes of side its range, using operator compression on each neighboring pair and bounded overlap. Point duality gives
\begin{equation}
|G^+_{xz}|\le e^{i+o(i)}\exp(-q_0 r(x,z)).\label{eq:I21}
\end{equation}
This is used only for restarting the sources in Section~\ref{sub:response-1}, after the much sharper insertion estimates. It supplies initial \(1\to\infty\) unscaled and \(1\to 2,4,c^+\) left-normalized bounds \(e^{C_m i}\) for every required chord commutator by the sum as in \eqref{eq:I16}. The new regularizer can therefore be chosen with exponent \(C_\kappa(1+i)\) as in \eqref{eq:F58}. Since \(T_1/i\to\infty\) it is negligible at the next test.

By \eqref{eq:meshbudget}, \(\log(1/h)\le J_{\rm ref}T\), and the log number of site labels is \(O_*(T)\). We can include them directly in the source tests of Section~\ref{sub:response-1}.

\subsection{Source lists, including changes of the sampling sites}\label{inw:29.5}\label{sub:compress-6}

Let \(S_0\) be the matrix of a list of \(k\le u\) probability columns and \(V_0\) an orthonormal real frame of \(r_0\) retained directions in the original coefficient space. Then \(\|S_0V_0\|_{2\to1}\le\sqrt k\). Write
\[
Y_0=V_0^\top S_0^\top\Im G\,S_0 V_0,\qquad
 Y_0^+=V_0^\top S_0^\top\Im G^+ S_0 V_0 .
\]
By \eqref{eq:I5},
\(\|Y_0^+-Y_0\|\le k e^{-L/16+o(L)}\).
The fourth root is the ordinary fourth norm of \((u\beta)^{1/4}G S_0V_0 w\) by \eqref{eq:I16}, independent of the current \(y\) in this representation. Its change on \(\|w\|_2\le1\) is at most \(\sqrt k e^{-L/16+o(L)}\) by \eqref{eq:I17}. For \(\lambda_{\min}(Y_0)\ge e^{-o(L)}\), normalizing by \(Y_0^{-1/2}\) thus yields a relative Gram error \(e^{-L/16+o(L)}\) and the same additive error in the normalized fourth root. The fourth-to-squared-Gram bound and every fixed available slack in the reset test are preserved. No rank loss is needed. These are simultaneous estimates even if a family of lists or a retained subspace is selected at the change from past data.

The estimate needed for the incoming Gram is proved in Section~\ref{sub:joint-2} by Itô's formula in the original coefficient coordinates. Its right side at \(i^-\) is \(o(L)\), as \(ik/u\lesssim u^{3\cdot10^{-10}-.000004}\).
\section{Location of the points}\label{inw:30}\label{sec:centers}
\subsection{Choosing centers}\label{inw:30.1}

In the fine regime \(\log(1/h)>H_0\), use boxes of scaled side comparable to \(\delta=e^{-L}\), respecting tile boundaries, and select one site in the middle half of each. At time \(i\) replace \(d_S\) on the marked tiles by the signed sum of its values in each box placed at the selected site, denoted by \(P d_S\). In other words install \([d_S-Pd_S]\) in the reference. The new outstanding diagonal is exactly \([Pd_S]\). Its total absolute mass has not increased, and every atom has magnitude at most \(u^C e^{-L}\) by Cauchy--Schwarz. The new real reference evolves with the original independent future increments. The change of its self-consistent field is part of the input from Section~\ref{sec:compress}.

Here is the scale reason for the insertion. On each box the signed difference has vanishing sum. If \(G\) at \(i\) is bounded by \(\exp(O(\sqrt i+\log u))\), multiplying a positive power of \(\delta\) by two such factors still gives exponential decay in \(L\). In \(G[d-Pd]G\) the differences come from the regular parts of the two columns, except near their real logarithmic singularities. The mass near a singularity is small by the second norm of \(d\). Pairing two successive factors of the inverse expansion uses this cancellation before taking absolute values. An estimate \(e^{O(i)}\) for the incoming entries would destroy this argument.

In the coarse regime \(\log(1/h)\le H_0\), set \(P=I\). Take every site as a possible variable. In either case a polynomial number of tiles with a polynomial scaled buffer use at most \(n\le e^{O(H_0+\log u)}\) sites in the later comparison. Use all the selected sites in this buffer, including those with zero charge. This ensures that a list can be tested irrespective of which corrections vanish. For the singleton lists on the fine mesh one only needs a sparse subfamily. In each cell of scaled side comparable to \(u^{-10}\) designate a single interior \(\delta\)-box in advance. Its possible centers give the candidate list labels. When \(\log(1/h)\le H_0\) use a deterministic grid of comparable spacing if \(h<u^{-10}\) and all sites otherwise.

In the fine regime let \(U=\exp(10L)\), used in place of the precision parameter \(u\) of Proposition~\ref{pr:chart}. At every potential center put \(\lceil u^{120}\rceil\) candidates within its box, separated so the corresponding Dirichlet squares are disjoint. Choose their placement deterministically, with first candidate the nominal center. The local parameter \(M'\) for a late observation \(t\) is defined by \((M')^{-1}=\gamma(1-e^{-t})\). Then \(M'\sim M,\ \log M'\le13U,\ d M'\le 2U\). The small square in Section~\ref{sec:lattice} has side comparable to \(\sqrt{M'}U^{-24B_{\rm ch}}\) in lattice units. It satisfies the fine-mesh size condition for any fixed admissible \(B_{\rm ch}\), since \(L=o(H_0)\). Its scaled side is \(O(\sqrt u\,U^{-24B_{\rm ch}})\). Thus the candidates fit, including the enlarged squares and all the choices for the finitely many late times at one candidate. Different candidates have disjoint data. The square sides may depend on the observation time, while the candidate site stays the same.

At \(i\), standardize the actual native Gaussian diagonal to variance one and call it \(X\). Impose the regular center tests in Section~\ref{sec:map}, including \eqref{eq:P31}, at each candidate for every late time, with independent Gaussian sketches sampled by \(i\). Use the operator and rational functions with \(M'\) for that late time. The unconditional failure probability per candidate can be made at most \(e^{-100L}\). This follows from the arbitrary polynomial precision in Section~\ref{sec:map} with parameter \(U\). These are unconditional native tests even though the accepted warm history can depend on the same variables. Choose the first successful candidate, declaring an exception if none succeeds. The tests at one center
are grouped before using independence across disjoint prospective
centers. The chance of no success in a box is at most
\(\exp(-100L\lceil u^{120}\rceil)\). A union over at most \(e^{O(T)+O(L)}\) boxes is affordable. For any tile with at most \(e^{2L+O(\log u)}\) boxes, the probability of at least \(u^2\) nominal failures is at most
\[
\big(e^{2L+O(\log u)} e^{-100L}\big)^{\lfloor u^2\rfloor}.
\]
Thus, up to a single exception much smaller than \(e^{-A_0T}\), only polynomially many nominal locations per tile move. This selection does not need information after \(i\).

\subsection{Location and growth estimates}\label{inw:30.2}

For a fixed candidate use its own warm diagonal, extended by
zero on the rest of the buffer. Fix weights at the nominal locations
at warm time using twice the absolute value of the signed sum of
this diagonal in each box plus a floor. Moving the observation site within its box leaves this weight unchanged. Take the floor \(e^{-J_0/2}\) at every tested site. With \(n\) labels in the candidate's
buffer, the total floor is \(n e^{-J_0/2}=o(1)\) since
\(\log n=O_*(H_0+\log u)\). In the coarse regime use the original sites with the same floor. The weights, denoted by \(w_j\), obey \(\log^+(1/w_j)\le J_0/2\), and we can enlarge the bound \(u^{1.1}\) on the sum by a fixed factor. For the marked construction with the costs of \eqref{eq:L10}, the stronger bound \(u^{1.03}\) leaves this slack. A late test of a single source may omit a site from the varied set. Determinant estimates on the retained set follow by restriction, or by setting the removed shift to zero and using a principal minor.

For use in the growth input, up to \(i\) keep just the nominal sites. The few relocated sites added at \(i\) have total weight at most \(e^{-L+O(\log u)}\) per candidate component. Their weighted rows and columns in the compressed inverse have joint Hilbert--Schmidt norm at most
\[
C\max |G_{xz}|\,\Big(\sum_{\rm moved}w_x\sum_z w_z\Big)^{1/2}
                         \le e^{-L/2+o(L)}.
\]
Their weighted absolute diagonal sum is smaller still. This also applies after subtraction of a polynomial scalar on the diagonal. For the exterior products in Section~\ref{sec:growth}, restrict the old low-rank terms to the retained coordinates, pad them by zeros and include the new rows in the initial small error. This explains how to avoid a union over plans with one freely chosen center in every box. At and after \(i\) the new choices have been observed.
\section{Projection of the response to a family of sources}\label{inw:31}\label{sec:discard}
An orthogonal projection selected at one observation time leaves a small remainder in the second norm. The next step is to propagate that remainder in a way that also bounds its contribution to the trace. We sum the squared column lengths before estimating the stochastic error. In particular no union over all directions in the full space of marked atoms is used.

\subsection{Aggregating the raw source differentials}\label{inw:31.1}\label{sub:discard-1}

Use the ordinary stops in Section~\ref{sub:response-1} on an uninterrupted interval \([s,v]\) with \(v\le T\). Specify a matrix \(X\) at \(s\) with real columns \(x_j\), possibly redundant. Write
\[
\nfit{
Z_{lj}=R\partial^lG x_j,\quad
 N_{lj}=\|Z_{lj}\|_2^2,\quad
 f_{lj}=\|Z_{lj}\|_{4,c}^4,\quad b_{lj}=\sqrt{f_{lj}},\quad
 N_l(X)=\sum_j N_{lj},\quad S_l(X)=\sum_j b_{lj}.
}
\]
Use the four scaled chord commutators separately and the finite required orders in either orientation. In particular \(N_0=\operatorname{Tr}(X^t\Im G X)\). The norm conventions are those of Section~\ref{sec:sources}. Write \(N_{\le l}\) for the sum over orders through \(l\) and \(\sigma(H)=\sqrt{\mathfrak q H}\) for the diffusion coefficient norm of a scalar \(H\). For a Hilbert-valued process this denotes the square root of the sum of the coordinate bracket rates. Absolute constants below can depend on the fixed orders and ordinary stops.

The following bounds hold with \emph{no} factor from the number of columns, suppressing \(X\).
\begin{equation}
\fit{
\begin{aligned}
 |\mathfrak D N_0|&\le C_* N_0/\sqrt u,\qquad
                  \sigma(N_0)\le C_* S_0/\sqrt u,\\
 \mathfrak D N_l&\le -l N_l/2+C_l N_{<l}
                       +C_*N_{\le l}/\sqrt u\quad(l\ge1),\\
 \mathfrak D S_l&\le -(l+1/2)S_l+C_l N_{\le l}
                              +C_*(N_{\le l}+S_l)/\sqrt u,\quad l\ge0,\\
 \sigma(N_l)+\sigma(S_l)&\le C_*(N_{\le l}+S_{\le l})/\sqrt u .
\end{aligned}
}\label{eq:L22}
\end{equation}
To verify these, start with a single column. The commuted noise and drift in \eqref{eq:F59} have no metric denominators. For \(N_0\) use the imaginary part of the scalar pairing, for \(N_l\) keep \(1+l/2\) on the leading bare square as in \eqref{eq:F60}. The mean squared length of the response noise and the squared length of the drift insertion are bounded by \(C_*N_{\le l,j}/u\) in both second and fourth norms by \eqref{eq:F22}, \eqref{eq:F24} and the commuted operator bounds in Section~\ref{sub:sources-2}. The terms from \(dy\) contribute at most \(C_*N_{\le l,j}/\sqrt u\) in drift. In \(f_{lj}=u\beta\sum |(\partial^lG x_j)_z|^4\), the full noise squared against the Hessian costs \(C_l b_{lj} N_{\le l,j}+C_* b_{lj} N_{\le l,j}/\sqrt u\). Indeed the bare pairs are bounded by the weighted transition column second norms \(\sqrt{J_{2a}}\), \(0\le a\le l\), as in \eqref{eq:F60}, and apply Cauchy--Schwarz for response crosses. The drift insertion costs \(C_* f_{lj}^{3/4}\sqrt{N_{\le l,j}/u}\). Divide by \(2b_{lj}\) and drop the nonpositive Itô term. The exponent \(-1-2l\) becomes \(-1/2-l\). For the noise, \eqref{eq:F22} tested on the products gives
\[
\nfit{
\sigma(f_{lj})\le C_* u^{-1/2} f_{lj}^{3/4}
                          \sum_{a\le l} f_{aj}^{1/4},\qquad
 \sigma(N_{lj})\le C_*u^{-1/2}
       (N_{lj}+\sqrt{N_{lj}}\sum_{a\le l} b_{aj}^{1/2}).
}
\]
The \(N_{lj}\) on the right pays the exterior \(dy\). This proves the bounds by summation with the triangle inequality in noise coordinates. For any zero at positive order use \(\sqrt{f+\varepsilon^2}\), losing at most \(C_l\varepsilon\) in the drift, with no increase in the bracket bounds. Pass to zero for each fixed finite number of columns, or assign summable positive floors of arbitrarily small total. At zero order omit identically zero columns. All other \(b_{0j}\) are positive by invertibility.

For arbitrary given column maps \(Y,X\), put \(A_l(Y,X)=Y^t\partial^lG X\). In the Hilbert--Schmidt norm,
\begin{equation}
\fit{
\begin{aligned}
 \|\mathfrak D A_l+l A_l/2\|_{\rm HS}
 &\le C_*u^{-1/2}\sqrt{N_{\le l}(Y)N_{\le l}(X)},\\
 \sigma(A_l)&\le C_*u^{-1/2}\sqrt{S_{\le l}(Y)S_{\le l}(X)} .
 \end{aligned}
}\label{eq:L23}
\end{equation}
Indeed the scalar estimates follow from the two outside outputs of \eqref{eq:F59} paired across \(\partial^a V\) for the drift or \([\xi]\) for the noise. The bound \(\|\partial^a V\|\lesssim_* u^{-1/2}\) there uses \(I_{2a}\). Square and sum. When \(Y=X\), order zero, the \(j\)-th diagonal has drift and diffusion norm bounded respectively by \(C_*N_{0j}/\sqrt u,\ C_* b_{0j}/\sqrt u\). These estimates do not rely on independent Brownian motions for different columns.

\subsection{The absolute diagonal and Hilbert--Schmidt errors}\label{inw:31.2}\label{sub:discard-2}

Suppose \(B_*>0\) is known at \(s\), \(B_*\gg1\), and
\begin{equation}
N_0(s)+S_0(s)\le e^{-\gamma B_*},\qquad
   v/(B_*\sqrt u)=o(1),\qquad v/B_*^2=o(1)\label{eq:L24}
\end{equation}
with \(\gamma>0\) fixed. Assume \((1+v)^2\le e^{\gamma B_*/16}\), which will hold by the choice of the first observation. Except on conditional probability \(C_*(1+v)e^{-c_*u}\) intersected with the ordinary guards, the following inequalities hold on the entire interval.
\begin{equation}
\fit{
\begin{aligned}
 N_0+S_0&\le e^{-3\gamma B_*/4},\\
 Z(t)&=X^t(G_t-G_s)X,\\
 \|Z(t)\|_{\rm HS}+\sum_j|Z(t)_{jj}|&\le e^{-\gamma B_*/2}.
 \end{aligned}
}\label{eq:L25}
\end{equation}
Here \(c_*>0\) in a failure estimate is a fixed deviation constant, independent of the small volume multiplier.

In fact take \(h_*=e^{-\gamma B_*},\ B=N_0+h_*\). For \(S_0/B\) the first and third lines of \eqref{eq:L22} give on a fixed large stop \(H\) drift at most \(-S_0/(2B)+C_0+O_H(u^{-1/2})\) and bracket \(O_H(1/u)\), including the cross terms by Cauchy--Schwarz. It starts below one. Choose \(H\ge100(1+C_0)\), integrate over unit pieces with martingale oscillation \(H/200\) per piece and use the geometric sum of the damped errors. This excludes contact, with failure \(O_*((1+v)e^{-c_*u})\). Now \(\log B\) has upper drift \(C_*/\sqrt u\), bracket \(C_H/u\). A rise of \(\gamma B_*/8\) costs \(\le\exp(-c_*u B_*^2/v)\) by \eqref{eq:L24}. This proves the first line of \eqref{eq:L25}.

To see the other claims, set \(z_j(t)=Z(t)_{jj}\) and use
\[
\Psi(t)=\sum_j\sqrt{|z_j(t)|^2+ f_{0j}(t)} .
\]
For each term differentiate the expression inside the square root, dropping the nonpositive second derivative term of the square root. The noise-square contribution of \(z_j\) costs \(C_* f_{0j}/(u\sqrt{|z_j|^2+f_{0j}})\le C_* b_{0j}/u\). The \(f_{0j}\) drift after division costs at most \(C_*(N_{0j}+b_{0j})\) by the single-column proof of \eqref{eq:L22}, using its upper bound before taking a square root. For its noise divide \(C_* f_{0j}/\sqrt u\) by at least \(b_{0j}\). The scalar drift upper bound and diffusion norm of \(\Psi\) are therefore \(C_*(N_0+S_0)\) and \(C_* S_0/\sqrt u\). The initial value is \(S_0(s)\). This proves the absolute diagonal conclusion by the scalar maximal inequality, with slack for the Hilbert--Schmidt term. Absolute values of the martingale coefficients were summed only at their RMS scale. Taking an absolute differential of each diagonal entry would be invalid.

For the other term use \(\sqrt{\|Z(t)\|_{\rm HS}^2+\tau^2}\), \(\tau=e^{-2\gamma B_*/3}\). The positive part of its drift is bounded by \(C_*N_0/\sqrt u+C_* S_0^2/(u\tau)\) and its diffusion norm by \(C_* S_0/\sqrt u\) from \eqref{eq:L23}. The same maximal bound proves \eqref{eq:L25}. In both estimates \(v\) times the upper drift and a sufficiently large constant times \(\sqrt{uv}\) times the diffusion norm are \(o(e^{-\gamma B_*/2})\). A shortened final piece is harmless.

\subsection{Higher derivatives from one earlier projection}\label{inw:31.3}\label{sub:discard-3}

We now prove the version for an actual late leg. Write \(t=t_s,\ a=a_s\) in the schedule of Section~\ref{sec:schedule}, but use \(s=\delta t\) here for the projection time, where \(\delta\) is a small fixed constant. Start the continuous piece at the preceding return \(r\). On this entire leg the incoming and reached logarithms are \(o(at)\) by \eqref{eq:L15}, with the previous entry test as there. At \(s\) let \(X\) be any observed map with \(\sum_j\|x_j\|_1^2\le u^C\) and
\begin{equation}
\|R_s G_s X\|_{\rm HS}^2\le e^{-c_1 a s/2}.\label{eq:L26}
\end{equation}
For any map \(Y\) known at \(s\) with the same first-norm square sum bound, and also for all singleton \(Y=e_z\), the following terminal estimates hold with \(\gamma_1>0\) fixed.
\begin{equation}
\fit{
\begin{aligned}
 N_l(X;t)+S_l(X;t)&\le e^{-\gamma_1 at},\qquad 0\le l\le m,\\
 \|Y^t\partial^l G_t X\|_{\rm HS}&\le e^{-\gamma_1 at},\qquad 1\le l\le m .
 \end{aligned}
}\label{eq:L27}
\end{equation}
Here \(m\) is any prescribed fixed order with the requisite ordinary moments and operators. Conditional failure on the guards is at most \(e^{-c_0u+O_*(T)+o(u)}\) for up to \(e^{O_*(T)+o(u)}\) such test maps. There is no column number in this cost. No bound at order zero of the second line is asserted. It would in general be false.

For the proof, \(f_{0j}\le u(\max y^{-1})\max|G|^2\,\|x_j\|_1^2N_{0j}\). Cauchy--Schwarz gives \(S_0(X;s)\le e^{o(at)}N_0(X;s)^{1/2}\). Thus \eqref{eq:L24} holds with \(B_*=a t,\ \gamma\) a small fixed multiple of \(c_1\delta\), since \(a^2 t\to\infty,\ a\sqrt u\to\infty\). We use only the first line of \eqref{eq:L25} here. All starting quantities of positive order, including the second line of \eqref{eq:L27} at \(s\), are bounded by \(e^{C_m(1+s)}\) by \eqref{eq:L17}, using the square sums of the input first norms and the \(o(at)\) log guard. The constant \(C_m\) can be fixed independently of \(\delta\), since \(b_s=o(s)\) for every fixed \(\delta\). This refers to the logarithm on the leg, not a loss of \(O(r)\).

Here are precise decay estimates for the intervening time. Set
\[
H(w)=e^{C'_m(1+s)-(w-s)/100}+e^{-\gamma at/2},
                      \qquad s\le w\le t
\]
with \(C'_m\) larger than the starting exponents. Its relative decay rate is at most .01. Test successively \(N_l/H\) then \(S_l/H\) for increasing positive orders with large fixed ceilings. Use \eqref{eq:L22}. The damping of each ratio is at least .49 before the \(O_*(1/\sqrt u)\) errors. The lower-order terms can be bounded by \(1/32\) of the new ceiling upon enlarging it, and the leading \(N_l/H\) term in \(S_l/H\) has already been controlled. Take a common first exit over all ceilings, so the possibly larger \(S_l/H\) in the bracket of \(N_l/H\) is also bounded. The bracket for each ratio is \(O_*(1/u)\). Martingale oscillation at most \(1/256\) of each ceiling on unit intervals excludes contact by geometric convolution, with the same cost as in \eqref{eq:L25}. This proves \(N_l+S_l\le C_*H\) throughout. One may pass the regularization in \eqref{eq:L22} to zero after testing with fixed strict margins.

For \(Y\), apply \eqref{eq:restr} to all physical singleton sources started at \(s\) with \(\lambda=.01\), then use the triangle inequality per column and sum their squared first norms. This gives \(N_{\le m}(Y)+S_{\le m}(Y)\le C_*(e^{o(at)}+e^{C'_m(1+s)-(w-s)/100})\), after enlarging \(C'_m\). The singleton union uses \(p=O_*(T)\). Use \eqref{eq:L23} for \(A_l(Y,X)\). Its drift remainder and diffusion norm are bounded by
\[
\frac{C_*}{\sqrt u}\,H'(w),\qquad
 H'(w)=e^{2C'_m(1+s)-(w-s)/200}+e^{-\gamma at/8},
\]
where \(o(at)\le\gamma at/16\) eventually. For \(A_l/H'\) use the scalar squared Hilbert--Schmidt norm. Its damping is at least .99 for \(l\ge1\), with \(O_*(1/\sqrt u)\) error and \(O_*(1/u)\) bracket under a fixed bound. Unit martingale oscillations again give a fixed bound throughout. Finally choose \(\delta\) with \(2C'_m\delta<(1-\delta)/400\). Both transients at \(t\) are exponentially small in \(t\), yielding \eqref{eq:L27} with for example \(\gamma_1=\gamma/32\). This order is consistent since the lower bound on \(u\) may depend on \(\delta\), and the constants of the preliminary source estimates and starting exponents are fixed first.

For \(X=W(I-P)\) in the application, \(P\) is an orthogonal projection of polynomial rank. The required square sum is bounded by \(2(1+\operatorname{rank}P)\sum\|w_j\|_1^2\) by splitting off \(WP\), using \(\|W\|_{2\to1}^2\le\sum\|w_j\|_1^2\). The estimate uses the original coefficient axes. A rotation of all discarded columns before forming that square sum could incur a dimension factor.
\section{A centered bound on volume growth}\label{inw:32}\label{sec:growth}
At a late observation we will integrate a function of all the remaining point variables. The dimension can be much larger than any power of \(u\). Two features make it possible to compare determinants in this dimension. We can subtract the same real term from the logarithm at every order of the exterior product, and we need only the orders within \(u\) of the top. In particular an estimate of the smallest singular value of the full compression will not be required.

The strategy of low-rank approximation at successive mergers is that of \cite[\S\S~32.1--32.6]{bulk}. Here both the early observation times and the weights must be chosen for a lattice with possibly superpolynomial inverse mesh. The scalar removes the real logarithmic contribution, and the observation at the insertion must handle the change in point locations.

\subsection{Families, observations and entries}\label{inw:32.1}\label{sub:growth-1}

Take the deterministic family of sets with tree cost \(\mathcal D(S)\le\Gamma T/4\) of Section~\ref{sub:returns-4}. Its cardinality is at most \(e^{C_FT}\). Keep candidates with all supertiles active and \(B(S)\le C_A T\), known at warm time. A candidate tracked up to a specified test can be dropped as soon as it loses a vertex or an earlier component that it must contain meets its complement. The partition on it at any earlier return is then known at the end of that observation. Test only the necessary geometry and piece counts of \eqref{eq:R12} at the times they are used. All candidates needed on the forest event survive these restrictions up to their test. Polynomial scaled buffers about the tiles are included and assigned to one nearby tile by a fixed rule. These buffers are far inside the remote neighborhoods for all earlier removals, since \(T_1=D^{1.3}\gg\log u\). 

For each candidate \(S\) use the diagonal \(d_S\) from
Section~\ref{sub:admission-5}, extended by zero across the rest of
its buffer. Only the indices and floors of this candidate enter
its weights. At \(s_w\) use all nominal label sites within this buffer, including those with zero charge, with columns \(X_j=\sqrt{w_j}e_{x_j}\). For a box set the warm weight to twice the absolute value of its signed sum of the warm diagonal plus \(e^{-J_0/2}\). The weight is unchanged when the point moves inside the box. For sites outside the marked charges use the floor. In the literal case take every physical site with twice the absolute charge plus the same floor. Then \(\sum w_j\le u^{1.1}\), \(\log n=O_*(H_0+\Lambda)\), and on the fine mesh \(\max w_j\le u^C e^{-L}\). Use \(g=\Re m_0\) on the fine mesh and zero in the literal case. Set \(Z=X^tG X\). Later omissions are handled by restriction at the very end.

\begin{lemma}[Centered exterior products]\label{lem:volume}
Use the successful estimates of the evolution up to each observation,
including the bounds on the number of earlier components just described.
For \(c_*\) sufficiently small, except on a further event of probability
at most \(e^{-(A_0+2)T}\), the following holds on every surviving
candidate through its test. For the sites of the candidate and its
prescribed enlargement at observation time \(v\),
\begin{equation}
|\log y_z|\le C_*(1+\sqrt v),\qquad
 \log(2+|G_{xz}|)\le C_*(1+\Lambda+\sqrt v).\label{eq:L28}
\end{equation}
At the late test let \(Z=X^\top G X\) on any retained set of \(n\)
labels. Write \(\Pi_q\) for the product of the \(q\) largest singular
values, with \(\Pi_0=1\). Simultaneously for \(0\le r\le\min(n,u)\)
and complex \(v_j\) with \(|v_j|\le4w_j\),
\begin{equation}
e^{-\Re(g\sum_j v_j)}
 \Pi_{n-r}\!\big(I+[v/w]Z\big)\le e^{\mathcal H},
 \qquad \mathcal H=u^2D^{-.3}.
\label{eq:D11}
\end{equation}
Here \(g\) is the same scalar at all orders and on all restrictions.
\end{lemma}

\noindent\textbf{Proof of \eqref{eq:L28}.}\enspace
Here the sites can be anywhere in its prescribed polynomial enlargement. Indeed concatenate the continuous martingales for \(\log y\) and each \(G_{xz}\) across jumps, before selecting any trajectory of components. For fixed physical sites the drift and variance rates of the former are \(C_*/\sqrt u,C_*/u\), and those of an entry are the same times \(\sqrt{y_x y_z},y_x y_z\), respectively, by \eqref{eq:F21}--\eqref{eq:F24} and the fourth rows. The jumps on the relevant sites are uniformly negligible by remote restoration. At \(i\) they are \(e^{-\Omega(L)}\) by \eqref{eq:I5}, since the pre-insertion reciprocal costs \(e^{o(L)}\). First bound \(\log y\) at every integer prefix and then the entry increments stopped also at the resulting deterministic upper envelope on that prefix. The thresholds \(C_*\sqrt v,\ C_* e^{C'_*(1+\sqrt v)}\sqrt v\) suffice because \(v/\sqrt u=O(\sqrt v)\). These estimates use scalar martingale maximal inequalities on all physical pairs with thresholds giving \(e^{-c u}\) per pair and prefix. One can stop the second tests at the first excess on each pair and prefix. The bounds follow on every pair having the stated cumulative jump guard. In particular \eqref{eq:L28} does not carry the full post-restoration entry logarithm of another patch into the rank cost. The physical pair count is \(e^{2(p-1)}\), and the number
of prefixes is polynomial.

Use an initial observation \(s_0=C_0\Lambda\), \(C_0\) sufficiently large and fixed. Between \(s_0,i\) and \(i,T_1\) add observation times with each consecutive ratio in \([R_*,R_*^2]\), choosing \(R_*\) large after the fixed projection constants. Use the ordinary and diagonal schedule of Section~\ref{sec:returns} thereafter. These observations require no actual jump or renewal of the ordinary estimates. There are \(O_*(1+\Lambda)\) intervals. Include \(i\) as a separate observation even if there is no insertion. For consecutive times \(s,v\) after the initial observation put \(B_s=s\) except \(B_i=L\). Then
\begin{equation}
v/(B_s\sqrt u)=o(1),\qquad v/B_s^2=o(1).\label{eq:L29}
\end{equation}
For \(i\) this uses \(i/L^2=u^{-\epsilon}\). At ordinary jumps the largest ratio \(v/s\) is \(D^{.00010}\) up to rounding and \(s\ge D^{1.3}\). For earlier constant ratios take \(C_0\) large enough that \((1+v)^2\le e^{\gamma B_s/16}\) for the fixed \(\gamma\) of the discard estimate.

\subsection{Initial trace}\label{inw:32.2}\label{sub:growth-2}

At \(s_w\) we have \eqref{eq:L14}. On \([s_w,s_0]\) there is no jump. With \(U=RG X,\ Z=X^tG X,\ \widetilde Z=Z-g[w]\) we have
\(\|U\|_{\rm HS}^2=\sum w_j y_{x_j}\le u^{1.1+o(1)}\) by \eqref{eq:L28}. In fact \(\sum_j\|U_j\|_{4,c}^2\lesssim\sum w_j y_{x_j}\) by \(J_0\) of \eqref{eq:F20}. The drift of \(Z\) has trace norm \(\lesssim_* \|U\|_{\rm HS}^2/\sqrt u\) by \eqref{eq:F21} and \eqref{eq:F24}. The Hilbert--Schmidt noise variance and variance of its pairing with any predictable contraction are \(O_*(\|U\|_{\rm HS}^4/u)\). For the first, sum \eqref{eq:L23}. For the second use \(|(UD'U^t)_{xx}|\le\sum_j|U_{xj}|^2\) for a contraction \(D'\), then Minkowski in \(L^2(c)\) after division by \(c_x\).

For \(\Phi\) of \eqref{eq:L14}, the gradient has operator norm at most one and its Hessian is between zero and the squared Hilbert--Schmidt norm. Apply the Hermitian dilation and the divided differences of \(z/\sqrt{1+z^2}\), of slopes in \([0,1]\), and divide the trace by two. For the calculation including repeated
eigenvalues see~\cite[\S~32.3, proof of (32.7)]{bulk}. The translation
by the fixed \(g[w]\) leaves the derivative bounds unchanged.
Thus the integrated drift upper bound and bracket are \(u^{1.2+o(1)}\), with failure \(\le e^{-c u^{1.3}}\) at threshold \(u^{1.3}/2\). The entry \emph{increments} through \(s_0\) cost \(u^{o(1)}\) by the same scalar tests used in \eqref{eq:L28}, even when the starting absolute diagonal is large. Consequently
\begin{equation}
\Phi(\widetilde Z_{s_0})+\sum_j|\widetilde Z_{s_0,jj}|
                   \le 2u^{1.3}.\label{eq:L30}
\end{equation}
The \(H_0\) cost on the literal mesh is absorbed. This applies simultaneously to all the prescribed candidates, since \(C_F T=O_*(u)\).

\subsection{Switching labels exactly at the intervention}\label{inw:32.3}\label{sub:growth-3}

At every observation \(s\) with a following observation apply Lemma~\ref{lem:rank} to take the projection in \eqref{eq:L19} on the uninterrupted interval ending at \(s^-\). Start it at the preceding observation \(r^+\), using \(r=s_w\) at \(s_0\). Use a fixed small \(a'>0\), \(d'=\lfloor a'u\rfloor\), separately on each part of the cover at \(r\), or on individual warm supertiles until \(s\le T_1\). The cover and \(X\) are known at \(r^+\). In particular up to \(i^-\) these are nominal labels. The diameter condition is \(\le u^C e^{12r}\), and \eqref{eq:L18} follows from \eqref{eq:L15} and the entry estimate at previous successful tests with logarithm \(O_*(r)\), taking \(R_*,C_0\) large in the fixed-ratio uses. All source and ordinary estimates here are stopped on their own adapted guards, before checking a potential success at \(s\). Let \(P\) denote the direct sum of the leading projections at \(s^-\), \(Q=I-P\), and \(m_s\) the cover size. We have
\[
\operatorname{rank}P\le d'm_s,\qquad
 \operatorname{Tr}(Q\Im Z(s^-) Q)\le m_s e^{-c_1 a's}.
\]
The sum is over the diagonal blocks of the Gram, with no assertion of orthogonal physical outputs on different parts. The number \(m_s\) is polynomial.

At ordinary or late jumps before the specified test, the entire change of \(Z\) has both Hilbert--Schmidt norm and absolute diagonal sum negligible by \eqref{eq:L28} and the remote error. At \(i\) identify the coefficient spaces \emph{by box}, even when the physical label changes. Use the actual updated point map \(X^+\) immediately after this jump. At most polynomially many boxes in the patch use a changed site on the center guard of Section~\ref{sec:centers}. Each such weight is \(\le u^C e^{-L}\), and both entry bounds are \(e^{o(L)}\) since \(\sqrt i+\Lambda=o(L)\). Thus
\begin{equation}
\|\Delta Z\|_{\rm HS}+\sum_j|\Delta Z_{jj}|\le e^{-c_2 L},
 \qquad \Delta Z=(X^+)^tG^+ X^+-(X^-)^tG^- X^- .\label{eq:L31}
\end{equation}
Indeed the moved rows and columns cost \(C e^{o(L)}(\sum_{\rm moved} w\sum w)^{1/2}\) in Hilbert--Schmidt norm, and their diagonal costs \(C e^{o(L)}\sum_{\rm moved}w\). Unmoved entries use the sup bound in \eqref{eq:I5} times \(\sum w\). The same scalar centering \(g[w]\) works on both sides. We do not vary \(P\) with the labels at this jump.

For every such jump the change in the discarded trace is bounded by
\[
\left|\operatorname{Tr}(Q\Im\Delta Z Q)\right|
 \le \sum_j|\Delta Z_{jj}|+\sqrt{\operatorname{rank}P}\|\Delta Z\|_{\rm HS}.
\]
This uses \(Q^2=Q=I-P\) and only polynomial rank. Hence for \(V=X^+ Q\) the aggregate \(N_0(V;s^+)\le e^{-c_3 B_s}\) with fixed \(c_3>0\). The bound on the sum of squared column first norms at the end of Section~\ref{sub:discard-3} applies. Using the fourth-to-second inequality following \eqref{eq:L27} there gives \(S_0(V;s^+)\le e^{-c_4 B_s}\) after reducing constants. To justify this last use at a remote jump apply that inequality first at \(s^-\), using the global entry estimate \eqref{eq:L15} with the actual previous restoration start. Its log is an arbitrarily small fraction of \(s\) for the fixed ratios and \(o(s)\) on the scheduled ratios. Then
\[
|\|R^+G^+v_j\|_{4,c^+}-\|R^-G^-v_j\|_{4,c^-}|
       \le (u\beta_s)^{1/4}\|(G^+-G^-)v_j\|_2
       \le e^{-e^{c s}}\|v_j\|_1
\]
by the remote estimate with a smaller fixed exponent. Square and sum with the pre-jump bound. At \(i\) use the global bound on both sides, already \(e^{o(L)}\). This yields \eqref{eq:L24} with fixed \(\gamma>0\) and \eqref{eq:L29}, choosing \(C_0,R_*\) after the fixed savings have been chosen. No assignment to a collective future list of centers was imposed on earlier increments.

\subsection{Uniform product bound}\label{inw:32.4}\label{sub:growth-4}

On \([s^+,v^-]\) the doubly discarded continuous change of \(Z\) is exactly \(V^t(G_{v^-}-G_{s^+})V\). By \eqref{eq:L25} its Hilbert--Schmidt norm plus absolute diagonal sum is at most \(e^{-\gamma B_s/2}\). The rest of the change has rank at most \(2d'm_s\), by splitting at \(P\) on the left and right. These estimates hold on every reached candidate simultaneously with probability cost \(e^{-b u+O_*(T)+o(u)}\), since all tests at a start use only its past, the extra frame for detection is independent of the trajectory, and there are \(e^{O_*(T)+o(u)}\) candidate/part/interval tests. For any fixed prefix include all jumps of \(Z\) and all doubly discarded continuous terms in an error \(E\). Equations \eqref{eq:L29}, \eqref{eq:L31} and \eqref{eq:L25} give
\begin{equation}
\|E\|_{\rm HS}+\sum_j|E_{jj}|=o(1).\label{eq:L32}
\end{equation}
All statements persist under restriction to any coordinate subset, including omission of a chart containing a forcing site. In particular \eqref{eq:L30} persists under compression by singular value monotonicity. No stochastic union over omissions or shifts is needed.

Write \(D'=[v_j/w_j]\) for arbitrary complex shifts of the retained labels with \(\|D'\|\le4\), and let \(n\) now denote their number. Split \(\widetilde Z_{s_0}=B+L_1\) into singular values \(\le1/16\) and the rest. By \eqref{eq:L30}, \(\|B\|_{\rm HS}^2+\|L_1\|_{\rm tr}+\sum|B_{jj}|\lesssim u^{1.3}\). In the fine case \(\|g[w]\|_{\rm HS}\le C u\sqrt{\max w\sum w}=o(1)\). In the literal case \(g=0\). Set \(A=D'(B+E+g[w])\), so \(\|A\|<1/2\). By \(\log x\le x-1\) on the squared singular values,
\[
\log|\det(I+A)|-\Re(g\sum_j v_j)
      \le \Re\operatorname{Tr}(D'(B+E))+\tfrac12\|A\|_{\rm HS}^2
      \lesssim u^{1.3}.
\]
Dropping \(l\) singular values costs \(\le2^l\). Factoring \(I+A\) on the left and using the trace norm bound on \((I+A)^{-1}D'L_1\) gives for every \(0\le l\le n\)
\begin{equation}
e^{-\Re(g\sum v_j)}\Pi_{n-l}(I+D'(Z_{s_0}+E))
          \le 2^l\exp(C_*u^{1.3}).\label{eq:L33}
\end{equation}
This includes \(n-l=0\).

Add the retained-rank changes in chronological order. After each update the matrix inside the affine expression is the current physical \(Z\) plus a subset of the small errors, so its norm has logarithm \(O_*(1+\Lambda+\sqrt v)\) by \eqref{eq:L28} and \(\sum w\). A rank-\(k\) addition bounds the new \(\Pi_q\) by the new norm to power \(\min(k,q)\) times the old \(\Pi_{(q-k)_+}\), by singular value interlacing. Starting with \(q=n-r\), \eqref{eq:L33} pays for all deleted bottom factors including those from iterating backwards. Thus for \(r\le\min(n,u)\) the logarithmic upper bound including the common scalar subtraction is
\begin{equation}
C_*\left(u^{1.3}+u+\sum_{(s,v)}u\,m_s(1+\Lambda+\sqrt v)\right).\label{eq:L34}
\end{equation}
Through the increment starting at \(T_1\) the count is \(\le C_A T D^{-1.4}\), \(\sqrt v\lesssim D^{.65005}\), with \(O_*(1+\Lambda)\) increments. Subsequently for the part cover time \(r'\) preceding \(s\) one has \(m_s\le C_AT\min(D^{-1.4},\Lambda^2/r')\), \(\sqrt v\lesssim D^{.0001}\sqrt{r'}\) by \eqref{eq:R12}. Use the geometric mean of the two count bounds. Both sums together are \(O_*(u^2 D^{-.6999}(1+\Lambda)^2)=o(\mathcal H)\), \(\mathcal H=u^2D^{-.3}\). This proves \eqref{eq:D11} on the actual reached estimates. \(g\) is fixed at warm time and left unchanged even at \(i\). The sole use of the point tests in this calculation is the cap on moved labels. In particular there is no conditioning of the nominal growth calculation on eventual selection.

The switch at \eqref{eq:L31} takes place at \(i\) itself. The two estimates needed for the physical movement are the absolute diagonal sum and the Hilbert--Schmidt bound. In particular we have not used a trace norm bound on the movement itself. This completes the proof of Lemma~\ref{lem:volume}.\hfill\(\square\)
\section{Integration on a section of Gaussian space}\label{inw:33}\label{sec:determinant}
Fix a late level \(t=t_s\), and write \(R=R_s,\ k\asymp k_*/\log u\). We will estimate failure of an individual inverse test on the event that the preceding bounds hold. We condition at \(i\), before the first ordinary return. The section therefore includes every intervening decision. The desired bound for one specified test on the good part is \(C e^{-ckR}\), in addition to exceptional events that are paid once for the entire experiment.

Fix a late time \(t\), a candidate component, a type of failure in Section~\ref{sub:common-path-5} and a forcing site \(x\). Include all the chosen sites in a buffer containing the possible lists, but omit the site of any chart containing \(x\), including a collar of two lattice steps. There is at most one omission. In the coarse case omit \(x\) itself if present. The omitted diagonal change is included in the low-rank part. A list extracted away from the forcing, as in Section~\ref{sub:propagate-6}, does not lose any of its required points. The buffer can be taken of polynomial scaled width, since the annular extraction is centered about a maximum on the correction support.

\subsection{Changing the integration variables}\label{inw:33.1}

Given the history through \(i\), the standardized native field at \(t\) is \(X'=aX+sZ\), with \(a^2+s^2=1,\ s\asymp e^{-i/2}\) and \(Z\) an independent standard Gaussian. Here the standardization is by \((M')^{-1/2}\). The vector \(Z\) is the standardized Brownian increment between the two times. Resolve this part of each path into its endpoint and an independent Brownian bridge in variance time. Fix the bridges, and keep the full probability of the endpoint before imposing any subsequent decisions.

In a fine square use the vector field \(b\) of \eqref{eq:P29}, with its already chosen sketch. Use its actual flow \(\Phi_z\), without the time change in \eqref{eq:P32}. We can introduce a uniform variable \(|z|\le\sigma\), independently for each square, by replacing the endpoint input \(X'\) by \(\Phi_z(X')\). The exact meaning is an upper bound for the probability of the original good part of a section by twice the mixture probability of that part. Here and below the goodness restrictions include the chart tests charged outside the section. We give the change-of-measure details because the conditional variance is very small.

By \eqref{eq:P31}, outside probability \(e^{-3U^2}\) per retained center over the new Gaussian direction, the rational field, its denominator comparison, its Gaussian divergence and the relaxed form estimate persist through the rotation to \(X'\) on a ball of radius \(U^{-C}\). Indeed \(s=o(U^{-C})\) for every fixed \(C\). Bounds of the form \(U^C\) suffice for the field and divergence. Test \eqref{eq:P28} jointly with \eqref{eq:P26} anew at the original \(X'\), using the unconditional native law and the independent sketch for each prospective chart, before selecting any successful candidate. Its failure costs \(O(e^{-cU})\) and the identity after \eqref{eq:P28} propagates it along the flow. This use of the original unrestricted experiment allows a union over all prospective centers and times.

Put \(Z'=-sX+aZ\). Given \(X\), the conditional Gaussian for \(X'\) has covariance \(s^2 I\). The extra term in the divergence must be controlled over the actual curve, including its inverse trajectory. The exact Gaussian divergence on a chart along the trajectory \(\Phi_z(X')=X'+v(z)\) of the real vector field \(b\) of \eqref{eq:P29} is
\begin{equation}
\mathcal L_b(X'+v(z))-(a/s)(Z')^\top b(X'+v(z))
                    +(1-s^{-2})v(z)^\top b(X'+v(z)).\label{eq:L44}
\end{equation}
This follows from the logarithmic derivative of the conditional density. It subtracts \((X'+v(z)-aX)/s^2\) from the unweighted divergence after pairing with \(b\). On the good event the rational functions on a complex ball have the polynomial bounds of \eqref{eq:P31}, so on \([-3\sigma,3\sigma]\) the vector curve \(b_z=b(\Phi_z X')\) satisfies
\(\|b_0\|+\int\|\partial_z b_z\|\,dz\le U^C\) by Cauchy's inequality and the flow equation. For every prospective label this last condition on the curve alone is measurable in \(X'\) and its independent sketch. Under the \emph{unrestricted} law, condition on just these two variables. On that condition
\[
\nfit{
\left\|\sup_{|z|\le3\sigma}|(Z')^\top b_z|\right\|_{L^q(Z')}
     \le C\sqrt q\left(\|b_0\|+\int\|\partial_z b_z\|\,dz\right).
}
\]
Indeed use the fundamental theorem of calculus and the moments of a single Gaussian projection. Put \(q=\lceil U^2\rceil\) and take a fixed larger multiple of this bound. This gives a polynomial bound with failure \(e^{-cU^2}\) on the curve condition. This estimate is applied \emph{before} any conditioning through \(i\) or on choosing a site. Intersecting it afterwards with good paths is legitimate. It controls both signs of the inverse trajectory and avoids an ambient-dimensional derivative estimate. The full integral in \eqref{eq:L44} has size at most \(C\sigma e^i U^{C'}\). In the literal case use translation with log cost \(C\sigma e^{O(H_0+i+\Lambda)}\) on \(\max|Z_j|\le u^2\).

The sum of the bounds over \(n\le e^{O(H_0+\log u)}\) varied sites is \(o(1)\). This estimate is for one candidate, with no product over the host. For each fixed vector \(z\), pull the original retained event back by the inverse flows, leaving the bridges fixed. Local existence and uniqueness on the preceding balls make the maps one-to-one there. The product Gaussian integrals differ by a factor at most \(e^{o(1)}\). Integrate in \(z\) and change the order of integration. The base inputs are now fixed when estimating the uniform measure of the section in \(z\). The original event at the output still tests all adaptive decisions. Every exceptional probability in this subsection is charged before this substitution, with a union over at most \(e^{O(T)+O(H_0)}\) prospective labels, so it is \(o(e^{-A_0T})\). No probability bound for an exceptional endpoint conditional on prior acceptances has been used.

\subsection{Comparing two points of the section}\label{inw:33.2}

On a nonempty section fix one retained point \(z^{\rm a}\). In each fine square let \(A_{\rm a}\) be the real native Dirichlet pencil \(E-H^0_t\) there, at that point. Omit all self-consistent terms and corrections for the moment. Let \(g_{\rm a},v_{\rm a},S_{\rm a}\) have the meanings of Section~\ref{sub:map-1}. By uniqueness along the flow, at another point \(z\) the time since this input is \(z-z^{\rm a}\). With \(c\) as in \eqref{eq:P32} started at this input, put
\begin{equation}
q(z)=\int_0^{z-z^{\rm a}}c(v)^2\,dv,\qquad
 x(z)=-\frac{q(z)}{1-g_{\rm a}q(z)} .\label{eq:D9}
\end{equation}
The minus sign converts back to \(H-E\). The differential preceding \eqref{eq:P34} gives, up to \(e^{-c'U}\) in norm, the same boundary matrix as the physical pencil at \({\rm a}\) plus \(x(z)e_o e_o^\top\). This follows since the new boundary matrix in the opposite sign convention is \(S_{\rm a}-q(z)v_{\rm a}v_{\rm a}^\top\). Its boundary-to-center row is \(c(z-z^{\rm a})v_{\rm a}^\top\) up to the same error. The point model has row \((1-g_{\rm a}q(z))v_{\rm a}^\top\). Both multipliers differ from one by at most \(\sigma U^C\). No singular-column square enters. In the coarse case \(x(z)=z-z^{\rm a}\) exactly.

We have \(|x'(z)|=1+O(\sigma U^C)\) and \(x(z)=\pm(z-z^{\rm a})+O(\sigma^2U^C)\). The formula extends from \(z^{\rm a}\) to the entire input interval, whether or not each point in that interval belongs to the section. Consequently we may bound the probability of any necessary condition for the event in the effective variables by twice its probability for independent inputs
\begin{equation}
x_j=\xi_j+X_j^{(1)}+X_j^{(2)},\qquad
              |\xi_j|\le\sigma ,\label{eq:D10}
\end{equation}
where \(\xi_j=\mp z_j^{\rm a}\), the first random variables are uniform on
\([-\sigma(1+\sqrt\sigma),\sigma(1+\sqrt\sigma)]\), and the second are independent centered Gaussians of standard deviation \(e^{-20R}\). In fact the one-coordinate uniform density after the change is at most \((1+O(\sigma U^C))/(2\sigma)\) on an interval of radius \(\sigma(1+O(\sigma U^C))\) about \(\xi_j\). The convolution density is bounded below there by \((1-o(\sigma))/(2\sigma(1+\sqrt\sigma))\) by the Gaussian tail. The product loss is \(e^{o(1)}\) since \(n\sqrt\sigma=o(1)\). A fixed loss per coordinate would be too expensive. In \eqref{eq:D10} the extra independent Gaussian is used for integration only.

\section{A determinant comparison with a scalar subtraction}\label{inw:34}\label{sec:det}

Fix the realization \({\rm a}\) of the preceding section. Let \(P_F\) be inclusion of its \(n\) varied sites, and let
\[
C=P_F^\top G^{\rm a}P_F,\qquad B=R_\beta^{\rm a}G^{\rm a}P_F,\qquad
 W=[w],\quad w_j=2|(Pd_S)_j|+ e^{-J_0/2}.
\]
Thus \(B^*B=\Im C\). The matrix \(C\) in this section is a compression of the physical Green function. Apply Lemma~\ref{lem:volume} at this realization, with
\(Z=W^{1/2}CW^{1/2}\), including any omission made because of the
forcing site. We may thus use \eqref{eq:D11} for complex shifts.
The real scalar \(g\) has modulus \(\le u^C\) by
the comparison \(m_0=m^{\prime}_0+c+o(1)\) of Section~\ref{sec:warm-lift}. Keeping it the same at every order will
allow us to compare the leading determinant with all the minors
needed below.

Use the late list bounds on the surviving patch. For every applicable list \(D\subset F\) there is an orthonormal frame \(U_D\) of \(k\) columns supported in \(D\) such that
\begin{equation}
\log^+(\|B\|+\|C\|)+\max_D\log^+(1/s_k(BU_D))=o(R/J_0).\label{eq:D12}
\end{equation}
Indeed use \eqref{eq:D6}, the entry estimate \eqref{eq:L15} and the Gram estimate \eqref{eq:L43}, with the singleton choice. The compression costs at most \(O(H_0+\log u)\) in the logarithm. For each candidate the list family has log cardinality \(O_*(T+k_*\log u)=o(kR)\). The estimate is simultaneous, so the list witnessing a failure need not be fixed at \({\rm a}\).

We give the proof of the probability step, adapting \cite[\S\S~31.1--31.5]{bulk} to the centered estimate \eqref{eq:D11}. A small augmentation covers the forcing and the unmarked corrections. Append to \(P_F\) real columns spanning \(\ran D_S\), the forcing \(e_x\) and the omitted point if any, using a basis with each column of counting first norm at most one. Denote the resulting map by \(P_+\) and form \(C_+,B_+\) by the same definitions. A basis and its coordinate functionals may both be taken of norm one on the real range with counting first norm. Indeed maximize absolute volume over bases in the unit ball, then use replacement of one column. For complex inputs this costs at most a fixed factor in each coordinate. The number \(r_0\) of added columns is \(o(k)\). Dependence between the columns of \(P_+\) is harmless. The logarithmic bounds of \eqref{eq:D12} persist, using the global entry bound and Ward on first-norm columns. Extend the frames by zero. All random diagonal variables are zero on the added coordinates.

For \(p_j=(Pd_S)_j+\xi_j\) on \(F\), write
\[
L_1=I+[p+X^{(1)}]C_+ .
\]
Here and below \(p,X^{(1)},X^{(2)}\) are zero-padded. We claim that outside probability \(e^{-c kR}\) there is no \(\eta\) and no \(f\) supported on the added coordinates satisfying
\begin{equation}
\fit{
\begin{aligned}
 &\|\eta\|+\|f\|\le e^{o(R)},\qquad
 \|B_+\eta\|+\|L_1\eta+[X^{(2)}]C_+\eta-f\|\le e^{-90R},\\
 &\min_{j\in D}|(C_+\eta)_j|\ge e^{-R}
                         \quad\text{for some list }D.
 \end{aligned}
}\label{eq:D13}
\end{equation}
The claim is for a fixed base point and fixed deterministic bounds. No randomness in the base point is needed.

\subsection{Extrapolation on a line}\label{inw:34.1}

First work on \(F\) only. For an applicable list use \(U_D\) and an orthonormal frame \(V_D\) of the image of \(BU_D\). Define
\[
\nfit{
F_D(v)=\det\begin{pmatrix}
             I+[v]C&U_D\\-V_D^*B&0
             \end{pmatrix},
 \qquad \widetilde F_D(v)=e^{-g\sum v_j}F_D(v).
}
\]
Also use the unbordered case \(F_\varnothing(v)=\det(I+[v]C)\). The polynomial \(F_D\) is affine separately in every coordinate. At zero \(|\widetilde F_D(0)|\ge s_k(BU_D)^k\), with value one in the unbordered case. With any orthonormal left and right frames, of the appropriate sizes, the analogous normalized determinant of border size \(j\le k\) is bounded in the polydisk of \eqref{eq:D11} by
\[
e^{\mathcal H}
           \big(\|BW^{1/2}\|\|W^{-1/2}\|\big)^j .
\]
Conjugate the top square by \(W^{-1/2},W^{1/2}\). The two borders cost their exterior norms and the remaining minor is bounded by \eqref{eq:D11}. Let \(\mathcal L\ge1\) bound the logarithmic costs per column here, at zero and in \eqref{eq:D12}, also including \(J_0\). Then \(J_0\mathcal L=o(R)\).

Put \(v=p+X^{(1)}\). For every subset of coordinates \(S\), successive conditioning for affine polynomials gives
\[
\E |\partial_S F_D(v)/F_D(v)|^{1/2}
                      \le(C/\sqrt\sigma)^{|S|}.
\]
For the first variable integrate the inverse square root of the distance from a complex root, using its real projection and the uniform law in \eqref{eq:D10}. All later derivative ratios in the telescoping product are independent of that variable. Polynomials that vanish identically after differentiation contribute zero. Markov's inequality and the union bound over all subsets therefore give, off probability \(2e^{-kR/1000}\),
\begin{equation}
\fit{
|\partial_S F_D(v)|
           \le |F_D(v)|e^{kR/500}\big(Cn^4/\sigma\big)^{|S|}
                      \quad\text{for every }S.
}\label{eq:D14}
\end{equation}
Consider the entire function \(z\mapsto\widetilde F_D((1-z)v)\). On \(|z|\le2\) its supremum is at most \(e^{\mathcal H+k\mathcal L}\) by \eqref{eq:D11}, since \(|v_j|\le w_j\). Truncate its Taylor expansion at \(N=\lceil10(1+\mathcal H+k\mathcal L)\rceil\). The tail at one is at most half the lower bound at zero shift. For the terms through \(N\), multiaffinity and \eqref{eq:D14} give in total at most
\[
|\widetilde F_D(v)|\,e^{kR/500}
 \big(2+C n^5\|W\|/\sigma+|g|\textstyle\sum |v_j|\big)^{N+1}.
\]
Indeed the extra scalar factor in the Taylor series is \(\exp(zg\sum v_j)\). Its \(j\)-th coefficient costs at most \((|g|\sum |v_j|)^j/j!\). No bound of the form \(e^{|g|\sum |v_j|}\) is required. The logarithm of the power is \(O((N+1)J_0)=o(kR)\) by \eqref{eq:D5}--\eqref{eq:D6}. Thus with all lists included we have
\begin{equation}
|\widetilde F_D(v)|\ge e^{-kR/100},\qquad
       |\widetilde F_\varnothing(v)|\ge e^{-kR/400}\label{eq:D15}
\end{equation}
off probability \(e^{-c kR}\).

\subsection{Singular values and the second integration}\label{inw:34.2}

Apply the Schur division and singular value argument of
\cite[\S\S~31.2--31.3, through (31.7)]{bulk}
to \(L_F=I+[v]C\). In dividing the size \(k\) bound by the
one for \(\lfloor k/2\rfloor\) the common factor is exactly
\(e^{-\Re(g\sum v_j)}|\det L_F|\), nonzero by \eqref{eq:D15}.
The centered bounds thus give
\(s_{\lfloor k/2\rfloor+1}(B L_F^{-1}U_D)\ge e^{-R}\).
For \(m=\lceil k/300\rceil\) the order \(n-m\) product costs
at most \((\|W\|\|W^{-1}\|)^{m/2}=e^{o(kR)}\) in undoing
the conjugation, by cancellation of the full determinants.
So \(m\) singular values below \(e^{-R}\) would give
\(|\widetilde F_\varnothing(v)|\le e^{-mR+o(kR)}\), impossible.
Truncate the inverse there to obtain \(J_F\).

On the augmented space \(L_1\) has upper right block \(D_1\) of norm at most \(e^{o(R)}\), lower left block zero and lower right block \(I\). Put
\[
J_1=\begin{pmatrix}J_F&-J_FD_1\\0&I\end{pmatrix}.
\]
Then \(I-J_1 L_1\) is an orthogonal projection of rank \(<m\), \(\|J_1\|\le e^{R+o(R)}\), and \(B_+J_1\ind_D\), with \(\ind_D\) denoting inclusion, has at least \(\lfloor .48k\rfloor\) singular values \(\ge e^{-R}\). This argument avoids modifying \eqref{eq:D11} to treat extended sources.

Now apply \cite[\S~31.4, proof of (31.4)]{bulk} with \(J_1\)
and the extended maps. The two net spaces are the \(r_0=o(k)\)
extra coordinates for \(f\) and the range of \(I-J_1L_1\)
of rank \(<k/300\). On the Gaussian cutoff \(Rn e^{-20R}\),
\(\log n=o(R)\) gives the same errors \(e^{-18R},e^{-17R},e^{-35R}\)
there. Variations of the second Gaussian on \(F\) include all of
\(D\). The real singular values used in the last integration
are consequently at least \(e^{-3R}/\sqrt2\) in
\(\lfloor .48k\rfloor\) directions. Its \(e^{-4kR}\) bound pays
the nets of log size at most \(.55kR\) and the list count \(e^{o(kR)}\).
This proves \eqref{eq:D13}.

\section{A late failure gives the forbidden vector}\label{inw:35}\label{sec:witness}

Use the tested component \(S\) and forcing \(x\) of Section~\ref{sec:determinant}. Write \(\Delta_S=D_S+[Pd_S]\), and define \(G_S=(G^{-1}+\Delta_S)^{-1}\) at the realization under test. This is the restored real matrix at the old complex diagonal field. The two failures in Section~\ref{sub:common-path-5} have thresholds \(e^{5\theta a_s t}\) for an entry, and \(e^{-2\theta a_s t}\) for the imaginary diagonal. In the second case use the testing site for \(x\). In the first case use the column of the large entry. Let \(F_S\) be the union of the tiles in the component, \(v=G_S e_x\), \(m=\max_{F_S}|v|\), and \(w=v/m\). If \(\Delta_S=0\) the pre-test bounds exclude failure.

\subsection{Normalization and sampling}\label{inw:35.1}

The real changes satisfy \(\|\Delta_S\|_{\infty\to1}\le u^C\). The incident real pencil on \(F_S\) and its local buffer after restoration is the native one. By \(v=G(e_x-\Delta_S v)\) and Ward,
\[
\|v\|_\infty\le e^{o(R)}(1+m),\qquad
 \|R_\beta v\|\ge\sqrt{y_x}-e^{o(R)}m,\qquad
 \|R_\beta v\|^2=\Im v_x .
\]
The large-entry case forces \(m\ge e^{5000R-o(R)}\). In the small-response case \(\|R_\beta v\|\le e^{-1000R}\), forcing \(m\ge e^{-o(R)}\). In either case
\begin{equation}
m^{-1}+\|w\|_\infty\le e^{o(R)},\qquad
                     \|R_\beta w\|\le e^{-1000R+o(R)}.\label{eq:D16}
\end{equation}
Apply the native annular chart estimate about a maximizing site. The point forcing is at most \(e^{o(R)}\), and the scaled diagonal source has second norm at most \(e^{-t+o(t)}\) on the polynomial chart. The annular argument in Section~\ref{sub:propagate-6} and Section~\ref{sub:joint-4}, gives a list of \(k_*\) separated sites with \(\min_D|w|\ge e^{-R/10}\). Indeed take the threshold exponent \(\theta a_s/10^5\), use \(k_*=o(R)\), and take one of the prescribed sites in each good disk, omitting the part near \(x\). The singleton version on a coarse lattice has the same conclusion. These are precisely the lists allowed in \eqref{eq:D12}.

\subsection{Transferring the equations through the charts}\label{inw:35.2}

On the fixed section start with this \(w\) outside the varied charts. In each varied fine chart replace its interior by the real homogeneous extension of the same exterior values for the native field at \({\rm a}\) plus the effective point shift \(x_j\) in \eqref{eq:D9}. Denote the resulting vector by \(\bar w\). In the coarse case keep \(w\) everywhere. In particular do not modify the forcing. We spell out why this substitution works for an inhomogeneous equation and a possibly nonlocal unmarked correction.

For the real native Dirichlet inverse \(G_X\) of Section~\ref{sec:map} on a square of side \(n_c\), its entries are \(O(\log(2n_c))=O(u)\) on \eqref{eq:P26}. We also use a uniform bound on its homogeneous extension in the maximum norm. Here is a direct check. Write \(L_0=4-A_{\rm Dir}\), \(b=d+\lambda'[X]\) as a diagonal matrix, with \(\lambda'=(M')^{-1/2}\) and the constant acting on all sites. Then
\[
\|L_0^{-1/2}b{\bf1}\|_2
       \le Cdn_c^2+C u^2\lambda' n_c\sqrt{\log(2n_c)}
\]
outside probability \(C e^{-c u^4}\). This follows from \(\Tr L_0^{-1}\le C n_c^2\log(2n_c)\) and the Gaussian moment estimate in the proof of \eqref{eq:P26}. This test is on the original output. A displacement along the short flow adds at most \(C\lambda' n_c\sigma U^C\). The right side is \(o(u^{-1/2})\). By \eqref{eq:P26} and the free diagonal bound it follows that \(\|G_X b{\bf1}\|_\infty=o(1)\). The matrix \(L_0-b\) is positive definite with nonpositive off-diagonal entries, so its inverse has nonnegative entries. For instance subtract it from a sufficiently large scalar multiple of the identity and sum the resulting nonnegative geometric series. The extension of boundary value one is \({\bf1}+G_X b{\bf1}\). Consequently the extension operator has \(\infty\to\infty\) norm at most two. Its transpose has \(1\to1\) norm at most two. A real point shift of magnitude at most \(3\sigma\) preserves a fixed bound by the rank-one formula. All needed local tests have been charged at the original field.

In each chart \(w\) solves the native equation with the additional right-hand side \(\beta_t[\nu]w\), since the entire \(\Delta_S\) has been added back there and other remaining changes are remote. The sum of the absolute values of this right-hand side over all varied charts is at most
\[
C n n_c^2\,\beta_t e^{o(R)}\le e^{-t+o(t)} .
\]
Here \(n_c\) can be the maximum chart side. Thus the cost of its boundary flux is \(O(e^{-t+o(t)})\) in counting first norm by the transpose estimate, and the cost of its interior values is at most \(O(u)e^{-t+o(t)}\). The homogeneous fluxes agree up to \(e^{-c'U}\) in the comparison of Section~\ref{sec:determinant}. Converting to counting first norm and using the bounded exterior data costs at most \(e^{O(u)}\) including all the chart boundaries, negligible since \(u=o(U)\). The two center values are related by the multipliers following \eqref{eq:D9}, with the same negligible error. In particular
\begin{equation}
\fit{
\|\bar w\|_\infty\le e^{o(R)},\quad
 \|R_\beta^{\rm a}\bar w\|\le e^{-1000R+o(R)}+e^{-t/2+o(t)},\quad
                       \min_{j\in D}|\bar w_j|\ge e^{-R/5}.
}\label{eq:D17}
\end{equation}
For the middle bound use \eqref{eq:D16} and the ratio of the two positive diagonal weights off the charts, and their total squared weight on the charts. Take \(\theta\) small enough that the second term is negligible.

Let \(D'_S\) consist of the unmarked signed part and any omitted point charge. Set \(F_0=m^{-1}e_x-D'_S\bar w\). The equality of the references to native minus the outstanding changes gives
\begin{equation}
\fit{
\begin{gathered}
 (G^{\rm a})^{-1}\bar w
        = F_0-P_F[(Pd_S)|_F+x(\cdot)]P_F^\top\bar w+e_0+e_1,\\
 \|e_0\|_1\le e^{-t+o(t)},\qquad
 \|(R_\beta^{\rm a})^{-1}e_1\|\le e^{-1000R+o(R)} .
 \end{gathered}
}\label{eq:D18}
\end{equation}
In \eqref{eq:D18} the vector \(x(\cdot)\) denotes the effective shifts and is distinct from the forcing label. To check the equality, add \(D'_S\) and the point charges to the left first. This cancels every correction on the tested component at \({\rm a}\), leaving the native pencil plus just the effective point variables. The local extension argument applies to this real pencil. It does not require that \(D'_S\) vanish on a varied chart. Put the flux errors in \(e_0\). All terms of the complex diagonal in the new interiors have first norm at most \(e^{-t+o(t)}\) as well. Off the charts use
\[
\nfit{
\big\|(R_\beta^{\rm a})^{-1}\beta_t[\nu^{\rm a}-\nu]w\big\|
 \le \|(\nu^{\rm a}-\nu)/\sqrt{y^{\rm a}y}\|_\infty
                     \|R_\beta w\|\le e^{-1000R+o(R)} .
}
\]
This is \(e_1\). The remaining changes in either history are at scaled distance \(>e^{10t}\) from the tested component. Even if their labels differ, \eqref{eq:L38} applied at \(x\) in the prescribed enlargement gives a doubly exponentially small first norm after multiplication by \(w\) there. The unrestricted lattice count \(e^{O(u)}\) is absorbed. Include this error in \(e_0\).

\subsection{The finite-dimensional contradiction}\label{inw:35.3}

Choose \(f\) in the appended coordinates with \(P_+ f=F_0\) and \(\|f\|\le e^{o(R)}\), using the basis estimate in Section~\ref{sec:det}. Set
\[
\eta=f-[(Pd_S)|_F+x(\cdot)]P_+^\top\bar w
\]
with zero extension of the diagonal to the extra slots. In particular \(\|\eta\|\le e^{o(R)}\). Apply \(G^{\rm a}\) to \eqref{eq:D18} first with output \(R_\beta^{\rm a}\), then with output \(P_+^\top\). For \(e_0\) use the entry bound and the Ward column bound. For \(e_1\) use \(\|R_\beta^{\rm a}G^{\rm a}R_\beta^{\rm a}\|\le1\) and the Ward row bound. Coordinate output costs at most the square root of the number of labels times the first-norm bound per column. This proves
\[
\|B_+\eta\|+\|P_+^\top\bar w-C_+\eta\|\le e^{-900R}.
\]
Together with \eqref{eq:D17} and the definition of \(\eta\), this is the forbidden event \eqref{eq:D13} under the density comparison \eqref{eq:D10}. In particular the input norm in \eqref{eq:D13} never includes the inverse square root of the physical variance of a single site.

The estimate on a section is uniform in the choice of \({\rm a}\). One may simply bound the measure of every nonempty measurable section by choosing any point in it and applying the same upper bound. No selected point needs to be integrated. Returning through both changes of variables proves the claimed bound \(C e^{-c kR}\) per late test on the common restrictions. All decisions between \(i\) and \(t\) were allowed to vary. This is important because a time comparable to \(a_s t_s\) can precede the last return.
\section{Restoring a component at a late time}\label{inw:36}\label{sec:restoration}
We still have to justify adding back an entire successful component. The number of point masses can be exponentially large in the box scale. The charge in the trace comparison will depend on the dimension of a projection at a single earlier time. We use the previous partition within the component, as in \cite[\S\S~30.3--30.4]{bulk}, and prove the needed comparison for both kinds of real perturbation.

\subsection{One earlier projection and the full sources}\label{inw:36.1}\label{sub:restoration-1}

Fix a late component actually tested at \(t=t_s\), write \(a=a_s,\ r=t_{s-1},\ \vartheta=\theta a\). The previous pieces, changes and tested union are known at \(r^+\). Use \eqref{eq:L11}--\eqref{eq:L12} of Section~\ref{sec:hybrid} and the selected atoms after \(i\). For \(\Delta=\Delta_S\) write
\begin{equation}
\Delta=W D W^t,\qquad
    \|D\|+\sum_j\|W e_j\|_1^2\le u^{C}.\label{eq:L35}
\end{equation}
Here \(D\) only in \eqref{eq:L35} and the scattering identity denotes a real symmetric coefficient matrix. Use the signed factorization of \eqref{eq:L8}, transported by \eqref{eq:L11} with the fixed normalization change, and columns \(\sqrt{|b_x|}e_x\) for the outstanding marked diagonal of values \(b_x\). For the signed factors the sum of squared first norms is bounded by the rank times the squared \(2\to1\) norm on each block. The bound on the marked sum is \(\le u^{1.03}\). The maps \(W_\alpha\) on the previous parts have scaled diameters \(\le u^C e^{12r}\). Differentiating \(\Delta\) with any scaled chord kills the marked diagonal and gives for \(l\ge1\)
\begin{equation}
\operatorname{rank}\partial^l\Delta\le u^C,\qquad
 \|\partial^l\Delta\|_{\infty\to1}\le u^C e^{-lt/2}.\label{eq:L36}
\end{equation}
Indeed subtract a separate value of the chord on each signed block with scaled diameter \(O_*(u^{31})\), and \(h\ell_t\asymp u e^{t/2}\). A rank power of \(u\) suffices in \eqref{eq:L36}.

Let \(m_0\) count the previous parts in this component (unrelated to the scalar free center), \(d_1=\lfloor au\rfloor\) and \(s'=\delta t\). Use \eqref{eq:L19} on each \(W_\alpha\) at \(s'\) for sufficiently small fixed \(\delta\). Put \(P\) equal to the direct sum of the real input projections there, \(Q_d=I-P\). Then
\[
\operatorname{rank}P\le m_0d_1=o(u),\qquad
 \|R_{s'}G_{s'} WQ_d\|_{\rm HS}^2\le m_0e^{-c_1 a s'} .
\]
The first estimate uses \eqref{eq:R13}--\eqref{eq:R14}, including the unrestricted last round. The time checks are those of Section~\ref{sub:response-3}. Apply \eqref{eq:L27} to \(X=W Q_d,\ Y=W\), and to all singleton \(Y\). This gives the stated exponentially small outputs and pairings with exponent \(\gamma_1 at\), up to each prescribed order \(m\). All maps at \(s'\) are known at that time on an uninterrupted interval to \(t\). In particular the projection does not depend on passing the test at \(t\). Ordinary failure is charged on the common guards.

Now run \eqref{eq:restr} at \(s'\) on the retained space with each singleton, with \(\lambda=.01\). By further decreasing \(\delta\) first, the final regularizer is at most \(e^{-t/200}\). Take \(0<b_0<\gamma_1/20\) small fixed and \(b=b_0 a\). On the full coefficients use
\begin{equation}
{\cal B}_x(z,h_1)=\|RG(Wz+h_1e_x)\|^2+
                       e^{-bt}(\|z\|^2+|h_1|^2).\label{eq:L37}
\end{equation}
The lower bound of this expression controls both the old regularizer and the discarded output error. In detail the \(R\partial^lG WQ_d\) outputs in second and fourth norms are bounded by \(e^{-\gamma_1 at/2}\) on unit coefficients by summation of squares. Thus the retained metric with \(h_1e_x\) is at most \((1+o(1)){\cal B}_x\). Each positive-order pairing with a discarded coefficient costs at most \(C e^{-\gamma_1 at}\) times the product of the full Euclidean coefficient lengths by \eqref{eq:L27}. Therefore the two estimates of \eqref{eq:F58} hold with \eqref{eq:L37} for the \emph{entire} input map, with at most a fixed factor on the retained constants. This needs neither division by a tiny singular value nor a second projection at \(t\).

All probability costs are on intersections through the indicated times and use \(e^{-c u+O_*(T)+o(u)}\) for a fixed \(c>0\). The tests on \(W_\alpha\) may be run on the actual incoming components, of which there are at most \(L_{\rm host}^2\). The singleton union is affordable. Auxiliary frames in \eqref{eq:L19} are used for detection only and no later decision uses them.

\subsection{Scattering and the weighted block traces}\label{inw:36.2}\label{sub:restoration-2}

For now restore just this component at the old optical field, \(G^b=(G^{-1}+\Delta)^{-1}\), \(y^b_x=\Im G^b_{xx}\). Here superscript \(b\) denotes freezing, not the small exponent in \eqref{eq:L37}. The success thresholds are \(e^{5\vartheta t},e^{-2\vartheta t}\) on \(F'_S\) of Section~\ref{sub:common-path-5}. The same bounds hold globally with factors \(2,1/2\). Indeed apply \eqref{eq:L17} with slope \(e^{-5t/4}\) instead of \(e^{-C(1+t)}\), since the scaled absorption is \(\ge e^{-t-o(t)}\), the form has polynomial lower-order bounds for any subcollection and \eqref{eq:L36} uses only short-range signed terms. Thus
\begin{equation}
|G_{\rm test}(x,z)|\le e^{C_*t}\exp[-e^{-5t/4}h\,d_{\rm g}(x,z)]\label{eq:L38}
\end{equation}
for any frozen restoration. An entry beyond the tested region with one endpoint far from \(F_S\) differs negligibly from the old one by the inverse identity and \eqref{eq:L35}, \eqref{eq:L38}. The pre-test log bound is \(o(at)\).

Write \(S_b=\Delta-\Delta G^b\Delta=W J W^t,\ J=D-DW^t G^b W D\), and
\(B^2=W^t\Im G\,W,\ B_e^2=B^2+e^{-bt}I\). Then
\begin{equation}
\Im J=-J^* B^2 J,\quad
 \|BJB\|\le1,\qquad \|J\|\le e^{6\vartheta t},\qquad
 \|B_e J B_e\|\le2.\label{eq:L39}
\end{equation}
The first identity follows from \(\Im G^b=(I-\Delta G^b)^*\Im G(I-\Delta G^b)\) and \((I-\Delta G^b)WD=WJ\), including dependent columns. For the last estimate use \(\|B\|=e^{o(at)}\) as an upper bound by Ward and \eqref{eq:L35}, \(\|B_e-B\|\le e^{-bt/2}\), \(\theta<b_0/200\). The source \(e_x-\Delta G^b e_x\) has value of \eqref{eq:L37} at most \((1+o(1))y_x^b\), using \(G(e_x-\Delta G^b e_x)=G^b e_x\), Ward at the old damping and \(\|D W^tG^b e_x\|\le e^{6\vartheta t}\).

For each chord \(\partial\), powers up to \(m\), use the identity
\[
\partial S_b=-S_b(\partial G)S_b+(I-S_bG)(\partial\Delta)(I-GS_b).
\]
Terms with at least one differentiated \(\Delta\) have polynomial rank and cost \(O_*(e^{-t/4})\) after the two exterior \(R\)'s in mixed norm, or with one \(R\) on columns in second and fourth norms. This follows as in Section~\ref{sub:common-path-6} using \eqref{eq:L36}, \(\|S_b\|_{\infty\to1}\le e^{6\vartheta t}\), the pre-test singleton and pair bounds \eqref{eq:restr}, and \(\theta<1/(2000(m+5))\). The singleton and pair bounds give \(e^{o(at)}\) costs for the maps into second and fourth norms, and for entries of positive derivatives. Raw entries are on the log guard. The number of scattering factors is at most \(m+1\).

All other terms of \(R\partial^l(G^b-G)R\) are products of
\[
U_j=R\partial^jG W,\qquad J,\qquad M_j=W^t\partial^jG W\quad(j>0)
\]
and the transposed output maps, with \(U_0\) allowed. The normalized factors \(U_j B_e^{-1}, B_e J B_e, B_e^{-1} M_j B_e^{-1}\) are bounded in the requisite norms by \eqref{eq:L37}--\eqref{eq:L39}. Thus the product has bounded mixed norm. At order zero on a column use \(G(e_x-\Delta G^b e_x)\). At positive order the undifferentiated-change terms have end factors \(I-GS_b,\ I-S_bG\), separated by positive derivatives of \(G\) and intermediate \(S_b\)'s, by the displayed commutator rule. Apply the estimate for \(e_x-\Delta G^b e_x\) in \eqref{eq:L37} at the right, including pairing it against \(W B_e^{-1}\). This gives exactly \eqref{eq:G103} for the restored columns. All these constants use only the corresponding orders of the source bounds, with exponentially small terms absorbed at large \(u\).

Apply the trace splitting of \cite[\S~30.3, proof of (30.10)]{bulk}
in coefficient space. Let \(n\) count the columns of \(W\).
There are polynomially many signed directions, and each remaining
column uses a selected atom from the label set of
Section~\ref{sub:growth-1}. Even at the unrestricted last test
\(B(S)\le C_A T\) on the forest event, and each active supertile costs
at least \(D^{1.4}\) in the notation of Section~\ref{sec:returns}.
There are only polynomially many tiles and at most \(u^C e^{2H_0}\)
labels per tile by Section~\ref{sec:centers}. Thus
\(\log(2+n)=O_*(H_0+\Lambda)=o(at)\) by \eqref{eq:R4}.
This bound would fail for the ambient torus.
By \eqref{eq:L27} at order zero and \(Q_d=I-P\),
\[
 \|Q_d B_e\|^2=\|Q_d B_e^2 Q_d\|\le e^{-bt}+e^{-\gamma_1at}.
\]
No commutation of \(P\) with \(B_e\) is required. Split on the left
in \eqref{eq:L39}. Since \(b=b_0a,\ b_0<\gamma_1/20\)
and \(\vartheta=\theta a,\ \theta<b_0/200\), this gives
\[
 \|B_e J B_e\|_{\rm tr}\le 2m_0d_1+
          n e^{-bt/2+6\vartheta t+o(at)}=2m_0d_1+o(1).
\]
For unit counting vectors \(f,g\) on cells put \(F_f=[f/\sqrt c]\).
The factors \(|F_f|^{1/2},|F_g|^{1/2}\) map \(4,c\) to \(2\)
and \(2\) to \(4/3,c\) contractively. Use one scattering factor
in trace norm and all other normalized factors in operator norm.
The terms with a differentiated change have vanishing trace cost
by the polynomial rank estimate above. We obtain
\begin{equation}
\||F_f|^{1/2} R\partial^l(G^b-G)R |F_g|^{1/2}\|_{\rm tr}
                      \le C_*(m_0 d_1+1),\qquad 0\le l\le m.\label{eq:L41}
\end{equation}
Only the one projection at \(s'\) was needed.

Let \(p_{IJ}=(1+\operatorname{dist}_{\rm grid}(I,J))^{-m}\) on the diffusion grid at \(t\). For distant cells use a chord whose center difference is \(\gtrsim\operatorname{dist}_{\rm grid}(I,J)\). Expand its \(m\)-th power into the two within-cell deviations and the point-to-point difference by the multinomial formula. The first two are bounded row and column multipliers, the third gives precisely the commuted products estimated above. Dividing gives the extra factor \(p_{IJ}\) in \eqref{eq:L41} at order zero, and the same decay in the mixed estimates. This avoids interpolating a merely small trace error with an uncontrolled ambient dimension. The terms of \eqref{eq:L41} can be local to the chosen pair, since there is no claim of low global rank over all successful components.

\subsection{Return to the real root}\label{inw:36.3}\label{sub:restoration-3}

Restore all successful components of this time together at the old optical field. For each anchor cell there is at most one successful component within \(4e^{3t}\), and all others are separated by at least \(e^{3t}\) from it. Use the single-component comparison on anchored rows, or the old matrix when there is none. Formula \eqref{eq:L38} bounds the errors by \(\exp(-e^{1.1t})\), even with all prescribed commutator powers, trace losses, inverse masses and whole-volume factors \(e^{O_*(u)}\), since \(t\gg\log u\). By symmetry this works on columns too. The estimates for the frozen joint matrix thus hold with the largest single-component cost, never the number of components.

Use \(C^b=RG^bR\) and \(Q_C,K_C\) of Section~\ref{sub:common-path-6}. In the two traces following \eqref{eq:G104} there the block change is estimated by \eqref{eq:L41} with the spatial weight. For the first trace take \(f=g\) with a phase, for the quadratic traces split the difference once and close it against the other mixed block, of bounded operator norm between the two multipliers. Complex phases have norm one. Thus \eqref{eq:G104} holds with \(C_* \max_S(m_0d_1+1)/u\) on the right. For ordinary levels simply take the signed rank in place of \(m_0d_1\). The source space then has dimension \(o(u)\) directly by \eqref{eq:L7}, \eqref{eq:R5}, and all coefficient first norms and counts are polynomial. Use \eqref{eq:restr} from the preceding start \(r=o(t)\) with \(\lambda=.01\), so the regularizer is \(\le e^{-t/200}\) at the endpoint. There is no projection needed.

The remaining proof is the deterministic contraction and form comparison of Section~\ref{sub:common-path-6} \eqref{eq:G104}--\eqref{eq:G105}, with that right-hand side. Its inputs are the new \eqref{eq:G103}, the mixed decay, the old weighted rows, the pre-test gap and the two trace bounds just verified. More explicitly, solve for the scaled field change \(d=\sqrt{\beta/u}(\nu^\#-\nu)\) in the norm \(\sup_I\|(1+\epsilon d_{I\cdot})^{-3}d\|_2\), where \(d_{IJ}\) is grid distance. The derivative differs from the old \(Q\) by the trace charge plus \(O_*(\|d\|_{\rm loc})\) in the norm of blocks weighted by \((1+d_{IJ})^{m/2}\). This last bound follows there by expanding in \(F_d\), using two Hilbert--Schmidt edges and bounded operator edges on the remaining multipliers. Conjugation costs \(O_*(\epsilon)\) and the gap allows contraction. Using \eqref{eq:G103} in that expansion on each column gives \(y^\#=(1+O_*(\mathrm{charge}))y^b>0\). The low moments are preserved with fixed new ceilings, while the analytic and empirical errors increase by at most \(C_*\mathrm{charge}\). The form comparison uses \(K^\#\sqrt{c^\#}=\sqrt{c^\#}\), \(K_C\sqrt c=\sqrt c\), the cellwise \(\ell^2\) change of \(\sqrt c\), and telescoping of the grid offsets, as in Section~\ref{sec:common-path}. No pointwise bound on \(y^b/y\) by a constant was needed. Choose \(m\) with at least ten spare orders for the next weighted columns. Mixed block decay then also supplies each next weighted cell-to-all operator bound by fourth-power summation.

On the segment to the new root, \eqref{eq:L38} holds at slope \(e^{-3t/2}\) since the scaled absorption is at least \(e^{-(1+8\vartheta)t}\). The averaged \(Q\) has norm \(\le 9/16\) by \eqref{eq:G105}. Conjugating by the weight of slope \(e^{-7t}\) about a surviving tile changes the norm by \(O(e^{-4t})\) on distances \(\le e^{3t}\) by the bounded positive square, and negligibly farther away by the segment decay. The field forcing in \eqref{eq:G104} is doubly exponentially small at distance \(\le e^{8t}/2\) of the survivor by separation. Thus the inverse of \(I-\overline Q\) gives the remote field bound of Section~\ref{sub:common-path-6}, and the resolvent identity gives column error \(\le\exp(-e^{c t})\) in the prescribed polynomial neighborhoods. This proves the remote input used in Section~\ref{sec:growth} and Section~\ref{sub:joint-2} for every previous return. The new global entry logarithm is \(O_*(1+\vartheta t)\) by the two Ward bounds on the difference of the joint frozen and corrected inverses and the log guard preceding the test. The factor \(\vartheta\) is needed on the following diagonal leg.

Finally the ordinary charges sum to \(O_*(D^{-.04006})\) by \eqref{eq:R5} in the original notation \(D=u^{.0001}\). The late charges are \(O_*(m_0a_s)+o(1)\) with the sum \(o(1)\) by \eqref{eq:R13}--\eqref{eq:R14}. All fixed orders and source constants can be chosen before \(\delta,\gamma_1,b_0,\theta\). The prescribed empirical margins can use the finite number of legs by choosing the volume coefficient last. Every use of a success test in this section is deterministic after fixing the achieved guards. It places no restriction on the Gaussian distribution used to bound that test's failure.
\section{Proof of the linear time proposition}\label{inw:37}\label{sec:joint}
\noindent\textbf{Proof of Proposition~\ref{pr:lower}.}
We verify the order of choices and the conditioning in the construction. The positive solution throughout has the sign convention of \eqref{eq:optical}.

\subsection{The order of choices}\label{inw:37.1}\label{sub:joint-1}
Keep \(D=u^{.0001}\) and use \eqref{eq:D3}--\eqref{eq:D4} and \eqref{eq:R3}, writing
\(\Lambda=\log u\) and \(T_\ell\) for the ordinary times.
Use installation time \(i\) even when no correction moves. With the physical clock
\eqref{eq:clock}, all chords, moments and forms use
\(h\ell_v=u\sqrt{1-e^{-T}}e^{v/2}\).

Here are the order and scope of constants.

\par\smallskip\noindent\textbf{1.}\enspace Fix a total error exponent with several extra units, and \(\Gamma=4(A_0+30)\) in \eqref{eq:R9}. The late family exponent \(C_F\) in \eqref{eq:R10} uses only \(\Gamma\) and the grid. Take \(B\) for the comparison mesh in Section~\ref{sec:hybrid} first, independently of any high orders, then the primary side exponent. These symbols for the comparison scale do not prescribe the final torus cutoff in \eqref{eq:edge}.
\par\smallskip\noindent\textbf{2.}\enspace Use the finite induction in Section~\ref{sub:common-path-1} with the order of choices in Section~\ref{sub:continuation-5}. With \(n\) returns remaining it suffices to include even low row orders from 60 through \(120+4n\), besides zero. Indeed \eqref{eq:G103} gives the next \(J_{2l}\) from the source constants through \(l\). \eqref{eq:F58}--\eqref{eq:F60} uses scalar moments through \(2l+2\) and the low data for the leading constants there. For a discarded error all constants on the higher orders multiply vanishing errors. The determinant projection in Section~\ref{sec:response} needs only start with the low order one sources. Thus the low ceilings can be propagated forward. The insertion at \(i\) changes these by a vanishing amount. Backwards from the last order, request the order of Proposition~\ref{pr:continuation} and at least \(4k+500\) on a leg before a restoration to order \(k\), including the source orders \(m=k+10\), and increase the order before \(i\) to include the two-site estimates through twice the needed weight in Section~\ref{sec:compress}. There are finitely many such choices. The lifting argument for high orders in Section~\ref{sub:hybrid-3} applies after this recursion. Set the fixed ceilings with slack and tolerate sufficiently small fixed errors in the empirical test. The analytic norm can start each full leg below \(1/16\), stay below \(1/8\) and end below \(1/16\) with slack by Section~\ref{sub:response-1} and the vanishing restart costs.
\par\smallskip\noindent\textbf{3.}\enspace Fix the frame parameters and the small projection time fraction \(\delta\) of Section~\ref{sec:discard}, then the metric parameter \(b_0\) and \(\theta\) of Section~\ref{sec:restoration}, with \(\theta\) also small enough for the ordinary test. This \(\delta\) is independent of the pruning threshold \(\Lambda^{-2}\). Use a fixed small ordinary coefficient \(\eta<\theta/10^5\) for the lists. Fix the chart families, their list-length constants, \(C_0,R_*\) in Section~\ref{sec:growth} and the error powers in all stopped estimates. The polynomial powers in the warm columns and the terminal order are independent of \(\theta\). Any impact on chart counts is a fixed multiplicative factor or a polynomial in \(u\). The forest estimate uses no lower bound for the ordinary exponent beyond fixed positivity.
\par\smallskip\noindent\textbf{4.}\enspace Finally take \(c_*>0\) small. The only unions with cost exponential in \(T\) in the stopped estimates have log bounded by \(C_*T+o(u)\) with fixed \(C_*\). In particular \(p=1+\log L_{\rm host}^2\le C_J T\), \(\ell_T\ll L_{\rm host}\). The failure terms \(e^{-b u+C_*T+o(u)}\) have \(b>0\) fixed before this choice. Errors \(C_*\sqrt{p/u}\) can be made as small as needed over the whole fixed schedule. The \(O_*(1+\Lambda)\) additional times of Section~\ref{sec:growth} do not restart the real evolution or add empirical errors.

More explicitly, a union of log size \(q p+C_F T+o(T)\) in a
bound \(e^{-D_0p}\) costs a fixed increase to
\(D_0>q+C_F+A_0+5\). For a finite set of terms
\(e^{-bu+C_1p+C_2T+o(u)}\), take
\((C_1 C_J+C_2+A_0+5)c_*<b/2\) for each.
Use the same last choice to fit the errors
\(C_{*,D_0}\sqrt{C_Jc_*}\) into the fixed tolerances.
The preliminary bounds use \(p\le C_Ju\) and
\(\log(1/h)\le2\pi u\), independently of this last choice.
\subsection{History and the list floor}\label{inw:37.2}\label{sub:joint-2}

At \(s_w\) use \eqref{eq:L6}, \eqref{eq:L7}--\eqref{eq:L10} and \eqref{eq:L11}--\eqref{eq:L14}. The enlarged history includes the comparison endpoints, bridges and assignment choices through \(s_w\). The assignment exponential moment is evaluated at its original marginal. The full mask register allows the static rule of Section~\ref{sub:returns-3} to be read \emph{after} the costs are fixed. Each surviving vertex carries the same outstanding charge even if its matrix happens to vanish. The reference is native minus the outstanding signed and diagonal matrices. Future physical increments are independent given this enlarged information. For the sparse label family in Section~\ref{sec:centers} the possible alternative centers are all tested on the primary, and their labels are kept in physical units even if their source columns were pushed to the comparison mesh.

On each leg use Section~\ref{sub:response-1}. Intersect the native estimates of Section~\ref{sub:compress-3}
under their unconditional law. At any reached start the initialization of the output tests uses the real form, not an assertion about the operator norm of the point diagonal. The new source tests on each leg use that leg's elapsed time in the regularizer.

For a protected list of length \(k_1\) take the real span of the columns in \eqref{eq:L6} and whiten at unit resets as in Section~\ref{sub:sources-3}. On the original orthonormal coefficient coordinates let \(Y_v\) be the Gram. For a unit vector at a whitened reset the undivided second and fourth powers have precisely \eqref{eq:F60} at order zero, with no regularizer. Use the positive Gram stop and take the regularizer zero there. On each unit the fixed-radius polynomial argument of that proof bounds the change in the Gram by a small fixed amount and restores the relative fourth ceiling, taking the initial ceiling large after \eqref{eq:L6}. One can end with a shorter interval, or use full units at deterministic return times. At finitely many truncated resets increase the next incoming allowance by a fixed factor. The log number of tests is
\(O_*(T+k_1\Lambda)=O_*(T)+o(u)\), since \(k_1\le C_*uD^{-.04}\). The stopped cost per unit and list is \(e^{-b u+O_*(k_1)}\).

More explicitly, the normalized differential \(dA=Y_v^{-1/2}dY_vY_v^{-1/2}\) has drift norm \(O_*(u^{-1/2})\), variance per bilinear entry \(O_*(1/u)\) in every orthonormal frame, and \(\|\mathbf E(dA)^2\|\lesssim_* k_1/u\) per unit time. This follows from \eqref{eq:F21}--\eqref{eq:F22} and \eqref{eq:F24} using the relative fourth ceiling on the current metric. Apply Itô to \(\log\operatorname{Tr}Y_v^{-1}\) up to the stop. The first differential is the negative weighted trace of \(dA\) against the trace-one positive matrix \(Y_v^{-1}/\operatorname{Tr}Y_v^{-1}\). This gives bracket \(O_*(1/u)\) even with all correlations. The positive drift correction is bounded by the last matrix estimate. Consequently
\begin{equation}
-\log\lambda_{\min}(Y_v)
 \le C_*(1+\Lambda+\sqrt v+v/\sqrt u+vk_1/u)\label{eq:L43}
\end{equation}
on the reached estimates, with the same costs, by the scalar maximal bound at the prefixes. At remote jumps use the column error in Section~\ref{sub:restoration-3} on the polynomial neighborhood of the relevant tile. Its doubly exponential gain absorbs \(e^{O_*(u)}\), including the inverse Gram bound and the host. On the left of \(i\) the right side is \(o(L)\). This removes the Gram localization inductively with no dimension loss. No future geometry enters the tests. Protect a list only while its nearby active tiles are outstanding. At any prefix on which the tile survives, every previously restored tile is remote from its buffer by the joining rule.

In the fine case \(\log(1/h)>H_0\) use the boxes with sides \(\asymp e^{-L}\), respecting tile boundaries, of Section~\ref{sec:centers}. Uniformly for every placement in the prescribed middle halves, use \eqref{eq:L9} for \eqref{eq:I7} and its sparse covering argument, since \(i=o(D^{1.4})\). Impose \eqref{eq:G28}--\eqref{eq:G30} at \(i\) on the native marginal before intersecting with the selected event. The local second norm of the scaled marked density follows from \eqref{eq:L12}. The other outstanding blocks have scaled range and norm polynomial per layer. At \(i^-\) the incoming entry logarithm is \(O_*(\sqrt i+\Lambda)=o(L)\) by \eqref{eq:L15}, the source regularizer from \(s_w\) is \(e^{-\Omega(i)}\) and all two-site commutators are available. Indeed apply
\eqref{eq:L16} to \eqref{eq:restr} on the two-dimensional spans
from \(s_w\), paying at most \(L_{\rm host}^4=e^{2(p-1)}\)
choices. Fix \(c_*\) small after the exponent in \eqref{eq:L16}. This verifies the inputs of Section~\ref{sub:compress-3}--\ref{sub:compress-5}. In particular the point singularity is removed by adding the free column in \eqref{eq:I9}, and the zero signed mass of \(d-P_{\rm pt}d\) on each box is used in \(G[d-P_{\rm pt}d]G\) before estimating the absolute second insertion. The contraction for the changed diagonal uses \(\log L_{\rm host}^2=O(u)\). The resulting weighted sup error \(e^{-L/16+o(L)}\) preserves the Gram and normalized fourth ceiling by \eqref{eq:L43}, \eqref{eq:I17} and \(\|S_0\|_{2\to1}\le\sqrt{k_1}\). This works on each already tested list, so relabeling does not call for Gram prediction. The form bound of \eqref{eq:I20} holds for all partial supports. \eqref{eq:L31} handles the insertion in the determinant estimates. After this change the outstanding marked correction is exactly \([P_{\rm pt}d]\), and no post-change counting second norm is assumed. In the coarse case keep the literal sites throughout.

\subsection{The change of variables on the common experiment}\label{inw:37.3}\label{sub:joint-3}

For a prospective center we need a small Dirichlet square on which Lemma~\ref{lem:trace} applies. Use the deterministic sites of Section~\ref{sec:centers}. For clarity let \(U=e^{10L},\ M^\prime=(\gamma-\beta_t)^{-1}\) as in Section~\ref{sec:centers}. In the fine case \(M'\sim M\), so
\(\log M'\le13U,\ dM'\le 2U\). Since \(\log(1/h)>H_0\gg \log U\),
for any required fixed \(B_{\rm ch}\) we have
\[
 N=\lfloor\sqrt{M'}U^{-24B_{\rm ch}}\rfloor\ge U^{1200000B_{\rm ch}},
 \qquad hN\lesssim\sqrt{u}\,U^{-24B_{\rm ch}}.
\]
Thus even the enlarged squares for all times at each prospective site
fit about the sites with disjoint supports between sites. Apply \eqref{eq:P1}--\eqref{eq:P9}, \eqref{eq:P10}--\eqref{eq:P18} and \eqref{eq:P19}--\eqref{eq:P25} at \(U,M'\). Their chart statements require only the two inequalities on \(M',d\) above, together with the displayed lower bound on \(N\). In their proof the relative potential is of size \(\lambda' N\asymp U^{-24 B_{\rm ch}}\) and the scaled deterministic shift is bounded by \(2U\cdot U^{-48B_{\rm ch}}\). Section~\ref{sub:signal-5} supplies \eqref{eq:P25} directly for the polynomial design including the mixed columns at ridge \(e^{-10a_{\rm ch}U}\), with \(a_{\rm ch}=100(a_0+100)\) for a fixed Schur accuracy \(a_0>1\). Use \eqref{eq:P26}--\eqref{eq:P31} and its differential equation before \eqref{eq:P34} for the relative form, sketch, rational field, \eqref{eq:P31} and the boundary derivatives. The proof of \eqref{eq:P31} applies to each fixed sketch with constants independent of the coefficients. Here only the first rotation and a small displacement are needed. The discarded probability at the center is inverse polynomial in \(U\), and the conditional tail for the next Gaussian direction is \(\le e^{-3U^2}\). These tests are imposed under the original native law.

At each late test integrate a prescribed candidate on the history through \(i\) as in Section~\ref{sec:determinant}. Keep all intervening decisions in the event. At the observation write \(X'=aX+sZ,\ Z'=-sX+aZ\) on every possible chart, with \(s\asymp e^{-i/2}\), using the standardized native increment and independent bridges. Use \eqref{eq:P31} at the selected centers, since \(s=o(U^{-C})\) for every fixed \(C\). Impose \eqref{eq:P28} at the original \(X'\) afresh on every prospective chart jointly with \eqref{eq:P26}, using the original independence of the sketch. Its exceptional cost is \(O(e^{-c U})\) per chart. All these tests, including those for the maximum principle in Section~\ref{sec:witness}, are charged outside the section. This use of the chart requires the estimate for mixed products with one source column in addition to the regular products. It does not require the square of a singular source column.

The additional divergence has already been estimated in \eqref{eq:L44}. For one candidate, at most \(n\le e^{O_*(H_0+\Lambda)}\) sites are varied. The total log cost is \(o(1)\), as is \(n\sqrt\sigma\). Integrate the inverse maps starting at original good points, keeping bridges fixed. Once the flow input is fixed, pick any anchor among outputs satisfying the event. The bound is uniform in that anchor. The identities preceding \eqref{eq:P34} imply the effective real shifts of \eqref{eq:D9} about that anchor. The enlarged uniform plus narrow Gaussian law of \eqref{eq:D10} absorbs the density loss with bounded total factor. This argument compares one candidate at a time. No simultaneous comparison of the product of all charts in the volume is made. Conditional on earlier successful tests alone neither the Gaussian rotation nor the sketch independence used above would be justified.

\subsection{Native annuli, ordinary tests and the forest}\label{inw:37.4}\label{sub:joint-4}

Use Lemma~\ref{lem:annular}, \eqref{eq:W25}--\eqref{eq:W26}, with a square of scaled side \(R_{\rm ch}\asymp t\) at every physical return. Here is the extension beyond the stated \(Cu^{.9}\). Through the last test \(t_{500}=uD^{-.01}\) one has \(R_{\rm ch}(1+\Lambda)/u=o(1)\). In \eqref{eq:W30} the net is polynomial. The root mean square in \eqref{eq:wickglobal} is \(O(R_{\rm ch}/u)\), the sixth trace moment in \eqref{eq:lintrace} is \(O((R_{\rm ch}(1+\Lambda)/u)^3)\), and the bond and remainder changes cost \(O(R_{\rm ch}\|Y\|_\infty)\). The enlargement and local estimates use no further power of the side, and point evaluation in \eqref{eq:W26} costs a polynomial. The native variance factor is \(\gamma_0=(1-e^{-t})/(1-e^{-T})\).
With \(\alpha=\log(1/h)/(2\pi u)\), the positive-part logarithm
in \eqref{eq:W29} gives
\(m=1+(\gamma_0-1)\alpha+O((1+\log u)/u)=1+o(1)\) uniformly.
A union over the prescribed charts, including the unit charts for adjoint tests, costs \(e^{-b u+O_*(T)+o(u)}\). For a large late chart use radii \(20,40,\ldots\) through \(20(k_*+2)\), \(k_*=\lfloor u D^{-.05}\rfloor\), excluding the fixed source collar. Since \(k_*=o(R_s)\), \(R_s=\theta a_s t_s/1000\), the cost in \eqref{eq:W26} is \(e^{o(R_s)}\). The forcing is \(\le e^{-t+o(t)}\) and the annulus area is \(O(t)\). Doubling as in Section~\ref{sub:propagate-6} takes at most \(C_* t\) steps, on scale \(c/t\) with a sufficiently small fixed \(c\). Thus a designated site in each disk, or the lattice site itself in the coarse alternative, gives the required late list at threshold \(e^{-R_s/10}\). This argument does not require uniform propagation through a square of side \(T\).

At an ordinary leg ending at \(t=T_\ell\) the prior time \(r\) is \(o(\theta t)\). Use the static and actual graphs of Section~\ref{sub:returns-3}, testing only unmarked eligible components of cost \(\le U_\ell\). All such components satisfy the signed-rank bound of Section~\ref{sub:hybrid-6}, even before the forest stop. The nominal lists use the cells of scaled side \(\asymp e^{-\theta t/32}\) or singletons of larger mesh. Apply Section~\ref{sub:common-path-5} with \eqref{eq:L43}, the native estimates just established, and \eqref{eq:L38} of Section~\ref{sec:restoration}. In this use the other outstanding marked diagonals are fixed over the leg and obey the same real form estimate even under partial restoration. They are outside all tested neighborhoods. Restoring the entire local component leaves exactly the native rows. On a nonempty section the pointwise change of optical field divided by the geometric mean of the two dampings costs \(e^{o(t)}\) by \eqref{eq:L15} and the preceding logarithm \(O_*(1+r)\). The remote terms pay unrestricted site sums by \eqref{eq:L38}.

In particular for \(q\) specified eligible incoming components the unconditional fresh Gaussian variance in each physical \(L^2(h^2\#)\) cell direction after freezing the orthogonal directions at \(\theta t\) is \((\beta_{\theta t}-\beta_t)/h^2\asymp u^{-1}e^{-\theta t}\). The large cell-value guard is imposed on the intersection, with its exceptional probability paid once on the original law. Each chart choice is fixed before the remaining section. The quotient by the whole correction range in \eqref{eq:G102} costs \(O_*(t+t\,\operatorname{rank}\Delta+\Lambda)\) in log cardinality including the forcing. No net on all microscopic forcing sites is needed here. By \eqref{eq:L43} the Gram logarithm is \(o(t)\), and there are \(\gtrsim_* t/\log(2+t)\) directions. Thus the Gaussian small-ball estimate there gives
\begin{equation}
\fit{
\Pr(\text{all }q\text{ fail, reached guards through }t
                      \mid\mathcal F_r)\le
            \exp(-b q t^2/\log(2+t))
}\label{eq:L45}
\end{equation}
with fixed \(b>0\). This is an intersection estimate with no additive exception on the right. The set of all earlier guards and the conditional law needed for this estimate are both adapted through \(r\). No later point resampling is used at an ordinary return.

At every incoming graph stop before testing the first violation of the score bound of \eqref{eq:R9}. In that proof each deterministic \(S\) reaching a graph must have had exactly the prescribed earlier components on it, all prescribed eligible ordinary parts having failed. Iterate \eqref{eq:L45} backwards at the starts of those legs, dropping later restrictions. For an earlier late leg use only the deterministic threshold for survival as there has been no prior late failure. The resulting bound \(e^{-b F_r(S)}\) can be multiplied into the warm moment \eqref{eq:L9}. The doubled tree walk of \eqref{eq:R8}--\eqref{eq:R10} now gives, outside the allocated error, on all such incoming graphs
\begin{equation}
\mathcal D(S)\le\Gamma T/4,\quad B(S)+F_r(S)\le C_*T,\quad
                     |S|\le C_*T D^{-1.4}.\label{eq:L46}
\end{equation}
The family given by the first inequality is deterministic of size \(\le e^{C_F T}\). The proof of \eqref{eq:R11}--\eqref{eq:R14} yields \(B(S\setminus\mathcal C)\le u D^{-1.2}\) at late times, the cover counts for Section~\ref{sec:growth}, and \(\sum_s\max_{S\ {\rm tested}}m_{\rm prev}(S)a_s=o(1)\). A charge of exactly zero has no matrix discrepancy under the installation. These estimates use the static links between marked vertices in the actual ordinary graph. Leaving those links out would not justify the earlier part count.

\subsection{Late failure, restoration and the induction}\label{inw:37.5}\label{sub:joint-5}

For every tested component at \(t=t_s\), the previous entry logarithm is \(O_*(1+b_{s-1})\), \(b_{s-1}=\theta a_{s-1}t_{s-1}\), allowing \(b_0=t_0\). Set \(k\asymp k_*/\Lambda\) below the retained list dimension. By \eqref{eq:L15}, \eqref{eq:L43}, \eqref{eq:L46} and \eqref{eq:D4}--\eqref{eq:D6} the following hold before this test.
\begin{equation}
\fit{
\begin{aligned}
 &J_0(\log n+\Lambda+1+b_{s-1}+\sqrt t+t/\sqrt u+
                   t\sqrt{k_*/u})=o(R_s),\\
 &J_0(1+\mathcal H)=o(k R_s),\qquad \mathcal H=u^2D^{-.3},\\
 &\operatorname{rank}D_S\le uD^{-1.20018}=o(k).
 \end{aligned}
}\label{eq:L47}
\end{equation}
Here \(b_{s-1}\) is the inherited log scale, distinct from the small metric constant in Section~\ref{sec:restoration}. In particular the multiplier \(J_0=D^{.000006}\) still leaves a power in \(b_{s-1}/R_s=O_\theta(D^{-.00002})\). The input \eqref{eq:D12} follows by taking the same orthonormal coefficient frame used in \eqref{eq:L43}. The marked weights and real scalar for \eqref{eq:D11} are those of Section~\ref{sec:growth}, including the unchanged box weights at \(i\), with restrictions for omitted points. The count of possible lists has log \(O_*(T+k_*\Lambda)=o(kR_s)\).

For precision we describe the use of Section~\ref{sec:det}--\ref{sec:witness} here. The nonempty section of Section~\ref{sub:joint-3} fixes a base point satisfying the simultaneous estimates. The determinant in Section~\ref{sec:det} is multiaffine \emph{before} multiplication by the real centering exponential. \eqref{eq:L33}--\eqref{eq:L34} supplies the entire polydisk bound of \eqref{eq:D11}, including the complementary minors. The Taylor truncation of the centered expression costs \(O_*((1+\mathcal H+k\mathcal L)J_0)=o(kR_s)\) with \(\mathcal L\) the per-border logarithmic cost in Section~\ref{sec:det} and \eqref{eq:L47}. The scalar at every order is identical. Hence \eqref{eq:D14}--\eqref{eq:D15} and the truncation of the inverse apply. The unmarked range, one forcing site and at most one omitted center require \(o(k)\) coordinates by \eqref{eq:L47}. The triangular extension of the truncated inverse loses \(<\lceil k/300\rceil\) directions and no additional coordinates in its kernel. For the last Gaussian integration the two nets cost at most \(.55kR_s\) in the logarithm. The image has \(\lfloor.48 k\rfloor\) real singular values at least \(e^{-3R_s}/\sqrt2\), with input standard deviation \(e^{-20R_s}\) and test radius \(e^{-34R_s}\). This excludes \eqref{eq:D13} at cost \(e^{-c kR_s}\), including the first integration and the list and net costs.

A failure indeed yields the forbidden vector. By the two thresholds and Ward it supplies \eqref{eq:D16}, with \(m^{-1}+\|w\|_\infty\le e^{o(R_s)}\), \(\|R_\beta w\|\le e^{-1000R_s+o(R_s)}\). Apply Section~\ref{sub:joint-4} above to the native rows near the maximum. The only possible chart containing the forcing including its collar is omitted. In the fine charts use the differential preceding \eqref{eq:P34}, the positive Dirichlet extension and its transpose in Section~\ref{sec:witness} to replace each interior by the base homogeneous extension with the effective point shift. The additional test on \(L_0^{-1/2}(d+\lambda'[X'])\mathbf1\) there has failure \(\le C e^{-cu^4}\) on the original experiment. The relative form cost and the small extension error hold since \(\lambda' n_c=O(U^{-24B_{\rm ch}})\), \(d n_c^2=O(u U^{-48B_{\rm ch}})\) for the chart side \(n_c\), and \(\log n_c=O(u)\). The boundary comparison error \(e^{-c U}\) absorbs all ordinary-counting losses \(e^{O(u)}\). Here \(n_c^2\beta_t\asymp U^{-48B_{\rm ch}} e^{-t}/(1-e^{-t})\).
The interior optical forcing costs \(O(n n_c^2\beta_t e^{o(R_s)})=e^{-t+o(t)}\) in total first norm. Equation \eqref{eq:D18} follows by adding the \emph{whole} base correction on the tested component first. The actual histories of the other surviving components may differ on the section. They are remote from the forcing region and from this component at both realizations. Formula \eqref{eq:L38} gives the doubly exponential loss there on the column \(w\). The optical field difference elsewhere pairs against the small Ward norm as in \eqref{eq:D18}. Hence the contradiction via \eqref{eq:D13} holds on every such section. The argument in the literal case uses the exact translations.

The per-candidate estimate is therefore \(C e^{-c k R_s}\) on the good part, and its global exceptions are charged only once. Since \(kR_s\gtrsim_* u^2 D^{-.08998}/\Lambda\gg T\), union over all candidates, types, lattice sites and rounds is affordable. \emph{This integration conditions at \(i\)}, and leaves the Brownian endpoint from \(i\) to \(t_s\) unrestricted before testing the section. In particular it never assumes the law after \(t_{s-1}\) has enough remaining variance for the first integration.

To make the induction explicit, the information at an incoming start consists of the warm arrays, the realized path and decisions up to that start. Form the graph for the next deterministic time from this information. Stop for a forest violation before that test. Run the continuous estimates and the protected list estimates through the left limit. In parallel run the stopped tests of Section~\ref{sec:growth} for still relevant deterministic candidates and those of Section~\ref{sec:restoration} on the actual tested sets. All additional observation times are deterministic. The projection of \eqref{eq:L19} and the aggregate tests of \eqref{eq:L25}, \eqref{eq:L27} at a reached time use only maps observed by then. A failure of any of these estimates costs its stated unconditional or stopped error on the incoming guards. Auxiliary detecting frames are integrated out and do not determine any physical decisions. The current growth bound does not use a restoration at the time it tests. The simultaneous restoration uses only its pre-test estimates and the actual success decision, not the probability argument giving success. Thus the conclusions used for prior jumps in Section~\ref{sec:growth}, \eqref{eq:L43} and \eqref{eq:L47} are available by induction.

At ordinary levels the actual failures are retained and only successes restored. At late levels stop on any failure. At either type of success use \eqref{eq:L35}--\eqref{eq:L41} and the argument of Section~\ref{sub:restoration-3}. The sum of the ordinary rank charges is \(O_*(D^{-.04006})\) by \eqref{eq:R5}. The sum of the marked charges is \(o(1)\) by \eqref{eq:L46} and \eqref{eq:R14}. Only the maximum single component charge is paid at each time. After each restoration the new root, grid and remote comparison hold at the same time and the new logarithm is \(O_*(1+\theta t)\) or \(O_*(1+\theta a_s t_s)\) respectively. For second and later late legs the projection estimate uses \(t_{s-1}=o(t_s)\) for decay of the initial regularizer, and \(b_{s-1}=o(a_s t_s)\) for the determinant. It never requires \(t_{s-1}=o(a_s t_s)\), which fails. All choices involved in constructing the physical path can be taken measurable by finite tests, countable dense selections, matrix functional calculus and the contractions at the jumps. The union of errors is bounded by \(e^{-A_0T}\) with the slack in Section~\ref{sub:joint-1}.

The last graph tests every remaining part. At \(j=t_{500}=uD^{-.01}(1+o(1))=o(T/\Lambda)\) the reference is the native operator. The final continuous leg has length at most \(p\) and starts with logarithm \(O_*(j)=o(p)\). \eqref{eq:L15} yields a terminal logarithm \(o(T)\) and the continued estimates give the gap and \(J_{60}\) of \eqref{eq:lower}. A realization of the enlarged success event supplies such a root for the native terminal matrix. The deterministic bounds put \(\nu\) in a compact set with a
positive lower cutoff on its imaginary part. Projecting the closed
root equations and bounds over this set gives a measurable event
of the terminal matrix alone. Its failure probability is bounded
by the enlarged failure probability.

This proves Proposition~\ref{pr:lower}.\hfill\(\square\)

\clearpage
\addtocontents{toc}{\protect\newpage}
\edgepart{The marked distribution and propagation of current}\label{part:6}
Our goal in this part is to prepare a law for which we can estimate both
the effect of removing one absorber and the total distance travelled
before absorption. These requirements pull in different directions.
A visit to a rare mark has to be detectable after averaging just that
tile. On the much larger scale of the path estimate we have to produce
the marks before the last independent Gaussian increment.
Section~\ref{sec:experiment} states the precise requirements.
Sections~\ref{sec:packet} and \ref{sec:exposure} construct the law,
and Section~\ref{sec:incident} deals with an individual removal.
The rest of the part provides a spatial cutoff for the initial
system, including a version with two extra unit sources.
\section{Two times for the upper bound}\label{inw:38}\label{sec:experiment}
\subsection{The reference torus and the auxiliary square}\label{inw:38.1}

We turn to Proposition~\ref{pr:upper}. Throughout the upper argument
\(0\le d\le d_0\), including \(d=0\). We shall use two clocks. At the
end of a Gaussian evolution of duration \(T_{\rm G}\) we construct an
auxiliary scattering system having low mean squared displacement.
A second process, with no further Gaussian evolution, removes the
absorbing sites up to time \(T\). Its initial condition is specified
on a much larger torus.
The proof uses \(u\le K\le4\pi u\), without changing the coefficient in the definition of \(u\). Use a pitch \(P_*\) obtained by even rounding of \(100\sqrt u/h=100\sqrt M\), and put
\[
\nfit{
P=u^{.9},\quad p=\sigma=e^{-P},\quad T_{\rm G}=32P,\quad
 T=C_T K,\quad N=P_*\left\lceil e^{C_N K}/P_*\right\rceil,\quad V=N^2 .
}
\]
We work first at the upper edge, on the even reference side \(N\). One scaled unit equals \(h^{-1}\) lattice steps. Scattering energies below always use physical lattice distances. The initial energy constants must be available before choosing \(C_T\) and then \(C_N\ge100(4+C_T)\). Once they have been chosen, \(e^{-D u}\) can absorb any prescribed fixed power of \(N^{-1}\) by increasing \(D\). All inverse polynomial radii of the local constructions may depend on those fixed powers.

An auxiliary periodic square will have side divisible by \(P_*\)
and scaled side asymptotic to \(e^{5T_{\rm G}}\). It is used only
for local comparison on the reference torus, so we never have to
approximate the joint law on the entire reference volume by the
terminal law of the Gaussian evolution.

\subsection{The tile distribution}\label{inw:38.2}

The mark records a local configuration at which the current can be
absorbed. The idea of sampling a sparse family of such configurations
comes from~\cite[Proposition~7.1 and Lemma~7.2]{OpenAI}. For the
Gaussian setting see~\cite[\S\S~4.1 and~4.3]{Barez} and
\cite[\S\S~37.3 and~38.2.6]{bulk}. We need a particular coupling.
The marks must be known before the last Gaussian increment, and a
final real shift at each mark must recover the product Gaussian law.

Split the reference torus into tiles of pitch \(P_*\), with prospective
centers on a deterministic grid of sites. All random data on different
tiles are independent. Write \(\gamma\) for the product standard
Gaussian law in one tile. The two subprobabilities on standardized
potentials, in the order presence and absence of the mark, are
\begin{equation}
pF_1\,d\gamma,\qquad (1-pF_c)\,d\gamma .\label{eq:A2}
\end{equation}
Both densities \(F_1,F_c\) have integral one and supremum at most
\(e^{o(P)}\). Thus these formulas define a probability. The present
tile is prepared with an approximate null vector, followed by small
random independent real point changes at a grid of locations which we
call pins. This gives \(F_1\). Applying one further point change at the
center gives \(F_c\). These changes use the actual Gaussian variables
of their supporting squares. To use the distribution we keep the
auxiliary labels in the present branch. Consequently the potential after the central change, with the
shift law used in defining \(F_c\), has distribution
\(pF_c\,d\gamma+(1-pF_c)d\gamma=d\gamma\). We will couple this shift
law to the actual sum of the removal shifts in
Section~\ref{sub:gaussian-2}.

In each tile take a core of scaled side \(16\sqrt u+O(h)\), centered at its prospective marked site. The remaining strip consists of untouched Gaussian variables. Let \(K_{\rm ch}=u^{12B_{\rm ch}}\), \(n_0=\lfloor\sqrt M K_{\rm ch}^{-2}\rfloor\), for a sufficiently large fixed power in Proposition~\ref{pr:chart}. First suppose \(n_0\ge K_{\rm ch}^{100000}\). Put one pin in the middle half of each box of scaled side comparable to \(\rho=u^{-20}\), except for the central box. Use separate squares of lattice side \(32n_0+O(1)\) for each pin and the central point. There are \(O(u^{41})\) such squares in the core. Their total scaled area is \(O(u^{42}K_{\rm ch}^{-4})\le u^{-60}\).

In the other case the lattice spacing has polynomial inverse and
we use literal translations on all sites of the core, including an
ordinary pin at its center. The independent real pin variables have
uniform law on \([-w,w]\), \(w=u^{-W}\), for a sufficiently large
fixed \(W\). There is a separate central shift. The approximate
null vector and the density bound, including the restrictions for
the change of variables, are proved in Section~\ref{sec:packet}. The early construction
of the flag and real potential is in Section~\ref{sec:exposure}.

\subsection{Real shifts and removal}\label{inw:38.3}

For the scattering matrix and the independent removal of contacts
we follow~\cite[\S\S~3.1--3.2 and~7.2]{OpenAI} in the normalization
of~\cite[\S~37.2]{bulk}. Start with a point absorber of strength \(\sigma\) at every present
center. Fix
\[
B_0=100,\qquad s_*=1000B_0(T+\log(10V)),\qquad \tau=e^{-s_*}.
\]
Split the absorber into \(n_{\rm cp}\) ordinary pieces of strength
\(\sigma(1-\tau)/n_{\rm cp}\) and one residual of strength
\(\sigma\tau\). Every piece of strength \(b\) has an independent
real shift with density proportional to
\[
\chi(y/A_*) \frac b{\pi(y^2+b^2)},\qquad A_*=u^{-C_0},
\]
with the cutoff of \cite[(37.3)]{bulk}. Thus \(\chi\) is even and Lipschitz, equal to one on \([-1/2,1/2]\), zero off \([-1,1]\), and nonincreasing on the positive ray. Remove each ordinary piece
at an independent exponential time of rate one. At removal add its
real shift to the Hamiltonian at that site. The residual remains
until after \(T\). The clocks and shifts are independent of the
tile fields and labels. We will choose \(n_{\rm cp}\) last, at fixed
parameters and fixed volume. To define \(F_c\), use the limiting
total shift of all pieces including the residual, conditioned to
lie in \([-u^3A_*,u^3A_*]\). We prove existence of this limit in
Section~\ref{sub:incident-1}. This conditioning is used only to define \(F_c\).

Let \(a_j\) be the current aggregate strength at site \(j\) and
write \(U_j=\sqrt{a_j} e_j\) for the point columns. With the exposed
operator \(H_{\rm aux}\), including previously added real shifts, put
\[
G=(H_{\rm aux}-E-iUU^\top)^{-1},\qquad S=I+2i U^\top G U .
\]
The imaginary part identity \(\Im G=GUU^\top G^*\) gives unitarity
of \(S\), which is also symmetric. Missing rows are padded by
identities. To measure displacement on the torus we use the doubled
chord coordinates of~\cite[(8.20)--(8.21)]{OpenAI}. For \(x_j=(N/\pi)(\cos(2\pi j_\nu/N),
\sin(2\pi j_\nu/N))_{\nu=1,2}\), let \(r_{ij}=|x_i-x_j|\). Define
\[
d_i=\sum_j r_{ij}^2|S_{ij}|^2,\qquad
 \bar f=V^{-1}\E\sum_i d_i,\qquad
 \alpha_i=\sum_j |(S-I)_{ij}|^2=4a_i\Im G_{ii}.
\]
The normalization is by physical lattice area. We use \(\alpha_i\)
to measure how much of the incident wave can enter the medium at
site \(i\).

\begin{proposition}[Estimates for the removal process]\label{pr:initial}
At any fixed status, given presence and an exterior incident column
as in Section~\ref{sec:incident}, the estimate for the angular error is
\begin{equation}
\fit{
\E_{\rm loc}\left[(|\mu_o|+|i+\xi A_*G_{oo}|^{-2}
  +\ind_{\{A_*|G_{oo}|\le u^{604}\}})|t|^2\right]
 \le u^{-600}\E_{\rm loc}|t|^2+N^{-D}.
}\label{eq:A3}
\end{equation}
Here \(t\) is the transmitted amplitude, \(\mu_o\) is the mean of
the scalar update coefficient for an ordinary copy at \(o\), and
the average includes the previously applied shifts at that tile.
The estimate holds for each fixed \(\xi>0\) and any prescribed
\(D>200B_0+20\). On the same law,
\begin{equation}
V^{-1}\E\sum_{ij}r_{ij}^4|S_{ij}(0)|^2\le e^{2K},\label{eq:A4}
\end{equation}
and for every square of side \(l_0=\lceil h^{-1}e^u\rceil\),
\begin{equation}
\fit{
\bar f(0)\le C_{\rm in}K,\qquad
 \E\left(l_0^{-2}\sum_{i\in{\rm box}}d_i(0)-C_{\rm box}K\right)_+
                  \le K^{-500}.
}\label{eq:A5}
\end{equation}
At the end of the removal interval,
\begin{equation}
V^{-1}\E\sum_i\alpha_i(T)\le C e^{-T+2K}.\label{eq:A6}
\end{equation}
The constants in \eqref{eq:A5} can be fixed before the time and size
multipliers \(C_T,C_N\).
\end{proposition}

The proof of \eqref{eq:A3} will be given in Section~\ref{sec:incident}. We prove \eqref{eq:A4} and \eqref{eq:A6}
at the end of Section~\ref{sec:screen}, and \eqref{eq:A5} in Section~\ref{sec:route-five}. Here is the
order of the other choices. Fix the desired inverse powers of \(N\),
including those for the terminal comparison, after \(C_T,C_N\).
Convert them to fixed exponential orders in \(u\). Choose the
inverse cutoffs, then the Schur accuracy \(a_0\). The point construction
fixes the fine lattice threshold and a polynomial upper bound on
the number of sites in one tile in the complementary case.
Choose the domain powers, then \(C_0\) so \(u^3A_*\) fits the
central map, and last \(W\) to accommodate all ordinary pins. All
these parameters affect only the vanishing errors in \eqref{eq:A5}.
\section{A compactly supported approximate solution}\label{inw:39}\label{sec:packet}
We construct the joint prior for the field and the auxiliary labels inside a tile. The exceptional probability required of the initial regularity tests is only polynomial. It is important that the density estimate be joint in the labels, because a boundary approximation will later be tested at the smoothed field with the same random matrix.

\subsection{Variables and the assertion}\label{inw:39.1}\label{sub:packet-1}

Use \(E=4-d,\ M=\lambda^{-2},\ u=Md+(\log M)/(4\pi)\) with \(0\le d\le d_0\) for sufficiently small fixed \(d_0\) and large \(M\). Use the physical mesh \(h=\sqrt{u/M}\), \(L=\sqrt u\). Take a square \(\Omega\) of side \(R=16L+O(h)\) and inner square \(D_0\) of radius \(4L\), centered at the prescribed site \(o=0\). Use periodic differences \(D_i=(T_i-I)/h\) on the large square with forward shifts \(T_i\). Use zero extension for tests in \(D_0\). Norms of functions use mass \(h^2\) per site and those of standard Gaussian vectors use counting measure. Put
\[
\nfit{
L_h=\sum D_i^*D_i,\quad Z=X/(h\sqrt u),\quad
 \mathcal A_X=h^{-2}(E-H)=L_h-d/h^2-[Z],\quad \|f\|_{H^s}=\|(1+L_h)^{s/2}f\|_2 .
}
\]
On Dirichlet tests the dual of \(H^1\) is used for \(H^{-1}(D_0)\).

For any \(O(u^{41})\) local tests on a deterministic mask \(\mathcal H\) of area \(h^2\#\mathcal H\le u^{-60}\), each of failure probability \(\le u^{-200}\) under independent Gaussian \(X\) and prior labels, there is a joint probability density \(q\) relative to that prior, supported on all the tests and \(\max |X_x|\le u^2\), with
\begin{equation}
\log\|q\|_\infty\le C\left(1+u^{.816}+u^{.75}(\log u+u^{.005})\right)=o(P).\label{eq:P41}
\end{equation}
There is a real witness, retained on the joint probability space, of support at distance \(\ge1\) inside \(D_0\), satisfying
\begin{equation}
\fit{
\begin{aligned}
 \psi(o)&=1,\qquad \|\psi\|_{H^1}\le u^6,\qquad
                 \|\mathcal A_X\psi\|_2\le e^{-c u^{.005}},\\
 \langle f,\mathcal A_X f\rangle&\ge \tfrac12\|\nabla_h f\|_2^2-u^6\|f\|_2^2,
 \qquad \|\mathcal A_X\|_{H^1\to H^{-1}(D_0)}\le u^6.                         
 \end{aligned}
}\label{eq:P42}
\end{equation}
In the form bounds both arguments are supported on \(D_0\). The independent \(r\)-rotation preserves the density bound. Given the selected configuration, the same form bounds and witness apply with residual in \(H^{-1}(D_0)\), with smaller \(c>0\), except for probability \(e^{-D'u}\) in the new normal for each fixed \(D'\). Fresh tests after rotation are as in Section~\ref{sub:exposure-2}.

For the chart application place the points at the centers of boxes of side \(\asymp u^{-20}\), including a central box reserved for \(o\) as specified in Section~\ref{sec:incident}. In the fine case the disjoint squares of Section~\ref{sec:map} have total area \(O(u^{42}K^{-4})\le u^{-60}\), with \(K=u^{12 B_{\rm ch}}\) from Section~\ref{sec:lattice}. Each test of \eqref{eq:P25}, \eqref{eq:P26}, \eqref{eq:P31} and the divergence has the required prior cost with powers chosen there. They depend only on the chart coordinates and labels, including a sketch independent at the prior. In the complementary case use an empty mask. All the coordinates are polynomially many in that case.

\subsection{A comparison estimate on the full background}\label{inw:39.2}\label{sub:packet-2}

Apply Section~\ref{sub:propagate-3} on the periodic square
with \(\gamma_0=1\), using the periodic Laplacian \(L_h\) in the
corrector before any Gaussian enlargement.
Write \(Y=(u+L_h)^{-1}Z,\ V=uY\) and
\(Q(x)=(2h^2)^{-1}\sum_{y\sim x}(Y(y)-Y(x))^2\).
By \eqref{eq:W29}, also at \(d=0\),
\begin{equation}\label{eq:P43}
 d/h^2+\mathbb E Q=1+O((1+\log u)/u).
\end{equation}
Set \(\eta=u^{-.47}\). With probability \(1-o(1)\),
\begin{equation}\label{eq:P44}
\fit{\begin{aligned}
 \|Y\|_\infty&\le C\sqrt{\log u}/u,\quad
 \sup_{\text{unit boxes}}\big(\|\nabla_h Y\|_4+\|V\|_2+\|Q\|_2\big)\le C,\\
 \|e^Y\mathcal A_X e^Y-(L_h-1)\|_{H^1\to H^{-1}}&\le C\eta .
\end{aligned}}
\end{equation}
Use \eqref{eq:W30} for the first line. For the second take \(w=1+\rho\).
Since \(R\asymp\sqrt u\), \eqref{eq:wickglobal} gives a failure bound
\(O(u^{-.06})\) at threshold \(\eta\) for the centered quadratic term.
Also \(\sum_k w(k)^{-24}\lesssim R^2\), so by \eqref{eq:W31}
and \eqref{eq:lintrace} the corresponding failure for the linear term
is at most
\[
 C\eta^{-48}R^2\big((1+\log u)/u\big)^{24}
 \lesssim u^{-.44}(1+\log u)^{24}.
\]
These tests are on the full prior, before selecting any controls.
Use the bond expansion of Section~\ref{sub:propagate-3} with \(\tau=0\),
\begin{equation}\label{eq:P46}
 e^Y\mathcal A_X e^Y=\sum_jD_j^*[e^{Y+T_jY}]D_j
 -[e^{2Y}(d/h^2+V+Q+Q_3)],\quad |Q_3|\le C\|Y\|_\infty Q .
\end{equation}
The gradient coefficient error costs \(O(\|Y\|_\infty)\).
Including the mean error in \eqref{eq:P43}, the remaining replacements
cost \(O(R\|Y\|_\infty+(1+\log u)/u)=o(\eta)\) by the first line
and \eqref{eq:W28}. Conjugating the difference
in \eqref{eq:P44} by a positive weight with \(|D_j\log W|\le1\)
on the active bonds preserves the estimate. The potentials commute
and the two product rules use only neighboring ratios \(1+O(h)\).
We will also use \(H^{3/4}\subset L^4\) by \eqref{eq:W28} and
\(H^{1+\delta}\subset L^\infty\) for fixed \(\delta>0\) by Fourier
Cauchy--Schwarz.

\subsection{Fixed target and a single saddle system}\label{inw:39.3}\label{sub:packet-3}

We first choose a deterministic profile. The longitudinal and
transverse scales \(L,\sqrt L\) follow the anisotropic construction
of Ionescu and Jerison~\cite{IJ}, in the form used in the proof of
\cite[Theorem~2.1]{FrankSimon}. The adjacent squared factors in
the increment of \(g\) suppress the effect of zeros of the carrier,
as in~\cite[(11)]{MMK} and \cite[(10)]{Molina}. Compare
\cite[\S~37.4.2]{bulk}. Here the frequency depends on the mesh, and
the random correction will be obtained from the saddle system below.

Let \(t=x_1+x_2,\ z=x_1-x_2,\ B_0=u^{.4},\ \zeta=.01,\ m=L^{3/2}=u^{.75}\). Use \(|t|\le L,\ |z|\le\sqrt L\) and a fixed collar. Take
\[
\nfit{
\begin{aligned}
 a_t&=\cos(kt+\alpha),\qquad k=h^{-1}\arccos(1-h^2/4),\qquad |\alpha|\le1/10,\\
 g(0)&=0,\qquad g(t+h)-g(t)=h\tanh(t+h/2)a_t^2 a_{t+h}^2,\\
 A&=B_0+g(t)+z^2,\qquad W=\exp(A^\zeta-B_0^\zeta),\qquad
 \phi=W^{-1}a_t,\qquad V^0=-(L_h-1)\phi/\phi .
 \end{aligned}
}
\]
Choose the phase avoiding finitely many zeros. The following bounds are uniform even for arbitrarily small nonzero carrier values,
\begin{equation}
\fit{
\|\nabla_h\log W\|_\infty\lesssim B_0^{\zeta-1/2},\quad
 |V^0|\lesssim A^{2\zeta-1},\quad
 \|V^0\|_2^2\lesssim B_0^{4\zeta-1/2} .
}\label{eq:P47}
\end{equation}
For completeness \(0\le g\le |t|\) and \(g\ge c|t|-C\) by comparison to the integral of \(\tanh(v)\cos^4(kv+\alpha)\) with error \(O(h|t|)\) along each ray. This gives the weight bound and \(W\ge e^{c u^{.005}}\) outside the half rectangle up to fixed collars. For each transverse neighbor \(z\pm h\) expand \(W^{-1}\) in \(\Delta_\pm=g(t\pm h)-g(t)\) around \(g(t)\) at the displaced transverse coordinate. The first coefficients sum with carrier ratios to
\(h a_t(\tanh(t+h/2)a_{t+h}^3-\tanh(t-h/2)a_{t-h}^3)=O(h^2)\).
The sum of the absolute squared increments times the absolute ratios is \(O(h^2)\). The first two derivatives divided by \(W^{-1}\) at the original point are bounded by \(C A^{\zeta-1}, C A^{2\zeta-2}\). For the constant term use \(4\cos(kh)=4-h^2\) and the transverse second derivative bound \(C A^{2\zeta-1} W^{-1}\). This gives the point bound. Sum it squared on dyadic sublevel sets of area \(O(A^{3/2})\) to obtain \eqref{eq:P47}.

Choose a small absolute \(\ell\) and then \(h_0\) small compared with it. Tile by squares of sides between \(\ell\) and \(2\ell\) with lattice rounding. Let \(D\) consist of squares meeting the rectangle with a collar of width two. Extend \(V^0\) by zero off \(D\). Use the target on \(D\) and at least the next layer, cutting off smoothly farther away. Take a smooth \(0\le\chi_j\le1\) in each square supported in a disk of radius \(c\ell\) in the interior and equal to one on half that disk. Choose the disk with \(|a_t|\ge c'\ell\) throughout. This follows from the variation of \(t\) on the middle half and the lower slope near a zero. Use \(\|\nabla_h\chi_j\|_\infty\lesssim1/\ell\). The number \(J\asymp_\ell m\). Define the potential controls and the constraint by
\[
\beta_j=\mathbf1_{\mathcal H^c}\chi_j/a_t,\qquad
                   \langle \chi_j,\xi\rangle=0\quad(1\le j\le J).
\]
Take zero extension for the unknown \(\xi\) on \(D\). Write \(B=W(L_h-1+[V^0])W^{-1}\). The linear problem
\begin{equation}
\fit{
B\xi+\sum c_j\chi_j=f \quad\text{on }D
       \quad\Longrightarrow\quad
  \|\xi\|_{H^1}+\|c\|_{\ell^2}\le C_\ell\|f\|_{H^{-1}(D)}
}\label{eq:P48}
\end{equation}
is uniquely solvable subject to these constraints for every \(f\). Indeed the constraints give \(\|\xi\|_2\le C\ell\|\nabla_h\xi\|_2\) by box Poincaré and \(\|\chi_j\|_2/\int\chi_j\le C/\ell\). The form of \(W L_h W^{-1}-L_h\) costs \(O(B_0^{\zeta-1/2})\) by the paired product rules. Thus the constrained form is coercive and bounded on the finite dimensional constrained space. Solve by testing there, then the remainder is in the span of the \(\chi_j\). For the coefficient norm test the remainder on \(\sum c_j\chi_j/\|\chi_j\|_2^2\), of \(H^1\) norm \(\le C_\ell\|c\|_{\ell^2}\).

On \eqref{eq:P44} solve for the potential addition \(V^0\mathbf1_{\mathcal H^c}+\sum c_j\beta_j\) in \(\mathcal A_X\), and for a solution
\(w=e^YW^{-1}(a_t+\xi)\) of the perturbed equation on \(D\). Multiplying that equation by \(W e^Y\) gives exactly the left side of \eqref{eq:P48} plus
\begin{equation}
E_1(a_t+\xi)
   +\sum c_j(e^{2Y}\mathbf1_{\mathcal H^c}-1)\chi_j
   +e^{2Y}\sum c_j\beta_j\xi,\label{eq:P49}
\end{equation}
where \(E_1\) is the conjugated error of \eqref{eq:P44} plus multiplication by
\((e^{2Y}\mathbf1_{\mathcal H^c}-1)V^0\). We used the exact target equation with the exterior values retained. The norm of \(E_1\) is \(\le C\eta\), using \(H^1\to L^4\) and the square root of the mask area for the removed part. The linear term in \(c\) costs \(O_\ell(\eta)\|c\|_{\ell^2}\) by disjointness and the same area bound. The bilinear term costs \(C_\ell\|c\|_{\ell^2}\|\xi\|_{H^1}\). In the first term use a cutoff extension of \(a_t\) with norm \(O(\sqrt m)\). Applying \eqref{eq:P48} to minus \eqref{eq:P49} thus contracts on a ball of radius \(C'_\ell\eta\sqrt m=o(1)\) for sufficiently large fixed \(C'_\ell\). Iteration gives measurable controls and solution.

\subsection{Value at the prescribed site and true residual}\label{inw:39.4}\label{sub:packet-4}

The small correction has \(\|W^{-1}\xi\|_{H^1}=O_\ell(u^{-.095})\). The mesh may be exponentially fine, so point evaluation needs a separate estimate. Put \(v=e^{-Y}w\) on a ball of radius two at the origin. The one-sided equation there has the form
\[
L_h v=\sum_{y\sim x} b_{xy}(v(y)-v(x))/h+q_0(x)v(x),
\]
where \(b_{xy}=(e^{Y(y)-Y(x)}-1)/h\) and \(q_0=d/h^2+V+Q+Q_3-V^0\mathbf1_{\mathcal H^c}-\sum c_j\beta_j\). Thus \(\|b\|_4+\|q_0\|_2\le C_\ell(\log u)^2\) locally by \eqref{eq:P44}. The local \(H^1\) norm of \(v\) is bounded. After multiplying by a fixed smooth cutoff \(\chi\) in the ball, equal to one on the half ball, \((1+L_h)(\chi v)\) has \(L^{4/3}\) norm \(O_\ell((\log u)^2)\), by the product rule and \(H^1\to L^4\). The same holds for the cutoff of \(\phi\) by \eqref{eq:P47}. Dualizing \(H^{3/4}\to L^4\) gives \(\|\chi(v-\phi)\|_{H^{5/4}}\lesssim_\ell(\log u)^2\). Interpolation with the small \(H^1\) norm and \(H^{9/8}\to L^\infty\) show \(w(o)=\cos\alpha+o(1)\).

Cut \(w\) to the inner three quarters of the rectangle, keeping the half rectangle, with smooth cutoff of bounded first two derivatives and transition away from the half rectangle. On the transition and one extra layer the \(H^1\) norm of \(w\) is \(\le e^{-c u^{.005}}\). This follows by the weight lower bound, the \(O_\ell(\sqrt m)\) bound before multiplication by \(W^{-1}\), the neighbor ratios, and local \(\|\nabla_h e^Y\|_4\lesssim(\log u)^2\) paired with the local \(L^4\) embedding. On the entire support the same argument without weight gain gives \(H^1\) norm \(\le u^2\). The only residual in the perturbed operator is the cutoff commutator, bounded in \(L^2\) by the transition \(H^1\) norm using the bond product rule with the second difference on the cutoff. Normalize by \(w(o)\). All neighboring rows of the final support are inside \(D\).

The full form inequalities have slack. For \(f=e^Y v\) on \(D_0\), \eqref{eq:P44} bounds the background form below by \((1-C\eta)\|\nabla_h v\|_2^2-2\|v\|_2^2\). Further,
\[
\|\nabla_h f\|_2\le (1+o(1))\|\nabla_h v\|_2+
                         C(\log u)^2\|v\|_2^{1/4}\|v\|_{H^1}^{3/4} .
\]
For the last term use local \(L^4\) on products, interpolating to \(H^{3/4}\) on each patch and summing by Hölder. Absorb a small fixed part of the gradient by Young's inequality, at a fixed polylogarithmic cost on \(\|v\|_2\). The same estimate for the inverse multiplier gives the upper form bound. The added potentials are bounded pointwise by a constant for large \(u\). This proves \eqref{eq:P42} with slack before the independent randomization.

\subsection{Density, masks and smoothing}\label{inw:39.5}\label{sub:packet-5}

In standardized coordinates let \(d_0^*=-h\sqrt u\,\mathbf1_{\mathcal H^c} V^0\), \(b_j^*=-h\sqrt u\,\beta_j\), and let \(\mathcal C\) be the Euclidean span of \(b_j^*\), of dimension \(J\). They are nonzero and disjoint since the removed area tends to zero. Include in the starting event all local tests, \eqref{eq:P44}, \(\max |X_x|\le u^2/2\), and
\[
\|\Pi_{\mathcal C+\mathbb R d_0^*} X\|\le C\sqrt{J+1}\log u.
\]
This event has probability at least \(1/2\) by the prior bounds, \(\#\Omega\le C M\), and the second moment of the projection. Condition jointly on it. Let \(U_0\) be independent and uniform in the radius \(\delta_0=e^{-u^{.005}}\) Euclidean ball in \(\mathcal C\). Output the labels unchanged and
\begin{equation}
X_{\rm out}=X+d_0^*+\sum c_j(X)b_j^*+U_0.\label{eq:P50}
\end{equation}
All changes vanish on \(\mathcal H\). The cost of the deterministic translation squared is \(\le C u^{.816}\) by \eqref{eq:P47}, and the adaptive translation squared is bounded by \(C_\ell u m\eta^2=O_\ell(u^{.81})\). Each \(\|b_j^*\|\ge c_\ell\sqrt u\) by its disk, so the last term makes a potential perturbation of supremum \(O_\ell(\delta_0/\sqrt u)\). The same witness thus has \eqref{eq:P42} after reducing \(c\). The maximum coordinate guard also persists.

To check \eqref{eq:P41} first freeze the labels and input perpendicular to \(\mathcal C\). Perpendicular output is a deterministic translation with Gaussian density ratio at most
\(\exp(C\|d_0^*\|^2+C(J+1)\log^2u)\) on the retained event by the projection bound. In the parallel directions integrate the original restricted Gaussian against the ball density. The latter is at most \((C\sqrt J/\delta_0)^J\) in Lebesgue measure by an inscribed cube. Divide by the output Gaussian density on the ball of squared norm bounded by \(C_\ell(J\log^2 u+u^{.816}+u m\eta^2+1)\). Only the one joint normalization costs an extra factor two. This gives \eqref{eq:P41}, absorbing \(J\log^2 u\) into the stated bound. The proof allows arbitrary measurable dependence of the controls on \(X\).

Finally \(X_r=e^{-r}X_{\rm out}+\sqrt{1-e^{-2r}}U\) with independent standard normal \(U\) and \(r=e^{-u^{.4}}\). The density bound is preserved by Gaussian invariance. The relative kinetic form of \(U/(h\sqrt u)\) is polynomially bounded except with probability \(e^{-D'u}\) for any fixed \(D'\). Indeed the squared Hilbert--Schmidt norm in the periodic normalization has expectation \((uR^2)^{-1}(\sum_k(1+\rho(k))^{-1})^2\lesssim R^2 u^{-1}\log^2(2/h)\) by summing the two free multipliers separately and using mode variance \(1/u\). Use the Gaussian vector moment bound with order \(C_{D'}u\). The old field form is bounded by \eqref{eq:P42}. Thus the change has relative form norm at most \(u^C\sqrt r\), proving the last assertion of Section~\ref{sub:packet-1} by slack and the witness norm. This finishes the construction.
\section{An adapted realization of the marked law}\label{inw:40}\label{sec:exposure}
\subsection{Statement and order of sampling}\label{inw:40.1}\label{sub:exposure-1}

In this section alone write \(T=T_{\rm G}\) in the Gaussian clock. Thus
\[
\nfit{
\begin{gathered}
P=u^{.9},\qquad p=\sigma=e^{-P},\qquad T=32P,\qquad i=T/\log u,\\
 r=e^{-u^{.4}},\quad e^{-2s}=(1-e^{-i})/(1-e^{-T}),\quad \Lambda=\log(1/s).
\end{gathered}
}
\]
Then \(\Lambda=i+O(1)\). Write \(P_t\) for the Gaussian semigroup, \(P_t f(X)=\mathbb E f(e^{-t}X+\sqrt{1-e^{-2t}}\,W)\). Let \(q_l(X)\) be the joint density relative to the standard Gaussian tile and independent labels of prior \(\pi\), including the sketches. Use the joint bound \(\|q\|_{L^\infty(d\gamma\,d\pi)}\le e^{o(P)}\) from \eqref{eq:P41}, and impose \eqref{eq:P26}, \eqref{eq:P25}, \eqref{eq:P31} and the central divergence test with slack before selection, on the \(O(u^{41})\) disjoint charts of Section~\ref{sec:experiment}. In the literal case use the polynomial coordinate tests. Section~\ref{sec:packet} gives the law satisfying these requirements and the more restrictive witness condition needed for incidence.

Start with \(P_r q_l\), and restrict to the inner domains of Section~\ref{sec:map} just once, renormalizing \emph{jointly} over the labels. On this input first apply all pin maps and then optionally the central map. The shifts are independent of the input and labels. Write \(F_1,F_c\) for the respective output densities with all labels and shifts integrated out. The charts are disjoint, including a fixed common central square, with the central site separate from the ordinary pins. In the literal case use translations, allowing also a pin on the central site. The central shift \(y\) used for \(F_c\) obeys \(\mathbb E|y|\le \sigma e^{o(P)}\), and all shifts are below a sufficiently small inverse polynomial. In particular the conditioned total closure shift of Section~\ref{sec:experiment} may be used. Its unconditioned expected absolute value with the fixed residual and the limiting ordinary sum follows also from the tail calculation of Section~\ref{sec:incident}. The conditioning there is only in the definition of the density \(F_c\).

The restriction costs at most \(e^{-u^2}\), and both densities are bounded by \(e^{o(P)}\). For each fixed \(D>0\) the flag and the final standardized Gaussian diagonal have joint law within \(e^{-DP}\) in total variation of
\begin{equation}
p F_1\,d\gamma\quad\text{and}\quad (1-pF_c)\,d\gamma\label{eq:P35}
\end{equation}
on presence and absence, respectively, in the following experiment. Starting with a standard normal \(X\), select a flag and \(X'\) by extra coins, with \(X'-X\) supported on the central square and
\begin{equation}
\|X'-X\|_2\le p\sigma e^{o(P)}\label{eq:P36}
\end{equation}
on every input. Finish with \(e^{-s}X'+\sqrt{1-e^{-2s}}W\) with a fresh independent standard normal. Thus on the native path the added diagonal has physical norm \(\le M^{-1/2}e^{-2P+o(P)}\) per tile at time \(i\). This is the first additional input of Section~\ref{sec:route-five}, taking \(D>1024\). The central perturbation and flag are available before the independent increment. This proof uses a geometric sequence of smoothing times for a bounded interpolation norm, independent of the eventual degree of interpolation.

\subsection{Domain on Gaussian circles}\label{inw:40.2}\label{sub:exposure-2}

With \(X\) from the selected prior, the smoothing step is the first rotation in \eqref{eq:P31} by angle \(\arccos(e^{-r})=o(R^2)\). Taking a union over the charts costs \(O(u^{41})e^{-3u^2}\) for loss of the inner domain. The Jacobians on all domains multiply to a factor between \(1/2\) and \(2\) by \eqref{eq:P33} and the choice of shifts after polynomial powers. The same holds for partial central shifts \(\alpha y,\ 0\le\alpha\le1\). This proves the density bound. For the actual accuracy of each boundary response at this smoothed input, impose \eqref{eq:P28} by domination relative to the \emph{joint} Gaussian and sketch prior, jointly with the original form test \eqref{eq:P26}. We also charge failure of \eqref{eq:P26} itself by the same domination, using its bound \(e^{-4u^2}\). Indeed the Gaussian semigroup acts only on the field and preserves the \(L^\infty(d\gamma\,d\pi)\) bound \eqref{eq:P41} on the joint density. Restriction to the inner domains and division by their joint mass cost at most a factor two. Consequently its error probability is at most \(O(u^{41})e^{-au+o(P)}\). It is a separate exception in applications of \eqref{eq:P34}. The restriction of the distribution is independent of this last test and of the shifts.

Here are details of the estimates for a component \(F\) of either density at fixed labels and shifts. Include the inverse joint normalizing constant in \(q_l\) throughout the component formula below. This changes its integrated supremum bound by at most \(1+O(e^{-u^2})\). For two independent standard normals \(X,U\) put
\[
X_\theta=X\cos\theta+U\sin\theta,\qquad U_\theta=U\cos\theta-X\sin\theta.
\]
There is a unique inverse on a set of these pairs where, for \(|\theta|\le R/100\),
\begin{equation}
F(X_\theta)=L_\theta (P_r q_l)(Y_\theta),\qquad
             Y_\theta=X_\theta+\eta_\theta .\label{eq:P37}
\end{equation}
Here \(L\) is the inverse Gaussian Jacobian. The preimages stay in the inner domain, \(L\in[1/2,2]\) on the real interval, and \(L,\eta\) are holomorphic and bounded by 2 on \(|z|\le R/50\), using Euclidean norm on \(\eta\). Call this set \(\mathcal B\). Shrink the displayed radii by fixed factors if needed. The set may be taken measurable by the explicit ball and polynomial tests of Section~\ref{sec:map} and iteration from the output point.

Importantly, for each fixed \(|\theta|\le R/200\) one has
\begin{equation}
\int_{\mathcal B^c}F(X_\theta)\,d\gamma(X)d\gamma(U)
              \ \text{averaged over the components}\ \le e^{-u^2}.\label{eq:P38}
\end{equation}
Indeed under the indicated component weight, \(X_\theta\) is the transformed smoothed input, and \(U_\theta\) is independent standard normal. Invert the maps at that angle and write the prior and the smoothing variable for \(Y_\theta\). Use \eqref{eq:P31} at that prior and these two directions with angle \(z-\theta\). The correction \((X_\theta-Y_\theta)\cos(z-\theta)\) and the inverse iterations stay inside its allowed displacement. The margin in the inner bounds can be taken fixed by starting with tighter constants. Equations \eqref{eq:P32}--\eqref{eq:P33}, Cauchy estimates on smaller balls, and contraction of the inverse then give \eqref{eq:P37} throughout the specified disk. This proves \eqref{eq:P38} using the original conditional direction estimate at the prior. The independent directions may be used before imposing the domain restriction by dropping it and charging its single normalizing factor. For a literal translation, impose the inner coordinate bounds with slack using the original prior bound \(\max|X_j|\le u^2\) and the Gaussian tails for the two rotations on the polynomial list. The inverse Gaussian Jacobian is an exponential of a linear form plus a constant in this case.

\subsection{Interpolation on geometrically separated times}\label{inw:40.3}\label{sub:exposure-3}

To choose the mark early, we need a density whose forward Gaussian
evolution approximates the required density. For earlier uses of
reverse heat flow see~\cite[Proposition~2.1]{EPRSY} and
\cite[Proposition~6.1]{ESYY}. For its use in sampling the contacts
see~\cite[\S~39.1.2]{bulk}. We construct the approximation by
interpolation at geometrically separated positive times and check
positivity for the present law.

Set \(J=\lceil 10(D+1)P/\Lambda\rceil=O_D(\log u)\), \(x_j=2^j,\ 0\le j<J\), and let
\[
c_j=\prod_{m\ne j}\frac{-1-x_m}{x_j-x_m},\qquad
                      Q=\sum_{j=0}^{J-1} c_j P_{s x_j}.
\]
Then \(\sum c_j=1\) and \(\sum c_j(1+x_j)^l=0\) for \(1\le l<J\). Moreover \(\sum |c_j|\le C\) for an absolute constant. For \(m>j\) the product is bounded using \(\prod_{k\ge1}(1-2^{-k})>0\) and \(\prod_{k\ge0}(1+2^{-k})<\infty\). For \(m<j\) factor out \(\prod_{m<j}2^{m-j}=2^{-j(j+1)/2}\) and use the same two convergent products. The largest time used is at most \(e^{-\Lambda+O_D(\log u)}\).

I claim that for each family, averaged over its component parameters,
\begin{equation}
\|P_s QF-F\|_1+\|(QF)_-\|_1\le e^{-2(D+1)P}.\label{eq:P39}
\end{equation}
To prove accuracy represent \(P_tF\) by the conditional mean at angles \(\pm\theta(t)\) on the \emph{same pair}, with \(\theta(t)=\arccos(e^{-t})\). Outside \(\mathcal B\) use \eqref{eq:P38} on all terms including time zero. On \(\mathcal B\) use the Taylor polynomial of \eqref{eq:P37} at zero through order \(2J-1\). The \(j\)-th derivative for \(0\le j\le2J\), integrated in absolute value over this set and over the parameters, costs at most
\begin{equation}
e^{o(P)}\exp\{Cj(\log u+\log(j+2)+u^{.4})\}\label{eq:P40}
\end{equation}
uniformly on the small real intervals used. Indeed for \(f=P_r q_l\), the \(L^2\) norm on independent Gaussian pairs of the \(b\)-th angle derivative of the \(a\)-th spatial derivative tensor of \(f\) on a rotation is at most
\((C(a+b+1)/r)^{a/2+b}\|q_l\|_2\). In Hermite degree \(k\) use the factor \(e^{-rk}\), the spatial factor \(k^{a/2}\), and the angle factor \(k^b\) by the Fourier bound for a trigonometric polynomial and rotation invariance. Orthogonality in joint Hermite degree after the \(a\) derivatives permits the supremum in \(k\). In \eqref{eq:P37} expand around \(\theta\) using
\[
Y_{\theta+t}=Y_\theta\cos t+U_\theta\sin t+\eta_{\theta+t}-\eta_\theta\cos t .
\]
The last two terms together vanish at zero and have Taylor coefficients of degree \(j\ge1\) bounded by \(u^{Cj}\) by holomorphy. At fixed \(\theta\) the law of \((Y_\theta,U_\theta)\) restricted to these pairs is dominated by twice independent Gaussian measure, by the inverse change of variables. The Taylor formula first in the displacement and then along the rotation, with the derivatives of \(L\), costs at most \((C(j+1))^{Cj}\) products and factorials. This proves \eqref{eq:P40} by Cauchy--Schwarz and the integrated prior bound.

The average over opposite angles deletes odd powers. The even powers \(\theta(t)^{2l}\) are analytic at zero on a fixed disk by inversion of the cosine series in the squared argument, with supremum \(C^l\) on a smaller disk. Interpolation deletes all terms below degree \(J\) in \(t\) except the constant at zero. The remaining Taylor error, including the angular remainder, has log at most
\[
-J\Lambda+O_D(J^2+J\log u+J u^{.4})+o(P).
\]
We used the largest time, \(\theta^2\lesssim t\), \eqref{eq:P40}, and the bounded interpolation norm. This is below \(-3(D+1)P\).

For positivity take a nonzero component, normalize \(q_l\) by its supremum and write \(f=P_r q_l\) for this normalized function. Put \(b_0=e^{-10(D+1)P}\). For any unit direction the logarithmic derivative of \(f\) is \(e^{-r}/\sqrt{1-e^{-2r}}\) times a conditional mean of a normal under a density \(\le1/f\). The exponential moment and optimization bound this mean by \(\sqrt{2\log(1/f)}\). Hence
\[
\|\nabla\log(f+b_0)\|\le C\sqrt{\log(2/b_0)/r}.
\]
Differentiate \(\log((f(Y_\theta)+b_0)L_\theta)\). The derivative of \(\eta_\theta,L_\theta\) costs a polynomial and \(U_\theta\) is paired with the gradient at \(Y_\theta\). Using the same pair domination, the \(L^{\lceil u^2\rceil}\) norm of this derivative restricted to \(\mathcal B\) is bounded by \(u^C r^{-1/2}\). Integrate over \(|\theta|\le C\sqrt{2^J s}\). By Minkowski and Markov, except for pair mass \(e^{-u^2}\), the oscillation is at most \(e^{-\Lambda/4}\), since \(J=O_D(\log u)\) and \(u^{.4}\ll\Lambda\). Thus the signed interpolation of the positive samples with \(b_0\) added stays nonnegative, since \(\sum c_j=1,\ \sum|c_j|\le C\). Removing the added floor costs \(O(b_0)\). On the oscillation exception use the normalized supremum, and on \(\mathcal B^c\) use \eqref{eq:P38} separately at every node after restoring the original factors. Jensen on the negative part upon integrating \(U\) and the prior bound prove \eqref{eq:P39}.

\subsection{Total density and support of the displacement}\label{inw:40.4}\label{sub:exposure-4}

Interpolate the additional central change by its real parameter \(\alpha y\), \(0\le\alpha\le1\), with all pin variables already applied. By \eqref{eq:P32} the speed is at most \(u^C|y|\) and supported on the central square. Testing a smooth function against the moved law, differentiating and integrating the speed times its density gives a vector field \(J_0\) on this square with
\[
F_1-F_c=\operatorname{div}_\gamma J_0,\qquad
       \|J_0\|_\infty\le\sigma e^{o(P)} .
\]
The norm is the essential supremum of pointwise Euclidean length. This weak identity uses only the Jacobian bounds and the first absolute moment of \(y\). In particular a sharp restriction on the starting field never has to be differentiated. The total early density and current can be taken as
\[
W_0=1+pQ(F_1-F_c),\qquad
      J_1=p\sum c_j e^{-s x_j}P_{s x_j}J_0 .
\]
Then \(W_0-1=\operatorname{div}_\gamma J_1\) by self-adjointness and the gradient commutation for the Gaussian semigroup. The interpolation norm implies \(1/2\le W_0\le3/2\), \(\|J_1\|_\infty\le p\sigma e^{o(P)}\). The flow from \(\alpha=0\) to 1 with velocity \(-J_1/(1+\alpha(W_0-1))\) transports the Gaussian to \(W_0d\gamma\) by the continuity equation or by differentiating its Jacobian. In each finite dimension the smoothed fields have bounded derivatives. This proves \eqref{eq:P36} everywhere.

Select the flag at the transported point with probability \(p(QF_1)_+/W_0\), using \(Q\) on the integrated \(F_1\). This lies between zero and one by the same supremum bounds. After the fresh independent increment the subdensities are \(pP_s(QF_1)_+\) and \(P_s W_0-pP_s(QF_1)_+\), by reversibility. Their total variation distance to \eqref{eq:P35} is bounded by \eqref{eq:P39} and \(L^1\) contraction. All operations use only variables of a single tile. The same \(F_1,F_c\) are therefore available for the product reference experiment, with exactly the independent raw clock and shift draws of Section~\ref{sec:experiment} after exposure.
\section{An incident wave at a marked point}\label{inw:41}\label{sec:incident}
Use \eqref{eq:P35} with all its auxiliary variables. We prove \eqref{eq:P51} by integrating over the unconditioned pin variables of a present tile. Restricting the incident amplitude to fields on which an inverse bound holds with high probability could lose the desired relative estimate. We first work on whole cubes and account separately for the exceptional mass. The point comparison \eqref{eq:P34} is made at the smoothed input.

Use \(H-E\) in physical counting coordinates, \(b=e_o\) at the center of one present tile. Take a reciprocal passive exterior fixed outside its core, with a fixed exterior column \(k\). Write \(G\) for the full symmetric inverse including the remaining negative imaginary central term \(-ia bb^\top,\ 0<a\le\sigma\), and
\[
t=2i\sqrt a\, b^\top Gk .
\]
Assume a passive input with \(|t|\le1\) also on the pin fibers. For example \(kk^*+a bb^\top\preceq-\Im G^{-1}\) suffices by \(|k^*Gk|^2+a|b^\top Gk|^2\le\Im(k^*Gk)\). The proof uses \(kk^*\preceq-\Im G^{-1}\) for the stability estimate. It applies to ports outside the core both in Section~\ref{sec:clock} and in Section~\ref{sec:gaussian}. Exterior Schur inverses can first be taken with positive regularization. The finite-volume physical minors at fixed stages exist almost surely by absolute continuity and the full diagonal monomial.

At fixed status, leave all old central shifts unconditioned. Let \(G_{oo}=b^\top G b\) and \(\mu_o\) be the conditional mean of \(z/(1-wz)\) for removal of one ordinary piece, with \(z=(y+i b_1)/(y-i b_1)\), \(w=1+2i b_1 G_{oo}\), \(b_1\) the strength of that piece. Use zero if no ordinary piece survives or if decoupled. For fixed \(\xi>0\), and any fixed \(D\), the following holds for sufficiently large \(u\) after the choices below,
\begin{equation}
\fit{
\mathbb E_{\rm loc}
 \left[(|\mu_o|+|i+\xi A_*G_{oo}|^{-2}
              +\mathbf1_{\{A_*|G_{oo}|\le u^{604}\}})|t|^2\right]
            \le u^{-600}\mathbb E_{\rm loc}|t|^2+N_{\rm ref}^{-D}.
}\label{eq:P51}
\end{equation}
Here \(N_{\rm ref}\) is the reference side in Section~\ref{sec:experiment}, \(\log N_{\rm ref}=O(u)\). Condition on presence and the surviving subset. Average the entire local joint law, including \emph{integration over the old shifts} at this fixed status. Events fixed under this integration may multiply both sides. This is uniform over the copy count and includes the residual-only status.

\subsection{Real shift laws and the final comparison law}\label{inw:41.1}\label{sub:incident-1}

For \(0<b_1\le\sigma\), use the normalized cutoff Cauchy density proportional to \(\chi(y/A_*) b_1/(\pi(y^2+b_1^2))\) of Section~\ref{sec:experiment}, with the fixed even Lipschitz cutoff equal to one on the half interval and zero off \([-1,1]\). Take \(A_*=u^{-C_0}\), with \(C_0\) sufficiently large after the chart powers. The normalizer is \(1+O(b_1/A_*)\). For any independent partial sum \(d_{\rm old}\) of total scale
at most \(\sigma\), the truncation at \(x\) in the proof of
\cite[(38.26)]{bulk} applies since every \(b_1/A_*\le\sigma/A_*=o(1)\).
It gives
\begin{equation}
\fit{
\Pr(|d_{\rm old}|>x)\le C\min(1,\sigma/x),\qquad
 \mathbb E d_{\rm old}^2\le C\sigma A_*,\qquad
 \mathbb E|d_{\rm old}|\le C\sigma(1+\log(A_*/\sigma)).
}\label{eq:P52}
\end{equation}
The last bound follows by integrating the first, using the variance beyond \(A_*\). Moreover at \(t=1/A_*\), the real exponential moment is at most \(\exp(C\sigma/A_*)\) by the bounded symmetric increments. Thus restriction of the total to \(|d|\le u^3 A_*\) loses at most \(2e^{-u^3+o(1)}\).

For the fixed residual fraction \(\tau>0\) of Section~\ref{sec:experiment} take \(m\) ordinary independent shifts with \(b_1=\sigma(1-\tau)/m\). The characteristic function of their sum converges, since \(m\) times one minus the single characteristic function at \(t\) converges by domination to
\[
\frac{\sigma(1-\tau)}{\pi}\int (1-\cos(ty))\chi(y/A_*)\,\frac{dy}{y^2}.
\]
Uniform second moments give tightness and uniqueness follows from the limiting characteristic function. Convolution with the independent residual of scale \(\sigma\tau>0\), held fixed in this limit, gives total variation convergence. For instance the mollified densities converge pointwise by bounded continuity of this fixed density, so integrate their minimum with the limit by domination. The restricted total laws converge after normalization by the preceding bound. Use this limiting restricted law \emph{only} in \(F_c\). Its first moment meets Section~\ref{sub:exposure-1} by \eqref{eq:P52}. In particular no conditioning of old shifts or future draws enters \eqref{eq:P51}. The central chart radius can fit \(u^3 A_*\), with the pin exponent \(W\) chosen after \(C_0\).

\subsection{From the compact witness to a column relation}\label{inw:41.2}\label{sub:incident-2}

Use the smoothed and jointly restricted base of Section~\ref{sec:exposure} before the uniforms. By \eqref{eq:P42} with the independent rotation, outside mass \(e^{-D'u}\) for each fixed \(D'\), the scaled form bounds there hold with residual \(\epsilon_0=e^{-c u^{.005}}\) in \(H^{-1}(D_0)\) for the same compact witness. The domain restriction changes these costs by a factor \(1+O(e^{-u^2})\), absorbed by increasing the original power. No witness is conditioned on for the later inverse bound.

In the fine case make the box cuts at the boundary of \(D_0\) and at the core boundary. Use centered pins in the middle half of each comparable box of side \(\rho=u^{-20}\), leaving out the central box. For functions vanishing at all pins of \(D_0\), join the center box to a neighbor and use
\[
\|f\|_2\le C\rho\sqrt u\|\nabla_h f\|_2 .
\]
Indeed reflect each rectangle evenly onto its double and test the mean-zero part at a site by the sum of reciprocal nonzero Laplacian eigenvalues divided by area, \(O(1+\log(\rho/h))=O(u)\). This bounds the mean by using the pin, and integration and summation give the result. The inhomogeneous Fourier sum on the whole periodic square gives \(\|f\|_\infty\le C\sqrt u\|f\|_{H^1}\). On the pinned zero space with zero extension at the boundary the form \(\mathcal A\) of \eqref{eq:P42} is coercive since \(u^6\rho^2u=o(1)\). Solve there for \(\chi_0\) with \(\langle v,\mathcal A\chi_0\rangle=\langle v,\mathcal A\psi\rangle\) on that space. Its \(H^1\) norm is \(O(\epsilon_0)\).

Take a real weight \(\varphi\) zero on the support of \(\psi\) and neighbors, rising to \(c_0/(\rho\sqrt u)\) on the inner boundary, with Lipschitz constant \(O(c_0/(\rho\sqrt u))\). Testing by \(e^{2\varphi}\chi_0\) leaves the right side unchanged. The difference from the energy of \(e^\varphi\chi_0\) costs at most \(C c_0^2(\rho^2 u)^{-1}\|e^\varphi\chi_0\|_2^2\), by cancellation of diagonal terms and \(\cosh t-1=O(t^2)\) on each bond. Absorb with the pinned inequality by small \(c_0\). Thus \(\|e^\varphi\chi_0\|_{H^1}\lesssim\epsilon_0\). Normalize \(\psi-\chi_0\) at the center to get \(w_0\) of value one, with polynomial supremum and \(H^1\) bounds. For \(J\) the matrix of all core pin vectors, in physical coordinates before any real updates this gives
\begin{equation}
\fit{
(H-E) w_0=J c+e,\qquad
             \|c\|_1\le u^{C'}\epsilon_0,\qquad
             \|e\|_{\ell^2}\le C h^{-1} e^{-c_0 u^{19.5}}\epsilon_0 .
}\label{eq:P53}
\end{equation}
The support of \(e\) is on neighboring rows outside \(D_0\) within the core. Test the interior equation on each pin vector, of bounded scaled \(H^1\) norm, with the \(h^2\) from the physical operator precisely the pairing measure. Coefficients outside \(D_0\) are zero. The sign of the right side incorporates the switch to \(H-E\). In the literal case \(h^{-1}\le u^C\) use every core site including \(o\) as a pin and \(w_0=\psi\), so \(e=0\) by the support margin. The same estimate on \(c\) holds by polynomial site count.

First analyze ideal literal pin shifts of amplitude \(\delta=u^{-W}\) times independent uniforms \(\theta_j\) on \([-1,1]\), and \(|d_{\rm old}|\le\delta\). For the ideal inverse \(G\) including those shifts and the old central real shift and absorption, put
\[
\nfit{
Y=\delta J^\top GJ,\quad U=\delta J^\top Gb,\quad g=\delta G_{oo},
 \quad R=c/\delta+[\theta]J^\top w_0,\quad z_0=(d_{\rm old}-ia)/\delta.
}
\]
Multiplying \eqref{eq:P53} by \(G\) gives
\begin{equation}
YR+z_0 U=J^\top w_0-J^\top Ge,\qquad
                   U^\top R+z_0g=1-b^\top Ge.\label{eq:P54}
\end{equation}
The ideal compression to the core has norm at most \(e^{D_1u}\) except with probability \(e^{-D'u}\) for \(D_1\) large, \emph{averaged over the base}, uniformly in fixed shifts. Dominate this base by \(e^{o(P)}\) times the joint Gaussian prior by \eqref{eq:P41} and smoothing. Leave the mean Gaussian on the core to the end. Its physical standard deviation is \(1/\sqrt{M\#\Omega}\ge e^{-C u}\). For the resulting dissipative Schur pencil \(F+xI\) of dimension \(\#\Omega\), \(R_v=(F+xI-ivI)^{-1}\) satisfies \(v\|R_v\|^2\le\operatorname{Tr}\Im R_v\), of right side integral \(\pi\#\Omega\) in \(x\) by eigenvalue summation. Least singular value at most \(v\) forces \(\|R_v\|\ge1/(2v)\). Choose \(v=e^{-D_1u}\). Thus outside an averaged error of the indicated accuracy, on \(|g|\le q_0=o(1)\),
\begin{equation}
\|R\|_1,\ |z_0|,\ \|YR+z_0 U\|_\infty\le H_1,\qquad |R^\top U|\ge1/2,\label{eq:P55}
\end{equation}
for \(H_1\ge2\) polynomial chosen \emph{before} \(W\), since \(\epsilon_0\) beats every fixed inverse power. This argument allows arbitrarily small positive remaining \(a\).

\subsection{The incident measure on the entire pin cube}\label{inw:41.3}\label{sub:incident-3}

Here \(n\) is the number of pins, \(B_1\ge4,\ 0<\eta_1<1/2\), and \(K_1=(C_0' nB_1/\eta_1)^4\) with sufficiently large absolute \(C_0'\). Conditional on the other data the law of the uniforms is the entire cube. With \(D_{\rm bad}\) denoting the failures of \eqref{eq:P55} there,
\begin{equation}
\fit{
\mathbb E_\theta |t|^2\mathbf1_{\{|g|\le q_0\}}
     \le \eta_1\mathbb E_\theta|t|^2+e^{-B_1}+\Pr_\theta(D_{\rm bad}),
     \qquad q_0\le(nB_1H_1/\eta_1)^{-C}.
}\label{eq:P56}
\end{equation}
The issue is that the unconditional bad set for small \(g\) could support most of the intensity. Use the unnormalized measure \(\nu=|t|^2 d\theta/2^n\). Ignore an identically zero transmission, and otherwise omit null sets of the rational functions. Write
\[
L_i=1+|Y_{ii}|,\qquad r=J^\top Gk/(b^\top Gk),\qquad M_0=Y-U r^\top .
\]

First, outside relative \(\nu\)-mass \(O(n^2/K_1)\), all \(|Y_{ij}|^2\le K_1 L_iL_j\), and \(|g|\le q_0\) implies \(|U_i|^2\le K_1 q_0 L_i\). Indeed a variation \(v\) in coordinate \(i\) divides its \(Y\) row by \(D_i=1+vY_{ii}\), and subtracts \(vY_{ij}^2/D_i\) from \(Y_{jj}\) and \(vU_i^2/D_i\) from \(g\). Two offending points on that line are separated by at most \(C/(K_1L_i)\). For the \(g\) pair use \(K_1|v|L_i\le 2|D_i|\). For the off-diagonal pair use
\[
K_1|v|\le |D_i|/L_i+1/(L_i'|D_i|),\quad
              L_i'|D_i|=|D_i|+|Y_{ii}|\ge L_i/4
\]
by \(|v|\le2\). On an adjacent one-sided interval of length \(1/(4L_i)\) inside the cube, \(t'\) is affine in \(v\) divided by \(D_i\), whose modulus is between fixed constants there and on the exceptional interval. After rescaling, the squared supremum on the small interval is bounded by \(C L_i\) times the integral of the squared modulus on the larger one, by the two-dimensional affine norm bound. This proves the relative assertion.

For \(I\) of size \(m\ge1\) let \(L^*\) be the maximum modulus of the principal minors inside \(Y_{II}\), including one, and \(\Phi_I=\mathbb E_I |t|^2\) conditional off \(I\). With \(s_0=1-1/B_1\),
\begin{equation}
\mathbb E_I(L^*)^{s_0}\le (C B_1)^m,\qquad
 \Phi_I\ge C^{-m}|t|^2\,|\det (M_0)_{II}|^2/(L^*)^2 .\label{eq:P57}
\end{equation}
For a subminor its changed value equals zero if identically singular, and otherwise is the reciprocal determinant of its old inverse compression plus the varying diagonal. Integrate one coordinate at a time. The coefficient is the remaining principal determinant, nonzero almost everywhere by its full diagonal monomial, and the affine reciprocal costs \(C/(1-s_0)\) times the reciprocal coefficient to power \(s_0\). Sum the subminors. For the second inequality the determinant lemma gives
\(t'/t=\det(I+[v](M_0)_{II})/\det(I+[v]Y_{II})\)
using transposition and symmetry. The denominator is at most \(3^m L^*\). Test the multiaffine numerator against the product of the centered linear orthonormal polynomials in the new coordinates. This gives the second bound by its top coefficient.

Except for relative mass \(\le\sum_m\binom nm(CB_1/K_1)^m\), simultaneously \(|t|^2\ge\Phi_I(L^*)^{s_0} K_1^{-m}\), by integrating the offending mass with \eqref{eq:P57}. Also \(L^*\le K_1^{m B_1}\) simultaneously except on absolute mass \(\le e^{-B_1}\) by \eqref{eq:P57}, Markov and \(|t|\le1\). Combining these inequalities and the entry bounds gives
\begin{equation}
|\det (M_0)_{II}|\le(C K_1)^m\sqrt{L^*}
          \le P_1^m\prod_{i\in I}\sqrt{L_i},\qquad P_1=C K_1^2(n+1)\label{eq:P58}
\end{equation}
by expansion of the minors of \(Y\). The relative errors above sum to at most \(\eta_1\).

Assume \eqref{eq:P55} on small \(|g|\) off these exceptions. On \(S=\{i:L_i>(4P_1+4)^2\}\) one has \(|\sum_{S}R_i U_i|\ge1/4\) by the bound off \(S\) for small enough \(q_0\). The diagonal case of \eqref{eq:P58} gives \(|r_i|\ge\sqrt{L_i}/(2\sqrt{K_1q_0})\) on \(S\). The matrix \(A=(M_0)_{SS}[L^{-1/2}]\) has a column of supremum \(\le Cn^2 P_1\). Indeed otherwise for independent unit phases \(x_i\), the probability that any coordinate of \(A^\top x\) has modulus at most \(4nP_1\) is less than one by conditioning on a maximal term per column and using the circle arc bound. For a successful \(x\) set \(d_i=-x_i/(A^\top x)_i\). Then \(I+[d] A^\top\) is singular although its determinant differs from one by at most \((1+1/(4n))^n-1<1\) by \eqref{eq:P58}. On the resulting small column \(i\), use \eqref{eq:P55}, symmetry and the bounds off \(S\) to get
\[
\nfit{
|r_i|/4\le |(YR)_i|+\sum_{j\notin S}|R_jY_{ji}|+\sum_{j\in S}|R_j(M_0)_{ji}|
 \le H_1(1+\sqrt{K_1q_0 L_i}+(4P_1+4)\sqrt{K_1 L_i}+Cn^2P_1\sqrt{L_i}).
}
\]
This contradicts the lower bound on \(|r_i|\) for the stated absolute power. This proves \eqref{eq:P56}, without making any restriction of the jitter cube before the integrations.

\subsection{Old shifts, map accuracy and angular defect}\label{inw:41.4}\label{sub:incident-4}

Take \(Q_*=u^{604}/A_*,\ \eta_1=u^{-604}\), \(B_1\) a sufficiently large fixed multiple of \(u\). Use \(q_0=2\delta Q_*\) in \eqref{eq:P56}, choosing \(W\) last. Integrate over other variables for \(|d_{\rm old}|\le\delta\). For larger displacements on the small-response event compare to an independent \(d_1\) with \(|d_1|\le\delta\). By the rank-one identity,
\[
|t(d_{\rm old})|\le(1+2Q_*(|d_{\rm old}|+\delta))|t(d_1)|.
\]
The comparison event has probability at least \(1/2\). By \eqref{eq:P52} the large-displacement contribution is at most \(C(\sigma/\delta+\sigma A_* Q_*^2)\mathbb E |t|^2=o(\eta_1)\mathbb E|t|^2\). The term is relative even for a very weak transmission.

For the actual law eliminate all pin squares, retaining \(o\) and the exterior source. The difference \(\Delta\) in the Schur matrix has norm at most \(n e^{-a_0u}\) by \eqref{eq:P34} with the sign reversed, supported on retained sites of the core. The exceptional probability is controlled by Section~\ref{sub:exposure-2} at the smoothed input, with \(a=100(a_0+100)\) there denoting the chart accuracy parameter, separate from the absorption strength. For this comparison use the ideal compression cap \(L_1=e^{D_1u}\) for \emph{all} fixed shifts as established after \eqref{eq:P54}. Then \(\|\mathbf1_\Omega Gk\|\le L_1^{1/2}\) by the passive identity \(Gkk^*G^*\preceq\Im G\). For \(L_1\|\Delta\|<1/2\), the changed diagonal differs by at most \(2 L_1^2\|\Delta\|\), and the transmission by at most \(4\sqrt a L_1^{3/2}\|\Delta\|\). Choose \(D'\), \(B_1/u\) larger than the required reference power in \(u\)-units, then \(D_1\), then \(a_0\) larger than \(2D_1\) plus that power with room. This gives the same small-response estimate for the actual \(|G_{oo}|\le Q_*\), replacing all transmissions by actual ones. The literal case needs no comparison. The inverse powers for the domains, \(A_*\) and \(\delta\) can be taken after the exponential targets in that order.

Finally \(|\mu_o|\le C\min(1,(A_*|G_{oo}|)^{-1})\) in the range relevant to \eqref{eq:P51}. For \(|w|<1\) we use the deleted-arc estimate
of~\cite[Lemma~3.4]{OpenAI} in the form proved in
\cite[proof of (38.25)]{bulk} with \(b=b_1,\ s=w\). The scaled cutoff is
fixed and Lipschitz, and \(|1-w|=2b_1|G_{oo}|\), uniformly in
the number of copies. The \(|w|=1\) case has zero transmission to the exterior by the passive identity for a decoupled copy. Since \(\Im G_{oo}\ge0\), the other continuous defect is bounded by \(C_\xi\min(1,(A_*|G_{oo}|)^{-2})\). On \(|G_{oo}|>Q_*\) the defects cost \(O_\xi(u^{-604})\), and on the complement apply the small-response bound. This proves \eqref{eq:P51} for the actual law. No terminal comparison shift has been installed at this stage.
\section{Averaging all remaining pins}\label{inw:42}\label{sec:fractional}
The remaining task for the initial distribution is a spatial estimate. We compare the current in two experiments on the same annular region. An inverse cutoff at one stage of the comparison must permit a pole very close to the pin cube. To do this we add a small imaginary part to every remaining coordinate of a cofactor, keeping the determinant of the shifted operator in the numerator. The resulting scalar inequality can be iterated over a polynomial number of pins.

\subsection{A weighted scalar bound}\label{inw:42.1}\label{sub:fractional-1}

Write \(n\le u^{C_n}\), \(w=u^{-W}\) for fixed powers and let \(t_j\) be independent uniforms on intervals containing \([-w/2,w/2]\) and contained in \([-2w,2w]\). Put
\[
\varepsilon_1=u^{-.13},\quad s=1-\varepsilon_1,\quad
   b_*=w e^{-u^{.16}},\qquad r_*=e^{-u^{.16}/2}.
\]
If \(D,Q\) are complex multiaffine polynomials in at most \(n\) such variables and \(Q\) is nonzero, then
\begin{equation}
\mathbb E\left|\frac{D(t)}{Q(t)}\right|^s
     \le (1+o(1))\mathbb E\left|\frac{D(t)}{Q(t-i b_*\mathbf1)}\right|^s .\label{eq:P59}
\end{equation}
No stability or root separation is assumed. For a single variable rescale by \(w\), keeping \(D\) fixed as an affine function of the new real variable. For a nonconstant \(Q\) cancel its leading coefficient and denote its root by \(z\). Off \(|t-z|<r_*\) in rescaled units, the integrand on the left is bounded by \((1+r_*)^s\) times the one on the right. If the small neighborhood meets the interval, the right integral is bounded below by a fixed multiple of \(\sup|D|^s\) on this interval, because \(|t-i r_*^2-z|\le6\) there and the affine norm comparison is uniform for \(1/2\le s\le1\). The remaining left integral is at most \(C\sup|D|^s r_*^{1-s}/(1-s)\) by integrating the distance to \(\Re z\). A constant \(Q\) needs no estimate. Thus each multiplicative cost is at most \(1+C(r_*+u^{.13}e^{-u^{.03}/2})\), even for arbitrary fixed coefficients in the other coordinates. A nonzero polynomial has null set of zero Lebesgue measure, also on each of the partially shifted cubes. Iterating by Fubini gives \eqref{eq:P59}.

We will also use the following elementary estimates for \(l\) of the coordinates, any nonzero multiaffine \(Q\) and complex \(z\) of bounded coordinates with \(Q(z)\ne0\),
\begin{equation}
\mathbb E |Q|^{-s}\le (C/(w(1-s)))^l|Q(z)|^{-s},\qquad
                  \mathbb E\log |Q|\ge\log|Q(z)|-C l\log u .\label{eq:P60}
\end{equation}
After rescaling, an affine function normalized to largest coefficient one has sublevel probability \(\le Cx\) at level \(x\). This follows by considering the case of a small slope separately. Its value at the prescribed complex point is at most \(C/w\) after that normalization. Integrate the sublevel bound and iterate one coordinate at a time. The same estimates apply to a partial cube, with every other variable frozen. No independence of roots from the frozen data is needed.

\subsection{Application to the compression}\label{inw:42.2}\label{sub:fractional-2}

Use the scaled real equation and the reading columns of Section~\ref{sec:readings}. Each real pin adds a rank-one matrix whose column is the corresponding real reading vector. Fix a positive height \(\epsilon=e^{-C_*u}\) and a reciprocal passive exterior. Let \(L=\sqrt u\) in scaled coordinates and \(J\) be the matrix of ordinary reading columns on the square ring with radii \(20L\) through \(R\), \(60L\le R\le70L\). Freeze the data outside these pin intervals. By the reconstruction following \eqref{eq:P68}, we need only distinct pairs \(i,j\) between radii \(40L\) and \(56L\) of separation at most \(C\rho u^2\) with \(\rho=u^{-20}\) in the fine case, and adjacent pairs in the literal case.

Replace the two real coefficients by \(-iw\), leaving the remaining \(t\)'s real, and denote the inverse by \(G_p\). Put \(Y=J^\top G_p J,\ I=J\setminus\{i,j\}\) in index notation. For arbitrary fixed \(C_1\),
\begin{equation}
\mathbb E_{I}\min\left(e^{C_1u},\frac{1+\|Y\|}{|Y_{ij}|}\right)
                                  \le e^{o(P)} .\label{eq:P61}
\end{equation}
The geometric input is the nonzero entry test \eqref{eq:P69} or its adjacent-site version in Section~\ref{sub:readings-5}. The estimate does not require an a priori bound on the real compression.

Indeed, let \(D_0(t)\) be the determinant of the pencil, \(Q_0(t)=D_0(t)Y_{ij}(t)\), \(D_-(t)=D_0(t-i b_*\mathbf1)\). These are multiaffine by rank-one changes, also for the bordered determinant giving \(Q_0\). The imaginary part identity gives \(\|Y_{\{i,j\},\{i,j\}}\|\le1/w\) and \(\|Y_{\{i,j\},I}\|^2\le\|Y_{II}\|/w\). By symmetry and the determinant lemma
\[
\nfit{
\begin{aligned}
 |D_-/D_0|&=|\det(I_{\rm id}-i b_*Y_{II})|
               \ge\max(1,b_*\|Y_{II}\|-1),\\
 \frac{1+\|Y\|}{|Y_{ij}|}&\le C b_*^{-1}|D_-/Q_0| .
 \end{aligned}
}
\]
Here \(I_{\rm id}\) is the identity, and every singular value in its displayed perturbation is at least one by passivity. The elementary inequality \(\min(H,x)\le H^{1-s}x^s\) and \eqref{eq:P59} now give the bound
\begin{equation}
e^{C_1 u^{.87}}(C/b_*)^s(1+o(1))\,
                      \mathbb E_I |Y_{ij}(t-i b_*\mathbf1)|^{-s}.\label{eq:P62}
\end{equation}
One can establish \(Q_0\not\equiv0\) by the complex test used next, before applying \eqref{eq:P59}.

At this displaced input every component of the full compression is controlled in operator norm by \(1/b_*\) by the imaginary part identity. Take the sparse set from Section~\ref{sec:readings} for the upper test, of \(l\le C u^{.40}\) other variables. Freeze the complement. Normalize the displaced determinant by its value at any real base of those \(l\) coordinates, with the displacement retained. Its modulus is bounded above by \((1+Cw/b_*)^l\) on that real cube. At the same base but with additional \(-i\) at the sparse pins (a larger fixed \(-iK_0\) in the adjacent-site test), the determinant modulus is at least one. All the damped entries are still bounded by \(1/b_*\). The entry test gives modulus at least a fixed positive constant for the inverse entry and hence for its normalized cofactor at this complex evaluation. Apply \eqref{eq:P60} to the latter on the \(l\) real coordinates. The expectation in \eqref{eq:P62} is bounded by
\[
\exp\{C l(u^{.16}+\log u)\} .
\]
This proves \eqref{eq:P61}, since \(.87<.9\) and \(.40+.16<.9\). No conditional estimates on selected subcubes or union over auxiliary sets are used. In particular the small displacement in \eqref{eq:P59} is never applied to an incident amplitude.

\subsection{Two phases and the signed pair}\label{inw:42.3}\label{sub:fractional-3}

We use the two-phase integral of
\cite[\S~39.3.1, (39.8)--(39.10)]{bulk}.
For a complex symmetric \(2\times2\) matrix \(S\) with
\(I-S^*S\succeq\vartheta I,\ 0<\vartheta<1/2\), put \(b=S_{12}\).
If \(Z\) is diagonal with independent uniform phases and
\(v=(I-Z)(I-SZ)^{-1}u_0\), the bound is
\begin{equation}
 \mathbb E|\Im(\overline v_1 v_2)|
 \le C\|u_0\|^2\min\{\vartheta^{-2},(1+\log(1/\vartheta))^2/|b|\}.
 \label{eq:P63}
\end{equation}

For the actual current let \(k\) be the exterior source, \(G(t)\) the inverse with all real pins, \(v_l=e_l^\top G(t)k\), \(J_2=(e_i,e_j)\) the two real reading columns. At both pins the interval laws are bounded by a constant times independent Cauchy laws of scale \(w\). The rank-two update gives the vector of these two readings in \eqref{eq:P63} with
\[
u_0=J_2^\top G_p k,\quad S=I+2iwJ_2^\top G_p J_2,\quad z_l=(t_l+iw)/(t_l-iw).
\]
The two phases are Haar for those Cauchy laws. The defect is at least \(4w\epsilon J_2^\top G_p^*G_p J_2\succeq e^{-Cu}I\). For the last bound lift a unit coefficient vector to a compact test with those two readings, and pair with the forced equation. The pencil adjoint applied to the test has second norm at most \(e^{Cu}\) by the local form bound, \(\|\nabla_h\|\le C/h\), and the support away from the exterior.

Let \(a_1=wn^{-8}\) with \(n\) a growing polynomial upper bound on all local pin counts. Denote by \(G_{\rm d}\) the inverse with all \(J\) variables set to \(-i a_1\) and let \(y=J^\top G_{\rm d} k\). The inverse identity gives \(u_0=y_{\{i,j\}}-Y_{\{i,j\},J}[\delta t] y\) for changes of size \(O(w)\). Since \(wY_{\{i,j\},J}^*Y_{\{i,j\},J}\preceq\Im Y\), \(\|u_0\|^2\le C(1+w\|Y\|)\|y\|^2\). The fixed height gives \(\|Y\|\le e^{Cu}\). Applying \eqref{eq:P63} with \(b=2iwY_{ij}\), then \eqref{eq:P61}, proves
\begin{equation}
\mathbb E_{t_J}|\Im(\bar v_i v_j)|
                          \le e^{o(P)}\|y\|^2 .\label{eq:P64}
\end{equation}
Here the temporary common damping \(a_1\) is polynomial. The much smaller \(b_*\) is an integration parameter only. The proof is uniform in all fixed data satisfying the local geometric assumptions and the stated height bound.
\section{Estimates for the response across a square}\label{inw:43}\label{sec:readings}
We use only time zero. The variable \(h=\sqrt{u/M}\) and all scaled norms are as in Section~\ref{sec:packet}. A physical column at \(x\) is now represented by \(b_x=h^{-2}\mathbf1_{\{x\}}\) for the pairing with measure \(h^2\), so \(b_x^\top v=v(x)\). Transposes denote the bilinear pairing with this measure for spatial variables, counting measure for the reading indices. Write \(A=h^{-2}(E-H)=L_h+[V]\), and use negative imaginary terms for all absorbers. This change of sign complex conjugates the scattering matrix relative to Section~\ref{sec:experiment}. Add a uniform height \(-i\epsilon I,\ \epsilon=e^{-C_*u}\) \emph{after} real substitution. All height inverses on the full volume cost at most \(1/\epsilon\) by the imaginary part identity.

Use scaled max-norm squares centered at the prospective marked site \(o\), \(L=\sqrt u\). In the fine case choose a lattice grid of cells of comparable sides \(\rho=u^{-20}\). Align the grid with the core, tile and ring cuts by rounding and slight changes to the cell sides. Use one pin in the middle half per cell, except one omitted at the center of the marked square where the separate central reading is used. Require the same ring cells in both tests of Section~\ref{sec:screen}. Small disks around the pins can be chosen in the common middle regions at distance \(c\rho\) from every cell boundary. In the literal regime \(h^{-1}\le u^{C_{\rm lit}}\) use every site, including an independent real pin at \(o\). In both cases \(n\) is a fixed growing polynomial upper bound on the number in a patch of radius \(80L\), and \(w=u^{-W}\) with \(W\) sufficiently large after all geometry powers. Damping of a present center has strength \(\sigma=e^{-P}\). The first experiment has no requirement on the core. All local equations tested below have no other probes in the patch.

\subsection{A form guard before real shifts}\label{inw:43.1}\label{sub:readings-1}

On squares of side \(s\) with \(h\lesssim s\le s_0\) for a small fixed \(s_0\), for zero extensions we may use
\begin{equation}
\fit{
|\langle f,[V] f\rangle|\le C_D s(\|\nabla_h f\|_2^2+s^{-2}\|f\|_2^2),
 \qquad
 A\succeq\tfrac12 L_h-C_D',\qquad
 \|A\|_{H^1\to H^{-1}}\le C_D'.
}\label{eq:P65}
\end{equation}
The last two are local form bounds on the entire pinned region. These assertions hold outside \(e^{-Du}\) for each prescribed \(D\) for all required boxes, under a product Gaussian base or a law dominated by \(e^{O(u)}\) times that base. The local tests are made with collars for their cutoffs. A join of two independent dominated bases is permissible.

For a proof take a periodic collar with \(m\asymp s/h\) sites to a side, and normalized counting measure. In lattice steps write \(\partial_j=T_j-I,\ \mathcal L=\sum\partial_j^*\partial_j,\ g=(\mathcal L+m^{-2})^{-1}\lambda X\). The point variances of \(g,m\partial_j g\) are at most \(C\lambda^2m^2,\ C\lambda^2m^2\log(2m)\) by the eigenvalues of \(1+m^2\mathcal L\) comparable to \(1+|k|^2\) on integer frequencies. Thus the expectation of \(\|g\|_\infty+\sum_j\|m\partial_j g\|_4\) is at most \(C\lambda m\sqrt{\log(2m)}\le C s\). Its Euclidean Lipschitz constant is \(C\lambda m\). In fact the normalized input norm costs \(m^{-1}\), and the two and one derivative smoothing estimates give the supremum and fourth norm respectively by the same Fourier estimates as in Section~\ref{sub:packet-2} on a unit torus. For clarity a Gaussian Lipschitz functional \(F\) has centered \(p\)-norm \(\le C\sqrt p\,\mathrm{Lip}(F)\) by subtracting an independent sample, integrating its derivative on the quarter circle between the two samples and using independence of position and velocity at each angle. Smooth approximation gives the same for a norm. Taking \(p\) a sufficiently large multiple of \(u\) gives the asserted exponential accuracy since \(\lambda m=O(s/\sqrt u)\). Summation by parts in \(m^2\lambda X=(1+m^2\mathcal L)g\) against \(|f|^2\) and \(H^1\to L^4\) on the rescaled torus yield the first estimate, with \(d/h^2\le1\) included. For coarser \(h\) where \(s_0\) is below a few lattice steps the local small-square bound is used only at existing small scales. The global fixed-scale bounds then follow with larger constants directly from the Gaussian maximum and \(h\) bounded below. Otherwise sum the small-square bounds on a Lipschitz partition with squared sum one at a sufficiently small fixed scale. The extra cutoff gradient energy costs a constant times the squared second norm. Polarization gives the upper bound. The number of boxes needed is \(\le e^{O(u)}\), absorbed at the start in the choice of the moment.

\subsection{Exact substitution and the sampling inequality}\label{inw:43.2}\label{sub:readings-2}

In the fine case choose disjoint squares of radius \(c_0\rho\) around the pins (and the separate center in the second test). In one such square with zero boundary use \(g=A_{\rm Dir}^{-1} b_x\), well defined by \eqref{eq:P65} and Dirichlet Poincaré. For a smooth cutoff \(\chi\) equal to one through the inner third and zero near the edge, let
\[
f_x=\chi g,\qquad e_x=b_x-A f_x=-[L_h,\chi]g .
\]
The following bounds hold in the area norms,
\begin{equation}
\fit{
\|f_x\|_{H^1}\lesssim\sqrt u,\qquad \|e_x\|_2\lesssim 1/\rho,\qquad
      \|e_x\|_1\lesssim1,\qquad e_x^\top 1=1+O(\rho\sqrt u).
}\label{eq:P66}
\end{equation}

Here are details of the logarithmic kernel estimates used to obtain them. A kernel \(K_b\) for \(L_h\) on the plane with \(L_h K_b=b_0\) is given up to an additive constant by integrating
\((e^{i\theta\cdot x/h}-1)/(4-2\cos\theta_1-2\cos\theta_2)\)
in normalized measure on \([-\pi,\pi]^2\). Split off a smooth radial cutoff equal to one at small frequencies divided by \(|\theta|^2\). The remaining symbol is bounded with integrable gradient by Taylor expansion, so its nonconstant coefficients are \(O(h/|x|)\) by integration by parts. The radial contribution is the solution in coordinates \(x/h\) of the negative Laplace equation with a rapidly decreasing radial source of mass one. Integrating in the radius gives the negative logarithm divided by \(2\pi\), plus a constant and a rapidly decreasing error at infinity. Choose the constant so that for \(|x|\ge h\)
\[
K_b(x)=(2\pi)^{-1}\log(b/|x|)+O(h/|x|),
 \qquad K_b(0)=(2\pi)^{-1}\log(b/h)+O(1).
\]
Euclidean length is used here. The free Dirichlet column equals \(K_\rho\) minus a harmonic correction bounded by the boundary values by the maximum principle. Testing at the source bounds its gradient norm by \(C\sqrt u\). On a fixed fractional cutoff annulus its values and the gradient second norm are bounded by constants. For the latter test the harmonic equation against a squared annular cutoff times the column, absorbing half the gradient energy on bonds. By \eqref{eq:P65} and Dirichlet Poincaré the true column differs by \(O(\rho\sqrt u)\) in gradient norm, by testing the equation for the difference. On the cutoff annulus its second norm is \(O(\rho)\). The commutator uses one cutoff derivative against the gradient and the second derivative against the function. This gives the first three bounds of \eqref{eq:P66}. For the last, sum the Laplacian to zero and use the first form bound of \eqref{eq:P65} on \(f_x\) and a larger cutoff equal to one on its support. The value \(f_x(x)\) costs \(O(u)\) by the logarithmic evaluation inequality used after \eqref{eq:P52}.

For coefficients \(z_x\) of modulus \(\le 3w\) with nonpositive imaginary part write
\[
c_x=2 b_x^\top f_x-f_x^\top A f_x=O(u),\qquad \widehat z_x=z_x/(1+c_x z_x).
\]
With \(B,J,F\) the point, reading and cutoff columns and \(Z,\widehat Z\) the diagonal coefficients, direct expansion gives
\begin{equation}
(A+J\widehat ZJ^\top)(I+F Z B^\top)
                 =(I-J\widehat Z F^\top)(A+B Z B^\top).\label{eq:P67}
\end{equation}
Use \(AF=B-J\) and \(J^\top F+F^\top B=[c_x]\) by disjointness. Other terms off the supports may be included. Both outer factors are invertible since the scalar determinants are \(1+z_x b_x^\top f_x\) and \((1+z_x b_x^\top f_x)/(1+c_x z_x)\), each close to one. The inverses have at most \(e^{Cu}\) norm. For external forcing the new field is \(v'=(I+F Z B^\top)v\), unchanged off the supports. Its reading \(e_x^\top v'=(1+c_x z_x)b_x^\top v\), and \(-\Im\widehat z_x=(-\Im z_x)/|1+c_x z_x|^2\), preserving power exactly. For the uniform real variables the images are intervals containing \([-w/2,w/2]\) inside \([-2w,2w]\), with joint density relative to independent uniforms there between \(e^{\pm C n u w}\) by the scalar derivative. The center in the second test is converted with its absorber. In the literal regime omit this entire substitution and use \(e_x=b_x\) directly.

For cells of side comparable to \(b\ge\rho\) in the fine case, one reading as above in each, the sampling inequality is
\[
\nfit{
\|f\|_2^2\le C b^2\left((1+\log(b/\rho))\|\nabla_h f\|_2^2+
                                      \sum_x|e_x^\top f|^2\right).
}
\]
To see this, subtract a cell mean and compare the average near each reading to that mean on dyadic annuli from \(\rho\) through \(b\). At radius \(\rho\) the error costs \(C\|\nabla_h f\|_2\) on the small square by \eqref{eq:P66} and Poincaré. Consecutive annular mean differences cost a constant times the gradient norm on the adjacent enlarged annuli by Poincaré there (cover by a fixed chain of overlapping rectangles). Cauchy--Schwarz on the chain gives the square root of the logarithmic factor, by bounded overlap. The same comparison at the outer scale reaches the cell mean, and the reading mass is bounded below. Reflection or a fixed enlargement handles a nearby boundary, and a bounded cluster of missing cells can be joined to a neighbor. Integrate and sum to prove the claim. On a Dirichlet square of side \(b\) this proof plus Poincaré gives the gradient dual bound \(C\sqrt{1+\log(b/\rho)}\) for any signed reading with the support and second norm of \eqref{eq:P66}. The same statements with \(\rho=h\) hold for literal sites by starting the argument at one site.

\subsection{Reconstructing the current by nearby pairs}\label{inw:43.3}\label{sub:readings-3}

On a patch of complete cells let \(J\) consist of the ordinary readings. A solution \(v\) of the full equation at height \(\epsilon\), forced outside or by columns of \(J\), satisfies in the fine case
\begin{equation}
\fit{
\|v\|_{H^1(\mathrm{int})}\le u^C\|J^\top v\|+e^{-Du},\qquad
 v=\sum_l W_l e_l^\top v+\mathcal E,\qquad
 \|W_l\|_{H^1(\mathrm{dist}(\cdot,l)>s)}\le u^C e^{-cs/\rho} .
}\label{eq:P68}
\end{equation}
Here the interior is at distance at least \(C\rho u^2\) from the patch boundary. The first inequality assumes source and global norm \(\le e^{C'u}\) with fixed \(C'\), holds also for the adjoint, and allows an additional forcing at cost \(u^C\|f\|_{H^{-1}}\) in the local estimate. In the representation on the \emph{real common ring} use real \(W_l\) depending only on the base and reading columns, with
\[
\|\mathcal E\|_{H^1(\mathrm{int})}
                 \le e^{C'u-cu^2}+u^C\epsilon\|v\|_2 .
\]
In this use \(\|v\|_2\) will be bounded before the height is chosen. Local norms here count bonds on the patch, with no boundary jump at an inner cutoff. In the literal regime these conclusions follow directly from the values, the bound \(1/h\le u^{C_{\rm lit}}\) and the point basis.

For the proof use the space \(\mathcal X\) of zero extensions with \(J^\top f=0\). The sampling inequality with \(b=\rho\) implies \(\|f\|_2\le C\rho\|\nabla_h f\|_2\) there. The real part of the form thus controls the squared norm \(\|f\|_\rho^2=\|\nabla_h f\|_2^2+\rho^{-2}\|f\|_2^2\) by \eqref{eq:P65}. The separate central term in the second test costs \(O(w)\) in this norm by \eqref{eq:P66}. Conjugate the form by the exponential of a real Lipschitz weight of slope \(c/\rho\) made constant on each support. This flattening uses disjoint smooth cutoffs on slightly larger disks interpolating to the central value, with change \(O(c)\) and a fixed factor in the slope. It preserves \(\mathcal X\). Conjugation costs \(C(c+c^2)\) in the form norm on that space. Indeed on each bond the linear weight increment multiplies the antisymmetric product and gives one gradient, and higher terms cost a squared increment times the values. All other terms commute. For small \(c\) the inverse of the restricted form thus costs a constant from the dual of \(\|\cdot\|_\rho\) to this norm, also after conjugation. Taking the weight proportional to distance from the forcing gives the corresponding decay on more distant patches. A dual forcing localized to a collar can first be multiplied by a cutoff there, introducing at worst polynomial factors.

Lift each reading by a smooth local function equal to the reciprocal mass on its support, zero on the others, with \(\rho\)-norm \(O(1)\). Correct it by this restricted inverse to make its equation hold on \(\mathcal X\), obtaining \(W_l\) with the asserted decay. All ordinary reading terms disappear on this test space. Truncate the full solution to the patch and subtract the lifts with its actual readings. The remaining equation on \(\mathcal X\) has boundary forcing confined to the boundary boxes of norm at most \(e^{C'u}\) after a possible increase in \(C'\), by the global bounds and \(1/h\le e^{Cu}\). This proves the first inequality and, treating the height as forcing for real lifts, the second. The same proof works when a separate central term is present in the estimate of the norm. For real current reconstruction that term is outside the ring.

In particular for a current supported on changing bonds in the ring \(45L\) to \(54L\), each coefficient in the real interpolant expansion is polynomially bounded by \eqref{eq:P68} and the antisymmetric bond estimate of Section~\ref{sec:screen}. Up to errors \(e^{Cu-cu^2}\) times fixed exponential bounds and the height error, it suffices to keep distinct pairs at radii \(40L\) to \(56L\) and distance at most \(C\rho u^2\). For other pairs split the bonds according to which endpoint index is farther than \(c\rho u^2\) and use decay there, allowing one extra lattice layer. In the literal case keep just adjacent pairs.

\subsection{Nonzero complex evaluation in the interior}\label{inw:43.4}\label{sub:readings-4}

Take distinct \(i,j\) with \(j\) ordinary and separation \(d_{ij}\le b u^{-.04}\). Here \(b\) is a polynomial spacing with \(b/\rho\ge u^3\) in the fine case or \(b/h\ge c u^{.08}\) in the literal case. Take a square of radius \(R'=b u^\beta\le u^{-.03}\) about \(i\), with room for \eqref{eq:P68} on a larger patch, where \(\beta=.06\) or \(.20\). All base coefficients at readings here have modulus \(\le Cw\) and nonpositive imaginary part. A sparse set of \(l=O(u^{2\beta})\) ordinary readings other than \(i,j\) can be given additional coefficients \(-i\) (imaginary unit) so that the resulting inverse \(H_1\) has
\begin{equation}
|e_i^\top H_1 e_j|\ge 1 .\label{eq:P69}
\end{equation}
Assume that the second and first local norms of \(H_1 e_j\) on a fixed fractional boundary collar are bounded by \(u^C\) if \(\beta=.06\), or by \(e^{C u^{.16}}\) if \(\beta=.20\). In applications \eqref{eq:P68} supplies these bounds from the compression on that larger patch. For \eqref{eq:P61} take \(b=\rho u^4,\ \beta=.20\) in the fine case, so \(R'\ll1\) and every retained pair fits. Its larger patch is well inside the ring of \(J\) (radii \(20L\) through \(R\), \(60L\le R\le70L\)). The compression remains bounded by \(1/b_*\) after the sparse changes. For literal adjacent entries use Section~\ref{sub:readings-5} instead.

Choose the nearest ordinary readings to a lattice of spacing comparable to \(b\), with a hole of radius \(b\) around \(i\), leaving a boundary gap of order \(b\). The true outer square can be rounded to full cells. On it impose Dirichlet data and use the norm with square
\[
\|\nabla_h v\|_2^2+\sum_{\rm sparse}|e_l^\top v|^2 .
\]
The form multiplied by \(e^{i\pi/4}\) has real part controlling this norm. Indeed by Dirichlet Poincaré and \eqref{eq:P65} the real potential error is \(O(R')\) times the squared gradient and the small reading terms cost \(O(nw\log u)\) by the gradient dual estimate after \eqref{eq:P67}. The height term is favorable. By sampling, the second norm costs \(C b\sqrt{\log u}\) times the new norm. Thus the same exponential conjugation as for \eqref{eq:P68}, now with slope \(c/(b\sqrt{\log u})\) and flattened on all reading supports, costs less than half the coercive bound. A cutoff of the full solution \(H_1 e_j\) through the outer collar agrees with the Dirichlet forced equation except for the hopping commutator there. In gradient dual norm the commutator costs a polynomial times the collar norm by the antisymmetric bond formula, with a cutoff flattened on all supports. The decay to the two readings is \(e^{-c u^\beta/\sqrt{\log u}}\) up to polynomial factors. For both stated collar bounds it gives \(o(1)\) in the entry, using the endpoint gradient dual bound.

In this Dirichlet inverse remove all small terms, the height and the real potential, leaving the free kinetic form and sparse absorbers. The change in the entry is \(O((R'+nw\log u+\epsilon)\log u)=o(1)\) by the inverse identity and the gradient dual bounds. Denote this latter inverse by \(H_0\). Let \(\chi\) now be a common cutoff in the central hole, one on the disk of radius \(b/4\) and zero past \(b/2\). For \(l=i,j\) put \(p_l=\chi(K_b*e_l),\ r_l=e_l-L_h p_l\), using area measure. On an enlarged cutoff annulus the two uncut potentials are harmonic and bounded, and their difference is bounded by \(C\delta_1\), where
\[
\delta_1=(d_{ij}+\rho)/b+\rho\sqrt u
\]
in the fine case and \((d_{ij}+h)/b\) for literal sites. This follows from \eqref{eq:P66} and the kernel expansion above by subtracting the logarithm at the common center. The harmonic cutoff test gives the same bounds for their gradient second norms on the cutoff annulus. Thus \(b\|r_l\|_2\le C,\ b\|r_i-r_j\|_2\le C\delta_1\) by the commutator formula. In gradient dual norm on the large Dirichlet square these bounds become \(C\sqrt{\log u}, C\delta_1\sqrt{\log u}\) by the signed reading argument at scale \(b\). No sparse absorber meets a \(p_l\). Hence \(H_0^{-1}p_l=e_l-r_l\) and
\[
e_i^\top H_0 e_j=e_i^\top p_j+p_i^\top r_j+r_i^\top H_0 r_j .
\]
The middle term is bounded by the annular estimates, and the last term has real part at least \(-C\delta_1\log u=o(1)\) by \(\Re H_0=H_0^* L_h H_0\succeq0\) and the dual bounds. The first term is \((2\pi)^{-1}\log(b/(d_{ij}+\rho))+O(1)\), using \(h\) for \(\rho\) at literal sites. Indeed the small supports are separated by a fixed fraction of the pin separation, the absolute masses are bounded, and the mass errors in \eqref{eq:P66} cost \(O(\rho\sqrt u\log u)\). The displayed logarithm tends to infinity, proving \eqref{eq:P69}.

\subsection{Literal adjacent-site test}\label{inw:43.5}\label{sub:readings-5}

For \(h^{-1}\le u^{C_{\rm lit}}\) impose a maximum-coordinate guard \(\max |X|\le C_D\sqrt u\) on the pinned base regions of these calculations. It has any fixed exponential accuracy for polynomially many Gaussian sites, also under the stated domination. The physical diagonal \(4-d-\lambda X\) is thus bounded by a fixed constant since \(\lambda\sqrt u=h\). For an edge, or a path of two edges with no extra edge between its endpoints, give every other neighbor of the path an additional \(-iK_0\) with \(K_0\) a sufficiently large fixed constant. In physical coordinates eliminate the rest outside the path and those neighbors. The remaining neighbor block has imaginary part at most \(-K_0 I\) by passivity, hence inverse norm \(\le1/K_0\). Its feedback on the path costs \(O(1/K_0)\) by bounded degree. The entry for the endpoints has numerator cofactor within \(O_D(1/K_0)\) of the product of the hoppings up to sign, and bounded determinant in the denominator. The positive height permits the eliminations. This proves a lower bound \(c_D>0\) in \eqref{eq:P69} with \(l=O(1)\) tests and no collar assumption. The endpoint entries are precisely the area pairings of the literal readings.
\section{Transmission between two layers}\label{inw:44}\label{sec:propagation}
We now compare the response before and after a mark has been introduced. In each comparison both experiments have the same exterior. The shifted cofactor estimate of Section~\ref{sub:fractional-3} permits us to make the estimates on entire pin intervals.

Freeze the exterior, source \(k\) outside radius \(80L\), the first inner field inside \(20L\), and the second marked base there. Use common bases and real pin variables between \(20L\) and \(75L\). All real intervals below are the independent ones \emph{after} \eqref{eq:P67}, possibly with different endpoints, each containing \([-w/2,w/2]\) inside \([-2w,2w]\). The second experiment has ordinary pins also through its inner square, except a separate central reading in the fine case. Its center has the given absorption, independent of the real pins. Retain \(\epsilon=e^{-C_*u}>0\), which caps every inverse. Lower-case \(\mathrm i\) in displayed imaginary displacements denotes the imaginary unit. Let \(G^{(l)}(t)\) be the two inverses at full real data and this height. The comparison is uniform over bases with \eqref{eq:P65} on their respective pinned regions.

For radii \(60L\le R\le70L\) use the first ring through \(R\) and the second entire square through \(R\) with ordinary pin columns \(J_R^{(1)}, J_R^{(2)}\). In either system add \(-\mathrm i a_1 J_R J_R^\top,\ a_1=w n^{-8}\) to the pencil to obtain the inverse \(G_R(t)\). Write
\[
v^R_l=e_l^\top G_R(t)k,\qquad y_R=J_R^\top G_R(0_{\le R},t_{>R})k .
\]
There is no change at the outer base or variables beyond \(R\). Write \(J_R\) without superscript for the second array when only one is used. The compression on these columns costs \(1/a_1\) by dissipation. Thus the norms of \(y_R\) and \(J_R^\top G_R(t)k\) are within a factor \(1+Cw/a_1\) of one another by the inverse identity in both directions.

\subsection{Layer choice on the second array}\label{inw:44.1}\label{sub:propagation-1}

Take successive radii \(R,R^+\) aligned to the cells, with spacings comparable to \(u^{-1}\) for the fine array and two lattice steps for the literal one. At the \emph{same real configuration} let \(J_E\) be the newly included columns, \(Z_R=J_E^\top G_R(t) J_E\). Put
\[
\nfit{
B_*=\begin{cases}\exp(u^{.16})&\text{fine},\\ \exp(u^{.6})&\text{literal}.\end{cases}
}
\]
For the fixed exterior variables \(t_{>R}\) declare \(\mathcal B_R\) if some internal point has
\(|\det(I-\mathrm i a_1 Z_R)|\le B_*\). Compactness and continuity give measurability. For every fixed \(D'>0\),
\begin{equation}
\Pr\left(\bigcap_R\mathcal B_R^c\right)\le e^{-D'u}.\label{eq:P70}
\end{equation}
Indeed all determinant ratios telescope between the damped systems at this same configuration. Each ratio, including for the first square, has modulus at least one by passivity. The final ratio to the undamped system has half moment \(\le(1+C\sqrt{a_1/w})^n\le2\). To check it expand the determinant in principal minors of the undamped compression. A minor of size \(m\) has absolute half moment at most \((C/\sqrt w)^m\) by integrating these \(m\) affine denominators successively as in \eqref{eq:P57}, now on the stated intervals. Use subadditivity of the square root. The failure event forces the product above \(B_*^{m_0}\) for at least \(m_0\gtrsim u^{1.5}\) increments in the fine case or \(m_0\gtrsim\sqrt u\) in the literal case. This proves \eqref{eq:P70}.

On every successful exterior the compression through \(R^+\) at \emph{every} internal point has norm at most \(u^C B_*^C\). At the witnessing point \(\|Z_R\|\le(B_*+1)/a_1\) by the least singular value bound of one on the determinant factors. The cross blocks cost at most \(\sqrt{\|Z_R\|/a_1}\) by the imaginary part and reciprocity. For the update \(\Delta\) on internal real variables, the two exterior legs of the old compression are multiplied through
\(\Delta-\Delta J_R^\top G_R(t)J_R\Delta\), of norm at most \(Cw(1+w/a_1)\), with the corresponding formula for the full compression. This proves the bound without any change of success set. Hence for a subset \(I\) of \(l\) variables through \(R^+\), a determinant normalized at such a point is bounded on its entire real fiber by
\begin{equation}
L_I=(u^C B_*^C)^l.\label{eq:P71}
\end{equation}
Use \(\det(I+[\Delta]Y_{II})\) with \(Y\) the compression there. For an internal subset use \(L_I=(1+Cw/a_1)^l\) with no success assumption. After adding further imaginary damping at a chosen subset through \(R^+\) of bounded strength, the full compression there still costs \(u^C B_*^C\) by the update and \(\|(I-\mathrm i Y_{II})^{-1}\|\le1\) for unit damping. The internal damped block alone always costs \(1/a_1\).

\subsection{Transmission of a reading along a path}\label{inw:44.2}\label{sub:propagation-2}

For one step from \(i\) nearer the center to \(j\) farther out, take \(j\) an ordinary pin through \(R\). Write \(Y_{lm}=e_l^\top G_R(t)e_m\) in the second array. Changing \(t_j\) by \(s\) changes \(v_i^R\) to
\[
\frac{v_i^R+s(v_i^R Y_{jj}-Y_{ij}v_j^R)}{1+sY_{jj}}.
\]
At fixed old point integrate over the new \(t_j\) with its unrestricted uniform measure. The denominator is bounded by \(1+Cw/a_1\). The squared norm of the affine numerator on the interval bounds from below \(c(|v_i^R|^2+w^2|v_i^R Y_{jj}-Y_{ij}v_j^R|^2)\) by rescaling, uniformly in the old point. Thus the integral is at least \(c w^2(1+Cw/a_1)^{-4}|Y_{ij}v_j^R|^2\). Average the old point too. No diagonal estimate at \(i\) is used, so \(i=o\) is allowed.

Consider a set of \(l\) other pin variables giving \eqref{eq:P69} at the specified additional imaginary shifts. Normalize the determinant \(D_0\) of \(G_R^{-1}\) at any chosen real base with \eqref{eq:P71}, and write \(Q_1=D_0 Y_{ij}\), \(Q_2=D_0 v_j^R\). Both are multiaffine. The additional imaginary shifts give \(|D_0|\ge1\) and \(|Q_1|\ge c>0\) there, while \(Q_2=v_j^{R,\rm base}\) at the real base. Apply the two logarithmic estimates \eqref{eq:P60} at these respective points and Jensen to obtain
\begin{equation}
\mathbb E_I |Y_{ij} v_j^R|^2
                       \ge e^{-Cl\log u} L_I^{-4} |v_j^{R,\rm base}|^2.\label{eq:P72}
\end{equation}
This is immediate for zero base response. For an internal hop choose only variables inside \(R\) and average the base point again. The \(j\) and auxiliary integrations then give a lower bound for \(\mathbb E_{\le R}|v_i^R|^2\) by \(\exp(-C(l+1)\log u)\mathbb E_{\le R}|v_j^R|^2\), at fixed exterior.

For the final hop allow a subset in \(R^+\). Use any base in \(\mathcal B_R\) on the right of \eqref{eq:P72}, integrating the \emph{whole} fiber on the left even if success changes along this integration. Average this inequality over such bases, or just integrate the right with its success indicator and use the bound one for the integrated fraction of bases on the left. The \(j\) integration on the left was unrestricted. This yields
\begin{equation}
\fit{
\mathbb E_t|v_i^R|^2
    \ge \exp\{-C(l+1)(\log u+\log B_*)\}
                              \mathbb E_t\mathbf1_{\mathcal B_R}|v_j^R|^2 .
}\label{eq:P73}
\end{equation}
The corresponding interior steps can all be taken unconditionally. For a path ending without such a final hop one can discard the indicator on the smaller side of the upper estimate for \(j\).

Here are the actual path choices.

\par\smallskip\noindent\(\bullet\)\enspace In the fine case follow a segment from \(o\) to a pin at distance at least \(u^{-2.15}/10\) from the boundary. At remaining boundary distance \(s'\) use \(b=c\min(u^{-.10},s'u^{-.06})\) and stride comparable to \(b u^{-.05}\) with a small enough fixed \(c\). Approximate the endpoints by nearest ordinary pins, taking the target exactly and using a shorter final step if necessary. The dense spacing is negligible compared with the stride. The parameters meet \eqref{eq:P69} with \(\beta=.06\), with the larger collar inside \(R\). After sparse insertion the ordinary compression is bounded by \(1/a_1\) and the source \(e_j\) is ordinary, supplying the polynomial collar by \eqref{eq:P68}. There are \(O(u^{.65}+u^{.11}\log u)\) hops, by linear travel in the interior and geometric decrease of the remaining distance on a segment near a face. The latter uses that the max radius along a radial segment grows at constant rate in scaled max distance. Each uses \(l=O(u^{.12})\), so the total logarithmic cost is \(O(u^{.77}\log u)\).
\par\smallskip\noindent\(\bullet\)\enspace For a fine pin closer to the boundary take one last hop from an interior pin on this segment at depth comparable to \(u^{-2.15}\), with \(b=u^{-2},\ \beta=.20\). The doubled square fits through \(R^+\). At a successful base the updated compression bound of Section~\ref{sub:propagation-1} and \eqref{eq:P68} give collar norm at most \(e^{C u^{.16}}\). The last hop has \(l=O(u^{.40})\), costing \(O(u^{.56}+u^{.40}\log u)\) in the logarithm by \eqref{eq:P73}. Only one such hop is used.
\par\smallskip\noindent\(\bullet\)\enspace For literal sites with \(h\ge u^{-.25}\) travel by nearest neighbors in the square one row inset, with \(O(u^{.75})\) steps and the constant-size test of Section~\ref{sub:readings-5} at each step. For \(h<u^{-.25}\) use the fine interior strides until depth \(C h u^{.14}\) or until the target if sooner, with \(b/h\ge c u^{.08}\) and stride at least \(c h u^{.03}\). Use the literal version of \eqref{eq:P69} with \(\beta=.06\). Travel the remaining \(O(u^{.14})\) lattice steps as above in the inset square. From there reach an outermost site by one normal hop, or a corner by a path of two edges starting from the inner diagonal neighbor. The latter is a \emph{single} application of the cofactor test in Section~\ref{sub:readings-5}, with the two endpoints as \(i,j\). The needed neighbor set fits through \(R^+\). Its \(l=O(1)\) permits \(\log B_*=u^{.6}\). All these logarithmic costs are \(o(P)\).

\subsection{Undoing the damping and matching the two tests}\label{inw:44.3}\label{sub:propagation-3}

For a single variable on its real interval, any scalar entry \(F(t)=(A t+B)/(C t+D)\) of the inverse between fixed columns has possible pole in the upper half-plane by passivity and the positive height. Then
\[
\|F(t-\mathrm i a_1)\|_{L^2_t}
               \le(1+C'\sqrt{a_1/w})\|F(t)\|_{L^2_t}.
\]
The original numerator over the displaced denominator costs at most the old norm. For a nearby pole \(z,\ |z|\le10w\), normalize the denominator to \(t-z\). The original norm then bounds the slope of the normalized numerator up to a constant by the affine inequality. The added numerator has squared norm cost at most \(C a_1^2|A|^2 w^{-1}\int_{\mathbb R}((t-\Re z)^2+(a_1+\Im z)^2)^{-1}dt\le C(a_1/w)|A|^2\) in this normalization. For a distant or absent pole use comparable denominator sizes and the affine bound to get relative norm cost \(O(a_1/w)\). Iterate for \(v_o^R\) over the internal damped sites, keeping all other displacements passive. The product cost is bounded since \(n\sqrt{a_1/w}\le1\). Combining with the comparison to \(y_R\) and the path bounds, and summing the polynomially many pin indices, gives
\begin{equation}
\mathbb E_t\mathbf1_{\mathcal B_R}\|y_R^{(2)}\|^2
                      \le e^{o(P)}\mathbb E_t|e_o^\top G^{(2)}(t)k|^2 .\label{eq:P74}
\end{equation}
At literal sites this integration includes the independent real variable at \(o\).

At fixed common exterior variables outside \(R\) the two zero-real damped fields \(v_1,v_2\) satisfy
\[
\|y_R^{(1)}\|\le u^C\|y_R^{(2)}\|+e^{-Du}
\]
for any fixed \(D\). Use a cutoff \(\chi\) zero inside radius \(25L\), one outside \(35L\), flattened on all reading supports. The two operators agree where the cutoff is active, preserving the source. Thus
\(v_1=\chi v_2-G_1[L_h,\chi]v_2\)
for the first zero-real damped inverse. The forcing has dual first norm at most \(u^C\|y_R^{(2)}\|+e^{-D'u}\) by the antisymmetric bond identity and \eqref{eq:P68} in the transition. For any forcing \(f\) there, \(\|(J_R^{(1)})^\top G_1 f\|\le u^C\|f\|_{H^{-1}}\), by testing against \(G_1^*J_R^{(1)}x\) localized to the transition with a larger cutoff. For unit \(x\) its readings are bounded by \(1/a_1\) and \eqref{eq:P68} applies to its adjoint equation. This proves the comparison by increasing \(D'\) before the calculation. It permits arbitrary data in the first inner square.

Finally the left integrand of \eqref{eq:P64} is independent of the radius choice. Pay the event in \eqref{eq:P70} against the uniform height cap, choosing the error after \(C_*\). On the complement sum over the successful radii. At each radius its success indicator is fixed under the internal integration in both experiments. Use \eqref{eq:P64}, the last comparison and \eqref{eq:P74}, paying polynomially many radii. This proves the unrestricted estimate
\begin{equation}
\mathbb E_t|\Im(\bar v_i^{(1)}v_j^{(1)})|
        \le e^{o(P)}\mathbb E_t |e_o^\top G^{(2)}(t)k|^2+e^{-Du} .\label{eq:P75}
\end{equation}
The first readings are at their real variables and both experiments retain the height. The comparisons of the real interval densities in \eqref{eq:P67} cost \(1+o(1)\). This is a computation at fixed bases satisfying \eqref{eq:P65}. It never assumes a lower bound on a selected Gaussian density or a bound on the inverse at all real inputs before adding the height.
\section{Initial decay on the marked torus}\label{inw:45}\label{sec:screen}
\subsection{Two tests at time zero}\label{inw:45.1}\label{sub:screen-1}

\begin{lemma}[Initial displacement and two additional probes]\label{lem:screen}
On the even reference torus of Section~\ref{sec:experiment}, use tile pitch \(P_*\sim100\sqrt M\) by even rounding, physical side \(N\) divisible by \(P_*\) with \(\log N=O(u)\), and the product of the actual presence and absence sublaws \eqref{eq:P35} of Section~\ref{sec:exposure}. At time zero each present center has strength \(\sigma=e^{-P}\). Write \(q=p\sigma=e^{-2P}\) and \(h=\sqrt{u/M},\ L=\sqrt u\). Use scaled distances, with max distance and graph distance equivalent up to fixed constants. For a prescribed prospective center \(o\) this law satisfies
\begin{equation}
\fit{
\boxed{\quad
  \mathbb E\sum_y(h\,{\rm dist}_{\rm lattice}(o,y))^4 |S_{yo}(0)|^2
                                              \le e^{8P+o(P)}. \quad}
}\label{eq:P76}
\end{equation}
Absent columns have zero off-diagonal transmission. If \(N\) is as in Section~\ref{sec:experiment} with its large multiplier \(C_N\), use \(A_0=H_{\rm exposed}-E-\mathrm i\sigma\Pi\) in physical counting units, \(\Pi\) the projection on present centers. For prescribed power \(L_0\) and fixed lattice sites \(x,y\) at lattice distance at least \(\lceil N^{1/20}\rceil\), \(J_{xy}=(e_x,e_y)\) the two literal coordinate vectors,
\begin{equation}
\fit{
\boxed{\quad
 \mathbb E\left|\left((A_0-\mathrm i J_{xy}J_{xy}^\top)^{-1}\right)_{xy}\right|^2
                                                 \le N^{-L_0} . \quad}
}\label{eq:P77}
\end{equation}
\end{lemma}

Use \eqref{eq:P76} for \eqref{eq:G106}, and \eqref{eq:P77} directly for the strip estimate in Section~\ref{sec:strip}. The exponents for the construction are fixed after \(L_0\) and the reference size multiplier. These two bounds are proved at the same time zero and with the same law as \eqref{eq:P51}. No estimates of the evolved markings enter here.

Below use the sign of Section~\ref{sec:readings}, so all absolute values of scattering amplitudes and Green entries are unchanged. Take an exterior source \(k\) equal to one column of the absorption matrix \(U\) with columns \(\sqrt{\sigma} b_o\) at present ports, zero on absence, and any extra unit probes \(b_x,b_y\) in \eqref{eq:P77}. For \(v=Gk\) and \(G=(A-\mathrm i U U^\top)^{-1}\) on scaled space,
\(\|U^\top v\|^2=\Im(k^\top v)\le1\)
by the imaginary part identity using the source term itself. Other entries of the scattering column have squared modulus four times their absorbed power.

\subsection{The Gaussian ring and the two base experiments}\label{inw:45.2}\label{sub:screen-2}

Fix one far-side boundary tile with source and extra probes outside its square of radius \(80L\). All data within radius \(75L\) off the core (radius \(8L\)) are independent unchanged standard normals, including parts in neighboring tiles. This follows because the pitch is \(100L+O(h)\) in scaled units, and \eqref{eq:P35} uses only core variables. Use two inner squares of radius \(20L\), with the same external data. In the first take the actual exposed inner law. In the second take the present branch on the core with all the latent data of Section~\ref{sec:packet} and Section~\ref{sec:exposure}, and the independent real pin shifts, and use auxiliary pins in the untouched gap out to \(20L\). The second branch is sampled conditional on presence. The central absorber is literal in both when present. Use one common auxiliary construction in the ring \(20L\) to \(75L\). Real shifts in \(H-E\) and \(E-H\) have opposite signs, immaterial for the symmetric uniforms. Keep each base and its labels fixed before choosing pin values.

Here is the required two-sided comparison on the common ring. In each fine cell choose uniformly among \(\lceil u^{120}\rceil\) disjoint candidate charts in its middle half. This fits since each has scaled side \(O(\sqrt u K^{-2})\) with \(K\) the chart parameter of Section~\ref{sec:lattice}, and the pins can be confined to a still smaller middle region with room for the reading disks of \eqref{eq:P66}. Draw all labels independently at the prior. For each chosen chart restrict its Gaussian starting input to a working domain of Section~\ref{sub:map-3} with room for the small real shift, without renormalizing. A tighter set of outputs, with Gaussian and label failure \(\le u^{-200}\) by \eqref{eq:P25}, \eqref{eq:P26}, \eqref{eq:P31} and the divergence estimate, has an inverse in that domain for \emph{every} allowed shift. Indeed one may require polynomial bounds on balls of a larger radius there, then iterate the inverse contraction on a smaller real ball. The Jacobian product is \(e^{o(1)}\) in either direction by \eqref{eq:P33} and the last choice of \(W\). Thus the pushforward is at most \(e^{o(1)}\) times product Gaussian. On the enlarged output space the probability that in any cell a fraction \(>u^{-60}\) of choices fail inverse coverage is at most
\(O(u^{41})(e u^{-140})^{\lfloor u^{60}\rfloor}\)
by the binomial bound, since the candidates have disjoint input variables and independent labels. Away from this exception the choices with inverse coverage have fraction at least \((1-u^{-60})^{O(u^{41})}=1-o(1)\). The output density is bounded below there by \(1-o(1)\). On integrating labels, any bounded nonnegative observation under the original ring law is therefore bounded by twice its auxiliary integral plus its supremum times \(e^{-D'u}\) for each fixed \(D'\). This is an integral comparison. The Schur accuracy \eqref{eq:P34} is retested separately under the starting measure with the full joint sketch prior. In the literal case use all sites and a Gaussian input guard of \(2C_D\sqrt u\) per coordinate with coverage at \(C_D\sqrt u\). The guard failure has any prescribed fixed exponential order, and the total log Jacobian costs \(O(n(\sqrt{Mu}\,w+M w^2))=o(1)\). Here \(M\) is polynomial and \(w=u^{-W}\).

Use the upper comparison also for the separate gap of the second test. Its auxiliary input has mass \(1-o(1)\), so normalize it once if convenient. No lower comparison on the core is required. The output there is precisely \(F_1\), of mass one conditional on presence. Consequently the second output, with unchanged exterior and with the common ring, is dominated by a constant times the actual present experiment conditional on that flag. Its \emph{unconditional} strength mass is \(q\) up to a factor \(1+o(1)\). We never impose a success test on the pin values defining \(F_1\).

For all needed physical inverse caps use, including with unit probes,
\begin{equation}
\Pr(\|G_{\rm physical}\|>e^{C_D u})\le e^{-D u}.\label{eq:P78}
\end{equation}
At any extra physical height \(v>0\) first fix the flags, dominate a single tile's conditional law by \(e^{o(P)}\) times the original Gaussian and average just one Gaussian diagonal coordinate on that tile. The integral in this coordinate of the corresponding diagonal imaginary part in physical units is bounded by \(C\sqrt M\) by the scalar Poisson integral of
\cite[\S~39.1.3, integration in the unshifted coordinate]{bulk}.
Here the density costs \(O(\sqrt M)\) and the integral of the
imaginary part of the scalar Schur complement inverse is \(\pi\). This holds for an independently fixed exterior and absorbers. The conditional absence density is at most \(1/(1-p)\). Almost sure existence at zero follows by the diagonal monomial. As in the proof after \eqref{eq:P54}, norm above \(1/v\) at zero implies imaginary trace at height \(v\) at least \(1/(4v)\). Sum over sites and use \(\log M,\log N=O(u)\) to obtain \eqref{eq:P78}. For the two experiments the output dominations just proved permit this same argument or comparison to \eqref{eq:P78} with the branch probability paid. The base for \eqref{eq:P65} on pinned regions before shifts is dominated by \(e^{o(P)}\) by \eqref{eq:P41}, Gaussian rotation, restriction and the auxiliary choices. Thus these form tests can be made with any required fixed exponential accuracy, including across the join of the gap and the core. The proof of \eqref{eq:P78} makes no claim of simultaneous invertibility for every fixed Gaussian exterior.

\subsection{Physical current and use of the caps}\label{inw:45.3}\label{sub:screen-3}

Declare a union of far tiles, excluding the source. In the two-probe case take the probe at \(y\) on the far side and keep both probes away from boundary tiles. Form a function \(\chi\) equal to one on far cores and zero on near cores, by convolving the step of the tile indicators with a nonnegative probability kernel supported through scaled distance \(L\). For example use the normalized indicator of a square of this radius. Flatten on the middle regions of the fine cells by interpolating to a fixed central value with disjoint cutoffs, as in \eqref{eq:P68}, keeping Lipschitz bound \(C/L\). This can be done deterministically on a common grid of full cells adjacent to each tile boundary. Use larger flat regions than all possible chart interiors and reading supports, including a layer of neighbors. The values at the source and probe sites are unchanged. Assign each changing bond to one adjacent far boundary tile, allowing corner neighbors. The endpoints have radius between \(45L\) and \(54L\) from its center by the pitch and smoothing width. In the literal case use the original tile step and crossing bonds. Define the signed piece at the assigned center \(o\) by
\[
I_o(v)=\sum_{\{x,y\}\text{ assigned to }o}
                          (\chi_x-\chi_y)\Im(\bar v_x v_y).
\]
Testing the physical equation against \(\chi v\) shows that total far absorption is the sum of these pieces up to a common sign, since the source is killed and the pairing measure cancels \(h^{-2}\). It is in \([0,1]\). In the fine case the bilinear antisymmetric bond form on real fields \(f,g\) has modulus bounded by \(C/L\) times their local \(H^1\) norms multiplied. Use \(f_x(g_y-g_x)-g_x(f_y-f_x)\), the bond bound \(Ch/L\) and Cauchy--Schwarz. In the literal case there are polynomially many bonds with bounded coefficients.

For every fixed \(C_1,D\) the actual experiment satisfies
\begin{equation}
\mathbb E\min(e^{C_1u},|I_o(v)|)
         \le \frac{e^{o(P)}}{q}\mathbb E |U_o^\top v|^2+e^{-Du}.\label{eq:P79}
\end{equation}
Here \(U_o\) is the actual possibly absent center column. The cap is important. The inverse event removed at the outset can depend on the pin variables on which \eqref{eq:P75} later integrates.

First replace only the common ring by the auxiliary integral using Section~\ref{sub:screen-2}, charging its exceptional mass against \(e^{C_1u}\). Add the independent second inner draw with its normalized gap. Test both physical inverse bounds at \(e^{C_2u}\), the base form bounds and the actual pin map accuracy, dropping failures at a cost against the prescribed cap. The inverse and form failure exponents are chosen after \(C_1,D\) and all volume losses. The inner law of the first test stays unrestricted. The maps used in the first test are only in the ring. In the second test use the ring, gap and all ordinary pins of the core. In particular the chart at the separate center in the fine case is \emph{not} eliminated. The substitution accuracy of all these ordinary pins follows from \eqref{eq:P34} and \eqref{eq:P28}, using domination at the smoothed starting field and the joint labels for the core, and starting prior domination on the rest. The \(e^{-D'u}\) failure costs here can be made as small as required after fixing \(C_2\).

On this set eliminate the disjoint chart interiors without mutual hopping, at real energy. The exterior Schur errors sum to at most \(n e^{-a_0 u}\). Since the physical exterior inverse is a compression of the original inverse, the inverse identity gives error at most \(2 e^{2C_2u}n e^{-a_0u}\) in physical counting norm. This compares the current endpoints and the second central value to the ideal pin changes to any required fixed exponential order, by choosing \(a_0\) also after the volume and scaling losses. In the chart interiors the Dirichlet inverses and couplings for the ideal system cost at most \(e^{Cu}\) by \eqref{eq:P26} and the rank-one inverse formula for \(|y|\le w\). Block reconstruction thus gives full ideal inverse cap \(e^{C_3u}\) for some fixed \(C_3\). In the literal case the physical and ideal systems agree. Perform \eqref{eq:P67} with the ideal pins at zero added height and the marked central term in the second experiment, preserving the exterior current endpoints and central absorbed power. The resulting inverse costs another fixed exponential factor, absorbed into \(C_3\).

Only now choose \(\epsilon=e^{-C_*u}\). On the retained inputs adding this height costs at most \(2\epsilon e^{2C_3u}\) on each scaled inverse, with \(C_*\) chosen after \(C_3\) and all fixed losses for observables and accuracy. On the \emph{first} real common ring, \eqref{eq:P68} gives a real expansion of the current into the imaginary products in \eqref{eq:P75}, with the polynomial coefficient bounds of Section~\ref{sub:screen-3} and \eqref{eq:P68}, up to \(e^{-D'u}\) on the retained set. In particular the error \(u^C\epsilon\|v\|_2\) there uses the cap before the height, so its product with the field is still negligible. In the literal regime this expansion is the current itself. Bound by the sum of absolute values and extend those nonnegative integrals to the full product intervals. Apply Section~\ref{sec:propagation} at the fixed bases satisfying \eqref{eq:P65}, with its exceptional orders \emph{after} \(C_*\). This integrates away the first inner variables. It leaves, up to \(e^{o(P)}\) and the prescribed additive error, the expectation of the squared second reading at \(o\).

That reading multiplied in squared modulus by the converted absorption strength \(\asymp\sigma\) gives a quantity bounded by one on every input at positive height by passivity. Thus the discarded sets can now be charged against \(C/\sigma\) on this side. On the retained inputs return to zero and to the actual absorption by the previous comparisons. Finally use the upper ring and gap densities and the conditional marked law of Section~\ref{sub:screen-2}, converting the squared reading to unconditional absorbed power at cost \(C/(p\sigma)\). All absolute errors can be absorbed into \(e^{-Du}\) by the choices above since \(1/q=e^{2P}\). This proves \eqref{eq:P79}. The auxiliary comparisons for different boundary centers are separate integrations, so there is no need to couple auxiliary rings on overlapping regions.

\subsection{Iteration}\label{inw:45.4}\label{sub:screen-4}

For a source in a fixed tile let \(F(m)\) be the expected total absorption in tiles at max tile distance \(\ge m\). At \(m\ge3\) the far-side boundary tiles have distance exactly \(m\), and all are at scaled distance \(>80L\) from the source, even for a source displaced within its tile. In the two-probe case stop well before the observation tile, keeping that probe on the far side and outside all boundary patches. On \eqref{eq:P78} the physical entries give
\(|I_o(v)|\le C N^2 e^{2C_Du}\). Fix \(C_1>2C_D+2\log N/u+1\)
uniformly using the volume bound. Sum \eqref{eq:P79} once per
boundary tile with this cap. Its right side counts exactly the
absorption in the layer, up to its common factor. The exceptional
event costs at most its probability by total absorption at most one.
This gives the elementary recurrence of \cite[\S~39.3.4]{bulk}
without a crossing bond count.
After summing the errors with increased initial exponent, for
any fixed \(D\) and \(A=e^{o(P)}/q\ge1\),
\[
 F(m)\le A(F(m)-F(m+1))+e^{-Du},\qquad
 F(m)\le e^{-(m-3)/A}+e^{-Du}.
\]
The second bound follows from \(F(3)\le1\).
In scaled units each layer costs \(O(L)\), absorbed in \(e^{o(P)}\). Multiply by the fourth-power increments for the scattering column at a prescribed center and sum. The geometric tail costs \(O((LA)^4)=e^{8P+o(P)}\), and \(e^{-Du}\) beats the full diameter to power four by the initial choice of \(D\). This proves \eqref{eq:P76}. For fixed probes as in \eqref{eq:P77}, one can use a number of layers comparable to \(N^{1/20}/P_*\) with the required clearances. Since \(\log P_*\le(\log M)/2+O(1)\le K_{\rm ref}/2+O(1)\) for \(K_{\rm ref}=Md+\log M\), and \(N\ge e^{C_N K_{\rm ref}}\) with \(C_N\ge400\), the number divided by \(A\) is larger than \(N^{.04}\) for large inputs. The absorption at the second unit probe is included even if it also carries a mark. Taking \(D\) larger than the prescribed reference power in \(u\)-units proves \eqref{eq:P77}.
We can now verify \eqref{eq:A4}. In \eqref{eq:P76} convert scaled distances to lattice distances and sum over prospective centers, of density \(P_*^{-2}\). The result is at most
\[
C P_*^{-2}h^{-4} e^{8P+o(P)}\le h^{-2}e^{8P+o(P)}\le e^{2K}.
\]
For \eqref{eq:A6}, the conditional one-site estimate in the proof of \eqref{eq:P78} is unchanged by independent fixed shifts or passive terms. Fatou at zero height gives \(\E\Im G_{jj}\le C\sqrt M e^{o(P)}\) at each fixed status. The mean strength per prospective center is \(p\sigma(\tau+(1-\tau)e^{-T})\). Use \(\alpha_j=4a_j\Im G_{jj}\) and the same density of prospective centers. This gives \(C P_*^{-2}\sqrt M e^{o(P)}e^{-T}\le C e^{-T+2K}\).

\par\Needspace{.69\textheight}\bigskip\bigskip\edgepart{Initial displacement of the current}\label{part:7}
We now prove \eqref{eq:A5}. The fourth moment in
\eqref{eq:P76} controls the distant part of the current, but using
it for all distances would cost an exponential factor. We return
to the Gaussian evolution on the auxiliary square and keep the
absorbers throughout the last interval. For a matrix \(S\) and
a real position coordinate \(f\), the identity
\[
 \sum_{ij}|f_i-f_j|^2|S_{ij}|^2
      =\|[\,\diag f,S\,]\|_{\HS}^2
\]
allows us to estimate the second moment directly. The starting
point is the sign of the energy drift in
\cite[\S\S~40.3--40.4, after (40.14)]{bulk}. Here we need the
cancellation at the integer second moment on the physical lattice,
before estimating the error terms. For the subsequent comparison
of spatial averages see \cite[\S~40.5]{bulk}. In the
differential of this quantity it is important to distinguish the
columns for the remaining variance from the columns for the
permanent absorbers. Section~\ref{sec:integer-current} proves the
cancellation for the enlarged matrix of all these columns.
Section~\ref{sec:route-five} obtains the hypotheses from the real
evolution, removes the remaining variance and compares the resulting
second moment with that on the reference torus.
\section{The cancellation in the second moment}\label{inw:46}\label{sec:integer-current}
\subsection{Active and permanent channels}\label{inw:46.1}\label{sub:integer-current-1}

The cancellation is in \eqref{eq:G20} below. At the integer exponent two the drift estimate for a row power separately loses its strictly negative term. We separate active and permanent destinations and keep a negative square in the second moment. This yields an estimate with rate \(C/u\) using ordinary commutators. No displacement bound for the permanent outputs at positive time is assumed.

Work on the stopped positive absorbing solution with the original Gaussian increments and marks exposed as in Section~\ref{sec:exposure}. Use \(\beta'=-\beta,\ \ell^2=u/\beta,\ \mathcal V_0=L^2\) for the number of sites. Put
\[
\nfit{
\nu=\operatorname{diag}G,\quad y=\Im\nu,\quad R=[\sqrt{\beta y}],\quad
 G=(H-E-\beta[\nu]-i B^t B)^{-1},\quad
 T=\binom R B G (R\ \ B^t),\quad C=T_{AA}.
}
\]
\(A\) denotes active indices. The other rows are fixed real point contacts, including the uniform regularizer. Write \(P_0\) for these permanent indices. In this section \(T\) denotes a matrix and \(t_f=32u^{.9}\) the end time. \(H\) has real diagonal noise \(\sqrt\beta\,dW\) after admission at \(i_0=t_f/\log u\). Define \(s_j^2=\beta y_j^2=u c_j\) on \(A\), \(\Upsilon=\sum_A s_j^2\). We have
\[
T=T^t,\quad T^*T=TT^*=\Im T,\quad \|T\|\le1,\quad
 \sum_a|T_{aj}|^2=s_j^2\quad(j\in A).
\]
Take a real chord \(f\), use every site's label on all its copies, set \(\partial X=[f,X]\), \(r_{aj}=f_a-f_j,\ w_{aj}=|T_{aj}|^2\), and \(\pi_{ja}=w_{aj}/s_j^2\). For \(j\in A\) let
\[
a_j=T e_j/s_j,\quad m_j=\sum_a\pi_{ja}r_{aj},\quad
 V_j=\sum_a\pi_{ja}r_{aj}^2,\quad U_j=\sum_a\pi_{ja}r_{aj}^4.
\]
Extend \(V,m\) by zero at permanent indices. Define
\[
\nfit{
E_2=\|\partial T\|_{\rm HS}^2,\quad M_4=\|\partial^2 T\|_{\rm HS}^2,\quad
 N=\sum_A s_j^2 V_j^2\le M_4,\quad Z_*=\sum_A s_j^2 m_j^2 .
}
\]
Call the drift \(\mathfrak D\). Our claim is that for fixed constants \(K_1,K_2,C_1\), on the stopped path
\begin{equation}
\fit{
\mathfrak D\left(\frac{N+K_1\ell^2 E_2+(K_2/u)M_4}{\ell^2}\right)
 \le\frac{C_1}{u}\left(
 \frac{N+K_1\ell^2 E_2+(K_2/u)M_4}{\ell^2}+u\mathcal V_0\right).
}\label{eq:G14}
\end{equation}
With the initial bounds verified in Section~\ref{sub:route-five-2}, this implies
\(\mathbb E{\bf1}_{\mathcal G_{t_f}} E_2(t_f)\le C u\mathcal V_0\).
The same stopped estimate works on a clock of bounded length in units of \(u\), if its inputs hold throughout that interval.

\subsubsection{Inputs}\label{inw:46.1.1}

Use active field norms in \(L^p(c)\) and vector norms \(\|q\|_{p,c}=\|q/\sqrt c\|_{L^p(c)}\). The following bounds with fixed constants suffice. Write \(\mathcal Q_{jk}=C_{jk}^2/s_j^2,\ \mathcal S=(I-\mathcal Q)^{-1}\).
\begin{equation}
\fit{
\begin{aligned}
 &\Upsilon\le C_0\beta\mathcal V_0,\qquad
 \|I_A a_j\|_{4,c}+\|I_A T\|_{2\to4,c}+\|I_A T^*\|_{2\to4,c}\le C_0,\\
 &\|\mathcal S\|_{L^2(c)\to L^2(c)}
   +\|\mathcal S\|_{\infty\to\infty}\le C_0,\qquad
                \sum_{a\in A}\pi_{ja}r_{aj}^2\le C_0\ell^2.       
\end{aligned}
}\label{eq:G15}
\end{equation}
Only the first term in the first line involving \(a_j\) and the last estimate are rowwise. The last estimate is important. It includes no permanent destination.

Use the active fourth and mixed bounds, analytic gap and mass upper bounds transferred by harmonic measure with fixed slack. Write \(\Phi_{ja}=C_{ja}/\sqrt{u c_j c_a}\) and \(\rho={\rm dist}/\ell\). Then \(\pi_{ja}=c_a|\Phi_{ja}|^2\) for active \(a\). Each shell of radius \(R'\ge1\) has mass \(O((R')^2)\). Its contribution to the last bound divided by \(\ell^2\) is \(O((R')^{3-2k})\) by the weighted fourth hypothesis. Even \(k=2\) suffices here. The mixed bound on \(C\) gives the two operator bounds by \(I_A TT^* I_A=\Im C\), duality and symmetry. The Hilbert gap and \(\mathcal Q=[1/y]Q[y]\) bound \(\mathcal S\) on fields in \(L^2(c)\). For its supremum bound the density rows of \(\mathcal Q^n\) in \(c\) have second norm \(O(q^{n-1})\) for \(q<1\), using the first row estimate. On a ball of radius \(n^3\ell\) this costs \(O(n^3q^{n-1})\) in first norm. Outside, domination by the killed walk \(\pi|_A\) and its second moment in graph distance give \(O(n^{-4})\). Sum in \(n\). The mass sum follows by counting the diffusion cells. Thus all constants in \eqref{eq:G15} can be taken fixed under the stated real bounds of Proposition~\ref{pr:common} and their harmonic transfer. If only subpower losses are provided, the proof gives corresponding subpower losses in the drift coefficients.

\subsection{Uniform response bounds}\label{inw:46.2}\label{sub:integer-current-2}

All conditional quadratic contractions below are per unit time. For small complex active \(z\) use the coordinates
\[
T(z)=[\sqrt{1+\Im z}]\,\big(T+T[z]T+T[z]T[z]T+\cdots\big)
                    [\sqrt{1+\Im z}],
\]
extending \(z\) by zero at permanent rows. Put
\[
Z_j=dW_j/s_j,\quad d\nu_j/y_j=b_j+v_j dt,\quad
 z=-\xi+(v-\nu/y)dt,\quad \xi=Z-b=\mathcal S Z .
\]
Indeed \(-R[z]R=d(G^{-1})\). Taking the diagonal of the first variation gives \(b=-\mathcal Q\xi\). Taking the drift, using
\(\langle[Z]T[Z]\rangle=[\nu/y]\) on active indices, gives
\[
F_b=\langle[\xi]T[\xi]-[Z]T[Z]\rangle,\qquad
 g_j=(TF_b T)_{jj}/s_j^2,\qquad v=\mathcal S g .
\]
Use \(\Lambda\) for a covariance of \(b,Z\) or \(b,b\), in either order and with any conjugations or bounded linear combinations, and write \(F=\Lambda\circ C\) padded by zeros. Superscript \(t\) is transpose. We have
\begin{equation}
\fit{
\max_j\left(\|\Lambda_{j\cdot}\|_{L^2(c)}
            +\|\Lambda_{\cdot j}\|_{L^2(c)}\right)\le C/u,\quad
 \max_j\langle|b_j|^2\rangle\le C/u,\qquad
 \|F\|+\|v\|_\infty+\|g\|_\infty\le C/\sqrt u .
}\label{eq:G16}
\end{equation}
In fact \(Z\) is white in field coordinates with variance \(1/u\) and \(I-\mathcal S=-\mathcal Q\mathcal S=-\mathcal S\mathcal Q\) has density rows and columns bounded in \(L^2(c)\). This proves the covariance estimates and domination of the covariance of \(\xi\) by \(C[1/s_j^2]\) in counting coordinates. Use the Schur test with weights \(s_j\) for \(F\), then the two unit columns at \(j\) for \(g_j\), and \eqref{eq:G15} for \(v\). We will also use
\begin{equation}
\|\partial F\|\le C\ell/\sqrt u,\qquad
 \|(\Lambda\circ X)T\|_{\rm HS}^2\le (C/u)\|X\|_{\rm HS}^2\label{eq:G17}
\end{equation}
on active \(X\). The first is the same Schur test using the last part of \eqref{eq:G15}, and the second follows by rowwise Cauchy--Schwarz with \(\sum_k s_k^2|\Lambda_{jk}|^2\le C/u\) and the row norms of \(T\).

For \(W=V\) or \(W=1\) on all indices, put \(D_W=\sum_A s_j^2 W_j^2\), \(A_W=\tfrac12\sum_{ij}w_{ij}(W_i-W_j)^2\). Write \(A_V=A_*\) in this section. Then
\begin{equation}
\|F T[W]\|_{\rm HS}+\|[v]T[W]\|_{\rm HS}
             \le C(u^{-1}\sqrt{D_W}+u^{-1/2}\sqrt{A_W}).\label{eq:G18}
\end{equation}
First move \([W]\) to the left of \(T\) with cost \(\|F\|\sqrt{2 A_W}\). By duality in \eqref{eq:G15}, the Euclidean norm of row \(j\) of \(F[W]T\) is at most \(C\|(\Lambda_{jk} W_k C_{jk})_k\|_{4/3,c}\le C s_j\|(\Lambda_{jk} W_k)_k\|_{L^2(c)}\). Sum its square using \eqref{eq:G16} on columns. For \(g\), \(\sum s_j^2 W_j^2|g_j|^2\le\|F_b T[W]\|_{\rm HS}^2\). Apply \(I-\mathcal Q\) to \([W]v\). The commutator error in measure \(s^2\) has squared norm at most \(2 A_W\|v\|_\infty^2\) by Jensen with \(|\mathcal Q|=\pi|_A\). Apply \eqref{eq:G15} and move the weight across \(T\) once more, proving \eqref{eq:G18}.

\subsection{Cancellation at the integer power}\label{inw:46.3}\label{sub:integer-current-3}

Take the part with \(\xi=Z,b=v=0,F_b=0\) before the scalar row-square bracket. The drift of \(w_{ab}\) in this part is
\[
-(\mathbf1_A(a)+\mathbf1_A(b))w_{ab}
       +\sum_{j\in A} w_{aj} w_{jb}/s_j^2 .
\]
Expanding a displacement about \(j\) gives
\begin{equation}
\mathfrak D_{\rm bare}E_2=-2Z_*,
 \qquad
 \mathfrak D_{\rm bare}M_4\le 6N+8\sqrt{N M_4}.\label{eq:G19}
\end{equation}
Indeed the fourth expression at \(j\) is \(s_j^2(6V_j^2-8m_j\mathbb E_{\pi_j}r^3)\) and \(|m_j\mathbb E_{\pi_j}r^3|\le V_j\sqrt{U_j}\). The bare first-order part of \(N\) is
\[
-N+2\sum_{i,j}w_{ij}V_i V_j+4\sum_{i,j}w_{ij} V_i r_{ji}m_j
 = N-2A_*-4B_*+4D_* ,
\]
where \(B_*=\sum_A s_j^2 V_j m_j^2,\ D_*=\sum_{i,j}w_{ij}(V_i-V_j)r_{ji}m_j\). In this calculation the decay on the output cancels the term containing \(r_{ji}^2\) in the convolution, and \(\sum_i w_{ij}r_{ji}=-s_j^2m_j\).

Split \(A_*=A_{\rm aa}+A_{\rm p}\) into active pairs and all other pairs. Thus \(A_{\rm p}=\sum_{j\in A,\,i\in P_0} w_{ij} V_j^2\). Split \(D_*\) the same way. The column \(j\) in it must be active, so a permanent destination contributes only once. Consequently
\[
|D_{\rm aa}|^2\le 2 A_{\rm aa} C_0\ell^2 Z_*,
 \qquad |D_{\rm p}|^2\le A_{\rm p} B_*.
\]
For the first bound use \eqref{eq:G15} on the active part of the displacement. For the second use \(V_i=0\) on permanent rows and bound the remaining displacement sum by \(s_j^2 V_j\). Since \((\ell^2)'=\ell^2\), for \(K_1\ge4C_0+1,\ F_0=N+K_1\ell^2 E_2\) this proves
\begin{equation}
\boxed{\quad
  \mathfrak D_{\rm bare}^{(1)} F_0-F_0
   \le -A_{\rm aa}-\tfrac23 A_{\rm p}-B_*-2\ell^2 Z_* .
       \quad}\label{eq:G20}
\end{equation}
Explicitly the two cross terms cost at most \(A_{\rm aa}+8 C_0\ell^2 Z_*\) and \((4/3)A_{\rm p}+3 B_*\). Estimating the two orientations of the permanent pair together would lose the strict coefficient needed below.

\subsection{Error accounting with a single commutator}\label{inw:46.4}\label{sub:integer-current-4}

The exterior factors in a squared entry are \(1+\Im z_a,\ 1+\Im z_i\). In a row summand of \(N\) the input factor disappears exactly. Through Itô order
\[
\nfit{
\frac{s_i^2({\rm new})}{s_i^2}=(1+dt)(1+\Im z_i)^2,\qquad
 N_i({\rm new})=(1-dt)s_i^2
 \left(\sum_a (1+\Im z_a) r_{ai}^2
       |(a_i+T[z]a_i+T[z]T[z]a_i)_a|^2\right)^2 .
}
\]
The formula uses fixed old \(s_i\) inside \(a_i\). The bracket of the scalar in parentheses is at most \(C U_i/u\). For the output multiplier use \eqref{eq:G16} and Jensen, giving \(C V_i^2/u\). For the internal term put \(q_a=r_{ai}^2(a_i)_a\). Covariance domination and Hölder give
\[
\sum_{j\in A}|(a_i)_j|^2 |(T^*q)_j|^2/s_j^2
 \le u^{-1}\|I_A a_i\|_{4,c}^2\|I_A T^*q\|_{4,c}^2
 \le C U_i/u.
\]
The full scalar bracket thus costs \(CM_4/u\).

We record two product bounds. In both use the Schatten estimate
\[
\|\partial T\|_{S_4}^2\le3\|T\|\,\|\partial^2 T\|_{\rm HS}.
\]
To prove it, replace the last factor of \(\operatorname{Tr}((\partial T)^*\partial T(\partial T)^*\partial T)\) by \([f,T]\) and cycle the trace to move the commutator onto the other three factors. Apply Schatten Hölder with \(4,4,2,\infty\) to each term and divide. Put \(H_j=T[\Lambda_{j\cdot}]T\). Then
\begin{equation}
\sum_{j\in A}s_j^2\|\partial^2 H_j\|_{\rm HS}^2\le C M_4/u.\label{eq:G21}
\end{equation}
For two derivatives on one factor discard the other by contraction and use \eqref{eq:G16} on the covariance column. For a split pair put \(X=\partial T\). In expanding the squared norm of \(X[\Lambda_{j\cdot}]X\), the coefficient after summing in \(j\) of \((X^*X)_{ab}(XX^*)_{ba}\) has modulus bounded by \(C/u\) by Cauchy--Schwarz. Another Cauchy--Schwarz over \(a,b\) gives \eqref{eq:G21}. For
\[
Y=T[v]T,\quad TFT,\quad [v]T,\quad FT
\]
one has
\begin{equation}
\|\partial^2 Y\|_{\rm HS}
    \le C u^{-1/2}(\sqrt{M_4}+\ell\sqrt{E_2}).\label{eq:G22}
\end{equation}
Terms with no derivatives on \(F\) follow by \eqref{eq:G16} and the Schatten estimate. If both hit \(F\), use \eqref{eq:G17} with \(X=\partial^2 C\). A single derivative on \(F\) uses the first bound of \eqref{eq:G17}. The estimate is invariant under transposing the full product.

Here are all contributions beyond \eqref{eq:G19}--\eqref{eq:G20}. In the squared entries the internal drift, external drift and external times internal noise pair against the original entry by one of the four products \(Y\) just displayed or their transposes. This follows by expanding \(T(z)\). The contracted two internal insertions minus \([\nu/y]\) give \(T F_b T\), and an output bracket with the first insertion gives \(F T\). Input transposes are needed only for \(E_2,M_4\) by the preceding exact row formula. For weight \(W=1,V\) their costs with squared displacement are at most
\begin{equation}
C\sqrt{M_4}\|Y[W]\|_{\rm HS}
 \le C\sqrt{M_4}\left(u^{-1}\sqrt{D_W}+u^{-1/2}\sqrt{A_W}\right).\label{eq:G23}
\end{equation}
For fourth displacement use \(\sqrt{M_4}\|\partial^2Y\|_{\rm HS}\) and \eqref{eq:G22}. Pairing two external factors in \(E_2,M_4\) costs \(C\sqrt{M_4\Upsilon}/u,\ CM_4/u\) respectively, because both indices must be active.

It remains to check the squared internal first variation. Subtracting the counted \(Z,Z\) term leaves fixed linear combinations of contractions
\begin{equation}
\sum_{j\in A,i,a} W_i r_{ai}^2
        \overline{T_{aj}T_{ji}}\,(H_j)_{ai}.\label{eq:G24}
\end{equation}
For fourth displacement replace \(W_i r_{ai}^2\) by \(r_{ai}^4\). This latter version costs \(CM_4/\sqrt u\) by \eqref{eq:G21} since
\(\sum_{j\in A,i,a}s_j^{-2} w_{aj}w_{ji}r_{ai}^4\le16 M_4\).
For squared displacement replace \(W_i\) by \(W_j\) at cost at most \(C\sqrt{A_W M_4/u}\) by \eqref{eq:G21} and
\(\sum_{j\in A,i,a}s_j^{-2}w_{aj}w_{ji}(W_i-W_j)^2\le2A_W\).
After this replacement both outer indices range over all rows. Expand \(r_{ai}^2=(r_{aj}-r_{ij})^2\). The pairs at each \(j\) are bounded by fixed multiples of
\[
\nfit{
W_j\left|\sum_{k\in A}\Lambda_{jk}B_{jk}^{(n)}B_{jk}^{(2-n)}\right|,
 \qquad B_{jk}^{(n)}=\sum_a r_{aj}^n\overline{T_{aj}}T_{ak},\quad
 n=0,1,2 .
}
\]
By \eqref{eq:G15} their respective row fourth norms in vector convention are at most \(C s_j\) times \(1,\sqrt{V_j},\sqrt{U_j}\). Hölder with \(2,4,4\) in measure \(c\) and \eqref{eq:G16} bounds their sum by \(C\sqrt{D_W M_4}/u\). This finishes \eqref{eq:G24}.

\subsection{Integration on the stopped interval}\label{inw:46.5}\label{sub:integer-current-5}

Use Young's inequality on \eqref{eq:G23} and \eqref{eq:G24} to spend at most \(A_*/3\) from \eqref{eq:G20}. Since \(\ell^4\Upsilon\le C u\mathcal V_0\ell^2\), the resulting inequalities are
\[
\nfit{
\begin{aligned}
 \mathfrak D F_0-F_0&\le -(1/3)A_*-2\ell^2 Z_*+
                 (C_2/u)(M_4+u\mathcal V_0\ell^2),\\
 \mathfrak D M_4&\le \tfrac12 M_4+C_3 F_0 .
\end{aligned}
}
\]
In the second line spend \(M_4/4\) in \eqref{eq:G19} by Young and use \eqref{eq:G22} and the fourth version of \eqref{eq:G24} for the rest. Taking \(K_2\ge 2C_2+1\) proves \eqref{eq:G14}. At fixed finite dimension localize before the stopped exit, integrate by Gronwall, and drop the nonnegative stopped contributions on failed paths. Fatou removes localization. The initial input \(E_2(i_0)\le C u\mathcal V_0,\ M_4(i_0)\le C\beta_{i_0}\mathcal V_0\ell_{i_0}^4\) follows by the shell sum and the initial point estimates in Section~\ref{sub:route-five-2}. In particular no moment of a putative physical long-distance tail enters \eqref{eq:G14}.

The estimate is on the self-consistent absorbing branch. We next justify its stopping conditions and transfer its conclusion to the unregularized inverse.
\section{The two estimates on incoming energy}\label{inw:47}\label{sec:route-five}
\subsection{Matching the two distributions}\label{inw:47.1}\label{sub:route-five-1}

Use \eqref{eq:G95} of Section~\ref{sec:common-path}. In this section \(T=T_{\rm G}=32P,\ i=T/\log u,\ V=L^2\), and \({\rm i}=\sqrt{-1}\). The later contact removal clock of Section~\ref{sec:experiment} has not started. Take independent reference tiles of pitch \(b_*=P_*\sim100\sqrt M\) on a square of side \(N\), where \(hN\ge e^{c_Nu}\), \(c_N>1\), \(\log N=O(u)\). On each tile let the joint sublaws of the potential divided by \(M^{-1/2}\) and the flag be \(pF_1\,d\Gamma,(1-p F_c)d\Gamma\) in the order presence, absence. Here \(\Gamma\) is product standard real Gaussian, \(p=\sigma=e^{-P}\), \(F_1,F_c\) are the densities of \eqref{eq:P35}, bounded above by \(e^{o(P)}\), and \(D\) equals \(\sigma\) at a present tile center and zero elsewhere.

We have established two facts about this distribution.

\par\smallskip\noindent\(\bullet\)\enspace At \(i\) select the mark and \(\Delta\) independently by tile on the auxiliary square, using only that tile's native observation and independent extra coins. The correction obeys the deterministic bound \(\|\Delta\|_2\le M^{-1/2}e^{-2P+o(P)}\) per tile by \eqref{eq:P36} and physical rescaling on every history and the final joint law of potential and flag per tile is within \(e^{-1024P}\) in total variation of the stated reference law. This is the conclusion of Section~\ref{sec:exposure} with any fixed exponent larger than 1024. The normalized observation has variance \((1-e^{-i})/(1-e^{-T})=e^{-2s}\), leaving independent variance \(1-e^{-2s}\) and \(\log(1/s)=i+O(1)\). Thus \(\sqrt P+u^{.4}\ll\log(1/s)\ll P\). No auxiliary comparison variables from Section~\ref{sec:common-path} are used in the selection.
\par\smallskip\noindent\(\bullet\)\enspace At start of the removal clock, with \(F=(H-E-{\rm i}D)^{-1}\), \(S_0=I+2{\rm i}\sqrt D F\sqrt D\), we have
\begin{equation}
\mathbb E\sum_y (h\,{\rm dist}(o,y))^4 |(S_0)_{yo}|^2
          \le e^{8P+o(P)}\label{eq:G106}
\end{equation}
for each prospective center \(o\), counting zero transmission on absence. Here \({\rm dist}\) is periodic graph distance. This follows from Lemma~\ref{lem:screen}, \eqref{eq:P76}, by equivalence of the lattice metrics.

Both statements concern the tile distribution of \eqref{eq:A2}. We use the early realization only on the auxiliary square and the fourth moment only on the reference torus.

\subsection{Absorbing branch on the native probability space}\label{inw:47.2}\label{sub:route-five-2}

Use the regularized equation
\[
\nfit{
G=(H_t-E+zD-{\rm i}\epsilon I-\beta_t[\nu])^{-1},\qquad
 \nu=\operatorname{diag}G,\quad \epsilon=e^{-u^2},\quad
 H_t=H_t^0+[\Delta],\quad \Im z\le0 .
}
\]
It has a unique positive solution. The map sends the closed product of upper half-disks of radius \(1/\epsilon\) into itself with strictly positive imaginary parts, giving existence by Brouwer. For two solutions divide the equation for their difference by \(\sqrt{y_x y'_x}\) with \(y=\Im\nu\). The absolute row sums after scaling are bounded by the geometric means of the two strictly subunit Ward row sums, since \(\epsilon>0\). This gives uniqueness and, for identical solutions, invertibility of the Jacobian. The solution is smooth in the physical data and holomorphic at finite interior parameters, continuous up to the boundary. At successful real \(z\) the changes from \(\epsilon\) are negligible. Indeed the resolvent, weights, all fixed powers of distances, reciprocal \(y\), and inverse of the Jacobian in sup norm cost \(e^{O_*(u)}\) by \eqref{eq:G95}, the Hilbert gap and dimension. The Newton map with the original inverse Jacobian contracts a ball of radius \(e^{-u^2/2}\). Uniqueness identifies it.

At \(z=-{\rm i}\) and time \(i\), the installation proof of Section~\ref{sub:restart-5} applies directly with \([\Delta]-{\rm i}D-{\rm i}\epsilon I\). The absolute strength of this change per scaled unit square is \(e^{-P+o(P)}\), using \(h^{-2}\epsilon\le e^{-u^2+O(u)}\) and Cauchy--Schwarz for \(\Delta\). Thus the installed solution retains \eqref{eq:G40}, all upper guards and the gap. This uses only the history through \(i\).

For all later times we integrate logarithms on the real boundary. Keep \(\mu_t=\beta_t/u\) fixed per site, \(c=\mu_t y^2\), and use the vector convention \(\|v\|_{a,c}=\|v/\sqrt c\|_{L^a(c)}\). Then for deterministic \(W\)
\begin{equation}
\fit{
\|[W]C\mathbf1_I\|_{4/3,c\to4,c}
       =\|[W]\beta_t G\mathbf1_I\|_{4/3,\mu_t\to4,\mu_t},\qquad
 \sum_a c_a |W_a\Phi_{ax}|^4
       =\|[W]\beta_t G e_x\|_{4,\mu_t}^4/(\beta_t y_x)^2 .
}\label{eq:G107}
\end{equation}
The logarithms on the right are subharmonic by a norming functional and positivity and harmonicity of \(y_x\). The same holds for the upper tests of \(\|Q\|\), empirical errors centered at the full complex \(m_0\), and entries and reciprocal imaginary parts. Test simultaneously over the leg using a boundary bad set defined by failure at any time with fixed slack. Continuity gives measurability using countable times and both grids at changes. There is no union cost over the tests. With boundary law \(dz/(\pi(1+z^2))\), \eqref{eq:G95} and Fubini bound the expectation of the bad mass on \(|z|\le e^{P/8}\) by \(e^{-64T}\). It exceeds \(e^{-32T}\) with probability at most \(e^{-32T}\). Except on probability \(e^{-32T}\), also \(\sup_t\|H_t\|\le e^{O(u)}\) by the Gaussian maximum estimate and the deterministic correction bound. On this event all tested logarithms are bounded above by \(C_*(u^2+\log(2+|z|))\), using \(\|G\|\le1/\epsilon,\ y_x\ge\epsilon/\|G^{-1}\|^2\). Apply the disk mean inequality at the point corresponding to \(-{\rm i}\), capping below at a fixed sufficiently negative constant and using the logarithmic majorant at infinity. The cost outside the successful real set is
\[
O_*((u^2+P)(e^{-32T}+e^{-P/8}))=o(1).
\]
In particular the gap stays strict with fixed slack, and upper cell masses follow from the empirical test. A lower form at the absorbing point is unnecessary.

Admit on \(F_i\) with the installed data and stop at the first exit of the \emph{current absorbing} tests with fixed additional slack. For \(\mathcal G_t\) denoting admission and survival through \(t\), \(\Pr(\mathcal G_T^c)\le e^{-16T}\). The boundary bad set never enters the filtration as an admission or continuation criterion.

Use the four real chord coordinates with radius \(L/(2\pi)\) copied to all channels. In the joined matrix of Section~\ref{sec:integer-current} the active weights sum to \(O(\beta_i V)\) initially. Its active outputs from any normalized active input have fourth displacement \(O(\ell_i^4)\) by \eqref{eq:G107} and the shell sum in \eqref{eq:G15}, with power \(4\) instead of \(2\). For a point input change its charge from \(\beta_i y_x^2\) to \(D_x y_x\). The latter sum is bounded by \(V b_*^{-2} e^{-P+o(P)}=o(\beta_i V)\). Two point legs contribute at most \(V b_*^{-2}e^{-2P+O(i)}\ell_i^4\) by \eqref{eq:G40}, summing the exponential with four powers over unit squares using point separation. Each regularizing leg has squared ratio \(\epsilon/(\beta_i y_x)\le e^{-u^2+O(u)}\) to the active copy. The second moment uses the same comparisons. Hence \(M_4(i)\le C\beta_i V\ell_i^4,\ E_2(i)\le CuV\). On the stopped path \eqref{eq:G107} and the gap imply \eqref{eq:G15}. Use \eqref{eq:G14} and \(T/u=o(1)\), and restrict to the point compression \(S_f=I+2{\rm i}\sqrt D G(T,-{\rm i})\sqrt D\). Since the squared four-coordinate distance is comparable with \({\rm dist}^2\), we have
\begin{equation}
V^{-1}\mathbb E\mathbf1_{\mathcal G_T}
        \sum_{x,y}{\rm dist}(x,y)^2 |(S_f)_{yx}|^2\le C u .\label{eq:G108}
\end{equation}
The drift in \eqref{eq:G14} is taken under the true remaining Gaussian increments from \(i\).

\subsection{Zero height and the physical comparison}\label{inw:47.3}\label{sub:route-five-3}

We now remove the final variance in \eqref{eq:G108}. Write \(V'\) for the volume on either torus. The terminal inverse exists almost surely by the full diagonal monomial and conditional absolute continuity. At zero height \(S_0\) is unitary and at any additional positive height the point compression is contractive. Each compression minus the identity has squared Hilbert--Schmidt norm at most \(4V'/b_*^2\). This deterministic count pays for failures. On \(\mathcal G_T\)
\[
\nfit{
\|S_f-S_0\|_{\rm HS}^2
      \le 4(\beta_T\min y)^{-1}\|\beta_T[\nu]+{\rm i}\epsilon I\|^2
                     \|F\sqrt D\|_{\rm HS}^2
      \le \beta_T e^{o(T)}\operatorname{Tr}\Im F .
}
\]

On both tori the local Gaussian form estimate \eqref{eq:G29} of Section~\ref{sec:restart}, patched by squared cutoffs, gives on a guard \(\mathcal W\)
\[
A_h=h^{-2}(E-H)\succeq c L_h-u^C I ,
\]
where \(L_h\) is the positive scaled lattice Laplacian. The auxiliary \(\Delta\) costs \(o(1)\) in form by point evaluation on each unit patch and its absolute mass there. For the reference torus use local domination on each patch with collar by the Gaussian law and fixed flags of weights \(1,p e^{o(P)}\) on the bounded number of intersecting tiles. Union over \(e^{O(u)}\) patches, choosing an arbitrarily large fixed Gaussian error exponent in \eqref{eq:G28}. The squared-cutoff edge errors cost \(O(1)\) in scaled mass. Thus \(\Pr(\mathcal W^c)\le e^{-32T}\) suffices on both squares. The exponent \(C\) can depend on the final volume multiplier.

For \(\Psi=F\sqrt D,\ X=\|\Psi\|_{\rm HS}^2=\operatorname{Tr}\Im F\), unitarity gives \(\operatorname{Tr}\Psi^* A_h\Psi\le h^{-2}V'/b_*^2\le CV'\) from the equation for \(\Psi\). Delete bonds between rectangles of scaled side comparable to one, lowering the kinetic form. Let \(\Pi_0\) project onto their Neumann modes through \(2(u^C+1)/c\). Summing the excluded high energies gives \(X\le 2\operatorname{Tr}\Pi_0\Im F+C' V'\) on the guard. The cosine eigenvalues give \(u^{O(1)}\) modes per rectangle. Drop the guard on the projected positive terms and average the scalar Gaussian shift of the \emph{whole rectangle} on each basis pairing. Conditional on the orthogonal increments, exterior and auxiliary past, the standard deviation is \(\asymp h^2e^{-i/2}/\sqrt u\). On the reference side first dominate the bounded number of intersecting tiles as above with the flags fixed, obtaining \(\asymp h^2/\sqrt u\). The Lebesgue integral of each imaginary pairing is at most \(\pi\) by closing the rectangle Schur inverse in the lower half-plane with a positive regularizer, then Fatou. The \(O(V'h^2)\) rectangles cancel the high density. Thus
\begin{equation}
\fit{
(V')^{-1}\mathbb E\mathbf1_{\mathcal W} X
      \le \begin{cases}
           e^{i/2+o(P)}&\text{auxiliary},\\
           e^{o(P)}&\text{reference}.
           \end{cases}
}\label{eq:G109}
\end{equation}
Averaging per site before projecting would fail at the free edge.

With \(R_*=h^{-1}e^{T/4}\), the weighted squared error between \(S_f\) and \(S_0\) per auxiliary site up to distance \(R_*\) on the two guards is at most \(e^{-T/2+o(T)}\) in expectation by \eqref{eq:G109}. Off the guards charge \(4R_*^2/b_*^2\le C e^{T/2}\) for \(S_0-I\). This proves the unrestricted short estimate on the auxiliary torus from \eqref{eq:G108}. At additional height \(a=h^2e^{-3T/4}\) define \(S_a\) by replacing \(F\) by \(F_a=(F^{-1}-{\rm i}a I)^{-1}\). Then \(\|S_a-S_0\|_{\rm HS}^2\le4aX\) by Ward. The same discrepancy on each torus between \(S_a\) and \(S_0\) costs at most \(e^{-T/4+o(T)}\), also per fixed tile divided by \(b_*^2\) by invariance of the unconditional tile laws.

For each reference tile \(I\) couple all complete tiles meeting the central square of side \(L/2\) to an auxiliary sample. This costs at most \(e^{12T-1024P+o(T)}=e^{-20T+o(T)}\) in mismatch probability. On agreement and \(\mathcal W\) for both fields the estimate \eqref{eq:G40} at extra height \(a\) holds in operator form with slope \(q'=u^{-C'}e^{-3T/4}\) in scaled distance and prefactor \(h^{-2}u^C e^{3T/4}\). Indeed the imaginary part bounds the mass by the solution and source form norms times \(e^{3T/4}\), the displayed kinetic inequality bounds the gradient, and conjugating hopping costs \(O(q'+(q')^2)\) in form norm. Use an identification equal to one on the middle half of the common square and zero outside. The hopping commutator on the collar and the two resolvents cost \(C h^{-4}u^{C''}e^{3T/2-c h q' L}\) for the compared central inputs and outputs. This beats arbitrary factors \(e^{O(u)}\) since \(hL\sim e^{5T}\). The same deterministic count handles failed guards or coupling. Hence the expected squared discrepancy between auxiliary \(S_a\) and reference \(S_0\) weighted by \({\rm dist}^2\) up to \(R_*\), for inputs on \(I\) divided by \(b_*^2\), is at most \(e^{-cT}\). The short estimate therefore holds on the reference torus. No coupling cost is multiplied by \(N^2\).

\subsection{Reference tail and box}\label{inw:47.4}\label{sub:route-five-4}

The fourth moment per lattice site in lattice units is at most \(b_*^{-2}h^{-4}e^{8P+o(P)}\le h^{-2}e^{8P+o(P)}\) by \eqref{eq:G106}. The omitted second moment beyond \(R_*\) costs at most \(e^{-8P+o(P)}\). Define \(X_I\) as the reference second moment from \(I\) per tile area and \(Y_I\) as the coupled auxiliary version for \(S_a\) truncated at \(R_*\). By Cauchy--Schwarz on the difference of squared norms and the tail bound,
\[
\mathbb E|X_I-Y_I|\le e^{-c'T},\qquad
        \mathbb E Y_I\le Cu,\qquad Y_I\le C e^{T/2}.
\]
Use independent coupling kernels given the reference sample and independent fillers for each comparison. Variables \(Y_I\) for disjoint side \(L\) neighborhoods are independent. The standard deviation of their average on a square of side \(l_0=\lceil h^{-1}e^u\rceil\) enlarged to whole tiles is at most \(Ce^{T/2}L/l_0=e^{-u+O(T)}\). The relative enlargement is \(O(b_*/l_0)\). Use nonnegativity at the boundary and the expected absolute comparison. Passing to the comparable doubled chord of Section~\ref{sec:experiment} and \(u\le K=Md+\log M\le4\pi u\) yields
\begin{equation}
\fit{
\boxed{\quad
  \bar f(0)\le C_{\rm in}K,\qquad
  \mathbb E\left(l_0^{-2}\sum_{x\in{\rm box}}d_x(0)-C_{\rm box}K\right)_+
                  \le e^{-c''T}\le K^{-500}.
 \quad}
}\label{eq:G110}
\end{equation}
The two leading constants come from the real evolution and the current estimate. The choice of the fixed volume and removal multipliers affects only errors tending to zero. This proves \eqref{eq:A5} and completes the proof of Proposition~\ref{pr:initial}.\hfill\(\square\)

\par\Needspace{.69\textheight}\bigskip\bigskip\edgepart{Removal of the absorbers and spatial decay}\label{part:8}
\section{The generator of the removal process}\label{inw:48}\label{sec:clock}
We now work with the law of Section~\ref{sec:experiment} on the full
reference torus. The removal process uses time \(s\in[0,T]\) with
\(T=C_TK\). In particular \(T_{\rm G}\) no longer enters the estimates.
We will prove the following step.

\begin{proposition}[Displacement after removal]\label{pr:decay}
For each \(\varepsilon_0>0\) one can fix \(C_T\), then
\(C_N\ge100(4+C_T)\), such that for sufficiently large \(K\)
and then all sufficiently large finite copy counts,
\begin{equation}\label{eq:finish}
                            \bar f(T)\le\varepsilon_0.
\end{equation}
\end{proposition}

Only Proposition~\ref{pr:initial} and the structure of the removal
process are used to prove this proposition. A key issue is that the
angular estimate \eqref{eq:A3} allows us to average the entire tile,
while the test of excessive displacement will be chosen using the
trajectory on the entire torus. We apply the angular estimate at
deterministic times and transfer it to a different weight using
the generator. A positive observable pays for this weight. We
insert the selection only after compensating the jumps.
The second change concerns length scales. We keep a continuum of
offsets in a logarithmic length profile and perform one of the
integrations before counting the possible crowded regions.
The proof occupies Sections~\ref{sec:clock}--\ref{sec:decay}.
The last three sections convert the result into \eqref{eq:upper}.
Write \(n=n_{\rm cp}\) in limits and \(o_n(1)\) for errors which
vanish at fixed finite inputs as \(n\to\infty\). We use the
single-copy identities of \cite[\S\S~37.2.1--37.2.3, (37.3)--(37.7)]{bulk}.
Indeed a column of strength \(a_i\) splits isometrically into
columns of strengths \(b\) using the coefficients \(\sqrt{b/a_i}\).
On the orthogonal complement the scattering matrix is the identity.
Closing one ordinary column changes its part of the pencil by
\((y+ib)e_i e_i^\top\). With reflection \(s_0=1+2ibG_{ii}\),
the coefficient in the update of every surviving pair of entries is
\(\gamma=z/(1-s_0z)\), \(z=(y+ib)/(y-ib)\). This follows by rank-one
inversion. We put the update equal to zero for a decoupled column.
Its phase law is the cutoff of the uniform law on the circle, with
\(b/A_*\le\sigma/A_*=o(1)\). The estimates of the deleted arc
in the proof of \cite[(38.25)]{bulk} thus have uniform constants.
We always use the actual mean \(\mu_i=\E_y\gamma\).
The residual fraction is positive and \(\tau\le e^{-2T}\).

\subsection{What may be conditioned on}\label{inw:48.1}\label{sub:clock-1}

We use the doubled chord data \(x_i=(N/\pi)(\cos(2\pi i_\nu/N),\sin(2\pi i_\nu/N))_{\nu=1,2}\). For any real vector data, with \(X=[x]\) acting coordinatewise, define
\[
Y=SXS^*-X,\qquad D_i=Y_{ii}=\sum_j W_{ij}(x_j-x_i),\qquad
 d_i=\sum_j |Y_{ij}|^2=\sum_jW_{ij}|x_i-x_j|^2 .
\]
Here \(W_{ij}=|(S-I)_{ij}|^2\), including diagonal terms. The row identity follows by multiplying the commutator by \(S^*\). All quotients at zero aperture are set to zero. The formulas extend to real Hilbert data by their Gram matrices.

There is a single process, including the initial field and all the shifts. Use its natural filtration, revealing the mark data at time zero, a shift at its clock jump, and no future clock or shift. At a deterministic time fix statuses and all other tiles, including their old shifts. A source at another present site \(k\) is a deterministic passive column in this conditioning. The transmitted amplitude squared to \(i\) is \(W_{ik}=4a_i a_k|G_{ik}|^2\). Leave the old shifts at \(i\) unconditioned. Use \eqref{eq:A3}, multiply by the deterministic squared distance, and sum. This includes the residual-only status. Copy fractions sum to at most one. For the trace energy \(d=\sum d_i\) of physical chords, with \(V=N^2\), writing \(\bar f=\mathbb E d/V\), the single-contact trace identity
\cite[Lemma~3.3]{OpenAI}, with the closing coordinate translated to zero, gives
\[
\bar f'\le4u^{-600}\bar f+O(N^{4-D}).
\]
Here the linear term paired with the old unitary costs \(4|\mu_i|p_i d_i\), the last term is \(-2|\gamma|^2 p_i^2|D_i|^2\). Since \(\bar f(0)\le C_{\rm in}K\) and \(T=C_T K\), Gronwall's inequality gives \(\mathfrak f:=\sup_{s\le T}\bar f(s)=O(K)\). If \(\bar f\) ever drops below \(\varepsilon_0/2\), this already proves \eqref{eq:finish}. Otherwise, with \(D\) sufficiently large, at every deterministic time we have
\begin{equation}
\mathbb E\sum_i(|\mu_i|+m_i+\mathbf1_{A_*|G_{ii}|\le u^{604}})d_i
 \le\epsilon\mathbb E d,\qquad \epsilon=K^{-400}.\label{eq:C1}
\end{equation}
Use \(m_i=|F_i|^2,\ F_i=(\mathrm i+\ell G_{ii})^{-1},\ \ell=\xi A_*\) with the fixed small \(\xi\) of \cite[(41.10)]{bulk}. In particular \cite[(41.9)]{bulk} holds with \(\sqrt{\kappa_c}=A_*K^{-401}\). We never apply \eqref{eq:C1} conditional on an event defined by the trajectory.

Write \(C_{ij}=\sqrt{a_i a_j}G_{ij}\), \(A_i=\sum_j|C_{ij}|^2=\Im C_{ii}\), \(\alpha_i=4A_i,\ W=4|C|^2\) entrywise, \(P_{ij}=W_{ij}/\alpha_i,\ e_i=d_i/\alpha_i\). A copy has fraction \(p_i=b_i/a_i\), and all ordinary copies at \(i\) have fraction \(\omega_i\). Take \(n\) so large that \(p_i\le1/32\) even at the residual floor. Up to time \(T\), except with probability \(V\exp(-ne^{-T}/8)\), every present site has at least \(ne^{-T}/2\) ordinary copies and \(1-\omega_i\le 4e^{-T}\). Constants in generator estimates are uniform in \(n\). All count errors below tend to zero for fixed \(K,N,T\) before any choice of random event.

\subsection{Transfer in the generator}\label{inw:48.2}\label{sub:clock-2}

For any fixed vector data write \(d_i=\sum_k W_{ik}|x_i-x_k|^2\) in this section. Set \(v_{ij}=|C_{ij}|^2/(A_iA_j)\), \(\phi_j=\ell\Im G_{jj}|F_j|\), and
\[
{\cal H}=\sum_jm_jd_j,\qquad
 {\cal R}=\sum_{v_{ij}\phi_j\le1/8}\omega_i m_j W_{ij}e_i .
\]
The factor \(e_i\) here depends on the tile at \(j\). Thus
\eqref{eq:A3} cannot be applied with this additional weight.
Instead use the pointwise generator inequality of
\cite[(41.11)--(41.15)]{bulk}. The variables are exactly those of
\cite[(41.10)]{bulk}, with the angular regularity threshold there
a fixed sufficiently large number, independent of the exponent
\(B_0\) of Section~\ref{sec:experiment}. Its proof requires contraction of \(C\),
the single-copy rule with its actual even cutoff, and
\(p_i\le1/32\). Indeed adding absorption \(\ell\) at \(j\)
replaces \(g=G_{ii}\) by \(g'\) satisfying
\[
|g'-g|=v_{ij}\phi_j\Im g,\qquad |F_j|\,|g|\le2|g'|.
\]
Consequently the signed-mean comparison there bounds
\(|F_j||\mu(g')-\mu(g)|\) by \(C|F_i|\min(1,v_{ij})\).
It is precisely the positive square in the drift of the modified
transmission that gives the restricted sum \(\mathcal R\).
No spatial scale or lower bound on the total number of marks
is used. We obtain
\begin{equation}
\fit{
{\cal L}{\cal H}\ge c{\cal R}-C{\cal H},\qquad
 V^{-1}\!\int_{s_0}^{s_1}\E({\cal H}+{\cal R})\,ds
 \le C\epsilon(1+T)\mathfrak f .
}\label{eq:C3}
\end{equation}
For the second inequality integrate the first one for physical
chords and apply \eqref{eq:C1} at deterministic times, including \(s_1\).

\subsection{Frozen estimates used in the argument}\label{inw:48.3}\label{sub:clock-3}

The aggregate variations for the data above are
\[
\nfit{
Z_0=\sum_i Z_i(X),\quad Z_i(X)=|D_i|^2/\alpha_i,\qquad
 Z_1=\sum_{ik} h_{ik}|Y_{ik}|^2,\qquad
 Z_+=\sum_{ijk}\alpha_j\frac{u_{ij}u_{jk}}{1+u_{ij}+u_{jk}}|Y_{ik}|^2 ,
}
\]
where \(q_{ij}=u_{ij}=W_{ij}/(\alpha_i\alpha_j)=v_{ij}/4\) and
\(h_{ij}=q_{ij}/(1+q_{ij})\). Aggregate indices may coincide.
Use the frozen generator inequalities of
\cite[(41.16)--(41.25), (42.12)]{bulk} for distinct ordinary
copies, retaining the residual in the row sums. Indeed, a copy
above \(i\) has aperture \(p_i\alpha_i(1-p_i W_{ii}/\alpha_i)\)
and energy \(p_i d_i\). The deleted phase density has width
\(O(b_i/A_*)\) and Lipschitz bound \(O(A_*/b_i)\), with
\(b_i/A_*=o(1)\) for the individual strength \(b_i\).
Together with \(p_i\le1/32\) these give the arc estimates there.
The angular errors are precisely those of \eqref{eq:C3}.

\subsection{Spherical tests}\label{inw:48.4}\label{sub:clock-4}
Let \(\mathcal B=K^4,\ H=\log\mathcal B,\ R_l=2^l\).
For a deterministic nondecreasing integer curve \(0\le b(s)\le m\)
with \(b(s)-b(v)\le2(1+s-v)\) for \(v\le s\), put
\(r(s)=2^{\lceil C_4 H^2\rceil}R_{b(s)}\).
We use stereographic projection, as in
\cite[Appendix~A]{FrankLieb} and \cite[\S~42.1.1]{bulk}.
Let \(x\) be a continuous torus center with doubled chord data \(X_x\), set \(v=(X_i-X_x)/R_l\), and take
\[
f_{R_l,x}(i)= c_{R_l}\frac{(2v,1-|v|^2)}{1+|v|^2},\qquad
 \lambda_{R_l}(x-i)=\frac{4c_{R_l}^2}{R_l^2(1+|v|^2)^2}.
\]
Normalize the latter to mass one under Lebesgue measure \(dx\) of total mass \(V\). Let \(K_{m,l}\) convolve the kernels with indices \(l+1,\ldots,m\), with the empty convolution the identity, and \(P_m=K_{m,-1}\). Define \(Q_m,Z_m\) by convolving \(\sum_i d_i(f_{R_m,x}),\sum_i Z_i(f_{R_m,x})\) respectively with \(P_{m-1}\). Write \(B_{m,l}=Q_m-K_{m,l}*Q_l\) and \(Z_{m,>}\) for \(Z_m\) with only \(e_i\ge\mathcal B^{102}R_{b(s)}^2\) retained. In the left side of \eqref{eq:C9} below, a row is selected when \(e_i(s)\ge r(s)^2\). The subscript \(\ge\) specifies that we restrict \(Z_0,Z_1,Z_+\) respectively to one selected row, at least one selected endpoint and both endpoints selected. We will give the additional estimate for selecting the middle index at the end of the argument. Selection always uses the physical chords. Use the Hilbert data \(X'_y:x\mapsto f_{R_m,x}\) at scale \(R_m\) centered by \(g*P_{m-1}\) of \cite[(42.13)]{bulk}, \(g\) a probability density bounded by \(C/L_0^2,\ \mathcal B^{100}R_m\le L_0\le N\). The sphere identity in \cite[(42.2)]{bulk} and Cauchy--Schwarz give \(\int_y d'_i\,dy\le d_i\) for physical chords. For any events \(\mathcal A_y\), write \(\langle\cdot\rangle=V^{-1}\int_y\mathbb E[\mathbf1_{\mathcal A_y}\cdot]\,dy\). 

\subsection{Variation on a selected interval}\label{inw:48.5}\label{sub:clock-5}
We apply the proof of \cite[\S\S~42.3--42.4, (42.18)]{bulk}
with polynomial precision in place of the larger parameter there.
In the notation of \cite[\S~42.4]{bulk} only, take
\(C_0=1,C_1=2,C_2=100,C_3=102\),
\(P_{\rm err}=10,D_{\rm v}=25\), and the present \(\mathcal B\).
Here are the precision checks. We have
\(T,\log N,\mathfrak f\le\mathcal B\) and
\(\epsilon(1+T)\mathfrak f=o(\mathcal B^{-13})\).
Use the successive thresholds \(r_j=r\mathcal B^{-25j}\),
\(0\le j\le J=\lceil25\log_2\mathcal B\rceil\).
Fix \(C_4\) so that \(r_J\ge\mathcal B^{127}R_{b(s)}\).
All these curves satisfy the same speed bound.
Fix a deterministic \(t\le T\). On each ordinary copy over \(i\)
use the score in \cite[\S~42.3.2]{bulk} at level \(j\).
It is one when \(e_i(s)\ge r_j(s)^2\), decays exponentially
at rate \(C_5\) from the last such visit and is zero before the
first visit. The scores increase with \(j\). At consecutive levels
choose \(\eta\) in \cite[(41.25)]{bulk} small enough to give the
factor \(1/2\) on the next triple term.

In \cite[(42.17)]{bulk} discard the event in the nonnegative
errors. Integration over centers followed by \eqref{eq:C3}
bounds the angular terms by \(C\epsilon(1+T)\mathfrak f\).
For the permuted term, a copy whose next score is below one
has physical second moment below \(r_{j+1}^2\).
Thus \cite[(42.15)--(42.17)]{bulk} charge at most
\(CT\mathfrak f(r_{j+1}/r_j)^2\).
The small-sphere terminal cost and the low centroid cost in
\cite[\S\S~42.4.2--42.4.3]{bulk} are together at most
\(C(1+\log N+T)\mathfrak f\mathcal B^{-50}\).
The scores are frozen at their left limits. Compensate first,
then multiply by the event, bounding the absolute martingale cost by
\[
 C(R_m/L_0)\sqrt{(1+\log(L_0/R_m))T\mathfrak f}
       =o(\mathcal B^{-20})
\]
by \cite[(42.14)]{bulk}. Hence every error in the recursion
following \cite[(42.19)]{bulk} is \(O(\mathcal B^{-13})\)
apart from the copy error. The recursion ratio is \(1/2\) and
\(2^{-J}T\mathfrak f\le\mathcal B^{-23}\).
Passing to aggregate labels by \cite[\S~41.2.5]{bulk} gives
\begin{equation}
\fit{
\int_0^t\!\langle Z'_{0,\ge}+Z'_{1,\ge}+Z'_{+,\ge}\rangle ds
 \le C\langle g*B_{m,b}(t)\rangle+
      C\int_0^t\!\langle g*Z_{m,>}\rangle ds+\mathcal B^{-10}+o_n(1).
}\label{eq:C9}
\end{equation}
The selected physical rows have \(e_i\ge r^2\) hence top score one. Passing from copies to the aggregate variations of \cite[(41.8)]{bulk} costs a bounded factor, since on the count event at least \(3/8\) of ordered triples of ordinary copies above any three sites are distinct and \(\omega_i\ge1/2\). The exceptional event costs \(o_n(1)\) uniformly. As at the end of \cite[\S~42.4.3]{bulk}, middle indices with \(e_j\ge\mathcal B^{2D_{\rm v}}r^2,\ D_{\rm v}=25\), can also be included. A low endpoint \(k\) has integrated \(\sum_i|Y'_{ik}|^2\le r^2\alpha_k\) and the triple coefficient is bounded by \(\alpha_j u_{jk}\), so the extra cost is at most \(2T\mathfrak f\mathcal B^{-50}\).

Finally, in \cite[(42.5)]{bulk} the drift is \(-2Z_m\) up to the sum of \((|\mu_i|+1-\omega_i+p_i)d_i(f_{R_m,x})\) convolved as there, by the trace square and the aperture identity. Its expected integrated spatial \(L^1\) cost is \(O((\epsilon+e^{-T})T\mathfrak f)+o_n(1)\). The bracket is bounded by \(C Z_m\) by radial projection on the sphere, and jumps are bounded. The sharper smoothed martingale cost above applies to \(g*Q_m\). Initially \(Q_m\le P_m*d_\bullet\) by the arithmetic--geometric mean. For \(R_m\ge l_0\) averaging the right side in boxes costs a fixed factor by translation comparability of \(\lambda_{R_m}\), whose lattice sum is bounded. With \eqref{eq:A5}, every selected event of space-probability \(p_1\) therefore satisfies
\begin{equation}
\langle g*Q_m(t)\rangle +2\int_0^t\langle g*Z_m\rangle ds
 \le C C_{\rm box} Kp_1+O(\mathcal B^{-15})+o_n(1).\label{eq:C10}
\end{equation}
This is the form of \cite[(42.20)]{bulk} used below. All bounds are uniform over deterministic parameters. They allow integration in the offset on one trajectory.
\section{Two entropy estimates}\label{inw:49}\label{sec:entropy}
Throughout this section \(\mathcal B=K^4,\ H=\log\mathcal B\)
and \(\mathscr D=\int_0^T\bar f(s)\,ds=O(K^3)\) for large \(K\)
at fixed multipliers. All bounds are uniform on deterministic
time intervals starting at zero. The right endpoint can depend
on a deterministic dyadic index.

\subsection{A prefix estimate}\label{inw:49.1}\label{sub:entropy-1}

Let \(F_l^*\) be the part of \(Z_l\) with \(e_j\ge\mathcal B^{-100}R_l^2\), and \(J_l^*=\int_0^\cdot F_l^*\). For \(0\le k<n,\ R_n\le N,\ n-k=\lceil2G\log_2\mathcal B\rceil,\ G\ge500,\ g_k=\lambda_{R_k\mathcal B^G}\), take a deterministic prefix ending at \(s_k\). Suppose
\[
V^{-1}\int \mathbb E(g_k*J_k^*(s_k)-h)_+\le r_0,\qquad 0<h\le C_{\rm ht}D,\qquad D>0 .
\]
Define
\[
 q_j(R)=\sum_l P_{jl}\min(1,r_{jl}^2/R^2),\qquad
 \mathcal N_i(R;A,a)=\sum_{j:\,r_{ij}\le AR,\ q_j(R)\ge a}\alpha_j .
\] For fixed \(A,a\) and sufficiently large \(C_{\rm ap}=C_{\rm ap}(A,a,C_{\rm ht})\),
\begin{equation}
\fit{
\begin{gathered}
V^{-1}\int_0^{s_k}\mathbb E\sum_i R_n^2\alpha_i q_i(R_n)^2
                  \mathbf1_{\mathcal N_i(R_n;A,a)>C_{\rm ap}D}\,ds
 \\ \le C(r_0+e^{-cD}+\sqrt{K e^{2K}}/R_k+
                  (\mathcal B^{-50}+\epsilon+e^{-T})\mathscr D)+o_n(1).
\end{gathered}
}\label{eq:C11}
\end{equation}
In all error symbols \(o_n(1)\) the limiting variable is the number of copies.

Use \cite[(43.3)--(43.9)]{bulk} with \(H=h\) there and
\(\mathcal B=K^4\). The proof through (43.8) needs only the
low-row factors \(\mathcal B^{-50},\mathcal B^{-100}\), the
fixed minimum gap for the aperture test and
\(R_k\mathcal B^G\le R_n\). Its bounded jumps and squared rates
come from \cite[(42.4)--(42.6)]{bulk} with \eqref{eq:C1} and
the original full-horizon count estimate. In particular, for each
low row
\[
 |Z_j(f_{R_l,x})-\lambda_{R_l}(x-j)Z_j(X)|
       \le C\mathcal B^{-50}\lambda_{R_l}(x-j)d_j .
\]
The initial error in (43.8) is
\(O(\sqrt{K e^{2K}}/R_k)\) by \cite[(42.8)]{bulk} and
\eqref{eq:A4}--\eqref{eq:A5}.
In the last step following \cite[(43.9)]{bulk}, replace
\(D_H\) by \(D\). Only \(h\le C_{\rm ht} D\) is needed to absorb
the deterministic term on a crowded center. The exponential
moment in (43.8) then gives \(Ce^{-cD}\), and the remaining
errors enter linearly. This proves \eqref{eq:C11}.

\subsection{The two logarithms}\label{inw:49.2}\label{sub:entropy-2}

In this section \(q_{ik}=W_{ik}/(\alpha_i\alpha_k),\ h_{ik}=q_{ik}/(1+q_{ik})\). Write \(g_i=(g*P_m)(y-i)\) with \(g=\lambda_{L_0}*\pi,\ R_m\le L_0\), where \(\pi\) is a deterministic probability measure. For a deterministic absolutely continuous \(b\) take
\[
w(r)=r^2\psi(\log_2 r-b(s)),\qquad D_w=\sum g_i W_{ik}w(r_{ik})
\]
with \(|b'|\le\nu,\ \mathrm{Lip}(\log\psi)\le\beta\le(\log 2)/4,\ 0<\psi\le1\), and \(w(0)=0\). Denote time integration with the selected event and normalized expected spatial measure by brackets. With the deterministic positive physical threshold \(r_*(s)\), let
\[
\nfit{
\Delta=\sup_{s,\, r>0}\psi_s(r)\{\min(1,r/R_m)+\min(1,r_*(s)/r)\},
 \quad \psi_s(r)=\psi(\log_2 r-b(s)),\quad
 \xi=\sup_{s,\,r\ge L_0}\psi_s(r)\le\Delta,
}
\]
where the time ranges over the tested prefix and \(b(s)\le\log_2 L_0\). Use \(b_{\rm init}=V^{-1}\mathbb E\sum W_{ik}(0)w_0(r_{ik})\).

We verify the following bounds with constants independent of the clipping level. Use \(\ell_A=\log(2+A)\), \(a_{ij}=h_{ij}+1/A\), and the two positive logarithmic losses of \cite[(43.10)]{bulk} with one-sided weights,
\[
\nfit{
\Pi_A=\sum_{jik}\alpha_j P_{ji}P_{jk}g_i
 \left\{w(r_{ik})\log_+\frac{\min(a_{ij},a_{jk})}{a_{ik}+a_{ij}a_{jk}}
       +w(r_{ij})\log_+\frac{a_{ij}}{a_{jk}}\right\}.
}
\] Then
\begin{equation}
\fit{
[\Pi_A]\le C(1+\ell_A\beta(1+\nu))[D_w]
       + C\ell_A\{ b_{\rm init}+\Delta\mathscr D
                 +\sqrt\epsilon\,\mathscr D+\sqrt{\Delta\mathscr D}\}+o_n(1).
}\label{eq:C12}
\end{equation}
For each \(j\), let \(R_j\) be arbitrary, even after inspection of the trajectory. Denote by \(\mathcal W_\vartheta\) the sum of \(g_j W_{ji}w(r_{ij})\) over
\(q_j(R_j)\ge a,\ cR_j\le r_{ij}\le C_0R_j,\ \max(q_i(R_j),h_{ij})\le\vartheta\).
For fixed \(a,c,C_0>0\), \(\ell=\log(1/\vartheta)\ge1\),
\begin{equation}
\fit{
\begin{gathered}
[\mathcal W_\vartheta]\le C_{a,c,C_0}\left\{
   (\ell^{-1}+\beta(1+\nu))[D_w]+\sqrt{[D_w][Z'_{\psi,\ge}]}
     \right.\\ \left.\hspace{5em} +b_{\rm init}+(\Delta+e^{-T}+\sqrt\epsilon)\mathscr D+
         \vartheta^{-2}\sqrt{\Delta\mathscr D}\right\}+o_n(1).
\end{gathered}
}\label{eq:C13}
\end{equation}
Here \(Z'_{\psi,\ge}\) is \(Z'_{0,\ge}\) with the additional row multiplier \(\sum_i P_{ji}\psi_s(r_{ij})\) at \(j\), with the zero length omitted. This particular multiplier is needed when integrating the offset.

To prove \eqref{eq:C12}, apply \cite[(43.10)--(43.12)]{bulk} with its
\(G=g*P_m\), which is \(\lambda_{L_0}\) convolved with a
probability measure, \(1\le R_m\le L_0\le N\).
The one-sided form there uses the same two ordered draws and
the same second logarithm as \(\Pi_A\). The error
\(\mathscr E\) in that result is bounded by
\[
V^{-1}\int_0^T \E\sum_j\omega_j|\mu_j|d_j\,ds
       \le\epsilon\mathscr D
\]
by \eqref{eq:C1}, and \(\xi\le\Delta\). The statement with the maximum
instead of the sum in \(a_{ij}\) is included there.
For \eqref{eq:C13} use \cite[(43.21)--(43.22)]{bulk} with
the same \(g\), deterministic positive \(r_*\), the physical row
threshold, and the Hilbert data from Section~\ref{sub:clock-4}. Its hypotheses
on the logarithmic slope, monotonicity of the weight and speed
are precisely those above. In particular it allows the \(R_j\)
to depend on the whole trajectory. Both applications are at a
deterministic terminal time with the original full horizon for the
count bound. Integrating the conditional squared-jump rates of
\cite[(43.18), (43.20) and (43.31)]{bulk} and applying the martingale isometry
give unconditional second moment bounds. These allow the event to be used in the final integral without conditioning the
clock on its outcome.
\section{Reduction of the mean displacement}\label{inw:50}\label{sec:decay}
\noindent\textbf{Proof of Proposition~\ref{pr:decay}.}
We use \eqref{eq:C1}--\eqref{eq:C10} and the three estimates \eqref{eq:C11}--\eqref{eq:C13} on the law
of Section~\ref{sec:experiment}. The order of the quantifiers matters here.
We choose a schedule of deterministic thresholds which allows
the logarithmic range to be traversed in time \(O(K)\) with
only polynomial precision in the estimates for the displacement.
Put \(B_*=\mathcal B=K^4,\ h=\log B_*\) locally, and \(\nu=1/16\). Use the nondecreasing random fields \(A_k=g_k*J_k^*\) of \eqref{eq:C11}, with \(G=G_0\ge500\). The interval of indices is from \(a_0=\lceil C_{\rm start}K\rceil,\ C_{\rm start}\log 2>3\), to \(m_{\rm top}=\lfloor T/(3\log 2)\rfloor\). Write \(\mathbb M\) for normalized expected spatial integration.

\subsection{Endpoints and the one-step estimate}\label{inw:50.1}\label{sub:decay-1}

By \eqref{eq:C10} there exists \(C_{\rm pad}\) independent of the two multipliers such that \(\mathbb M(A_k(s)-H_0)_+\le B_*^{-10}+o_n(1)\) throughout the index interval at all deterministic times, \(H_0=2C_{\rm pad}K\). Indeed use the event \(A_k(s)>H_0\). At the top,
\[
\bar f(T)\le 2\mathbb M A_{m_{\rm top}}(T)+o(1)+o_n(1).
\]
To see this, twice the total integrated sphere loss equals \(\bar f(0)\) up to \(O(\sqrt{Ke^{2K}}/R_{m_{\rm top}}+(1+\log N)e^{2K-T/3})\) and the integrated drift errors, by \cite[(42.3)]{bulk} and \eqref{eq:A4}, \eqref{eq:A6}. Twice the omitted low loss is at most \(\bar f(0)-\bar f(T)+o(1)+o_n(1)\) by the differential estimate in the proof of \eqref{eq:C11} and the same drift calculation for physical data. All these errors vanish for \(C_T\) large.

Take \(H_j=2^{-j}H_0,\ D_j=K/(1+j)^3,\ c_j=\lfloor j/2\rfloor\), stopping at the first \(J\) with \(H_J<H_{\rm fin}<\varepsilon_0/4\), where \(H_{\rm fin}\) is fixed and positive. Define
\[
\nfit{
\begin{aligned}
 a_{j+1}&=a_j+\left\lceil 5h^3+
              C_1 U D_j(1+\log_+(K/H_j))\right\rceil,\\
 r_j&=\max_{a_j\le k\le m_{\rm top}}
       \mathbb M(A_k(\min(T,(k-a_j)/\nu))-H_j)_+ .
 \end{aligned}
}
\]
An empty maximum is zero. We claim there are fixed \(C_1,U\), chosen before \(C_T,C_N\), with
\begin{equation}
r_{j+1}\le L_j r_{c_j}+B_*^{-1},
       \qquad L_j=(1+\log N)(\log K)/D_j .\label{eq:C16}
\end{equation}
If this fails, take a sequence \(U\to\infty\), then fixed multipliers for each \(U\) and arbitrarily large failing \(K\ge U,C_T,C_N,C_1\), then arbitrarily large failing finite counts. All errors tending to zero with the copy count may be taken below \(B_*^{-12}\) before polynomial losses. For fixed tolerances in the spatial argument impose the first successively increasing finite lists of rational tests, widening annuli and decreasing thresholds to dominate the required tests. Uniformity over times and center events follows from the unconditional errors already proved. In particular \(T,1+\log N,Z=UD_j=O(K^2)\), \(\mathscr D=O(K^3)\). We use \(D_j\gg h^2\) and \(H_{c_j}\le C D_j^2/K\le C D_j\), consequences of the schedule uniformly up to \(J=O(\log K)\).

Fix a maximizing output \(m\) with deterministic terminal time \(t\) and \(m\ge a_{j+1}+\nu t\). Use the same event at every offset,
\(\mathcal A_y=\{A_m(t,y)>H_j/2\}\), and let \(\langle\cdot\rangle=\mathbb M(\mathbf1_{\mathcal A_y}\cdot)\) and \([\cdot]=\int_0^t\langle\cdot\rangle ds\). Set \(p=\langle1\rangle,\ \rho=\langle A_m(t)\rangle\). Then
\begin{equation}
\rho\ge H_j p/2,\qquad \rho\ge L_jr_{c_j}+ B_*^{-2}.\label{eq:C17}
\end{equation}

\subsection{One interval and one threshold}\label{inw:50.2}\label{sub:decay-2}

Let \(g=g_m,\ G=g*P_m\). Define \(Q_k^y,Z_k^y\) by convolution with \(g*K_{m,k}\), and
\[
b=a_j+2h^3+\nu s+u,\quad
 \psi(v)=e^{-|v|/h}/(2h),\qquad 0\le u\le C_1 Z(1+\log_+(K/H_j)).
\]
Let \(\omega_b(k)\) be the masses of \(\psi(v-b)\,dv\) in \([k,k+1)\) with tails collapsed at 0 and \(m\). Let \(\mathcal D_b=Q_m^y-\sum\omega_b(k)Q_k^y\), \(\mathcal Z_b\) the portion of \(Z_m^y\) with \(e_i\ge B_*^{100}2^{2b}\), \(w(r)=r^2\psi(\log_2 r-b)\), \(E_i=\mathbb E_{P_i}w(r)\), and \(\xi_i=\mathbb E_{P_i}\sqrt{w(r)}/\sqrt{E_i}\) with zero at zero. Write \(F_b=\sum_i G(y-i)\alpha_i E_i\). Then for a fixed \(c_*>0\),
\begin{equation}
\langle\mathcal D_b(t)\rangle+[\mathcal Z_b]+[F_b]
 \le C_\nu[\sum_{\xi_i\ge c_*} G(y-i)\alpha_i E_i]+B_*^{-8}+o_n(1).\label{eq:C18}
\end{equation}
This follows from the moving energy estimate of
\cite[(45.14)--(45.23)]{bulk} with the following checks.
The deterministic derivative is
\(\sum_{k=1}^m\psi(k-b)(Q_k^y-Q_{k-1}^y)\).
The gaps to both ends are at least \(h^3\), so the omitted
profile tails cost \(O(e^{-c h^2}\mathscr D)\). The smoothing
scale is \(B_*^{G_0}R_m\le N\). The integrated error in replacing
the center density by \(G(y-i)\) on a pair of length \(r\)
is at most \(B_*^{-30}r^2\) by
\cite[(45.16)--(45.19)]{bulk}. Indeed for \(r>B_*^{50}R_k\)
use the large distance bound for the sphere. Otherwise translation
in the region of radius \(B_*^{100}R_k\) costs
\(O(B_*^{100-G_0})\) and the tail costs \(O(B_*^{-200})\),
in units of \(r^2\). These errors meet the claimed power
since \(G_0\ge500\) and \(\mathscr D\le B_*\).
The purely deterministic comparison of the centroid differences
on any subset of scales in \cite[(45.20)--(45.22)]{bulk}
then costs \(C E_i\sqrt{\xi_i}\) per row after factoring out
\(G(y-i)\alpha_i\). On the rows with
\(e_i\ge B_*^{100}R_k^2\) the positive lower-sphere term costs
at most \(C B_*^{-100}(1+\log N)d_i\) after spatial integration,
and we keep the negative upper-sphere term. A fixed fraction of
the weights qualifies on each row of \(\mathcal Z_b\).

For the probabilistic part use the drift estimate in the proof
of \eqref{eq:C10} on the original law. The absolute martingale cost is
\(O(B_*^{-G_0}\sqrt{(1+G_0h)\mathscr D})\) by Jensen for the
mixture of squared rates. By \eqref{eq:A4} and \eqref{eq:A5}
the initial cost is \(O(\sqrt{Ke^{2K}}/R_{a_j}+Ke^{-2h^2})\).
We can therefore multiply by the event after integration. The
moving threshold contributes minus \(\nu\) times the derivative
above, which dominates a fixed multiple of \(F_b\) up to the
stated errors by \cite[(45.15)]{bulk}. Choosing \(c_*\) small
after \(\nu\) absorbs the centroid error on \(\xi_i<c_*\).
This proves \eqref{eq:C18}.

Put \(C(u)=\langle\mathcal D_b(t)\rangle+[\mathcal Z_b]\). It is nonincreasing and lies between \(\rho\) and \(C'(1+K/H_j)\rho\), by the gap to \(m\), \eqref{eq:C10} and \eqref{eq:C17}. Fix \(C_1\) so that consecutive intervals of length \(2Z\) cannot each reduce it by more than half. This fixes \(C_1\) independently of the later multipliers. Take one deterministic interval \([u_0,u_0+2Z]\) with \(C(u_0)\le2C(u_0+2Z)\). Use \(b_z=b(u_0+Z+z,s),\ 0\le z\le Z\), and write \(\llbracket\cdot\rrbracket=\int_0^Z[\cdot]\,dz\). Integrating \eqref{eq:C18} shows
\begin{equation}
\fit{
\mathcal F=\llbracket F_{b_z}\rrbracket\ge c Z C(u_0)\ge c Z\rho\ge B_*^{-3},
 \qquad \llbracket\sum_{\xi_i\ge c_*}G_i\alpha_i E_i\rrbracket\ge c\mathcal F .
}\label{eq:C19}
\end{equation}
Here \(G_i=G(y-i)\) and \(E_i,\xi_i\) use \(b_z\). The integrated remainder in \eqref{eq:C18} is \(O(B_*^{-7})\).

Use the physical tag \(\chi_i=\mathbf1_{e_i\ge2^{2(b_0(s)-40h^2)}}\) with \(b_0=b_{z=0}\). For the upper sphere data \(X'_y\), put
\[
\nfit{
\mathcal V=\sum_i\chi_i |D'_i|^2/\alpha_i+
 \sum_{ik}\max(\chi_i,\chi_k) h_{ik}|Y'_{ik}|^2+
 \sum_{ilk}\chi_l\alpha_l h_{il}h_{lk}|Y'_{ik}|^2 .
}
\]
Apply \eqref{eq:C9} at the integer curve \(\lfloor b(u_0,s)\rfloor\). The ratio of the tag length to its threshold is at least \(2^{Z-40h^2-\lceil C_4h^2\rceil}\ge B_*^{25}\). This handles the middle-index term also with a low endpoint, since \(h_{il}h_{lk}\le q_{il}q_{lk}/(1+q_{il}+q_{lk})\). The terminal comparison costs at most twice the mixture difference by its lower half mass. The centroid threshold with power 102 dominates the one with power 100 after rounding. Thus
\begin{equation}
[\mathcal V]\le C C(u_0)+B_*^{-9}+o_n(1),\qquad
 D_j[\mathcal V]/\mathcal F\le C'/U+o(1)\to0.\label{eq:C20}
\end{equation}
The tag and variation are independent of \(z\).

\subsection{Aperture and entropy at the chosen offsets}\label{inw:50.3}\label{sub:decay-3}

Call a row broad at level \(a>0\) when \(\xi_i\ge a,\ E_i>0\). Let \(R_i\) be the largest dyadic radius with \(w(R_i)\le E_i\). Use the window \(|\log_2R_i-b_z|\le16h^2\). Since \(w\) has powers \(2\pm1/(h\log2)\), \(w(R_i)\le E_i\le5w(R_i)\). On broad rows a fixed annulus around \(R_i\) has probability bounded below, by truncating the first moment of \(\sqrt w\) at small and large multiples of \(R_i\). Hence \(q_i(R_i)\ge c(a)\). Conversely \(E_i\le Cw(R),\ q_i(R)\ge c\) gives such an annulus, so \(E_i\asymp w(R)\), \(R_i\asymp R\) and the row is broad with a fixed parameter.

Apply \eqref{eq:C12} with \(A=B_*^2\) to get \(\llbracket\Pi_A\rrbracket\le C\mathcal F\), using the equivalent floor \(a_{ij}=\max(h_{ij},B_*^{-2})\). Indeed the spatial tail in \eqref{eq:C12} can use \(\xi\le e^{-2h^2}\) in place of \(\Delta\), as its proof uses only the upper cutoff. Alternatively \(\Delta\le C B_*^{-20}\) below already suffices. Uniformly \(b_{\rm init}\le CK e^{-2h^2}+e^{2K}/R_{a_j}^2\). The errors after the \(Z\) integration are \(o(\mathcal F)\) since \(\sqrt\epsilon=K^{-200}\) and \(\ell_A=O(h)\). The replacement of sum by maximum in the floors costs bounded logarithmic errors against the triangle, covered by the same spatial estimates. This gives \cite[(44.3)]{bulk} with the endpoint factor \(G_l\) for an annular draw \(l\) by interchanging names of the two draws.

On a windowed broad row of radius \(R_i=2^n\),
\[
E_i\le C(a) R_n^2 q_i(R_n)^2\psi(n-b_z).
\]
The window implies \(n<m,\ k=n-\lceil2G_0\log_2 B_*\rceil\ge a_j+\nu s\). Keep the condition \(s\le\min(T,(k-a_j)/\nu)\) while discarding the center event and other restrictions. For each fixed \(n\) both the crowd test and \(q_i(R_n)\) are independent of the offset, and \(\int_0^Z\psi(n-b_z)\,dz\le1\). Use \eqref{eq:C11} with \(h\) there equal to \(H_{c_j}\), \(D=D_j\), and \(r_0=r_{c_j}\) by monotonicity. The total crowded mass at any fixed annulus and activity cut is bounded by
\begin{equation}
C(1+\log N)(r_{c_j}+B_*^{-10})+o_n(1)=o(\mathcal F)\label{eq:C21}
\end{equation}
by \eqref{eq:C17},\eqref{eq:C19}. This proves the condition in \cite[(44.5)]{bulk}. Keeping the profile avoids the extra factor \(Z\) in \cite[(45.29)]{bulk}.

On the same rows the annular mass at \(h_{ji}\le C_{\rm f}B_*^{-2}\) going to \(q_i(R_j)\ge\vartheta\) costs \(o(\mathcal F)\) for each fixed \(\vartheta>0\), by \eqref{eq:C21} and the probability bound \(2C_{\rm f}B_*^{-2}C_{\rm ap}D_j\). For smaller \(q_i(R_j)\) use \eqref{eq:C13} with \(r_*=2^{b_0-40h^2}\). Within \(20h^2\) of the center in log length, the two ratios in \cite[(43.21)]{bulk} are bounded by \(2^{-2h^3+20h^2}\) and \(2^{-20h^2-z}\), respectively. Outside, \(2\psi\le B_*^{-20}/h\). Thus \(\Delta\le C B_*^{-20}\). Errors including \(Z\vartheta^{-2}B_*^{-10}\sqrt{\mathscr D}\) are \(o(\mathcal F)\) for each fixed \(\vartheta\). Integrating the additional multiplier in \(Z'_{\psi,\ge}\) over \(z\) costs at most one per tagged row, so the cross term costs at most \(\sqrt{\mathcal F[\mathcal V]}=o(\mathcal F)\). Let \(\vartheta\downarrow0\) after the sequence. This proves the condition in \cite[(44.4)]{bulk}.

\subsection{The spatial contradiction}\label{inw:50.4}\label{sub:decay-4}

We can now use the spatial lower bound of
\cite[\S~44.1, (44.1)--(44.7)]{bulk}. Its two integrations
denoted by angle and square brackets correspond respectively
to our \([\cdot]\) and \(\llbracket\cdot\rrbracket\).
Use the symmetric unitary \(S(s)\) with its physical thresholds,
\(D=D_j,\ Z=UD_j,\ \mathcal B=B_*,\ \beta=1/h\), and floor
\(B_*^{-2}\). The matrix is the same at every spatial center,
and the event \(\mathcal A_y\) is identical at every offset.
The quantities \(1+\log N,Z,\mathscr D,D\) are all at most
\(B_*\). The bounds on the curve are
\(h^3\le b_z(s)\le m-h^3\). In the notation of that result
the two bounds of \cite[(44.2)]{bulk} follow from \eqref{eq:C19} upon
decreasing the fixed broadness parameter. The preceding subsection
verified the other three conditions, including the quantifiers for
each fixed aperture test. The variation in \cite[(44.6)]{bulk}
is exactly \(\mathcal V\), with a single tag at the left offset.
Consequently
\[
\liminf D_j[\mathcal V]/\mathcal F>0 ,
\]
contrary to \eqref{eq:C20}. This proves \eqref{eq:C16}.

\subsection{Iteration}\label{inw:50.5}\label{sub:decay-5}

For fixed multipliers, \(L_j\le C(1+\log K)^4\). The map \(j+1\mapsto\lfloor j/2\rfloor\) has depth \(O(\log\log K)\), so \(r_J\le K^{o(1)}B_*^{-1}+o_n(1)\). The total advance in the \(a_j\)'s is bounded by \(O(h^3\log K)+C K\sum_{j\ge0}(1+j)^{-2}\) with \(C\) independent of the multipliers. Fix \(C_T\) large enough for \(m_{\rm top}\ge a_J+\nu T\) and the endpoint errors, then \(C_N\) as in the statement. The top endpoint gives \eqref{eq:finish} by \(2H_J+2r_J+o(1)+o_n(1)<\varepsilon_0\). \hfill\(\square\)
\section{Independent samples on annuli}\label{inw:51}\label{sec:annuli}
To deduce real-axis decay from \eqref{eq:finish} we leave two weak
probes in the system and remove the last absorbers in successive
annuli. We need spatial separation for the reflection at one probe
and the transmission out of the other. The following construction
uses the initial two-probe estimate of Section~\ref{sec:screen}, even though the
absorber strengths on the retained region have since decreased.
For the resampling of an annulus compare
\cite[Lemma~10.4 and \S~10.4]{OpenAI}. We use independent copies
as in \cite[\S~46.1.3, proof of (46.8)]{bulk}.
In our application one tile has conditional density cost \(e^{o(P)}\)
and the strip is tested at real energy. We prove the comparison
with these two changes in Section~\ref{sec:strip}.

Fix sites \(i,j\) of periodic max distance at least \(N/20\).
Translate the pitch grid so that both probes avoid every core and
its neighboring rows. Each excludes less than one fourth of the
possible translates. Use strength \(\gamma=N^{-2}\) at each probe.
For a deterministic subset \(P'\) of the candidate labels, write
\(S(P')\) for the scattering matrix with \(P'\) kept at time \(T\)
and all others completed with their unused shifts. Include both
probes. Completion on a subset can use an additional independent
rate-one clock on each surviving ordinary copy for time \(s_*\),
followed by closure of the remainder including the residual.
All shifts used are the ones originally assigned to the copies.
By the proof of \eqref{eq:P78}, at any fixed mask and deterministic
time, also with fixed real shifts given the statuses,
\begin{equation}
\Pr(\|G\|>L_1)\le C N^2\sqrt M e^{o(P)}/L_1 .\label{eq:C27}
\end{equation}
In this estimate the flags are fixed but the field on each tile
still has its full conditional law. In a Gaussian region the one-site
estimate can omit the factor \(e^{o(P)}\).

Suppose \(P'\) lies within distance \(R\) of \(i\) with
\(N^{1/3}\le R\le N/10^4\), and put
\[
X=\{i\}\cup P',\quad Z=\{z:2R\le\dist(i,z)\le4R\},\quad
 Z_o=\{z\in Z:\dist(i,z)\ge3R\},\quad Z_i=Z\setminus Z_o ,
\]
where \(z\) ranges over candidates. Start with \(S^+=S(P'\cup Z)\)
and complete \(Z_o\), then \(Z_i\), in two passes as just described.
At every deterministic time of the outer pass, including the start,
we claim
\begin{equation}
\E\|S_{X,Z_o\cup\{j\}}\|_{\rm HS}^2\le N^{-9000B_0}.\label{eq:C30}
\end{equation}
For the second claim, at the start write \(w=S^+_{jj}\) and
\(\mathcal U=\|S^+_{X,Z\cup\{j\}}\|_{\rm HS}\).
Make an inner copy retaining all original tiles with centers
strictly within \(3R\) of \(i\) and an outer copy retaining their
complement. Resample the remaining tiles in each copy independently
with all their data, including the shifts used so far.
Let \(\mathcal U'\) be the corresponding norm on the inner copy
and \(\widehat w\) the reflection on the outer one. These variables
are independent. We claim
\begin{equation}
\E|w-\widehat w|+
 \E(\mathcal U^2-(\mathcal U')^2)_+\le N^{-1000B_0}.\label{eq:C31}
\end{equation}
We prove both claims next. The comparison is made before applying
feedback at \(j\). It uses exactly the independence by tiles of
\eqref{eq:A2}.
\section{Comparison across a strip}\label{inw:52}\label{sec:strip}
\subsection{Input and claim}\label{inw:52.1}

Let \(A_0=H_{\rm exposed}-E-\mathrm i\sigma\Pi\), with \(\Pi\)
the projection onto all present centers, and let \(G_0=A_0^{-1}\).
At distance at least \(\ell=\lceil N^{1/20}\rceil\) use
\eqref{eq:P77} with a sufficiently large fixed power \(L\).

\begin{lemma}[Transmission across a retained annulus]\label{lem:strip}
Fix any two large constants \(B,D\). Except on probability \(O(N^{-B})\) in the initial experiment, the following estimate holds \emph{simultaneously}. Let an annulus of width \(b\ge N^{1/3}/10\) in the lattice distance to any site be retained, meaning that the pencil \(A\) there agrees with \(A_0\) except that each present center has an arbitrary additional real diagonal \(y_o\) with \(|y_o|\le1\) and its strength is changed to
\[
\sigma e^{-T}/2\le a_o\le \sigma .
\]
In the complement allow any changes of the diagonal, including completions and point probes. If \(\|A^{-1}\|\le N^B\), the norm between the two components across the annulus satisfies
\begin{equation}
\big\|\mathbf 1_{\rm out} A^{-1}\mathbf 1_{\rm in}\big\|
                   \le N^{-D}.\label{eq:C41}
\end{equation}
The same bound holds on either row of the cut through the middle, for sources on either side. Retention need hold only at sites inside the annulus. The exterior changes need not be independent, passive or bounded. Only the full inverse cap involves the changed exterior.
\end{lemma}

The required \(L=L(B,D)\) is fixed.

\subsection{A band on the changed channels}\label{inw:52.2}

First take \(B_1=B+10\). By \eqref{eq:C27}, \(\|G_0\|\le N^{B_1}\) outside probability \(O(N^{-B})\). At the two probes, with \(F=J^\top G_0J\), the measured entry is \(F_{12}/\det(I-\mathrm i F)\). On the cap the determinant has modulus at most \((1+N^{B_1})^2\). For any fixed \(D_1\), by choosing \(L>4B_1+2D_1+B+10\), Markov and the union over at most \(N^4\) pairs give on the same type of event
\begin{equation}
\max_{\mathrm{dist}(x,y)\ge\ell}|(G_0)_{xy}|
                    \le N^{-D_1}.\label{eq:C42}
\end{equation}
Choose \(D_1=100(B_1+D+10)\). This is the only random field estimate in the argument.

Write \(J_c\) for the isometric insertion of the present sites in the retained annulus, \(W=[y_o+\mathrm i(\sigma-a_o)]\). Change these sites only. Set
\[
\widetilde A=A_0+J_c W J_c^\top,\quad
       C=J_c^\top G_0 J_c,\quad Q=I+WC .
\]
The changed pencil is invertible. Any vector in its kernel vanishes at every present site by the imaginary part identity and therefore lies in the kernel of \(A_0\). This also proves invertibility of \(Q\) by the determinant lemma. For the two channel compressions the same identity gives
\[
\|C\|\le1/\sigma,\qquad
     \|J_c^\top\widetilde A^{-1}J_c\|\le 2e^T/\sigma.
\]
Indeed if the channel source is \(f\), the output \(g\) obeys \(a_{\min}\|g\|^2\le |\langle f,g\rangle|\). The resolvent identity gives \(Q^{-1}=I-WJ_c^\top\widetilde A^{-1}J_c\). Since \(P=o(K)\), both \(\|Q\|\) and \(\|Q^{-1}\|\) are at most \(N^{.012}\). In particular the power \(B_1\) of the microscopic cap is absent.

Replace \(G_0\) by \(G_b\) by setting entries of distance at least \(\ell\) to zero. Put \(Q_b=I+WJ_c^\top G_b J_c\). By \eqref{eq:C42}, \(\|G_b-G_0\|\le N^{2-D_1}\) and
\[
\|Q_b^{\pm1}\|\le 2N^{.012},\qquad
       \|Q_b^{-1}-Q^{-1}\|\le N^{3-D_1}.
\]
Partition the sites by \(m(x)=\lfloor\mathrm{dist}(x,x_0)/\ell\rfloor\), where \(x_0\) is the origin of the annulus, and restrict these blocks to the changed sites. \(Q_b\) is block tridiagonal. Conjugation by \(\exp(\pm N^{-.04}m)\) changes it by norm at most \(4N^{-.04}\|Q_b\|\). Each of the two off-diagonal parts is a direct sum between disjoint block pairs. The conjugated inverse thus has norm at most \(4N^{.012}\). The same conjugation on the full space takes \(G_b\) to a matrix of norm at most \(4N^{B_1}\). The argument works for nonnormal matrices.

Now use the exact inverse
\begin{equation}
\widetilde A^{-1}
       =G_0-G_0J_c Q^{-1}WJ_c^\top G_0.\label{eq:C43}
\end{equation}
Using \(G_b\) throughout and the inverse \(Q_b^{-1}\) of the banded matrix costs at most \(N^{2B_1+6-D_1}\) in operator norm. The conjugated expression with those replacements is at most \(N^{2B_1+2}\) in norm. For radial sets separated by a gap at least \(b/5\) the compression of \eqref{eq:C43} costs at most
\[
N^{2B_1+6-D_1}
       +N^{2B_1+2}\exp\{-N^{-.04}(b/(5\ell)-2)\}.
\]
In particular it is smaller than \(N^{-D-2B-5}\). Empty changed sets pose no difficulty.

\subsection{Two physical cuts}\label{inw:52.3}

For \(v=A^{-1}f\) with \(\|f\|=1\) supported to one side of the annulus, let \(\chi\) be its middle three quarters, as a site projection. The pencils agree there and \(\chi f=0\), so
\[
\chi v=\widetilde A^{-1}[A_{\rm hop},\chi]v.
\]
The commutator has norm at most eight and is supported at the edges of this middle strip. The last estimate applied separately at the two edges and \(\|v\|\le N^B\) give norm at most \(N^{-D-B-3}\) on the rows adjacent to the central cut. If \(\chi'\) keeps the opposite side starting at the central cut, then \(\chi'v=A^{-1}[A_{\rm hop},\chi']v\). This proves \eqref{eq:C41}. All these arguments take place on \eqref{eq:C42} without a union over the choices of the annulus or the changes.

\subsection{Application to the unconditioned passes}\label{inw:52.4}

Take the common copy number \(n\) sufficiently large last. Conditional on the initial array each surviving count at \(T\) is binomial \((n,e^{-T})\). At all present sites the strength is at least \(\sigma e^{-T}/2\) except for probability \(N^2\exp(-c n e^{-T})\). The shift sum up to \(T\) at any fixed status has the exponential moment of Section~\ref{sub:incident-1}. Thus \(|y_o|\le u^3 A_*<1\) at all retained sites outside another \(2N^2 e^{-u^3+o(1)}\) event. No restriction is imposed on how the other sites are completed. These estimates concern only the use of \eqref{eq:C41}, with no conditioning of the original clock.

At any deterministic time in the outer pass take the annulus from \(2.1R\) to \(2.9R\). It is retained exactly as required. Apply Lemma~\ref{lem:strip} using \eqref{eq:C27} at a power \(B\) exceeding \(9000 B_0+20\) and take \(D>B+20\). Its failure probability at cap \(N^B\) is \(O(N^{3-B})\), sufficient even after the trace count. Converting \eqref{eq:C41} to the scattering block costs a constant in operator norm and at most \(N^2+2\) in squared Hilbert--Schmidt norm. Use the unitary bound on failure. This gives \eqref{eq:C30}.

For the two independent copies of Section~\ref{sec:annuli} use the annuli
\(2.2R\) to \(2.9R\) in the inner copy and \(3.1R\) to \(3.8R\)
in the outer one. Each initial law has the full independent tile
distribution. Take site cuts at \(2.55R,3.45R\) keeping respectively
the inside and the outside. The copies agree with the original on
the retained sides up to the necessary cut bonds since \(P_*=o(R)\).
For the source columns \(J=X\) and \(J=\{j\}\) respectively, the
rows of \(G'U'_J\) adjacent to the corresponding cut are small by
the preceding argument. Denoting the retained projection by \(\chi\),
the exact identity is
\[
GU_J=\chi G'U'_J-G[A_{\rm hop},\chi]G'U'_J .
\]
On the cap \(\|G\|,\|G'\|\le N^B\), the second term, tested by
the output columns, has norm at most \(C N^{B-D}\).
The first term retains a restriction of the inner copy's cut outputs
and the full outer reflection, respectively. This explains the
positive part in \eqref{eq:C31}. Use \(B>9000B_0+20,\ D>2B+20\) on all
three systems and unitarity on the exceptional sets, allowing
\(N^2+2\) rows in each squared norm. This proves \eqref{eq:C31}.
Only \eqref{eq:C27} at fixed times was needed. No bound on an inverse
throughout a random trajectory is involved.
\section{Return to the Gaussian law}\label{inw:53}\label{sec:gaussian}
\noindent\textbf{Proof of Proposition~\ref{pr:upper}.}
We use the variables and the two passes of Section~\ref{sec:annuli}. We adapt
\cite[\S\S~46.1.4--46.1.5, (46.9)--(46.13)]{bulk} to the local
angular bound \eqref{eq:P51}. The order of integration matters because the initial cut will be selected
according to the reflection at \(j\).

\subsection{The selected transmission}\label{inw:53.1}\label{sub:gaussian-1}

Put
\[
\mathcal T(P')=\E\|S(P')_{\{i\}\cup P',j}\|_2^{1/2}.
\]
For every fixed \(\delta_*>0\) we will obtain
\begin{equation}
\mathcal T(P')\le\delta_*\mathcal T(P'\cup Z)+C N^{-B_0-1}\label{eq:C33}
\end{equation}
by choosing the tolerance in \eqref{eq:finish} sufficiently small.

\subsubsection{The unselected initial cut}\label{inw:53.1.1}

For data \(f(x)=\min(1,(2-\mathrm{dist}(i,x)/R)_+)\) use \(Q=\tfrac12\sum|S_{xy}|^2|f(x)-f(y)|^2\). A nonzero difference meets a ball containing \(O((R/P_*)^2)\) candidates and costs at most \(C r_{xy}^2/R^2\). The expected physical row energy per candidate at \(T\), including absence, is \(P_*^2\bar f(T)\) by translation through a tile. Therefore \(\mathbb E Q\le C\varepsilon_0\) before adding the probes. Their insertion changes the old block by squared Hilbert--Schmidt norm at most \(4\gamma\sum_{x=i,j}\Im G_{xx}\). Indeed factor the inverse change into the old transmission to the two sites and the new scattering block from the probes, whose operator norm is at most one. The new columns relative to the padded identity have squared norm \(4\gamma\sum_{x=i,j}\Im G^+_{xx}\) by Ward, with \(G^+\) the inverse after insertion. The rows have the same cost by symmetry. The probes are in Gaussian strips. Thus the mean of the added costs is \(O(\gamma\sqrt M)\) by one-coordinate integration.

For each ordinary pass use the trace inequality of Section~\ref{sec:clock} and \eqref{eq:P51} with the source outside the changed core. A copy over a candidate carries the fraction \(p_i\) of the squared incoming amplitude, also on the additive error. The fractions sum to at most one. This gives a growth factor at most \(e^{4u^{-600}s_*}\) and an error \(O(s_*N^{4-D})\). For the terminal completion of each pass compare all fresh remaining truncated laws to their Cauchy laws conditional on the history before completion. The expected total variation difference is at most
\[
C V(\sigma/A_*)(e^{-s_*}+\tau),
\]
by the mass of the omitted tails and the remaining expected ordinary count. Haar phases give nonpositive mean drift for \(Q\) at each closure by the trace identity, with decoupled copies making no change. Since \(Q\le C V\) even with many co-located copies by the isometry, the resulting terminal error is \(O(V^2 e^{-s_*})\). This argument also works after multiplying by an indicator fixed before the terminal shifts. In every subsequent use the process returns to the actual law. Thus for \(\mathcal U=\|S^+_{X,Z\cup\{j\}}\|_{\rm HS}\) we have
\begin{equation}
\mathbb E\mathcal U^2\le C\varepsilon_0+O(N^{-1}).\label{eq:C34}
\end{equation}

\subsubsection{Feedback and the order of integration}\label{inw:53.1.2}

We use a one-channel Redheffer star product~\cite{Redheffer}
in the form of \cite[(46.9)]{bulk}.
Write \(S=\left(\begin{smallmatrix}B&v\\v^\top&r\end{smallmatrix}\right)\) at any stage, with \(j\) last. For fixed \(|z|<1\) take
\[
\nfit{
S(z)=
 \begin{pmatrix}
 B+zvv^\top/(1-zr)&\sqrt{1-|z|^2}\,v/(1-zr)\\
 \sqrt{1-|z|^2}\,v^\top/(1-zr)&(r-\bar z)/(1-zr)
 \end{pmatrix},\qquad
 h_z(r)=\frac{(1-|z|^2)(1-|r|^2)}{|1-zr|^2}.
}
\]
This is symmetric unitary, by the block relations of \(S\). Elimination at \(j\) commutes with a closure at a different label by successive Schur complementation. Explicitly it replaces the coefficient \(-\mathrm i\) at \(U_jU_j^\top\) in the inverse argument by \(-\mathrm i(1+z)/(1-z)\). The new source is \(U_j\sqrt{1-|z|^2}/(1-z)\), whose scalar factor has squared modulus \((1-|z|^2)/|1-z|^2\), the new dissipation coefficient. Thus \eqref{eq:P51} applies at each fixed feedback, including for a source at \(j\). For \(Y=X,\{j\}\), set \(A_Y(z)=\|S(z)_{Y,Y^c}\|_{\rm HS}^2\). We have \(A_{\{j\}}(z)=h_z(r)\), and at the end \(A_X^f(z)=A_{\{j\}}^f(z)\).

Use \(1/2\le|z|\le1-N^{-4B_0-4}\) and a fixed small \(\theta>0\). Let \(w=S^+_{jj}\), with \(\widehat w\) and \(\mathcal U'\) from \eqref{eq:C31}, and \(\mathcal H_z=\{h_z(\widehat w)>\theta/2\}\). The event uses original outer tiles, independent inner refreshes and only information available at the start of the passes. It is independent of \(\mathcal U'\). In particular the old shifts in every actual inner tile are absent from this event. The Lipschitz constant on the disk is \(\le C N^{3(4B_0+4)}\). Hence each of \(\mathcal H_z^c\cap\{h_z(w)>\theta\}\) and \(\mathcal H_z\cap\{h_z(w)\le\theta/4\}\) has probability \(\le N^{-500B_0}\) by \eqref{eq:C31}. The change of the \(X\)-cut block in Hilbert--Schmidt norm is at most \(C N^{4B_0+4}\|S_{Xj}\|\) by the displayed transformation. Equations \eqref{eq:C30},\eqref{eq:C31},\eqref{eq:C34} give, for arbitrarily small fixed \(c_0\) after reducing \(\varepsilon_0\),
\begin{equation}
\fit{
\mathbb E\mathbf1_{\mathcal H_z}A_X^0(z)
   \le c_0\Pr(h_z(w)>\theta/4)+N^{-100B_0},\qquad
 \mathbb E\|S(z)_{X,Z_o}\|_{\rm HS}^2\le N^{-100B_0}.
}\label{eq:C35}
\end{equation}
Indeed in the first inequality bound the untransformed cut by \((\mathcal U')^2\) plus the positive part difference, then use independence. The second estimate holds at every deterministic time in the outer clock.

Write \(r^0=w\) and \(r^f=S(P')_{jj}\) for the undeformed
reflections. For an ordinary closure with fresh phase \(\zeta_a\) use
\(\gamma_a=\zeta_a/(1-S(z)_{aa}\zeta_a)\) and
\(\mu_a=\mathbb E_a\gamma_a\), taking zero for a decoupled copy.
Here \(\mathbb E_a\) averages only this phase.
For a copy \(a\) outside \(Y\), the \(Y,Y\) block changes by \(\gamma_a g g^\top,\ g=S(z)_{Ya}\). The identity \(A_Y=|Y|-\|S(z)_{YY}\|_{\rm HS}^2\) gives upper mean drift \(2|\mu_a|\|g\|^2\) by dropping the negative square. This is a fresh-shift conditional statement. Integrate it as follows.

\par\smallskip\noindent\textbf{1.}\enspace For \(Y=\{j\}\), use \eqref{eq:P51} with no event to bound the mean through both passes by \(e^{4u^{-600}s_*}\mathbb E h_z(w)\) plus terminal and additive errors. To estimate the \(\mathcal H_z^c\) part, keep that event in the integrated jump identity and drop it from the nonnegative drift bound. The initial selected value is at most \(\mathbb E[h_z(w)\mathbf1_{h_z(w)\le\theta}]+N^{-500B_0}\). The extra integrated cost is at most \(C s_*u^{-600}\mathbb E h_z(w)\) plus errors.
\par\smallskip\noindent\textbf{2.}\enspace For \(Y=X\) retain \(\mathcal H_z\) on the left. In the outer clock drop the event from the nonnegative bound, use the uniform bound on \(|\mu_a|\) from the deleted-arc estimate in Section~\ref{sec:clock}, and sum the copy fractions. The second part of \eqref{eq:C35} pays for this entire clock. In the inner clock keep the event in the expectation on both sides of \eqref{eq:P51}. It is fixed under exactly the local average used there. No geometry, previous success, or transmission probability restricts this average. Apply Grönwall using the first part of \eqref{eq:C35}.

The terminal comparisons cost \(O(V^2e^{-s_*})\) also for these observables because they are bounded by \(C V\) at every stage. With \(D>200B_0+20\), including \(O(s_*N^{4-D})\) yields
\begin{equation}
\fit{
\begin{aligned}
 \mathbb E h_z(r^f) \le {}&
  \mathbb E[h_z(w)\mathbf1_{h_z(w)\le\theta}]
  + C s_* u^{-600}\mathbb E h_z(w)\\
 &+2c_0\Pr(h_z(w)>\theta/4)+C N^{-80B_0}.                         
 \end{aligned}
}\label{eq:C36}
\end{equation}
No estimate of conditional angular bias at the outer tiles is used.

\subsubsection{Integration of the feedback}\label{inw:53.1.3}

Integrate \eqref{eq:C36} as in \cite[(46.14) and the end of
\S~46.1.6]{bulk}, with \(p=1/4,\ B=B_0\). The measure is \(x^{p-2}dx\,d\arg z/(2\pi)\), \(x=1-|z|\),
on \(N^{-4B_0-4}\le x\le1/2\).
The same endpoint
shifts work at every \(z\). The omitted strip costs
\(O(N^{-B_0-1})\) and the error multiplier \(O(N^{3(B_0+1)})\).
The coefficient of \(\mathcal T(P'\cup Z)\) is at most
\(C(a(\theta)+s_*u^{-600}+c_0/\theta)\), with
\(a(\theta)\to0\). Choose \(\theta\), then \(c_0,\varepsilon_0\),
then the multipliers. This proves \eqref{eq:C33}.
Iterate as in \cite[proof of (46.16)]{bulk} and
\cite[Proposition~10.5]{OpenAI}, starting at the empty mask
and including all earlier annuli in the next inner ball. Take
\(\delta_*=10^{-2(B_0+2)}\) at radii
\(10^j\lceil N^{1/3}\rceil\le N/10^4\).
At least \(\frac12\log_{10}N\) deterministic masks are available,
so the unit bound gives
\begin{equation}
\mathbb E |S(\varnothing)_{ij}|^{1/2}
                           \le C N^{-B_0-1}.\label{eq:C37}
\end{equation}
Each application used the marginal law with a deterministic mask. There is no joint success requirement on the sequence of annuli.

\subsection{Exact independent Gaussian potentials}\label{inw:53.2}\label{sub:gaussian-2}

Let \(F_c\) have its original definition in Section~\ref{sec:experiment},
using the limiting restricted total shift. By Section~\ref{sub:incident-1} the
limiting unconditional total law has a density and the finite
total laws converge in total variation. By the exponential moment
following \eqref{eq:P52}, the discarded mass per tile is at most
\(2e^{-u^3+o(1)}\). Independently across tiles and independently of
the exposed field and its labels, couple the actual total shift to
one with the limiting restricted law. The chance of any mismatch is
at most \(N^2(2e^{-u^3+o(1)}+o_n(1))\). Choose \(n\) sufficiently
large at the fixed inputs to make this \(O(N^{-110})\) and meet
the preceding count requirements. Do not condition on agreement.

On presence apply the central change \emph{once} with the coupled total using the latent data of the original tile. On absence use its original potential. By construction the output marginal on each tile is \(pF_c\,d\gamma+(1-pF_c)d\gamma=d\gamma\), independently. In the fine regime the comparison is for the two exterior probe readings. On the matched event eliminate the disjoint central squares on both systems. Use \eqref{eq:P32}--\eqref{eq:P34} with the sign for \(H-E\). The central real shift obeys \(|y|\le u^3 A_*\), so that \(|y g|=o(1)\) on the regular domain. The estimate on the starting field uses the retest of \eqref{eq:P28} under the joint bound \eqref{eq:P41}, as justified in Section~\ref{sec:exposure}. Thus the exterior inverse arguments differ in norm by at most \(N^2 e^{-D_2u}\) except with probability \(O(N^{-110})\), taking \(D_2\) sufficiently large. The pin operations took place outside the central chart. In the all-site regime translations simply add at the center. The Gaussian full inverse with the two remaining probes has norm \(\le N^{D_1}\) except with probability \(O(N^{-110})\) by \eqref{eq:C27}. Choose this cap before \(D_2\). Its exterior compression has the same bound. Thus the difference of the exterior inverses is at most \(2N^{2D_1+2}e^{-D_2u}\) by the inverse identity. Multiply by \(2\gamma\), use the square-root inequality and unitarity on the discarded events. For sufficiently large \(D_2\), \eqref{eq:C37} holds with the same power on the Gaussian reference torus. The input law of the clock has never been replaced by a product Gaussian during the passes.

\subsection{Every side and both edges}\label{inw:53.3}\label{sub:gaussian-3}

In this section \(F\) is the compression of the real inverse to two sites of an arbitrary Gaussian torus. We are now in the
setting of \cite[(46.17)]{bulk}. For the Gaussian midpoint
argument see also \cite[\S~4.4]{Barez}. The two sites have independent
\(N(0,1/M)\) potentials even after conditioning on the exterior.
The estimate uses only the independent common shift of their real
Schur complement and so is uniform in the energy and in the
periodic side. It gives
\begin{equation}
\mathbb E(\|F\|^v\mid\text{exterior})\le C_v M^{v/2},
                        \qquad 0<v<1 .\label{eq:C38}
\end{equation}
For one site use its own scalar variable. On the reference side
with only the two probes, the determinant identity of
\cite[(10.15)]{OpenAI} reads
\(S^\gamma_{ij}=2\mathrm i\gamma F_{ij}/\det(I-\mathrm i\gamma F)\).
For \(s=1/8\), Hölder with exponents 4 and \(4/3\) and \eqref{eq:C38} give
\begin{equation}
\fit{
\mathbb E |F_{ij}|^s\le
  C N^{1/4}N^{-(B_0+1)/4}(1+\gamma^{1/3}M^{1/6})^{3/4}
 \le C N^{-B_0/4},\qquad \mathrm{dist}_N(i,j)\ge N/20 .
}\label{eq:C39}
\end{equation}
The estimate applies at the negative edge on the even reference torus by the alternating-sign unitary and Gaussian symmetry.

For the finite-volume criterion and the resampling estimates
compare \cite[Theorem~1.2, Lemmas~2.2, B.1--B.2 and C.1]{ASFH}.
We need the periodic geometry and the explicit dependence on \(M\).
Apply the two cuts of \cite[\S~46.2, (46.18)--(46.19) and the
paragraphs following them]{bulk}, using \eqref{eq:C39} in place of
\cite[(46.15)]{bulk}. To check the parameters put
\(A_l(t)=\sup_{\dist_l(i,j)\ge t}\E|(H_l-E)^{-1}_{ij}|^s\)
with empty supremum zero. The two cuts use the same unit hopping
on the common lattice inside radius \(N/6\) and outside radius
\(N/4\), with independent Gaussian completions. The two boundary
variables are distinct, and each outer inverse is a ratio of affine
polynomials in just one of them when the other data are fixed.
The conditional estimate \eqref{eq:C38} at \(2s\) and the scalar
comparison at \(s=1/8<1/2\) thus give, for \(l\ge N,\ t\ge N/2\),
\[
 A_l(t)\le C_s M^{s/2} N^{2-B_0/4} A_l(t-N/2)
                \le \tfrac12 A_l(t-N/2).
\]
Here \(B_0=100\) and \(N\ge e^{C_NK}\ge M^{C_N}\).
Estimate \eqref{eq:C38} starts the iteration and covers \(l<N\).
Interpolation with the same estimate at \(3/4\), with weights
\(2/5,3/5\), now gives \eqref{eq:upper} since
\(N\le 2e^{C_NK}\) and \(K\le4\pi u\). The staggering was used
only on the even reference square. The final side \(l\) can be odd.

This proves Proposition~\ref{pr:upper}.\hfill\(\square\)
\par
\clearpage
\edgepart{Transmission through the shifted edge}\label{part:shift}
\section{A confined well at bounded shifted energy}\label{well}
This section replaces \S\ref{inw:39} on a compact strip. A mark requires a small residual for a compactly supported vector of prescribed nonzero value at the contact. We impose the energy constraint by a scalar translation, and check the chart restrictions using an independent Gaussian direction off the designated sites. We shall combine the resulting local law with the comparison of two resolutions in \secref{recursion}.

Let \(k\) be a large auxiliary parameter, \(A>0\) fixed, \(h^{-1}\) integral with \(\log(1/h)\sim A k\), \(M=h^{-2}\). Use scaled coordinates \(x=hn\), \(n\) a lattice site, potential \(hV\) with \(V\) standard normal, and
\[
\nfit{
E=4+h^2(c_h-u),\quad c_h=\log(1/h)/(2\pi),\quad
 D=h^{-2}(E-H)=L_h+c_h-u-V/h,\qquad L_h=h^{-2}(4-A_{\rm hop}).
}
\]
Take \(|u|\le U\) fixed. In fact the proof below permits \(|u|\le k^{.4}\) by paying the additional squared shift of order \(u^2\). Distinguish \(u\) from the parameter \(k\) used in place of the inward \(u\) in the chart, incident and screen tests. The latter use mesh \(\eta=h\sqrt k\), so that the operator at the start of \S\ref{inw:39} is \(D/k\), and a core of side \(16\sqrt k\) in those coordinates has side 16 in the \(h\) coordinates. The central site is \(o\). Use a deterministic pin mask \(F\) as in \S\ref{inw:39.1} with area at most \(k^{-60}\) in the larger coordinates. The mask includes the central chart and every ordinary chart of this tile. There are at most \(C k^{41}\) local tests, failures at most \(k^{-200}\) each under the joint standard Gaussian and auxiliary label distribution. Their inputs are supported on the mask.

\textbf{Claim.} There is a joint subensemble of the core with density bounded by \(\exp(C(1+u^2+k^{.3}))\) relative to the prior, satisfying all the mask tests and \eqref{eq:P42} with \(k\) in place of its large parameter. The actual mesh is used, without a continuum spectral convergence hypothesis. Auxiliary labels that were independent at the prior are included in the density comparison. The ring is left untouched.

\subsection{Crude forms}\label{ss:well:1}

Write \(\|f\|_{2,h}^2=h^2\sum |f_j|^2\), \({\cal D}(f)=\sum_{x\sim y}|f_x-f_y|^2\) with unoriented edges. On a fixed square at any desired failure \(e^{-D_0 k}\), for the free Gaussian field
\begin{equation}
\fit{
|\langle f,(V/h) f\rangle_h|
 \le \epsilon {\cal D}(f)+C_{\epsilon,A,D_0} k^2\|f\|_{2,h}^2 .
}\label{disp:well:1}
\end{equation}
For tests supported in the interior periodize on a larger fixed square and put \(Y=(1+L_h)^{-1}(V/h)\). The variances of \(Y,\nabla_h Y\) are bounded by \(C,C(1+\log(1/h))\), respectively, by summing the torus symbols. A union bound gives \(\|Y\|_\infty+\|\nabla_hY\|_\infty\le C k\). Sum by parts in \(V/h=(1+L_h)Y\) against \(|f|^2\), and apply Young's inequality. Periodic test squares can be used directly. Adding a potential bounded by \(O(k)\) has no effect. In a square of side \(r\) the same argument after dilation gives a relative bound \(C r k\) against \({\cal D}+r^{-2}\|\cdot\|^2\), for \(h\ll r\le1\). Here the field on the dilated square has the factor \(r\). Absolute values on the quadratic form imply the bilinear estimates by polarization in the positive reference form. The corresponding local discrete logarithmic inequality is
\begin{equation}
\fit{
\|f\|_\infty^2\le C(1+\log(r/h))({\cal D}(f)+r^{-2}\|f\|_{2,h}^2).
}\label{disp:well:2}
\end{equation}
This follows by Fourier Cauchy--Schwarz with the massive multiplier on a square of side comparable to \(r\), with zero extension for compact supports.

\subsection{The trial before imposing the mask tests}\label{ss:well:2}

First take a Dirichlet square of radius 1 about a provisional origin, with a trap potential \(m^2{\bf1}_{\{|x|_\infty\ge1/4\}}\), \(m=k^{.04}\). Integer rounding throughout changes radii by \(O(h)\). Temporarily use the pencil \(L_h+c_h-V/h\) plus this trap. Take the event where the common weight in Proposition~\ref{gauge:form} at \(s=1\) is at most a fixed constant chosen to give probability at least \(9/10\), uniformly in \(h\). On this event the bare pencil without the trap is bounded below by \(-C_{\rm well}\) in the square, by the lower form inequality. The same holds after adding the nonnegative trap. Test the upper form inequality with a fixed smooth bump supported in the middle eighth, where the trap vanishes, and use the lower bound on the gauge multiplier. This gives \(|a|\le C_{\rm well}\) for the trapped ground eigenvalue after increasing \(C_{\rm well}\).

Let \(\phi\) be the normalized real positive ground state for the area norm. The discrete IMS identity for a weight \(g\) gives
\[
\nfit{
\langle g\phi,(L_h+c_h-V/h+\mathrm{trap}-a)g\phi\rangle_h
       =\sum_{x\sim y}(g_x-g_y)^2\phi_x\phi_y .
}
\]
Use \(g=\exp(c m (|x|_\infty-1/4)_+)\), extending by the same formula across the boundary. The right side is at most \(C c^2m^2\|g\phi\|_{2,h}^2\), since \(mh=o(1)\). The lower form bound controls the left by \(m^2\|g\phi\|^2_{\{|x|_\infty\ge1/4\}}-2C_{\rm well}\|g\phi\|^2\). Thus the mass norm in \(|x|_\infty\ge.45\) is exponentially small in \(m\). With \eqref{disp:well:1} on the core, applying the IMS identity again with an ordinary cutoff zero on the inner .45 square, one on the exterior of the .50 square, gives gradient norm \(O(k e^{-c'm})\) beyond .51. A fixed smooth cutoff \(\chi\) equal to one through .56 and zero beyond .8 consequently gives
\[
\nfit{
\|[L_h,\chi]\phi\|_{2,h}\le Ck e^{-c'm},
 \quad {\cal D}(\phi)^{1/2}\le C k,\quad \|\phi\|_\infty\le C k^{3/2}.
}
\]
For the commutator use first differences on \(\phi\) and first and second differences on \(\chi\). These estimates do not use the size of a boundary in sites.

The area on which \(|\phi|\ge c_0\) in the middle square of radius .45 is at least \(c k^{-3}\), for a fixed small \(c_0>0\). Averaging over lattice locations gives a \textbf{deterministic} site there at which the event and \(|\phi|\ge c_0\) have probability at least \(c k^{-3}\). Translate the square so this site is \(o\). The translated square is strictly within the inner region of radius 4. Any additional requirement of \eqref{disp:well:1} for the entire core has negligible cost by its unconditional failure probability.

Now draw an independent uniform \(z\in[-C_{\rm well}-2,C_{\rm well}+2]\) and add \(u+\mathrm{trap}+z\) to the original pencil \(D\) \emph{inside the square only}. This is a deterministic translation of the Gaussian coordinates at each fixed \(z\) by \(-h(u+\mathrm{trap}+z)\). Its squared Euclidean length is at most \(C(1+u^2+k^{.16})\). The new ground eigenvalue is \(a+z\), with unchanged eigenfunction. Require
\[
\nfit{
|a+z|\le \epsilon_0=\exp(-k^{.012}) .
}
\]
The unconditional success mass is at least \(c k^{-3}\epsilon_0\). On success the translated field satisfies the required witness estimates with \(\psi=\chi\phi/\phi(o)\). Indeed changing the mesh from \(h\) to \(\eta\) multiplies mass norms by \(\sqrt k\), leaves the Dirichlet energy unchanged, and divides the operator by \(k\). This gives \(H^1\) norm \(<k^6\), residual \(<e^{-k^{.005}}\), and both form bounds of \eqref{eq:P42}, with slack.

\subsection{Retesting on the narrow slice}\label{ss:well:3}

One cannot divide a polynomial test failure by \(\epsilon_0\). For fixed \(z\) condition on all the Gaussian data except the common shift of the sites in the translated square \textbf{off the mask}. Its width as a variable of \(D\) is bounded above and below by constants. The lowest eigenvalue is a monotone function of this variable with derivative in absolute value equal to the mass outside the mask, by simplicity and differentiation. On the retained inputs this mass is at least \(1/2\) by \eqref{disp:well:2}, the bound on \(\phi\), and the mask area. Consequently the conditional probability of the retained event is at most \(C\epsilon_0\), by scalar integration. This remains an upper bound if the retained event depends on the variable.

At fixed \(z\) the marginal translation on the mask has squared norm \(O((1+u^2+k^{.16})k^{-60})\). Cauchy--Schwarz and the Gaussian density ratio give total test failure at most \(C k^{41-100}\) under this translation, including the independent sketch labels. Each failure is measurable in the preceding conditioning. Thus the loss of joint mass is at most \(C\epsilon_0 k^{-59}\). We may additionally impose \(\max_x |V_x|\le k^2\) on the translated core. Its failure has probability \(O(\exp(C_A k-c k^4))\) under any of the translations by a one-site tail and a union bound, negligible even against the retained interval. Finally cut the Gaussian likelihood at \(\exp(C(1+u^2+k^{.3}))\) under each individual translation. The log likelihood under that translation is normal of mean one half the squared shift and variance the squared shift. The lost mass is \(O(e^{-c k^{.3}})\) with \(C\) large. Normalizing once jointly over the field, the labels and the tuning variable and marginalizing over \(z\) proves the claim, increasing \(C\) once. This construction needs no rotations or conditioning of the subsequent independent pin variables.

\subsection{Transfer to the incident estimate}\label{ss:well:4}

To recall the incident estimate, a present site has total imaginary strength \(\sigma=e^{-k^{.9}}\), split into many ordinary pieces and a residual. Each piece of size \(b_1\) gets an independent real shift drawn with density proportional to
\[
\nfit{
\chi(y/A_*)\frac{b_1}{\pi(y^2+b_1^2)},\qquad A_*=k^{-C_0},
}
\]
using the cutoff in \S\ref{inw:38.3}. Closing an ordinary piece means replacing its imaginary term by the assigned real shift. For aggregate remaining strength \(a>0\), inverse \(G\) of the pencil \(H-E\) with the remaining negative imaginary terms, and an exterior passive source \(b\), put \(t_{\rm inc}=2i\sqrt a\, e_o^\top G b\). If \(\mu_o\) is the mean scalar coefficient of this update as defined just before \eqref{eq:P51}, we need
\[
\nfit{
\mathbb E_{\rm loc}\!\left[\left(|\mu_o|+|i+\xi A_*G_{oo}|^{-2}
   +{\bf1}_{\{A_*|G_{oo}|\le k^{604}\}}\right)|t_{\rm inc}|^2\right]
   \le k^{-600}\mathbb E_{\rm loc}|t_{\rm inc}|^2+e^{-Dk}.
}
\]
Here \(\xi>0\) is fixed and \(D\) can be prescribed. The source \(b\) is supported outside the core and obeys \(bb^*+a e_oe_o^\top\preceq-\Im G^{-1}\) throughout the pin variation, with \(\Im\) denoting the Hermitian imaginary part. The pencil is complex symmetric. Thus \(a|e_o^\top G b|^2\le\Im(b^*G b)-|b^*G b|^2\le1/4\), and \(Gbb^*G^*\preceq\Im G\). These two inequalities are also valid for the complex scalar multiple of a real source used in feedback. The local expectation is conditional on presence and a surviving subset. It includes all previously applied shifts at this tile. We use the pin thresholds and determinant notation of \S\ref{inw:41.3}.

Use Proposition~\ref{pr:chart} with precision \(k^2\) (thus \(\log M\le13 k^2,\ |d|M\le2 k^2\) eventually). Keep the mesh here and the chart geometry for that precision. All powers remain fixed powers of \(k\). Choose domain failures smaller than above. On the prior just constructed apply the separate independent real pin maps, leaving the central chart for completion. Injectivity and the joint Gaussian Jacobian bound in \S\ref{inw:23}, with the powers of the shifts chosen last, give densities \(F_1,F_c\le \exp(o(k^{.9}))\). The central completion uses the restricted limiting sum in \S\ref{inw:41.1}. No last Gaussian increment is needed. The additional Schur test in \eqref{eq:P28} is charged before changing any charts by the same joint domination. \S\ref{inw:41.2} starts with the witness above, directly before pin changes. Its pinned zero-space estimate uses \(\log(\rho/\eta)=O_A(k)\). After correction its boundary error is \(e^{-c k^{19.5}}\eta^{-1}\). Thus \S\ref{inw:41.3}--\ref{inw:41.4} apply with the chart and pin powers chosen in their stated order. The error \(e^{-D k}\) is available for every prescribed fixed \(D\), by fixing the Schur accuracy last relative to cap exponents and choosing the polynomial widths after the domain estimates. Neither a law at a conditional accepting history nor a bound after removing bad pin fibers is used.

More explicitly, in Proposition~\ref{pr:chart} take \(v=k^2\), \(K=v^{12B}\), \(a_0>1\) fixed. Then \(\lfloor h^{-1} K^{-2}\rfloor\ge K^{100000}\) eventually and \(\log M\le13v,\ |d|M\le2v\). The mask area in the \(\eta\) coordinates is \(O(k^{42}K^{-4})\). Retest \eqref{eq:P28} at the translated starting sample with its original sketch, at total failure \(O(k^{41})e^{-a k^2+o(k^{.9})}\). No pin interval is restricted by this test. All chart domains have inverse-polynomial radii in \(k\). For clarity, let \(v^{C_J}|y|\) bound the absolute Gaussian log Jacobian of one chart in Proposition~\ref{pr:chart}. Put \(\delta=k^{-W}\). Choose \(C_0\) and then \(W\) so the shifts fit the domains and
\[
    k^{2C_J}\big(k^{41-W}+k^{3-C_0}\big)=o(1).
\]
The first term covers all ordinary pins, and the second covers the single restricted central total. The maps are on disjoint sets. For fixed labels and independent draws they are injective on the domains. With the conventions of \eqref{eq:P32}--\eqref{eq:P34}, use \(\Theta_{-y}\) for each addition \(y\) to \(H-E\), including \(y=\delta\theta_i\) at an ordinary pin. Hence both conditional densities have the stronger upper bound \(\exp(C(1+u^2+k^{.3}))\), also after the independent draws are integrated out. Here conditional refers to the prescribed branch, with its auxiliary labels integrated against their joint law.

In \S\ref{inw:41.2} the weighted test \(e^{2\varphi}\chi_0\) has zero pin values. Its pairing with the witness residual is unchanged because \(\varphi\) vanishes also on the neighboring rows. The conjugation cost \(C c_0^2/(\rho^2 k)\) against the squared mass is absorbed by the pinned inequality with \(\rho=k^{-20}\). Testing each coefficient against the counting vector at a pin costs bounded \(H^1_\eta\) norm, since its square is \(4+\eta^2\). The error on the neighboring rows of \(D_0\) remains inside the core and costs \(O(\eta^{-1}e^{-c k^{19.5}})\) in counting norm. Thus \eqref{eq:P53}--\eqref{eq:P55} apply. For each \emph{fixed} shift vector the core compression cap follows after domination by averaging the common core mean. The probability bound is \(C e^{o(k^{.9})}\#\Omega\sqrt{M\#\Omega}\,e^{-D_1 k}\). Integrate this bound over shifts. It gives the averaged exceptional term of \eqref{eq:P56}, with no claim of a cap simultaneous on a cube.

To apply \eqref{eq:P56}--\eqref{eq:P58}, use the following estimates. At fixed other coordinates the two-point update confines each offending set in \eqref{eq:P56}'s entry test to length \(O(1/(K_1 L_i))\). The affine numerator comparison to an interval of length \(1/(4L_i)\) gives relative mass \(O(1/K_1)\) under \(|t_{\rm inc}|^2\). On a fiber \(I\), integration of the reciprocal affine denominators and extraction of the numerator's top coefficient give both inequalities in \eqref{eq:P57}. Hence except for the stated relative and absolute errors, the determinant costs \((C K_1)^m\sqrt{L^*}\). The small-column argument of \eqref{eq:P58} then applies even to a field-dependent large-diagonal set, since the bounds are simultaneous over minors.

For explicit slack take \(H_1=k^{60}\), since \(\|w_0\|_\infty=O(k^{6.5})\), \(n=O(k^{41})\), and \(k^W\|c\|_1=o(1)\) for every fixed \(W\). Take \(B_1=C_D k,\ \eta_1=k^{-604}\), and \(J=n B_1 H_1/\eta_1\le k^{707}\) eventually. In the contradiction after \eqref{eq:P58}, \(K_1=O(J^4)\) and \(P_1=O(J^9)\). Dividing by \(\sqrt{L_i}\) leaves upper bound \(O(J^{12})\) and lower bound \(\gtrsim J^{-2}q_0^{-1/2}\), so \(q_0\le J^{-40}\) suffices for large \(k\), including the contribution of the small diagonals. Choose \(C_0\) to fit \(k^3 A_*\) inside the central domain and ensure \(k^3 A_*\le k^{-10}\), then \(W>C_0+604+40\cdot707+2\) and larger than all map and screen requirements. This gives \(q_0=2k^{-W}k^{604}/A_*\) as required for every fixed \(D\).

Put \(Q_*=k^{604}/A_*\). At a fixed surviving subset integrate the old shifts. The large-shift contribution on the ideal small-response event is relative \(O(\sigma/\delta+\sigma A_* Q_*^2)=o(k^{-604})\) by \eqref{eq:P52} and the independent comparison draw in \S\ref{inw:41.4}. The actual Schur discrepancy in \S\ref{inw:41.4} is \(O(k^{41}e^{-a_0 k^2})\). It is supported on core sites outside the ordinary charts. The center and exterior source are retained. Even after the compression factors \(e^{2D_1 k}\) this beats every \(e^{-Dk}\). Transfer the ideal threshold \(2Q_*\) to \(Q_*\), paying bad sets absolutely by passivity. It remains to turn the small-response estimate into the stated incident bound.

We give the scalar argument of \cite[proofs of (37.6) and (38.25)]{bulk}, in the present parameters. For a piece of strength \(b_1\) write \(d_*=b_1/A_*\), \(z=(y+ib_1)/(y-ib_1)\), \(w=1+2ib_1G_{oo}\). Before truncation, \(z=e^{i\theta}\) is uniform on the circle. The deleted weight
\[
  D_*(\theta)=1-\chi(d_*\cot(\theta/2))
\]
has support of length \(O(d_*)\) about zero, is bounded by one and has Lipschitz constant \(O(1/d_*)\). Its value at zero is one. For \(|w|<1\), the Haar mean of \(z/(1-wz)\) vanishes. Thus \(\mu_o\) is minus its integral against the deleted weight, divided by \(1-O(d_*)\). If \(A_*|G_{oo}|\) is large, \(|1-wz|\ge2b_1|G_{oo}|-C d_*\) there. In general the integral is bounded by an absolute constant. Indeed for \(|w|>1/2\) center the angle at \(-\arg w\). When the deleted arc lies within \(C d_*\) of the center, integrate on a symmetric interval containing the arc of length \(O(d_*)\), subtracting the value of \(D_*\) at the center. The difference cancels the \(O(1/|\theta+\arg w|)\) singularity at cost \(O(1)\) after integration. For the constant part use \(wz/(1-wz)=(1-wz)^{-1}-1\), whose imaginary part is odd in the centered angle and whose real part is half the Poisson kernel minus \(1/2\). When the center is farther away the denominator is \(\gtrsim d_*\) on the support. For \(|w|\le1/2\) the estimate is immediate. At \(|w|=1\) the copy is decoupled and we take zero. Consequently
\[
 |\mu_o|\le C\min\{1,(A_*|G_{oo}|)^{-1}\}.
\]
Only \(d_*=o(1)\) was needed. Since \(\Im G_{oo}\ge0\),
\[
 |\mathrm i+\xi A_*G_{oo}|^{-2}
       \le C_\xi\min\{1,(A_*|G_{oo}|)^{-2}\}.
\] Use \(Q_*\) in the small-response bound, with slack in the absolute exponential order, to obtain \eqref{eq:P51} at deterministic statuses, including for the late source in a different tile. This last step still averages all old real shifts at the tested site.
\par
\section{Screening at the auxiliary spacing}\label{screencheck}
We use the initial screening argument of \S\S\ref{inw:42}--\ref{inw:45} under the core assumptions below. The iteration needs only the single-precision case. We give the comparison also at the coarser resolution \(t=k^{.95}\) with error \(e^{-Dk}\).

\subsection{Parameters and law}\label{ss:screencheck:1}

Write \(r=k\) or \(r=t=k^{.95}\), so \(r\le k\le r^{20/19}\). At level \(r\) take
\[
\nfit{
\lambda=h_r,\quad c_-r\le\log(1/h_r)\le c_+r,\quad M=\lambda^{-2},\quad
 h=\sqrt r\,\lambda,\quad L=\sqrt r,\quad E=4-d,\quad |d|M\le C_A r .
}
\]
Here \(c_-,c_+\) are fixed positive bounds. In the constants below \(A\) can range over this compact interval. Its lower bound controls the room for charts, and its upper bound all site counts and logarithmic losses. For \(E=4+\lambda^2((2\pi)^{-1}\log(1/\lambda)-u)\) this requires only \(|u|=O(r)\). In the coordinates of the inward evolution the mesh is \(h\), in continuum coordinates it is \(\lambda\). Use a periodic square of \(N\) sites per side tiled at pitch \(P_*\sim100/\lambda\), with \(\log N=O(k)\). Set \(P=r^{.9}\), \(p=\sigma=e^{-P}\).

Tiles are independent. Each has a primary branch of mass \(p\), with the ordinary pin law of \S\ref{inw:38.2}, the conditional core input bound \eqref{eq:P41} \textbf{jointly with the sketches}, the chart domains before the shifts and full independent uniform pin intervals. The center has damping \(\sigma\). The other alternatives can include a rarer mark with its own fixed damping. Require a bounded number of alternatives, a deterministic bounded nonnegative damping for each alternative, and total single-tile real density \(\le3\) relative to the Gaussian. Flags and changes involve only the cores. In particular the common ring \(20L\) to \(75L\) about any tile center is untouched independent Gaussian even given the cores. The secondary mark needs no pin or resonance condition. Total density alone would not imply this ring property.

For the common white-noise cells of \secref{proxy}, marginalizing a fine branch preserves its mass and density upper bound. Its new subdensity is the conditional expectation of the old one given the coarse cells. By independence on disjoint sets, only coarse cells meeting the old core enter. The support therefore grows from continuum radius \(8+o(1)\) to at most \(9\) for large \(r\), leaving the common ring free even from neighboring cores. This suffices for the first inner field. The primary branch in the second experiment is drawn fresh on the coarse mesh.

Let \(G=(H_{\rm exposed}-E-iUU^\top)^{-1}\) in counting units with mark columns \(\sqrt a\,e_x\) (zero when absent), optionally adjoining one or two deterministic unit point columns. Take a prescribed source column \(U_j\) and a distinct target \(U_i\). Then, for each fixed \(c,D>0\),
\begin{equation}
\fit{
\mathbb E|U_i^\top G U_j|^2\le e^{-Dk}
 \quad\text{if}\quad
 \lambda\,{\rm dist}_\infty(i,j)\ge \exp(c r^{.91}).
}\label{disp:screencheck:1}
\end{equation}
This includes both types of marks, a mark and a probe, and two probes, with the optional probes used only as endpoints. Without probes the expected fourth moment of a prescribed scattering row in continuum lengths is at most \(r^{-2}e^{8P+o(P)}\). The same bound up to constants holds for the sum divided by continuum area, since the prospective center density is bounded. Neither estimate imposes a global flag pattern.

\subsection{Precision and local estimates}\label{ss:screencheck:2}

\par\smallskip\noindent\(\bullet\)\enspace \textbf{Charts.} The hypotheses preceding Proposition~\ref{pr:chart} separate chart precision from the edge shift. At one level use chart parameter \(v=C_A' r\) with \(\log M\le13v,\ |d|M\le2v\), choosing the accuracy after \(D\) and the volume bound. Alternatively use \(v=r^2\) throughout, including on the primary core, with fixed chart accuracy \(a_0>1\). This latter choice works for all fixed \(D\) and both levels with the same level-dependent law. Indeed \(K_{\rm ch}=v^{12B}\), \(\lfloor\sqrt M K_{\rm ch}^{-2}\rfloor\ge K_{\rm ch}^{100000}\) eventually, and the scaled chart side is \(O(\sqrt r K_{\rm ch}^{-2})\). In cells of side \(\rho=r^{-20}\) the \(r^{120}\) disjoint candidates of \S\ref{inw:45.2} still fit. All chart radii and bounds cost powers of \(r\). Choose \(w=r^{-W}\) last so the joint log Jacobian in \eqref{eq:P33} is \(o(1)\) on \(O(r^{41})\) pins. The ring coverage failure is \(O(r^{41})(e r^{-140})^{\lfloor r^{60}\rfloor}\). The separate retest of \eqref{eq:P28} at the starting field costs \(O(r^{41})e^{-av+o(P)}\) by joint domination, and \eqref{eq:P34} gives error \(e^{-a_0v}\). Even at precision \(v=r^2\) the Dirichlet inverse used in \S\ref{inw:45.3} costs \(O(n_{\rm ch}^2)\) for chart side \(n_{\rm ch}\le C\sqrt M\) in sites, by the small-square bound in \S\ref{inw:23}. Its logarithmic cost is \(O(r)\). Polynomial domain failures are handled by the core construction and ring coverage, never charged directly against an exponential cap.

\par\smallskip\noindent\(\bullet\)\enspace \textbf{Forms.} In \eqref{eq:P65} take Gaussian moment \(C_D k\) and set \(m_0=\sqrt{k/r}\le r^{1/38}\). On side \(s\) the mean of \(\|g\|_\infty+\sum_j\|m\partial_j g\|_4\) in the proof of \eqref{eq:P65} is \(O_A(s)\) since \(\log M=O(r)\), and its Lipschitz constant is \(O(s/\sqrt r)\). Thus the relative form error is \(C_D m_0 s\), including the deterministic term \(O_A(s^2)\) of either sign. Partition at scale \(c_D/m_0\) to obtain lower bound \(L_h/2-C_Dm_0^2\) and \(H^1\)-to-\(H^{-1}\) bound \(O_D(m_0^2)\). In \eqref{eq:P66} the gradient perturbation and reading mass error are \(O_D(m_0\rho\sqrt r)\). Coercivity in \eqref{eq:P68} uses \(m_0^2\rho^2=o(1)\), and its boundary error \(e^{Ck-cr^2}\) suffices. The perturbation in \eqref{eq:P69} costs \(O_D(m_0 R'\log r)=o(1)\) since \(R'\le r^{-.03}\). All collar and lift bounds therefore survive. Only local base dominations enter.

\par\smallskip\noindent\(\bullet\)\enspace \textbf{Pole and path costs.} For the stronger coarse error use \(1-s=r^{-.155}\) in \eqref{eq:P59}--\eqref{eq:P62}, retaining displacement \(w e^{-r^{.16}}\). The per-variable near-root cost \(O(r^{.155}e^{-r^{.005}/2})\) sums to \(o(1)\). A cap \(e^{Ck}\) now costs \(O(k r^{-.155})=o(P)\) in the logarithm, whereas the original exponent \(.13\) would not suffice at \(k=r^{20/19}\). The sparse test costs \(O(r^{.40}(r^{.16}+\log r))\). Use height \(e^{-C_{\rm ht} k}\) after substitution, with \(C_{\rm ht}\) chosen after the inverse caps independently of the clock constant \(C_*\) of \secref{recursion}. This gives phase defect at least \(e^{-Ck}\) in \eqref{eq:P63}. The determinant failure in \eqref{eq:P70} is \(O(e^{-c r^{1.66}})\) from \(r^{1.5}\) increments. The path costs \(O(r^{.77}\log r+r^{.56})\) for the fine path following \eqref{eq:P73} are unchanged. Thus \eqref{eq:P75} holds with \(e^{o(P)}\) and \(e^{-Dk}\). The only \S\ref{inw:41} minor estimate used here is the affine denominator calculation in \eqref{eq:P57}.

\subsection{Mixed law and iteration}\label{ss:screencheck:3}

For \eqref{eq:P78} integrate the tile of each diagonal term \textbf{before conditioning on its flag}, freezing the other tiles. Bound each alternative's subdensity by 3, fix its damping, and integrate that Gaussian coordinate at height \(b>0\). The scalar Poisson bound gives \(C\sqrt M\) per alternative. Hence
\[
\nfit{
\Pr(\|G\|>1/b)\le C b N^2\sqrt M .
}
\]
Indeed such a singular value forces imaginary trace at height \(b\) at least \(1/(4b)\). This uses no product of density costs over the volume. In the second experiment one can pay \(1/p\) for the single prescribed primary branch. The ring and gap upper comparisons cost bounded factors. Taking \(b=e^{-C_Dk}\) absorbs all these losses.

The first inner square in \S\ref{inw:44.3} is arbitrary. Redraw the second with the primary branch only. As in \S\ref{inw:45.3}, cap the current first, use the ring lower comparison, apply inverse and chart tests, then extend the nonnegative pin integrals to the full intervals before \eqref{eq:P75}. Return by passivity and the upper comparisons. Thus \eqref{eq:P79} has coefficient \(B=e^{2P+o(P)}\) multiplying \textbf{primary} absorption at that tile. Total layer absorption dominates primary absorption. With \(F(m)\) the expected total far absorption, summing and increasing the error order gives
\[
\nfit{
F(m)\le B(F(m)-F(m+1))+e^{-Dk},
 \qquad F(m)\le e^{-(m-3)/B}+e^{-Dk}.
}
\]
Stop before an observation probe enters a boundary patch. A continuum separation \(R\) permits \(\gtrsim R\) layers, giving \eqref{disp:screencheck:1}. Summing fourth-power increments gives \(O(B^4)\) in continuum lengths, equivalently \(L^{-4}e^{8P+o(P)}\) after absorbing polynomial factors. This replaces the reference-side comparison and the conversion to \(e^{2K}\) at the end of \S\ref{inw:45.4}. No identity between \(r\) and \(Md+\log M/(4\pi)\) is used.

\subsection{Restriction to a smaller periodic box}\label{ss:screencheck:4}

For two probes put \(J=(e_x,e_y)\), \(R_0=J^\top GJ\) before adding probes. The measured entry equals \((R_0)_{12}/\det(I-iR_0)\). On the inverse cap the determinant costs at most \((1+e^{C_D k})^2\). Thus \eqref{disp:screencheck:1}, with increased order and a union bound, gives unprobed entries \(\le e^{-Dk}\) simultaneously at all indicated separations outside probability \(e^{-Dk}\). This is a probability estimate, with no untruncated second moment claim.

Retain whole tiles in a smaller periodic square \(Q\), with restriction \(P_Q\). For the pencils \(A=G^{-1}, A_Q=G_Q^{-1}\),
\[
\nfit{
P_Q G-G_Q P_Q=G_Q(A_QP_Q-P_Q A)G .
}
\]
The middle factor has only boundary hopping terms. For interior rows at the indicated separation from the seam use the unprobed bound on the left leg and the cap on the right. All counts cost \(e^{O(k)}\), so the compression error has arbitrary exponential order. Scattering observables on exceptions are bounded by unitarity. In particular at \(t=k^{.95}\) one may restrict again to side \(e^{C t^{.91}}\) before comparing with pure \(t\). If the one-tile difference is only replacement of absence mass \(p_k\) by the late branch, box variation costs at most \(O(e^{2C t^{.91}}p_k)\), still negligible after any fixed box power since \(t^{.91}=k^{.8645}\).
\par
\section{The logarithmic singularity at a contact}\label{point-bridge}
We use the operator norm bound in \eqref{disp:proxy:2} and the moment estimate \eqref{disp:proxy:11}. The two point singularities cannot be estimated by multiplying that operator norm by the dimensions of the two grids.

Take \(k\) large, \(t=k^{.95}\), \(\log(1/h)=Ak+o(1)\), \(\log(1/h')=At+o(1)\), with integral reciprocals, \(A>0\) fixed. Take side \(R=100m\) with \(\log R\asymp k^{.91}\), and physical cells at both resolutions starting at the same tile corners. Distances and areas in this section are in continuum units. Use the independent tile comparison of \secref{proxy}, with physical parameter \(|u|\le 1+\log R\). Each exposed tile is a joint draw of a flag and a real base. Keep the core measurability of the flag subdensities in \secref{screencheck}. For the comparison of the fields it suffices that the \emph{unconditional} base law have density \(\le3\) on each tile. The density bound alone would give no locality of the projected flags. Carry the flag along and complete fine white noise within cells. Marginalizing to the coarse cells preserves the flag probabilities. In particular if the original subdensities are \(p F_1,1-p F_c\), then the two new ones are \(p\,\mathbb E_{\rm ref}(F_1\mid V'),1-p\,\mathbb E_{\rm ref}(F_c\mid V')\), with exactly the same upper bounds on the \(F\)'s. The conditioning is under the untilted joint Gaussian. These functions use only cells meeting the old core. The prospective centers are the same points on both grids.

\subsection{Removing the point singularity}\label{ss:point-bridge:1}

Use \(D=h^{-2}(E-H)\), \(R_h=D^{-1}\) and the area scalar product. For a grid point \(x\) put \(b_x=h^{-2}{\bf1}_{\{x\}}\) and \(F_h(x,y)=\langle b_x,R_h b_y\rangle_h\). This equals \((E-H)^{-1}_{xy}\) in site units. We claim that for each \(D_0\) with probability \(1-O(R^{-D_0})\), on the entire array of prospective centers,
\begin{equation}
\fit{
\left\| F_h-F_{h'}-\tfrac1{2\pi}\log(h'/h)\,I \right\|_{\rm op}
                 \le R^{-D_0}.
}\label{disp:point-bridge:1}
\end{equation}
In \eqref{disp:point-bridge:1} both restricted matrices are defined before adding the contacts.

Discard an event of probability \(O(R^{-D_0-2})\) so both real scaled inverse norms are at most \(R^C\) by \eqref{disp:proxy:11}. Also impose the form bounds \eqref{disp:well:1} at unit scale, using a bounded-overlap partition of unity, and on all disks below, with failure at most \(e^{-c t}\) after choosing the constants. These local estimates cost bounded factors under the law of each mesh by replacing the finitely many intersected tiles. In the small disks one may use independent padding of the noise. Throughout the proof of \eqref{disp:point-bridge:1}, powers in \(R^C\) for the a priori bounds are fixed before the disk radius. In particular \(R_h\) maps \(H^{-1}\) to \(H^1\) with norm \(\le R^C\), using the area norm and the lattice gradients. Indeed \(D+\beta I\) is coercive in \(H^1\) for \(\beta=C k^2\), and the scalar spectral multiplier \((D+\beta)^{1/2}D^{-1}(D+\beta)^{1/2}=I+\beta D^{-1}\) is bounded in \(L^2\). The point functionals have \(H^{-1}\) norm \(O(\sqrt k)\) by \eqref{disp:well:2}. Also \(r^{-1}\|v\|_{2,h;B_{2r}}\le C\sqrt k\|v\|_{H^1}\) for \(h\ll r<1\). These estimates hold on the coarse grid too.

Choose \(r=R^{-B}\), with fixed large \(B\) chosen below. Then \(h'\ll r^C\) for any fixed \(C\). Let \(K_r\) be the free lattice logarithm in \S\ref{inw:43}, with \(L_h K_r=b_0\), normalized by
\[
\nfit{
K_r(z)= (2\pi)^{-1}\log(r/|z|)+O(h/|z|)\quad(z\ne0),\qquad
 K_r(0)=(2\pi)^{-1}\log(r/h)+c_* .
}
\]
The constant \(c_*\) is the same for both grids by scaling the single infinite-lattice kernel. On the annulus \(|z|\asymp r\), the difference between the forward gradients and those of the continuous logarithm is \(O(h/r^2)\). To see this last estimate, cut the Fourier multiplier near zero by a radial smooth function. For a first difference subtract the multiplier of the first derivative of the continuum logarithm, with that cutoff. The remaining periodic multiplier is smooth away from zero, bounded there in magnitude with derivatives of order \(j\) bounded by \(C_j|\theta|^{-j}\). A dyadic annulus of radius \(s\) contributes at most \(C_Js^2(1+s|z|/h)^{-J}\) before division by \(h\), by integration by parts. Summing at \(J=4\) proves the bound. The continuum high frequencies have rapidly decreasing inverse transform away from zero by the same dyadic estimate. The identical comparison for the logarithm without a difference uses the common additive constant.

Use a smooth radial cutoff \(\chi\) equal to one through \(1/3\) and zero from \(2/3\) on. Center \(f_x=\chi((\cdot-x)/r)K_r(\cdot-x)\), and put \(j_x=b_x-L_h f_x\). This is supported in the annulus, is \(O(r^{-2})\) there, and differs in supremum norm from the samples of a common smooth annular profile by \(O(h r^{-3})\). Indeed the discrete product rule uses only \(K_r\), first differences of \(K_r\), and differences of the cutoff there. The profile is a dilation \(r^{-2}j((z-x)/r)\) with \(j\) smooth and of integral one. In step coordinates the \(L^2\) norm of the discrepancy is \(O(h/r^2)\). The energy of \(f_x\) equals \(f_x(x)-\langle f_x,j_x\rangle_h=O(k)\). Its \(L^2\) norm is \(O(r)\) by summing the square of the logarithm. Write \(W=D-L_h\). Then
\[
\nfit{
\|W f_x\|_{H^{-1}}\le C r k^C .
}
\]
Indeed cut any test off on a doubled disk. Its local gradient plus its \(r^{-1}\) times mass norm is bounded by \(C\sqrt k\) times its global \(H^1\) norm by the preceding point estimate. Apply the small-square bilinear bound of \secref{well} plus \(r^2|c_h-u|\) against the massive local form.

Let \(q_x=j_x-W f_x\). The identity \(b_x=D f_x+q_x\) gives
\begin{equation}
\fit{
F_h(x,y)=\langle j_x,R_h j_y\rangle_h+
 {\bf1}_{x=y}\big(f_x(x)+\langle f_x,j_x\rangle_h\big)+O(R^C r).
}\label{disp:point-bridge:2}
\end{equation}
Here \(\|j_x\|_{H^{-1}}\le C\sqrt k\) by its bounded mass in absolute value. In the middle term the true extra correction is \(-\langle f_x,W f_x\rangle_h\), already covered by the error. Distinct cutoff disks are disjoint. By the annular profile, the scalar product in \eqref{disp:point-bridge:2} is a common constant plus \(O(h/r)\). By the isometry of \secref{proxy}, the two first terms on the right, meaning the regular Green pairings on the two grids, differ by at most \(C r^{-2}\|\mathcal R_h-\mathcal R_{h'}\|+O(R^C h'/r^3)\). In area norm the step embedding uses the same physical square on both grids. Choose \(B>C+D_0+6\), then use \eqref{disp:proxy:2} with the fixed extra powers required for \(r^{-2}\). Summation over at most \(C R^2\) points now proves \eqref{disp:point-bridge:1}.

\subsection{A multiplicative comparison of angular displacements}\label{ss:point-bridge:2}

Use strength \(\sigma=e^{-k^{.9}}\) at each active center and no other probes, in both experiments. Restrict \eqref{disp:point-bridge:1} to any subset of active centers. Up to complex conjugation the scattering matrix is
\[
\nfit{
S(F)=2(I-i\sigma F)^{-1}-I.
}
\]
All real symmetric \(F\) give unitaries. For real diagonal position data \(X\),
\[
\nfit{
[X,S(F)]=2i\sigma (I-i\sigma F)^{-1}[X,F](I-i\sigma F)^{-1}.
}
\]
Adding a scalar \(b I\) leaves the middle commutator unchanged. On the two sides the relative factors have norm at most \(1+\sigma |b|\), by the resolvent identity and contraction of the inverse. Consequently the square displacement is multiplied by at most \((1+\sigma |b|)^4\), in either direction. A direct entry error of order \(\sigma k\) per pair would not be summable at the volume being used.

Use both chord coordinates in both directions on the torus of side \(R\), and divide the squared Hilbert--Schmidt norms by \(R^2\). This normalization gives exactly the lattice area-normalized displacement, since both lengths in each quotient are multiplied by \(h\). On the good event of \eqref{disp:point-bridge:1}, the additional operator error in \(S\) is at most \(2\sigma R^{-D_0}\). By Hilbert--Schmidt Cauchy--Schwarz, using \(\|X\|\le C R\) and \(O(R^2)\) channels, this error changes the normalized energy by \(O(R^{2-D_0})\). Any normalized energy is at most \(C R^2\), so the bad event costs the same. This proves, for the mean energies of the fine experiment and its projected law,
\begin{equation}
\fit{
{\cal E}_{h}\le (1+C k\sigma)^4{\cal E}_{h'}+O(R^{2-D_0}).
}\label{disp:point-bridge:3}
\end{equation}
The volume, not the number of lattice sites, enters the additive error. No likelihood ratio was multiplied across the volume.
\par
\section{Localization of a scattering column}\label{localize}
We use a pure marked sample to bound the effect of a change of law in some of the tiles. For the mixed law we only need an inverse cap and a coupling to the pure law. The argument controls the displacement even on the event of a disagreement near the source.

\subsection{Claim and assumptions}\label{ss:localize:1}

Let \(s=k\) or \(s=t=k^{.95}\), \(c_-s\le\log(1/h_s)\le c_+s\) with fixed positive bounds as in \secref{screencheck}, and let the continuum pitch \(b=100+O(h_s)\) be an integer number of lattice steps. Use aligned periodic squares with sides divisible by \(b\). Up to rounding set
\[
\nfit{
R=R_s=e^{C_1s^{.91}},\qquad \rho=R^{1/8},\qquad R\le W\le e^{Cs}
}
\]
for fixed \(C_1>0,C>0\). All estimates below are for sufficiently large \(s\). Use physical counting matrices
\[
\nfit{
A_V=H_V-E-iU_V U_V^*,\qquad G_V=A_V^{-1},\qquad
  S_V=I+2iU_V^*G_VU_V,\qquad V\in\{R,W\},
}
\]
with the real nearest-neighbor hopping of size one, a real diagonal, and columns \(\sqrt{a_j}e_j\) at prospective centers, \(0\le a_j\le1\), including zeros. For the symmetric unitary \(S_V\) use the doubled chord and the normalized source energy
\[
\nfit{
r_V(i,j)^2=\frac{4V^2}{\pi^2}\sum_{\nu=1}^2
        \sin^2\!\left(\frac{\pi(i_\nu-j_\nu)}V\right),\qquad
 X_i(V)=b^{-2}\sum_j r_V(i,j)^2 |(S_V)_{ji}|^2 .
}
\]
Coordinates are scaled. The normalized expected energy \(F(V)=V^{-2}\mathbb E\sum_{i,j}r_V(i,j)^2 |(S_V)_{ji}|^2=\mathbb E X_i(V)\) by tile translation invariance. It equals the lattice normalization since both numerator and area scale by the same factor. In particular changing pitch at fixed tile count leaves the normalized quadratic functional of a fixed \(S\) exactly unchanged.

On \(R\) use the pure product tile law of level \(s\). On \(W\) use either the same product law or the mixed product specified below. Keep all parameters of the pure law fixed when changing volume, including any residual fraction entering the central shift density of \S\ref{inw:38.3}. The test takes place at time zero. We use two inputs.

\par\smallskip\noindent\textbf{1.}\enspace On the pure \(R\) torus, for a sufficiently large prescribed fixed \(D_1\) and all deterministic distinct sites \(x,y\), with \(J=(e_x,e_y)\) and continuum torus max distance \(r\), assume
\begin{equation}
\fit{
\mathbb E |(A_R-iJJ^*)^{-1}_{xy}|^2
       \le C'e^{-D_1s}
       \qquad(r\ge\rho/(100\lceil s\rceil)).
}\label{disp:localize:1}
\end{equation}
   This follows from \eqref{disp:screencheck:1} for its one-level case with \(c=C_1/10\). The stronger profile \(\exp(-r/e^{3s^{.9}})+e^{-D_1s}\) allows \(\rho=e^{4s^{.9}}\) throughout instead. A source may already carry a contact. No conditioning on its status is made.

\par\smallskip\noindent\textbf{2.}\enspace For either volume, for each fixed \(D_0\), the probability of \(\|G_V\|>e^{Bs}\) is at most \(e^{-D_0s}\) for some fixed \(B\). We use the same bound for \(\|A_R\|\), immediate from Gaussian tails, and for the inverse with two added probes on \(W\) only when testing mixed two-probe screening.

For the second input, with finitely many statuses of deterministic strengths per tile, a constant bound on the \textbf{total} one-tile density relative to the product Gaussian suffices. In the trace proof of \eqref{eq:P78}, fix the exterior, split the integrating tile into statuses and bound each subdensity by that constant. At height \(v>0\) the integral of each diagonal imaginary part is bounded by this constant times \(\pi\) times the supremum of the one-coordinate Gaussian density in physical potential units, per status, by the scalar Schur complement. This costs \(e^{O(s)}\) including the site count, with no product of density bounds over the torus. A least singular value below \(v\) at zero implies imaginary trace at least \(1/(4v)\) at height \(v\), by the inverse identity for the imaginary part. This gives the cap with \(B\) chosen before \(D_1\). Invertibility at zero holds almost surely by absolute continuity and the diagonal monomial.

Write \(\delta=0\) in the pure case. In the mixed case \(s=t\), \(W\) has the tile count of \(R_k\) after coarsening, and \(\delta=p_k=e^{-k^{.9}}\). Suppose the input and output conditional densities of a present pure \(t\) tile are \(F_{1,t},F_{c,t}\), and those of a projected late tile are \(L_1,L_c\), all relative to the same Gaussian on the \(t\)-mesh. The mixed subdensities are
\begin{equation}
\fit{
p_tF_{1,t},\quad p_k L_1,\quad 1-p_tF_{c,t}-p_k L_c
}\label{disp:localize:2}
\end{equation}
for an early contact, a late contact and absence. Assume nonnegativity. Keep the first and third parts identical in both samples. For the remaining mass \(p_k\) give the mixed tile a late contact of input law \(L_1\) and the pure tile an absent status of law \(L_c\). This realizes the pure absence density \(1-p_tF_{c,t}\) exactly. The tile discrepancies are independent with probability at most \(\delta\). This coupling uses the actual subdensities, without conditioning either experiment on the absence of late contacts. Marginalizing a coupling of Gaussian tile measures preserves an upper bound on any density by conditional expectation. The argument needs no locality inside a tile of the projected density.

For any fixed \(D>0\) the conclusions are
\begin{equation}
\fit{
\begin{aligned}
 |F(W)-F_{\rm pure}(R)| &\le C'\eta_s,\\
 \mathbb E\left(\ell^{-2}\sum_{i\in Q} b^2 X_i(W)-F_{\rm pure}(R)\right)_+
       &\le C'\big(\eta_s+\rho^3/\ell\big),\\
 \eta_s&=e^{-Ds}+\rho^4/R^2+\delta\rho^4 ,
\end{aligned}
}\label{disp:localize:3}
\end{equation}
for each deterministic continuum square \(Q\) of side \(\rho\le\ell\le W\). Increasing the screen exponent after fixing \(D\) is allowed. The only probability requirement on the pure screen is one sufficiently large finite exponent for all volumes and uses at a level.

\subsection{Recovering the bare entries without circular losses}\label{ss:localize:2}

Bound the number of sites on either torus by \(e^{Ls}\) for fixed \(L\). Choose \(D_0>D+2C+10\), then the cap exponent \(B\) in input 2, then \(H>L+3B+D_0+5\), and finally
\[
\nfit{
D_1>D_0+2L+2H+4B+5 .
}
\]
For \(P=J^*G_RJ\) the compression with the probes is \(P(I-iP)^{-1}\). Its \(12\) entry is \(P_{12}/\det(I-iP)\), even when one or both sites carry a contact. On the bare inverse cap the determinant has modulus at most \((1+e^{Bs})^2\). Markov's inequality and the union bound over at most \(e^{2Ls}\) ordered pairs in \eqref{disp:localize:1} now give
\begin{equation}
\fit{
|(G_R)_{xy}|\le e^{-Hs}\quad
 \text{for every such pair}
}\label{disp:localize:4}
\end{equation}
on the cap except with probability at most \(e^{-D_0s}\). Thus between any two separated sets as in \eqref{disp:localize:4} the operator norm is at most \(e^{(L-H)s}\). The probability of cap failure itself will be paid against a bounded scattering observable. No inverse size multiplies that probability.

\subsection{Coupling a row and controlling the discrepancy event}\label{ss:localize:3}

Fix a source \(o\). Couple the complete tiles meeting the square of max radius \(2\rho\) about \(o\) by the preceding coupling, independently across tiles. Fill the rest of the pure \(R\) torus independently. Write \(J_{\mathcal B}\) for the partial identity from the pure torus to the large torus on this union \(\mathcal B\) of tiles and zero elsewhere. The marginal of the small torus is exactly pure. Work on \eqref{disp:localize:4} and the caps.

When all tiles of \(\mathcal B\) agree, take \(J_\chi\) to be the partial identity on the square of radius \(\rho/2\). Then
\[
\nfit{
G_W e_o-J_\chi G_R e_o
   =-G_W(A_W J_\chi-J_\chi A_R)G_R e_o .
}
\]
Only crossing bonds remain in parentheses, of norm at most eight, applied to the two boundary layers. By \eqref{disp:localize:4} the right hand side has norm at most \(8e^{(L-H+B)s}\). This also controls the difference of the scattering columns up to a factor two, identifying center coordinates by the same cutoff, since the contact amplitudes agree on the common square and are at most one. The remaining pure tail outside that square has norm at most \(2e^{(L-H)s}\). No periodic seam is identified across the two tori.

On a discrepancy, paying \(W^2\) would be too expensive. Use \(n=\lceil s\rceil\) disjoint square annuli between radii \(\rho/4\) and \(\rho/2\), each of width \(\rho/(8n)\), separated by the same width. The sets of tiles meeting them are disjoint for large \(s\). In the mixed case the probability every annulus meets a discrepancy tile is bounded by
\[
\nfit{
(C'\rho^2\delta)^n\le e^{-D_0s},
}
\]
since \(s^{.91}=k^{.8645}\) and \(-\log\delta=k^{.9}\). Choose a clean annulus on the complement. Selection costs no resolvent conditioning because \eqref{disp:localize:4} holds simultaneously.

Let \(v=G_W e_o\) and \(f=A_R J_{\mathcal B}^*v\). Its support is contained in the source, discrepancy tiles, and the two boundary layers of \(\mathcal B\). Indeed the interior equations agree everywhere else. Also \(\|f\|\le e^{2Bs}\). In the two lattice layers straddling the middle of the chosen annulus all sites have distance at least \(\rho/(100n)\) from this support, so \(J_{\mathcal B}^*v=G_R f\) has norm there at most \(e^{(L-H+2B)s}\). For the indicator \(\theta\) of the exterior of this middle square,
\[
\nfit{
\theta v=G_W[A_W,\theta]v,\qquad
    \|\theta v\|\le 8 e^{(L-H+3B)s}.
}
\]
Thus the entire far column is small even when there are many discrepancies farther out. The same proof with \(v=(A_W-iJJ^*)^{-1}e_o\), \(J=(e_o,e_y)\), \({\rm dist}(o,y)\ge\rho\), only adds \(y\) to the possible support of \(f\). The commutator is unchanged. Unitarity on the bad event and this bound on the good event give mixed two-probe mean square \(O(e^{-Ds})\) at these distances, and mixed expected scattering mass beyond \(\rho\) of the same order. This is the long-distance screening needed here. It does not assert the full pure profile at shorter distances.

Let \(Y_o\) be the pure row energy restricted to distances at most \(\rho/2\) in max norm. For displacements inside that square the two doubled chord squares differ by at most \(C'\rho^4/R^2\) by Taylor's formula, since their common leading term is \(4|i-j|^2\). The weighted difference from the column error is bounded by \(C'W^2\) times its norm, using Cauchy--Schwarz and unitarity. On a discrepancy with a clean annulus each row costs at most \(C'\rho^2+O(e^{-Ds})\), and the probability of any local discrepancy is at most \(C'\rho^2\delta\). Exceptional caps, \eqref{disp:localize:4} failures and failure of all annuli cost at most \(C'W^2e^{-D_0s}\) in expectation. We conclude
\[
\nfit{
\mathbb E|X_o(W)-Y_o|\le C'\eta_s,\quad
 0\le F_{\rm pure}(R)-\mathbb E Y_o\le C'e^{-Ds},\quad
 0\le Y_o\le C'\rho^2.
}
\]
This proves the first line of \eqref{disp:localize:3} with leading coefficient one.

\subsection{Spatial averages and the two levels}\label{ss:localize:4}

Construct all \(Y_i\) using independent conditional coupling kernels and fillers given the large sample. For disjoint neighborhoods the variables are independent, since each uses only its own tiles and auxiliary randomness. The number of dependent neighbors of any one variable is \(O(\rho^2)\). The standard deviation of \(b^2\ell^{-2}\sum_{i\in Q}Y_i\) is therefore \(O(\rho^3/\ell)\). The normalized center count differs from one by \(O(b/\ell)\), costing at most \(O(\rho^2/\ell)\) against the truncated mean. Summing the expected absolute row differences proves the second line of \eqref{disp:localize:3}, with no union bound over choices of the box. For the original torus this gives the analogue of \eqref{eq:A5} at \(\ell=e^{c k}\) for each fixed \(c>0\) fitting the torus, even at \(\ell=R_k\). It bounds excess over the \textbf{pure small-torus mean}. A bounded threshold requires a separate bound on that mean.

For \(s=k\) the two terms beyond \(e^{-Dk}\) are \(R_k^{-3/2}\) and zero. After changing mesh and inserting the early contacts, \(s=t\) satisfies \(\log W=C_1 k^{.91}+o(1)=o(t)\) and \(R_t\ll W\). The additional error is \(e^{C_1 k^{.8645}/2-k^{.9}+o(1)}\). These terms are summable along the nested scales down to a sufficiently large fixed cutoff. The estimates do not introduce an additional factor per level.
\par
\section{The initial second moment at bounded shifted energy}\label{recursion}
The model, coordinates and local definitions are those of \secref{well}. Write \(h_k=1/\lceil e^{Ak}\rceil\), with fixed \(A\) eventually chosen large. Tile pitch is 100, exactly. In particular the lattice pitch is even. A torus of continuum side \(R\) is a square array of these tiles. All norms and expectations below include the mark status. An empty row has energy zero. At every active site the physical real field has already undergone its ordinary pin changes. The central chart remains untouched. Recall the physical transmission matrix
\[
   G=(H_{\rm aux}-E-iUU^\top)^{-1},\qquad
   S=I+2iU^\top GU,\qquad U_j=\sqrt{a_j}e_j
\]
at the current strengths \(a_j\). We always measure lengths in the normalized positions, while keeping the original counting-coordinate strengths. Use doubled chords
\[
             x_j=(R/\pi)(\cos(2\pi j_\nu/R),\sin(2\pi j_\nu/R))_{\nu=1,2}.
\]
The energy of row \(i\) is \(d_i=\sum_j|S_{ij}|^2|x_i-x_j|^2\). Here \(j_\nu\) denotes a coordinate in the normalized positions.

Use the marked law of \S\ref{inw:38} on each tile, with the following conventions.

\par\smallskip\noindent\textbf{1.}\enspace \(P=k^{.9},\ p=\sigma=e^{-P}\). The first subdensity relative to the original Gaussian is \(p F_1\). It carries a damped port of strength \(\sigma\) at the center. The other subdensity is \(1-pF_c\). The two functions are probability densities, each \(\le e^{o(P)}\). Use \secref{well} for the preparation, then the maps in \S\ref{inw:23}. The distribution \(F_c\) uses the single central change with the limiting total shift, restricted as in \S\ref{inw:41.1}. Use the same distribution at every size at level \(k\). Take \(s_*=C_* k,\ \tau=e^{-s_*}\), with \(C_*\) large enough for the largest prescribed volume and target accuracy. In particular changing the side never changes \(F_c\). Use chart precision \(k^2\) as allowed in \secref{screencheck} so that the same law works for all fixed exponential error powers.

\par\smallskip\noindent\textbf{2.}\enspace All the subsequent scalar draws are initially unrestricted independent draws for all copies, including clocks on the ordinary copies as in \S\ref{inw:38.3}. Densities on presence are joint in auxiliary labels before applying the maps. The incident estimate \eqref{eq:P51} holds with exponent \(k^{-600}\) and additive error \(e^{-D k}\) for each prescribed fixed \(D\), at deterministic statuses with the old shifts integrated. The mark shape and ejection test use \secref{well}, \S\S\ref{inw:41.2}--\ref{inw:41.4}. Data outside the core can be kept fixed, provided the pencil and each tested source satisfy the reciprocity and passivity conditions of \secref{ss:well:4}. The estimate does not condition on the real field produced by completion.

\par\smallskip\noindent\textbf{3.}\enspace Use the pure initial spatial bound \secref{screencheck}, only with a single precision at a time. The real base density is at most 2 per tile, the conditional flag densities at most \(e^{o(P)}\). The uniform cap on passive inverses in physical site units of \(e^{C_D k}\) with error \(e^{-Dk}\) follows by \eqref{eq:P78} or its proof, by one-site Gaussian integration, on every side up to \(e^{C k}\) in continuum units. This uses \(\log(1/h_k)=O(k)\). The parameters in local Schur substitution allow a much larger choice of precision than the crude cap needs.

Write \(d_i\) for the squared displacement in \S\ref{inw:38.3} using doubled chords of the \textbf{continuum} torus. Set \(\mathcal F(k,R)=R^{-2}\mathbb E\sum_i d_i\). Both factors scale by \(h_k^2\) compared to the original normalized energy. Set
\[
\nfit{
W(k)=100\lceil e^{k^{.91}}/100\rceil,\qquad F(k)=\mathcal F(k,W(k)),\qquad t=k^{.95}.
}
\]
For each fixed \(A,C\) and uniformly in \(|u|\le U\), we prove for all large \(k\)
\begin{equation}
\fit{
F(k)\le (1+O(t^{-500}))F(t)+O(t^{-500}).
}\label{disp:recursion:1}
\end{equation}
The auxiliary \(C\) bounds \(\log R/k\) for applications to larger tori.

\subsection{Transfer and double marking}\label{ss:recursion:1}

Work on \(W(k)\). Replace \(h_k\) by \(h_t\) by \secref{point-bridge}. The scaled energy \(u\) stays the same, the physical energy is recentered exactly. We pay the factor \((1+C k e^{-k^{.9}})^4\) and a negligible additive error. The new subdensities are \(p_k\widehat F_{1,k}\), \(1-p_k\widehat F_{c,k}\), with unchanged late strength \(\sigma_k\). Their integrals are the same as before. The projected functions \(\widehat F\) are the conditional expectations specified in the bridge. The first subdensity is retained as a late port. Introduce early ports of level \(t\) on these same coarse tiles. After comparing expectations, sample the following mixed law afresh, independently across tiles. One must use the early input density here, since sampling from the completed early branch would change the incident integral. The alternatives are
\begin{equation}
\fit{
p_k\widehat F_{1,k},\qquad p_t F_{1,t},\qquad
 1-p_k\widehat F_{c,k}-p_t F_{c,t}.
}\label{disp:recursion:2}
\end{equation}
They are nonnegative, by the subexponential density costs at the respective levels. They have total mass one. The real base density is \(\le 3\). The third alternative has conditional density \(\le2\). The exposed late branch has density \(\exp(O(1+U^2+k^{.3}))=\exp(o(t))\) by the well construction. In particular the microscopic inverse caps at level \(t\) apply at each fixed status. An alternative proof of those caps sums the corresponding unconditional one-tile estimates over the three alternatives. A global likelihood ratio would not be harmless.

\subsection{Removing only the early ports}\label{ss:recursion:2}

Let \(F_{\rm mix}\) denote the normalized initial mean of \eqref{disp:recursion:2}, and \(F_{\rm proj}\) the energy with the projected late law alone, on the same side \(R=W(k)\). The level \(t\) incident test is applicable to any exterior column at a different tile, including a late row. The current law conditional on the specified tile having an early port is its ordinary conditional law, independently of the variables elsewhere. Split that port into \(n\) ordinary copies and a residual as in \S\ref{inw:38.3}. Preserve late ports. Each early port has a residual of strength \(\tau\sigma_t\) and \(n\) ordinary copies of strength \((1-\tau)\sigma_t/n\), where \(\tau=e^{-s_*(t)}\). Use independent draws with the cutoff Cauchy laws of \secref{ss:well:4}. Co-located columns are isometric to their aggregate, by the coefficients \(\sqrt{b/a}\) for pieces of strength \(b\) and total \(a\). The orthogonal complement has identity scattering. Run the rate-one clocks on the early copies for \(s_*(t)=C_* t\). Write \(f(s)\) for the mean normalized total chord energy at time \(s\) in this experiment, so \(f(0)=F_{\rm mix}\). The single-copy argument of \S\ref{inw:48.1} gives
\[
\nfit{
f'(s)\le 4t^{-600} f(s)+C R^4 e^{-Dt}.
}
\]
To see the sign, take one real diagonal coordinate \(X=[x]\) and translate it to zero at the closing copy \(i\). With the closing copy first, write the unitary as \(\left(\begin{smallmatrix}S_{ii}&v^\top\\ v&B\end{smallmatrix}\right)\). The surviving block changes to \(B+\gamma vv^\top\), where
\[
 \gamma=\frac z{1-S_{ii}z},\qquad z=\frac{y+ib}{y-ib}.
\]
This is the rank-one inverse identity for changing the pencil by \((y+ib)e_ie_i^\top\) at the location of that copy. A decoupled copy makes no change. The total displacement in this coordinate is \(2\operatorname{Tr}(X^2)-2\operatorname{Tr}(X S X S^*)\). Closure preserves its first term, and the new displacement minus the old one is
\[
   -4\Re\big(\gamma\, v^\top X B^*Xv\big)
       -2|\gamma|^2(v^*Xv)^2
\]
with \(X\) now restricted to the survivors. After averaging just the fresh shift, drop the square and use \(|v^\top X B^*Xv|\le\|Xv\|^2\). Sum over the chord coordinates. If \(m\) ordinary pieces remain at this tile, the sum over them of the displacement of a single closing copy is \(mb/(mb+\tau\sigma_t)\) times the aggregate displacement. This multiplier is at most one and is fixed by the surviving subset. For \(m=0\) there is no rate. We use only the upper bound one for this fraction. At time \(s_*\) the residual is comparable to the expected surviving ordinary strength, so a near-one bound from the shorter interval of \S\ref{inw:48.1} would be inapplicable here.

At deterministic time fix all flags and surviving subsets, and all data in other tiles. Denote the remaining local expectation by \(\mathbb E_i\), including the old shifts but averaging no further events. If \(j\) is another aggregate column then its source \(q_j=\sqrt{a_j}e_j\) satisfies \(q_jq_j^*+a_i e_i e_i^\top\preceq-\Im G^{-1}\). By \secref{ss:well:4}, with \(\mu_i\) the actual fresh mean, we have
\[
 \mathbb E_i|\mu_i|\,|S_{ij}|^2
   \le t^{-600}\mathbb E_i|S_{ij}|^2+e^{-Dt}.
\]
Here the entries are for the aggregate system. This use of the incident bound is unconditional on agreement of the two fields or any inverse cap. Co-located pairs have zero displacement. Each squared distance costs \(O(R^2)\) and there are \(O(R^4)\) pairs before dividing by area. This proves the differential bound with no copy-count factor. Since \(\log R=o(t)\), integrating to \(s_*=C_*t\) gives \(f(s_*)\le(1+O(t^{-599}))F_{\rm mix}+O(t^{-600})\). In the terminal simultaneous step, replacing the fresh residual and surviving draws by full Cauchy draws costs, in total variation, \(O(R^2(\sigma_t/A_*)(e^{-s_*}+\tau))\) in expectation. For every fixed order the Haar trace identity makes the displacement nonincreasing in conditional expectation, averaging the next full Cauchy shift each time. The comparison costs at most that total variation error times the deterministic energy bound. The energy is at most \(C R^2\), including intermediate split copies by the co-located isometry.

Return to the actual draws. At fixed \(t,R\), first allow \(n\) large. On each early branch the total shift couples to the limiting restricted sum with probability of mismatch \(o_n(1)+O(e^{-t^3/2})\) by \S\ref{inw:41.1}. Make these couplings independently across early tiles and independently of the prepared fields and labels. Always use the central map once with the coupled limiting draw, including on mismatch. For a real addition \(y\) to \(H-E\) this is the map \(\Theta_{-y}\) of \eqref{eq:P32}, whose chart is written for \(E-H\). Only the comparison to the ideal retained compression needs agreement. All late centers are outside its chart. At deterministic statuses the ideal inverse cap is obtained by conditioning on the real shifts and using one-site averaging on the original conditional base. For the limiting coupled output one can instead cap the real completed experiment directly by its unconditional law. To compare the ideal and mapped late compressions eliminate only the disjoint early charts on both sides. Each exterior Schur error is \(O(e^{-a_0t^2})\) except on \(O(e^{-a t^2+o(t)})\), by joint domination at the original early input and \S\ref{inw:23}. The ideal exterior inverse is a compression of the ideal full inverse, so the resolvent identity bounds the change at the late columns by \(O(e^{2C_D t}R^2 e^{-a_0t^2})\). Invertibility of each local piece is part of the chart conclusion. The other field changes in a tile were made off its central chart. Failures are paid using \(C R^2\) after a union over the tiles. Indeed on the good event an operator error \(\delta_S\) in the retained scattering matrix costs \(O(R^2\delta_S)\) in normalized energy by the commutator estimate at the end of \secref{point-bridge}. Thus the cost of completion beyond the trace bound is at most
\[
\fit{
 C R^4\left(\frac{\sigma_t}{A_*}(e^{-s_*}+\tau)+e^{-t^3/2}
      + e^{-Dt}+ e^{-a t^2+o(t)}+e^{2C_Dt-a_0t^2}+o_n(1)\right).
}
\]
We first let \(n\to\infty\) at fixed \(t,R\). The law of the mapped field with its retained late ports has no dependence on \(n\). The intermediate ideal field with the finite total of the real shifts need not have this property. At each tile the late subdensity is unchanged and the other two branches sum to
\[
 p_tF_{c,t}+(1-p_k\widehat F_{c,k}-p_tF_{c,t})=1-p_k\widehat F_{c,k}.
\]
In particular this identity holds after integrating the couplings on both success and failure. Independence across tiles gives the full projected law. The direction of the comparison is therefore
\begin{equation}
\fit{
F_{\rm proj}\le(1+O(t^{-599}))F_{\rm mix}+O(t^{-550}).
}\label{disp:recursion:3}
\end{equation}
This is an inequality for true projected laws. Neither the histories after the thinnings nor the late port flags are selected in the estimate.

\subsection{Comparison of the initial laws}\label{ss:recursion:3}

The mixed initial law is close to the pure early initial law in a single tile by \(O(p_k)\) in total variation, using the integrals in \eqref{disp:recursion:2}. It is \textbf{not} necessary to couple the entire \(W(k)\)-torus successfully. Restrict an incoming row to a centered box of side \(W(t)\). At scale \(t\), \(W(t)^j p_k\to0\) faster than any inverse power of \(k\), for every fixed \(j\), since \(.95\cdot.91=.8645<.9\). The change in the local expectation is negligible. The needed localization, including the tail of this row even when the two samples disagree in its vicinity, is proved in \secref{localize}. One can alternatively use the single-scale screen directly on the mixed law with large parameter \(t\), since \(\log W(k)=o(t)\) and the late core, under projection, uses only a square of radius 9 in continuum units. The common Gaussian ring is unchanged. To compare the two chord metrics keep rows only up to distances \(W(t)^{1/8}\). The relative change of each nonzero squared distance there is \(O(W(t)^{-7/4})\). Its contribution is \(O(W(t)^{-3/2})\) by unitarity. This gives \(F_{\rm mix}\le F(t)+O(t^{-550})\). Together with \eqref{disp:recursion:3} and the bridge this proves \eqref{disp:recursion:1}.

\subsection{Iteration and local excess}\label{ss:recursion:4}

Stop when the next parameter would be below a large fixed \(k_{\min}\). Then the current parameter is bounded by \(k_{\min}^{1/.95}\). At that parameter \(F\le C W(k)^2\) deterministically by unitarity and port count. In reverse order the parameters grow at least geometrically. Thus the additive errors are summable and the product of the factors in \eqref{disp:recursion:1} is bounded independently of the initial \(k\). This proves
\begin{equation}
\fit{
\sup_{k\gg1,\, |u|\le U} F(k)<\infty.
}\label{disp:recursion:4}
\end{equation}
This constant may depend on \(A,U\) and on the fixed choices of error powers and chart widths. It need not be known when choosing the multipliers of the final clock. Indeed for any such fixed choices \(F(k)/k\to0\).

On every larger reference side \(W(k)\le R\le e^{C k}\) the same localization bounds \(\mathcal F(k,R)-F(k)\) by a negligible error. For \(R\ge l_0\), on a square of side \(l_0=\lceil e^k\rceil\) in continuum units, replace each row by its localized copy on \(W(k)\) using the same inner field from the original sample and independent fillers for the outer parts. Use disjoint filler randomness across rows. The copies have bound \(CW(k)^2\) and are independent at separation \(>3W(k)\). The standard deviation of the area-normalized local sum is at most \(C W(k)^3/l_0\). The expected absolute error of replacement is \(O(k^{-550})\) by the same row comparison in both directions. Thus
\begin{equation}
\fit{
\mathbb E\Big(l_0^{-2}\sum_{i\in Q}d_i-k\Big)_+\le k^{-500},\qquad
 \mathcal F(k,R)\le k
}\label{disp:recursion:5}
\end{equation}
eventually, uniformly in the location of \(Q\). Unit perturbations of the side have no effect. The fourth moment divided by area is at most \(e^{o(k)}\), since the fourth-moment screen is in continuum distances. Equations \eqref{disp:recursion:4}--\eqref{disp:recursion:5} give the incoming data with numerical coefficients independent of the comparison mesh. This last independence is useful for avoiding circular choices in the final finite-volume test.
\par
\section{Closing the contacts and returning to the physical lattice}\label{last-scale}
Use the notation of \secref{recursion}. The purpose here is to separate the Gaussian mesh in a comparison square from the number of contact positions. A single-site density bound of order \(1/h_k\) in the last clock estimate would invalidate the choice of scales.

\subsection{A local Poisson bound in site units}\label{ss:last-scale:1}

Put \(h=h_k\), \(\log(1/h)=Ak+O(1)\), \(|u|\le k\), \(E=4+h^2(c_h-u)\). Work on a fixed continuum square of radius between 1 and 4 about a site \(x\). Before the possible insertion of real and imaginary terms at \(x\), let the law in that square be standard Gaussian. The exterior can include any fixed real self-adjoint data and any outside passive columns. For singular exterior data use a limit of compressions from regular exterior data, as justified below. Gaussian domination by a density \(D_*\) on the containing tile is allowed if one first estimates a nonnegative observable under the untilted law, conditional on all other tiles. Other real shifts and centers are outside the square. At \(x\) there can be a real diagonal \(y\) with \(|y|\le k^{-10}\) in physical units, and an imaginary strength \(a\in[0,1]\). Let \(G\) use the convention \(H-E-iUU^\top\). Then
\begin{equation}
\fit{
\mathbb E\, a\,\Im G_{xx}
       \le D_*\big(C_A k^{C} a + e^{-D_1 k}\big)
}\label{disp:last-scale:1}
\end{equation}
for each fixed \(D_1\), with constants allowed to depend on it. For Gaussian fields without restriction one can use the same bound when the exterior contains a second point probe. We always integrate the actual law without conditioning on a future success event.

First replace the passive columns off \(x\) by independent real full Cauchy shifts in their rank-one directions. For \(a>0\), \(aG_{xx}\) is bounded by 1 and holomorphic in each shift in the lower half-plane, initially adding a common strict imaginary regularizer. Harmonic extension gives equality after averaging the real shifts. Remove the regularizer by bounded convergence at regular matrices. In applications the finite real matrices are invertible almost surely by absolute continuity and the diagonal monomial, including arbitrary fixed shifts before conditioning. Thus it suffices to prove \eqref{disp:last-scale:1} at real exterior. For fixed singular exterior data one may first shift the exterior real diagonal by a common nonzero parameter avoiding the finitely many exceptional values for its minor. After Cauchy averaging the minor at any such parameter is regular for almost every shift, by the nonzero determinant at zero shifts. The measured entry \(aG_{xx}\) is rational in the parameter and bounded by one on its regular real values. Its real limit exists at removable poles. Bounded convergence transfers the estimate, with the ordinary entry whenever the full matrix is regular. In the applications all minors used in the calculation are regular almost surely at the fixed statuses. The case \(a=0\) is trivial.

Use \(h^{-2}(E-H)\) for the Schur calculation, so the real square has a scalar normal \(z\) of variance bounded above and below, added to a residual Schur matrix \(S\). The arbitrary self-adjoint boundary correction in \(S\) is supported on the inner boundary. Include \(y\) in \(S\). On the residual field with failure \(e^{-D_1 k}\), the interior Dirichlet form is bounded below by \(c{\cal D}-C k^C\|\cdot\|^2\), by \eqref{disp:well:1}, subtracting the common mean and using its elementary Gaussian tail. In area units the site change contributes \(-y|f(x)|^2\), bounded in modulus by \eqref{disp:well:2} and \(|y|k=o(1)\). For the spectral projection of \(S\) one has, uniformly for \(b\ge1\),
\begin{equation}
\fit{
h^{-2}\langle e_x,{\bf1}_{|S|\le b}e_x\rangle_{\ell^2}
       \le C k^{C}(1+b).
}\label{disp:last-scale:2}
\end{equation}
Indeed take any \(f\) in its range with unit area norm. Apply the discrete IMS identity to an interior cutoff equal to one about \(x\). The boundary term is killed, and the energy of the cutoff times \(f\) is at most \(C(k^C+b)\) by \(\|Sf\|\le b\). Apply \eqref{disp:well:2}, then take the supremum over the unit sphere of this subspace. This last step is a point spectral projector estimate, with no extra dimension factor.

The function \(m(z)=-h^{-2}(S+z)^{-1}_{xx}\) has positive imaginary part for \(\Im z>0\). By \eqref{disp:last-scale:2},
\[
\nfit{
|m(i)|\le C k^{C}.
}
\]
Indeed sum the \(O(1+\log(1/h))\) shells up to \(h^{-2}\), and use total weight \(h^{-2}\) for the remainder. The Gaussian density of \(z\) is dominated by a constant times the Poisson kernel at \(i\). The new diagonal is \(m/(1-ia m)\), analytic and bounded for \(a>0\). Its imaginary part is nonnegative, and at \(i\) its modulus is at most \(|m(i)|\). Integrating proves \eqref{disp:last-scale:1}. On the discarded residuals use \(a\Im G_{xx}\le1\).

\subsection{The clock data in continuum units}\label{ss:last-scale:2}

Fix a desired arbitrarily large \textbf{numerical} power \(B_0\), and take \(B_0=10^6\) below. Use \(K=k\) as clock parameter, \(N=100\lceil e^{C_N k}/100\rceil\) as scaled side, \(V=N^2\), and \(T=C_Tk\). The contact array is a subset of an integer lattice of side \(N\) at pitch 100. One may pad other sites by identity channels. Use physical counting-coordinate strengths and the scaled chord positions as in \secref{recursion}. Choose \(s_*=C_* k\) at least \(1000B_0(T+\log(10V))\), and \(\tau=e^{-s_*}\). This constant is fixed at all levels. All these choices, including \(B_0\), precede \(A\). Only the required threshold for large \(k\), the local chart parameters, the screen error powers and microscopic inverse caps are allowed to depend on \(A\).

We verify the inputs to the proof of Proposition~\ref{pr:decay}, corresponding to Proposition~\ref{pr:initial}. We do not invoke the latter proposition at an exterior energy.

\par\smallskip\noindent\(\bullet\)\enspace The incident estimate comes from \S\ref{inw:41} as adapted in \secref{well}. Its additive errors can be any fixed power of \(N^{-1}\). It applies with the actual coefficient \(\xi A_*\), at conditional statuses and with other candidates left fixed. Its proof is in site units. No spatial factor occurs in the estimate on a scattering amplitude.

\par\smallskip\noindent\(\bullet\)\enspace The fourth moment is \(\le e^{2k}\) and the two incoming estimates have coefficient one by \eqref{disp:recursion:5}. Take the single box side \(l_0=\lceil e^k\rceil\) and all its translates on the padded contact lattice. In \S\ref{inw:48.5}, immediately before \eqref{eq:C10}, the box estimate enters through an average against the positive kernel at radius \(R_m\ge l_0\). The kernel is comparable under translations by this box and its lattice sum is bounded. Only the local positive excess on translates of the chosen box is needed. The first radius is \(2^{\lceil C_{\rm start}k\rceil}\), \(C_{\rm start}\log 2>3\), by \S\ref{inw:50}. The microscopic mesh has no role in this comparison.

\par\smallskip\noindent\(\bullet\)\enspace At a fixed status the old real shifts satisfy \(|y|\le k^3 A_*\le k^{-10}\) except with probability \(\le2e^{-k^3+o(1)}\) per candidate by \S\ref{inw:41.1}. Conditional on presence, first integrate \eqref{disp:last-scale:1} for fixed such shifts with \(D_*=e^{o(P)}\). This conditioning keeps the joint exposed base marginal on that tile. Old shifts are independent of the latter at a fixed status. On exceptional shifts use aperture at most 4. At time \(T\) the mean remaining strength per present site is \(\le\sigma(e^{-T}+\tau)\). Taking \(D_1>2C_T+10\) gives
\begin{equation}
\fit{
V^{-1}\mathbb E\sum_i\alpha_i(T)
                    \le C e^{-T+2k}.
}\label{disp:last-scale:3}
\end{equation}
The aperture is for the aggregate at each location. Summing over split copies gives exactly that aggregate.

Apply the algebraic removal proof \S\S\ref{inw:48}--\ref{inw:50} with these substitutions. In this application the spatial data are chord coordinates, the smoothing on the continuous torus of side \(N\), ordered dyadic lengths and Euclidean probe tests. Its dynamical data are the unitary update, the true mean error and approximate aperture estimates from \S\ref{inw:41}, independence of fresh clocks and shifts, and the co-located isometry. The aggregation weights \(p_i\) and the truncation scale \(A_*\) do not rescale with lengths. There are at most \(V\) candidates, and the input to the sphere estimates has the same \(K=k\). We detail the passage to the angular hypothesis because the two weights used in the proof have different measurability.

Write \(d=\sum_i d_i\), \(\ell=\xi A_*\) with the fixed \(\xi\) of \cite[(41.10)]{bulk}, \(m_i=|\mathrm i+\ell G_{ii}|^{-2}\) on present sites. Put \(\epsilon=k^{-400}\). If \(\mathbb E d/V\) ever falls below \(\varepsilon_0/2\), the first-moment trace bound in \secref{ss:recursion:2}, with \(t\) there replaced by \(k\), gives the conclusion for \(T\). Otherwise summing the three terms of \secref{ss:well:4} over ordered pairs yields, at every deterministic time,
\[
\fit{
 \mathbb E\sum_i\left(|\mu_i|+m_i+
             \mathbf1_{\{A_*|G_{ii}|\le k^{604}\}}\right)d_i
          \le k^{-600}\mathbb E d+C N^{6-D}
          \le \epsilon\mathbb E d .
}
\]
Here the test on a tile integrates its old shifts and the incident source is an aggregate column on a distinct tile. Take \(D\) large and the local error exponent \(D'>C_ND\) in \(e^{-D'k}\). This gives \eqref{eq:C1}. In \cite[(41.9)]{bulk} take \(q_{\rm ang}=\sqrt{\kappa_{\rm c}}=A_* k^{-401}\) at every mark. Then \(\kappa_{\rm c}/(q_{\rm ang}A_*)=k^{-401}\le\epsilon\) and its indicator has the smaller threshold \(k^{401}\). The argument in \cite[\S41]{bulk} uses total expected energy in that formula, hence no factor \(V\) is lost. We use the proof of the transfer inequality \cite[(41.11)--(41.15)]{bulk} as in \eqref{eq:C3}, with the actual cutoff. Its pointwise hypotheses are contraction of \(U^\top G U\) by unitarity and single-copy fractions at most \(1/32\), which holds on taking \(n\) large at fixed positive residual. The stronger exponential angular accuracy used elsewhere in \cite{bulk} is not required.

With \(\mathcal B=k^4\) and \(\mathfrak f=O(k)\), the bounds
\(T,\log N,\mathfrak f\le\mathcal B\) and
\(\epsilon(1+T)\mathfrak f=o(\mathcal B^{-13})\)
give exactly the precision used in Section~\ref{inw:48.5}.
The angular terms use \eqref{eq:C3} after integrating the
centers, and the successive thresholds have ratio
\(\mathcal B^{-25}\) on the contact lattice. The jump estimates
are on the original law, with the event inserted after integration.
Since \(\tau\le e^{-2T}\), the ordinary counts through \(T\)
are at least \(ne^{-T}/2\) at present sites outside probability
\(V\exp(-ne^{-T}/8)\), an error in expectation. This gives
\eqref{eq:C9} with \(\mathcal B^{100}R_m\le L_0\le N\) in these units.

The spatial errors at the top endpoint in \S\ref{inw:50.1} are bounded by
\[
\nfit{
O\big(\sqrt{k}e^k/R_{m_{\rm top}}+(1+\log N)e^{2k-T/3}\big),
 \qquad m_{\rm top}=\lfloor T/(3\log2)\rfloor .
}
\]
The initial excess \(k^{-500}\) is below \((k^4)^{-15}\) in \eqref{eq:C10}. By the first angular bound above and the count estimate, the normalized expected integral of the drift errors after summing the active copies as in \S\ref{inw:48.1} is
\[
 O\big((k^{-600}+e^{-T})T\mathfrak f+TN^{4-D}\big)+o_n(1).
\]
In particular the weaker relative precision \(k^{-400}\) suffices. In particular there is no appeal to the Gaussian model's time origin or its previous path in these sections. With the numerical incoming coefficients, Proposition~\ref{pr:decay} on displacement after removal gives \(\bar f(T)\le\varepsilon_0\) for sufficiently large \(C_T\), then \(C_N\ge100(4+C_T)\), sufficiently large \(k\), then sufficiently many copies. As in that proof, if the deterministic mean drops below \(\varepsilon_0/2\), the mean trace bound propagates it. No coefficient multiplied into \(k\) here depends on \(A\).

\subsection{Uniform mask argument with weak probes}\label{ss:last-scale:3}

Fix deterministic sites \(i,j\) at scaled distance at least \(N/20\). Use a translated tiling so both sites lie outside all the cores with a buffer of at least four continuum lengths. Indeed each excludes less than one fourth of the tile translates. Put \(\gamma=N^{-2}\) in physical counting coordinates at each of the two probes. They need not be on the integer contact lattice. The following adjustments to \S\S\ref{inw:51}--\ref{inw:53.2} give
\begin{equation}
\fit{
\mathbb E|S_{ij}^{\rm complete}|^{1/2}\le C N^{-B_0-1}.
}\label{disp:last-scale:4}
\end{equation}
The contraction uses distances in the continuum coordinates and counts channels. The microscopic site count enters only the absolute errors below. For a deterministic mask \(P'\) keep precisely these candidates at their time-\(T\) strengths and complete the rest using their original unused shifts. At a test of radius \(N^{1/3}\le R\le N/10^4\) assume \(P'\) is within \(R\) of \(i\). Write \(X=\{i\}\cup P'\), \(Z\) for the candidates between \(2R\) and \(4R\), and \(Z_o,Z_i\) for its portions at distance at least \(3R\) and less than \(3R\). Start from the mask \(P'\cup Z\), closing \(Z_o\) and then \(Z_i\) in the two passes of \S\ref{inw:51}. The estimates are uniform in deterministic masks. They do not permit selection of an arbitrary mask using the original sample.

\textbf{Strip comparison.} All microscopic powers below are \(N^{C_A}\) for fixed \(A\). At each deterministic status, including deterministic masks and the two complementary samples, use \eqref{eq:P78} with a fixed \(A\)-dependent exponent to obtain an inverse bound \(N^{B_1}\) except with probability at most \(N^{-B}\), for any prescribed \(B\). Here \(B_1\) may far exceed \(B\). For the initial entry event use the full product of tile sublaws, averaging over the initial flags. Intersect this event with the inverse caps by first integrating their failure bounds over the flags. No screen for a prescribed mark array is assumed. The two-probe screen before any removal gives the analogue of \eqref{eq:C42} with exponent \(D_1\) as large as desired at scaled distances \(\ge\ell=N^{1/20}\), by the two-site determinant on the inverse cap and a union over at most \((N/h)^4\) pairs. This use of the screen allows point sites in the cores. The proof of the strip lemma \S\ref{inw:52.2} now applies with all distances and \(\ell\) in scaled units and any strip width \(\ge N^{1/3}/10\). The only change in the truncation is \(\|G_0-G_b\|\le(N/h)^2 N^{-D_1}\). The inverse bounds on the changed channels are still \(1/\sigma,2e^T/\sigma\), each \(O(N^{.012})\). These follow from passivity on the retained sites, independently of \(h\). Consequently the conjugation gain in \S\ref{inw:52.2} is unchanged, with ratio of strip width to \(\ell\) at least \(cN^{1/3-1/20}\). First fix the required exceptional and output exponents, then the inverse cap powers, and finally increase \(D_1\) to absorb all powers in \(N/h\). The commutators in \S\ref{inw:52.3} use the hopping of norm four in site units. Every additional compression or boundary count in \S\ref{inw:52.4} is bounded by a fixed \(A\)-dependent power of \(N\), paid by increasing the strip output exponent. A layer of neighboring rows means a layer of width \(h\) now. The cap just used holds at fixed statuses. For the strip estimates one must also integrate the statuses. On the retained region an ordinary survival count at time \(T\) has the binomial law with parameters \(n,e^{-T}\). By a union bound the lower strength condition \(\sigma e^{-T}/2\) on every present retained contact fails with probability at most \(N^2\exp(-cne^{-T})\), once \(\tau\) is small. The retained real shifts have modulus at most \(k^3 A_*<1\) except with probability at most \(2N^2e^{-k^3+o(1)}\). In particular the present contacts in \(2.1R\le d(i,\cdot)\le2.9R\) stay unchanged throughout the outer pass. Apply the geometric argument on this event and unitarity on its complement. At each deterministic time this gives the expectations in \eqref{eq:C30}--\eqref{eq:C31} with the original powers of \(N\), before feedback. No lower bound on strength at arbitrary prescribed statuses has been used. The independent copies agree up to the cut since tile diameter is bounded and \(R\ge N^{1/3}\) at each radial test. These statements are at deterministic times, without a simultaneous success assertion over clock histories.

One admissible choice is \(H=10^4(B_0+1)\), \(q>1+A/C_N\), and cap exponent \(b>H+3q+10\). The cap failure costs \(O((N/h)^2h^{-1}e^{o(P)}N^{-b})\) at any fixed status. Use strip power \(D_s>2b+H+20\), bare entry power \(D_1>4b+2q+D_s+20\), and a screen power larger than \(4b+2D_1+4q+H+10\) for squared amplitudes. Then the two-site determinant and a union over at most \(N^{4q}\) pairs give the entry bound outside \(O(N^{-H})\). The error in \eqref{eq:C43} costs at most \(N^{2b+2q+4-D_1}\). The other term is at most
\[
 N^{2b+2}\exp\{-N^{-.04}(w/(5\ell)-2)\},\qquad w\ge N^{1/3}/10 .
\]
The two commutators cost at most eight each in site units, the two full inverses at most \(N^{2b}\). The copy comparison uses at most one further inverse cap and the channel count \(N^2+2\). Thus the indicated powers suffice.

\textbf{Adding probes.} Estimate the unselected radial test in \S\ref{inw:53.1.1} before probes by \(C\varepsilon_0\), since a ball of radius \(2R\) meets \(O((R/100)^2)\) candidates and each has expected row energy \(100^2\bar f(T)\). The cost of adding the two probes is \(o(1)\) independent of the mesh exponent. To see this without any estimate on the undamped imaginary part, add them one at a time. The off-diagonal column squared mass of a new channel with strength \(\gamma\) is at most its aperture. On the old channels the new block differs by a rank-one matrix of Hilbert--Schmidt norm \(2\gamma\Im m/|1-i\gamma m|\), where \(m\) is the old diagonal. Its square is at most the new aperture \(4\gamma(\Im m+\gamma|m|^2)/|1-i\gamma m|^2\). Apply \eqref{disp:last-scale:1} on the untouched square of each probe with the other probe allowed in the exterior. This gives \(O(k^C\gamma+e^{-D_1k})\) in squared norm for the full change, including the new diagonal relative to the identity. The radial test values have modulus \(\le1\), so use the squared triangle inequality, increasing the numerical coefficient of \(\varepsilon_0\) if necessary. Although written in terms of \(\Im m\), the estimate only requires the \emph{new} aperture.

\textbf{Passing to the deterministic mask.}
Take the error exponent in \eqref{disp:last-scale:1} for the probes larger than \(2C_N\). Whenever an incident error \(N^{-D}\) is needed, take the local exponent \(D'>C_N D\) in \(e^{-D'k}\).
Use the same masked matrices \(S(P')\), \(S^+=S(P'\cup Z)\)
as in the inward calculation. Apply Section~\ref{inw:53.1} with the rate error \(k^{-600}\),
\(D>200B_0+20,\ B_0=10^6\), and the probe cost just proved.
The pre-probe bound is \(C\varepsilon_0\) in these coordinates
and the probe error is \(O(N^{-1})\). The complement of
\(P'\cup Z\) is closed in a separate pass before the two
annular passes. At each stage there are at most \(V+2\)
aggregate labels, so summing the copy fractions costs
\(O(s_*N^{4-D})\) in absolute error per pass. The terminal
comparison costs \(O(V^2e^{-s_*})\), since \(\sigma/A_*=o(1)\).
This proves \eqref{eq:C34}. The strip estimates above give
\eqref{eq:C30}--\eqref{eq:C31} with the required powers and
independent refreshed samples. The feedback source at \(j\)
remains passive in site units by the coefficient identity in
Section~\ref{inw:53.1.2}. Its selection event excludes all
original inner tiles, including their old shifts. Thus
\secref{ss:well:4} applies with the same order of integration.
Equations \eqref{eq:C35}--\eqref{eq:C36} and the disk integral
use only these estimates, \(s_*k^{-600}=o(1)\), and the same
unitary matrices on the aggregate labels. All powers there
hold for this fixed \(B_0\), since \(s_*\ge1000B_0(T+\log(10V))\).
The choices of \(\theta,c_0,\varepsilon_0\) precede the clock
multipliers and \(A\). The radii and the number of deterministic
masks are unchanged in scaled units. Hence \eqref{eq:C37}
gives \eqref{disp:last-scale:4} on the completed auxiliary law.

\textbf{Return to the Gaussian field.} In \S\ref{inw:53.2} replace the exceptional power 110 by the above \(H\). At fixed parameters take \(n\) large enough to put the finite-to-limiting total variation mismatch below \(N^{-H}\) after summing over all present sites of this single-level law. Couple independently by tile and independently of the prepared fields and labels. The shift restriction costs \(2N^2e^{-k^3+o(1)}\), the joint retest \(O(N^2 e^{-c k^2+o(P)})\) and the exterior inverse error on the cap at most \(2N^{2b+2}e^{-a_0k^2}\). On presence apply the central map \(\Theta_{-y}\) once with the restricted limiting total \(y\), including on mismatch. Only the comparison of the Schur complements requires agreement. The cap and Schur substitution argument of \eqref{disp:recursion:3} works on this larger volume with the choice \(k^2\) of chart precision. The two probes were kept outside the cores. The completed subdensities sum to \(pF_c+(1-pF_c)=1\) on each tile. The real output is exactly the Gaussian product law. Thus \eqref{disp:last-scale:4} holds also for that law, with only the weak probes left.

\subsection{From site entries to block norms}\label{ss:last-scale:4}

Let \(D=h^{-2}(E-H)\) now be the real Gaussian pencil on this comparison torus. Fix \(b=1000\). By \eqref{disp:proxy:11} with \(q=1/2\), with failure \(O(N^{-b})\) we have \(\|D^{-1}\|\le N^{3b}\). On the same event, outside an additional \(O(N^{-b})\), \eqref{disp:well:1} holds by a unit-cube union bound with large tail parameter. As in \secref{point-bridge} this gives
\[
\nfit{
\max_{x,y}|(H-E)^{-1}_{xy}|\le C k^C N^{3b}\le N^{4b} .
}
\]
The last inequality is for large enough \(k\) at fixed \(A,C_N\). This is a simultaneous bound, not a union of exceptional probabilities for all pairs. On the event use the two-site determinant identity for \eqref{disp:last-scale:4}. Its denominator is bounded by \((1+2\gamma N^{4b})^2\). Thus for each separated pair the expectation of the square of the real entry restricted to this event is at most \(C N^{10b+1-B_0}\), by using the entry cap on the excess power \(3/2\).

For unit-size squares \(Q,Q'\) whose sites have separation at least \(N/20\), sum with weight \(h^4\) to estimate \(\|P_Q D^{-1}P_{Q'}\|_{\rm HS}^2\). This cancels the pair count exactly up to fixed constants. Different pairs may use different translated tilings, since \eqref{disp:last-scale:4} is a statement about the same physical Gaussian marginal. Use Jensen on this event and H\"older with \eqref{disp:proxy:11} on its complement. For \(p=1/16\) the resulting two terms are at most
\[
 C N^{(10b+1-B_0)/32}+C_U N^{4/8-7b/8}.
\]
Here the second exponent uses \(q=1/2\) in \eqref{disp:proxy:11} and \(p/q=1/8\). This proves a bound \(O(N^{-200})\) for the expected \(p\)-th power of the block Hilbert--Schmidt norm. The large slack allows bounded enlargements of the blocks.

\subsection{Physical mesh}\label{ss:last-scale:5}

Take \(A\) large enough that \eqref{disp:proxy:2} gives Hilbert--Schmidt error and failure \(\le N^{-5000}\) at this scaled volume for any finer mesh. Here \(C_N\) and all the target powers are already fixed. For the actual mesh \(\lambda\) use the periodic test square of even site period nearest to \(N/\lambda\). Write \(m\) for that even period. The rounding satisfies \eqref{disp:proxy:1}. Cover the fine blocks by the intersecting proxy cells, use the common step embedding, and use \eqref{disp:proxy:11} for the discarded event. The \(p\)-th moment on the true lattice is \(O(N^{-150})\) at every displacement required by \eqref{disp:two-cuts:1}. All choices are uniform at deterministic \(|u|\le U\). For bounded \(U\) fix one sufficiently large \(k\) once and take \(\lambda\) sufficiently small. Use \(N_{\rm phys}=m\lambda\), \(T=1+U\), \(B=40\) in \secref{two-cuts}. The required displacements remain larger than \(N/20\) after enlarging and rounding the blocks. Equations \eqref{disp:two-cuts:2}--\eqref{disp:two-cuts:4} there now give exponential block fractional moments and the relative upper-radius bound. The lower-radius bound in the same arbitrary windows follows from \eqref{pt:compactdos}.
\par
\section{One inward comparison for growing shifted energy}\label{growing}
Let \(u\to+\infty\) and \(c_a=(2\pi)^{-1}\log(1/a)\). We work at
\[
\nfit{
E_a=4+a^2(c_a-u),\qquad \log(1/\lambda)\ge 2\pi u .
}
\]
In particular \(E_\lambda\ge4\). The same estimates cover a bounded extension in the \(u\) coordinate, since replacing the lower threshold \(2\pi u\) by \(2\pi u-O(1)\) leaves all mesh separations and the full-variance argument below unchanged. The proof gives the following bound at all such energies, including the part \(u=o(\log M)\). At fixed \(p_0=1/16\) there are numerical \(C_N,C\) and scaled test side \(N_f\sim e^{C_Nu}\) such that
\begin{equation}
\fit{
\mathbb E\|P_{Q_x}(\lambda^{-2}(E_\lambda-H))^{-1}P_{Q_y}\|_{\rm HS}^{p_0}
       \le C(1+u)^2\exp(-c\lambda\,{\rm dist}(x,y)/N_f)
}\label{disp:growing:1}
\end{equation}
on tori with scaled side at least \(10N_f\). \(Q_x,Q_y\) are the fixed-size squares in \secref{two-cuts}. The plane spectral estimate there, together with its finite version, gives for any fixed \(D>0\) and large enough \(u\)
\begin{equation}
\fit{
\nu_{\{\lambda r>\exp((C_N+1)u)\}}(I)\le e^{-Du}\nu(I) .
}\label{disp:growing:2}
\end{equation}
Here and below \(I\) is in scaled energy, \(|u'-u|\le1\) for all \(u'\in I\), with the hypotheses on the mesh at each energy. Take the volume condition for the largest side on the window. The test side can vary with the integration parameter. In that case apply \secref{two-cuts} at each parameter for the finite-volume integrands, using a common upper bound on \(N_f\) in the exponential, and then pass to the plane. The power \(e^{-Du}\) in this particular upper conclusion follows already with the crude lower bound of \eqref{disp:two-cuts:4}. The lower radius proof is separate.

We distinguish the coordinate \(b=a\sqrt u\) of the inward evolution from the present spacing \(a\). The clock of \S\S\ref{inw:48}--\ref{inw:53}, on a lattice of \textbf{contact locations}, is used as in \secref{last-scale}. The only new issue after construction of a late law is the time-zero input. For bounded \(u\) the input follows by repeated comparison ending in the unitarity bound of \secref{recursion}. Here it follows by one comparison ending in the genuine inward law of Proposition~\ref{pr:initial}. Unitarity on an inward square of exponentially growing side would not suffice.

\subsection{Late law}\label{ss:growing:1}

Choose the exponential mesh constant \(A>2\pi+1\) last, and work first with \(a=1/\lceil e^{Au}\rceil\) if \(\lambda\le1/\lceil e^{Au}\rceil\). Otherwise take \(a=\lambda\). In either case \(2\pi u\le\log(1/a)\le Au+o(1)\). Define \(P=u^{.9}\). Take
\[
\nfit{
p_l=\sigma_l=e^{-100P},\qquad W=100\lceil e^{u^{.91}}/100\rceil .
}
\]
Use units of \(\lceil1/a\rceil\) sites for positions, so one unit has continuum length \(q=a\lceil1/a\rceil=1+O(a)\). The pitch is 100 such units, with a continuous scale of a factor \(q\) between the position units and the actual quantities in the form. Retain the physical hopping, potential, and contact strength. The law used on side \(W\) and on the final side \(N=100\lceil e^{C_Nu}/100\rceil\) is identical, including the limiting restricted sum law with \(\tau=e^{-C_\tau u}\). Fix \(C_\tau\) by the clock of \secref{ss:last-scale:2} before \(A\). The auxiliary height exponent \(C_{\rm ht}\) in \secref{screencheck} is a separate choice made after the microscopic caps.

In the late law use the full-variance preparation of \S\ref{inw:39}. This step does not use the inward Gaussian path. The detail that allows \(E_a>4\) is the cancellation
\begin{equation}
\fit{
\frac{4-E_a}{b^2}+\mathbb E Q
   =1-\frac{c_a}{u}+\frac{\log(1/(b\sqrt u))}{2\pi u}+O(u^{-1})
   =1-\frac{\log u}{2\pi u}+O(u^{-1}) .
}\label{disp:growing:3}
\end{equation}
Here the full-variance calculation is on the periodic core of side \(R=16\sqrt u+O(b)\) in the coordinates of \secref{sec:experiment}. With \(L_b=b^{-2}(4-A_{\rm hop})\), use \(Y=(u+L_b)^{-1}V/(b\sqrt{u})\) and \(Q\) the half sum of the squares of the four scaled differences of \(Y\). For Fourier frequency \(\theta\) on this core, \(\rho(\theta)\) is the symbol of \(L_b\). Thus the variance sum for \(Q\) is \((uR^2)^{-1}\sum_{\theta}\rho(\theta)/(u+\rho(\theta))^2\). Above frequency \(\sqrt u\) replace its summand by \(|\theta|^{-2}\) at cost \(O(u|\theta|^{-4}+b^2)\). The normalized low-frequency sum and the normalized error sum cost \(O(1/u)\). The sign of \(4-E_a\) is immaterial in this identity. A reduced-variance analogue is generally false. Use the full-variance Fourier sum of \eqref{eq:W29}. For \eqref{eq:W30}--\eqref{eq:lintrace} the variance of \(Y_x\) is \(O(u^{-2})\), that of its gradient is \(O_A(1)\). The local gradient fourth norm and \(uY\) second norm have bounded Lipschitz constants in the scaled input norm, whose Gaussian covariance is \(I/u\). Concentration on \(O(R^2)\) unit patches followed by the mesh-independent H\"older estimate and the \(u^{-3}\)-net gives the first line of \eqref{eq:P44} with \(C_A\). For \(w=1+\rho\) the centered Wick multiplication matrix has expected squared Hilbert--Schmidt norm \(O(R^2/u^2)\), by the two cross contractions and the integrable \(3/2\) powers in \eqref{eq:wickglobal}. The linear matrix has expected trace of its 48th power bounded by \(C R^2((1+\log u)/u)^{24}\). The filter \(u/(u+\rho)\) cuts the logarithm at \(\sqrt u\). At tolerance \(\varepsilon=u^{-.47}\) the respective failure bounds are \(O(u^{-.06})\) and \(O(u^{-.44}(1+\log u)^{24})\). The remaining bond and potential errors in \eqref{eq:P46} cost \(O_A(R\sqrt{\log u}/u+(1+\log u)/u)=o(\varepsilon)\). This proves \eqref{eq:P44} on the unconditioned periodic prior.

Under conjugation by the weight of \S\ref{inw:39.3} the multiplication errors are unchanged and the bond errors cost only the neighboring ratios \(1+O(b)\). The random correction is made off the mask with carrier frequency \(b^{-1}\arccos(1-b^2/4)\), which tends to \(1/\sqrt{2}\) independently of \(d\). The potential correction in the constrained equation costs \(O_A(u^{-.47}u^{.75/2})=O_A(u^{-.095})\). In standardized coordinates the deterministic translation has squared norm \(O(u^{.816})\), the adaptive part costs \(O_A(u^{.81})\), and smoothing in its finite-dimensional ball costs \(O(u^{.75}(\log u+u^{.005}))\) in the logarithm. The coordinate maximum guard costs only a fixed change of constant since the site count has logarithm \(O_A(u)\). The proof after \eqref{eq:P46} only needs \(|4-E_a|/b^2=O_A(1)\) and the error about \eqref{disp:growing:3}. As a result the compact witness, the restriction to the chart domains, and the joint density bound \eqref{eq:P41} hold at full variance. Stop before the optional rotation. Use chart parameter \(u^2\) instead of \(u\) in \S\S\ref{inw:20}--\ref{inw:23} including the powers in the mask size. In particular \(|4-E_a|a^{-2}\le2u^2,\ \log(a^{-2})\le13u^2\) for large \(u\). The tiling has only \(O(u^{41})\) pin charts inside the core. Choose the polynomial width of the pin shifts after all chart powers.

Make the real uniform changes, leaving the limiting central change for after the clock. This gives the joint input and completed tile densities \(F_{1,l},F_{c,l}\) of log sup norm \(o(P)\). The marked and unmarked subdensities relative to the Gaussian are \(p_l F_{1,l}\) and \(1-p_l F_{c,l}\). The incident estimate at fixed statuses follows from \S\ref{inw:41} exactly with the checks in \secref{ss:well:4}, using the present witness and \(\log(1/b)=O_A(u)\). Retest the sketch against the joint density before applying any maps. There is no conditioning of the shifts on the incident test. The smaller value of \(\sigma_l\) still permits every additive error \(e^{-D_1u}\) with fixed \(D_1\).

The spatial proof of \S\S\ref{inw:42}--\ref{inw:45}, with these hypotheses, has layer coefficient \(e^{200P+o(P)}\) at this precision. In particular a two-unit-probe estimate to any fixed exponential accuracy in \(u\) holds at continuum distances \(e^{250P}/(100\lceil u\rceil)\) and larger. Indeed the recurrence exponent after that many layers is at least \(e^{(50-o(1))P}\). For each prospective row, including absence, the expected fourth moment in position units is at most \(e^{800P+o(P)}=e^{o(u)}\). These statements use the pure late law, with the fixed \(A\) in the inverse caps, as in \secref{screencheck} with \(100P\) in place of \(P\).

\subsection{One early insertion}\label{ss:growing:2}

Use the second grid \(a_e=1/\lceil e^u\rceil\) with energy \(E_{a_e}\). In the notation of \secref{sec:experiment},
\[
\nfit{
d_e=a_e^2(u-c_{a_e})>0,\quad
 M_e d_e+\frac{\log M_e}{4\pi}=u,\quad
 K_e=M_ed_e+\log M_e=(3-1/(2\pi))u+o(1)<3u .
}
\]
Take the native reference side, constants and marked law of \S\ref{inw:38} with \(p_e=\sigma_e=e^{-P}\). Its pitch in sites is exactly \(100/a_e\), since this is already an even integer. If \(C_{N,e}\) is the native size multiplier, its side in our position units has logarithm \(C_{N,e}K_e-u+o(1)\), larger than \(\log W\) and still \(O(u)\). In particular one does not run the Gaussian construction of Part~\ref{part:6} on the smaller torus \(W\). On the native side \eqref{eq:A5} of Proposition~\ref{pr:initial} gives second moment \(\le C_{\rm in}K_e\). The normalized second moment is exactly invariant under multiplying chord lengths and side by the same factor, so this is the desired normalization of \secref{localize}. Keep the early residual fraction and total-shift prescription unchanged in the smaller volume.

From the late law on \(W\) first project the exposed field and its flag to the early grid by \secref{point-bridge}. Here \(|u|\le(1+\log W)^2\) and the coarse log inverse mesh \(u\) dominates \(\log W\). For the slightly extended range we detail the parameter checks.

In particular \eqref{disp:proxy:2} applies with its stated
logarithmic range. The operator error is at most
\(W^{O(1)}n_{\rm grid}^{-1/128}\), with \(n_{\rm grid}=W/h'\).

\par\smallskip\noindent\(\bullet\)\enspace For \secref{point-bridge} the two meshes now satisfy \(h=a,\ 2\pi u\le\log(1/h)\le Au+o(1)\), \(\log(1/h')=u+o(1)\). In the preliminary forms the extra deterministic coefficient \(|c_a-u|=O_A(u)\) for \(a=h,h'\) fits the \(O_A(u^2)\) shift of the coercive form on both grids. Its relative contribution on a disk of radius \(r=W^{-B'}\) is \(O_A(r^2u)\). The unit and small-square Gaussian failures after the volume union are \(O(W^2e^{-cu})\). For any fixed disk exponent \(B'\), \(h'\) beats every fixed power of \(r\). Thus the common logarithmic subtraction and \eqref{disp:point-bridge:3} apply with \(k=u\) in the error bound. The only use of \(k^{.95}\) there was a coarser log mesh still much larger than \(\log W\), also true here.

 The negligible dilation \(q\) also causes no loss. In the proof of \eqref{disp:point-bridge:2} use disk radii \(q r,r\) respectively about the same normalized center. The smooth annular test in normalized coordinates under the area isometry changes by a factor \(q^{-1}\), costing \(O(a/r)\) in \(L^2\). The \(q\)-factor comes from the profile scaling by \(q^{-2}\) and the square root of area by \(q\). The logarithmic constant changes by \((2\pi)^{-1}\log q=O(a)\). These errors beat all powers of \(W^{-1}\), even after multiplication by the caps and the number of centers. Thus the factor in the second-moment comparison is \((1+C_Au\sigma_l)^4\) and its additive error is negligible. Both projected densities \(L_1,L_c\) retain their normalizations and log sup bounds.

On this early grid use the three alternatives
\begin{equation}
\fit{
p_e F_{1,e},\qquad p_l L_1,\qquad 1-p_eF_{c,e}-p_l L_c .
}\label{disp:growing:4}
\end{equation}
They are nonnegative. The real base marginal has density at most three per tile. Removing only the early alternative as in \secref{ss:recursion:2} recovers the projected late law and bounds its mean by
\[
\nfit{
(1+O(u^{-599}))F_{\rm mix}(W)+o(1).
}
\]
Here use the actual early chart precision and residual fraction, fixing the early Schur accuracy after its caps as in \secref{sec:map}. The inverse estimates can be chosen without knowledge of \(A\). To specify the native accuracy, fix the side and site count exponents in \secref{localize} on the early mesh. For output order \(D_1\) take \(D_0>D_1+2C+10\), then cap \(B\), entry order \(H>L+3B+D_0+5\), and screen order \(D_{\rm scr}>D_0+2L+2H+4B+5\), with \(e^{Cu}\) and \(e^{Lu}\) bounding the larger period and site count. Increase the native current and inverse cap powers to give this screen accuracy in \S\ref{inw:45.3}. Choose the early Schur accuracy for these caps, the incident integral and the following terminal comparison together, as allowed after Proposition~\ref{pr:initial}. Fix the domain and pin powers last. This uses one finite native accuracy for all the comparisons. For the bare inverse cap \(e^{B u}\) at failure \(e^{-D_0u}\) take the early chart accuracy \(a_0>2B+D_0+10\). Then \(W^4e^{(2B-a_0)u}\) is negligible, as is the joint retest failure in \eqref{eq:P28}. The early caps concern the early mesh, and either conditional flag law has density \(\le e^{o(P)}\). The completion changes the early charts only. The late ports are retained, with no integration over their pins needed.

To bound the right side use the pure early screen on its native torus, with radius \(\rho=e^{6P}\), and the mixed inverse cap on \(W\). One must use the distance recurrence of \S\ref{inw:45.4} since the displayed far-probe estimate \eqref{eq:P77} alone does not apply at this radius. The layer coefficient is now \(e^{2P+o(P)}\). On the native torus and on \(W\) the spacing is now \(a_e\). For the pure sample the two-probe bound follows at separation \(\rho/(100\lceil u\rceil)\) by iterating over order \(\rho/u\) layers. Even divided by \(e^{2P+o(P)}\), this number exceeds every fixed multiple of \(u\). The one-tile coupling in \eqref{disp:growing:4} differs from the pure law with probability \(p_l\). Thus \secref{localize}, using the smaller of the two periods in the chord comparison, costs
\[
\nfit{
O(e^{-D_1u}+\rho^4/W^2+\rho^4p_l)
         =O(e^{-D_1u}+e^{24P-2u^{.91}}+e^{-76P}) .
}
\]
For clarity, the pure period now exceeds \(W\). Use the larger period for all crude exceptional costs. In \secref{localize} only the local agreement square must fit in both periods, the number of sites on each is \(e^{O(u)}\), and the two-metric error is bounded by \(C\rho^4/W^2\) using the smaller period. With \(n=\lceil u\rceil\) annuli the all-discrepancy cost is \((C\rho^2p_l)^n\), smaller than \(e^{-D_1u}\) for any fixed \(D_1\). The large spatial tail in this comparison is controlled by a screened annulus of agreement as proved there, even on the event of a local disagreement. In particular this step does not multiply a global error by \(W^2\) on every single mismatch. Combining the estimates gives late incoming mean on \(W\) at most \(3C_{\rm in}u+o(1)\). This order of the two contact probabilities is essential for the coupling.

\subsection{Final side and physical return}\label{ss:growing:3}

Apply the pure late comparison between \(W\) and \(N\) with \(\rho=e^{250P}\), giving errors \(o(u^{-600})\). For box side \(\lceil e^u\rceil\) the standard deviation estimate by independent localized rows costs at most \(CW^3 e^{-u}\). Thus the two incoming bounds have numerical coefficient \(3C_{\rm in}+1\), with local positive excess \(\le u^{-500}\). By the late fourth moment one may use the ceiling \(e^{2u}\). The local Poisson bound of \eqref{disp:last-scale:1} uses \(\log(1/a)=O_A(u)\), \(|c_a-u|=O_A(u)\). Its error constants remain polynomial. Therefore \secref{ss:last-scale:2}--\ref{ss:last-scale:4} apply with \(k=u\) and incoming coefficient \(3C_{\rm in}+1\) in the two estimates corresponding to \eqref{eq:A5}. The mean coefficient enters the trace estimate before \eqref{eq:C1}. The box coefficient enters \eqref{eq:C10}, hence the initial ceiling before \eqref{eq:C16}. The tolerance in \eqref{eq:C1} stays \(u^{-400}\). The actual spatial positions have unit pitch in the padded array, and \(q\in[1,1+a]\) is absorbed in the bounded spatial margins for interior patches, strip widths, and separation. The full unit-block estimate \(O(N^{-200})\) follows at the late mesh. For \(\lambda=a\) its scaled side is \(N_f=qN\), and no further transfer is needed. Otherwise take the nearest even number of sites to \(N/\lambda\) and apply \secref{ss:last-scale:5}. This proves \eqref{disp:growing:1} and \eqref{disp:growing:2} by \secref{two-cuts}.

Choose the native early constants and its local accuracy first. Fix \(B_0,\varepsilon_0\), the final clock and side multipliers with the numerical incoming coefficient, and then choose \(A\) large enough for the last comparison. All subsequent cap orders may depend on this \(A\). Thus the whole argument is uniform for the specified energy range, including the actual value \(E_\lambda=4\). Local staggering on the even comparison torus treats the other edge. The physical torus need not be even.
\par
\clearpage
\edgepart{A single pair of bounds on the inner side}\label{part:join}

\section{One upper tail through the free edge}\label{unified-test}
We give the common annular estimate on a width-two strip about
\(u\to\infty\), for \(|E|\ge4-d_0\). In this and the following
sections energies in the strip are in the \(u\) coordinate.
Write \(v\) for a test parameter, \(h=\lambda\), \(T=2+u\),
\(p=1/16\), \(D=h\,\dist_\infty(x,y)\).

\paragraph{Inside the free band.}
For \(v\ge c_\lambda\) the input can be read off from
\eqref{eq:upper}. Use an even comparison period with scaled
side \(N\sim e^{C_2u}\), \(C_2>C_0+2\), where \(C_0\) is the
exponent in \eqref{eq:upper}. Between the two unit patches of
\eqref{disp:two-cuts:1}, the separation in sites is at least
\(N/(5h)\). For the scaled real inverse \(R\), subadditivity
over at most \(Ch^{-4}\) pairs gives
\[
 \E\|P_{I_x}R P_{I_y}\|_{\HS}^{1/2}
 \le C h^{-7/2}\exp\{-c N e^{-C_0v}/h\}.
\]
Here \(R\) is \(h^2\) times the physical inverse up to sign.
Since \(\log(1/h)\le 2\pi v\), the eighth root is at most
\(N^{-200}\) for all large \(u\). Thus the same test applies at
and inward of \(4\), with no change to the block argument.

\paragraph{Across the two subintervals.}
For \(v<c_\lambda\) use the final periodic test of \secref{growing},
with \(B=40\) in \secref{two-cuts}. Take \(N_*\le e^{C_3u}\)
to majorize the two test sides throughout the strip, and
\(\lambda l\ge10N_*\) on a torus. In \eqref{disp:two-cuts:3}--\eqref{disp:two-cuts:4}
use \(\kappa\le1/2\) and bound the outputs by this common length.
One may first partition the finite-volume integrands by their
integer test periods and then pass to the plane. In particular
for every Borel \(I\) in the strip and scaled radius \(D_*\ge12N_*\),
\begin{align}
 \E\sum_{v_j\in I}\|P_{Q_x}\psi_j\|\|P_{Q_y}\psi_j\|
       &\le C T^2|I|\,e^{-cD/N_*},\label{eq:commonblock}\\
 \nu_{\{\lambda r>D_*\}}(I)
       &\le C h^2T^2|I|N_*^2 e^{-cD_*/N_*},
       \qquad \nu(I)\ge c h^2e^{-CT^2}|I| .\label{eq:commonupper}
\end{align}
These are unnormalized estimates, so the number of periods and
the relative widths of the two pieces never occur in a division.
The same argument gives the spectral assertion of \secref{two-cuts}
on the entire strip. In particular there is no dependence on the
lower radius estimate. Take \(D_*=e^{C_4u}\) with \(C_4>C_3+1\).
Division gives a double exponential upper tail in intensity.
On any torus with \(\lambda l<10N_*\) this exceptional set is empty.
Smaller tori have positive expected count on any interval of positive
length, by the independent constant Gaussian coordinate. The same
argument gives positive intensity on any Borel set of positive measure.

\paragraph{Bounded strips.}
On a compact strip take \(T=2+\sup |v|\) over that strip. Then \secref{ss:last-scale:5} instead supplies
a uniformly bounded test side. Equations \eqref{disp:two-cuts:3}--\eqref{disp:two-cuts:4}
apply as above, now with bounded \(T,N_*\). Both the lower density
and the upper quantile are uniform over subwindows.
\par
\section{A lower radius bound across meshes}\label{lower}
Let \(B_a=4+a^2(2\pi)^{-1}\log(1/a)\) and
\(K_a=a^{-2}(B_a-H_a)-u\), where \(H_a=A_{\rm hop}+aV\).
We first take \(u_*\to\infty\), \(\lambda\to0\) and
\((4-E_*)_+\to0\), with \(E_*=B_\lambda-\lambda^2u_*>0\).
Radii on the mesh \(a\) are measured in units of \(1/a\) sites
unless specified otherwise. Choose \(A_0\ge100\),
\(b_{\rm prob}\ge\max(25,A_0/2)\), and \(J>6A_{b_{\rm prob}}+1\)
from \secref{proxy}. Use Proposition~\ref{pr:lower} with
\(J_{\rm ref}=J+1\), taking \(c_*>0\) small enough also for
\(J_{\rm ref}c_*<\pi\) and \(5c_*<1\). On the entire width-two
strip freeze the reference spacing
\begin{equation}\label{eq:hybridmesh}
 a_0=\max\{\lambda,1/\lceil e^{Jc_*u_*}\rceil\}.
\end{equation}
At each deterministic \(v\) with \(|v-u_*|\le1\), set \(T_v=c_*v\),
let \(L_0(v)\) be the nearest even integer to
\(e^{5T_v}/(a_0\sqrt v)\), and put \(R_v=a_0L_0(v)\).
Use the nearest even number of sites to \(R_v/\lambda\) on the
physical test square. For \(M_0=a_0^{-2}\),
\[
 \log M_0\le 2JT_v+O(1)\le2J_{\rm ref}T_v,\qquad
 d_{\rm ref}=a_0^2(v-\log M_0/(4\pi))>0,\qquad
 a_0\sqrt v\, L_0(v)\sim e^{5T_v},
\]
where the logarithm is taken at the actual rounded mesh. If \(a_0>\lambda\),
\(d_{\rm ref}\to0\) by the exponential choice of mesh.
If \(a_0=\lambda\), the same limit follows from the assumed
inward distance. In either case
\(M_0d_{\rm ref}+\log M_0/(4\pi)=v\). This is precisely the
parameter of \eqref{eq:lower}, with failure at most \(e^{-A_0T_v}\).
No common event over \(v\) is needed. In particular the free edge
uses the strictly coarser reference, never the long evolution on the
physical mesh. Write \(u,T,R\) for \(v,T_v,R_v\) in a single test.
On a torus require scaled side at least three times the largest
rounded physical test side.

\subsection{Two consequences on the fine torus}\label{ss:lower:1}

If \(a_0=\lambda\) use the very same even test square and the
identity coupling. Otherwise couple the two real inverses by \eqref{disp:proxy:2} in the common step-function space with error \(e^{-100T}\) and failure \(\le e^{-2A_0T}\). The exponent \(J\) was fixed before \(c_*\) for this purpose. Indeed \(e^{4T}\le R\le e^{6T}\), so \(a_0\le R^{-A_{b_{\rm prob}}}\) and \(R^{-b_{\rm prob}}\le\min(e^{-100T},e^{-2A_0T})\). The discrepancy between scaled sides is at most \(\lambda\), as allowed in \eqref{disp:proxy:1}, and \(|u|\le(1+\log R)^2\) eventually for any fixed \(c_*\). Thus the powers in \eqref{disp:proxy:2} can be fixed independently of the final choice of \(c_*\). Put \(\zeta=e^{-T}\) and \(R_a=(K_a-i\zeta)^{-1}\). The same error holds for the two extended \(R_a\), with no further loss. In fact \(X\mapsto X(I-i\zeta X)^{-1}\) vanishes at zero, and its difference at two self-adjoint operators \(X,Y\) is \((I-i\zeta X)^{-1}(X-Y)(I-i\zeta Y)^{-1}\). In what follows all vectors in lattice coordinates have counting norm. Restriction in the common space uses unions of step cells.

The following two events are statements about the fine Gaussian field alone.

\par\smallskip\noindent\(\bullet\)\enspace With failure \(\le 2e^{-A_0 T}\), every square \(Q\) of scaled side at most 50 satisfies
\begin{equation}
\fit{
\|P_Q R_\lambda\|\le e^{T/2+o(T)} .
}\label{disp:lower:1}
\end{equation}
\par\smallskip\noindent\(\bullet\)\enspace For a prescribed center, with probability \(\ge e^{-o(T)}\), there is a unit vector \(f\) on the fine periodic square with
\begin{equation}
\fit{
\|K_\lambda f\|\le e^{-T+o(T)},\qquad
 \|\mathbf1_{\{\lambda\,{\rm dist}_\infty(\cdot,0)\ge n/8\}}f\|
                    \le e^{-4T},\qquad n=e^{.75T}.
}\label{disp:lower:2}
\end{equation}
For \eqref{disp:lower:1} set \(G=(H_{a_0}-E_0-\beta[\nu])^{-1}\), \(E_0=B_{a_0}-a_0^2u,\ \beta=a_0^2/(e^T-1)\), and \(y=\Im\nu\) as in \eqref{eq:lower}. By Ward,
\[
\nfit{
\|G_{x\cdot}\|^2\le a_0^{-2} e^{T+o(T)} .
}
\]
The inverse \(-a_0^2G\) has input operator norm to a square of bounded scaled size at most \(e^{T/2+o(T)}\), by summing the squared row norms over \(O(a_0^{-2})\) sites. Its inverse pencil differs from \(K_{a_0}-i\zeta\) by norm \(\le e^{-T+o(T)}\). The resolvent identity and \(\|R_{a_0}\|\le e^T\) give the same bound to that square for \(R_{a_0}\). Cover the fine cells by intersecting coarse cells and use the coupling. This proves \eqref{disp:lower:1}.

For \eqref{disp:lower:2} we use a column of the imaginary part. For \(Q_{\rm an}=\beta(G_{xz}^2)_{xz}\), Ward gives
\[
\nfit{
\beta\sum_{xz} y_xy_z|\Im G_{xz}|^2
 =\tfrac12(\|y\|^2-\Re\langle y,Q_{\rm an}y\rangle)
 \ge 7\|y\|^2/16 .
}
\]
Each row contributes at most \(y_x^2\). Thus at least an \(e^{-o(T)}\) fraction of the rows have contribution \(\ge y_x^2/8\). By translation invariance a prescribed row has such a witness with probability at least \(e^{-o(T)}\). The imaginary part of its column has length \(\ge a_0^{-1}e^{T/2-o(T)}\). Upon normalization it is a unit vector \(f_0\) with \(\|K_{a_0}f_0\|\le e^{-T+o(T)}\), by taking imaginary parts in the equation for the column. Outside scaled radius \(n/10\) its norm is at most
\[
\nfit{
a_0 e^{-T/2+o(T)}
 \left(\frac{R}{a_0}\right)^{1/2}
 \left(\frac{10a_0\sqrt{u/\beta}}n\right)^{30}
 \left(\frac{C y_x^2}{\beta u}\right)^{1/4}
 \le e^{-(5-o(1))T} .
}
\]
Here every power of \(a_0\) cancels. In fact the exponential
powers from the four factors are respectively
\(-1/2,5/2,-30/4,1/4\), in units of \(T\), giving a sum of
\(-21/4\) before the \(o(T)\) losses. The fine vector is obtained by applying the fine extended \(R_\lambda\) to the embedded \((K_{a_0}-i\zeta)f_0\). Its difference from the embedded \(f_0\) is at most \(e^{-101T+o(T)}\), and the fine residual after normalization is as asserted. The small change of side and cells is covered by \(n/10<n/8\).

\subsection{A cutoff lemma with no microscopic differentiation cost}\label{ss:lower:2}

On every patch of bounded scaled radius needed in the host use \(W\) of \secref{two-cuts}, the Dirichlet lower-bound and count weight. It suffices to take a bounded-overlap cover of unit squares with larger concentric squares of radius 20. With failure \(\le e^{-2A_0T}\), all weights are \(\le e^{.01T}\) by their fixed moments \(O_m(1+u)\) in \(L^m\), choosing \(m\) large. This event refers only to the actual local fields and needs no periodic extension outside a patch. We use patches strictly inside the common domain.

Here is the deterministic estimate we need. Two self-adjoint pencils agree with the same \(K\) in a neighborhood of the varying part of a real cutoff \(\chi\) of scaled Lipschitz constant \(b\). Let \(f,g\) be arbitrary vectors there. Write \(S^+\) for the union of the enlarged patches touching that part and use it in all norms on the right. Then
\begin{equation}
\fit{
|\langle g,[K,\chi] f\rangle|
 \le C b (1+\max W)
          (\|g\|_{S^+}+\|Kg\|_{S^+})
          (\|f\|_{S^+}+\|Kf\|_{S^+}).
}\label{disp:lower:3}
\end{equation}
To see this, insert a smooth unit-scale partition of unity on the output, with terms \(\theta_i\), as in \eqref{disp:two-cuts:7}. On patch \(i\), subtract a constant \(\chi_i\) from the cutoff so it has modulus \(O(b)\) throughout that patch. Insert a second smooth cutoff \(\alpha_i\) on the input, one on the one-edge enlargement of \(\operatorname{supp}\theta_i\). For \(B_i=K_{Q_i}+W(Q_i)\ge0\), the pairing is
\[
\nfit{
\langle\theta_i g,B_i(\chi-\chi_i)\alpha_i f\rangle
 -\langle(\chi-\chi_i)\theta_i g,B_i\alpha_i f\rangle .
}
\]
For any of the real cutoffs \(z\) here, the form on \(zf\) is at most
\(C(\|z\|_\infty+{\rm Lip}(z))^2 (1+W(Q_i))(\|f\|_{Q_i}+\|Kf\|_{Q_i})^2\).
This is the discrete localization identity with the squared differences of \(z\) and \(\Re\langle z^2f,Kf\rangle\). Apply form Cauchy--Schwarz to each pairing and then ordinary Cauchy--Schwarz over patches. The proof works for a real symmetric boundary correction supported away from the patches and commuting with the cutoff, as when the cutoff vanishes on its support, including an arbitrary Schur complement.

\subsection{The lower density at the same clock}\label{ss:lower:3}

Use a common scalar square throughout the strip. For strip center \(u_*\) put \(n_*=e^{.75c_*u_*}\), rounding the site side \(n_*/\lambda\) to the nearest integer. We can and do take \(c_*<1/10\), so the radius \(e^{.75T_v}/8\) of \eqref{disp:lower:2} stays below \(n_*/6\) on the strip. Thus in the following cutoff argument \(n\) may denote this fixed side in scaled units with the same exponential estimates. At each deterministic energy eliminate the exterior of this centered square from the actual outer torus. Almost surely at a fixed energy its Schur matrix \(S\) is self-adjoint. More generally allow any fixed self-adjoint correction on the inner boundary. With probability \(\ge e^{-o(T)}\) in its interior field,
\begin{equation}
\fit{
{\rm dist}(0,\sigma(S))\le e^{-.85T}.
}\label{disp:lower:4}
\end{equation}
To prove this, extend the field independently to a periodic host. Use \eqref{disp:lower:2} and the weight event. Cut \(f\) off by a function \(\chi\) equal to one through \(n/5\), zero beyond \(n/3\), with slope \(O(1/n)\). Its norm stays \(1-o(1)\). If \eqref{disp:lower:4} fails take \(g=S^{-1}\chi f\). Then
\[
\nfit{
\|\chi f\|^2
    =\langle g,\chi K_\lambda f\rangle+\langle g,[K_\lambda,\chi] f\rangle .
}
\]
The first term costs \(e^{-.15T+o(T)}\). In \eqref{disp:lower:3} the norm plus forcing of \(f\) on the enlarged transition region is at most \(e^{-4T}+e^{-T+o(T)}\), while that of \(g\) costs at most \(1+e^{.85T}\). This contradicts the identity. In particular \eqref{disp:lower:4} refers only to the actual Schur matrix, and follows with the stated probability for \textbf{each} exterior.

The independent common additive scalar in the pencil on this square has standard deviation \((1+o(1))/n\). Discard values beyond \(\sqrt T\) standard deviations. The remaining event still has probability \(\ge e^{-o(T)}\). At a shift within \(e^{-.85T}\) there is a root, with scalar density at least \(n e^{-T/2-o(T)}\). Existence of such a root is measurable in the centered variables and exterior alone. Use \eqref{pt:schur} with the entire scalar square as both
\(C_0\) and \(D_0\). The derivative identity there holds at
every size. The factor \(\alpha^{-1}\) converts the normal
density to the density of the additive shift in the pencil.
Thus each root contributes precisely the latter density to the
conditional expected local trace per unit \(du\). This gives a lower bound \(n e^{-T/2-o(T)}\) per square and hence
\begin{equation}
\fit{
\nu_\lambda(I)\ \ge\ \lambda^2 |I| e^{-1.5T}.
}\label{disp:lower:5}
\end{equation}
Here and below \(I\) denotes a window in the \(u\) coordinate, \(\nu_\lambda\) counts per lattice site and \(T=c_*u_*\) throughout, where \(u_*\) is the center of the
containing strip. The Borel set \(I\) itself need have no center. All comparisons use the energy at which the density is integrated, keeping the scalar square fixed. Changes of bounded factors in \(n\) or \(R\) in the preceding estimates only cost \(e^{o(T)}\). The finite bound passes to plane expected local measures by exhausting with tori and testing nonnegative continuous functions. The inequality of measures therefore holds also for Borel subwindows.

\subsection{Suppressing mass on a small square}\label{ss:lower:4}

Fix a unit scaled square \(X\) about the host center. Let \(D\) be the concentric square of radius 14. At a deterministic energy put \({\cal G}\) equal to the event \eqref{disp:lower:1} with right side \(e^{.53 T}\), intersected with the indicated local weight event. It is a test on the fine host itself with failure \(\le e^{-(A_0-1)T}\). At an energy in the \(u\) coordinate within \(e^{-1.1T}\) of this test, take a unit eigenvector \(\psi\) of any surrounding torus or the plane. Suppose the field can be made good by changing the constant on \(D\) in the pencil by \(\le\delta=e^{-2T}\). Then
\begin{equation}
\fit{
\|P_X\psi\|^2\le e^{-.8T}.
}\label{disp:lower:6}
\end{equation}
Indeed let \(K\) be the good periodic test pencil. Take a cutoff \(\chi\) equal to one on the inner quarter of the periodic square, with support in the middle three quarters and slope \(O(1/R)\). For any unit vector \(w\) in \(X\), set \(g=(K+i\zeta)^{-1} w\). Its norm is \(\le e^{.53T}\) by \eqref{disp:lower:1} and adjunction, and \(\|Kg\|\le2\). Pair \((K-i\zeta)\chi\psi\) against \(g\). The interior term costs at most \(e^{.53T}(\delta+e^{-1.1T}+\zeta)\). In \eqref{disp:lower:3} the eigenfunction and its local forcing together cost at most two. The second term is at most \(C e^{.54T}/R\). This proves \eqref{disp:lower:6}. On the support of \(\chi\) the hopping agrees in the two problems, including when one was obtained by a local staggering transform.

The following argument makes the failure bound usable for arbitrarily short windows. Divide the strip of width at most two into finitely many cells of width at most \(e^{-1.1c_*(u_*+1)}\). Test at the midpoint \(v\) of each cell. Its entire cell lies within \(e^{-1.1T_v}\) of the test. Use \(T=T_v\) within that cell. For each cell and each center let \(t\) be the common scalar in \(D\) and write
\[
\nfit{
b(t)=\mathbf1\left\{\int_{t-\delta}^{t+\delta}
                  \mathbf1_{{\cal G}^c}(s)\,ds\ge\delta\right\}.
}
\]
All variables other than \(t\) are fixed in this test. If \eqref{disp:lower:6} is violated anywhere in the cell, \(b(t)=1\).
Apply \eqref{pt:marked-density} on \(X\subset D\) with
\(\epsilon=1/2\), \(\tau\) the negative of the integration
energy in scaled coordinates, and events \(\{b=1\}\) and
\(\mathcal G^c\) from the midpoint test. The standard deviation
of \(t\) is bounded above and below by positive constants,
so in standard normal coordinates we may take \(a_*\asymp\delta\).
The expected spectral mass on \(X\) marked by \(b\) has density
per unit scaled energy at most
\[
 C(1+u_*)e^{2T}e^{-(A_0-1)T/2}\le e^{-40T}.
\]
This holds within each cell. Integrating and adding the lengths
of the intersections with the cells costs only \(|I|\).
For the plane, \(b\) for a fixed cell is the very same local function along a centered exhaustion. Almost sure strong resolvent convergence and boundedness pass the estimate on open cell interiors to the limiting measure, hence to all Borel subsets there. The finitely many endpoints carry zero mass by one-site averaging.

For clarity, sum this local estimate over translates. If \(r\le\lambda^{-1}e^{.3T}\) in lattice sites, a realizing half-mass ball meets at most \(C e^{.6T}|X|\) translated unit squares, where \(|X|\asymp\lambda^{-2}\) counts sites. Their summed mass is at least \(|X|/2\), and all squares satisfying \eqref{disp:lower:6} contribute at most \(C|X| e^{-.2T}\). Consequently
\[
\nfit{
\sum_z b_z\|P_{X+z}\psi\|^2\ge |X|/3
}
\]
for each such state. On the plane multiply by its site mass at the origin and use stationarity to move \(z\) to the origin in the sum, so the remaining site masses sum to one. This calculation needs only simplicity of the point eigenvalues by the deletion argument of \secref{two-cuts} and domination of their local mass by the full spectral measure. The pure point assertion in \secref{unified-test} identifies the whole family on the plane. The torus identity follows by direct summation. Thus for all sufficiently large \(u\), allowing bounded changes of the test parameter,
\begin{equation}
\fit{
\nu_{\lambda,\{\,\lambda r \le e^{.29T}\,\}}(I)
       \le \lambda^2 |I| e^{-39T},\qquad
 \frac{\nu_{\lambda,\{\,\lambda r \le e^{.29T}\,\}}(I)}
      {\nu_\lambda(I)} \le e^{-37T}.
}\label{disp:lower:7}
\end{equation}
For the lower band edge change signs and stagger in each local comparison square. The exterior of the square was arbitrary and no parity is required of the physical torus.

\paragraph{Fixed margin.}
The two numerical estimates \eqref{disp:lower:7}, and the bound \eqref{disp:lower:5} used below,
hold with fixed cutoffs \(\lambda_0,u_0,d_0\) in the region of
Theorem~\ref{th:scales}(i). Otherwise take violations with
\(\lambda\le1/n,\ u_*\ge n,\ (4-E_*)_+\le1/n\). These form
a sequence of precisely the kind just considered. This argument
is applied to the final inequalities, after the exponents are fixed.
We can shrink the margin into the one of \eqref{eq:upper} and
allow bounded enlargements of the strip in the intermediate tests.
\par
\clearpage
\edgepart{The distribution of states}\label{part:law}
\section{The law of the concentration curve and its inverse}\label{limit}
Take as inputs the exponential estimates of \secref{last-scale} and \secref{growing}, the local gauge in \secref{gauge:section} and the weak density limit of \secref{density}. We use only the deterministic cutoff calculation of \secref{ss:lower:2} until the inward radius estimate in \eqref{disp:limit:8}. We first give a version of the limit theorem in physical units. Its proof uses only Gaussian perturbations, the finite and infinite spectral localization estimates, and comparisons on \textbf{finite} squares. It does not presume the existence, localization, simplicity or a unique continuation theorem for an infinite-volume continuum Anderson operator.

\subsection{Statement}\label{ss:limit:1}

Put \(h=\lambda,\ B_h=4+h^2\log(1/h)/(2\pi)\) and \(v=(B_h-|E|)/h^2\). Work at one edge at a time. Write \(r\) for the lattice half-mass radius in max distance. There is a family \(m_v\) of nonzero finite positive measures on \((0,\infty)\), continuous in bounded-Lipschitz distance, with the following property. Put \(\rho(v)=m_v(1)\), the integral of the constant one. Then \(\rho\) is smooth and
\begin{equation}
\fit{
c e^{-C|v|}\le\rho(v)\le C(1+|v|).
}\label{disp:limit:1}
\end{equation}
For some absolute \(\gamma>0,\ b>0\), put \(L=\min(h^{-1},lh)\) on a torus of site side \(l\), and \(L=h^{-1}\) on the plane. For all large \(L\), \(|v|\le b\log L\), a positive-measure Borel window \(I\) in this range, and every \(\phi\) of sup norm and Lipschitz constant at most one on \([0,\infty)\), one has
\begin{equation}
\fit{
\left|h^{-2}\nu_{\phi(hr)}(I)-\int_I m_v(\phi)\,dv\right|
        \le L^{-\gamma}\int_I\rho(v)\,dv .
}\label{disp:limit:2}
\end{equation}
The count \(\nu\) is per site, with the window given in the \textbf{scaled} coordinate \(v\). On the plane it is the expected spectral mass at the origin. On the torus it is the expectation of the sum divided by \(l^2\). For a Borel set of energies in one branch, physical width is \(h^2|I|\). In \eqref{disp:limit:2} the restriction on \(v\) means that every element of \(I\) belongs to the indicated strip. For the plane the result includes every sequence \(|v|=o(\log M)\). Bounded \(v\) requires only \(h\to0\) and \(lh\to\infty\) on tori.

In particular if \(I\) shrinks to \(v_0\), the intensity distribution of \(hr\) converges weakly to \(m_{v_0}/\rho(v_0)\), regardless of the rate of shrinkage. There is no atom at zero. The proof does not assert absence of atoms at positive radii. It also gives a limit for the whole concentration curve, as defined below.

\subsection{Inputs in a common range}\label{ss:limit:2}

Write \(K=h^{-2}(B_h-H)\) at the top. At the bottom change the signs of \(H,V\), and stagger on lifted squares. A seam with reversed hopping on a torus of odd side is allowed. In comparisons involving different meshes we can always use an even auxiliary torus.

There are fixed constants \(C_0,C_1,h_*>0\) with the following properties. For \(h\le h_*\) and \(|v|+3\le C_0^{-1}\log(1/h)\), on all tori of scaled side \(s\ge e^{C_1(1+|v|)}\), there is an exponentially decaying block eigenfunction correlator on \([v-2,v+2]\). For squares \(X,Y\) of bounded scaled diameter, scaled distance \(d\), and Borel \(J\) there,
\begin{equation}
\fit{
\mathbb E\sum_{v_j\in J}\|P_X f_j\|\|P_Y f_j\|
 \le C (1+|v|)^C |J|\,\exp[-c d e^{-C(1+|v|)}].
}\label{disp:limit:3}
\end{equation}
The same estimate holds on the plane with a simple pure point family. For the compact-strip version of this section we only use the bounded-energy proof, taking the entire enlarged strip in \secref{ss:last-scale:5} and the compact-strip density lower bound of \eqref{pt:compactdos}. For the full logarithmic strip, the correlator \eqref{disp:limit:3} follows from \secref{last-scale} and \eqref{disp:two-cuts:3} on the central compact strip, \secref{growing} for large positive \(v\), and Proposition~\ref{fmm:prop}, \eqref{fmm:corr} for \(v\) negative of large modulus. Specifically put \(s_X=\max(1,s_0(1))\) in Theorem~\ref{main:decay} and use \(h_X=h\sqrt{s_X}\), \(L_X=\lceil1/h_X\rceil\). For \(v+2\le -s_X\) the required outward displacement is at least \(s_Xh^2\) on the enlarged window. We have \(h_X\le1\) and \(l\ge500L_X\) in the torus application for sufficiently large scaled sides. Cover a unit patch by a fixed number of exterior blocks. The prefactor \(L_X^2 h^2|J|\) is \(O_{s_X}(|J|)\) after the change of energy variable. For the positive range choose \(C_0\) large enough to have \(|E|\ge4\) throughout. All finite overlaps of the three ranges are harmless by partition of \(J\). In this proof we take a comparison size \(R\ge e^{C_2(1+|v|)}\) with \(C_2\) sufficiently large. At distances \(\ge c' R\), the right hand side of \eqref{disp:limit:3} divided by \(|J|\) is then \(O_D(R^{-D})\) for every fixed \(D\).

On finite tori of scaled sides in \([R/2,4R]\), the number of levels of \(K\) below \(w\ge0\), divided by \(1+w\), has all fixed moments bounded by powers of \(R\), uniformly in \(h\). One can take a common bound for all \(w\) at once. The same holds for the centered field with the global mean removed. This follows by a quadratic partition into fixed-size squares, the discrete localization identity and the moment form in \S\ref{ext:2} at \(s=1\). Count the localized subspace by min--max in the direct sum, as in the proof of (D2) in \secref{fmm:section}. Subtracting a scalar \(t\) adds at most a factor \(1+|t|\). The lower form and local count weights on all the patches used below may be bounded by a fixed power of \(R\) outside probability \(R^{-D}\) for any requested fixed \(D\). We call these bounds polynomial. They do not contain the number of sites.

We use the following gap fact. For any \(D\) there is a fixed \(a\) such that, with failure \(\le R^{-D}\), all consecutive eigenvalues with lower endpoint at most \(R\) have gap \(\ge R^{-a}\). The same holds for the centered field. We give a proof to retain uniformity in the lattice spacing.

\par\smallskip\noindent\textbf{1.}\enspace Partition into blocks of size \(\delta=R^{-C}\), using singletons when \(h\ge\delta\). On the good local form event, any real normalized eigenfunction of eigenvalue \(\le R+1\) differs from its block average in counting norm by at most \(1/4\), for sufficiently large fixed \(C\). For the seam case put the seam on edges between blocks. More explicitly, choose the intervals along each axis starting at the seam, with comparable lengths in \([\delta/2,3\delta]\) when \(h<\delta\). On each enlarged unit patch use the local sign and a cutoff equal to one on the covered blocks. After dividing the localized eigenfunction by \(e^Y\) its scaled gradient has polynomial norm by the lower weighted form and the localization identity. Here we need the form and regularity bounds for the \emph{same} gauge. On every fixed patch take the explicit \(Y\) on the padded torus in the proof of Proposition~\ref{gauge:form}, using the weight \(C e^{CT}(1+U^4+T^{12})\) in the notation of that proof. Both this weight and \(\|e^Y\|_{C^{3/4}}\) have every fixed moment by Lemma~\ref{gauge:fields}, \eqref{gauge:tails} at \(s=1\). We can impose existence of such a gauge at the chosen thresholds. This event is intrinsic to the patch, measurable by compactness in its finitely many coordinates, and the failure bound for the padded construction still applies. A scalar shift of the field changes the gauged form by at most the absolute pencil shift times \(\|e^Y\|_\infty^2\) times the squared norm. Thus for the centered law one can again impose existence using only the residual matrix, without retaining an event involving the removed scalar. Ordinary discrete Poincar\'e on the rectangles thus costs a polynomial times \(\delta+\delta^{3/4}\), even summing over all unit patches. The local sign is constant within a block in the chosen coordinates. The same reasoning uses the residual eigenvalue plus the removed scalar for the other law.

\par\smallskip\noindent\textbf{2.}\enspace For any such orthogonal pair \(f,g\), with \(w=f+ig\), the sum \(\sum_B|\sum_{x\in B} w_x^2|\) is at least one. Indeed subtract the squared errors from the squared block means using the zero sum of each residual. Along the unit Gaussian direction proportional to \({\bf1}_B-p_B{\bf1}\), \(p_B\) the site fraction, the perturbation matrix is \(A_B=-(P_B-p_B I)/(h\sqrt{|B|(1-p_B)})\), of polynomial norm. It is a direction of the centered law as well. For the neighboring gap \(\Delta_j\) of this pair,
\[
\nfit{
\sum_B \big(|\partial_B\Delta_j|^2+
                      4|\langle f,A_Bg\rangle|^2\big)\ge s^{-2},
}
\]
by Cauchy--Schwarz and \(\sum_B h^2|B|(1-p_B)\le s^2\).

\par\smallskip\noindent\textbf{3.}\enspace With all other directions fixed, the sum \(S_j\) of the lowest \(j\) eigenvalues is concave, with slope bounded by \(j\|A_B\|\). The spectrum is simple except at finitely many parameters almost surely by the discriminant polynomial. On simple intervals, \(-S_j''\ge2|\langle f,A_Bg\rangle|^2/\Delta_j\), by cancellation of the internal pairs. Its total curvature is at most \(2j\|A_B\|\), including crossings. Also \(\Delta_j=S_{j+1}-2S_j+S_{j-1}\), so its derivative has total variation at most \(8j\|A_B\|\). Integrating by parts against \((2\epsilon-\Delta_j)_+\) times the Gaussian density bounds the Gaussian integral of \(|\partial_B\Delta_j|^2\) on \(\Delta_j\le\epsilon\) by \(C\epsilon j\|A_B\|\). The curvature gives the same bound for the off-diagonal square. These integrations are unconditional in the line parameter. Summing over the polynomially many possible low indices and blocks gives a polynomial times \(\epsilon\), plus the original arbitrary form failure. This proves the fact.

\subsection{The comparison observable}\label{ss:limit:3}

For a normalized eigenvector use its step-function mass density \(h^{-2}|f(x)|^2\) on cells of side \(h\). Let
\[
\nfit{
F_f(t)=\sup_z\int_{B_\infty(z,t)} h^{-2}|f|_{\rm step}^2 ,
                 \qquad 0\le t<\infty .
}
\]
Use periodic balls on the torus. This continuous nondecreasing function has \(F_f(0)=0,\ F_f(\infty)=1\). Continuity follows from absolute continuity of the integral, uniformly in the center on bounded ranges of radii. Let \({\cal C}\) be the space of \textbf{all} continuous nondecreasing functions on the compactified interval \([0,\infty]\) with these endpoint values. With the sup metric it is a closed subspace of the continuous functions there. The first level \(q(F_f)=\inf\{t:F_f(t)\ge1/2\}\) differs from \(hr(f)\) by at most \(2h\), by covering cells and rounding centers. In a fixed space, the difference of two curves is at most \(2\|f-g\|_2\) for unit vectors in the common step embedding.

Denote by \(\mu_{h,s}(v)\) the intensity kernel on \({\cal C}\) for a periodic square of scaled side \(s\), per unit scaled area and per unit \(dv\). Thus the integral of a test \(H(F)\) over \(J\) equals \(s^{-2}\mathbb E\sum_{v_j\in J} H(F_{f_j})\). It has a canonical smooth version for each finite torus. If \(v_j^\circ\) are the eigenvalues after subtracting the global scalar, \(\varphi\) is the standard normal density and \(H\) bounded measurable, then
\begin{equation}
\fit{
\mu_{h,s}(v)(H)=s^{-2}\mathbb E
       \sum_j s\varphi(s(v-v_j^\circ))H(F_{f_j}).
}\label{disp:limit:4}
\end{equation}
This uses independence of the mean with standard deviation \(1/s\) from the residual. The eigenvectors are unchanged. For \(|v|\le R/2,\ R/2\le s\le4R\), every derivative of fixed order is bounded by \(C_m R^{C_m}\|H\|_\infty\) by the count bound and Gaussian shells. The same bound holds for a bounded mark depending only on the eigenfunction, including \(hr(f)\). By translation invariance the factor \(s^{-2}\) in the integrated expression can be replaced by the local weight
\[
\nfit{
w(f)=\|P_X f\|^2/(h^2\# X)
}
\]
for a chosen unit square \(X\) near the origin. This is an equality of expectations for every test of the curve, also on a twisted torus since the signs do not change masses.

\subsection{Changing the volume}\label{ss:limit:4}

For every fixed \(D\), whenever \(R/2\le s_1,s_2\le4R\) are allowed lattice periods at the same mesh and \(R\) meets \secref{ss:limit:2},
\begin{equation}
\fit{
d_{\rm BL}(\mu_{h,s_1}(v),\mu_{h,s_2}(v))
                        \le C_D R^{-D}.
}\label{disp:limit:5}
\end{equation}
In this distance both the sup norm and the Lipschitz constant are bounded by one. Work with the local weight \(w\) on the same \(X\). Couple the fields on a common square about the origin of radius \(R/5\), with independent extensions if needed. Hopping agrees in this region after placing any seam outside it.

We first compare integrals against a Lipschitz energy test \(z\) supported in \([v-1,v+1]\). For every power \(B\) the claimed error at this step is \(C_B R^{-B}\|z\|_{\rm BL}\), uniformly in the curve test. Use the count, patch and gap bounds for both tori up through \(|v|+3\), with failures chosen so small that their costs against the expected counts are \(\le R^{-B-2}\), by Cauchy--Schwarz. On the good event let a near state mean here an eigenfunction in \([v-1,v+1]\) whose mass \textbf{norm} outside radius \(R/100\) is \(\le R^{-J}\). We may choose \(J\) arbitrarily large after the fixed good-event powers. The total expected \(w\)-weight of all the other states in that interval beats every fixed inverse power of \(R\). Indeed multiply each weight by the outside norm and sum over \(O(R^2)\) unit patches there, using \eqref{disp:limit:3} and then the factor \(R^J\).

Every near state \(f\) at energy \(a\) has a unique match \(g\) on the other torus with eigenvalue within \(R^{-H}\) of \(a\) and eigenfunction within \(R^{-H}\) up to sign in the centered, zero-extended lift. Here \(H\) may be taken arbitrarily large after the gap and count powers and before \(J\). To prove this take a real cutoff equal to one through \(R/30\), vanishing beyond \(R/10\), with slope \(O(1/R)\). Write \(K'\) for the second torus operator. The cutoff estimate \eqref{disp:lower:3} gives for every \(y\)
\[
\nfit{
|\langle y,(K'-a)\chi f\rangle|
       \le C R^{C-J}(\|y\|+\|(K'-a)y\|).
}
\]
The term on the right uses \((K-a)f=0\) inside the common square. By duality the norm of the part of \(\chi f\) outside \([a-R^{-H},a+R^{-H}]\) for \(K'\) is \(\le C R^{C+H-J}\), using its inverse there. The retained projection is nonzero and one dimensional by the gap. The cutoff discards norm at most \(R^{-J}\). This proves the match with the stated accuracy. Take the union of these pairs from both directions. There are no conflicting pairs by the gaps, even if a partner narrowly misses the energy interval or the near-state threshold.

The matched local weights differ by \(O(R^{-H})\). Their curves differ by this much as well. For radii through \(R/25\), every ball intersecting the central \(R/100\) square can be lifted to a common ordinary square. The other balls have negligible mass. For larger radii each curve is already within \(O(R^{-H})\) of one. This deals also with different torus metrics. Sum the errors in the tests and weights over the polynomial count, taking \(H\) large. Unmatched terms were estimated by the outside norms. This proves the integrated comparison.

Finally test with a smooth approximate identity of width \(R^{-d}\) about \(v\), with \(d\) greater than \(D+2\) plus the polynomial exponent for the first derivative in \eqref{disp:limit:4}. The cost in the integrated comparison is \(O(R^{2d})\), paid by choosing \(B\) after \(d\). The derivative bound gives \eqref{disp:limit:5}. Using derivatives of the approximate identity and the next derivative bound gives the same estimate for any fixed order of energy derivatives tested against a bounded-Lipschitz function. The order of choices avoids using a gap exponent to specify the preliminary smoothing scale.

Summing \eqref{disp:limit:5} over doubled periods, with a last
comparable period if necessary, gives the same error against the
limit as \(s\to\infty\). We identify this limit at fixed \(h\).
Couple the doubled periods to a centered exhaustion of a single
plane sample. By \secref{ss:limit:2} and Borel--Cantelli, the gaps
in a fixed test interval and its unit enlargement eventually exceed
\(s^{-a}\) almost surely for some fixed \(a\). Each plane eigenstate
there decays exponentially by \eqref{disp:limit:3} and
\secref{ext:3.5}. Its normalized restriction has residual
\(O_{h,f}(e^{-c_{h,f}s})\), since only the boundary bonds change.
Projection within \(s^{-a}/3\) of its eigenvalue thus gives a unique
torus eigenstate converging up to sign in the zero extension.
Its curve converges uniformly by truncation to a fixed central
square and the ball comparison above.

Use compact test intervals in the interior of the range of
\secref{ss:limit:2}. The comparison is locally uniform in energy,
so the torus integrals converge to the integral of the limiting
kernel. Existence in bounded-Lipschitz distance follows by the
completeness argument of \secref{ss:limit:5}.
Any finite set of distinct plane levels has distinct partners
eventually. For a nonnegative continuous energy test supported in
the interval and a curve test \(0\le H\le1\) of Lipschitz constant
at most one, Fatou with the fixed local weight \(w\) bounds the
plane integral by the limit of torus integrals. For \(H=1\) equality
follows from strong resolvent convergence and \(\sum_j w(f_j)=h^{-2}\)
on the tori. Applying the same inequality to \(1-H\) proves equality
for every such mark, hence equality of measures on Borel windows.
Stationarity converts the local weight into the scaled mass at the
origin. We write \(s=\infty\) for this kernel.

\subsection{Changing the mesh}\label{ss:limit:5}

For each desired power \(D\) there is \(A=A(D)\) such that for \(h,h'\le R^{-A}\), allowed \(v\) of \secref{ss:limit:2} and \(R\ge e^{C_2(1+|v|)}\),
\begin{equation}
\fit{
d_{\rm BL}(\mu_{h,s}(v),\mu_{h',s'}(v))
                      \le C_D R^{-D},\qquad s,s'\ge R .
}\label{disp:limit:6}
\end{equation}
This includes infinite sides. By \secref{ss:limit:4} first use even periods nearest in sites to \(R/h,R/h'\). Both now have ordinary hopping in the appropriate coordinates. Couple their real inverses of \(K\) at zero by \eqref{disp:proxy:2}. Require operator error \(R^{-J}\) with failure below \(R^{-B_1}\). For arbitrary fixed \(B_1,J\) this is possible by taking \(A\) sufficiently large, since the side discrepancy is \(O(h+h')\). The actual energy under comparison remains \(v\).

As in \secref{ss:limit:4}, first test against \(z\) supported inside \([v-1,v+1]\), paying an arbitrary fixed power of \(R^{-1}\) times \(\|z\|_{\rm BL}\). Use the same count and gap events at both endpoints. Each eigenvalue \(a\) in that interval is nonzero almost surely. Its inverse has distance at least \(1/(2+|v|)\) from zero and is separated from all other inverse eigenvalues by a fixed inverse power of \(R\). For the latter assertion use the direct gaps on \([v-2,v+2]\) and \(|1/a-1/b|=|a-b|/|ab|\) there. Outside this larger interval use \(|b|\le |a|+|b-a|\), with \(|b-a|\ge1\). Thus the approximate unit eigenvector for the second extended inverse gives a unique pair, with direct energy and embedded \(L^2\) eigenvector errors \(O(R^{-H})\) for any required \(H\) by choosing \(J\) last relative to these powers. This follows also by projecting away from an inverse interval of radius \(R^{-J/2}\), which discards norm at most \(R^{-J/2}\). The argument in reverse shows that the same pairing covers both supports. The zero eigenspace from step extension does not participate.

With a common unit torus these vectors give matching curves in radii divided by their periods. To compare in physical radii the dilation costs at most
\[
\nfit{
C R^C\sqrt{(h+h')/R}.
}
\]
Indeed the relative area of the intervening annulus is \(O((h+h')/R)\) until the whole torus is covered. The fourth norm of each embedded eigenvector is polynomial on the form event by the gauged \(H^1\) bound and the discrete two-dimensional fourth-norm inequality, rescaling from patches to the unit torus. One can also apply \eqref{disp:proxy:12} in unit coordinates, then \(H^1\subset L^4\) by the summable squared inverse massive multiplier. Thus the stated cost follows by Cauchy--Schwarz. The change in the factor \(s^{-2}\) is \(O((h+h')/R^3)\). The polynomial count absorbs these errors for large enough \(A\). On the failures use the count moment bound. This proves the integrated estimate and hence \eqref{disp:limit:6} by exactly the preceding smoothing argument, also for fixed derivatives against the same tests.

The space \({\cal C}\) is Polish. The bounded-Lipschitz comparisons with bounded masses give a unique weak limit \(\mu(v)\) on it as \(h\to0,\ s\to\infty\). For instance normalize by adding a cemetery atom to a common total mass and use the Prokhorov metric, bounded by a constant times the square root of the bounded-Lipschitz error by Lipschitz neighborhoods of closed sets. Completeness gives the limit. Taking one endpoint to that limit retains the \(C_D R^{-D}\) estimate in \eqref{disp:limit:6}. The convergence is locally uniform in \(v\). Formula \eqref{disp:limit:4} for the count and the derivative comparisons at every fixed order imply that \(\rho(v)=\mu(v)(1)\) is smooth. The upper bound of \eqref{disp:limit:1} follows from the local trace estimate of \secref{two-cuts}. To identify this mass, integrate against continuous compactly supported tests in \(v\) on the plane. By the locally uniform convergence just proved, the resulting limit equals the vague limit of \eqref{disp:density:1}. Both densities are continuous, so they agree everywhere. In particular the strict increase of that profile gives \(\rho(v)\ge\rho(0)>0\) for all \(v\ge0\). This argument precedes division by the mass, and does not require a lower bound from a long evolution. On the negative side the unit-interval comparison at the end of \secref{density} gives \(\rho(-s)\ge e^{-Cs}\) for every \(C>2/\kappa_{\rm GN}\) and all sufficiently large \(s\). This proves \eqref{disp:limit:1}.

\subsection{Inverting the concentration curve}\label{ss:limit:6}

The hitting map \(q\) need not be continuous at a general curve. We prove a quantitative bound that rules out the relevant plateaus. The argument is on a single intermediate torus. There is no summation of lattice rounding errors over infinitely many volumes.

For any fixed \(B\ge1\), set \(\eta=R^{-B}\). Take an even comparison side \(s\sim R\) at a very fine mesh \(h_0\le R^{-B-3}\). For every fixed desired power \(B_1\) there is \(H\) such that, writing \(\epsilon=R^{-H}\),
\begin{equation}
\fit{
\mu_{h_0,s}(v)\{\,\exists t\ge0:
       F(t)\ge 1/2-2\epsilon,\quad F(t+\eta)\le1/2+2\epsilon\,\}
                         \le C_{B_1}R^{-B_1}.
}\label{disp:limit:7}
\end{equation}
Use \eqref{disp:limit:4}, discarding residual eigenvalues outside \([v-1,v+1]\) with a Gaussian tail, and restricting to the polynomial form, count and gap event \textbf{of the centered matrix}. Its failure costs any prescribed inverse power against \eqref{disp:limit:4}, by the second moment count bound and Cauchy--Schwarz. For the form bounds one may use the Dirichlet bottoms of the centered matrix itself. They have the required moments by adding the removed scalar to the ordinary estimate. This verifies that the good-event test here is measurable without the independent scalar.

Suppose an eigenfunction \(f\) of the centered matrix \(K^\circ\) at \(a\) violates the desired strict increase. Use a maximizing ball at \(t\). The annulus through \(t+\eta\) has mass \(\le4\epsilon\), and the inside and outside each have mass at least \(1/2-2\epsilon\). In particular \(t+\eta<s/2\). Choose \(\chi\) equal to one through \(t+\eta/3\) and zero after \(t+2\eta/3\), of slope \(C/\eta\). The component \(z\) of \(\chi f\) perpendicular to \(f\) has norm at least \(1/3\) for large \(R\), by the variance formula for \(\chi\) under the mass of \(f\). The cell thickness is negligible in the two buffers. Let \(g=(K^\circ-a)^{-1}_{f^\perp}z\), of polynomial norm by the gap. Then
\[
\nfit{
\|z\|^2=\langle g,[K^\circ,\chi] f\rangle
                        \le C R^{C(B,B_1)}\sqrt\epsilon .
}
\]
For this last estimate use the proof of \eqref{disp:lower:3} on patches of side at most \(\eta/50\) touching the transition and enlarged inside the annulus. The Dirichlet bottoms there are bounded below by those on containing unit patches by zero extension. Cutoff slopes and covering counts now cost fixed powers of \(1/\eta\). All sites on the enlarged patches have their entire step cells in the annulus. There \(f\) has norm \(\le 2\sqrt\epsilon\) and \((K^\circ-a)f=0\). The proof only needs the norm and the forcing of \(g\), both polynomial. Choosing \(H\) large gives a contradiction. This proves \eqref{disp:limit:7}.

Define \(m_v=q_*\mu(v)\). Every curve in \({\cal C}\) has \(0<q(F)<\infty\). To quantify convergence normalize the finite measures in \eqref{disp:limit:6} by their mass, using \eqref{disp:limit:1} and increasing \(C_2\) so that \(\rho(v)\ge c R^{-1}\) on the range considered. Choose \(B_1>B+4\) in \eqref{disp:limit:7}, then its \(H\), then \(D>2H+2B+20\) in \eqref{disp:limit:6}, and finally \(A=A(D)>B+3\). After fixing \(A\), take \(h_0\le R^{-A}\) for the reference and round \(R/h_0\) upwards to an even period, so \(R\le s_0\le R+2h_0\). This meets both \eqref{disp:limit:6} and \eqref{disp:limit:7}. Couple the reference probability with either normalized target of \eqref{disp:limit:6}, or with its limit. With probability at least \(1-O(R^{-B-2})\) the reference satisfies the strict-increase test and the two curves are within \(\epsilon\) in sup norm. This coupling follows from the same closed-set bound for the Prokhorov distance and its coupling characterization. On that event the two first hitting times of \(1/2\) differ by at most \(\eta\). Indeed if the reference is hit first and the second is later by more than \(\eta\), apply \eqref{disp:limit:7} at the reference hitting time. In the reverse case apply it at the earlier hitting time of the second curve. The lattice half-mass radius scaled by \(h\) differs by at most \(2h\) more. Thus the normalized radius laws differ in bounded-Lipschitz distance by \(O(R^{-B})\). The estimates hold for \(s\ge R,\ h\le R^{-A}\), and \(R\ge e^{C_2(1+|v|)}\). In particular \(m_v\) is weakly continuous, since the finite-radius kernels are continuous by \eqref{disp:limit:4} and converge locally uniformly. The same argument either by coupling or by fixed Lipschitz neighborhoods of the plateau test shows that \(\mu(v)\)-almost every curve has no plateau at \(1/2\).

Take \(B=1,\ R=L^{1/(2A)}\). Decrease \(b>0\) in the statement so that all requirements on \(R,h,v\) hold and take \(0<\gamma<1/(2A)\). The mass error is controlled by \eqref{disp:limit:6} as well. On the plane the curve kernel gives the actual spectral measure for Borel windows by \secref{ss:limit:4}, and the bound \(2h\) is deterministic. Integrating proves \eqref{disp:limit:2}.

\subsection{Matching the two sides}\label{ss:limit:7}

Let \({\cal R}_v\) have law \(m_v/\rho(v)\). The new object is a distribution parametrized by a real energy, even though the original lattice spacing no longer appears in it. As consequences,
\begin{equation}
\fit{
\begin{array}{ll}
 v\to+\infty:\ &
 \Pr\{ e^{c v}<{\cal R}_v<e^{C v}\}\ge 1-e^{-c v},\\[2mm]
 s\to+\infty:\ &
 \sqrt s\,{\cal R}_{-s}\longrightarrow r_\square
           \ \text{in probability},\qquad
 \displaystyle\lim_{s\to\infty}s^{-1}\log\rho(-s)
                            =-2/\kappa_{\rm GN}.
 \end{array}
}\label{disp:limit:8}
\end{equation}
For the first line take \(h\downarrow0\) in \eqref{disp:lower:7} and \eqref{disp:growing:2} on shrinking neighborhoods, using slack in the radii. For the second, along any sequence \(s\to\infty\) approximate the limiting law on arbitrarily small windows at \(-s\), then choose a diagonal sequence of meshes so the errors against fixed-tolerance continuous cutoffs of \(\sqrt s\,hr\) are smaller than \(e^{-Ds}\) for any prescribed fixed \(D\). Theorem~\ref{main:rare} applies to these windows and gives also its exponential exceptional bound with slack in the tolerance. The density limit was proved at the end of \secref{density}.
\par
\section{The conditional sample mean on a torus}\label{conditional}
We give the other count convention in \eqref{eq:counts} without a lower limit on the length of an interval. Rank comparison by the number of sites in a scaled patch would lose an uncontrolled factor when \(u=o(\log M)\). We replace that comparison by a two-level count argument. Write \(h=\lambda\), \(s=lh\) for the torus side in scaled units, \(K=h^{-2}(B_h-H)\) on the upper branch, and \(v\) for its spectral variable. Use the local staggering convention of \secref{limit} on the other branch.

Let \(I\) be an interval of length \(0<w\le2\) with center \(u\). Set \(N=\#\{j:v_j\in I\},\ \mu=\mathbb E N\). Choose sufficiently large \(C_0\) and take \(s\ge e^{C_0(1+|u|)}\). The proof needs the following inputs on periods \(s\) and \(r\sim s^\beta\) for a fixed small \(\beta>0\).

\par\smallskip\noindent\(\bullet\)\enspace
Use \eqref{eq:commonblock} on the inward side, also for
\(u>c_\lambda\), and the bounded version in \secref{unified-test}
on compact sets. On the growing outer side use \eqref{fmm:corr} at the fixed
exterior parameter as in the proof of \eqref{disp:limit:3}. These estimates have prefactors
polynomial in \(1+|u|\) and length at most \(e^{C(1+|u|)}\).
Choose \(C_0\) so even \(s^{\beta/2}\) exceeds this length by
a positive power of \(s\).

\par\smallskip\noindent\(\bullet\)\enspace The upper density bound \(C(1+|u|)\) for scaled counts per scaled area, and \(\mu\ge s^2w e^{-C(1+|u|)}\). Use \secref{two-cuts} on compact strips, \eqref{disp:lower:5} in the inward growth range, and Theorem~\ref{main:rare} for the growing outer range when \(h^2|u|\to0\). The last assertion holds along every such sequence by its uniform arbitrary-window statement. One can just use \eqref{disp:limit:1}--\eqref{disp:limit:2} for the narrower strip there.

The upper bound is local, so it holds also on the narrow endpoint
collars used below. In the inward region there is no restriction
\(u=O(\log(1/h))\) here. The count and gap argument in
\secref{limit} uses energies below the scaled period, which holds
on both periods. The matching in that section uses only a local
cutoff, the gap and the commutator estimate of \secref{lower}.
In particular it invokes no change of mesh. The estimates on
intervals centered within one unit of \(u\) follow by increasing
\(C_0\).

Take the large-volume constant after \(\beta\) and all powers below. All estimates hold for sufficiently small \(h\) and sufficiently large \(s\). Then for a fixed \(d>0\), for every test of the concentration curve bounded by one with Lipschitz constant at most one,
\begin{equation}
\fit{
\left|\mathbb E\left[\left.\frac1N\sum_{j:v_j\in I}H(F_{f_j})
                 \right|N>0\right]
    -\frac{\mathbb E\sum_{j:v_j\in I} H(F_{f_j})}{\mu}\right|
              \le C s^{-d/2}.
}\label{disp:conditional:1}
\end{equation}
Moreover, for an arbitrary marked count \(0\le N_F\le N\), with \(\delta=\mathbb E N_F/\mu\),
\begin{equation}
\fit{
\mathbb E[N_F/N\mid N>0]\le C\delta^{1/3}+C s^{-d}.
}\label{disp:conditional:2}
\end{equation}
In particular \eqref{disp:conditional:2} keeps exponential tails in the growing regime, with smaller positive exponents. It also gives tightness of \(hr\) away from zero and infinity for bounded \(u\). The stronger law for the radius itself is given below.

\subsection{A local pair bound}\label{ss:conditional:1}

There is a finite numerical \(P\) such that on \textbf{any} of the tori of scaled side \(a\) being used, with \(|u|\le a/4\), the count \(n\) satisfies
\begin{equation}
\fit{
\mathbb E n(n-1)\le C(a^{P}w^2+a^{-20}w).
}\label{disp:conditional:3}
\end{equation}
For \(w\ge1\) this follows from the polynomial count moments of \secref{ss:limit:2}. For \(w<1\) first remove the independent global scalar of variance \(a^{-2}\). On the centered spectrum up through \(a\), the count and block signal bounds in the proof of the gap estimate in \secref{ss:limit:2} hold outside a residual event of probability \(a^{-D}\) for arbitrary fixed \(D\). In taking these bounds use the centered field itself. For instance the required block approximation property and count are functions of the centered matrix, with their probabilities estimated via the full Gaussian form as in that proof. On the good residual event the probability of a gap \(\le w\) in this range \textbf{together with} the good event is at most \(C_D a^{C_D}w\), by the sum of one-dimensional derivative bounds in \secref{ss:limit:2}, without the exceptional term. The deterministic cutoff for the low count on this event is polynomial as well. Every pair that can be shifted into \(I\) by a scalar of modulus at most one requires such a gap. For each pair the scalar probability of inclusion is \(\le C a w\). Multiplying by the polynomial bound on the number of pairs gives the first term. On the failure event use the second moment of the squared count and Cauchy--Schwarz before choosing \(D\), still paying \(Caw\) per pair. For \(|t|>1\), sum over scalar shells \(j\le |t|<j+1\) with probability per pair \(\le Caw e^{-a^2j^2/2}\), using count moments through \(|u|+j+2\). This gives \eqref{disp:conditional:3}. No small-gap property is demanded of the full lattice dimension.

Fix \(P\ge1\) large enough in \eqref{disp:conditional:3}, then choose \(0<\beta<1/(4(P+4))\), \(d=\beta/100\). By increasing \(C_0\) we can assume
\begin{equation}
\fit{
s^{2-d}w\le\mu\le s^{2+d} w .
}\label{disp:conditional:4}
\end{equation}
If \(w\le s^{-P-10}\), \eqref{disp:conditional:3} at \(a=s\) is at most \(Cs^{-8}\mu\). Thus \(\Pr(N>0)=(1+O(s^{-8}))\mu\), and the conditional mean of \emph{any} bounded mark differs from its intensity mean by \(O(s^{-8})\), since multiple states contribute at most the pair expectation. In particular even the smallest intervals have been treated at their own width. Henceforth \(w>s^{-P-10}\).

\subsection{Comparison with independent periodic squares}\label{ss:conditional:2}

Take \(r=h\) times the largest even integer \(\le s^\beta/h\). Use \(\lfloor s/r\rfloor^2\) disjoint squares of this period, leaving strips of total area fraction \(O(r/s)\). Periodize each square using its original independent site variables. These are identically distributed boxes. Denote their counts by \(n_i\), their sum by \(N'\), and its expectation by \(\mu'\).

The states in \(I\) on both sides can be matched injectively in pairs so that their curves differ by at most \(s^{-10}\) and
\begin{equation}
\fit{
\mathbb E\{\text{total number of unmatched states}\}
                          \le C s^{-20d}\mu .
}\label{disp:conditional:5}
\end{equation}
Here are details, including the exponents needed for arbitrarily small \(w\).

Take a buffer \(b_*=s^{\beta/2}\). By increasing \(C_0\), the correlator at distances \(\ge b_*/100\) beats every power of \(s^{-1}\). All expected counts in unit enlargements of \(I\) have polynomial second moments, including sums over the boxes. Request form and gap events on the large torus and each box with failures smaller than any prescribed power of \(s^{-1}\), using the gap lemma at its own side and a union over at most \(s^2\) boxes. Choose the failure power first, so Cauchy--Schwarz makes the cost in counts \(\le s^{-P-20}\). On this event all inverse gaps in the relevant range cost a fixed power of \(s\). Choose \(H>P+40\) larger also than this power plus 20. Drop states at either end of \(I\) within \(2s^{-H}\) at cost \(\le C(1+|u|)s^{2-H}\) in expected counts, or allow them as matching partners without requiring a match from them.

Up to cost \(O(s^{-P-20})\) in expected counts every state on either side in \(I\) has a center with norm \(\le s^{-J}\) outside distance \(b_*/10\), with \(J\) chosen arbitrarily large after \(H\) and the good-event powers. In fact partition each torus into unit patches. Put \(m_X=\|P_X f\|^2\). If no such center exists then \(\sum_{X,Y:\,d(X,Y)\ge b_*/20}m_X m_Y\ge s^{-2J}\), by summing first against the mass of each possible center. Use \(m_Xm_Y\le\|P_X f\|\|P_Y f\|\) and apply the block estimate specified at the start of this section. There are polynomially many pairs. The same estimate works for the small tori. Discard states with no such center at distance \(\ge 3b_*\) inside one of the common squares. Except for the previous failures these put at least half their mass in the unused strips and boundary collars of width \(4b_*\), of combined area fraction \(O(r/s+b_*/r)\). On the small tori use the collars wrapping around their own seams. Translation invariance bounds this cost by \(C(r/s+b_*/r)(\mu+\mu')\), which is \(O(s^{-20d}\mu)\) by \eqref{disp:conditional:4} and \(\mu'\le s^{2+d}w\). This last upper bound follows from the local density bound, before any matching.

For each remaining state, take a cutoff equal to one to distance \(b_*/3\) from its center, zero beyond \(b_*\), inside the common square. Apply the argument of \secref{ss:limit:4} to this local cutoff, using the gap on the target torus, with \(J\) sufficiently large. The matched vector agrees in norm up to \(s^{-H}\) after zero extension about the center and its eigenvalue is within \(s^{-H}\), hence in \(I\). The curves agree to \(O(s^{-H})\) because the mass outside the central region is negligible on both tori. These matches are compatible. Two distinct target boxes have disjoint supports in the physical torus, and within a box or within the physical torus distinct vectors are orthogonal. More explicitly, extend each small-period vector by zero from its assigned square into the full torus, with the common local signs if needed. The near vectors from both directions are within \(O(s^{-H})\) in this one Hilbert space up to sign. All possible ambiguity is thus excluded by orthogonality. Allowing the previously dropped states to be partners only reduces unmatched counts. This proves \eqref{disp:conditional:5}. In particular \(|\mu'-\mu|\le C s^{-20d}\mu\).

\subsection{Returning to random denominators}\label{ss:conditional:3}

By \eqref{disp:conditional:3}, \eqref{disp:conditional:4} and the number of boxes,
\[
\nfit{
D'=\sum_i\mathbb E n_i(n_i-1)
 \le C(s^{2+\beta(P-2)} w^2+s^{2-22\beta}w)
 \le C(s^{-1}\mu^2+s^{-20d}\mu).
}
\]
Independence gives \({\rm Var}(N')\le\mu'+D'\). If \(\mu\ge1\), \eqref{disp:conditional:5} yields
\[
\nfit{
\mathbb E|N/\mu-1|\le C(\mu^{-1/2}+s^{-20d}).
}
\]
Thus for \(\mu\ge s^d\), \eqref{disp:conditional:1} holds for all bounded marks, by bounding the probability of zero and the effect of the random denominator by this absolute deviation. For all \(\mu\), the probability of at least one state is \(\ge c\min(1,\mu)\). For bounded \(\mu\) use the second moment of \(N'\) and subtract the probability of any mismatch from \eqref{disp:conditional:5}. For large \(\mu\) use the displayed deviation estimate. Combining the bound \(C\delta\max(1,\mu)\) with the bound \(\delta+C(\mu^{-1/2}+s^{-20d})\) at sufficiently large \(\mu\) proves \eqref{disp:conditional:2} by splitting at \(\mu=\delta^{-2/3}\), with the zero case immediate.

If \(\mu<s^d\), remove every box containing two or more levels at expected cost at most \(D'\). The remaining boxes have identical independent Bernoulli occupancies. Given occupancy the expected mark is common, so their conditional expected fraction equals their intensity fraction \textbf{exactly}. Changes of the expected fractions conditional on nonemptiness cost at most
\[
\nfit{
C\frac{s^{-20d}\mu+D'}{\min(1,\mu)}+C s^{-10}
}
\]
by \eqref{disp:conditional:5}, the union bound on any mismatch, and the bound on the matched curve errors when there is none. The intensity fractions have the same estimate with denominator \(\mu\). The errors are \(O(s^{-d})\). This completes \eqref{disp:conditional:1}.

\subsection{The shifted law under the conditional convention}\label{ss:conditional:4}

For \(L=\min(h^{-1},s)\), reduce the constant in \(|u|\le b\log L\) if necessary. For the interval \(I\) as above, let the limiting distribution be the mixture
\[
\nfit{
\frac{\int_I m_v\,dv}{\int_I\rho(v)\,dv}.
}
\]
Then the conditional expected empirical law of \(hr\), given \(N>0\), differs from this mixture by \(O(L^{-\gamma'})\) in bounded-Lipschitz distance for some \(\gamma'>0\). To check the inversion step take the reference from \secref{ss:limit:6} with \(B=1\), its associated \(H,D,A\), and choose \(R=L^\alpha\) with \(0<\alpha<\min(1/(2A),d/(4D))\). The error in \eqref{disp:conditional:1} is now \(O(R^{-D})\). Integrate the concentration kernels in \eqref{disp:limit:6} over the interval, normalize using the lower bound \(\rho(v)\ge cR^{-1}\), and couple to the normalized reference mixture as in \secref{ss:limit:6}. Estimate \eqref{disp:limit:7} there applies to the mixture by integration. Both resulting radii are within \(O(R^{-1})\) against bounded-Lipschitz tests, with the additional deterministic \(2h\) for lattice rounding. All arguments allow arbitrarily short \textbf{intervals}. The unconditional intensity comparison in \secref{limit} allows arbitrary Borel subwindows as well.

\subsection{Preserving very small exceptional probabilities}\label{ss:conditional:5}
There is a fixed \(\alpha>0\) such that for every marked count
\(0\le N_F\le N\) the conditional fraction is at most
\(C\delta^\alpha\), where \(\delta=\E N_F/\mu\). Indeed the proof
of \eqref{disp:conditional:2} gave both
\[
 C\delta\max(1,\mu)\qquad\text{and}\qquad
 C(\delta^{1/3}+s^{-d})
\]
as bounds. Since \(w\le2\), the local upper density gives
\(\mu\le s^3\) for large sides. If \(0<\delta\le1\) and
\(s\le\delta^{-1/6}\), use the first bound to obtain
\(C\delta^{1/2}\). Otherwise use the second to obtain
\(C(\delta^{1/3}+\delta^{d/6})\). The zero case is immediate.
This step preserves the double exponential in \eqref{eq:B}.
In particular the interval need never be split in the conditional
sample convention.
\par
\section{Nondegeneracy at the shifted energy}\label{support}
Tightness and inversion alone allow a deterministic limiting radius. Here we prove for every real \(v\)
\begin{equation}
                  m_v((r_1,r_2))>0\qquad(0<r_1<r_2<\infty). \label{disp:support:1}
\end{equation}
We put a well of prescribed size in a large square. To retain its small contribution we first improve the comparison to the infinite volume.

\subsection{Accuracy at a fixed energy}\label{ss:support:1}
For the original Gaussian law, fixed \(v\), \(h\le h_*(v)\) and \(s\ge s_*(v)\), the proof of \eqref{disp:limit:5} gives
\begin{equation}
             d_{\rm BL}(\mu_{h,s}(v),\mu_{h,\infty}(v))
                        \le C_v e^{-\sqrt{s}}.                     \label{disp:support:2}
\end{equation}
For comparable periods of size \(R\) take \(P=\exp(\sqrt R)\) as the parameter for the error bounds in \secref{ss:limit:2}--\ref{ss:limit:4}. All count and patch moments grow at most polynomially in \(R\). Impose bounds \(P^a\) at failure \(P^{-D}\) by taking \(a\) sufficiently large. Use blocks of size \(P^{-C}\) in the gap proof, with singletons when the lattice is coarser. There are at most \(C'R^2P^{2C}\) blocks, their direction norms cost at most \(C'P^C\), and the summed derivative signal is at least \(cR^{-2}\). Thus an inverse gap at most \(P^{a'}\) is available at any prescribed failure power of \(P^{-1}\), by choosing \(a'\).

The localization error at distance proportional to \(R\) in \eqref{disp:limit:3} is \(O_v(e^{-c_v R})\), absorbing every fixed power of \(P\). Take the near-state cutoff, matching tolerance and density smoothing to be \(P^{-J},P^{-H},P^{-d}\). For target error \(P^{-4}\) choose \(d>6\) and request integrated error \(P^{-2d-6}\) before smoothing. Choose the count and gap failures to beat that cost, then \(H\) larger than their good-event powers and this cost, and finally \(J\) sufficiently large. Summation on doubled sides gives \eqref{disp:support:2}.

We also use the gap proof on a torus of side \(s\sim R\) with a deterministic real diagonal of norm at most \(R\) added in scaled units. We still have gaps \(\ge R^{-G}\) through any fixed bounded energy range, at failure \(\le R^{-4}\), for fixed \(G\ge1\). Min--max and the local kinetic estimates now use an energy ceiling larger by at most \(R\). The count and block estimates still have polynomial costs. The Gaussian derivatives are identical and the one-variable arguments apply to this translate. Thus \(G\) is fixed before choosing any fixed coefficient of \((\log R)^2\) in the diagonal. The probability estimate is uniform for each deterministic translate.

\subsection{A local event modulo a scalar}\label{ss:support:2}
On a fixed square \(\Lambda\) in scaled units and for each \(\epsilon>0\), there are bounded deterministic numbers \(b_h\) and \(p_*>0\), uniform for small \(h\), such that
\begin{equation}
\fit{
 \|Y\|_\infty\le\epsilon,\qquad
 \big|\langle e^Y w,(K_{h,\Lambda}-b_h)e^Y w\rangle-d_h(w)\big|
             \le\epsilon(d_h(w)+\|w\|^2)
} \label{disp:support:3}
\end{equation}
holds for some real \(Y\) simultaneously for all Dirichlet tests with probability at least \(p_*\). Here \(K_h=h^{-2}(B_h-H_h)\), \(d_h\) is the free scaled kinetic form and the norm is the counting norm. The offset bound and probability may depend on \(\epsilon\).

Use a padded periodic square of fixed scaled size with the notation of \eqref{disp:proxy:3}. Split the Gaussian Fourier expansion into frequencies of max norm at most \(m\) and the remainder, which are independent. Write \(Y=Y_l+Y_b\), \(Q=Q_l+Q_b+Q_{\rm cross}\) with subscripts denoting the low and remaining frequencies. Take \(b_h=c_h-\mathbb E Q_b\), bounded for fixed \(m\) by \eqref{disp:proxy:4} and the finite low sum. The \(C^{3/4}\) norm of \(Y_b\) tends to zero in probability uniformly as \(m\to\infty\) on sufficiently fine grids. Indeed its increment over distance \(z\) has second moment at most
\[
       C |z|^{7/4}\sum_{|k|_\infty>m}\langle k\rangle^{-4+7/4}
                         \le C |z|^{7/4}m^{-1/4}.
\]
Use the Gaussian net sum of \secref{ss:proxy:3} and the pointwise variance \(O(m^{-2})\). The centered square \(Q_b-\mathbb E Q_b\) tends to zero in \(L^2(H^{-1/4})\) uniformly by the summable weighted majorant in \eqref{disp:proxy:7}. At each fixed output frequency its restricted variance tends to zero since both input lengths exceed \(m\) and are comparable by the periodic triangle inequality for large \(m\). Each scaled derivative of \(Y_b\) has bounded second moment in \(H^{-1/4}\) by the squared multiplier \(O(\langle k\rangle^{-2})\).

Choose \(m\) large. With probability at least \(1/2\) the two small terms are as small as required and the derivative norms are bounded by a fixed large constant. Independently require all low standardized Fourier coefficients to have modulus less than a sufficiently small fixed \(\delta\). This event has positive probability independent of the fine mesh. The low derivatives have \(C^{3/4}\) norm \(O_m(\delta)\), so their products with the remaining derivatives cost \(O_m(\delta)\) in \(H^{-1/4}\) by duality. Thus \(Q-\mathbb E Q_b\) is small in this space and \(Y\) is small in \(C^{3/4}\). In \eqref{disp:proxy:3} the scalar subtraction cancels the deterministic offset under \(e^{2Y}\). The gradient coefficients are close to their free values, the Taylor remainder tends uniformly to zero and the lower-order form is small by \eqref{disp:proxy:10} there. Restriction to zero-extended tests on \(\Lambda\) proves \eqref{disp:support:3}. The padding can be integrated out.

\subsection{Choice and confinement of the ground state}\label{ss:support:3}

Choose a square \(D\) whose normalized free Dirichlet ground state has half-mass radius strictly between \(r_1\) and \(r_2\). This is possible by dilation. Its mass density is a product of two squared cosines on the square and zero outside. In each coordinate the integral on an interval of given length is maximal at the center and strictly increases with length up to the side of \(D\). The concentration curve is therefore below \(1/2-4\alpha\) at \(r_1\) and above \(1/2+4\alpha\) at \(r_2\) for some \(\alpha>0\). Take the concentric \(\Lambda\) with a fixed buffer of width at least four. On \(\Lambda\) consider
\[
        K_{h,\Lambda}-b_h + m_1^2{\bf1}_{\Lambda\setminus D},
                     \qquad m_1=A_1\log R ,
\]
with fixed \(A_1>0\) to be chosen. On \eqref{disp:support:3} its ground energy \(a_0\) is bounded independently of large \(R\) and small \(h\). Its normalized ground state \(f\) has the two concentration inequalities with margin \(3\alpha\) for sufficiently small fixed \(\epsilon\), sufficiently large \(R\), then sufficiently small \(h\).

Indeed test the upper bound with \(e^Y\) times compactly supported smooth approximations to the free ground state on \(D\). For the lower bound use \eqref{disp:support:3} and the nonnegative barrier. If the asserted approximation failed along \(\epsilon\to0,\ m_1\to\infty,\ h\to0\), the vectors \(e^{-Y} f\) embedded at height \(h^{-1}\) would have norm tending to one, bounded scaled gradient and vanishing mass outside \(D\) up to a cell layer. The continuous piecewise affine interpolation on the two right triangles of each lattice cell has gradient squared integral equal to the discrete energy, by summing the two legs over cells. Its distance from the step function in \(L^2\) is at most \(Ch\) times the gradient norm. Compactness on the fixed enlarged square gives a unit \(H^1\) limit zero outside the closed \(D\), hence a Dirichlet test in \(D\), with energy no larger than the ground energy. Uniqueness up to sign and continuity of the curves in \(L^2\) give a contradiction.

Also \(f\) has norm \(O(e^{-c m_1})\) beyond distance one from \(D\), with \(c>0\) independent of \(A_1\). Use the ground-state identity of \secref{ss:well:2} with weight \(\exp(c m_1\dist(\cdot,D))\). The bare shifted form in \eqref{disp:support:3} has a uniform lower bound. The identity costs \(O(c^2m_1^2)\) times the weighted squared norm when \(h m_1\ll1\), and the barrier absorbs the exterior term. The weighted norm in \(D\) is at most one. These estimates give the stated decay.

\subsection{Producing density at a deterministic energy}\label{ss:support:4}

On the torus of even site period nearest to \(R/h\), with scaled side \(s\), translate the pencil by the function \(W_z\) given on \(\Lambda\) by
\[
           -b_h+m_1^2{\bf1}_{\Lambda\setminus D}+z ,
\]
leaving the exterior unchanged. Take \(z\) independent uniform on a fixed bounded interval large enough to tune the entire range of \(a_0\) to \(v\) with room to spare. With probability at least \(c p_*/R\) the trial succeeds and \(|a_0+z-v|\le1/(10R)\). For each fixed \(z\) the gap failure of \secref{ss:support:1} costs \(R^{-4}\), since the deterministic translation is eventually bounded by \(R\). Take also local bottom bounds on fixed patches in the transition region, with failure \(R^{-4}\) and polynomial cost from the moments. These estimates hold before selecting the trial. They do not divide by the likelihood of the barrier.

Cut \(f\) off between distances \(3/2\) and \(5/2\) from \(D\) and use patches of sufficiently small fixed size there. By \eqref{disp:lower:3}, for the full translated matrix \(K'\),
\[
 |\langle y,(K'-a_0-z)\chi f\rangle|
        \le C R^C e^{-c m_1}
           (\|y\|+\|(K'-a_0-z)y\|).
\]
The local forcing is zero for the trial vector. Choose \(A_1\) large enough after the gap and patch exponents. The spectral projection argument of \secref{ss:limit:4} gives a unique matched state up to sign within energy \(R^{-G-3}\) and with norm error \(o(1)\). Its periodic concentration inequalities have margin \(2\alpha\). The whole trial and the relevant balls fit into one lift.

Condition on \(z\) alone before restricting to successful trials. With bars denoting spatial averages, the global scalar \(t=-\overline V/h+\overline{W_z}\) in the translated experiment has variance \(1/s^2\) and mean \(O((1+(\log R)^2)/R^2)\), since the support has fixed area. The probability of \(|t|>2\log R/R\) is \(o(1/R)\). Subtracting \(t\) leaves the same eigenfunction and an eigenvalue within \(3\log R/R\) of \(v\). The existence of this last pair with the two margins is a property of the centered matrix alone. Under the translated experiment it has probability at least \(c' p_*/R\).

Return to the unshifted Gaussian. For each fixed \(z\) the squared Euclidean shift of the standard coordinates is bounded by \(C(1+(\log R)^4)\), since a scaled pencil change \(b(x)\) uses the coordinate translation \(-h b(x)\). By the Gaussian likelihood identity and Jensen the second moment of the mixture likelihood is at most \(\exp(C(1+(\log R)^4))\). Cauchy--Schwarz gives the centered event probability at least \(\exp(-C'(\log R)^4)\) in the original law. No conditional Gaussian law after tuning is used.

Take a nonnegative Lipschitz test \(H\le1\) of the curve which equals one when both inequalities hold with margin \(2\alpha\) and vanishes unless they hold with margin \(\alpha\). Multiply two linear ramps at \(r_1,r_2\) to obtain such a test. Restoring the scalar in \eqref{disp:limit:4} gives
\[
       \mu_{h,s}(v)(H)\ \ge\ s^{-1} e^{-C(\log R)^2}
                          e^{-C'(\log R)^4}.
\]
This exceeds twice the error of \eqref{disp:support:2} times the fixed test norm for every sufficiently large \(R\). Fix one such \(R\) and let \(h\) tend to zero. The infinite-volume kernel converges by \eqref{disp:limit:6}, so \(\mu(v)(H)>0\). Every curve contributing to this integral first hits \(1/2\) strictly between \(r_1\) and \(r_2\). This proves \eqref{disp:support:1}.
\par
\section{Proof of the main results}\label{assembly}
\begin{proof}[Proof of Theorem~\ref{th:scales}]
On the inner side use \eqref{eq:commonupper} and \eqref{disp:lower:7}. In intensity the constants in the exponents can
be decreased to give \eqref{eq:B}. For the conditional convention use \secref{ss:conditional:5}. A fixed positive
power of either exception has the same asserted form after decreasing
\(c\). For the upper tail first take \(B\) large enough for both
periods in that proof, then \(C>2B\). Below the side condition
\(\lambda r\le\lambda l/2\) suffices. Positivity follows from
the constant Gaussian coordinate. On compact strips take the
upper quantile from \secref{unified-test} and the lower one from
\eqref{pt:compactdos} on \(-I\) in the local \(\tau\) coordinate,
using \secref{sec:plane} on the plane. Take their exceptional
intensities small enough for the desired conditional tolerance.
For intervals wider than two, partition into a bounded number of
intervals of widths between \(1/2\) and two. The means are comparable
to \((l\lambda)^2\) on a fixed compact strip. Summing the mean
absolute count deviations in \secref{ss:conditional:3} gives a
vanishing relative error on the original interval. This proves
\eqref{eq:A}. Theorem~\ref{main:rare} gives \eqref{eq:outside}.
For the spectral assertion combine \secref{unified-test} on the
inward and bounded regions with Theorem~\ref{main:decay} farther
out. For fixed \(\lambda\) only a countable cover is needed.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:law} and~\ref{th:density}]
Use \eqref{disp:density:1}--\eqref{disp:density:2} for the vague limit and
\eqref{eq:D}. The constant test in \eqref{disp:limit:6}, with the
choices in \secref{ss:limit:6}, identifies the continuous density by
uniqueness of this limit. The change of variables to physical energy
cancels the factor \(\lambda^2\), giving \eqref{eq:E}.
The two unit intervals at the end of \secref{density} give the
sharp outer rate.

Apply \eqref{disp:limit:2} to the test and to the constant one.
Divide by the total mass, writing \(\mathcal P_v=m_v/\rho(v)\).
The lower bound there makes the normalized error uniform on
the indicated logarithmic strip and gives a weakly continuous
family. The conditional version of \eqref{eq:C} follows from
\secref{ss:conditional:4}. The two limits of the laws are in
\eqref{disp:limit:8}, and \secref{support} proves full support.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:global}]
Put \(D=d_\infty(x,y)\), \(s_*=\max(1,s_0(1))\) from
Theorem~\ref{main:decay}. On \([-4,4]\) split at \(|E|=4-d_0/2\).
On the central interval use \cite[Theorem~1, (2.7)]{bulk}
with this fixed margin and \(M/h_b(E)\le M\). On its complement
apply the scalar inequality in \secref{ext:3.6} to \eqref{eq:upper}
on tori, with \(u_E\le CM\), and pass to the plane as there.
Both estimates have the same prefactor, giving
\[
             \E|\mu_{yx}|([-4,4])\le C\sqrt M e^{-cDe^{-CM}}.
\]

For \(4<|E|\le B_\lambda+s_*\lambda^2\), sum
\eqref{eq:commonblock} and its compact version over unit strips.
Here \(u\le c_\lambda\), so all prefactors and decay lengths in
sites grow at most polynomially in \(M\). Each pair of site moduli
is bounded by the product of the patch norms. When a period is too
short for one of the tests, \(D\) is itself at most polynomial in
\(M\), and total variation is at most one. This gives a bound of
the form \(M^{C_1} e^{-cDe^{-C_2 M}}\) also on this region.

Finally put \(z=cDe^{-C_2 M}\), decreasing \(c\) and increasing
\(C_2\) if necessary, and \(F=6e^{z/2}\). In the remaining region
up to \(|E|=F\), use \eqref{main:variation} with
\(\min(1,\sqrt d)\ge\lambda\), obtaining \(C\lambda^{-1}e^{-z/2}\).
On \(A=\{|E|>F\}\) we have
\[
 \E|\mu_{yx}|(A)
 \le \big(\E\mu_{xx}(A)\,\E\mu_{yy}(A)\big)^{1/2}
 \le C F^{-2}
\]
by the bounded expected second spectral moment. Interpolate the
resulting \(CM^{C_1}e^{-z/2}\) with one using weight
\(1/(1+\log M)\) on the former. Increasing the constant in the
exponential length absorbs this loss. Exponential summability,
time averaging and the one-site deletion argument at the end of
\secref{two-cuts} give the assertion on eigenstates.
The support follows from \cite[Theorem~3.9]{Kirsch2007}.
\end{proof}
\clearpage
\edgepart{Additional estimates between the two edges}\label{part:further}

The estimates in this part address two different questions.
We first allow tori much smaller than the exponential scale of
\eqref{eq:B}. We then increase the torus and resolve the density
in shrinking windows all the way to the free edge, including a
range beyond \eqref{eq:E}. We use the signed local lift for the
negative branch throughout.
\section{Arbitrary windows between the two edges}\label{tube:sec}

Set $u=(B_\lambda-|E|)/\lambda^2$. We first state estimates that
require no lower bound on the width of the energy window. Their
constants deteriorate as $u$ increases. For measures on an energy
range, inequalities between densities below hold almost everywhere,
equivalently after integration on every Borel subset.

\begin{theorem}\label{tube:thm}
Suppose $|E|\ge4$ and $u\ge u_0$, with $u_0$ sufficiently large.
On the plane and on tori with $\lambda l\ge4\sqrt u$, for all
sufficiently small $\lambda$,
\begin{equation}\label{tube:dos}
 e^{-Cu^{3/5}}\le \frac{d\nu}{dE}\le C u^{1/4}\sqrt{\log u}.
\end{equation}
For every integer $n$ with $1\le b=\lambda n\le d_*\sqrt u/\log^2 u$,
where $d_*>0$ is a small constant,
\begin{equation}\label{tube:tail}
 \frac{d\nu_{\{r\le c n\}}}{dE}
       \le C\exp\{-c u^{3/4}/\sqrt b\}.
\end{equation}
In particular, for each $Q>0$, after increasing $u_0$ there is
$d_Q>0$ such that
\begin{equation}\label{tube:relative}
 d\nu_{\{r\le d_Q\lambda^{-1}u^{3/10}\}}(E)
                 \le e^{-Q u^{3/5}}\,d\nu(E).
\end{equation}
\end{theorem}

For the last implication use $u^{3/4}/\sqrt{u^{3/10}}=u^{3/5}$ and take $n=\lfloor d\lambda^{-1}u^{3/10}\rfloor$
with $d$ sufficiently small. The test may use the energy of each state
since the inequalities hold simultaneously for the countably many $n$.
On the plane the denominator is the full spectral measure in expectation.
On a finite torus the bounds for a fixed radius also hold for the
continuous densities at individual energies. To allow endpoints,
first prove the estimates with $\lambda l\ge3\sqrt u$, threshold
$u_0/2$ and upper cutoff $2d_*$. The proof permits these constants
since all squares have side at most $\sqrt u/\lambda$ and $d_*$
can be decreased. Now use the constant Gaussian decomposition of
Section~\ref{sec:plane} and continuity with fixed $n$ on the stated
range, approaching $4$ from above and $-4$ from below. No assertion here involves a reciprocal random count.

We give the proof at the upper edge. Use the operator
$\mathcal L=\lambda^{-2}(B_\lambda-H)$ and its spectral variable $u$.
Divide its expected spectral measure per site by $\lambda^2$.
The resulting density in $u$ is exactly $d\nu/dE$ at
$E=B_\lambda-\lambda^2u$. We use this convention also for restricted
counts. At the lower edge replace $H$ by $-H$, reverse the Gaussian
sign and conjugate by the alternating sign on each embedded square.
All cutoff calculations are interior and any boundary term from the
exterior can be arbitrary. This includes odd torus sides.

\subsection{Eliminating the high Fourier modes}\label{tube:fourier}

On an embedded square of side $n$ use the periodic operator for local
calculations. Put
\[
 A_n=n^2(4-A),\quad a(p)=4n^2\sum_{j=1}^2\sin^2(\pi p_j/n),
 \quad \xi_x=-nV_x,\quad c_n=\sum_{p\ne0}a(p)^{-1}.
\]
Fourier indices use centered representatives. We take the unitary
Fourier transform of counting vectors, and Fourier coefficients of
multipliers with factor $n^{-2}$. Thus the matrix entries of $\xi$ in
the Fourier basis are $\widehat\xi(p-q)$ of variance one. Write
\[
 K=A_n+b\xi+b^2c_n,\qquad
 k=b\sqrt u,\qquad \mu=b^2(u+c_n-c_\lambda).
\]
Locally $b^2(\mathcal L-u)=K-\mu$. The estimate
$c_n=(2\pi)^{-1}\log n+O(1)$ follows by comparing the summands to
$(4\pi^2|p|^2)^{-1}$ with error $O(n^{-2})$ and summing by unit cells.
Thus $\mu\asymp k^2$ for $1\le b\le\sqrt u$. Since
$u\le c_\lambda$, every fixed power of $k$ is $o(n)$, uniformly here.

Use the Fourier norm $H^t$ with weight $\langle p\rangle^t$ on vectors,
where $\langle p\rangle=(1+|p|^2)^{1/2}$. Put $\alpha=3/4$, $\beta=5/8$.
In this section $\mathcal P$ denotes a polynomial with fixed nonnegative
coefficients, allowed to change from line to line. Let $\Pi_j$ project on
$2^j\le\max(1,|p|_\infty)<2^{j+1}$ for $j\ge0$ and set
\[
 D=1+A_n,\quad C_1=\sum_j\Pi_j\xi\Pi_{\le j-3},\quad
 J=\xi-C_1-C_1^*,\quad T=1+bD^{-1}C_1 .
\]
We have the exact identity
\begin{equation}\label{tube:completion}
 K+1=T^*DT+bJ+b^2(c_n-C_1^*D^{-1}C_1).
\end{equation}

For dyadic $N\ge8$ write $P=\one_{\{|p|_\infty<N\}}$, $P'=1-P$ in
Fourier coordinates and $V_N=P\xi P$. We always take $16N<n$.
The operator on the low modes used below is
\[
 F=P A_nP+bV_N+b^2\diag(d_p),\qquad
 d_p=c_n-(\E C_1^*P'D^{-1}C_1)_{pp},\quad 0\le d_p\le C\log(2N).
\]
Indeed the expectation is diagonal by Fourier covariance and sums
$(1+a(q))^{-1}$ on allowed high bands. The omitted bands have
$|q|_\infty<8N$, and $a(q)^{-1}-(1+a(q))^{-1}$ is summable off zero.
With $P'$ replaced by the identity the bound is $C\log(2+|p|)$.

\begin{lemma}\label{tube:elim}
There is a variable $B\ge1$ with $\Pr(B>t)\le C e^{-ct}$,
uniformly in $n$, satisfying $B(V+\delta)\le CB(V)$ for
$\|\delta\|_2\le1$. One has
\begin{equation}\label{tube:coercive}
 \|f\|_{H^\alpha}^2\le C\langle f,Kf\rangle+\mathcal P(B,b)\|f\|^2.
\end{equation}
If $bBN^{-\alpha}$ is sufficiently small, each $z=Pz$ has an extension
$Gz$ with $PGz=z$, $P'TGz=0$ and
$\|P'Gz\|_{H^\alpha}\le 2bB\|z\|$. For real $t$,
\begin{align}
 &|\langle Gz,(K-t)f\rangle-\langle z,(F-t)Pf\rangle|
 \notag\\[-2pt]
 &\hspace{25mm}\le N^{-1/8}\mathcal P(B,b,|t|)\|z\|_{H^\beta}\|f\|_{H^\alpha}.
 \label{tube:pair}
\end{align}
\end{lemma}

\begin{proof}
For $Z=C_1^*D^{-1}C_1-\E C_1^*D^{-1}C_1$ we use
\[
 \|D^{-1}C_1\|_{2\to H^\alpha}
   +\|J\|_{H^\beta\to H^{-\beta}}+\|Z\|_{H^\beta\to H^{-\beta}}\le B .
\]
The last bound gains $CN^{-1/8}$ when the intermediate index is
restricted to $P'$. Here are details. Truncate $\xi$ to cyclic
frequencies $|p|_\infty\le 8\cdot 2^j$. Its spatial maximum is at most
$B_1(1+j)2^j$ simultaneously in $j$, with $\Pr(B_1>t)\le Ce^{-ct^2}$.
At a point the variance is $O(2^{2j})$. For $2^j\ll n$, sample the
trigonometric polynomial on a sufficiently fine grid of $O(2^{2j})$
points and use Bernstein's derivative inequality. Otherwise the
original grid suffices. The Gaussian union bound gives the claim.
Each block with largest scale $j$ uses only these frequencies of $\xi$.
The $H^\alpha$ bound at output $j$ for $D^{-1}C_1$ therefore costs
$CB_1(1+j)2^{-(1-\alpha)j}$ times the input norm. For $J$ the
input and output scales differ by at most two and $2\beta>1$.

At intermediate band $j$ each permitted entry of $Z$ is the centered
sum over $q$ in the band of
$\widehat\xi(p-q)\widehat\xi(q-p')/(1+a(q))$. Its variance is
$O(2^{-2j})$ since each cross pairing fixes the other summation
index. The real and imaginary parts are centered Gaussian quadratic
forms of Hilbert--Schmidt norm $O(2^{-j})$. Diagonalization and the
Gaussian moment generating function give tail $Ce^{-ct}$ at
$t2^{-j}$, $t\ge1$. Taking a union over $O(2^{4j})$ entries and all
bands gives the simultaneous bound $B_2(1+j)2^{-j}$ with
$\Pr(B_2>t)\le Ce^{-ct}$. Each low input has Fourier $\ell^1$ norm
at most $C2^{(1-\beta)j}\|f\|_{H^\beta}$ by Cauchy--Schwarz. Thus the
form estimate sums $(1+j)2^{-j/4}$, with the asserted tail.
Take $B=C(1+B_1+B_2)$ using the suprema defining these bounds.
An increment of $V$ of norm at most one has Fourier coefficient norm at most one
in the multiplier convention for $\xi$. It changes $B_1$ by at most
a constant. In a quadratic entry the cross products cost at most
$CB_1(1+j)2^{-j}$ by Cauchy--Schwarz and Parseval on the truncated
multiplier. The pure shift costs $C2^{-2j}$. This proves the
translation assertion.

In \eqref{tube:completion}, write $w=Tf$. Then
$\|f\|_{H^\alpha}\le\|w\|_{H^\alpha}+bB\|f\|$ and
$\|w\|\le(1+bB)\|f\|$. Fourier interpolation absorbs the lower order
terms into half of $\langle w,Dw\rangle$ at cost
$\mathcal P(B,b)\|f\|^2$, proving \eqref{tube:coercive}.
The extension follows by Neumann inversion on $P'$ since
$\|bP'D^{-1}C_1\|\le bBN^{-\alpha}$. To get \eqref{tube:pair}, use
$PTf=PTPf$ since $C_1$ raises frequency. Expand the low pairing
of $T^*DT$. Its quadratic term cancels precisely the low-intermediate
term of $C_1^*D^{-1}C_1$ on the low arguments. The high-intermediate
centered term has the gain just proved. In $J$, $c_n-C_1^*D^{-1}C_1$
and the scalar pairing one may replace both arguments by their low
parts at the stated cost since
$\|P'f\|_{H^\beta}\le N^{-1/8}\|f\|_{H^\alpha}$, and likewise for $Gz$.
\end{proof}

\subsection{Cutoff equations and Gaussian averaging}\label{tube:aux}

Hereafter $N\asymp k^A$ is dyadic for a sufficiently large fixed
exponent $A$. On $P$ one has $a(p)=4\pi^2|p|^2+o(1)$ since
$N^4/n^2=o(1)$. We record three facts used in the proof.

\paragraph{Interior equations.}
Suppose $\|w\|\le1$ and $(K-t)w=p_0$ in the interior of a square
or rectangle, with $\|p_0\|\le1$ and $|t|\le Ck^2$. The equation is
only required where the cutoffs below and their one-step enlargements
are supported. Write $\chi\prec\chi'$ for sampled smooth cutoffs
between zero and one, with $\chi'=1$ near $\supp\chi$. Derivatives
of order $j$ in unit square coordinates are bounded by $C_j m^j$,
where $m=1$ or $\sqrt k$. For $f=\chi w$, $g=\chi'w$ one has
\[
 (K-t)f=\chi p_0+[A_n,\chi]g,\qquad
 \|f\|_{H^\alpha}+\|g\|_{H^\alpha}\le\mathcal P(k)
 \quad\text{if }B\le k^2.
\]
Indeed the form of $\chi w$ equals
$t\|\chi w\|^2+\Re\langle\chi^2w,p_0\rangle+O(m^2)$ by expanding
edge differences, and similarly for $g$. Use \eqref{tube:coercive}.
For the commutator,
\begin{equation}\label{tube:comm}
 |\langle z,[A_n,\chi]g\rangle|
 \le C(m\|z\|_{H^1}+m^2\|z\|)\|w\|.
\end{equation}
Move the commutator to $z$, use the first differences on the
neighboring differences of $z$, and bound $A_n\chi$ by $Cm^2$.
Another bound is $\mathcal P(k)\|z\|_{H^{1-\alpha}}\|g\|_{H^\alpha}$.
Indeed the Fourier kernel is $(a(p)-a(q))\widehat\chi(p-q)$.
After division by $\langle p\rangle^{1-\alpha}\langle q\rangle^\alpha$
the symbol difference is bounded by a fixed polynomial in the cyclic
distance of $p,q$, by the sine formula. The weighted $\ell^1$ norm of
$\widehat\chi$ is polynomial in $m$ by periodizing the Fourier series.

On $B\le k^2$ set $y=Pf$. By \eqref{tube:pair} and
$\|P'Gz\|_{H^{1-\alpha}}\le 2bBN^{-1/2}\|z\|$, we obtain for $z=Pz$
\begin{align}
 &|\langle z,(F-t)y\rangle-\langle z,\chi p_0+[A_n,\chi]g\rangle|
       \le k^{-10}\|z\|_{H^1},\qquad
 \|P'f\|\le k^{-10}. \label{tube:low}
\end{align}
All polynomial costs preceding the choice of $A$ are independent of
that exponent. In the homogeneous case $p_0=0$ the errors in
\eqref{tube:low} may be multiplied by the local norm of $w$ by scaling.

\paragraph{Random matrices on the low modes.}
For $a_0=k$ or $k^{3/2}$ put $W=a_0+|A_n-\mu|$ on $P$. Then
\begin{equation}\label{tube:matrix}
 \|W^{-1/2}V_NW^{-1/2}\|\le C a_0^{-1/2}\log k
 \quad\text{with probability }1-o(1)\quad(k\to\infty).
\end{equation}
A band $|a(p)-\mu|\le a_1$, $a_1\ge k$, contains $O(a_1)$
frequencies. Cover them by unit cells to bound the area by
$C(a_1+\sqrt{\mu+a_1}+1)$. Dyadic summation gives
$\Tr W^{-1}\le C\log k$. Write the random matrix as $X=\sum_x V_x M_x$
with fixed self-adjoint coefficients. Fourier covariance gives
$\sum_x M_x^2=\E X^2=W^{-1}\Tr W^{-1}$. Gaussian integration by parts
gives
\[
 \E\Tr X^{2j}\le(2j-1)\|\E X^2\|\E\Tr X^{2j-2}.
\]
In the eigenbasis of $X$, bound the two powers of the eigenvalues in
each differentiated term by weighted arithmetic--geometric mean and
use the symmetry of $|(M_x)_{pq}|^2$. Iteration with
$j\asymp\log k$ and Markov's inequality prove \eqref{tube:matrix}
since the dimension is polynomial in $k$.

\paragraph{Common Gaussian shift.}
For a set $D_0$ in the square split the potential into its centered
part and the coordinate $z_0=|D_0|^{-1/2}\sum_{x\in D_0}V_x$.
Eliminate the exterior of $D_0$ from $b^2(\mathcal L-u)$ on the
original torus. The Schur complement is $S-\theta z_0$ with
$\theta=bn/\sqrt{|D_0|}$. For eigenpairs $(\sigma_j,f_j)$ of $S$,
the conditional expected spectral mass on $D_0$ per unit $u$ is
\begin{equation}\label{tube:schur}
                 \frac{b^2}{\theta}\sum_j\phi(\sigma_j/\theta),
\end{equation}
where $\phi$ is the standard normal density. For mass in a subset
insert the corresponding squared norms of $f_j$ in the sum. For a
test vector supported there insert its squared overlaps with $f_j$.
An event depending on the array and energy contributes its indicator
at $z_0=\sigma_j/\theta$. Indeed the derivative of a level in $z_0$ is
$-\theta\|\one_{D_0}\psi\|^2/b^2$. At the crossings the normalized
restrictions are precisely $f_j$. Apply the change of variables on
analytic branches. The deleted matrix has only finitely many levels,
and almost every centered array has only finitely many nonsimple
crossings by the discriminant polynomial and almost sure simplicity
of the full matrix. Constant branches have zero mass on $D_0$.
This proves the identity almost everywhere. The formula for test
vectors holds simultaneously by taking a countable dense family,
so deterministic tests may depend measurably on the observation energy.

\subsection{A weighted shift and the lower density}\label{tube:level}

We use a deterministic wave packet in a thin rectangle but put a weaker
shift on the rest of the square. This allows the random correction to
the packet to extend across the whole square at a controlled cost.

Take $n=\lfloor u^{3/10}/\lambda\rfloor$, so $k\asymp u^{4/5}$ and
$b\asymp k^{3/8}$. Let $\mathcal T$ be a central rectangle of length
comparable to $n$ and width comparable to $n/\sqrt k$, with both
ends a fixed fraction of $n$ from the boundary. Define
\[
 \kappa=b^{-2/3}\asymp k^{-1/4},\qquad D_w=\diag(a_x),\qquad
 a_x=\begin{cases}1&x\in\mathcal T,\\ \kappa&x\notin\mathcal T.\end{cases}
 \qquad \theta=\frac{bn}{\|a\|_2}\asymp b k^{1/4}.
\]
Use axis-parallel lattice rectangles with integer endpoints.
For fixed $\lambda$, all possible directions below form a countable
set because $\kappa$ depends only on $n$. The averaging formula
therefore holds simultaneously for almost every energy.
Split the Gaussian on the square along $a/\|a\|_2$, with coordinate
$z_0$. The Schur complement of $b^2(\mathcal L-u)$ on the square
is $S-\theta z_0D_w$. Put $S_w=D_w^{-1/2}SD_w^{-1/2}$.
For the spectral mass weighted by $D_w$ the averaging formula
\eqref{tube:schur} holds with the eigenvalues of $S_w$ in place of
those of $S$, since the absolute derivative of a level is
$\theta\langle\psi,D_w\psi\rangle/b^2$. This weighted mass is
bounded by the full square mass.

We prove that with probability at least $1/2$ the spectrum of $S_w$
meets $[-Lk,Lk]$ for a fixed sufficiently large $L$. Use the original
independent square array, requiring $B+|z_0|\le C$ with probability
at least $9/10$. In the interior $S=K-\mu+\theta z_0D_w$.
Let $p$ be the normalized samples of a smooth product bump compactly
supported in $\mathcal T$, with the transverse coordinate multiplied
by $\sqrt k$ in unit square coordinates, modulated longitudinally
at the integer frequency nearest $\sqrt\mu/(2\pi)$. Leave at least
one lattice step within the tube around its support. Then
\[
 \|(A_n-\mu)p\|\le Ck,\qquad
 \|p\|_{H^j}\le C_j k^j\quad (j\ge1).
\]
Indeed the carrier rounding, longitudinal cross derivative and
transverse second derivative cost $O(k)$ each. The dispersion error
at the carrier is $O(k^4/n^2)$, and the remaining bounds follow
by finite differences. In particular $z=Pp$ differs from $p$ in
$H^2$ by at most $k^{-10}$ for the chosen $N$.

If the indicated interval is empty put $w=S^{-1}p$. As
$D_w^{-1/2}p=p$, this gives
\[
 \|D_w^{1/2}w\|\le (Lk)^{-1},\qquad
 \|\one_{\mathcal T}w\|\le (Lk)^{-1},\qquad
 \|w\|\le \kappa^{-1/2}/(Lk).
\]
In \eqref{tube:low} use $m=1$ for the cutoffs, equal to one on a
fixed neighborhood of the tube, $t=\mu$ and
$p_0=p-\theta z_0D_w w$. Since $\theta\asymp k^{5/8}$ the last
source has norm at most two, allowed by linearity. For $y=P\chi w$
and $W=k+|A_n-\mu|$ on $P$, \eqref{tube:comm} and
$1+A_n\le C k W$ yield
\[
 \|W^{-1/2}(F-\mu)y\|\le C(k^{-1/2}+\sqrt k\,\|w\|).
\]
By \eqref{tube:matrix}, the form norm of $F-A_n$ relative to $W$
is at most $C(b k^{-1/2}\log k+b^2 k^{-1}\log N)=o(1)$
with probability tending to one. Testing with
$\operatorname{sgn}(A_n-\mu)y$ and adding $k\|y\|^2$ thus gives
\[
 \|W^{1/2}y\|\le C(k^{-1/2}+\sqrt k\,\|w\|)\le C k^{-3/8}.
\]

Let $P_*$ project in $P$ onto $|A_n-\mu|\le k$. Add the correction
\[
 q=-b(A_n-\mu)^{-1}(1-P_*)V_N z ,
\]
with inverse only on the indicated complement. With probability
at least $9/10$ we have simultaneously
\[
 \|bP_* V_Nz\|\le Cb\sqrt k,\quad \|q\|\le Cb/\sqrt k,\quad
 \|W^{1/2}q\|\le Cb\sqrt{\log k},\quad \|q\|_{H^1}\le C b\sqrt k .
\]
Each Fourier entry of $V_Nz$ has second moment $\|z\|^2\le1$ since
$z$ is deterministic. The band count in \eqref{tube:matrix} and
dyadic summation give the first three bounds by Markov's inequality.
Use $1+A_n\le C(k^2+W)$ for the last.

Now test \eqref{tube:low} with $z+q$. Its source pairing is $1+o(1)$
since $\|\theta z_0 D_w w\|=O(k^{-3/8})$ and $\|q\|=o(1)$.
The commutator pairing vanishes for $p$ and costs
$O(b\sqrt k\,\kappa^{-1/2}/(Lk))+o(1)=O(1/L)+o(1)$ for the rest.
Move $F-\mu$ to the test. The pairing of $(A_n-\mu)z$ with $y$
is that of $(A_n-\mu)p$ with $\chi w$ up to $o(1)$ by the $H^2$
tail. Its support in $\mathcal T$ makes its cost $O(1/L)$.
The off-band part of $b V_N z$ cancels $(A_n-\mu)q$.
The remaining band costs $O(b\sqrt k\,\|w\|)=O(1/L)$.
The diagonal correction costs $O(b^2\log N\,\|w\|)=o(1)$, and
\[
 |\langle b V_N q,y\rangle|
 \le C b k^{-1/2}\log k\,\|W^{1/2}q\|\,\|W^{1/2}y\|
 =O(k^{-1/8}(\log k)^{3/2}).
\]
This contradicts the source pairing for large fixed $L$ and then
large $k$. Every estimate was independent of the exterior. The
intersection of the events for the original array has probability
at least $1/2$ and implies the required spectral assertion for the
component orthogonal to $a$. Dividing the weighted averaging bound
by $\lambda^2n^2=b^2$ gives density at least
$c\theta^{-1}\exp[-C k^2/\theta^2]$. Since
$k^2/\theta^2\asymp k^{3/4}\asymp u^{3/5}$, this proves the lower
bound in \eqref{tube:dos}.

\subsection{Concentration on a thin annulus}\label{tube:annulus}

Return to the range of $b$ in Theorem~\ref{tube:thm} and put
$W=k+|A_n-\mu|$, $X=W^{-1/2}V_NW^{-1/2}$. We claim that counting vectors satisfy
\begin{equation}\label{tube:four}
 n^{1/2}\|W^{-1/2}Pz\|_{\ell^4}\le C k^{-3/8}\|z\|_2 .
\end{equation}
Decompose by $W\asymp k\Delta$ for dyadic $1\le\Delta\le c k$.
Each band lies within $C\Delta$ of a circle of radius comparable
to $k$. Split into a fixed number of sectors of angle less than
$\pi/4$. For a fixed sum $a=p+q$ in one sector, $|a|\ge c k$,
and there are at most $C\sqrt k\,\Delta^{3/2}$ summands.
Indeed subtracting the two squared-radius constraints restricts the
coordinate of $p$ parallel to $a$ to an interval of length $O(\Delta)$.
The other coordinate lies in at most two intervals of total length
$O(\sqrt{k\Delta})$. Enlarging the band to include unit cells
preserves these estimates. Parseval applied to the square of a vector
supported in this Fourier sector and Cauchy--Schwarz at each convolution
sum give the norm ratio $n^{1/2}\|f\|_{\ell^4}/\|f\|_2$ at most
$C k^{1/8}\Delta^{3/8}$. There is no aliasing since $N\ll n$.
The weight leaves $C k^{-3/8}\Delta^{-1/8}$, summable dyadically.
For $W\asymp R^2$ with dyadic $R\gtrsim k$, there are $O(R^2)$
modes. Interpolating the sup and $\ell^2$ bounds gives a weighted
cost $O(R^{-1/2})$. This proves \eqref{tube:four}.

By \eqref{tube:four} the Lipschitz constant of $\|X\|$ in the standard
normal array is at most $C k^{-3/4}$. Indeed the gradient components
of its quadratic form on a unit vector $z$ are
$-n|(W^{-1/2}Pz)_x|^2$. By \eqref{tube:matrix} the median of
$b\|X\|$ is at most $Cb\log k/\sqrt k\le C\sqrt{d_*}$.
Choose $d_*$ small. Define the bad event
\[
              \mathcal A=\{B>u\}\cup\{b\|X\|>1/8\}.
\]
By Lemma~\ref{tube:elim} and $bk^{-3/4}=o(1)$, all translations of
$\mathcal A$ by vectors of norm at most one are contained in
$\mathcal A_*=\{B>c u\}\cup\{b\|X\|>1/16\}$. Gaussian concentration
and $k^{3/2}/b^2=u^{3/4}/\sqrt b\le u$ give
\begin{equation}\label{tube:prob}
            \Pr(\mathcal A_*)\le C e^{-c k^{3/2}/b^2}.
\end{equation}

Let $\psi$ be any eigenvector at the observation energy. Use fixed
cutoffs $\chi\prec\chi'$ with $m=1$ and $\chi=1$ in a central
square. Write $M_0$ for the norm of $\psi$ on the whole square of
side $n$. Off $\mathcal A$, apply \eqref{tube:low} with $t=\mu$,
$p_0=0$, $y=P\chi\psi$. We have
\[
 \|W^{-1/2}(F-\mu)y\|\le C\sqrt k\,M_0,\qquad
 \|W^{-1/2}(F-A_n)W^{-1/2}\|\le 1/4 .
\]
The first bound uses \eqref{tube:comm} and $1+A_n\le C k W$.
For the second, the diagonal term costs $C b^2\log N/k=o(1)$.
Using $W=k+|A_n-\mu|$ gives
$\|W^{1/2}y\|\le C\sqrt k\,M_0$. Thus, for every fixed
$\epsilon>0$, choosing $C_\epsilon$ large, the projection $P_0$
on $|A_n-\mu|\le C_\epsilon k$ satisfies
\begin{equation}\label{tube:project}
 \|(1-P_0)\chi\psi\|\le\epsilon M_0
                  \qquad\text{off }\mathcal A .
\end{equation}

On this band some coordinate $|p_i|\ge c k$. Partition it into two
pieces by such a coordinate. With the other coordinate fixed there
are $O_\epsilon(1)$ possible $p_i$ on that piece by the spacing of
$4\pi^2p_i^2$. Partial Parseval in the other coordinate and
Cauchy--Schwarz in $p_i$ show that a square of side $a$ captures
at most $C_\epsilon a/n$ of the squared norm of any band vector.
For prescribed $\epsilon$ take $k$ large enough to absorb the discarded $k^{-10}$ tail. For a unit eigenvector choose $\epsilon$ small and then $c$ small.
No square of radius $cn$ in $\{\chi=1\}$ can contain half its mass
off $\mathcal A$.

\subsection{The spectral weight of bad squares}\label{tube:marked}

Let \(C_0\) be a fixed inner fraction of the \(n\)-square
containing \(\supp\chi\). Cover \(C_0\) by at most \(C(1+b)^2\)
squares of side \(L=\lceil1/\lambda\rceil\). Enlarge each by
\(4L\) sites on each side for the averaging in
\eqref{pt:marked-density}. These enlarged squares embed since
\(\lambda l\ge3\sqrt u\) and \(u_0\) is large. They need not lie
in the \(n\)-square. A translation of length at most one in
the normalized constant direction of an enlarged square restricts
to a vector of norm at most one on the \(n\)-square. Hence the
enlargement in \eqref{tube:prob} applies on each such line,
with \(a_*=1\). Use \(\tau=-u\), \(\epsilon=1/2\), and sum
\eqref{pt:marked-density} over the cover. The expected spectral
mass on \(C_0\) restricted to \(\mathcal A\) has density per unit
\(u\) at most \(C(1+b)^2(1+u)\Pr(\mathcal A_*)^{1/2}\), hence at most
\begin{equation}\label{tube:bad}
                  C e^{-c k^{3/2}/b^2}.
\end{equation}
The exponent dominates every fixed multiple of $\log u$
since $k^{3/2}/b^2\gtrsim\sqrt u$.

A witnessing square for $r\le cn$ is contained in the central region
of at least $c'n^2$ translations, all bad by \eqref{tube:project}.
Each receives at least half the mass. Sum \eqref{tube:bad} over
centers, divide by the torus area and by $c'n^2\lambda^2/2$.
This proves \eqref{tube:tail}.

\subsection{The upper density by directional packets}\label{tube:packets}

Take $n=\lfloor d_*\sqrt u/(\lambda\log^2u)\rfloor$. For a translated
square centered at $x$, write $f_x=\chi_x\psi$, $M_x$ for the local norm
and $\mathcal A_x$ for the bad event. By \eqref{tube:project},
\[
 \|f_x\|^2\le \|P_0f_x\|^2+\epsilon^2 M_x^2
                              +\one_{\mathcal A_x}\|f_x\|^2 .
\]
Since $\sum_x M_x^2=n^2$ and $\sum_x\|f_x\|^2\ge c_0n^2$, choose
$\epsilon^2<c_0/2$. The last term is covered by \eqref{tube:bad}.

Cover the circle of radius $\sqrt\mu/(2\pi)$ by $O_\epsilon(\sqrt k)$
arcs of angle $O(k^{-1/2})$. With $e$ the midpoint normal, $e'$ the
tangent and $p_e$ the nearest integer frequency to the midpoint,
the corresponding portion of the band satisfies
\[
 |(p-p_e)\cdot e|\le C_\epsilon,\qquad
 |(p-p_e)\cdot e'|\le C_\epsilon\sqrt k .
\]
On the periodic square take the unit vector $w_e$ proportional to
$\exp(2\pi i p_e\cdot j/n)$ on the rectangle
$|j\cdot e|\le c_1n$, $|j\cdot e'|\le c_1n/\sqrt k$, and zero outside.
For sufficiently small fixed $c_1$, the phases in its Fourier
coefficient at every frequency of the portion lie in
$[-\pi/4,\pi/4]$. The number of sites is comparable to $n^2/\sqrt k$
by unit-cell comparison, uniformly over orientations. Hence
$|\widehat w_e(p)|^2\ge c_\epsilon k^{-1/2}$ there. Summing over
periodic translations $\tau_y$ and applying Parseval gives
\[
 \|P_0 f_x\|^2\le\frac{C_\epsilon\sqrt k}{n^2}
         \sum_e\sum_y|\langle\tau_y w_e,f_x\rangle|^2 .
\]
Each test $\chi_x\tau_y w_e$ extended by zero from the square has
norm at most one and is supported on at most $C n^2/\sqrt k$ sites.
Using this support in \eqref{tube:schur}, orthonormality of the
Schur eigenvectors bounds its expected spectral density per unit $u$
by $C\lambda\sqrt{|D_0|}\le C b k^{-1/4}$. Thus the first term
costs $C b k^{3/4}$ per square. Summing over centers and dividing
as above gives
\[
 \frac{d\nu}{dE}\le C b^{-2}\big(b k^{3/4}+e^{-c k^{3/2}/b^2}\big)
                    \le C u^{1/4}\sqrt{\log u}.
\]

\paragraph{The plane.}
At fixed $\lambda$, couple expanding tori and the plane on centered
squares. Convergence on the finitely supported core gives weak
convergence of local spectral measures. Thus \eqref{tube:dos}
passes on nonnegative continuous tests. For \eqref{tube:bad} first
fix the admissible integers $n,N$. The strict inequalities defining
$\mathcal A$ give an open set in energy for each local array, so
lower semicontinuity and Fatou transfer the upper bound on this
marked local mass. Restrict first to the interior of each validity
range. Its endpoints carry zero expected mass by single-site spectral
averaging. These bounds can then be combined for any Borel choice
of the integers. The count of witnessing translations works by mass
transport. Each small state sends its mass from its sites equally to
all centers whose plateau $\{\chi_x=1\}$ contains a ball of radius $\lfloor cn\rfloor$ carrying
at least half its mass. There are at least $c'n^2$ such centers and
finitely many by summing the $C_0$ masses. At each center the arriving mass is at most $C/n^2$ times the
spectral mass on $C_0$ on the bad event. Stationarity equates the
expected incoming and outgoing masses. This proves
\eqref{tube:tail} and completes the proof of Theorem~\ref{tube:thm}.

\section{Counts up to the free edge}\label{pow:sec}\label{up:sec}
Here \(E=4+\delta\), \(\delta\ge0\),
\(s=c_\lambda-\delta/\lambda^2\to\infty\), so \(s\) is the inward
coordinate. Use \(L\) for the side in sites. In particular
\(\lambda\le e^{-2\pi s}\). A fixed-width window in the scaled
variable can cross \(4\). We first prove the count estimate with
a uniform remainder before subtracting endpoints.

\begin{theorem}\label{pow:main}
Suppose \(\delta\ge0\), \(s\to\infty\), \(L\ge\lambda^{-3}\), and put
\[
 \ell=\frac{\sqrt{s}}{\lambda},\qquad
 \gamma=\frac{1+\log s}{s}.
\]
Let \(J\subset[-B,B]\) be an interval of length \(w>0\), possibly
depending on \(\lambda\), with \(B\) fixed. Take \(I=E+\lambda^2J\).
There is a constant \(C_B\) such that, for \(w\ge C_B\gamma^{1/4}\),
\begin{equation}\label{pow:count}
 \frac{\mathbb E\#\{\alpha:E_\alpha\in I\}}{L^2\lambda^2 w}\asymp 1 .
\end{equation}
If \(w/\gamma^{1/4}\to\infty\), this ratio tends to \(1/(4\pi)\).
In both cases the normalized count minus its mean tends to zero in
\(L^2(\mathbb P)\). The count estimates also hold for the plane intensity and for
the reflected window, including on odd tori.
\end{theorem}

\begin{proof}
Use \(h=\lambda\) and \(K_{h,L}=h^{-2}(B_h-\sigma H)\),
\(\sigma=\pm1\). Define the cumulative counts per scaled area by
\[
 F_{h,L}(v)=(Lh)^{-2}\E\Tr\one_{(-\infty,v]}(K_{h,L}),\qquad
 F(v)=\int_{-\infty}^v \rho(t)\,dt.
\]
On the plane use \(h^{-2}\) times the expected local spectral
measure. We claim, for \(L\ge h^{-3}\) or \(L=\infty\), that
\begin{equation}\label{eq:cumulative}
 \sup_{|v-s|\le B}|F_{h,L}(v)-F(v)|\le C_B e^{-c\sqrt s}.
\end{equation}
The estimate compares many energy levels at once. It does not
use a spacing estimate.

\paragraph{A change of period.}
Let \(R=e^{\sqrt s}\), \(\eta=R^{-1/5}\),
\(n_h\) the nearest even integer to \(R/h\) and \(r_h=n_h h\).
We allow \(|v-s|\le B+2\) in each comparison. By
\eqref{disp:density:3} and its proof, the count up to \(2s\) divided
by scaled area has second norm at most \(Cs\), and the mean up to
\(-3s\) in these units is \(O(e^{-cs})\). These estimates hold on
all the periods used here.

Tile the large torus by \(\lfloor L/n_h\rfloor^2\) complete
squares and two remainder strips. Periodize each square using its
own field. Compare the large operator to the direct sum of these
periodic operators, taking either one as source. Use a cutoff
\(0\le\chi\le1\) vanishing on the strips and the outermost site
layer of each square, one at scaled distance at least one from
these layers, with first differences \(O(h)\). Include in the
collar \(\Gamma\) the remainder, the support of \(1-\chi\) and
both endpoints of every edge on which \(\chi\) varies,
including a one-site enlargement at the seams. The site fraction is \(O(R^{-1})\)
in each square and in the large torus, since \(Lh\ge R^2\).

Let \(P\) be the source projection on \([-3s,v]\). In its range
discard the eigenspaces of \(P\one_\Gamma P\) above \(\eta^2\).
The codimension is at most \(\eta^{-2}\Tr(P\one_\Gamma)\), whose
expectation divided by \((Lh)^2\) is \(O(s\eta^{-2}/R)\) by
stationarity in each source period. Every remaining unit vector
\(f\) satisfies \(\|\one_\Gamma f\|\le\eta\) and
\(\|K_{\rm src}f\|\le3s\). The two forms agree on \(\chi f\)
under restriction or extension by zero. The localization identity
on the source gives
\[
 \langle\chi f,K_{\rm tgt}\chi f\rangle
 =\Re\langle\chi^2 f,K_{\rm src}f\rangle+O(\eta^2)
 \le v+3s\eta+C\eta^2.
\]
Indeed \(h^{-2}|\chi(x)-\chi(y)|^2\le C\) on changing edges.
The squared norm is at least \(1-\eta^2\). By min--max, in both
directions,
\[
 F_i(v)\le F_j(v+Cs\eta)+O(s\eta^{-2}/R+e^{-cs}),
 \qquad \{i,j\}=\{(h,L),(h,n_h)\}.
\]
Here the missing area costs \(O(sR/(Lh))\). The proof works with
either hopping sign, even on an odd torus. Exhaustion at fixed
\(h\) proves the same comparisons with the plane by continuity of
the expected distribution at each endpoint.

\paragraph{A change of mesh at zero.}
Take \(0<h'\le h\), with \(n_{h'}\) rounded as above.
On both even periods one may stagger globally. Apply
\eqref{disp:proxy:1}--\eqref{disp:proxy:2} at parameter zero, with the finer mesh \(h^\prime\) first. The scaled sides differ
by at most \(2h\) and \(h\le R^{-A_8}\) for large \(s\).
With failure at most \(R^{-8}\) the extended real inverses differ
by at most \(\epsilon=R^{-8}\) in operator norm. Almost surely the
count on \([-3s,v]\) is the sum of the inverse counts in
\((-\infty,-1/(3s)]\) and \([1/v,\infty)\). Move these thresholds towards zero
by \(\epsilon\) in min--max. Neither reaches the zero extension.
The resulting negative part is included in the target cumulative
count, and the positive part needs only
\(v/(1-v\epsilon)\le v+Cs^2\epsilon\). The failure costs
\(O(sR^{-4})\) by the source second moment and the area discrepancy
costs \(O(sh/R)\). As before discard the deep source levels.

Apply the change of period on both meshes. With
\(\Delta=C(s\eta+s^2\epsilon)\) and \(D=C(sR^{-3/5}+e^{-cs})\)
we have
\[
 F_{h',\infty}(v-\Delta)-D\le F_{h,L}(v)
                    \le F_{h',\infty}(v+\Delta)+D.
\]
At fixed \(s\) send \(h'\downarrow0\). Vague convergence in
\eqref{eq:D} and the uniform negative tail in \secref{density}
give convergence of these cumulative counts. Since
\(0\le\rho\le1/(4\pi)\), this proves \eqref{eq:cumulative}.

\paragraph{Subtracting endpoints.}
The normalized mean in \eqref{pow:count} differs from the average of
\(\rho\) on \(s-J\) by \(O_B(e^{-c\sqrt s}/w)\). This tends to zero
already for \(w\ge C_B\gamma^{1/4}\), and \eqref{eq:D} gives the
limit \(1/(4\pi)\). A one-site resampling changes the count on
an interval by at most two by interlacing. The variance after
normalization is \(O((L^2 h^4 w^2)^{-1})=O(h^2/w^2)=o(1)\)
by the independent-coordinate variance inequality.
\end{proof}

\subsection{Very small radii}
In the next two statements take \(L\ge\lambda^{-3}\) on tori.
\begin{theorem}\label{up:thm}
Suppose \(\delta\ge0\) and \(s\to\infty\) as \(\lambda\downarrow0\).
For any fixed bounded interval \(J\) of positive length set
\(I=E+\lambda^2J\). For the orthonormal eigenpairs
\((E_\alpha,\psi_\alpha)\) one has
\[
 \frac{\#\{\alpha:E_\alpha\in I\}}{L^2\lambda^2}
 \longrightarrow \frac{|J|}{4\pi}\quad\text{in }L^2(\mathbb P).
\]
For every \(R\ge1\) and all sufficiently small \(\lambda\),
\begin{equation}\label{up:radius}
 \frac{\mathbb E\#\{\alpha:E_\alpha\in I,\ r(\psi_\alpha)\le R\}}
 {L^2\lambda^2}
 \le C_J\left(\frac{\lambda R}{\sqrt s}\right)^{2/3}.
\end{equation}
On the infinite lattice the expected spectral mass per site of \(I\),
divided by \(\lambda^2\), has the same limit. The bound
\eqref{up:radius} holds there with its left side replaced by
\[
 \lambda^{-2}\mathbb E\sum_{\alpha:E_\alpha\in I,\ r(\psi_\alpha)\le R}
 |\psi_\alpha(0)|^2
\]
for any measurable translation-covariant orthonormal family of
eigenfunctions, allowing phases and relabeling.
All assertions hold also for the reflected window \(-I\), on tori of
either parity and on the plane.
\end{theorem}

\begin{proof}
The count follows from Theorem~\ref{pow:main}. Set \(h=\lambda\)
and \(x=hR\). For \(x\ge\sqrt s\) use the total count. For
\(e^{-c_*s}\le x\le\sqrt s\), apply the absolute bound \eqref{disp:lower:7} on finitely many strips. Its side condition holds
since \(Lh\ge e^{4\pi s}\), and
\(e^{-39c_*s+O_J(1)}\le C_J(x/\sqrt s)^{2/3}\).

For \(h\le x<e^{-c_*s}\) apply \eqref{pt:smallcores} to
\(-s+J\) in the \(\tau\) coordinate, with \(T=s+O_J(1)\)
and \(m=2\). Use \eqref{plane:transport} in the plane.
After division by \(h^2\) the bound is \(C_J(1+s)^2x^2\),
which is \(o((x/\sqrt s)^{2/3})\) uniformly in this range.
\end{proof}

\begin{corollary}\label{flow:main}
Under the assumptions and with the notation of
Theorem~\ref{pow:main}, for \(w\ge C_B\gamma^{1/4}\) we have
\begin{equation}\label{flow:radius}
 \frac{\mathbb E\#\{\alpha:E_\alpha\in I,\ r(\psi_\alpha)\le R\}}
 {L^2\lambda^2 w}\longrightarrow0
 \qquad\text{if}\qquad
 R=o\big(\ell(w/\gamma)^{1/6}\big).
\end{equation}
The same result holds for the infinite-volume intensity and for
the reflected window, including on odd tori.
\end{corollary}

\begin{proof}
Since \(w\le2B\), the indicated scaled radii are at most polynomial
in \(s\). On a bounded number of strips \eqref{disp:lower:7}
gives an absolute exceptional intensity
\(O_B(\lambda^2 w e^{-39c_*s})\). The test side condition holds
as above, also for odd tori.
\end{proof}

\section{Uniform absorption and the angular condition}\label{dense}
For comparison with the sparse contacts in \secref{sec:experiment},
we record the estimate when all sites have the same absorption.

On the square torus of side \(L\ge\lambda^{-3}\) let \(H=A+\lambda[V]\),
with the nearest-neighbor adjacency \(A\) and independent standard real
Gaussian variables \(V_x\). The brackets around a vector denote diagonal
multiplication. Write
\[
 M=\lambda^{-2},\quad \mathcal L=4-A,\quad E=4+\delta,\quad
 s=\frac{\log M}{4\pi}-\frac{\delta}{\lambda^2}.
\]
At height \(\eta>0\) set
\[
 G=(E-H-i\eta)^{-1},\qquad Y_x=\Im G_{xx},\qquad m=\mathbb E G_{xx}.
\]
Throughout this section boxes and radii refer to the maximum distance.
For a normalized vector \(\psi\) let \(r(\psi)\) be the least radius of
a box carrying at least half its squared norm.

The reflected case follows by applying the proof to \(-H\). The potential
has the same law after a sign change and \(4+A\) has Fourier symbol
\(\omega(k+(\pi,\pi))\) in the notation below. The contour estimates
and bounds on Fourier coefficients are unchanged by this translation,
including when the translated grid differs from the original one.
We indicate the corresponding gradient in the kinetic estimate.

\subsection{Moment estimates at the scattering width}\label{up:width}
\begin{lemma}\label{up:basic}
For \(\delta\ge-1/4\), each fixed \(p_0\ge4\), and
\(A_0\lambda^2\le\eta\le1\) with \(A_0\) sufficiently large depending
on \(p_0\), one has
\[
 \|Y_x\|_{p_0}\le C,\qquad |m|\le C(1+\log(1/\eta)),\qquad
 \|G_{xx}-m\|_{p_0}\le C\sqrt{p_0\lambda^2/\eta}
\]
with absolute constants. At any fixed positive multiple of
\(\lambda^2\), all fixed moments of \(Y_x\) are bounded by constants
depending on that multiple and the moment order.
\end{lemma}

\begin{proof}
Here \(\eta\in[A_0\lambda^2,1]\). We use \(\|\cdot\|_p\) for probability and \(\ell^r\) for
unnormalized counting norm. Set \(G'=G(4\eta)\), \(Y'=Y(4\eta)\), \(D=G-G'\). By the spectral
theorem and Cauchy--Schwarz,
\[
 Y_x\le4Y'_x,\qquad
 |D_{xy}|^2\le C Y'_x Y'_y,\qquad
 \sum_y|D_{xy}|^2\le C Y'_x/\eta.
\]
For the middle bound use \(D=-3i\eta G G'\) and \(\sum_y |G_{xy}|^2=Y_x/\eta\).

For \(p\ge2\) we claim
\begin{equation}\label{up:eq1}
 \left\|\eta\sum_y |D_{xy}|^4\right\|_{p/2}\le C\|Y'\|_{3p/2}^3.
\end{equation}
Indeed, with \(Q_{xy}=\eta |D_{xy}|^2\), \(q=p/2\), Jensen gives
\[
 \left(\sum_y Q_{xy}|D_{xy}|^2\right)^q
 \le C^q\sum_y Q_{xy}(Y'_x)^{2q-1}(Y'_y)^q
 \le C^q\sum_y Q_{xy}[(Y'_x)^{3q-1}+(Y'_y)^{3q-1}].
\]
Use symmetry, stationarity and the row sum estimate. This avoids taking a maximum over a wavelength-sized square.

Let \(\eta_j=4^j\eta\) up to the first \(j_*=j\) with \(\eta_j\ge1\), and let \(p_j=4^j p_0\),
\(p_0\ge4\) fixed. A subscript \(j\) indicates height \(\eta_j\). When a site index is omitted
from a random variable in a probability norm, any fixed site is understood. If
\(\|Y_k\|_{p_k}\le B\) for \(j<k\le j_*\), telescoping down from \(j_*\) gives
\begin{equation}\label{up:eq2}
 \left\|\left(\eta_j\sum_y|G_{j,xy}|^4\right)^{1/2}\right\|_{p_j}\le C B^{3/2} .
\end{equation}
Indeed \eqref{up:eq1} for each difference applies with \(p=p_j\), since \(3p_j/2\le p_{k+1}\)
for \(k\ge j\). Use the triangle inequality for the random \(\ell^4\) norm in \(L^{2p_j}\) and
the geometric factors \(4^{-(k-j)/4}\). At the top \(\|G_{j_*}\|\le1\).

For a smooth function of standard Gaussians with values in \(\ell^r\), \(2\le r\le p\), we use
\begin{equation}\label{up:eq3}
 \|\|F-\mathbb E F\|_{\ell^r}\|_p
 \le C\sqrt p\left\|\left\|\left(\sum_k |\partial_k F|^2\right)^{1/2}\right\|_{\ell^r}\right\|_p.
\end{equation}
For completeness, replace the expectation by an independent Gaussian copy using Jensen,
integrate the derivative along the quarter-circle between the two samples, and use Minkowski. At
each angle the tangent is a standard Gaussian independent of the point. Conditionally take the
scalar Gaussian \(p\)-moment coordinate by coordinate and use Minkowski with \(p/r\ge1\). This
proves \eqref{up:eq3} also for complex entries.

Put \(Z_x=G_{xx}-m\), \(A_j=\eta_j/\lambda^2\). Since \(\partial_{V_y} G_{xx}=\lambda
G_{xy}^2\), \eqref{up:eq2} and \eqref{up:eq3} imply
\[
 \|Z_{j,x}\|_{p_j}\le C B^{3/2}\sqrt{p_j/A_j}.
\]
It remains to check the mean. Define
\[
 R=(\mathcal L+\delta-i\eta-\lambda^2m)^{-1},\qquad
 a=\lambda^2\Re m-\delta,\quad b=\eta+\lambda^2\Im m .
\]
Gaussian integration by parts gives \(\mathbb E[V_xG_{xy}]=\lambda\mathbb E[G_{xx}G_{xy}]\).
Inserting this in the resolvent equation yields
\begin{equation}\label{up:eq4}
 \mathbb E G=R+\lambda^2 R\,\mathbb E([Z]G).
\end{equation}
For \(\delta\ge-1/4\) one has \(a\le1/4+1/A_0\) by the trivial resolvent bound. Uniformly \(\Im
R_{xx}\le C\), \(|R_{xx}|\le C(1+\log_+ (1/\eta))\). To see this, use the Fourier symbol
\(\omega(k)=4-2\cos k_1-2\cos k_2\). Its level density is smooth and bounded on \([0,1]\), with
right limit \(1/(4\pi)\) at zero by polar coordinates. The rest of the integral is separated.
Replacing the Fourier integral by the torus grid sum costs \(O(\eta^{-1}e^{-cL\eta})\) for
\(\eta\le1\) by shifting the contour in each coordinate by \(c\eta\) and summing the Fourier
coefficients at nonzero multiples of \(L\). In particular, \(\sum_y|R_{xy}|^2\le C/\eta\). From
\eqref{up:eq4} and Cauchy--Schwarz,
\begin{equation}\label{up:eq5}
 |m-R_{xx}|\le C(\lambda^2/\eta)\|Z_x\|_2\sqrt{\Im m}.
\end{equation}

For a quantitative order of choices, let \(C_0\ge 1\) dominate both the
free imaginary bound and the constant in \eqref{up:eq5}, for
\(A_0\ge 8\). Take \(B=4(C_0+1)\). If \(C_1\) is the absolute constant
in the centered bound after \eqref{up:eq3}, require
\[
 A_0\ge\max\{8,C_0,C_1^2 B^3 p_0\}.
\]
Since \(p_j/A_j\le p_0/A_0\), this gives \(\|Z_{j,x}\|_{p_j}\le1\).
Then \(u=\Im m_j\) satisfies \(u\le C_0+\sqrt u\), hence
\(u\le2C_0+1\) and \(\|Y_{j,x}\|_{p_j}\le B\). The top height has
\(Y_{j_*,x}\le1\) deterministically. This proves the estimates by
decreasing induction. At a smaller fixed multiple of \(\lambda^2\),
use \(Y(\eta)\le(\eta'/\eta)Y(\eta')\) for \(\eta'\ge\eta\) at a
sufficiently large fixed multiple for the desired moment.
\end{proof}

\subsection{Dense transmission and the kinetic energy}\label{up:kinetic}
Use the coordinates
\[
 X_x=\frac L\pi\big(\cos(2\pi x_\nu/L),\sin(2\pi x_\nu/L)\big)_{\nu=1,2}.
\]
\begin{proposition}\label{up:dense}
Take \(\delta\ge0\), \(\eta=A_0\lambda^2\) with \(A_0\) fixed sufficiently
large, and set \(S=\mathrm{Id}+2i\eta G\). The energy
\(d_x=\sum_y|X_x-X_y|^2|S_{xy}|^2\) satisfies
\[
 L^{-2}\mathbb E\sum_x d_x\le C\log M,\qquad
 \max_x\sum_y|X_x-X_y|^4 |S_{xy}|^2\le C\eta^{-6}.
\]
If \(L\ge2M^{10}\) and \(B\) is a square of side \(\lceil M^{10}\rceil\),
then for some absolute \(C\) and every fixed \(D>0\),
\[
 \mathbb E\left(|B|^{-1}\sum_{x\in B}d_x-C\log M\right)_+
 \le C_D M^{-D}.
\]
\end{proposition}
\begin{proof}
Let \(X\) be one of the four real doubled chord coordinates and \(C_X=[X,\mathcal L]\). Subtract
the value of the input at the center of each row in the nearest-neighbor formula for the
commutator. For the reflected problem replace the difference \(f(y)-f(x)\) by \(f(y)+f(x)\) in
this subtraction, as the quadratic form of \(4+A\) sums \(|f(y)+f(x)|^2\) over bonds. The first
differences of \(X\) are bounded, and \(\|(4-A) X\|_\infty\lesssim L^{-1}\). Consequently
\[
 C_X^* C_X\le C(\mathcal L+L^{-2}).
\]
Since \([X,G]=-G C_X G\), the operator norm bound on one resolvent and the Ward identity on the other give
\[
 L^{-2}\mathbb E\|[X,S]\|_{\rm HS}^2
 \le C(\eta L^2)^{-1}\mathbb E\operatorname{Tr}[(\mathcal L+L^{-2})\Im G].
\]
The identity \((\mathcal L+\delta-\lambda[V])\Im G=\eta\Re G\), followed by Gaussian integration by parts, gives
\[
 L^{-2}\mathbb E\operatorname{Tr}\mathcal L\Im G
 =\eta\Re m-\delta\Im m+2\lambda^2\mathbb E[(\Re G_{xx})Y_x].
\]
For \(\delta\ge0\) this is bounded above by \(C\eta\log M\) by Lemma~\ref{up:basic}. Summing
over the four coordinates proves the claimed estimate.

The elementary Combes--Thomas bound \(|G_{xy}|\le2\eta^{-1}e^{-c\eta d(x,y)}\) follows by
conjugating with \(e^{c\eta d(x,\cdot)}\), which changes the hopping by operator norm at most
\(\eta/2\). Hence the fourth spatial moment per row is at most \(C\eta^{-6}\), and every
individual energy is at most \(C\eta^{-4}\). For the box estimate assume \(L\ge2M^{10}\) and
take a square of side \(\lceil M^{10}\rceil\). In each row use the Dirichlet resolvent in the
square of radius \(r=\lceil M^2\rceil\) around that row and zero outside. The resolvent identity
across the boundary, the same exponential estimate on both sides, and summation of the
exponential tails give an error at most \(M^C e^{-c\eta r}\) in that row energy. Color the box
by coordinate residues modulo \(2r+1\) using a lift to the lattice. Within each class the
replaced variables are independent, bounded by \(C\eta^{-4}\), and each class has at least
\(cM^{16}\) sites. Hoeffding's inequality and the union bound show that the expected positive
excess of the box average over \(C\log M\) is \(O_D(M^{-D})\) for every fixed \(D\). This
estimate applies to uniform absorption.

\end{proof}

\subsection{An obstruction to closing the dense channels}
For clarity we state the part of the angular condition used here.
For positive parameters \(\kappa_x,q,A_*\), the maximum and indicator terms of
\cite[(41.9)]{bulk} require
\[
 \max_x\frac{\kappa_x}{qA_*}\le\epsilon,\qquad
 \mathbb E\sum_x\mathbf 1_{\{\kappa_x |G_{xx}|\le q\}}d_x
 \le\epsilon\mathbb E\sum_x d_x.
\]
For \(\epsilon=o(1)\) and a cutoff \(A_*\le M^{-c}\), \(c>0\) fixed,
these inequalities are incompatible with the dense experiment of
Proposition~\ref{up:dense} at bounded \(E\ge4\), already at time zero.
Indeed the first inequality forces the indicator to be one whenever
\(|G_{xx}|\le M^c\). By Lemma~\ref{up:basic}, for every fixed \(p\),
\(\mathbb E|G_{xx}|^p\le C_p(\log M)^p\). For this last bound, first
use the lemma at a larger height \(A_p\lambda^2\), then compare the
two diagonal entries by the resolvent identity and the row sum bound.
Their difference is at most \(C_{p,A_0}Y_x(A_p\lambda^2)\).
The expected energy per site on the exceptional rows is therefore
smaller than any power of \(M^{-1}\), using \(d_x\le C\eta^{-4}\).

The full expected energy per site is at least $c'\eta^2$ uniformly
in the side. Write $T=G^{-1}$. On a bond $uv$ with both scaled
potentials of modulus at most one, the row of $T$ at $u$ and the
column at $v$ have bounded Euclidean norm and support within one step.
Consequently
\[
 c\le\sum_X |(C_X)_{uv}|^2=\sum_X |(T[X,G]T)_{uv}|^2
 \le C\sum_X\sum_{x\in B_1(u),\,y\in B_1(v)}|[X,G]_{xy}|^2.
\]
The bond condition has probability bounded below. Sum over such bonds,
use bounded overlap, take expectations and multiply by $4\eta^2/L^2$.
Hence the indicator retains a fraction $1-o(1)$ of the expected energy.
This rules out the two simultaneous conditions for this dense initial
configuration. A different resampling law or a different closure
estimate might avoid the obstruction.
\par
\clearpage
\begingroup\small\setlength{\parskip}{1pt}
\phantomsection

\endgroup
\end{document}